\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{array}
\usepackage[colorlinks=true,allcolors=blue,pagebackref=true]{hyperref}
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{%
  \ifcase#1\relax
  \or\space Cited on page~#2.%
  \else\space Cited on pages~#2.%
  \fi}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{inputclaim}[theorem]{Proposition}
\newtheorem{junction}{Lemma}[section]

\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\W}{\mathcal W}
\newcommand{\V}{\mathcal V}
\newcommand{\R}{\mathcal R}
\newcommand{\A}{\mathcal A}
\newcommand{\emb}{\iota}
\newcommand{\lgd}{\log_2}
\title{On a complete written proof of the \(abc\) conjecture over \(\mathbb Q\)}
\newcommand{\paperauthor}{Baiying Liu}
\author{\paperauthor}
\newcommand{\runningtitle}{On a complete written proof of the \(abc\) conjecture over \(\mathbb Q\)}
\hypersetup{pdfauthor={\paperauthor},pdftitle={On a complete written proof of the abc conjecture over Q}}
\date{}
\usepackage{etoolbox}
\makeatletter
\newcommand{\ps@paper}{%
  \ps@plain
  \def\@oddhead{\hfil\normalfont\small
    \ifodd\c@page\runningtitle\else\paperauthor\fi\hfil}%
  \let\@evenhead\@oddhead}
\pretocmd{\@part}{\noindent}{}{\PackageError{abc}{Cannot attach part destination}{}}
\patchcmd{\l@section}{1.5em}{2.35em}{}{}
\renewcommand*\l@subsection{\@dottedtocline{2}{2.35em}{3.25em}}
\makeatother
\begin{document}
\setcounter{tocdepth}{2}
\maketitle
\thispagestyle{plain}
\begin{abstract}
We reconstruct the Alpöge–Anonymous–Claude Lean proof~\cite{Alpoge} of the \(abc\) conjecture
over \(\mathbb Q\). For every \(\varepsilon>0\) we give an explicit constant
\(C_\varepsilon\) such that \(c\le C_\varepsilon\rad(abc)^{1+\varepsilon}\)
for positive integers \(a,b,c\) with \(a+b=c\) and \(\gcd(a,b)=1\).
\end{abstract}

\pdfbookmark[1]{Contents}{contents}
\tableofcontents

\section{Introduction}\label{sec1}
How small can the product of the distinct prime divisors of \(abc\)
be when \(a+b=c\) and \(\gcd(a,b)=1\)? The conjecture of Masser and
Oesterl\'e~\cite[I, \S~3, Conjecture~3]{Oesterle}
predicts that, for each \(\varepsilon>0\), this product exceeds
\(c^{1/(1+\varepsilon)}\) apart from finitely many triples.
Section~\ref{secclassicalabc} gives an explicit bound for \(c\) in
every exceptional triple.

Theorem~\ref{main} gives an effective inequality from which we deduce
the classical formulation in Corollary~\ref{classicalabc}. We reduce
the theorem to a strict logarithmic estimate and bound its threshold
in Section~\ref{sec5}.

Write \(T_0(x)=x,\ T_{i+1}(x)=2^{T_i(x)}\), and
\(\rad(x)=\prod_{p\mid x}p\) for positive integers \(x\), with \(p\) prime.
All logarithms without a subscript are natural.
The following is the rational \(abc\) inequality of Alpöge,
Anonymous and Claude~\cite{Alpoge}.
\begin{theorem}\label{main}
Let \(a,b\in\Z_{>0}\), \(\gcd(a,b)=1\) and \(c=a+b\). For \(n\in\Z_{\ge0}\),
\[
 c\le T_3(12n+90)\rad(abc)^{1+1/(n+1)}.
\]
\end{theorem}
For each integer \(j\ge2\) we construct an integer \(B=B_j\ge2\) satisfying
\begin{equation}\label{goal}
 B_j\le T_2(12j+65),\qquad
 \log c\ge B_j\ \Longrightarrow\
 (1-1/j)\log c<\log\rad(abc).
\end{equation}
\begin{proof}[Deduction of Theorem \ref{main} from \eqref{goal}]
Set \(j=n+2,\ x=12j+65,\ R=\rad(abc)\).
Since \(j/(j-1)=1+1/(n+1)\), \eqref{goal} gives
\[
 \log c\ge B_j\quad\Longrightarrow\quad
 \log c<\frac{j}{j-1}\log R
 \quad\Longrightarrow\quad c<R^{1+1/(n+1)}.
\]
In the other case \(e<4\) and \(T_2(x)\ge2\) give
\[
 c<e^{B_j}<2^{2B_j},\qquad
 2B_j\le2T_2(x)\le T_2(x)^2=T_2(x+1).
\]
Since \(x+1=12n+90\) and \(R,T_3(x+1)\ge1\), in either case
\[
 c\le\max\{R^{1+1/(n+1)},T_3(x+1)\}
 \le T_3(12n+90)R^{1+1/(n+1)}.\qedhere
\]
\end{proof}

\subsection{The classical \texorpdfstring{\(abc\)}{abc} conjecture}\label{secclassicalabc}
The classical conjecture asks for a constant depending only on
\(\varepsilon\). Theorem~\ref{main} gives such a constant explicitly,
and the sharper threshold in Section~\ref{sec5} bounds all exceptions
to the inequality with constant one. Below we
\hyperlink{openaicomparison}{compare the argument of Alpöge, Anonymous
and Claude with the two proofs given by OpenAI}.

Put \(R=\rad(abc)\). Stewart and Tijdeman~\cite[Theorem~1]{ST}
obtained an effective upper bound for \(c\) in terms of \(R\).
Stewart and Yu~\cite[Theorem~1, (5)]{SY} subsequently proved, with an effectively
computable absolute constant \(A\),
\[
 \log c<A R^{1/3}(\log R)^3 .
\]

The exponent \(1+\varepsilon\) in the next corollary cannot be
replaced by \(1\). Indeed, Masser~\cite[Proposition, (3)]{Masser}
constructs coprime triples of nonzero integers with
\(x+y+z=0\), \(S=\rad(|xyz|)\to\infty\) and
\(|xyz|/S^3\to\infty\). Up to a common sign and permutation,
\((x,y,z)=(a,b,-c)\) with \(a,b,c>0\). Thus \(S=R\) and
\[
 c/R\ge (|xyz|/S^3)^{1/3}\longrightarrow\infty .
\]

\begin{corollary}[The \(abc\) conjecture of Masser--Oesterl\'e]\label{classicalabc}
For \(a,b\in\Z_{>0},\ \gcd(a,b)=1,\ c=a+b\) and \(\varepsilon>0\),
\[
 c\le C_\varepsilon\rad(abc)^{1+\varepsilon},
 \qquad
 C_\varepsilon=T_3\bigl(12\lceil1/\varepsilon\rceil+78\bigr)
 =2^{2^{2^{12\lceil1/\varepsilon\rceil+78}}}.
\]
\end{corollary}
\begin{proof}
Put \(m=\lceil1/\varepsilon\rceil,\ n=m-1\) and \(R=\rad(abc)\).
Since \(n\ge0,\ 1/m\le\varepsilon\) and \(R\ge1\), Theorem~\ref{main} gives
\[
 c\le T_3(12n+90)R^{1+1/m}
   \le T_3(12m+78)R^{1+\varepsilon}
   =C_\varepsilon R^{1+\varepsilon}.
 \qedhere
\]
\end{proof}

\paragraph{A finite set containing all exceptions.}
We record a further consequence of the estimates used to prove
\eqref{goal}. With \(m=\lceil1/\varepsilon\rceil,\ n=m-1\) as
above, put \(H_\varepsilon=T_3(12n+88)\). Then
\begin{equation}\label{exceptionheight}
 c\ge H_\varepsilon\quad\Longrightarrow\quad
 c<\rad(abc)^{1+\varepsilon}.
\end{equation}
Indeed \eqref{twiceheight} below gives
\(2B_{n+2}\le T_2(12n+88)\). Hence
\[
 e^{B_{n+2}}<2^{2B_{n+2}}\le H_\varepsilon\le c .
\]
The strict logarithmic implication of \eqref{goal} now yields
\(c<R^{1+1/m}\le R^{1+\varepsilon}\).
Thus the triples with \(c\ge R^{1+\varepsilon}\) occur among
\[
 (a,c-a,c),\qquad 2\le c<H_\varepsilon,\qquad
 1\le a<c,\qquad \gcd(a,c)=1 .
\]
Since \(\gcd(a,c-a)=\gcd(a,c)\), the number of candidates
before imposing coprimality is
\[
 \sum_{c=2}^{H_\varepsilon-1}(c-1)
 =\frac{(H_\varepsilon-1)(H_\varepsilon-2)}2 .
\]

The proof uses classical logic and the axiom of choice.
Compactness, ultrafilters and well-ordering enter the construction
of dimension systems and flags. Nevertheless \(B_j\) and the constant
in Corollary~\ref{classicalabc} are explicit, since neither depends on
a rate of convergence in these constructions.
In particular Section~\ref{common257} chooses the residue prime
inside the finite interval \([J^{10},2J^{10}]\) fixed in
Section~\ref{liftsec11}.

\subsection{Comparison with the proofs of OpenAI.}
\hypertarget{openaicomparison}{}The proof presented here and OpenAI's
direct proof both use vanishing in Witt coordinates and tensor inequalities.
They differ in the choice of the point of evaluation.

\emph{A prescribed triple.}
Suppose \(\log c\ge B_j\) and \(\log R\le(1-1/j)\log c\).
For the point \(z\) attached to this triple in Section~\ref{bothsystems},
Proposition~\ref{prime} with \(M=bc\) gives a single prime \(p\nmid bc\)
such that \(F(z)=0\) for every \(F\in\W_2\).
Proposition~\ref{form} and Section~\ref{sec4} give
\[
 \emb\bigl((Y(X+Y))^{2\kappa+1}\bigr)\in\W_2
 \quad\Longrightarrow\quad
 0=(\bar b\bar c)^{p^m(2\kappa+1)}\ne0
 \quad\text{in }\mathbb F_p ,
\]
with \(m,\kappa\) as in Section~\ref{sec2}. Thus \eqref{goal}
excludes even one such triple.

\emph{A sequence of triples.}
Fix \(0<\eta<1\) and write \(R_i=\rad(a_i b_i c_i)\) for a sequence
of triples as in Theorem~\ref{main}. OpenAI~\cite[Proposition~4.1, \S\S~11.3, 12]{OpenAIabc}
rules out sufficiently long sequences with
\(R_i\le c_i^{1-\eta}\), \(\log c_1\ge H_0\) and
\(\log c_{i+1}\ge\Lambda\log c_i\), for suitable \(H_0,\Lambda>1\).
After retaining \(N\ge2\) triples, the proof forms tensors \(U_i\)
from the first \(i\) triples. For the nondecreasing values
\(h_i\) of the tensor functional, one chooses \(i\) with
\[
 h_i-h_{i-1}\le (h_N-h_1)/(N-1),\qquad 2\le i\le N .
\]
The comparison at this selected triple gives the contradiction.

Let \(E_\eta\) consist of the integers \(k\ge0\) for which some
triple as in Theorem~\ref{main} satisfies
\(2^k\le\log_2 c<2^{k+1}\) and \(R\le c^{1-\eta}\).
For indices \(k'\ge k+L\) the corresponding heights satisfy
\(\log c'/\log c>2^{L-1}\). Choose \(2^{L-1}\ge\Lambda\).
Counting the indices with \(2^k\log 2\ge H_0\) by residue class
modulo \(L\) and adding the smaller indices, OpenAI~\cite[Theorem~D, \S~13.1]{OpenAIabc} obtains
\[
 \#E_\eta\le \exp\!\bigl(\exp(\exp(10^{12}/\eta))\bigr).
\]
This proves finiteness of the exceptional triples, since each
interval is bounded. The count alone does not bound their heights.

\emph{Effective bounds.}
For a prescribed triple OpenAI~\cite[Theorem~A, \S~13.2]{OpenAIabc}
uses the projective line with \(D=[0]+[1]+[\infty]\).
For \(x=[a:c]\) one has
\[
 K_{\mathbb P^1}+D\sim[\infty],\qquad h(x)=\log c,\qquad
 N^{(1)}_D(x)=\sum_{p\mid abc}\log p=\log R .
\]
Indeed \(x\) reduces to \(0,1,\infty\) precisely at the primes
dividing \(a,b,c\), respectively. In the numerical specialization
of the truncated Vojta inequality, congruences at many auxiliary
primes replace averaging over triples~\cite[Appendix~A, Theorem~A.1]{OpenAIvojta}.
For \(u=\lceil1/\varepsilon\rceil\) the two estimates read
\[
 c\le\max\{H,R^{1+\varepsilon}\},\qquad
 H=\begin{cases}
 T_3(12u+76)&\text{by \eqref{exceptionheight} with \(n=u-1\)},\\
 T_6(10^{15}(1+u))&\text{by OpenAI, Theorem~A}.
 \end{cases}
\]
In particular, take \(\eta=\varepsilon/(1+\varepsilon)\).
Then \(R\le c^{1-\eta}\) is equivalent to \(c\ge R^{1+\varepsilon}\).
For \(k\in E_\eta\) choose such a triple in the \(k\)-th interval.
By the strict inequality in \eqref{exceptionheight},
\[
 k\le\log_2\log_2 c<\log_2\log_2 H_\varepsilon=2^{12u+76},
 \qquad \#E_\eta\le 2^{12u+76}.
\]

\paragraph{Structure of the paper.}
Sections~\ref{preliminaries} and~\ref{outlines} introduce the notation
and outline the proof. Part~\ref{partreduction} reduces the theorem
to two assertions about polynomials in Witt coordinates. The first
selects a prime at which an entire space of polynomials vanishes.
Sections~\ref{auxsection} and~\ref{elimsec} prove the second by
constructing a binary form. Part~\ref{partprime} reduces prime selection
to two bounds for the same relative dimension and an arithmetic
inequality for each family.

Parts~\ref{partlocal}, \ref{partgraded} and~\ref{partinterval} develop
the local length estimates, the graded action of the Witt operators
and the arithmetic degree bounds. Section~\ref{status73} gives the
order of the deductions for their common realization.
Part~\ref{parttensor} formulates the required tensor inequalities.
Parts~\ref{partgeometry} and~\ref{partobstruction} reduce the geometric
problem to a finite obstruction and prove it using Laurent polynomials.

Parts~\ref{partranks} and~\ref{partintegral} construct the rational and
integral systems from limits of matrix ranks. Parts~\ref{partflags}
and~\ref{partweights} determine the residue flags and their pairings.
Finally, Part~\ref{partconclusion} combines the two dimension bounds
at a single prime. Section~\ref{common258} completes the proof using
Theorem~\ref{conclude258}.

\paragraph{Acknowledgement.}
OpenAI Codex (GPT-6.3 Astra, Medium-Ultra) and Anthropic Claude
(Opus 5.5, Fable 5.2, Medium-High) assisted with drafting, checking references,
reasoning, and auditing. This exposition is based on the
\href{https://math.mit.edu/~drew/alpoge-anon-claude/source/index.html}{Lean files of Alpöge, Anonymous and Claude}~\cite{Alpoge}.
Sutherland~\cite{Sutherland} reports the verification of the original
Lean proof.

\section{Notation and preliminaries}\label{preliminaries}
The reduction in Section~\ref{sec2} compares ordinary heights with
degrees of polynomials. In Section~\ref{sec3} the degree depends on the
level of a Witt coordinate. We record both conventions here.
Throughout the paper \(a+b=c\) denotes the primitive triple when
discussing the main theorem. Parameters in auxiliary arguments are
local. In the height bound \(T_j(x)\) denotes the tower defined in Section~\ref{sec1},
whereas \(T\) in Section~\ref{route122} is an integer controlling the
size of a finite set. We write \(D\) for a divisor in the comparison
above and for a distance with two arguments in Section~\ref{pair188}.

\paragraph{Arithmetic notation.}
For \(x\in\mathbb Z_{>0}\) and a prime \(p\), put
\(v_p(x)=\max\{e\ge0:p^e\mid x\}\). Then
\[
 \log x=\sum_{p\mid x}v_p(x)\log p,\qquad
 \log\frac{x}{\rad(x)}=\sum_{p\mid x}(v_p(x)-1)\log p .
\]
For the triples of Theorem~\ref{main}, the prime divisors of \(a,b,c\)
form three disjoint sets, since
\(\gcd(a,c)=\gcd(a,b)=\gcd(b,c)=1\). Thus, with \(R=\rad(abc)\),
\[
 \log R=\log\rad(a)+\log\rad(b)+\log\rad(c).
\]
We use \(h(x)=\log\max\{1,|x|\}\) for the height of an integer,
\(t_+=\max\{t,0\}\) and \(\lgd x=\log x/\log 2\).
A bar denotes reduction modulo the prime under consideration.
Parameters in a local calculation retain their meanings only
within that calculation. In particular \(h(x)\) is the arithmetic
height, whereas \(h\) in Section~\ref{rank113} bounds the size
of matrix entries. The interval length \(\ell\) in
Section~\ref{rec50} is distinct from the common scale \(L\)
in Section~\ref{liftsec11}.

\paragraph{Weighted polynomials.}
For variables \(Z=(Z_i)_{i\in I}\) over a field \(K\) and weights
\(w_i\ge0\), write
\[
 Z^\alpha=\prod_i Z_i^{\alpha_i},\qquad
 w(\alpha)=\sum_i w_i\alpha_i,\qquad
 \deg_w P=\max_{c_\alpha\ne0}w(\alpha)
 \quad\left(P=\sum_\alpha c_\alpha Z^\alpha\ne0\right).
\]
Set \(\deg_w0=-\infty\). Products of polynomial spaces denote
the linear spans of products. If \(V_w(u)=\langle Z^\alpha:
w(\alpha)\le u\rangle_K\), then
\[
 V_w(u)V_w(v)\subseteq V_w(u+v)
\]
by additivity of \(w\) on exponents. For a Witt vector
\(\mathbf Z=(Z_0,\ldots,Z_m)\) of length \(d=m+1\) we give \(Z_h\)
weight \(p^{h-m}\). In particular \(Z_0^{p^m}\) and \(Z_m\) both have
weight one. Section~\ref{sec3} proves the compatibility with Witt
addition and multiplication.

\paragraph{Relative dimension.}
For subspaces \(A,B\) of a finite-dimensional vector space put
\[
 r(A,B)=\dim A-\dim(A\cap B)=\dim((A+B)/B).
\]
This quantity is directional, with \(r(A,B)=0\) precisely when
\(A\subseteq B\). The inclusion \(A\cap B\subseteq B\) induces
an injection \((A\cap B)/(A\cap B\cap C)\hookrightarrow B/(B\cap C)\).
Hence
\[
 \begin{aligned}
 r(A,C)&\le \dim A-\dim(A\cap B\cap C)\\
       &=r(A,B)+r(A\cap B,C)\le r(A,B)+r(B,C).
 \end{aligned}
\]
Section~\ref{dualsec} uses this inequality with a modular dimension
on a lattice, where \(\wedge\) and \(\vee\) denote meet and join.

\section{Outlines of the proofs}\label{outlines}
The proof of Theorem~\ref{main} rests on two properties of the
filtration \(0\subseteq\W_1\subseteq\W_2\) in Section~\ref{wittspaces}.
Proposition~\ref{prime} forces every element of \(\W_2\) to vanish at
a specified point. Proposition~\ref{form} supplies a binary
form from which Section~\ref{sec4} constructs an element with nonzero
value there.

\paragraph{From the radical to a binary form.}
Fix \(j\ge2\), interchange \(a,b\) so that \(a\le b\), and suppose
\[
 H=\log c\ge B_j,\qquad \log R\le(1-1/j)H.
\]
The identity in Section~\ref{preliminaries} gives
\[
 \sum_{p\mid abc}\bigl(v_p(abc)-1\bigr)\log p
 =\log a+\log b+H-\log R\ge\log a+\log b+H/j.
\]
In Part~\ref{partreduction}, Lemma~\ref{factor} groups these prime
powers into finitely many classes. Lemma~\ref{rows} converts the
result and \(b\ge c/2\) into the two inequalities used to define
\(\W_1\) and \(\W_2\) in \eqref{null}. Sections~\ref{auxsection}
and~\ref{elimsec} construct an auxiliary polynomial and eliminate
the higher Witt coordinates to obtain the binary form.

Take \(M=bc\) in Proposition~\ref{prime}. For the resulting prime
\(p>k\), the binary form argument gives
\[
 \emb\bigl((Y(X+Y))^{2\kappa+1}\bigr)\in\W_2,\qquad
 0=(\bar b\bar c)^{p^m(2\kappa+1)}\ne0,
\]
where the equality follows from vanishing and the inequality from
\(p\nmid bc\). This proves the implication in \eqref{goal}.
Lemma~\ref{local:height} in Section~\ref{sec5} gives the numerical bound on \(B_j\).

\paragraph{Prime selection.}
Part~\ref{partprime} reduces Proposition~\ref{prime} to the rational
coordinate assertion, Proposition~\ref{rat}. For each lift \(z\) in
Proposition~\ref{length}, the upper bound of Section~\ref{sub10part2}
is \(\ell_z(S_i,K_i)<1\) for both \(i=1,2\). A nonzero evaluation
would give
\[
 F=G_1+G_2,\quad F(z)\ne0
 \ \Longrightarrow\ G_i(z)\ne0\ \text{for some }i
 \ \Longrightarrow\ \ell_z(S_i,K_i)\ge1.
\]
The last implication uses the product estimate in
Section~\ref{sub10part3}. Both comparisons must use the same prime
and the same lift.

\paragraph{Construction of the length.}
Part~\ref{partlocal} relates the arithmetic inequality to local
lengths and the choice of a residue prime. The exact sequence in
Lemma~\ref{res:sequence11} gives the mean formula of Lemma~\ref{res:mean11}.
Proposition~\ref{res:interplip11} controls the change in the output when
the input filtrations vary.

Part~\ref{partgraded}
realizes the polynomial comparisons on graded spaces using the
factorization of Proposition~\ref{res:ahrep11}. In Part~\ref{partinterval},
Proposition~\ref{res:deginj11} constructs the arithmetic degree from
the column estimate. Proposition~\ref{res:comm66} identifies the graded
interpolant in the equality case. Section~\ref{status73} gives the order
of these deductions.

The construction of the arithmetic model starts with the column
estimate and its tensor formulation in Part~\ref{parttensor}.
Parts~\ref{partgeometry} and~\ref{partobstruction} establish the
finite obstruction \eqref{ob101} in Theorem~\ref{res:ob101}.
If the obstruction failed, the two replacements in
Proposition~\ref{res:loop115} would give a low-rank approximation to
\(\tfrac12 I_N\) modulo integral matrices. Proposition~\ref{res:end113}
combines the two errors, and Proposition~\ref{res:pack113} gives
the contradictory lower bound for the rank.
In Parts~\ref{partranks} and~\ref{partintegral}, the product formula
of Proposition~\ref{res:ind166eq} and the two-column identity of
Proposition~\ref{res:allpair188} enter the construction of the
rational and integral systems of Lemma~\ref{family194}.

\paragraph{Return to the original point.}
Parts~\ref{partflags} and~\ref{partweights} determine the residue
flags and their pairings. Proposition~\ref{res:weights204} gives
the interpolation formula for unequal weights in the equality case.
Proposition~\ref{res:three240eq}
recovers a projective family from three of its flags, and
Proposition~\ref{res:energy246} computes the squared norm of the
interpolant. In Part~\ref{partconclusion},
Lemmas~\ref{exact256} and~\ref{single256} give the residue laws and
the representatives needed for the simultaneous choice of primes.
Theorem~\ref{conclude258} then supplies the length used above.

\part{Arithmetic reduction and the binary form}\label{partreduction}

\section{Arithmetic reduction and the explicit threshold}\label{topic4}
The two divisibility estimates needed in Section~\ref{sec3} have different
sources. The first measures repeated prime factors of \(abc\), while the
second uses \(b\ge c/2\). We choose the parameters so that both estimates
hold above the threshold in Section~\ref{sec1}.

\subsection{Choice of parameters}\label{sec2}
We choose the parameters for the two families of polynomials in
Section~\ref{sec3}. The margin in each family must survive the change of
coordinates in Section~\ref{prsec}.

Fix \(j\in\mathbb Z_{\ge2}\) and retain \(R=\rad(abc)\). Put
\begin{align*}
 q&=\lfloor j/11\rfloor,& L&=4j-q-2,& m&=2^L,& d&=m+1,\\
 r&=600j,& t&=40d^2,& D&=10t(2L+5),& N&=2D+77t.
\end{align*}
Define
\[
 \kappa=(2d+2)N(2m)!(N+1)^{2m},\qquad
 k=(r+2)^3(N+1)+4\kappa+2 .
\]
We have \(L\ge6,\ d\ge65,\ t\ge1000,\ k\ge\max(3r+5,d,r^2+1,4\kappa+2)\).

\begin{lemma}[Separation of the degree bounds]\label{res:budget}
For the parameters above,
\begin{equation}\label{budget}
 N-2D+12d^2+1\le D/j-6D/r .
\end{equation}
\end{lemma}
\begin{proof}
Indeed \(2L+5\ge86j/11+1\), whence
\[
 D/j-6D/r=396d^2(2L+5)/j
 \ge3096d^2>3092d^2+1=N-2D+12d^2+1.
\]
\end{proof}

\subsection{Factorization into coprime components}\label{coprimefactors}
The following factorization retains the contribution of repeated
prime divisors in Section~\ref{preliminaries} while bounding the exponents
by the integer \(r\) of Section~\ref{sec2}.

\begin{lemma}\label{factor}
For each \(x\in\Z_{>0}\) there exist \(w,u_1,\ldots,u_r\in\Z_{>0}\)
with \(\gcd(u_i,u_j)=1\) for \(i\ne j\) and
\[
 x=w\prod_{e=1}^r u_e^e,\qquad
 \sum_{e=1}^r(e-1)\log u_e\ge (1-2/r)\log x-\log\rad(x).
\]
\end{lemma}
\begin{proof}
For \(p\mid x\) set
\[
 v=v_p(x),\qquad s_p=\lceil v/r\rceil,\qquad
 e_p=\lfloor v/s_p\rfloor,\qquad h_p=v-e_ps_p.
\]
Then \(1\le s_p\le v,\ 1\le e_p\le r,\ 0\le h_p<s_p\). Thus
\[
 u_i=\prod_{\substack{p\mid x\\ e_p=i}}p^{s_p},
 \qquad w=\prod_{p\mid x}p^{h_p},
 \qquad x=w\prod_{i=1}^r u_i^i .
\]
The prime supports of the \(u_i\) are disjoint. For each \(p\mid x\),
\(s_p\le v/r+1\), so
\[
 (e_p-1)s_p=v-h_p-s_p\ge v-2s_p+1\ge (1-2/r)v-1 .
\]
Consequently, including the empty sum for \(x=1\),
\[
 \sum_i(i-1)\log u_i=\sum_{p\mid x}(e_p-1)s_p\log p
 \ge(1-2/r)\log x-\log\rad(x).\qedhere
\]
\end{proof}

\subsection{The two systems of inequalities}\label{bothsystems}
We apply Lemma~\ref{factor} of Section~\ref{coprimefactors} to each
of the three integers. The resulting factors give the first family of
polynomials. The second uses \(b\) and \(c\) themselves.

Suppose now that \(\log c\ge B_j\ge2\) and
\begin{equation}\label{bad}
 \log R\le(1-1/j)\log c .
\end{equation}
Interchange \(a,b\) if necessary so that \(a\le b\). Write \(H=\log c\),
\(J=4H\), and apply Lemma \ref{factor} to \(x_0=a,x_1=b,x_2=c\).
Use \(3r+5\) variables
\[
 X,Y,W_v,U_{ve}\quad(0\le v\le2,\ 1\le e\le r)
\]
and let \(z\) be their values \(a,b,w_v,u_{ve}\).
Put \((l_0,l_1,l_2)=(X,Y,X+Y)\). Then
\[
 \rho_v=l_v-W_v\prod_{e=1}^r U_{ve}^e,\qquad
 \rho_v(z)=0,\qquad \tau_i=\log z_i/J\in[0,1/4].
\]
The last assertion follows because each factor divides its corresponding
\(x_v\). Also \(\deg\rho_v=1+r(r+1)/2\le k\), and every nonzero
coefficient is \(\pm1\).

Use the following two families of polynomials \(u_{sf}\), exponents \(g_{sf}\)
and bounds \(\gamma_s\), padding unused positions by \((1,0)\) to give
\(3r+2\) entries per family. Here \(x_+=\max(x,0)\).
\[
\begin{array}{c|c|c|c}
 s&u_{sf}&g_{sf}&\gamma_s\\ \hline
 0&U_{ve}&((e-1)D-4d^2e)_+&D(\tau_X+\tau_Y)+(N-2D)/4\\
 1&Y,\ X+Y&3\kappa+2&(2\kappa+1)/2
\end{array}
\]
\begin{lemma}\label{rows}
For \(s=0,1\) and \(f\ne f'\),
\[
 1\le u_{sf}(z)\le c,\quad
 \gcd(u_{sf}(z),u_{sf'}(z))=1,\quad 0\le g_{sf}\le k .
\]
Moreover
\[
 0\le\gamma_s\le \frac1J\sum_f g_{sf}\log u_{sf}(z)-\frac1k .
\]
\end{lemma}
\begin{proof}
Since \(\gcd(a,b)=\gcd(a,c)=\gcd(b,c)=1\) and \(u_{ve}\mid x_v\),
Lemma~\ref{factor} gives pairwise coprimality. Also
\(0\le g_{sf}\le\max\{rD,3\kappa+2\}\le k\).
Write \(S=\log a+\log b+H\le3H\).
Since \(\sum_{v,e}e\log u_{ve}\le S\) and the three radicals multiply,
\begin{align*}
 \sum_{v,e}g_{0,ve}\log u_{ve}
 &\ge D((1-2/r)S-\log R)-4d^2 S\\
 &\ge D(\log a+\log b)+(D/j-6D/r-12d^2)H\\
 &\ge J\gamma_0+H
\end{align*}
by \eqref{bad} and \eqref{budget} of Lemma~\ref{res:budget}. For the other family,
\(c\ge4\) and \(b\ge c/2\ge\sqrt c\), whence
\[
 (3\kappa+2)(\log b+H)/J-\gamma_1
 \ge 3(3\kappa+2)/8-(2\kappa+1)/2=(\kappa+2)/8 .
\]
Both margins are at least \(1/4\ge1/k\).
\end{proof}

\subsection{The explicit threshold}\label{sec5}
We compare successive powers of two to bound \(B_j\) in
\eqref{goal} of Section~\ref{sec1}.

We compute the bound required in Proposition~\ref{prime} below.
All logarithms in this subsection are to base two unless otherwise indicated.

\begin{lemma}[Size of the auxiliary degree]\label{res:small}
For \(j\ge2\),
\begin{equation}\label{small}
 k\le 2^{48jd}.
\end{equation}
\end{lemma}
\begin{proof}
Indeed \(t\le2^{2L+8},\ 2L+5\le2^{L+3},\ 20(2L+5)+77\le2^{L+8}\), so \(N\le2^{3L+16}\).
Using \((2m)!\le(2m)^{2m}\), we find
\begin{align*}
 \lgd\kappa&\le L+3+3L+16+2m(L+1+3L+17)
 \le E_0:=(4L+19)(2m+1),\\
 \lgd((r+2)^3(N+1))&\le3(L+10)+3L+17=6L+47\le E_0.
\end{align*}
Here \(j\le L\le2^L\), \(m\ge64\). Hence \(k\le2^{E_0+3}\).
Since \(4L+19\le6(L+2)\le24j\),
\[
 E_0+3\le24j(2m+1)+3\le48j(m+1)=48jd,
\]
which proves \eqref{small}.
\end{proof}

Define the positive integers
\begin{align*}
 A&=10(3r+5),& C&=7A,& X_*&=2000k^8+2,& E&=X_*^{20},\\
 P&=X_*^{22Cd+40},&
 b_*&=Cd,&
 u&=2\left\lfloor\sqrt{\lfloor\lgd(6b_*)\rfloor+1}\right\rfloor+3 .
\end{align*}
The remaining substitutions, in order, are
\begin{align*}
 \Delta&=4\cdot 2^{C(\lfloor\lgd d\rfloor+2)d^2u^2}
       (128d^3u^2(Cd)^4E^4)^{Cd},\\
 M_*&=(P+1)\Delta^2,\qquad
 \lambda=530(84d+94+\max(d,2000)),\\
 F&=\left((100M_*^3)^{200}3^{100d^2}\right)^\lambda,\\
 B_j&=\left(10^4 k^8\big((F+1)P+1\big)\right)^2+2 .
\end{align*}
In particular \(B_j\ge2\).

\begin{lemma}\label{local:height}
For every integer \(j\ge2\), \(B_j\le T_2(12j+65)\).
\end{lemma}
\begin{proof}
Write \(z=jd\ge130,\ U=z^2,\ V=(j+300)U\).
The bounds
\[
 d<2^{4j-1},\quad A\le18030j,\quad C\le126210j<2^{17}j
 \quad\Longrightarrow\quad \lgd(Cd)\le16+5j
\]
give
\[
 u^2\le8(\lfloor\lgd(6Cd)\rfloor+1)+18\le40j+178,
\]
using \((2x+3)^2\le8x^2+18\).
By \eqref{small} of Lemma~\ref{res:small}, \(X_*\le2^{11+384z}\), whence
\[
 \lgd E\le7700z,\qquad
 \lgd P\le385z(22\cdot126210z+40)\le1068999085U .
\]
The logarithm of the parenthesized base in \(\Delta\) is at most
\[
 7+12j+(40j+178)+4(16+5j)+30800z\le30804z
\]
since \(d\ge65,\ j\ge2\). Using \(\lfloor\lgd d\rfloor+2\le4j\)
now gives
\begin{align*}
 d^2\le\lgd\Delta
 &\le 2+2^{17}(160j+712)U+2^{17}\cdot30804U\\
 &\le 2^{17}(160j+31517)U,\\
 \lgd M_*&\le 1+1068999085U+2^{18}(160j+31517)U
 \le 41943040 V .
\end{align*}
For the last inequality the coefficient of \(jU\) is exactly
\(41943040\) and the constant coefficient is bounded by \(300\)
times this number.

Since \(d^2\ge1400\), we have \(100^{200}\le M_*\) and
\(3^{100d^2}\le M_*^{200}\). Also
\[
 801\lambda\le801\cdot530(85+2094/65)d\le2^{26}d=:K_* .
\]
It follows that \(\lgd F\le K_*\lgd M_*\).
Using \((F+1)P+1\le4FP\) and \(y^2+2\le4y^2\) for \(y\ge1\),
\begin{align*}
 \lgd B_j&\le2+2(14+384z+2+41943040VK_*+1068999085U)\\
 &\le2^{28}VK_*=2^{54}j^2(j+300)d^3 .
\end{align*}
Indeed \(z\le U\le V/300\) and \(K_*\ge1\).
Finally \(j^2(j+300)\le2^{15+3q}\). To see this, bound \(j\)
by \(11q+10\). At \(q=0\) the resulting product is \(31000<2^{15}\),
and each increment multiplies it by at most
\((21/10)^2(321/310)<8\).
Since \(d^3\le(65/64)^3 2^{3L}<2^{1+3L}\), the integer
\(I=2^{54}j^2(j+300)d^3\) satisfies
\[
 \lgd B_j\le I<2^{54+15+3q+1+3L}=2^{12j+64}.
\]
In particular \(I+1\le2^{12j+64}\), whence
\begin{equation}\label{twiceheight}
 2B_j\le2^{I+1}\le T_2(12j+64).
\end{equation}
This proves the numerical part of \eqref{goal} and the stronger
estimate used in \eqref{exceptionheight}.
\end{proof}

\section{Polynomials in Witt coordinates}\label{sec3}
The argument in Section~\ref{sec4} needs two assertions over the same
residue field, one concerning evaluation and the other concerning a binary
form.

\subsection{Witt operations and weighted degrees}\label{wittoperations}
To justify the weights of Section~\ref{preliminaries}, we first
derive the integral coordinate formulas and then reduce modulo \(p\).

Fix a prime \(p\) and \(K=\overline{\F}_p\).
For each variable \(Z\) introduce \(Z_0,\ldots,Z_m\), the coordinates
of a length \(d\) vector \(\mathbf Z\) in the \(p\)-typical Witt ring.
Use the ordinary polynomial ring over \(K\) in all these coordinates.
We use Witt's construction~\cite{Witt} in the conventions
of Hesselholt~\cite{Hesselholt}. The operations are given by
the integral universal polynomials obtained
by requiring the ghost components
\[
 w_i(\mathbf Z)=\sum_{h=0}^i p^h Z_h^{p^{i-h}}
\]
to preserve addition and multiplication, then reducing coefficients
modulo \(p\).

We recall the integrality argument using Dwork's
lemma~\cite[Lemma~1]{Hesselholt} for the truncation set
\(\{1,p,\ldots,p^m\}\). In the polynomial ring \(D\) over
\(\Z\) in the input coordinates let \(\phi\) fix the coefficients
and take every variable to its \(p\)-th power. Then
\(\phi(f)\equiv f^p\bmod pD\). If \(a-b\in p^sD\), \(s\ge1\),
the binomial expansion gives \(a^p-b^p\in p^{s+1}D\).
A sequence \(g_0,\ldots,g_m\) in \(D\) is the ghost sequence of
a vector over \(D\) precisely when
\[
 g_i\equiv\phi(g_{i-1})\pmod {p^iD}\qquad(1\le i\le m).
\]
Indeed, with \(x_0=g_0\) and \(x_h\) already constructed for \(h<i\),
\[
 \phi(g_{i-1})=\sum_{h<i}p^h\phi(x_h)^{p^{i-1-h}}
 \equiv\sum_{h<i}p^h x_h^{p^{i-h}}\pmod {p^iD}.
\]
The difference of \(g_i\) and the last sum must equal \(p^ix_i\),
which proves both directions and uniqueness. The congruences hold
for input ghosts and are preserved by sums, negatives and products.
The ring identities follow by injectivity of ghosts over \(D\)
and specialization of polynomial identities to any coefficient ring.
In particular, for \([t]=(t,0,\ldots,0)\), multiplication by \([t]\)
sends \(x_h\) to \(t^{p^h}x_h\), as is seen on ghosts.

Let \(V\) insert a zero at the beginning and drop the final
coordinate, and let \(F\) raise the coordinates to the \(p\)-th
power. We will use
\[
 \mathbf X=\sum_{h=0}^m V^h[X_h],\qquad
 p\mathbf X=VF\mathbf X\quad\text{in characteristic }p .
\]
For the second identity see Hesselholt~\cite[Lemma~12]{Hesselholt},
where \(F\) lowers the length by one before \(V\) restores it.
Here this truncation is included in our definition of \(V\).
The first identity holds integrally, since the \(i\)-th ghost
of the \(h\)-th term is zero for \(i<h\) and otherwise is
\(p^h X_h^{p^{i-h}}\). For the second, form
\(A=p\mathbf X,\ B=V(X_0^p,\ldots,X_m^p)\) over \(D\).
For every \(0\le i\le m\),
\[
 w_i(A)-w_i(B)=p^{i+1}X_i .
\]
Assume \(A_h-B_h\in pD\) for \(h<i\). The binomial congruence
above gives
\(p^h(A_h^{p^{i-h}}-B_h^{p^{i-h}})\in p^{i+1}D\).
Subtracting these terms gives \(p^i(A_i-B_i)\in p^{i+1}D\),
also for \(i=0\). Induction and reduction prove the claim.
Since \(V,F\) commute, \(p^j\mathbf X=V^j F^j\mathbf X\)
after reduction. In particular \(p^d\mathbf X=0\), and
\(p^{d-1}[1]=V^{d-1}[1]\ne0\). Thus integer points in length
\(d\) depend precisely on the residue modulo \(p^d\).

Let \(I_h\) be the kernel of projection to the first \(h\)
coordinates, with \(I_h=0\) for \(h\ge d\). For \(i\le j\) we have
\[
 V^i[x]\,V^j[y]=p^i V^j[x^{p^{j-i}}y].
\]
Indeed the ghosts below \(j\) vanish on both sides and the ghost
of index \(l\ge j\) on each side is
\(p^{i+j}x^{p^{l-i}}y^{p^{l-j}}\). Specialize this integral
identity to characteristic \(p\). Since \(pI_j\subset I_{j+1}\)
by \(p=VF\) as operators, the right side belongs to \(I_{i+j}\).
Expanding both factors into Teichm\"uller terms now gives
\(I_h I_l\subset I_{h+l}\) and in particular \(I_1^d=0\),
also over polynomial rings.

Assign \(Z_h\) weight \(p^{h-m}\).
Indeed, before reduction, solving successively for the coordinate of
index \(i\) in a sum gives weight \(p^{i-m}\): the lower coordinates
raised to \(p^{i-h}\) have this weight. For a product the same induction
gives weight \(p^{i-m}\) in each factor separately.

Negation preserves
the bound by the same recursion. Consequently substitution of Witt
polynomials of ordinary degree at most \(b\) multiplies the weight
bound by at most \(b\). Integer constants have weight zero.

\subsection{Polynomial spaces and vanishing conditions}\label{wittspaces}
We impose the inequalities of Section~\ref{bothsystems} successively.
The two families give a filtration \(0=\W_0\subseteq\W_1\subseteq\W_2\).

Let \(\V_\omega(u)\) be the span of monomials with
\(\sum_{Z,h}\omega_Z p^{h-m}\alpha_{Zh}\le u\), where \(\alpha\)
is the exponent vector. Write \(\V(u)=\V_{\mathbf1}(u)\) and
\(|\alpha|_p=\sum_{Z,h}p^{h-m}\alpha_{Zh}\).
Products of spaces mean spans of pairwise products. In particular
\(\V(u)\V(v)\subseteq\V(u+v)\).
Distinguish the two operations
\[
 \mathbf r_v=\rho_v(\mathbf X,\mathbf Y,\ldots)
 \quad\text{in the Witt ring},\qquad
 \emb(f)=\bar f((Z_0^{p^m})_Z)
 \quad\text{in the coordinate ring}.
\]
Here the bar reduces integral coefficients, or leaves coefficients in
\(K\) unchanged. Let \(\R\) be the image under substitution of the
three \(\mathbf r_v\) of the span of monomials in three Witt vectors
of weights in \([1,k]\). Put
\begin{align}
 \W_0&=0,\notag\\
 \W_{s+1}&=\W_s+
 \left(\V(k)\cap\V_\tau(\gamma_s)\cap
 \bigcap_f\left[
 (K\emb(u_{sf})^{g_{sf}}+\R+\W_s)\V(k)\right]\right).
 \label{null}
\end{align}
The lower bound \(1\) in the definition of \(\R\) matters:
individual coordinates can have positive weight less than one.

\subsection{The prime selection proposition}\label{primestatement}
The prime must give simultaneous vanishing on the entire space
\(\W_2\) of Section~\ref{wittspaces}. In Section~\ref{sec4} we shall
exclude the prime divisors of \(bc\) by taking \(M=bc\).

\begin{inputclaim}[Prime selection, specialized version]\label{prime}
Fix the parameters of Section~\ref{topic4}. Let \(J\ge B_j\) and let
\(z\) be an integral point with
\[
 \rho_v(z)=0\quad(0\le v\le2),\qquad
 h(z_i)\le\tau_iJ,\qquad 0\le\tau_i\le1/4,
 \qquad h(x)=\log\max\{1,|x|\}.
\]
For every \(P\in\{\rho_v\}_v\cup\{u_{sf}\}_{s,f}\) assume
\[
 \deg P\le k,\qquad B_jh([Z^\alpha]P)\le J\quad(\alpha\ge0).
\]
Assume the conclusions of Lemma~\ref{rows} with \(c\) replaced by
\(e^{J/4}\). For every \(M\in\Z\setminus\{0\}\) with \(h(M)\le kJ\)
there is a prime \(p\) such that
\[
 p>k,\qquad p\nmid M,\qquad F(z)=0\quad(F\in\W_2),
\]
where evaluation uses the images of the \(z_i\) in \(W_d(K)\).
\end{inputclaim}

\subsection{The binary form proposition}\label{formstatement}
The second assertion concerns the subspace of polynomials in two
vectors. Its proof occupies Section~\ref{auxsection} and the elimination
argument of Section~\ref{elimsec}.

For the binary form assertion we use only \(\mathbf X,\mathbf Y\).
Define \(\partial_I P\) by the finite polynomial expansion
\[
 P(\mathbf Z+\mathbf T)=\sum_I(\partial_I P)(\mathbf Z)T^I
\]
using Witt addition and ordinary coordinate monomials on the right.
For three independent Witt vectors \(\mathbf A,\mathbf U,\mathbf V\)
write \(C=\mathbf U^e\mathbf V\) and
\[
 \sigma_{0e}=(C,\mathbf A),\quad
 \sigma_{1e}=(\mathbf A,C),\quad
 \sigma_{2e}=(C-\mathbf A,\mathbf A).
\]
Let \(\A\) consist of polynomials \(P\) of weight at most \(N\)
and separate weights at most \(N-D\) in each vector, satisfying the
following condition for \(v\in\{0,1,2\}\), \(1\le e\le r\)
and every increment multi-index \(I\). In every monomial of
\((\partial_I P)(\sigma_{ve})\) the exponent \(b_0\) of \(U_0\) satisfies
\begin{equation}\label{ord}
 b_0/p^m\ge(e-1)D-(e+m+1)(4m+3+|I|_p).
\end{equation}

\begin{inputclaim}[Binary form]\label{form}
If \(p>\max\{r,\kappa\}\), there is a homogeneous form \(h\) with
\[
 0\ne h\in K[X,Y],\quad \delta=\deg h\le\kappa,\quad
 \emb(h)\in\A\V(\delta)
\]
in the two-vector ring.
\end{inputclaim}

\section{Construction of the auxiliary polynomial}\label{auxsection}
The proof of Proposition~\ref{form} has two steps. Here we construct a
nonzero polynomial satisfying the three order conditions in
Section~\ref{formstatement}. Section~\ref{elimsec} then extracts the
binary form by eliminating the higher Witt coordinates.

\subsection{Dimension estimates}\label{auxbounds}
The counting argument in Section~\ref{sub6part1} uses two gradings.
The first records the weight in Section~\ref{wittoperations}, and the
second weights each contribution by its coordinate level.

Fix
\(p>\max(r,\kappa)\), put \(b=p^m\), and use integer weights \(p^h\)
at level \(h\), thus multiplying the earlier weights by \(b\).
The second grading used for counting assigns auxiliary degree \(hp^h\) at level
\(h\). Set
\[
 i=5t,\quad T=20t/\log 2,\quad
 E_m=m e^{-D/T}\left(-T\log(1-e^{-i/T})+T/i\right),
 \qquad H_m=\sum_{h=1}^m1/h .
\]
\begin{lemma}\label{numerical}
For \(L\in\Z_{\ge0},\ t\in\mathbb R,\ t\ge50\), put
\(m=2^L,\ D=10t(2L+5),\ N=2D+77t\). Then
\[
 3(D+i+E_m)\le N+TH_m-2 .
\]
\end{lemma}
\begin{proof}
Put \(l=\log 2,\ y=2^{-1/4}=e^{-i/T}\). Since
\(0.841^4>1/2\) and \(0.159^3>2^{-8}\),
\[
 me^{-D/T}=y^{10}=y^2/4\le0.17683,\qquad
 1-y\ge0.159,\qquad -\log(1-y)\le8l/3 .
\]
Integrating \(2/(1-t^2)\) from \(0\) to \(1/3\) gives
\(l=\lim_{m\to\infty}S_m\), where \(S_m=2\sum_{a=0}^m 3^{-2a-1}/(2a+1)\).
The geometric tail bound gives
\[
 0.693147<S_6<l\le S_6+\frac{2\cdot3^{-15}}{15(1-1/9)}<0.693148 .
\]
Direct summation gives \(10000\sum_{a=1}^{63}63!/a>47282\cdot63!\),
so \(H_{63}>4.7282\).
For \(m\ge64\), \(H_m-H_{63}\ge\int_{64}^{m+1}dx/x\).
For \(1\le m\le63\), \(H_{63}-H_m\le\int_m^{63}dx/x\).
Thus in both cases
\[
 H_m-\log m\ge H_{63}-\log64>4.7282-6l>0.5693 .
\]
Since \(T/i=4/l<5.78\), we get
\begin{align*}
 TH_m&\ge20tL+(20\cdot0.5693/l)t\ge20tL+16.42t,\\
 3E_m&\le3(0.17683)(160t/3+5.78)=28.2928t+3.0662322 .
\end{align*}
Subtracting and using \(3(D+i)-N=20tL-12t\) gives
\[
 N+TH_m-2-3(D+i+E_m)\ge0.1272t-5.0662322>0
 \qquad(t\ge50).
\]
\end{proof}

\subsection{Construction of the polynomial}\label{sub6part1}
For the auxiliary form of Section~\ref{sec3}, it suffices to count
independent conditions at each auxiliary degree.

For \(\alpha\in\mathbb N^m\) write
\(s(\alpha)=\sum_{h=1}^m p^h\alpha_h\),
\(c(\alpha)=\sum_{h=1}^m hp^h\alpha_h\).
Give \(\alpha\) probability proportional to \(e^{-c(\alpha)/(Tb)}\).
The normalizing sum is \(\prod_{h=1}^m(1-e^{-hp^h/(Tb)})^{-1}\).
For \(S=s(\alpha)\),
\begin{equation}\label{distribution}
 \mu:=\mathbb E S\ge b(TH_m-2),\qquad
 \Pr(S>x)\le m e^{-x/(Tb)}\quad(x\ge0).
\end{equation}
Here is the discrete computation.
Put \(q=e^{-1/(Tb)}\) locally. The coordinates are independent,
with \(\Pr(\alpha_h=k)=(1-q^{hp^h})q^{khp^h}\) for \(k\ge0\).
For \(u>0\), \(1-e^{-u}\le u\), so
\[
 \frac1{e^u-1}=\frac1{1-e^{-u}}-1\ge\frac1u-1 .
\]
Using \(\mathbb E\alpha_h=\sum_{k\ge1}\Pr(\alpha_h\ge k)\)
and \(p\ge2\), we obtain
\[
 \mu=\sum_{h=1}^m\frac{p^h}{e^{hp^h/(Tb)}-1}
 \ge TbH_m-\sum_{h=1}^m p^h
 =TbH_m-\frac{p(b-1)}{p-1}>b(TH_m-2).
\]

For the second assertion condition on all coordinates except
the first and put \(K=\sum_{h=2}^m p^h\alpha_h\).
The least allowable value of \(\alpha_1\) for \(S>x\) is
\(a_*=\max(0,1+\lfloor(x-K)/p\rfloor)\). Hence the
conditional probability is \(q^{pa_*}\). Put
\(g=\lfloor x\rfloor\). Integrality gives
\(pa_*+K\ge g+1\), also when \(K>x\) and \(a_*=0\).
Averaging gives the slightly sharper estimate
\begin{align*}
 \Pr(S>x)
 &\le q^{g+1}\mathbb E q^{-K}
 =q^{g+1}\prod_{h=2}^m
      \frac{1-q^{hp^h}}{1-q^{(h-1)p^h}}\\
 &\le q^{g+1}\prod_{h=2}^m\frac h{h-1}
 =m q^{g+1}\le m q^x .
\end{align*}
Indeed each geometric series has ratio \(q^{(h-1)p^h}<1\).
For \(z=q^{p^h}\), the average of \(1,z,\ldots,z^{h-1}\)
is at most that of the first \(h-1\) terms. Multiplication
by \(1-z\) gives the factor bound. Both products are one
when \(m=1\). In fact if \(p^h\) in the definitions of
\(s,c\) is replaced by any positive integer \(d_h\), this
proof with \(z=q^{d_h}\) gives
\[
 \mathbb E S\ge TbH_m-\sum_{h=1}^m d_h,\qquad
 \Pr(S>x)\le m q^{\lfloor x\rfloor+1}.
\]
Only the estimate for \(\sum_h d_h\) in the first bound
uses the geometric progression.

Use three invertible Witt-linear changes of variables
\[
 (B,A),\quad(A,B),\quad(B-A,A).
\]
For each change let \(Q(B,A)\) denote the transform of the unknown
polynomial \(P\), homogeneous of integer weight \(Nb\).
Require the following two sets of coefficients to vanish.
\begin{enumerate}
\item In \(Q\), discard all monomials of \(B\)-weight less than
\(a=(D+i)b\).
\item In the part of \(Q\) of \(B\)-weight \(a+x\), \(x\ge0\), put
\[
 B=[z](1,V_1,\ldots,V_m)^e,\qquad [z]=(z,0,\ldots,0)
\]
for each \(e\ge2\). Discard every coefficient of
\(z^{a+x}V^\alpha A_0^u\prod_{h>0}A_h^{\beta_h}\)
with \(s(\alpha)>Db+e(ib+x)\).
\end{enumerate}
Here and below discarding means imposing a zero coefficient equation.
The displayed power of \(z\) follows from Teichmüller scaling.
In the second family \(u=Nb-a-x-s(\beta)\) is determined.
Both transformations preserve the upper bound on auxiliary degree: coordinate
\(h\) of a sum uses indices at most \(h\) and weight \(p^h\).

For the unit power, the first coordinate is fixed at one. In characteristic
\(p\) a product of two such units has coordinate \(h\) of auxiliary degree at most
\(hp^h\). To see this, write the vectors as sums of shifted
Teichmüller vectors \(V^a[x_a]\), where \(V\) denotes Verschiebung.

The product of terms at levels \(a,b'\) is
\(V^{a+b'}[x_a^{p^{b'}}y_{b'}^{p^a}]\) over a characteristic \(p\)
ring, with terms beyond the truncation omitted. Indeed for \(a\le b'\)
the ghost identities give \(p^a V^{b'}[x_a^{p^{b'-a}}y_{b'}]\);
use \(p=V\mathrm{Frob}\) as operators in characteristic \(p\).
Its auxiliary degree is at most \((a+b')p^{a+b'}\).

Addition preserves the bound,
so induction proves the assertion for every power. For \(e=1\)
the second condition is automatic since \(s(\alpha)\le a+x\).

Here is the precise indexing of the equations. For the first family write \(v\) for the exponent of
\(B_0\), and \(\alpha,\beta\) for the positive-level exponents
of \(B,A\). Then
\[
 v+s(\alpha)<a,\qquad u=Nb-v-s(\alpha)-s(\beta).
\]
In both families the coefficient is understood to be zero if
\(u<0\). In the second family, writing \(n=a+x\), the allowed
exponents satisfy
\[
 (e-1)Db+n+s(\alpha)\le(e+1)n
 \quad\Longleftrightarrow\quad s(\alpha)\le Db+e(ib+x).
\]
This is the support condition for the unit substitution.
In particular the strict reverse inequality indexes the equations.
For either family the auxiliary degree is \(C=c(\alpha)+c(\beta)\).
Every input monomial has auxiliary degree at most \(mNb\), so any equation
of larger auxiliary degree vanishes identically. At auxiliary degree \(C\le mNb\), the
positive-level exponents are bounded, and in the second family
\[
 eib\le e(ib+x)<s(\alpha)\le c(\alpha)\le mNb,
 \qquad 0\le x\le Nb-a
\]
for any nontrivial equation. In the first family \(v<a\).
Thus the system has only finitely many potentially nonzero equations,
even when all powers \(e\ge2\) are used.

Weight each unknown and equation by the exponential of minus its auxiliary degree
divided by \(Tb\). Divide all counts by the square of the normalizing
sum. For independent copies \(S,S'\), the unknown count becomes
\[
 \mathbb E(Nb-S-S'+1)_+\ge Nb-2\mu+1,
\]
by distributing the remaining weight between the two zeroth coordinates.
For each change the first count is at most
\(\mathbb E(a-S)_+=a-\mu+\mathbb E(S-a)_+\), ignoring the restriction
on the other vector. The excess is
\(\sum_{x\ge0}\Pr(S>Db+ib+x)\).
Including the second family thus contributes at most
\begin{align*}
 a-\mu+\sum_{e\ge1,x\ge0}\Pr(S>Db+e(ib+x))
 &\le a-\mu+m e^{-D/T}\sum_{e\ge1}
 \frac{e^{-ei/T}}{1-e^{-e/(Tb)}}\\
 &\le a-\mu+b E_m .
\end{align*}
Indeed \(1/(1-e^{-u})\le1+1/u\), and
\(\sum_{e\ge1}e^{-ei/T}\le T/i\).
Thus, after the common normalization, the excess of unknowns
over equations is bounded below by
\[
 Nb-2\mu+1-3(a-\mu+bE_m)
 =1+\mu+b\big(N-3(D+i+E_m)\big)
 \ge1+\mu-b(TH_m-2)\ge1
\]
by Lemma \ref{numerical} and \eqref{distribution}.
There is therefore an auxiliary degree cutoff with more unknowns than equations
of auxiliary degree at most that cutoff. Explicitly each exponential weight is
\(\sum_{n\ge c}(e^{-n/(Tb)}-e^{-(n+1)/(Tb)})\) at auxiliary degree \(c\).
If every cumulative inequality went the other way, summation would
contradict the strict weighted inequality.

Restricting the unknowns
to this cutoff makes every higher auxiliary degree output zero. Linear algebra
gives \(P\ne0\). The first two changes imply that both separate
weights are at most \((N-D-i)b\).

\subsection{Multiplicity estimates for the three substitutions}\label{sub6part2}
We check the three orders of Section~\ref{sec3} separately, retaining the
dependence on the increment.

We claim that for \(1\le e\le r\)
\begin{equation}\label{divaux}
 U_0^{(e-1)Db}\mid Q(\mathbf U^e\mathbf V,\mathbf A).
\end{equation}
Work temporarily with \(U_0,V_0\) inverted. Write
\(\mathbf U=[U_0]U',\ \mathbf V=[V_0]V'\).
The group of vectors with first coordinate one has exponent dividing
\(p^m\): the kernel of reduction to level zero is a nilpotent ideal,
and multiplication by \(p\) raises the level by one.

Indeed, for \(h\ge1\) and \(w\in I_h\),
\[
 (1+w)^p-1\in pI_h+I_h^p\subseteq I_{h+1},
 \qquad (1+I_1)^{p^m}\subseteq1+I_{m+1}=\{1\}.
\] Since \(e<p\), choose \(a'\) with
\(ea'\equiv1\bmod p^m\). Use the second substitution with
\(z=U_0^eV_0\) and unit \(U'(V')^{a'}\).
Its coordinate \(h\) has pole order at most \(p^h\) in \(U_0\):
this follows from the separate homogeneity of multiplication and
\(U'_h=U_h/U_0^{p^h}\).

Thus the order is at least \(e(a+x)-s(\alpha)\ge(e-1)Db\).
Localization at \(V_0\) does not affect divisibility by \(U_0\).

To differentiate, translate the two output vectors by independent
increments. Applying the inverse linear change gives increments
\(\Delta_B,\Delta_A\) of weights \(p^h\) at level \(h\).
In \eqref{divaux} replace \(\mathbf A\) by \(\mathbf A+\Delta_A\)
and \(\mathbf V\) by \(\mathbf V+\mathbf U^{-e}\Delta_B\).
The \(h\)-th coordinate of \(\mathbf U^{-e}\) has pole order at most
\((e+h)p^h\).

Indeed write \(\mathbf U=[U_0](1+W)\) with \(W\)
of level at least one. In \((1+W)^{-e}\) the binomial series through
level \(h\) stops at \(W^h\), and each factor contributes at most \(p^l\)
in poles at level \(l\). Separate homogeneity and Teichmüller scaling
give the bound.

In a monomial of the product with \(\Delta_B\)
the increment weight at level \(h\) is exactly \(p^h\), and the pole
order at most \((e+m)p^h\). Addition to \(\mathbf V\) preserves the
bound proportional to increment weight, term by term. Extracting
the increment coefficient therefore gives
\[
 \operatorname{ord}_{U_0}(\partial_I P)(\sigma_{ve})
 \ge b\big((e-1)D-(e+m)|I|_p\big).
\]
Here \(|I|_p\) is again the normalized weight.
By associativity of addition, \(\partial_J\partial_I\) is a linear
combination of \(\partial_H\) with \(|H|_p=|I|_p+|J|_p\):
compare coefficients in \(P(Z+(T+S))\).
Translation derivatives decrease the respective separate degrees.
Consequently
\begin{equation}\label{allpartial}
 |I|_p\le4m+3\quad\Longrightarrow\quad \partial_I P\in\A .
\end{equation}

\section{Elimination and the final contradiction}\label{elimsec}
We eliminate the higher coordinates of the auxiliary polynomial
constructed in Section~\ref{auxsection}. The resulting binary form,
combined with prime selection from Section~\ref{sec3}, forces a nonzero
power of \(bc\) to vanish modulo a prime not dividing \(bc\).

Use normalized weights, and let \(R_0=K[X_0,\ldots,X_m,Y_0,\ldots,Y_m]\).
For the polynomial just constructed put
\[
 I_c=(\partial_I P: |I|_p\le c)\subset R_0 .
\]
These ideals are homogeneous for the weight grading. Translation
by increments of weight at most \(a\), meaning extraction of any
coefficient of that weight or less, sends \(I_c\) into \(I_{c+a}\)
by the product rule and the composition identity above.

\subsection{Finite generation and elimination with multiplicity}\label{sub7part1}
The elimination in Section~\ref{elimsec} starts with a finite set of
generators of bounded weight.

We record the linear algebra used twice below. Suppose \(L\) is an
extension of an infinite field \(K\), and \(V\) is a finite dimensional
\(K\)-space in an \(L\)-algebra of transcendence degree at most \(l\)
which is a domain. Write \(V_L=LV\). There are at most \(l\) elements
of \(V\) spanning a space \(W\) over \(L\) such that for some \(s\)
\begin{equation}\label{normal}
 V_L^{s+1}\subset W V_L^s+\sum_{j=0}^{s} V_L^j .
\end{equation}
We may also require that the chosen elements span the image of a given
\(K\)-linear map \(P:V\to E\) of rank at most \(l\) after applying \(P\).
If \(n=\dim_K V\le l\), take a basis and \(s=0\). Otherwise choose a basis
\(v_1,\ldots,v_n\) and a relation \(F(v_1,\ldots,v_n)=0\) over \(L\)
of degree \(a\ge1\), with leading homogeneous part \(F_a\ne0\).
For \(0\ne u\in\ker P\) choose \(\lambda\in V^*\) with
\[
 \lambda(u)F_a(\lambda(v_1),\ldots,\lambda(v_n))\ne0.
\]
Indeed the product is a nonzero polynomial over \(L\), which cannot
vanish on \(K^n\) since \(K\) is infinite. Rescale \(u\) so that
\(\lambda(u)=1\). Then
\[
 V=\ker\lambda\oplus Ku,\qquad P(\ker\lambda)=P(V),\qquad
 v_i'=v_i-\lambda(v_i)u\in\ker\lambda .
\]
The coefficient of \(t^a\) in \(F((v_i'+\lambda(v_i)t)_i)\) is
\(F_a((\lambda(v_i))_i)\in L^\times\). Dividing by it and setting \(t=u\)
gives
\[
 u^a=-\sum_{j<a} f_j(v_1',\ldots,v_n')u^j,\qquad \deg f_j\le a-j .
\]
Repeat on \(\ker\lambda\). If the successive degrees are \(a_\nu\),
take \(s=\sum_\nu(a_\nu-1)\). Reducing in the order of elimination
bounds each discarded exponent by \(a_\nu-1\) without increasing
total degree. Thus every term of degree \(s+1\) has a retained
factor, proving \eqref{normal}.

\begin{lemma}[Elimination with multiplicity]\label{norm}
Let \(S\) be the union of initial segments of the two chains,
including both zeroth coordinates, with \(l=2d-|S|\). If \(I_c\cap K[S]\ne0\), then
for some integer \(\rho\ge1\) there exists
\[
 0\ne R\in K[S]\cap I_{c+1}^{\rho},\qquad
 \deg_{\rm wt}R\le \rho N l!(N+1)^l .
\]
\end{lemma}
\begin{proof}
Let \(U\) be the span of the indicated generators of \(I_c\).
Write \(Y_i'\) for the \(l\) omitted coordinates of weights
\(w_i\), and \(Z_i\) for corresponding increments. By triangularity of Witt addition, translation \(\tau\) satisfies
\[
 \tau|_{K[S]}=\mathrm{id},\qquad
 \deg_{Z,\rm wt}(\tau Y_i'-Z_i)<w_i .
\]
It preserves the combined weight in the coordinates and increments.
Set \(g=N+1,\ a_i=g/w_i\in\mathbb N\), and introduce an indeterminate \(t'\).
Over \(L=\operatorname{Frac}K[S]\) apply \eqref{normal} to the
\(K\)-span of
\[
 (Y_i')^{a_i},\quad t'f\quad(f\in U)
 \qquad\text{in }L[Y',t'] .
\]
The projection onto the first \(l\) generators has rank \(l\).
Using \(l+1\) as transcendence bound and Gaussian elimination over \(K\),
the retained generators can be written as
\((Y_i')^{a_i}+t'h_i,\ t'f_0\) with \(h_i,f_0\in U\)
(pad with zero if necessary).

Consider the quotient over \(L[Y']\) in variables \(Z,t'\) by
\[
 G_i=Z_i^{a_i}+t'\tau h_i,\qquad G_0'=t'\tau f_0 .
\]
It is finite as an \(L[Y']\)-module. Here are the details.
Give \(Z_i\) weight \(w_i\) and treat each \(t'\tau f\) for a basis
of \(U\) as a generator of weight \(g\). These generate the quotient
because \(U\) generates the unit ideal over \(L[Y']\) by hypothesis,
and translating a unit identity expresses \(t'\) in these generators.

Replace \(Z_i^{a_i}\) by \(-t'\tau h_i\) without increasing weight.
A product of \(s+1\) generators of the second kind has strictly lower
weight after applying the translated \eqref{normal}: the translated
retained generators become zero or
\((\tau Y_i')^{a_i}-Z_i^{a_i}\) of weight less than \(g\).
Every other translated generator contributes at most \(g\).

Induction on weight in multiples of \(1/b\) leaves only exponents
less than \(a_i\) in the \(Z_i\) and at most \(s\) other factors.
Thus multiplication by \(t'\) satisfies a monic equation by the
determinant trick on a finite generating set. Clearing denominators
in that equation and its ideal representation gives a polynomial
\(M(t')\in R_0[t']\) in the ideal \((G_i,G_0')\) with nonzero
leading coefficient in \(K[S]\).

Now quotient over \(B=R_0[t']\) by the \(G_i\) alone.
We justify the basis directly over
\(B\). Put \(H_i=-t'\tau h_i\), so \(G_i=Z_i^{a_i}-H_i\).
Every term of \(H_i\) has \(Z\)-weight at most \(N<g=a_iw_i\).
Define a \(B\)-linear remainder map \(\mathcal D\) on monomials
by induction on the integer \(b\,w\cdot\alpha\), fixing \(Z^\alpha\)
if \(\alpha_i<a_i\) for every \(i\), and otherwise setting
\[
 \mathcal D(Z^\alpha)=
 \mathcal D(Z^{\alpha-a_i\mathbf e_i}H_i)
 \qquad(\alpha_i\ge a_i).
\]
Here \(\mathbf e_i\) is the \(i\)-th exponent vector. If two
different indices \(i,j\) apply, write
\(Z^\alpha=Z^\lambda Z_i^{a_i}Z_j^{a_j}\). Each monomial after
the first replacement has smaller weight. Thus the induction
hypothesis permits reducing the remaining displayed power in
each term, even when its variable also occurs in the multiplier.
This gives
\[
 \mathcal D(Z^\lambda H_i Z_j^{a_j})
 =\mathcal D(Z^\lambda H_i H_j)
 =\mathcal D(Z^\lambda Z_i^{a_i} H_j).
\]
This proves independence of the choice. In particular
\(\mathcal D(Z^\lambda G_i)=0\) for every \(\lambda,i\).
Conversely \(F-\mathcal D(F)\in(G_i)_i\) by the same induction,
since each single replacement changes a term by a multiple of
\(G_i\). Hence the kernel is exactly the ideal and the quotient
is free over \(B\) on the monomials in the indicated box.

Write \(A=\prod_i a_i\) and let \(D_0\) be the determinant of
multiplication by \(G_0'\) in this basis. The previously obtained
ideal identity reads \(M=QG_0'\) in the quotient. If \(D_Q\)
denotes the determinant for \(Q\), then
\[
 M^A=D_QD_0\ne0,\qquad
 (\operatorname{lc}_{t'} M)^A
 =(\operatorname{lc}_{t'} D_Q)(\operatorname{lc}_{t'}D_0).
\]
The left side of the second identity lies in \(K[S]\).
Degree in each omitted variable is additive on nonzero products
in \(R_0\), so \(R=\operatorname{lc}_{t'}D_0\) belongs to
\(K[S]\) and is nonzero.

For a matrix \(M=(M_{ij})\) over a commutative ring, we call
\(M_i:x\mapsto\sum_j M_{ij}x_j\) its \(i\)-th covector.
The entry of the multiplication matrix with indices \((\beta,\alpha)\) has original weight
at most \(N+w\cdot\alpha-w\cdot\beta\), since each division step
decreases combined weight. Summing along a permutation gives
\(\deg_{\rm wt} R\le NA\). Every covector of weight at most one has
entries in \(I_{c+1}[t']\): before division all terms of \(Z\)-weight
at most one have such coefficients by translation.

Each replacement
contributing to this range uses a coefficient of \(\tau h_i\) of
increment weight at most one, hence again in the ideal. Thus
\(R\in I_{c+1}^\rho\) for
\(\rho=\#\{\beta\ge0:w\cdot\beta\le1\}\).
These indices fit the box since \(g>1\). The unit cubes based there
cover the positive simplex \(w\cdot x\le1\) by taking floors, so
\(\rho\ge1/(l!\prod_i w_i)\) by scaling its volume.
This yields the bound, also for the empty box of variables where
\(A=\rho=1\).
\end{proof}

\subsection{Elimination of one coordinate}\label{sub7part2}
We apply the elimination lemma of Section~\ref{sub7part1} to remove one coordinate.

Let \(y\) be a highest remaining coordinate of positive level in one chain. We show \(I_{c+2}\cap K[S\setminus\{y\}]\ne0\).
Otherwise localize at the nonzero elements of this smaller ring.
The extended ideal is proper by disjointness, hence is contained
in a maximal ideal~\cite[\S~7.4, Proposition~11]{DF}.
Its contraction \(\mathfrak p\) contains \(I_{c+2}\) and misses the
multiplicative set. Apply Lemma \ref{norm}.

Modulo \(\mathfrak p\)
the translation of \(R\) has no coefficients of weight at most
\(\rho\), since each factor from \(I_{c+1}\) has no coefficients
through weight one. In the domain \(R_0/\mathfrak p\) the least
weight of a nonzero coefficient is additive under products, by
multiplication of initial forms.

To see finiteness, put \(L=\operatorname{Frac}(R_0/\mathfrak p)\)
and let \(\bar Z\) be the two Witt vectors of coordinate residues.
For \(0\ne f\in R_0\), the translated polynomial \(f(\bar Z+T)\)
over \(L\) is nonzero, since substitution of \(T-\bar Z\) for \(T\)
recovers \(f(T)\). Maximum weights are likewise additive before reduction. Since
\(\deg_{\rm wt}R\le\rho Nl!(N+1)^l<p\rho\), some irreducible
factor \(F\) of \(R\) has least translated weight modulo \(\mathfrak p\)
strictly greater than \(\deg_{\rm wt}F/p\). It belongs to \(K[S]\)
by degrees, lies in \(\mathfrak p\), and must involve \(y\).
If \(y\) has level \(i\ge1\), any monomial containing it has
weight at least \(p^i/b\ge p/b=p^{1-m}\). Thus
\(\deg_{\rm wt}F\ge p/b\).

At least one of the two first translation derivatives at level zero
of \(F\) is nonzero. Indeed write \(D_h\) for the linear coefficient
of the increment at level \(h\) in either chain. Then
\(D_h^p=D_{h+1}\) for \(h<m\). To check this, extract the product of
\(p\) distinct scalar increments at level \(h\) in the iterated
translation.

After identifying all increments with \(u\), the
coefficient of \(u^p\) equals this mixed coefficient, since all other
exponent tuples of sum \(p\) occur in cyclic orbits of size \(p\).
The sum of the vectors is \(pV^h[u]=V^{h+1}[u^p]\).
Thus vanishing at level zero implies vanishing at all levels.

The change from ordinary partial derivatives to these derivatives
is triangular with diagonal one, by Witt addition. All ordinary
partials would vanish, making \(F\) a \(p\)-th power over the perfect
field \(K\), a contradiction.

Choose such a nonzero derivative \(G\). It belongs to \(\mathfrak p\)
since \(1/b\le\deg_{\rm wt}F/p\), and lies in \(K[S]\) by triangularity.
Put \(D=K[S\setminus\{y\}]\). Since \(\deg_y F>0\) and \(F\) is
irreducible in \(D[y]\), it is primitive. By Gauss's
lemma~\cite[\S~9.3, Proposition~5 and Corollary~6]{DF},
\(F\) remains irreducible over \(\operatorname{Frac}D\).
If \(F\mid G\) there, clearing denominators gives \(F\mid hG\)
in \(D[y]\) for some \(0\ne h\in D\). Since \(F\) is prime
and \(F\nmid h\), this contradicts
\(\deg_{\rm wt}G<\deg_{\rm wt}F\).
Clearing denominators in a B\'ezout identity now gives
\(0\ne h'\in (F,G)\cap D\subseteq\mathfrak p\cap D=0\),
a contradiction.

\subsection{Extraction of the binary form}\label{sub7part3}
Start with \(P\in I_0\), remove \(2m\) variables by Section~\ref{sub7part2}, then use Lemma \ref{norm} once more. With \(J_*=I_{4m+1}\) we obtain
\[
 0\ne R\in K[X_0,Y_0]\cap J_*^\rho,\qquad
 \deg_{\rm wt}R\le C_0\rho,\qquad C_0=N(2m)!(N+1)^{2m}.
\]
Apply \eqref{normal} to a finite generating space of \(J_*\) in
\(R_0\), with \(l=2d\). For the ideal \(B\) of the retained generators,
\(J_*^{s+1}\subset B J_*^s+\sum_{j\le s}J_*^j\) alone would not
suffice. Instead apply \eqref{normal} to the generators multiplied
by a new variable in \(R_0[t']\), with \(l=2d+1\).

Taking the coefficient of degree \(s+1\) in \(t'\) gives
\(J_*^{s+1}=B J_*^s\) for a reduction \(B\) on at most \(2d+1\)
generators. Hence \(J_*^{s+a}\subset B^a\) for all \(a\ge0\).
For a sufficiently large power \(q'\) of \(p\), take
\(v=\lceil(s+(2d+1)q')/\rho\rceil\), so
\(\rho v\le(2d+2)q'\). Every product of \((2d+1)q'\) generators
contains a \(q'\)-th power of one generator. Thus \(R^v\) lies in
the ideal generated by their \(q'\)-th powers.
Write uniquely
\[
 R^v=\sum_{0\le\alpha_i<q'} Z^\alpha G_\alpha^{q'}
\]
using all coordinate variables \(Z\). This uses perfection of \(K\)
and Euclidean division of exponents. Expanding the multipliers in the
same basis shows every \(G_\alpha\in B\). A nonzero one involves only
\(X_0,Y_0\) and has weight at most \((2d+2)C_0=\kappa\).
Take a nonzero homogeneous component \(G\), still in \(J_*\).

\begin{proof}[Conclusion of Proposition \ref{form}]
Choose a coordinatewise maximal residue pair \((a_1,a_2)\)
among the exponents of \(G\) reduced modulo \(b\).
For \(0\le r<b\),
\[
 (x+t)^{bq+r}=(x^b+t^b)^q(x+t)^r,\qquad
 [t^a](x+t)^{bq+r}=\binom ra x^{bq+r-a}\quad(0\le a\le r).
\]
For \(r<a<b\) the coefficient is zero. Thus the coefficient of
\(t_1^{a_1}t_2^{a_2}\) with all higher increments zero receives
contributions only from the chosen residue pair, by maximality.

Each contributes with coefficient one
after removing \(X_0^{a_1}Y_0^{a_2}\). The result is a nonzero
\(\emb(h)\) of weight \(\delta=\deg h\le\kappa\), with \(h\)
homogeneous. Since \((a_1+a_2)/b<2\),
\(\emb(h)\in I_{4m+3}\). Projecting an ideal expression to weight
\(\delta\) leaves multipliers of weight at most \(\delta\) because
each nonzero generator is homogeneous of nonnegative weight.
Equation \eqref{allpartial} gives \(\emb(h)\in\A\V(\delta)\).
\end{proof}

\subsection{The contradiction at the distinguished prime}\label{sec4}
We now use the form extracted in Section~\ref{sub7part3} at the prime
of Proposition~\ref{prime} with \(M=bc\). We return to the notation of
Section~\ref{bothsystems} and the normalized weights of
Section~\ref{wittoperations}.

\begin{lemma}\label{local:inclusion}
In the full coordinate ring, under the natural inclusion, \(\A\subseteq\W_1\).
\end{lemma}
\begin{proof}
For a monomial of \(P\in\A\) with separate weights \(x,y\),
\[
 (x-D)_++(y-D)_+
 =\max\{0,x-D,y-D,x+y-2D\}\le N-2D .
\]
Since \(0\le\tau_X,\tau_Y\le1/4\),
\[
 \tau_Xx+\tau_Yy\le D(\tau_X+\tau_Y)+(N-2D)/4=\gamma_0.
\]
Also \(N\le k\). In \eqref{null} a zero exponent imposes no further
condition since the corresponding generator is one.

Fix \(v,e\) with \(G=g_{0,ve}>0\), so \(e\ge2\). Substitute
\[
 \mathbf U=\mathbf U_{ve},\qquad
 \mathbf V=\mathbf W_v\prod_{i\ne e}\mathbf U_{vi}^{\,i},\qquad
 \mathbf A=\begin{cases}\mathbf X&v=1,\\\mathbf Y&v=0,2.\end{cases}
\]
Then \((\mathbf X,\mathbf Y)\) equals the resulting \(\sigma_{ve}\)
plus \(\mathbf r_v\) in the second position for \(v=1\), in the first
otherwise. Expand \(P\) by Witt translation. Each surviving term is a
specialized derivative times a coordinate monomial of \(\mathbf r_v\)
of weight \(u=|I|_p\le N\), since addition preserves weights.

The derivative before specialization has weight at most \(N-u\).
In the composite substitution the three possible centers are
\((C,\mathbf A),(\mathbf A,C),(C-\mathbf A,\mathbf A)\)
with \(C=\mathbf V\mathbf U^e\). The total ordinary
degree of \(W_v\prod_i U_{vi}^i\) is at most \(1+\sum_{i=1}^r i
\le r^2+1\). Thus the degree bound for the composite applies
once. The derivative and the residual monomial together have
weight at most
\[
 (r^2+1)(N-u)+(r^2+1)u=(r^2+1)N\le k .
\]

For \(u\ge1\) the residual monomial belongs to \(\R\), so the term
lies in \(\R\V(k)\). For \(u<1\),
\[
 m(e-1)\ge1\ \Longrightarrow\ e+m+1\le e(m+1)
 \ \Longrightarrow\ (e+m+1)(4m+4)\le4e(m+1)^2 .
\]
By \eqref{ord} the derivative is divisible by \(U_{ve,0}^{p^m G}\).
Division by this monomial can only decrease the weight. Thus the term
belongs to \(\emb(U_{ve})^G\V(k)\). Summing gives every required
membership in \eqref{null}.
\end{proof}

\begin{lemma}\label{local:binary}
Under Proposition~\ref{form}, \(\emb((Y(X+Y))^{2\kappa+1})\in\W_2\).
\end{lemma}
\begin{proof}
Set \(s=2\kappa+1,\ g=3\kappa+2,\ T=(Y(X+Y))^s\).
The two divisions can be made in
the same coordinates in either order. For \(\ell=Y\) or \(X+Y\),
let \(l\) be the other form. The change to \((\ell,l)\) has
determinant \(\pm1\) and \(T=\ell^sl^s\). Write
\[
 h=\ell^i h_0,\qquad h_0=\sum_{j=0}^{\delta-i}
 b_j\ell^j l^{\delta-i-j},\qquad b_0\ne0.
\]
Here \(0\le i\le\delta\le\kappa<s<g\) and
\(\delta+g\le4\kappa+2=2s\).
For \(0\le j<g-i\) define successively
\[
 a_j=b_0^{-1}\left(\mathbf1_{j=s-i}-
 \sum_{r=1}^{\min(j,\delta-i)}b_r a_{j-r}\right),
 \qquad Q=\sum_{j=0}^{g-i-1}a_j\ell^j l^{2s-\delta-j}.
\]
Since \(g-i-1\le2s-\delta\), all exponents are nonnegative. For
\(0\le j<g-i\),
\[
 [\ell^{i+j}l^{2s-i-j}]hQ
 =\sum_{r=0}^{\min(j,\delta-i)}b_r a_{j-r}
 =\mathbf1_{j=s-i}.
\]
The coefficients below \(\ell^i\)
vanish in both \(T\) and \(hQ\). Hence
\[
 T=hQ+\ell^g Q',\qquad Q'=(T-hQ)/\ell^g
 \quad\text{homogeneous of degree }2s-g
\]
with zero allowed. The two choices of \(\ell\) may give
different \(Q,Q'\), as each membership is tested separately.
By Proposition~\ref{form} and Lemma~\ref{local:inclusion},
\(\emb(h)\in\W_1\V(\delta)\). Since the weight of
\(Z_0^{p^m}\) is one, multiplication gives
\[
 \emb(hQ)\in\W_1\V(\delta)\V(2s-\delta)
          \subseteq\W_1\V(2s),\qquad
 \emb(\ell^gQ')\in\emb(\ell)^g\V(2s-g).
\] Finally \(2s\le k\) and every monomial
of \(\emb(T)\) has \(\tau\)-weight at most \(2s/4=\gamma_1\).
Both conditions hold automatically at the padded entries.
\end{proof}

\begin{proof}[Proof of the implication in \eqref{goal}]
Take \(M=bc\) in Proposition~\ref{prime}. Indeed
\[
 0<M\le c^2,\qquad h(M)\le2H\le kJ,\qquad h(0)=h(\pm1)=0 .
\]
The other hypotheses follow from Lemma~\ref{rows} and the choice of \(z\).
At the resulting prime, the zeroth Witt
coordinate of an integer is its residue, so Lemma~\ref{local:binary} gives
\[
 0=\bigl(\bar b^{p^m}(\bar a^{p^m}+\bar b^{p^m})\bigr)^{2\kappa+1}
   =(\bar b\bar c)^{p^m(2\kappa+1)}\ne0 .
\]
The last inequality uses \(p\nmid bc\). This excludes \eqref{bad}.
\end{proof}

\part{Prime selection and the length inequalities}\label{partprime}

\section{Rational coordinates and interpolation on a grid}\label{topic8}
To apply the length estimates of Section~\ref{lengthsec}, we replace
polynomial evaluations by coordinate evaluations. Interpolation then reduces
vanishing on integer points to a finite grid.

\subsection{Reduction of prime selection to coordinate values}\label{prsec}
We reduce the evaluation problem of Section~\ref{sec3} to coordinate
functions. The denominator prime must be chosen before the rational point.

Use \(A,P,F\) from the threshold calculation, and set
\[
 k'=1000k^8,\quad Q=(F+1)P,\quad
 B_j=(10^4 k^8(Q+1))^2+2 .
\]
We isolate the following specialization.
Here the two spaces in \eqref{null} are formed using all the new
variables and relations, with the indicated parameters.

\begin{inputclaim}[Rational coordinate assertion]\label{rat}
At depth \(d\), allow at most \(A\) variables, \(A\) relations and
\(A\) entries in each family. Fix \(J'\ge Q\), \(0\le\tau'_l\le1/4\),
coordinate indices \(l_{sf}\), \(M'\in\Z\setminus\{0\}\) and
\(w_{sf}\in\Z_{>0}\) satisfying
\[
 w_{sf}\mid M',\quad h(M')\le k'J',\quad h(w_{sf})\le J'/4,\quad
 \gcd(w_{sf},w_{sf'})=1\quad(f\ne f').
\]
Assume
\[
 g_{sf}\in\{0,\ldots,k'\},\qquad
 0\le\gamma'_s\le\frac1{J'}\sum_f g_{sf}\log w_{sf}-\frac1{k'}.
\]
There exists a prime \(q\nmid M'\), \(q\le2(J')^{10}\), with the
following property. For any integers \(y_l\) and nonnegative integers
\(e_l\) satisfying
\[
 e_l\log q\le\tau'_l J',\qquad
 Q(h(y_l)-e_l\log q)\le J',\qquad y_{l_{sf}}=w_{sf},
\]
and any integral relations \(\rho\) satisfying
\[
 \deg\rho\le k',\qquad h([Z^\alpha]\rho)\le J'/Q\quad(\alpha\ge0),
 \qquad \rho((y_l/q^{e_l})_l)=0,
\]
there is a prime \(p>k'\), \(p\nmid qM'\), such that for all integral \(z'\),
\[
 q^{e_l}z'_l\equiv y_l\pmod{p^d}\quad(\forall l)
 \quad\Longrightarrow\quad F(z')=0\quad(\forall F\in\W'_2).
\]
Here the two families defining \(\W'_2\) consist of the coordinates
\(l_{sf}\), and evaluation is at the Witt images of \(z'\).
\end{inputclaim}

\paragraph*{\normalfont\itshape Choosing the rational coordinates.}
We deduce Proposition~\ref{prime} of Section~\ref{sec3} from Proposition~\ref{rat}.

Put
\[
 B=4(d+1)k^2,\quad \eta=1/(40k^6),\quad J'=4kJ,\quad
 a_l=\lceil B\tau_l\rceil,\quad \xi=(1/B+\eta)/(4k).
\]
For a polynomial \(f\) let \(E_f\) be its maximum monomial \(a\)-weight
(zero for the zero polynomial), and define
\(f^*(Z,H)=\sum_\alpha f_\alpha Z^\alpha H^{E_f-a\cdot\alpha}\).
Here \(H\) is a new variable. For each entry \(u=u_{sf}\) add four
variables \(A_u,B_u,C_u,D_u\), using distinct variables for repeated
entries. The new equations are
\[
 \rho_i^*=0,\qquad u^*-A_uB_u=0,\qquad C_uH+D_uA_u-1=0 .
\]
There are at most \(3r+5+1+8(3r+2)\le A\) variables and
\(3+4(3r+2)\le A\) equations. Since \(a_l\le B/4\), degrees are
at most \(k+kB/4+2\le k'\). Homogenization preserves coefficients,
and the new monomials are distinct from the old ones, so the
coefficient bound follows from \(Q<B_j\).
Choose \(w_u=u(z)\), \(M'=M\prod_u w_u\). Then
\(h(M')\le kJ+2kJ/4\le k'J'\).
Assign weights, in order \(Z_l,H,A_u,B_u,C_u,D_u\),
\[
 a_l\xi,\quad\xi,\quad\frac{1}{16k},\quad E_u\xi,\quad
 \frac{1/4+\eta}{4k},\quad\frac{1/B+2\eta}{4k}.
\]
These lie in \([0,1/4]\) since \(E_u\le kB/4,\ B\eta\le1\).
Set \(\gamma'_s=(\gamma_s+1/(2k))/(4k)\).
Lemma \ref{rows} leaves margin \(1/(8k^2)\ge1/k'\) after scaling.
Thus Proposition \ref{rat} supplies \(q\) before the denominators are chosen.

Let \(L_q=\log q,\ h_0=\lceil J/(BL_q)\rceil,\ b_u=\lfloor\log w_u/L_q\rfloor\).
Then \(L_q\le\eta J\). Indeed \(\log x\le\sqrt x\) for \(x\ge1\)
by maximizing \((\log x)/\sqrt x\), so
\(\log 2+10\log(4kJ)\le21\sqrt{kJ}\le\eta J\)
by \(\sqrt J\ge10^4k^8(Q+1)\).
Divide \(q^{h_0+b_u+1}=w_u D'_u+C'_u\), \(0\le C'_u<w_u\).
Use the following numerators and exponents.
\[
\begin{array}{c|rrrrrr}
 &Z_l&H&A_u&B_u&C_u&D_u\\ \hline
 y&z_l&1&w_u&q^{b_u}&C'_u&D'_u\\
 e&h_0a_l&h_0&b_u&h_0E_u&b_u+1&h_0+1
\end{array}
\]
Substitution gives \(f^*=q^{-h_0 E_f}f(z)\) and the last equation
is exactly the division identity. For the denominator bounds use
\(h_0L_q\le(1/B+\eta)J,\ b_uL_q\le J/4\).
The height excess for \(Z_l,H,C_u,D_u\) is nonpositive, using
\(D'_u\le q^{h_0+1}\). For \(A_u\) it is at most \(L_q\).
For \(B_u\) we need \(\log w_u\le h_0 E_u L_q+J'/Q\).
There are at most \((k+1)^k\) monomials, so
\[
 \log w_u\le E_u J/B+J/B_j+k\log(k+1).
\]
The last two terms sum to at most \(J'/Q\), since
\(k\log(k+1)\le k^2\le J/Q\). Also \(L_q\le21\sqrt{kJ}\le J/Q\).
All hypotheses now hold. Take the prime of Proposition \ref{rat}
and solve the congruences by invertibility of \(q\bmod p^d\).

\paragraph*{\normalfont\itshape Transport of the vanishing spaces.}
We homogenize on the chart of the denominator variable to return to the
spaces of Section~\ref{sec3}.

We detail the passage back to the old coordinates. Work in the enlarged
coordinate ring with \(\mathbf H=(H_0,\ldots,H_m)\). Give \(Z_l,H\)
auxiliary degrees \(a_l,1\), respectively, and give all four extra
variables per entry degree zero, always multiplying by \(p^{h-m}\)
at level \(h\). Write \(b=p^m,\ h_*=H_0^b\).
On the chart \(H_0=1\), write \(\mathbf H=1+W\) with
\(W=(0,H_1,\ldots,H_m)\); this follows from the Teichmüller
decomposition. Define \(\Phi\) by Witt substitution
\[
 \mathbf Z_l\longmapsto \mathbf Z_l(1+W)^{-a_l},\qquad
 (1+W)^{-a}=\sum_{v=0}^{d-1}\binom{-a}{v}W^v .
\]
The finite formula holds because \(W^d=0\).
For \(D'\in b^{-1}\mathbb Z_{\ge0}\) and a chart monomial \(M\)
of auxiliary degree \(u\le D'\), put
\[
 [M]_{D'}=M H_0^{b(D'-u)} .
\]
Indeed \(bu\in\mathbb Z_{\ge0}\) and \(H_0\) has auxiliary degree
\(1/b\). Extend linearly to chart polynomials of degree at most \(D'\).
Then \([P]_{D'}[Q]_{D''}=[PQ]_{D'+D''}\).
Equality of homogeneous polynomials of the same degree can be checked
on the chart, as the omitted exponent is determined by the others.

If \(P_0\) has ordinary normalized weight at most \(k\) and
\(\tau\)-weight at most \(\gamma_s\), then \(\Phi P_0\) has
weight at most \(dk\) and auxiliary degree at most
\(L_s=\lceil B\gamma_s\rceil+dk\).
Indeed level \(h\) of the substituted vector has weight at most
\(dp^{h-m}\) and auxiliary degree at most
\((a_l+d-1)p^{h-m}\) by the binomial formula and separate homogeneity.

Use \(a_l\le B\tau_l+1\).
Thus \(T_s(P_0)=[\Phi P_0]_{L_s}\) has weight at most \(dk+L_s\)
and new weighted degree \(\xi L_s\le\gamma'_s\). For the latter,
\(\gamma_s\le k^2/4\) by the bounds on both families, so
\[
 L_s/B-\gamma_s\le(dk+1)/B\le1/(4k),\qquad
 \eta L_s\le\eta((d+1)k^4+dk+1)\le1/(4k).
\]

Call the intersection in \eqref{null} the new summand at step \(s\).
We show inductively that \(T_s\) takes this summand into
\(\W'_{s+1}\). Fix an entry \(u\) at this step and write \(g=g_{sf}\).
Use \(\mathcal S=K\emb(A_u)^g+\R'+\W'_s\).
First homogenize at the larger degree \(L_*=40k^6\).
We claim
\[
 [\Phi P_0]_{L_*}\in\mathcal S\V(2L_*).
\]
Expand the membership in \eqref{null} as a sum of products with
multipliers of weight at most \(k\). We check the three types.
\begin{enumerate}
\item On the chart the first coordinate of \(\Phi\mathbf Z_l\)
is \(Z_{l,0}\). Thus \(\Phi\emb(u)^g\) homogenized to \(gE_u\)
is \(\emb(u^*)^g\). Retain this homogeneous expression
until the multiplier has been padded. For the resulting multiplier
\(D\), write \(U_*=\emb(u^*)\) and \(V_*=\emb(A_u)\emb(B_u)\).
In the full polynomial ring we then have
\[
 U_*^gD=\emb(A_u)^g\emb(B_u)^gD+
 \emb(u^*-A_uB_u)\sum_{j=0}^{g-1}U_*^{g-1-j}V_*^jD .
\]
The second generator belongs to \(\R'\). Performing this step
after padding is essential since \(V_*\) has auxiliary degree zero.
Here \(\emb\) on a relation agrees with the \(b\)-th power of its
zeroth Witt coordinate, since the coefficients are integral.
\item A generating monomial of \(\R\) has weight \(\lambda\in[1,k]\)
in the relations. On the chart its substituted relations are
\((1+W)^{-E_{\rho_i}}\boldsymbol{\rho_i^*}\).
Expand their products using the Witt multiplication polynomials.
Each term is a monomial of weight exactly \(\lambda\) in the new
relation vectors, times a multiplier in the \(H_h,\ h>0\), of
weight at most \((d-1)\lambda\).

The relation monomial already
belongs to \(\R'\) and is auxiliary homogeneous of degree at most
\(k\max_i E_{\rho_i}\), since \(\rho_i^*\) is homogeneous under
Teichmüller scaling. This last equality follows by scaling each
input by \([c^{a_l}]\) and \(\mathbf H\) by \([c]\).
In particular a relation monomial of auxiliary degree \(u'\)
leaves degree \(L_*-u'\in b^{-1}\mathbb Z_{\ge0}\) for its
multiplier, even when \(u'\) is not integral.
\item Split a member of \(\W_s\) into earlier new summands.
For each, homogenize at its own \(L_{s'}\) and use induction.
\end{enumerate}
In all cases the original multiplier after \(\Phi\) has weight
at most \(dk\) and auxiliary degree at most \((B/4+d)k\).
The total degrees required before padding by \(H_0\) are at most
\[
 k^2 B/4+2dk+(B/4+d)k+\max_{s'} L_{s'}+2k\le L_*
\]
for \(k\ge d\ge65\); this also bounds the ordinary weights of the
multipliers before padding, using \(\deg u^*\le k+kB/4\).
For the difference of powers one can add \(k^2\) to this
bound to cover the ordinary degrees from \(u\); the sum remains
below \(L_*\) since \(B\le8k^3\).

Pad each multiplier to the complementary degree. Before the
difference of powers is taken, the sum agrees with
\([\Phi P_0]_{L_*}\) on the chart and is homogeneous of degree
\(L_*\), hence agrees everywhere. Now apply the displayed identity
in item 1. The estimates just given include its multipliers, with
at most \(L_*\) additional weight for padding. This proves the claim.

Finally put \(a=L_*-L_s,\ U=\emb(A_u),\ C=\emb(C_u),\ D=\emb(D_u)\) and
\(R'=Ch_*+DU-1\in\R'\). We give a direct recursion for the
identity,
\[
 1=h_*^a\alpha_{a,g}+U^g\beta_{a,g}+R'\chi_{a,g}.
\]
For \(a=0\) take the triple \((1,0,0)\) and for \(a>0,\ g=0\)
take \((0,1,0)\). Otherwise, with subscripts \(1,2\) denoting
\((a-1,g),(a,g-1)\), set
\begin{align*}
 \alpha_{a,g}&=C\alpha_1+DU\alpha_2,\\
 \beta_{a,g}&=Ch_*\beta_1+D\beta_2,\\
 \chi_{a,g}&=Ch_*\chi_1+DU\chi_2-1 .
\end{align*}
Indeed multiply the two preceding identities by \(Ch_*,DU\)
respectively, add and subtract \(R'\). Each step adds at most
two to the largest weight of the coefficients. There are at most
\(\max(0,a+g-1)\) steps along any branch. Thus all three
coefficients lie in \(\V(2(a+g))\).
Writing \(T=T_s(P_0)\), we have
\[
 h_*^a T=[\Phi P_0]_{L_*}\in\mathcal S\V(2L_*),
 \qquad T\in\V(dk+L_s)\subseteq\V(2L_*).
\]
Since \(U^g,R'\in\mathcal S\), multiplication of the identity by
\(T\) gives
\[
 T\in\mathcal S\V(2L_*+2(a+g))\subseteq\mathcal S\V(k'),
 \qquad 4L_*+2k\le k' .
\]
This avoids any division by \(h_*\) in a space with bounded
multipliers. Intersecting over the entries proves the induction.

At the chosen point \(\mathbf H=q^{-h_0}\) is a Witt unit.
Scale by its zeroth coordinate \(c_0\ne0\), replacing
\(\mathbf H\) by \([c_0^{-1}]\mathbf H\) and each \(\mathbf Z_l\)
by \([c_0^{-a_l}]\mathbf Z_l\).
Then \(\mathbf Z_l\mathbf H^{-a_l}=z_l\) in \(W_d(K)\), using
the congruences and \(p^dW_d(K)=0\).
Homogeneity therefore gives
\(T_s(P_0)(z')=c_0^{bL_s}P_0(z)\).
The left side vanishes by Proposition \ref{rat} and nesting.
Summing over the two summands proves the asserted transfer.

\subsection{Interpolation on an integer grid}\label{gridsec}
We prove the interpolation lemma used at the graph points in
Section~\ref{lengthsec}. The estimate must hold for all increments of the
prescribed weight.

The following consequence of the elimination argument is used in
the prime construction. For a vector of depth \(n\) use weights
\(p^{h+1-n}\) at levels \(0\le h<n\). Order at a point is the least
weight of a monomial after Witt translation by that point, with
order \(+\infty\) for zero.

Order on a set of vectors \(T\) counts
only the weights from \(T\). All coordinates of an integer point are
understood via its image in the corresponding Witt ring.

Write \(w_T(I)\) for the sum of the weights in \(T\) of an
increment monomial \(U^I\), and \(\nu_{T,y}\) for order at \(y\)
with these weights. We shall use the two assertions
\begin{align*}
 \nu_{T,y}(Q)>\lambda
 &\iff (\partial_I Q)(y)=0\quad\text{for every }w_T(I)\le\lambda,\\
 \nu_{T,y}(\partial_I Q)&\ge\nu_{T,y}(Q)-w_T(I).
\end{align*}
Indeed \(Q(y+U)=\sum_I(\partial_I Q)(y)U^I\) proves the first.
In \(Q(y+(U+V))=Q((y+V)+U)\), the term with index \(H\)
on the left contributes only monomials \(U^IV^J\) with
\(w_T(I)+w_T(J)=w_T(H)\), by homogeneity of each coordinate
of Witt addition in the corresponding pair of vectors.
Taking the coefficient of \(U^I\) proves the second.

In particular
the assertions still hold when all weights outside \(T\) vanish.
For finite order, the terms of minimum weight give a nonzero
polynomial, even in this case. Multiplication of these polynomials
in a domain proves additivity of order on nonzero products.

\begin{lemma}\label{grid}
Let \(n,D_0,M\ge1\) be integers, \(\theta>0\), and
\(B_0=(n-1)!(2nD_0 M+1)^n<p\).
For a polynomial \(Q\) in \(D_0\) Witt vectors of depth \(n\),
\[
 \deg_{\rm wt}Q\le M\theta,\quad
 \min_{y\in\{0,\ldots,B_0\}^{D_0}}\nu_{\mathrm{all},y}(Q)>\theta
 \quad\Longrightarrow\quad Q=0 .
\]
\end{lemma}
\begin{proof}
First take \(D_0=1\). Write \(e=2nM+1\).
Choose an integer \(a\) with \(x=a\theta/(2n)\ge e+2\), and set
\(\delta=\lfloor x\rfloor,\ \gamma=\lceil Ma\theta\rceil\).
Then \(1\le\delta\le\gamma\) and
\[
 e\delta\ge e(x-1)=Ma\theta+x-e\ge Ma\theta+2\ge\gamma+1 .
\]
Suppose \(Q\ne0\). Use \(b=p^{n-1}\) and write
\[
 S_l=\{X_0,\ldots,X_{n-1-l}\},\qquad
 I_c=(\partial_I(Q^a): |I|_p\le c)\subset K[X_0,\ldots,X_{n-1}].
\]
We prove \(I_{2l\delta}\cap K[S_l]\ne0\) for \(0\le l<n\).
The initial polynomial is \(Q^a\). At stage \(l\) put \(c=2l\delta\).
Every generator of \(I_c\) has weight at most
\(aM\theta\le\gamma\), and extracting any translation coefficient
of weight at most \(\delta\) sends \(I_c\) into \(I_{c+\delta}\).

Apply the determinant construction of Lemma \ref{norm} with this
one chain, the \(l\) omitted weights \(w_i=p^{i+1-n}\)
for \(n-l\le i<n\), and \(g=e\delta>\gamma\).
The proof uses only the upper bound \(\gamma\) for generator degrees,
since replacing \(Z_i^{g/w_i}\) contributes at most \(\gamma\) in combined
weight.

In the multiplication matrix a covector \(\beta\) with
\(w\cdot\beta\le\delta\) has coefficients in \(I_{c+\delta}[t']\).
Indeed either no replacement is made, or the last replacement
contributing to that covector uses a translated generator coefficient
of weight at most \(\delta\). Thus for the matrix size \(A_l\)
and the number \(\rho\) of these covectors we have
\[
 A_l=\prod_i(g/w_i),\qquad
 \rho\ge\frac{\delta^l}{l!\prod_iw_i},\qquad
 A_l/\rho\le l!e^l .
\]
Here the simplex of radius \(\delta\) is covered by the unit cubes
at the indicated indices, all in the box since \(\delta<g\).
The leading coefficient of the determinant therefore gives
\[
 0\ne R_l\in K[S_l]\cap I_{c+\delta}^{\rho},\qquad
 \deg_{\rm wt}R_l\le\gamma A_l\le\rho\gamma l!e^l
 \le\rho\delta l!e^{l+1}<p\rho\delta .
\]
For \(l=0\) the same formulas give \(A_l=\rho=1\).

If \(l<n-1\) and the next intersection were zero, choose a prime
containing \(I_{c+2\delta}\) and disjoint from
\(K[S_{l+1}]\setminus\{0\}\) as in Section \ref{elimsec}.
The translated order of \(R_l\) modulo this prime exceeds
\(\rho\delta\), by its ideal membership. Additivity gives an
irreducible factor \(F\) of order greater than
\(\deg_{\rm wt}F/p\).

It is in the prime, so involves \(X_{n-1-l}\)
and has weight at least \(p/b\). The level-zero derivative is nonzero
by the iteration \(D_h^p=D_{h+1}\) and perfectness, and belongs to
the prime since \(1/b\le\deg_{\rm wt}F/p\). Write \(G\) for this derivative
and \(A=K[S_{l+1}]\). As in Section~\ref{sub7part2}, \(F\) is
primitive in \(A[X_{n-1-l}]\). Divisibility over \(\operatorname{Frac} A\)
would give \(F\mid hG\) for some \(0\ne h\in A\), hence \(F\mid G\)
since \(F\) is prime and has positive degree in the last variable.
But \(\deg_{\rm wt}G<\deg_{\rm wt}F\), excluding \(G=gF\).
Thus \(F,G\) are coprime over \(\operatorname{Frac} A\).

Clearing the B\'ezout identity contradicts
disjointness. This proves the induction without a homogeneity
assumption on the ideals.

At \(l=n-1\), including \(n=1\), take \(R=R_l\in K[X_0]\).
We have
\[
 R\in I_{(2n-1)\delta}^{\rho},\qquad
 \deg_{\rm wt}R\le \rho\gamma(n-1)!e^{n-1}\le \rho\delta B_0 .
\]
Consider the indicated generators of \(I_{(2n-1)\delta}\).
At every grid point their orders for indices up to \((2n-1)\delta\)
are greater than \(a\theta-(2n-1)\delta\ge\delta\).
Since \(B_0<p\), the \(B_0+1\) residues are distinct. The weight
of \(X_0\) is \(p^{1-n}\) and its translation is ordinary addition. Thus
\[
 p^{n-1}\rho\delta B_0\ge\deg R
 \ge\sum_{y=0}^{B_0}\operatorname{ord}_{\bar y}R
 >(B_0+1)p^{n-1}\rho\delta ,
\]
a contradiction.

For several vectors start with a nonzero monomial. In turn, fix the
exponents outside one vector and take the corresponding nonzero
coefficient polynomial in that vector. The one-vector result with
\(M\) replaced by \(D_0 M\) and \(\theta\) by \(\theta/D_0\)
gives a grid translate with a nonzero coefficient of weight at most
\(\theta/D_0\) in this vector.

Keep the new monomial and continue.
Translation never increases total weight and the already selected
exponents are held fixed. The final monomial contradicts the
assumed order.
\end{proof}

\begin{lemma}[Polynomial images]\label{imagegrid}
In the notation of Lemma~\ref{grid} let \(\Xi=(\Xi_l)_l\), where
\(\Xi_l\in\Z[X_1,\ldots,X_{D_0}]\), \(\deg\Xi_l\le e_0\), with depth
\(n_l\le n\). If \(\deg_{\rm wt}Q\le H\) and \(e_0H\le M\theta\), then
\[
 \min_{x\in\{0,\ldots,B_0\}^{D_0}}\nu_{T,\Xi(x)}(Q)>\theta'+\theta
 \quad\Longrightarrow\quad
 \nu_{T,\Xi(y)}(Q)>\theta'\quad(y\in\Z^{D_0}).
\]
\end{lemma}
\begin{proof}
Fix \(I\) with \(w_T(I)\le\theta'\). For each grid point \(x\) set \(y=\Xi(x)\).
The full order satisfies
\[
 \nu_{\mathrm{all},y}(\partial_I Q)
 \ge \nu_{T,y}(\partial_I Q)
 \ge \nu_{T,y}(Q)-w_T(I)>\theta .
\]
The weight of \(\partial_I Q\) is at most \(H\), by the same
homogeneity with all vectors counted.
Substitute the Witt evaluations of \(\Xi_l\) followed by
\(n-n_l\) Frobenius operations and truncation to \(n_l\).
Frobenius fixes integers and in characteristic \(p\) raises each
coordinate to the \(p\)-th power.

The weight bound after substitution is \(e_0H\le M\theta\), since
\(p^{h+1-n}p^{n-n_l}=p^{h+1-n_l}\).
To see the order bound, expand in the Witt ring itself
\[
 \Xi_l(x+Z)-\Xi_l(x)=\sum_{0<|\alpha|\le e_0}c_\alpha(x)Z^\alpha .
\]
Each summand has a vector factor \(Z_j\). In its level \(h\)
coordinate each monomial has weight at least \(p^{h+1-n}\)
from that factor by separate homogeneity of multiplication.
In the coordinate of the sum each product of level \(r\) entries
with multiplicities \(m_r\) has \(\sum_r m_r p^r=p^h\), so the
same lower bound holds. The same Frobenius correction applies. Lemma \ref{grid}
annihilates the substituted derivative. Evaluating at arbitrary
integer inputs proves the required coefficient vanishings.
\end{proof}

\section{The two length inequalities for the rational points}\label{lengthsec}
In this section we deduce the coordinate assertion of Section~\ref{prsec}
from a relative dimension estimate. The two comparisons will be applied to the same summand.

Write \(K_0=k'\),
\(P_*=P\) from the threshold calculation, and \(e=1/E\).
In this section denote \(K_0\) by \(u\), use families \(i=1,2\) in
their original order, and write \(\tau,\gamma,J\) for the primed
data of Proposition \ref{rat}. Put
\[
 \epsilon=\frac1{12u^2},\quad L=u^2+u,\quad
 a_0=0,\quad a_2=\frac1{4L},\quad
 a_1=a_2\epsilon/u^2,\quad \theta=a_1\epsilon/(20u^2).
\]
Write
\[
 \eta=1/P_*,\qquad c_i=(5-2i)\theta,\qquad b_1=7e,\ b_2=5e.
\]
 Define
\begin{align*}
 \widehat\tau_l&=\max(2,\lceil P_*(\tau_l+\epsilon/u)\rceil)/P_*,
 &\widehat\gamma_i&=\lceil P_*(\gamma_i+2\epsilon)\rceil/P_*,\\
 d_{if}&=\log w_{if}/J,
 &\Gamma_i&=a_i\widehat\gamma_i+c_i+\theta,\\
 G_{if}&=\max(0,g_{if}(a_i-2a_{i-1}-4\theta)-4\theta).
\end{align*}
Retain entries with \(g_{if}\ge1,\ d_{if}\ge\eta\).

\begin{inputclaim}[Bounds for the retained sums]\label{res:margin}
For each of the two families, with the sum restricted to the retained entries,
\begin{equation}\label{margin}
 \Gamma_i+a_i\epsilon\le W_i:=\sum_f d_{if}G_{if}\le a_i u^2/4.
\end{equation}
\end{inputclaim}
\begin{proof}
To see this, specialize the parameters to two
families. Since \(u\ge65,\ L\le2u^2\), we have
\[
 \theta^{-1}=11520Lu^8\le23040u^{10},\quad
 12e=12(2u+2)^{-20}\le\theta,\quad
 \eta=(2u+2)^{-154Ad-40}<e .
\]
In particular \(u^2\eta\le\epsilon\). The ceilings give
\[
 \epsilon/u\le\widehat\tau_l-\tau_l\le\epsilon/u+2\eta,\qquad
 2\epsilon\le\widehat\gamma_i-\gamma_i\le3\epsilon .
\]
Write \(S=\sum_f g_{if}d_{if}\) on the retained set. Entries with
\(g_{if}=0\) contribute nothing and at most \(A\le u\) others are lost,
each contributing at most \(u\eta\). Thus
\[
 \gamma_i+1/u-u^2\eta\le S\le u^2/4 .
\]
Since \(a_{i-1}\le a_i\epsilon/u^2\) and
\(\theta\le a_i\epsilon/(20u^2)\), for \(g=g_{if}\ge1\) we have
\[
 0<ga_i(1-12\epsilon/(5u^2))
 \le g(a_i-2a_{i-1}-8\theta)\le G_{if}\le ga_i .
\]
Hence the maximum defining \(G_{if}\) takes its positive branch, and
\[
 0\le S-W_i/a_i\le 12\epsilon S/(5u^2)\le3\epsilon/5 .
\]
Now \(1/u\ge7\epsilon\) and \(c_i+\theta\le4\theta\le a_i\epsilon\).
Consequently
\[
 (W_i-\Gamma_i)/a_i\ge(7-1-3/5-3-1)\epsilon
 =7\epsilon/5 ,
\]
which proves \eqref{margin}.
\end{proof}

\subsection{The finite collection of tests}\label{sub10part1}
For the rational data of Section~\ref{prsec} (Proposition~\ref{rat}), we specify the coordinates, orders and degree bounds in Proposition~\ref{length}.

Let \(D_0\le A\) be the number of rational coordinates. Take
\(M_0=\lceil u/\theta\rceil\) and \(B_0=(d-1)!(2dD_0 M_0+1)^d\).
Since \(D_0\le A\le u,\ d\le u,\ M_0\le u^{14}\),
\[
 B_0\le u^d(2u^{16}+1)^d\le u^{19d}<P_* .
\]

We use the grid of Lemma~\ref{grid} with bound \(B_0\).

Denote the coordinate projections in the families by \(l_{if}(X)\)
and the relations by \(\rho\). Introduce the graph
\[
 \Xi_i(X)=(X,\rho(X),(l_{jf}(X))_{jf},
             (\mathbf1_{j\le i}X)_{j=1,2},0).
\]
The five blocks are called \(X,Y,U,C,0_*\), respectively. The
\(U\)-coordinates have depth one and all others depth \(d\).
Write \(T_i\) for all vectors except copies \(C_j\) with \(j>i\),
and \(T_*=\{Y,0_*\}\) for the relation block and final vector.
At a prime \(p\nmid qM'\), take integer representatives \(z\)
of \(y_l/q^{e_l}\bmod p^d\). Then \(\rho(z)=0\bmod p^d\)
by clearing powers of \(q\). Set \(v_i=\Xi_i(z)\) in Witt coordinates.

Use formal expressions for subspaces of polynomials of weight
strictly less than a real number \(N_*\). Let \(T(v,S,a)\) mean
order on \(S\) at \(v\) strictly greater than \(aN_*\).
Let \(C(\omega,a)\) mean weighted degree strictly less than \(aN_*\)
for vector weights \(\omega\). Sums and intersections below refer to
subspaces. Keep the expressions themselves when applying a length,
even if two expressions happen to define equal subspaces.
Put
\begin{align*}
 S_i&=T(v_i,T_i,b_i),& O&=T(0,T_*,\theta),\\
 H_i&=\bigcap_{x\in\{0,\ldots,B_0\}^{D_0}}T(\Xi_i(x),T_i,2\theta),
 &D_{if}&=T(v_i,\{U_{if}\},\theta),\\
 L_i&=O+\sum_{j<i} K_j+H_i+O,\qquad
 &K_i&=C(\omega_i,\Gamma_i)\cap
 \bigcap_f\big(L_i+T(0,\{U_{if}\},G_{if}+\theta)\big).
\end{align*}
Here \(\omega_i\) uses \(\widehat\tau\) on \(X\) and its active
copies, zero on inactive copies, and one elsewhere. In \(L_i\)
start with \(O\), add preceding \(K_j\) in order, then \(H_i\)
and \(O\). The zero grid point may be repeated
as the initial term of \(H_i\).

\begin{inputclaim}[Prime and length construction]\label{length}
Given the initial data of Proposition~\ref{rat}, there exists a prime \(q\) as there with the following property.
For each subsequent choice of rational data there exist a prime \(p\)
and a scale \(N_*\) with
\[
 p>P_*,\qquad p\nmid qM',\qquad N_*\ge P_*,\qquad N_*^3\le p .
\]
For every lift \(z\) there exists a nonnegative function \(\ell\) on
ordered pairs of test expressions satisfying
\[
 \ell(A,C)\le\ell(A,B)+\ell(B,C),\qquad
 \ell(A,B+C)\le\ell(A,B)+\ell(A,C).
\]
For \(i=1,2\) it satisfies the following conditions.
\begin{enumerate}
\item Let \(\mathcal C\) be a nonempty list of the specified integer
centers and \(\varnothing\ne T\subseteq T_i\). Suppose that for every polynomial \(Q\),
\[
 \deg_{\rm wt} Q<(1+3e)N_*,\quad
 \min_{v\in\mathcal C}\nu_{T,v}(Q)>(c-b_i-2e)N_*
 \quad\Longrightarrow\quad Q(v_i)=0 .
\]
Then \(\ell(S_i,\bigcap_{v\in\mathcal C}T(v,T,c))\le\eta\).
\item For any polynomial \(F\),
\[
 F(v_i)\ne0,\quad
 F\cdot\{R:\deg_{\rm wt} R<3eN_*\}\subseteq K_i
 \quad\Longrightarrow\quad \ell(S_i,K_i)\ge1 .
\]
\item The arithmetic estimate for family \(i\) is
\[
 (W_i-\Gamma_i-2e)\ell(S_i,K_i)
 \le\sum_f d_{if}G_{if}\big(\ell(S_i,L_i)+\ell(S_i,D_{if})\big)+\eta .
\]
\end{enumerate}
\end{inputclaim}
Theorem~\ref{conclude258} proves the proposition.

\subsection{Upper bound}\label{sub10part2}
We apply Proposition~\ref{length} to the spaces in
Section~\ref{sub10part1} to show \(\ell(S_i,K_i)<1\) simultaneously
for \(i=1,2\).

Apply part 1 with \(O,D_{if}\) as the second argument, and with the pair \((S_2,S_1)\).
For \(D_{if}\) the center is \(v_i\) itself and the order threshold is
\((\theta-b_i-2e)N_*\). For \(O\) and \(S_1\), respectively, we have
\[
 \begin{aligned}
 v_i|_{T_*}&=0, &\theta-b_i-2e&\ge3e,\\
 v_2|_{T_1}&=v_1|_{T_1}, &b_1-b_2-2e&=0 .
 \end{aligned}
\]
Indeed \(\theta\ge12e\), and \(v_1,v_2\) differ only on \(C_2\).
If \(v_i|_T=v|_T\), then \(v_i-v\) has zero increments on \(T\).
Thus \(\nu_{T,v}(Q)>0\) implies \(Q(v_i)=0\), even when the
order threshold is zero.
For \(H_i\) use Lemma \ref{imagegrid} with
\(\theta' =0\) and gap \((2\theta-b_i-2e)N_*\):
the required degree comparison follows from \(b_i\le7e,\ 12e\le\theta,\ e\le1/12\), since
\[
 M_0(2\theta-b_i-2e)
 \ge (u/\theta)(2\theta-9e)\ge5u/4\ge u(1+3e).
\]

We have proved
\[
 \max\{\ell(S_i,O),\ell(S_i,D_{if}),\ell(S_i,H_i),\ell(S_2,S_1)\}
 \le\eta .
\]
Put \(r_i=\ell(S_i,K_i)+\eta\). The triangle inequality gives
\[
 \ell(S_2,K_1)\le\ell(S_2,S_1)+\ell(S_1,K_1)\le r_1 .
\]
Counting both occurrences of \(O\) in \(L_i\), subadditivity gives
\[
 \ell(S_i,L_i)
 \le2\ell(S_i,O)+\ell(S_i,H_i)+\sum_{j<i}\ell(S_i,K_j)
 \le3\eta+\sum_{j<i}r_j .
\]
By \eqref{margin} of Proposition~\ref{res:margin}, \(W_i-\Gamma_i-2e\ge a_i\epsilon/2\),
since \(4e\le a_1\epsilon\). Part 3 gives
\[
 \frac{a_i\epsilon}{2}\ell(S_i,K_i)
 \le W_i\left(4\eta+\sum_{j<i}r_j\right)+\eta .
\]
Here \(2W_i/(a_i\epsilon)\le u^2/(2\epsilon)=6u^4\)
and \(2/(a_i\epsilon)\le1/\theta\). Consequently
\[
 r_i\le8u^4\sum_{j<i}r_j+(32u^4+1+1/\theta)\eta .
\]
Set \(C=8u^4,\ D=(32u^4+1+1/\theta)\eta\) and
\(E_j=\sum_{1\le i\le j}r_i\). Then \(E_0=0\) and
\[
 E_j\le(1+C)E_{j-1}+D
 \quad\Longrightarrow\quad E_j\le D\sum_{v=0}^{j-1}(1+C)^v
 \qquad(1\le j\le2).
\]
In particular \(E_j+D\le(C+2)(E_{j-1}+D)\) since
\(E_{j-1}+CD\ge0\). As \(L\le2u^2\) and \(u\ge65\),
\[
 C+2\le u^5,\qquad
 D/\eta\le32u^4+1+23040u^{10}<u^{13}.
\]
Thus for either family
\[
 \ell(S_i,K_i)\le r_i\le E_2+D
 \le(C+2)^2D<u^{23}/P_*<1 .
\]

\subsection{Lower bound from a nonvanishing summand}\label{sub10part3}
To contradict Section~\ref{sub10part2} via Proposition~\ref{length}(2),
let \(\mathcal U_i\) be the new summand of family \(i\) in \eqref{null}.
Put \(m_i=\lfloor a_i N_*\rfloor,\ h_i=\theta+L\sum_{j>i}a_j\).
We prove
\[
 F_1,\ldots,F_{m_i}\in\mathcal U_i,\quad
 \deg_{\rm wt}R\le h_i N_*,\quad \deg_{T_i}R\le c_i N_*
 \quad\Longrightarrow\quad R\prod_{\nu=1}^{m_i} F_\nu\in K_i .
\]

Here \eqref{null} uses the rational coordinate data with bound \(u\).
The ordinary weight is at most \((u a_i+h_i)N_*<N_*\).
The \(\omega_i\)-weight is at most
\[
 \big(a_i(\gamma_i+\epsilon+3u\eta)+c_i\big)N_*
 <\Gamma_i N_*
\]
by the rounding bounds. It remains to check each retained entry.

Expand each factor using its membership for that entry in
\eqref{null}. Each term has a multiplier of weight at most \(u\)
and one of the following factors: a relation monomial of formal
weight in \([1,u]\), a previous new summand, or
\(\emb(l_{if})^{g_{if}}\). The total weight bound per expanded
factor is \(L\), even when a relation monomial is evaluated.
Thus \(L m_i+h_i N_*<N_*\). We use this bound also for each
of the following replacements.

If the accumulated formal weight of relation factors is greater
than \(3\theta N_*\), expand their monomial at the independent
relation vectors \(\mathbf Y\), using
\(\boldsymbol\rho(X)=\mathbf Y+(\boldsymbol\rho(X)-\mathbf Y)\).
Each term has either \(Y\)-weight greater than \(\theta N_*\)
or difference weight greater than \(2\theta N_*\), by homogeneity.

The former is in \(O\), the latter in \(H_i\). Indeed the differences
vanish on the graph, and their translated coordinates have order
at least their level weights on \(T_i\), by the increment argument
of Lemma \ref{imagegrid}. All multipliers preserve these orders.
For the total degree check, a formal factor of weight \(\lambda\)
split into weights \(\lambda_1+\lambda_2=\lambda\) contributes
at most \(\lambda_1+u\lambda_2\le u\lambda\) after substitution.
Thus every individual term still belongs to the ambient space.

For \(i=2\), if there are at least \(m_1\) previous factors, choose
\(m_1\) of them. Write the remainder apart from \(R\) as \(C(X)\).
Expand \(C\) at the copy \(\mathbf C_2\) in the Witt difference
\(\mathbf X-\mathbf C_2\). Terms of difference weight greater than
\(2\theta N_*\) belong to \(H_2\).

Each remaining coefficient depends
only on the inactive copy for \(T_1\), and the difference monomial
has \(T_1\)-degree at most \(2\theta N_*\). Including \(R\) gives
\(T_1\)-degree at most \(c_1N_*\) since \(c_1=c_2+2\theta\).
Its total weight is at most \(h_2N_*+Lm_2\le h_1N_*\)
by preservation of degree in the expansion. The first family assertion
puts these products in \(K_1\).

In all other cases the number of projection factors is at least
\(m_i-3\theta N_*-m_{i-1}\), with \(m_0=0\).
Their combined exponent \(v\) satisfies
\[
 v\ge g_{if}(a_i-3\theta-a_{i-1}-1/N_*)N_*
 >(G_{if}+3\theta)N_* .
\]
Indeed \(m_i>a_iN_*-1\) and \(m_{i-1}\le a_{i-1}N_*\).
Using the positive branch proved above, the difference between the
two bounds after division by \(N_*\) is exactly
\[
 g_{if}(a_{i-1}+\theta-1/N_*)+\theta>\theta ,
 \qquad 1/N_*\le\eta<\theta .
\]
Write \(l=l_{if}\), \(U=U_{if}\) for the depth-one coordinate and
\(B=X_{l,0}^{p^{d-1}}-U\). At each integer graph point \(y=\Xi_i(x)\),
Frobenius fixes \(\bar x_l\), so for Witt increments \(Z\),
\[
 B(y+Z)=Z_{l,0}^{p^{d-1}}-Z_U,\qquad \nu_{T_i,y}(B)=1.
\]
In \(\emb(l_{if})^v=(U+B)^v\) the terms with \(B\)-exponent
\(j>2\theta N_*\) therefore belong to \(H_i\). For the others,
\[
 v-j\ge v-2\theta N_*>(G_{if}+\theta)N_* ,
\]
so the factor \(U^{v-j}\) puts the product in
\(T(0,\{U_{if}\},G_{if}+\theta)\).
This concludes both steps of the induction.

Write \(V_i\) for the new summand of family \(i\).
Since \(\W'_0=0\) and \(\W'_i=\W'_{i-1}+V_i\), any \(F\in\W'_2\)
has a decomposition \(F=G_1+G_2\), \(G_i\in V_i\).
If \(F(z)\ne0\), choose \(i\) with \(G_i(z)\ne0\) and put \(G=G_i\).
Apply the assertion in this family with all factors equal to \(G\).
Indeed \(3e\le\theta\le\min(c_i,h_i)\).
Part 2 applied to \(G^{m_i}\) contradicts the upper bound.
This proves the implication from Proposition \ref{length} to Proposition \ref{rat}.

\section{Duality and the two dimension comparisons}\label{topic10}
The upper and lower bounds in Section~\ref{lengthsec} require opposite
estimates for the same relative dimension. We pass to annihilators and
compare their dimensions on a finite set of monomials.

\subsection{The comparison estimates and the choice of scale}\label{comparison}
We fix the normalization of the length in Section~\ref{lengthsec} and
separate the upper and lower comparisons from the arithmetic inequality.

We separate the numerical and algebraic part of Proposition \ref{length}
from the existence of a common realization of its estimates.
Keep \(P_*,e,u,J\) as in Section \ref{lengthsec}. Set \(C=7A\),
let \(b\) count all individual Witt coordinates of the graph, and put
\[
 a=2\left\lfloor\sqrt{\lfloor\log_2(6Cd)\rfloor+1}\right\rfloor+3,
 \quad A_0=da,\quad \epsilon_0=e/(2b),\quad \nu=\epsilon_0/A_0 .
\]
There are at most \(A+A+2A+2A+1\le C\) vectors, so \(1\le b\le Cd\).
With \(h_\beta\) the level of coordinate \(\beta\), put
\[
 \mathcal B=\frac12\prod_{\beta}\left[
 \frac{\exp(-A_0^2/(2(h_\beta+1)))}{8(h_\beta+1)}
 \left(\frac{\epsilon_0^2}{A_0}\right)^2\right] .
\]

\begin{lemma}[Lower bounds for the scale]\label{res:boxmass}
With \(\Delta\) as in the threshold,
\begin{equation}\label{boxmass}
 6b\le\exp((a-1)^2/4),\qquad
 \Delta\mathcal B\ge2,\qquad
 \Delta\ge320b^3 da E^2.
\end{equation}
\end{lemma}
\begin{proof}
For the first, \((a-1)^2/4>\lfloor\log_2(6Cd)\rfloor+1\).
In the product the reciprocal of each nonexponential factor is
\(128b^4E^4d^2a^2(h_\beta+1)\le128(Cd)^4 E^4d^3a^2\).
Also \(\sum_\beta 1/(h_\beta+1)\le C H_d\le C(\lfloor\log_2 d\rfloor+2)\)
by grouping consecutive dyadic intervals. Use \(\exp(x/2)\le2^x\)
for \(x\ge0\) and the exact formula for \(\Delta\).
The last bound follows already from four times the displayed
upper bound for the reciprocal, which occurs as a factor of \(\Delta\).
In particular \(\nu\Delta\ge1\) and \(5b\le\Delta\).
\end{proof}

\paragraph*{\normalfont\itshape Scale and admissibility.}
We choose the scale so that the two strict inequalities of
Section~\ref{lengthsec} survive rounding.

Put \(m_*=(P_*+1)\Delta^2\) and retain
\(\lambda=530(84d+94+\max(d,2000))\).

\begin{lemma}[Growth of the prime parameter]\label{res:choose}
If \(J\ge Q=(F+1)P_*\) and \(t=J^{1/\lambda}\), then
\begin{equation}\label{choose}
 t\ge(100m_*^3)^{200}3^{100d^2},\qquad
 5(2\log J+4)^d\le\sqrt t .
\end{equation}
\end{lemma}
\begin{proof}
By Section~\ref{sec5},
\[
 t\ge F^{1/\lambda}=(100m_*^3)^{200}3^{100d^2},\qquad
 x:=\frac{\log t}{4d}\ge25d\log3>25d,\qquad \lambda\le2^{21}d .
\]
Thus
\[
 \exp(x)\ge x^{12}/12!\ge7000x^3,\qquad
 2\log J+4\le2^{24}d^2x+4\le35000x^3\le\exp(3x/2).
\]
The middle inequality uses \(x^2\ge625d^2\); the last uses
\(\exp(x/2)\ge5\). Raise to \(d\) and use \(5\le\exp(dx/2)\).
In particular \(t\ge10^6(\max(d,2000)+1)^3\) since \(m_*\ge d+2000\).
\end{proof}

We record explicitly the admissibility conditions for the two families. On each active point \(v_i\) use numerators and exponents
\((y_l,e_l)\) on \(X\) and active copies, zero pairs on inactive copies,
the relation coordinates and terminal coordinate, and
\((w_{jf},e_{l_{jf}})\) on the level-zero variables of the two families.

At the origin and grid points use their integer coordinates with
all exponents zero. Assign vector bounds \(\tau^*\) equal to
\(\widehat\tau\) on \(X\) and both copies and one elsewhere.
Each numerator and exponent \((Y,D)\) satisfies
\[
 D\log q\le(\tau^*-\eta)J,\qquad F(h(Y)-D\log q)\le J .
\]
For the active points use
\(\widehat\tau_l-\tau_l\ge\epsilon/u\ge\eta\),
\(e_l\log q\le J/4\) and \(F\le Q\).
For grid values, a degree \(u\) polynomial has at most
\((u+1)^u\) terms, so
\[
 h(Y)\le J/Q+(u+1)\log((B_0+2)(u+1))\le J/F .
\]
Indeed \(B_0\le u^{19d}\) and
\((u+1)\log((B_0+2)(u+1))\le 100u^3<P_*-1\le J/F-J/Q\),
using \(d\le u,\ J\ge(F+1)P_*\).
Each retained entry satisfies \(2h(w_{if})\le J/2\le(1-\eta)J\);
the \(w_{if}\) are prime to \(q\) and pairwise coprime in a family.
All congruences lift the graph to precision \(p^d\) by the rational
equations. This describes the data supplied after \(q\) is chosen.

\paragraph*{\normalfont\itshape A sufficient pair of comparison estimates.}
One comparison bounds the length from above and the other detects a
nonvanishing value in Section~\ref{lengthsec}.

Use a change of thresholds \(D_e\) on formal expressions, preserving
the two operations and sending
\[
 T(v,S,x)\mapsto T(v,S,(1-e)x-e),\qquad
 C(\omega,x)\mapsto C(\omega,(1-e)x+e).
\]
Primes and scales must be chosen in the order of Proposition \ref{length}.
The following are sufficient conditions on a \emph{single} function
\(r\) for each lift, at a scale \(\sigma\ge m_*\) with \(\sigma^3\le p\).
Write \(N_0=\nu\sigma,\ N_*=(1-e)N_0\) and
\(\widehat r(A,B)=r(D_e A,D_e B)\).
Require nonnegativity, the triangle inequality and subadditivity
in the second argument for sums, as in Proposition \ref{length}.

\begin{enumerate}
\item[(U)] For the centers in part 1 of Proposition \ref{length}, suppose
weight \(<(1+e)N_0\) and orders on \(T\) greater than \(xN_0\)
at those centers force vanishing at \(v_i\).
Require
\[
 r\left(T(v_i,T_i,x'),\ \bigcap_v T(v,T,x+x'+e)\right)
 \le 5b/\sigma .
\]
\item[(L)] Suppose every polynomial of weight \(<N_*\) is a sum
of a member of \(K_i\) and a polynomial of weight \(<N_*\)
of full order \(>2eN_0\) at \(v_i\).
Require
\[
 \widehat r(S_i,K_i)\ge\mathcal B-(P_*+1)5b/\sigma .
\]
\item[(R)] For each of the two families require
\begin{align*}
 \big((1-e)(W_i-\Gamma_i)-e\big)\widehat r(S_i,K_i)
 &\le(1-e)\sum_f d_{if}G_{if}
 \big(\widehat r(S_i,L_i)+\widehat r(S_i,D_{if})\big)+1/m_* .
\end{align*}
\end{enumerate}
These are sufficient hypotheses, not consequences of the degree
bounds. The order threshold of the term
at \(U_{if}=0\) becomes
\((1-e)G_{if}+((1-e)\theta-e)\).
This explains the same multiplier \(1-e\) in the sum in (R).

\begin{lemma}\label{local:comparison}
Under these conditions \(\ell=\Delta\widehat r\) satisfies
Proposition \ref{length}.
\end{lemma}
\begin{proof}
We have \(P_*\le(1-e)(P_*+1)\Delta\le N_*\le\sigma\) by
\eqref{boxmass} of Lemma~\ref{res:boxmass}, and \(p>P_*\).
In (U) take \(x=(1-e)(c-b_i)-e,\ x'=(1-e)b_i-e\). Then
\[
 x+x'+e=(1-e)c-e,\quad
 x-(1-e)(c-b_i-2e)=e(1-2e)\ge0,
\]
and \((1+3e)(1-e)-(1+e)=e(1-3e)\ge0\). Thus
the premise of part 1 implies the polynomial hypothesis in (U).
Since \(\sigma\ge(P_*+1)\Delta^2\) and \(5b\le\Delta\),
\[
 \ell\left(S_i,\bigcap_v T(v,T,c)\right)
 \le\frac{5b\Delta}{\sigma}\le\frac1{P_*+1}<\eta .
\]

For part 2, let \(F_0(v_i)\ne0\) satisfy the multiplier hypothesis
and take \(G\) of weight \(<N_*\). In coordinates centered at \(v_i\), let \(I\) be the ideal of
monomials of weight \(>2eN_0\), \(a=F_0(v_i)\ne0\), \(W=1-F_0/a\).
The least variable weight is \(p^{1-d}\). Hence
\[
 m=\lfloor 2eN_0p^{d-1}\rfloor+1
 \quad\Longrightarrow\quad W^m\in I,\qquad
 F_0\left(a^{-1}\sum_{j=0}^{m-1}W^j\right)\equiv1\pmod I .
\]

Multiply the translated \(G\)
by this inverse, truncate and translate back to obtain \(H\) of
weight at most \(2eN_0\) with \(G-F_0H\) of full order
\(>2eN_0\) at \(v_i\). As \(2eN_0<3eN_*\), we have
\(F_0H\in K_i\) and the remainder has weight \(<N_*\).
Now (L) gives
\[
 \ell(S_i,K_i)\ge\Delta\mathcal B-
 (P_*+1)5b\Delta/\sigma\ge2-1=1.
\]
Finally multiply (R) by \(\Delta/(1-e)\).
The resulting loss \(e/(1-e)\le2e\) on the left and
\(\Delta/((1-e)m_*)\le1/P_*\) on the right give part 3.
\end{proof}

\paragraph{The common filtration to be constructed.}
The basic indices are pairs \(\beta=(l,h)\) of a vector
and a level. Two random coordinates per index, uniform jointly
modulo \(p^d\), are transformed at a center \(v\) by
\[
 (X_{\beta,0},X_{\beta,1})\longmapsto
 (X_{\beta,0}+v_l X_{\beta,1},X_{\beta,1}).
\]
The construction evaluates a lattice expression in filtration steps
attached to these transformed coordinates. To specify the expression,
write \([v,s,t;\alpha]\) for the step at \(\alpha\sigma\) for weights
\(s_\beta,t_\beta\) on the two components at level \(h_\beta\),
zero at other levels. With \(e_\beta\) the unit vector, form
\begin{align*}
 B_\beta(x)&=[0,e_\beta,e_\beta;x],\\
 M&=\bigwedge_\beta\big(B_\beta(A_0)\wedge[0,0,e_\beta;0]\big),\\
 V&=M\wedge\left([0,0,\mathbf1;\nu]\vee
          \bigvee_\beta B_\beta(A_0+\epsilon_0\nu)\right).
\end{align*}
Writing \(\widetilde\omega_\beta=\omega_l\) and
\(s_\beta=\mathbf1_{l\in T}\), the two atom expressions are
\[
 (M\wedge[v,s,0;A_0\textstyle\sum_\beta s_\beta-x\nu])\vee V,
 \qquad
 (M\wedge[0,0,\widetilde\omega;x\nu])\vee V .
\]
Polynomial sums correspond to lattice meets and intersections to
joins. Let \(r\) be the relative dimension of the resulting
ordered pair. The sections below develop (U), (L)
and (R) for these data under the hypotheses summarized in
Section \ref{status73}.
Sections~\ref{grade11} and~\ref{common258} give the two dimension comparisons. Section~\ref{common257} supplies the arithmetic evaluation. Equations \eqref{boxmass} and \eqref{choose} of Lemma~\ref{res:choose} verify
numerical prerequisites only.

\subsection{Duality and the comparison of dimensions}\label{dualsec}
On passing to annihilators, the inequalities of Section~\ref{comparison} then
become inequalities for dimensions of intersections and sums.

We give the polynomial part of (U) and (L), and specify which
properties of the filtered modules would suffice to finish them.
Here \(n_l\) is the depth of vector \(l\). In the dual polynomial
ring use the weights
\[
 \deg^\vee Z_{lh}=p^{-h},\qquad
 \deg X_{lh}=p^{h+1-n_l}
\]
on the dual and original variables respectively. Subscripts on
degrees restrict the sum to the indicated vectors.

\begin{lemma}[Truncated duality]\label{duality}
For \(0<H\le p\) put
\[
 P_H=\langle X^\alpha:\deg X^\alpha<H\rangle_K,\qquad
 J_H^\vee=\langle Z^\beta:\deg^\vee Z^\beta\ge H\rangle_K.
\]
There are linear isomorphisms \(K[Z]/J_H^\vee\simeq P_H^*\) and
polynomials \(E_v\in K[Z]\), independent of \(H\), with \(E_v(0)=1\),
such that
\begin{align*}
 \{P\in P_H:\nu_{T,v}(P)>x\}^{\perp}
 &=\pi_H\bigl(E_v\langle Z^\beta:\deg_T^\vee Z^\beta\le x\rangle_K\bigr),\\
 \{P\in P_H:\deg_\omega P<x\}^{\perp}
 &=\pi_H\bigl(\langle Z^\beta:\deg_\omega^\vee Z^\beta\ge x\rangle_K\bigr).
\end{align*}
Here \(\pi_H:K[Z]\to P_H^*\) is the quotient map followed by the
indicated isomorphism.
\end{lemma}
\begin{proof}
Witt addition defines the associative, commutative convolution
\[
 (f*g)(P)=(f\otimes g)(P(X+Y)).
\]
For a vector of depth \(n\) set
\[
 D_{h,j}(P)=[X_h^{p^j}]P,\qquad Z_h\longmapsto D_{0,n-1-h},
\]
with all other exponents zero. Extend the map multiplicatively for
convolution.

The cyclic argument of Section \ref{elimsec} gives
\(D_{h,j}^{*p}=D_{h+1,j}\), with zero beyond the last level:
extract the coefficient of \(u^{p^{j+1}}\) after identifying
the \(p\) increments \(V^h[u]\). The only fixed exponent tuple
has all entries \(p^j\); all others cancel.

In weight \(<p\), write the exponent of \(Z_h\) in base \(p\).
Its digit at \(i\) contributes that many copies of \(D_{i,n-1-h}\),
where \(i\le h\) since the exponent is \(<p^{h+1}\).
Thus the resulting products are indexed bijectively by monomials
in the original variables of weight \(<p\): send this digit to
position \(n-1-h\) in the exponent of \(X_i\).

Indeed a digit at position \(j\) there has \(i+j<n\).
The correspondence preserves each vector weight separately.
For a product with assigned exponents \(a_i\) in the original
variables, evaluation on a monomial of ordinary degree greater
than \(\sum_i a_i\) is zero, since every addition polynomial has
zero constant term.

At equality only linear terms contribute. Write
\(a_i=\sum_j d_{ij}p^j\), \(0\le d_{ij}<p\). For a monomial
\(X^c\) of the same ordinary degree the linear terms give
\[
 \left(\mathop{*}_{i,j}D_{i,j}^{*d_{ij}}\right)(X^c)
 =\prod_i\left[\prod_{j,r}u_{ijr}^{p^j}\right]
          \left(\sum_{j,r}u_{ijr}\right)^{c_i}
 =\mathbf1_{c=a}\prod_{i,j}d_{ij}! ,
\]
where \(1\le r\le d_{ij}\) and empty products equal one.
Indeed the total exponent for each \(i\) forces \(c_i=a_i\).
In characteristic \(p\),
\[
 \left(\sum_{j,r}u_{ijr}\right)^{a_i}
 =\prod_k\left(\sum_{j,r}u_{ijr}^{p^k}\right)^{d_{ik}}.
\]
Since \(d_{ik}<p\), no variable receives a carry. The \(d_{ik}\)
factors of size \(p^k\) must occupy the \(d_{ik}\) prescribed positions
bijectively. The diagonal coefficient is therefore a unit in \(K\).
Applying this calculation to each vector proves triangular
invertibility within every vector multidegree.

Take \(E_v\) representing evaluation at \(v\) for \(H=p\).
Its constant term is one by testing the constant polynomial.
The grading makes the representation compatible with smaller cutoffs.
Convolving with evaluation extracts the indicated coefficients after
translation, and these functionals span the annihilator of their
common kernel. The weighted-degree assertion follows by taking the
complementary multidegrees.
\end{proof}

\begin{lemma}[Point identity]\label{pointid}
Under the polynomial hypothesis in (U), with \(H=(1+e)N_0\),
\[
 E_{v_i}=\sum_v E_v f_v+g,\qquad
 \deg_T^\vee f_v\le xN_0,\qquad
 g\in J_H^\vee .
\]
\end{lemma}
\begin{proof}
Here \(H\le p\) by \(A_0\ge3,\ \nu=e/(2bA_0)\) and
\(\sigma^3\le p\). Let \(U_v\subseteq P_H\) be the order spaces in (U).
Dualizing \(P_H/(\bigcap_v U_v)\hookrightarrow\bigoplus_v P_H/U_v\)
gives
\[
 \pi_H(E_{v_i})=\operatorname{ev}_{v_i}\in
 \left(\bigcap_v U_v\right)^\perp=\sum_v U_v^\perp .
\]
Apply Lemma~\ref{duality} and lift modulo \(J_H^\vee\).
\end{proof}

\paragraph*{\normalfont\itshape Sufficient properties of a graded realization.}
We isolate the dimension and compatibility properties needed to recover the
two bounds in Section~\ref{comparison}.

The following hypotheses separate the representation problem from
the deductions. Use lattices with a monotone
modular dimension \(d_0\), vanishing at zero, and write
\[
 r(A,B)=d_0(A)-d_0(A\wedge B).
\]
Here \(A,B\) stand for the lattice evaluations of the test expressions.
Monotonicity gives nonnegativity. The inequality
\[
 d_0(A\wedge B)-d_0(A\wedge B\wedge C)
 \le d_0(B)-d_0(B\wedge C)
\]
follows by taking the join of \(A\wedge B\) with \(B\wedge C\)
inside \(B\). This proves the triangle inequality and also gives
\(r(A,B\wedge C)\le r(A,B)+r(A,C)\), by applying the same
argument inside \(A\). Recall the reversal of sums and meets.

Write \(D=\epsilon_0 N_0\); then \(2bD=eN_0\) and
\(D=e^2\sigma/(4b^2da)\ge80b\) by \eqref{boxmass}.
Consider a second module with graded pieces indexed by
\(t\in\mathbb N^b\), and put \(w_T(t)=\sum_{\beta:\,l_\beta\in T}
 t_\beta/p^{h_\beta}\), writing \(w(t)\) for the full weight.
Let \(G(S)\) denote the sum of the pieces in \(S\), and use
\(G(\text{condition})\) for the corresponding set.

We require a polynomial action \(\rho\) in which each dual monomial
shifts every vector weight by its own vector weight. Let
\(\Lambda(A)\) be the lifted subspace of an expression and
\(\mathcal C(A)\) its second evaluation, taking sums of polynomial
spaces to intersections and intersections to sums.
The precise estimates needed in this argument are as follows.
\begin{enumerate}
\item Relative dimensions change by at most \(1/(4\sigma)\)
under \(\Lambda\) for the pairs used below. In the second module
write \(r'\) for relative dimension and \(d'\) for dimension.
Require \(\mathcal C(A)\subseteq\Lambda(A)\), with
\(r'(\Lambda(A),\mathcal C(A))\le 5b\,s(A)/\sigma\)
for an expression with \(s(A)\) atoms, improved to
\((18b/5+3/4)/\sigma\) for one order atom.
\item For a fixed subspace \(V'\) between \(G(w\ge(1+e)N_0)\)
and \(G(w\ge N_*)\), use
\[
 \mathcal C(T(v,T,x))=V'+\rho(E_v)
 G\left(w_T(t)-b_T(D-6)\le xN_0\right),
\]
where \(b_T\) counts the individual coordinates over \(T\).
Require \(\mathcal C(C(\omega,x))\subseteq
G(w_\omega\ge(x-e)N_0\ \text{or}\ w\ge N_*)\), with
\(w_\omega=\sum_\beta\omega_{l_\beta}t_\beta/p^{h_\beta}\).
\item For \(h=\lceil N_0\rceil\) use coefficient maps \(\pi_\alpha\)
that vanish on pieces of vector weights different from those of
\(\alpha\). For \(\deg^\vee\alpha\le h\) require
\[
 \pi_\alpha\rho(Z_\beta)=
 \begin{cases}\pi_{\alpha-\mathbf e_\beta}&\alpha_\beta>0,\\
 0&\alpha_\beta=0.\end{cases}
\]
Define the box \(B=G(D+3\le t_\beta/p^{h_\beta}<2D+3
\text{ for all }\beta)\).
For \(U\subset B\) killed by every \(\pi_t\) indexed by the box,
require \(d'(B)-d'(U)\ge\mathcal B-3b/(2\sigma)\).
This last estimate combines the shortness and kernel bounds. Dimensions are required to obey the usual
image and kernel identity for the action maps.
\end{enumerate}
The dual polynomials in this list must be compatible with the action.
Lemma \ref{duality} alone does not provide the module.

\begin{proof}[Deduction of (U)]
Set \(T'=T_i\). For a graded piece indexed by \(t\) in the target
order condition, take a monomial \(Z^\alpha\) of \(f_v\) in
Lemma~\ref{pointid}. Every piece \(t'\) in its image under
\(\rho(Z^\alpha)\) satisfies, since \(T\subseteq T'\),
\begin{align*}
 w_T(t')&=w_T(t)+w_T(\alpha)
 \le w_{T'}(t)+xN_0\le(x+x')N_0+b(D-6),\\
 w_T(t')-b_T(D-6)&\le(x+x')N_0+(b-b_T)(D-6)\le(x+x'+e)N_0 .
\end{align*}
Thus \(\rho(f_v)\) takes the indicated pieces into the permitted
pieces at \(v\) before multiplication by \(\rho(E_v)\).
Since \(g\in J_{(1+e)N_0}^\vee\), its image lies in
\(G(w\ge(1+e)N_0)\subseteq V'\).

Thus the second evaluation of the target is contained in the sum
of the second evaluations for the centers. This sum lies in the
lift of the right-hand expression in (U). Applying part 1 contributes
at most \((18b/5+3/4+1/4)/\sigma\le5b/\sigma\).
\end{proof}

\begin{proof}[Deduction of (L)]
Let \(A=D_e S_i,\ K'=D_e K_i\). Set
\(U=B\cap\rho(E_{v_i})^{-1}\mathcal C(K')\).
On \(B\),
\begin{align*}
 w_{\rm all}&\le b(2D+3)\le2eN_0<N_*,\\
 w_{T_i}-b_{T_i}(D-6)&\le b(D+9)\le eN_0\le((1-e)b_i-e)N_0 .
\end{align*}
Hence the image of \(B\) lies in \(\mathcal C(A)\).

Let \(D_{\rm tr}\) here denote the finite-dimensional scalar
space of dual polynomials modulo weight \(\ge N_*\).
Use the monomial basis of \(D_{\rm tr}\). Write \(H_*\) for the common
target of the coefficient maps, and form the column map
\[
 \Pi=(\pi_\alpha)_{\deg^\vee\alpha<N_*}
     \colon M_2\longrightarrow D_{\rm tr}\otimes H_* ,
\]
where \(M_2\) is the second module. The tensor notation
means a finite direct sum of copies of \(H_*\). For a scalar
subspace \(L\subset D_{\rm tr}\), \(L\otimes H_*\) means the image
of a matrix whose columns are a basis of \(L\), acting by
scalar blocks.

Changing the basis gives the same image by
invertibility. This operation preserves sums and intersections:
extend a basis of \(L\cap L'\) separately to bases of \(L,L'\),
then extend their union to an ambient basis. The assertion
reduces to coordinate subobjects. In particular the zero
space gives the zero subobject.

These facts also hold over
the algebraic closure after extending scalar spaces, since
the same basis calculations remain invertible.

Write \(m_g\) for truncated multiplication by \(g\) on \(D_{\rm tr}\).
The coefficient rule, with \(N_*\le h\), gives
\[
 \Pi\rho(g)=(m_g\otimes1)\Pi .
\]
Indeed for a generator the component with index \(\alpha\) selects
the preceding component \(\alpha-\mathbf e_\beta\), or zero.
Apply this repeatedly and take linear combinations.
For every test expression \(E\) occurring in \(K_i\) we have
\[
 \Pi\mathcal C(D_e E)\ \le\ E^\perp\otimes H_* ,
\]
where the annihilator uses Lemma \ref{duality} at cutoff \(N_*\).
For an order atom of original threshold \(x\), the input
pieces before multiplication by \(E_v\) satisfy
\[
 w_T\le ((1-e)x-e)N_0+b_T(D-6)\le xN_* .
\]
The vector weight restriction on \(\pi_\alpha\) gives the
same upper bound on all surviving indices, and \(\Pi V'=0\).
Now apply the multiplication identity and the first
annihilator formula. For a degree atom the bound on
surviving indices is \(w_\omega\ge((1-e)x+e-e)N_0=xN_*\),
giving the second formula.

For an intersection add the
two images. For a sum the image of the meet is contained
in the meet of the images. These are the required inclusions
by the two annihilator rules.

Consequently \((m_{E_{v_i}}\otimes1)\Pi U\)
lies in \(K_i^\perp\otimes H_*\). By the full-weight bound
on the box, \(\Pi U\) is supported in weights at most
\(2eN_0\), so the same multiplied image also lies in
the tensor of the annihilator of full order \(>2eN_0\)
at \(v_i\).

The hypothesis of (L) says the two scalar
annihilators intersect in zero. Hence the multiplied
image vanishes. Since \(E_{v_i}\) has constant term one,
\(m_{E_{v_i}}\) is invertible by a finite geometric series,
and \(\Pi U=0\). Every box index has weight \(<N_*\),
so every required \(\pi_t\) kills \(U\).
By part 3 and the image and kernel identity,
\[
 r'(\mathcal C(A),\mathcal C(K'))\ge d'(B)-d'(U)
 \ge\mathcal B-3b/(2\sigma).
\]
Let \(s_i\) count the atoms of \(D_e K_i\), with repetitions.
Put \(g_0=(B_0+1)^{D_0}\le u^{20dA}\). Including the repeated
origin of the grid, the two occurrences of \(O\) and the order
atom of each retained entry gives
\[
 s_1\le1+u(g_0+4),\qquad s_2\le1+u(g_0+4+s_1).
\]
Hence \(s_1+s_2\le20u^{20dA+2}<P_*=(2u+2)^{154Ad+40}\).
Replace \(\mathcal C(A)\) by the larger \(\Lambda(A)\), then
use the triangle inequality through \(\Lambda(K')\).
The loss is at most \(5bP_*/\sigma+1/(4\sigma)\) by part 1.
Together these errors are at most \(5b(P_*+1)/\sigma\), as required.
\end{proof}

\subsection{Coefficient maps and the dimension of the box}\label{ressec}
We compute the dimension retained by the coefficient maps of
Section~\ref{dualsec}. The last shift requires a separate estimate.

This subsection proves the coefficient assertions of Section \ref{dualsec}
from the triangular action and reduces the dimension
estimate to bounds for a single shift at a time. We use a finite
grading, or a grading of bounded support, with commuting coordinate
projections and additive dimension on direct sums.
Write
\[
 \rho(Z_\beta)=\nu_\beta+R_\beta .
\]
Assume the \(\nu_\beta\) and the components of the \(R_\beta\)
all commute. The former shift by one in coordinate \(\beta\).
Each component of \(R_\beta\) shifts by a nonnegative multi-index
supported on strictly higher levels of the same vector and of
dual weight \(p^{-h_\beta}\). These are the structural hypotheses
on the action. Section~\ref{ah11} constructs the shifts and
Section~\ref{common258} applies them to these flags.

\paragraph*{\normalfont\itshape A triangular formula.}
We order the coefficients so that the maps of Section~\ref{dualsec} act
triangularly.

Put \(H_\beta=p^{h_\beta}h,\ h=\lceil N_0\rceil\) and let
\(P_{\beta,v}\) project onto \(t_\beta=v\).
Use central indeterminates \(z_\beta\) and form
\[
 F_\beta(z)=\sum_{v=0}^{H_\beta}
 (z_\beta-R_\beta)^v\nu_\beta^{H_\beta-v}P_{\beta,v}.
\]
Apply the factors in increasing order of level (the first applied
factor is rightmost in the product). Write \(\pi_\alpha\) for the
coefficient of \(z^\alpha\) in the resulting operator polynomial.
Every nonzero term at a given step consumes \(v\) units of that
coordinate, records \(j\) as a power of \(z_\beta\), and passes
the weight of \(v-j\) units to later coordinates.

The power of
\(\nu_\beta\) brings the processed coordinate to \(H_\beta\).
No subsequent step changes it. Conservation of weight for each
vector therefore gives the degree assertion in Section \ref{dualsec}.

To prove the coefficient identity commute \(\rho(Z_\beta)\) through
all earlier factors, possible since none of their slice coordinates
is changed by it. The equality
\(P_{\beta,v}\nu_\beta=\nu_\beta P_{\beta,v-1}\), with the negative
slice zero, gives a telescoping sum. Put \(H=H_\beta,\ A=z_\beta-R_\beta,\ D_v=A^v\nu_\beta^{H-v}P_{\beta,v}\). Keeping the projections
on the right, we have
\[
 D_0\nu_\beta=0,\qquad
 D_{v+1}\nu_\beta=A^{v+1}\nu_\beta^{H-v}P_{\beta,v}=AD_v
 \quad(0\le v<H).
\]
Consequently \(F_\beta\nu_\beta=AF_\beta-AD_H\).
The operator \(R_\beta\) commutes with all these projections
because its shifts leave the \(\beta\)-coordinate unchanged.
It also commutes with \(\nu_\beta\) and \(A\). Thus
\[
 F_\beta(z)\rho(Z_\beta)-z_\beta F_\beta(z)
 =-(z_\beta-R_\beta)^{H+1}P_{\beta,H}.
\]
In this last term the choice of \(j\) powers of \(z_\beta\)
records weight \(jp^{-h_\beta}\) and shifts the unprocessed
coordinates by weight \((H+1-j)p^{-h_\beta}\). At any subsequent
slice \(v\) of index \(\gamma\), the unprocessed weight drops by
\(vp^{-h_\gamma}\) and increases by \((v-i)p^{-h_\gamma}\)
if \(z_\gamma^i\) is selected.

This exactly compensates the increment
in recorded weight. Slices outside the summation range give
zero. With no coordinates left, every surviving error monomial
therefore has weight at least
\((H+1)p^{-h_\beta}=h+p^{-h_\beta}>h\).
Extracting coefficients proves the identity through weight \(h\),
including the endpoint.

Let \(D_*=\prod_\beta\nu_\beta^{H_\beta}\). On a piece \(t\) of the
box one has \(t_\beta\le H_\beta\), since \(2D+3\le N_0\).
Every nonzero correction shift increases the ordinary sum of indices
strictly compared with the number of units passed forward, since
target levels are strictly higher. Thus a contribution to
\(\pi_\alpha\) on piece \(t\) requires \(\sum\alpha_\beta\ge\sum t_\beta\),
with equality only if \(\alpha=t\) and no corrections occur.

The diagonal map is \(\prod_\beta\nu_\beta^{H_\beta-t_\beta}\).
Suppose \(U\) is killed by all box coefficients. Project onto a
piece \(t\) of minimal index sum among those still present.
The image is killed by the diagonal map and hence by \(D_*\).
Apply the same argument to the kernel of this projection, successively
removing all pieces. Rank additivity gives
\[
 d'(U)\le\sum_{t\ {\rm in\ box}}d'(G(\{t\})\cap\ker D_*)
 = d'(B\cap\ker D_*),
\]
since \(D_*\) shifts distinct grades to distinct grades.
This establishes the coefficient construction
without requiring a choice of a basis in any individual piece.

\subsubsection{Gaussian estimates}\label{sub13part2}
We estimate the mass lost at the boundary of the box in
Section~\ref{dualsec}.

Set \(A'=da\sigma,\ R_0=\sigma^2\).
Take independent pairs \((X_\beta,Y_\beta)\), all entries independent
centered normals of variance \(v_\beta=(h_\beta+1)\sigma^2\).
Use the region
\[
 \mathcal D=\bigcap_\beta
 \{A'\le X_\beta+Y_\beta<A'+D,\ 0\le Y_\beta<R_0\},
 \qquad y_\beta=A'+D-X_\beta .
\]
Write \(f_\beta\) for the corresponding one-dimensional density and put
\[
 v=\prod_\beta (D-6)D f_\beta(A') f_\beta(2D).
\]
We claim
\begin{align}
 2\mathcal B\le v&\le
 \Pr(\mathcal D,\ D+6\le y_\beta<2D\ \forall\beta),\label{inner}\\
 \Pr(\mathcal D,\ D\le y_\beta-h\mathbf1_{\beta\in I}
             \le2D+6\ \forall\beta)&\le3v,\label{outer}\\
 \Pr(\exists\beta:Y_\beta\ge R_0)&\le1/\sigma .\label{tails}
\end{align}
For \eqref{inner}, at each allowed \(X_\beta\) the interval of
\(Y_\beta\) has length \(D\) and lies in \([0,2D]\) up to endpoints.
The \(X_\beta\)-interval lies in \([0,A']\). The density decreases
on the positive axis. For the first inequality use
\(D\ge80b,\ D/\sigma=\epsilon_0^2/(da)\le1/192\) and
\[
 \frac{1-6/D}{2\pi}\exp(-2D^2/v_\beta)\ge1/8,
\]
which follows from \(\pi<22/7\) and \(\exp(-x)\ge1-x\).
For \eqref{outer}, the \(X_\beta\)-interval has length \(D+6\)
and lower endpoint at least \(A'-2N_0>0\), since
\(D+6+h\le2N_0\). Bound its density by \(f_\beta(A'-2N_0)\)
and that of \(Y_\beta\) by \(f_\beta(0)\). The logarithm of the
ratio of this product bound to \(v\) is at most
\[
 b\left(\frac{12}{D-6}+
 \frac{2A'N_0+2D^2}{\sigma^2}\right)<1
\]
since \(2bA'N_0=e\sigma^2,\ D^2\le A'N_0,\ e\le1/4\).
This proves \eqref{outer}. Finally the sum of the variance bounds
is at most \(bd/\sigma^2\le1/\sigma\), proving \eqref{tails}.
Also the probability that a sum of any nonempty subset of the
\(X_\beta\) lies in an interval of width \(w\) is at most
\(2w/(5\sigma)\), by the normal density bound.

\paragraph*{\normalfont\itshape Accumulation of the kernel losses.}
Let \(B_I\) use the intervals of \(B\) shifted by \(h\) for \(\beta\in I\)
in the normalized coordinates \(t_\beta/p^{h_\beta}\). Suppose the inner
Gaussian region in \eqref{inner} (Section~\ref{sub13part2}) lifts into \(B\)
without loss of dimension, and for \(\beta\notin I\) suppose
\begin{align*}
 d'(B_I\cap\ker\nu_\beta^{H_\beta})
 &\le\exp(-(a-1)^2/4)
 \Pr(\mathcal D,\ D\le y_\gamma-h\mathbf1_{\gamma\in I}
                     \le2D+6\ \forall\gamma)\\
 &\qquad+\Pr(\exists\gamma:Y_\gamma\ge R_0)+1/(2\sigma).
\end{align*}
The inner
inclusion corresponds to an error at most three in each normalized
coordinate. Section~\ref{gausssplit11} bounds the kernel of each shift, and Section~\ref{grade11} proves the inner inclusion.
By \eqref{boxmass} and \eqref{outer}--\eqref{tails}, each loss is at
most \(v/(2b)+3/(2\sigma)\).
The factor \(\nu_\beta^{H_\beta}\) maps \(B_I\) into
\(B_{I\cup\{\beta\}}\). Following any ordering of the \(b\) factors,
the drop in dimension of the successive images is at most the sum
of these kernel bounds. Thus
\[
 d'(B)-d'(U)\ge d'(D_*B)\ge
 v-b\left(\frac{v}{2b}+\frac{3}{2\sigma}\right)
 \ge\mathcal B-\frac{3b}{2\sigma}.
\]
This proves the reduction. The Gaussian inequalities are
estimates for the stated probability law. Identifying this law with
the dimensions of the filtered modules uses
Lemma~\ref{exact256} and Section~\ref{common258}.

\section{Transfer of the arithmetic inequality}\label{arithtransfer}
We transfer the arithmetic inequality to the graded spaces of
Section~\ref{dualsec}, keeping track of repeated occurrences of each
subspace.

We now reduce (R) to inequalities for a second lattice and a finite
comparison of dimensions. The distinction between the two lattices
is essential. Only the second lattice carries the arithmetic functions
used below. Put
\[
 m=m_*,\qquad w=35m^3,\qquad \delta=\frac1{1200m^6},
 \qquad \tau=w\delta .
\]
Fix a family \(i\). Write
\[
 c_f=(1-e)d_{if}G_{if},\quad C'=\sum_f c_f=(1-e)W_i,\quad
 \gamma=(1-e)\Gamma_i+e .
\]
We use \(m\nu\ge1\). By \eqref{margin},
\[
 0\le\Gamma_i\le W_i\le a_2u^2/4
 =u^2/(16L)<1,\qquad 0\le C',\gamma<1\le m^2 .
\]

\subsection{The arithmetic hypotheses}\label{sub14part1}
The arithmetic estimate in Proposition~\ref{length}(3) of Section~\ref{lengthsec} reduces to the following local inequalities.

Use the transformed thresholds \(D_e\). Let \(d_{\rm a}\) be a
monotone modular dimension on the auxiliary lattice and put
\(r_{\rm a}(X,Y)=d_{\rm a}(X)-d_{\rm a}(X\wedge Y)\).
In both lattices a sum is evaluated by a meet and an intersection
by a join. Denote the auxiliary evaluations by
\[
\begin{array}{c|ccccc}
 \text{expression before }D_e&S_i&K_i&L_i&D_{if}&T(0,\{U_{if}\},G_{if}+\theta)\\
 \hline
 \text{value}&S&K&P_f&D_f&O_f\\
 \text{mark}&i&0&0&i&0
\end{array}
\]
Here mark \(i\) distinguishes the active point, and mark \(0\)
uses the small points. The comparison with \(d_0\) forgets the mark.
For each elementary condition with underlying element \(Y\), use
the expansion
\[
 B(Y)=(M\wedge Y)\vee V,\qquad V\le M.
\]
Thus \(D_f=B(Y_f),\ O_f=B(Y'_f)\) for the two order conditions
and the degree condition is \(B(Z)\). The two order parameters are
\((1-e)\theta-e\) and \((1-e)\theta-e+(1-e)G_{if}\).
The formula for \(K_i\) gives
\[
 P_f\wedge O_f\le K,\quad S,K\le M,\quad
 (S\vee K)\wedge Z\le M\wedge Z\le B(Z)\le K .
\]

Here are the precise estimates needed from the auxiliary construction.
Write \(s(X)\) for the number of atoms of the expanded expression
representing \(X\), counting repetitions. Assume each of the pairs
\[
 (S,K),\quad (P_f,O_f),\quad (M\wedge Y_f,V),\quad (M,Y'_f)
\]
has combined size at most \(w\). In the following inequalities
we use expressions and their subexpressions with the indicated
marks, of size at most \(w\). For each mark \(j\) assume a function
\(\Psi_j\) and a common nonnegative function \(I\) satisfying
\begin{align}
 \Psi_j(X)&\le\delta,\qquad
 \Psi_j(A)\ge-\delta\quad\text{for each compatible atom }A,
 \label{psibounds}\\
 \Psi_j(X)+\Psi_j(Y)+I(X,Y)
 &\le\Psi_j(X\vee Y)+\Psi_j(X\wedge Y)+\delta .
 \label{psijoin}
\end{align}
Compatibility is required for the lower estimate. All atoms of
\(S,D_f\) must be compatible with \(i\), all those of \(K,P_f,O_f\)
with \(0\). Common bounding atoms may be compatible with both.
Assume local functions \(\lambda_f\) satisfying
\begin{align*}
 \lambda_f(X,Y)&\le\nu c_f r_{\rm a}(X,Y),&
 \lambda_f(Y_f,Y'_f)&\le\delta,\\
 \lambda_f(X,Z')&\le\lambda_f(X,Y)+\lambda_f(Y,Z'),\\
 \lambda_f(X\vee Y,Z')&\le\lambda_f(X,Z')+\lambda_f(Y,Z')+I(X,Y),\\
 \lambda_f(Z',X\wedge Y)&\le\lambda_f(Z',X)+\lambda_f(Z',Y)+I(X,Y).
\end{align*}
Finally the required global estimate at this pair is
\begin{equation}\label{globalarith}
 \nu(C'-\gamma)r_{\rm a}(S,K)
 \le\sum_f\lambda_f(S,K)-\Psi_i(S)-\Psi_0(K)+\delta .
\end{equation}
The inclusion involving \(Z\) above verifies its degree condition.
The coordinate bounds on \(S\) follow from \(S\le M\) whenever
\(M\) is the meet of the bounding conditions.

\subsection{Propagation from atoms}\label{sub14part2}
We extend the bounds on individual subspaces to the sums and intersections
of Section~\ref{lengthsec}.

For a compatible expression of size \(s\le w\),
\[
 \Psi_j(X)\ge-(3s-2)\delta .
\]
Indeed the atom case is \eqref{psibounds}. If its operands have
sizes \(s_1,s_2\), bound the other operation on the same operands
above by \(\delta\) in \eqref{psijoin} and discard \(I\ge0\).
The loss is
\((3s_1-2)+(3s_2-2)+2=3s-2\).
Consequently for compatible \(X,Y\) of total size at most \(w\),
\[
 I(X,Y)\le(3s(X)+3s(Y)-1)\delta\le3\tau .
\]
Here both operations were bounded above by \(\delta\).
The same lower estimates with separate marks give
\(-\Psi_i(S)-\Psi_0(K)+\delta\le3\tau\).

\begin{lemma}\label{local:transfer}
Under the arithmetic hypotheses,
\[
 (C'-\gamma)r_{\rm a}(S,K)
 \le\sum_f c_f\big(r_{\rm a}(S,P_f)+r_{\rm a}(S,D_f)\big)
 +14m\tau/\nu .
\]
\end{lemma}
\begin{proof}
Fix \(f\), suppress its index on \(\lambda\), and set
\(X=M\wedge Y_f,\ X'=M\wedge Y'_f\).
By the dimension bound \(X\le Y\Rightarrow\lambda(X,Y)\le0\). Thus
\begin{align*}
 \lambda(D_f,O_f)
 &\le\lambda(X,O_f)+\lambda(V,O_f)+I(X,V)\\
 &\le\lambda(X,X')+3\tau\\
 &\le\lambda(X,M)+\lambda(X,Y'_f)+6\tau\\
 &\le\lambda(X,Y_f)+\lambda(Y_f,Y'_f)+6\tau
 \le7\tau .
\end{align*}
The second line uses \(V,X'\le O_f\). The third uses the small
mark on \(M,Y'_f\), whereas the first uses the active mark on \(X,V\).
Next \(P_f\wedge O_f\le K\) gives
\begin{align*}
 \lambda(S,K)&\le\lambda(S,P_f\wedge O_f)\\
 &\le\lambda(S,P_f)+\lambda(S,O_f)+3\tau\\
 &\le\lambda(S,P_f)+\lambda(S,D_f)+10\tau\\
 &\le\nu c_f\big(r_{\rm a}(S,P_f)+r_{\rm a}(S,D_f)\big)+10\tau .
\end{align*}
Sum in \eqref{globalarith}, use \(10m+3\le14m\) and divide by \(\nu>0\).
\end{proof}

\subsection{The finite dimension comparison}\label{sub14part3}
We compare the two dimensions in Section~\ref{dualsec} before normalizing
by the common scale.

For both families form the list, with one pair of final entries per \(f\),
\[
 S,\quad S\wedge K,\quad
 \big(S\wedge P_f,\ S\wedge D_f\big)_f .
\]
Suppose that on this list, for every lift, the corresponding
evaluation \(\bar X\) in the lattice of Section \ref{dualsec} satisfies
\begin{equation}\label{arithdim}
 |d_{\rm a}(X)-d_0(\bar X)|\le s(X)\delta,\qquad s(X)\le w .
\end{equation}
For \(Y=K,P_f,D_f\) the two dimension differences give
\[
 |r_{\rm a}(S,Y)-r(\bar S,\bar Y)|\le2\tau .
\]
Moving all terms of Lemma~\ref{local:transfer} to the left, the increase is bounded by
\[
 2\tau |C'-\gamma|+4\tau\sum_f c_f\le6m^2\tau .
\]
This absolute value allows either sign of the left coefficient.
The resulting total error is at most
\[
 14m\tau/\nu+6m^2\tau\le20m^2\tau
 =\frac{700}{1200m}\le\frac1m .
\]
Since \(r(\bar S,\bar K)=\widehat r(S_i,K_i)\), and likewise for
the other pairs, this proves (R) under the stated hypotheses.

\paragraph{Order of the choices.}
Section~\ref{common257} first selects \(q\nmid M'\),
\(q\le2J^{10}\). After the admissible rational data have been given,
one needs the auxiliary lattice, \(p\nmid qM'\), \(\sigma\ge m\)
with \(\sigma^3\le p\), and the common realization for all lifts.
Clearing denominators in this last condition is exact. For
\(k_l\ge e_l\) and \(p\nmid q\),
\[
 q^{e_l}z_l\equiv y_l\pmod {p^d}
 \quad\Longleftrightarrow\quad
 q^{k_l}z_l\equiv q^{k_l-e_l}y_l\pmod {p^d},
\]
by multiplication or cancellation of the unit \(q^{k_l-e_l}\).
With \(Q_0=100m^3\) the precision \(6/Q_0^4\) suffices since
\(7200m^6\le10^8m^{12}\).
For \eqref{arithdim}, Section~\ref{select11} combines the
individual estimates and Section~\ref{common257} chooses a
single prime outside the union of their exceptional sets.

\part{Local lengths and residue interpolation}\label{partlocal}

\section{Local lengths and the arithmetic degree}\label{topic12}
The defect of addition at each prime contributes to the degree inequality
used in Section~\ref{arithtransfer}. Changing the local point controls the
difference between the two evaluations of this defect.

\subsection{Local lengths and the defect of a sum}\label{locallength}
We express the defect in Section~\ref{arithtransfer} as a sum of local
lengths. A separate term comes from the chosen residue prime.

Lemma~\ref{family194} supplies the model and the local length
identities below. We first deduce the degree inequalities they imply.

\paragraph*{\normalfont\itshape Truncation at one place.}
We compute the local contribution to the inequality in
Section~\ref{arithtransfer} by truncating the filtration.

Write \(d(X)=d_{\rm a}(X)\) in this subsection only, with \(d(1)=1\).
At a prime \(l\) write \(X_l\) for the integral object attached to
\(X\), inside a fixed object \(\mathcal O_l\). We use the following
properties of the model. The operation \(X\mapsto X_l\) is increasing
and preserves meets. Local interval lengths \([B:A]_l\), \(A\le B\),
are nonnegative, additive in towers and invariant under the exchange
\([B:A\wedge B]_l=[A\vee B:A]_l\). Put
\[
 j_l(X,Y)=[(X\vee Y)_l:X_l\vee Y_l]_l,\qquad
 \mathcal J(X,Y)=\sum_l(\log l)j_l(X,Y).
\]
We work with admissible objects for which this sum is finite.
The summability condition on integral matrices applies
here to \((1\ \ 1)\) on \(X\oplus Y\), whose image is \(X\vee Y\)
and whose local image is \(X_l\vee Y_l\).

At real depth \(a\ge0\), write \(B_a\) for the shift by \(a\) of
\(\mathcal O_l\) and \(X[a]=X_l\vee B_a\). On the interval
\([B_a,\mathcal O_l]\) use \(d_a(U)=[U:B_a]_l\). The local rank law is
\begin{equation}\label{ranklaw11}
 d_a(X[a])=a\,d(X).
\end{equation}
By Lemma~\ref{family194} we have saturation
\(X_l\wedge B_a=\operatorname{shift}_a X_l\) and the linear length
law for shifts. Indeed exchange gives
\(d_a(X[a])=[X_l:\operatorname{shift}_a X_l]_l\).
If shifts preserve lengths and compose additively, this last
quantity is additive for \(a\ge0\). Its value at one is \(d(X)\)
by local rank compatibility. Integer multiples, division by
positive integers and monotonicity between rational bounds give
\eqref{ranklaw11}, including \(a=0\).

For \(A,B\) in this interval put
\(\partial(A,B)=d_a(A)-d_a(A\wedge B)\) and define
\[
 L_l(a;X,Y)=\partial(X[a],Y[a]).
\]
By exchange this equals
\([X_l:X_l\wedge(Y_l\vee B_a)]_l\).
It is increasing in \(a\) since \(B_a\) decreases.
For \(H=X\vee Y,\ F=X\wedge Y\) define
\[
 j_{l,a}=d_a(H[a])-d_a(X[a]\vee Y[a]).
\]
Then
\begin{align}
 0\le j_{l,a}&\le j_l(X,Y),\label{truncdef}\\
 j_{l,a}&=d_a(X[a]\wedge Y[a])-d_a(F[a]),\label{truncmeet}\\
 L_l(a;X,Y)&=a r_{\rm a}(X,Y)-j_{l,a}.\label{truncrel}
\end{align}
Indeed joining both ends of an interval \(A\le B\) with \(B_a\)
shortens it to \([B:B\wedge(A\vee B_a)]_l\), proving
\eqref{truncdef}. By modularity,
\[
 d_a(X[a]\wedge Y[a])+d_a(X[a]\vee Y[a])
 =a(d(X)+d(Y))=a(d(F)+d(H)).
\]
This proves \eqref{truncmeet} and subtraction gives \eqref{truncrel}.
In particular reduction need not commute with either operation.
The two failures have the same length.

\begin{lemma}\label{localtri11}
For \(a\ge0\),
\begin{align*}
 L_l(a;X,Z)&\le L_l(a;X,Y)+L_l(a;Y,Z),\\
 L_l(a;X\vee Y,Z)&\le L_l(a;X,Z)+L_l(a;Y,Z)+j_l(X,Y),\\
 L_l(a;Z,X\wedge Y)&\le L_l(a;Z,X)+L_l(a;Z,Y)+j_l(X,Y).
\end{align*}
\end{lemma}
\begin{proof}
For three elements of the interval,
\[
 \partial(A,C)\le d_a(A)-d_a(A\wedge B\wedge C)
 =\partial(A,B)+\partial(A\wedge B,C)
 \le\partial(A,B)+\partial(B,C).
\]
The last inequality follows from
\(\partial(U,C)=d_a(U\vee C)-d_a(C)\).
By modularity,
\begin{align*}
 \partial(A\vee B,C)
 &=d_a(A\vee B\vee C)-d_a(A\vee C)+\partial(A,C)\\
 &=\partial(B,A\vee C)+\partial(A,C),\\
 \partial(C,A\wedge B)&=\partial(C,A)+\partial(C\wedge A,B).
\end{align*}
Use the triangle inequality with intermediate elements
\(X[a]\vee Y[a]\) and \(X[a]\wedge Y[a]\), respectively.
The extra lengths equal \(j_{l,a}\) by
\eqref{truncdef}--\eqref{truncmeet}.
\end{proof}

\paragraph*{\normalfont\itshape Summation over the divisors in a family.}
Coprimality within each family of Section~\ref{lengthsec} permits summation
without counting a prime twice.

For \(u\in\mathbb Z_{>0}\), \(\phi\ge0\), define
\[
 L(u,\phi;X,Y)=\sum_{l\mid u}(\log l)L_l(\phi v_l(u);X,Y),
 \qquad \mathcal J_q(X,Y)=\sum_{l\ne q}(\log l)j_l(X,Y),
\]
where the indices are prime. For \(u=1\) the first sum is zero.
By \eqref{truncrel} and \(\sum_{l\mid u}v_l(u)\log l=\log u\),
\begin{align*}
 0&\le L(u,\phi;X,Y)\le(\log u)\phi r_{\rm a}(X,Y),\\
 0&\le(\log u)\phi r_{\rm a}(X,Y)-L(u,\phi;X,Y)
 \le\sum_{l\mid u}(\log l)j_l(X,Y).
\end{align*}
When \(q\nmid u\), Lemma \ref{localtri11} gives both splitting
bounds for \(L\) with error \(\mathcal J_q\), and the triangle
inequality with zero error. For the family put
\[
 u_f=w_{if},\qquad \phi_f=(1-e)G_{if}\nu\sigma,\qquad
 \lambda_f(X,Y)=\frac{L(u_f,\phi_f;X,Y)}{\sigma J},
 \quad I(X,Y)=\frac{\mathcal J_q(X,Y)}{\sigma J}.
\]
Since \(\log u_f=Jd_{if}\), this proves the dimension, triangle
and splitting estimates of Section \ref{arithtransfer}.
The prime supports of the \(u_f\) are disjoint and omit \(q\).
Summing the second estimate over \(f\) therefore gives
\begin{equation}\label{divsum11}
 \nu C'r_{\rm a}(S,K)-\sum_f\lambda_f(S,K)\le I(S,K).
\end{equation}
In particular the right side occurs once regardless of family length.
It suffices for \eqref{globalarith} to prove
\begin{equation}\label{cost11}
 I(S,K)\le\nu\gamma r_{\rm a}(S,K)-\Psi_i(S)-\Psi_0(K)+\delta .
\end{equation}
The estimate at \(Y_f,Y'_f\) also needs control of the actual
local length, since its dimension bound alone can be large.

\paragraph*{\normalfont\itshape Degree and the distinguished place.}
We separate the term at the selected prime from the degree sum in
Section~\ref{arithtransfer}.

We state the degree properties used here to make explicit which
part of the argument depends on the arithmetic model. Degrees of
admissible objects are nonpositive and additive on direct sums.
The two matrix estimates used below are as follows.

For an injective integral matrix \(g\) with maximum entry in
absolute value one, the image has degree at least the original
degree minus \(\sum_j\log(1+n_j)\), where \(n_j\) counts the
nonzero entries in component \(j\). This drops a nonnegative local term.
For the projection of a two-coordinate object \(W\) onto the first
coordinate, write \(W_0=\{y:(0,y)\in W\}\). The second estimate is
\[
 \deg W+\sum_l(\log l)[(\operatorname{pr}_1 W)_l:
                   \operatorname{pr}_1(W_l)]_l
 \le\deg W_0+\deg(\operatorname{pr}_1 W)+2\log 2 .
\]
Integral unimodular transformations and direct sums are assumed
compatible with integral objects.

Apply these statements to \(W=g(X\oplus Y)\),
\(g(x,y)=(x+y,y)\). The inverse sends \((z,y)\) to \((z-y,y)\).
Thus \(W_0=X\wedge Y,\ \operatorname{pr}_1 W=X\vee Y\), and
\(\operatorname{pr}_1(W_l)=X_l\vee Y_l\).
Here \((n_1,n_2)=(2,1)\), so the total loss is
\(\log 3+3\log 2=\log24<4\). Consequently
\begin{equation}\label{deg11}
 \deg X+\deg Y+\mathcal J(X,Y)\le\deg H+\deg F+4 .
\end{equation}
In particular \(\mathcal J(X,Y)\le4-\deg X-\deg Y\), and each
of \(\deg H,\deg F\) is at least \(\deg X+\deg Y-4\).

At \(q\), let \(n\) be a local lattice point. Write \(X_l^{-a}\)
for the shift by \(-a\) of \(X_l\). For local objects put
\(R(B,C)=[B:B\wedge C]_q\). The local term is
\[
 b_n(X)=\lim_{a\to\infty}
 \left(a\,d(X)-R(X_q^{-a},n)\right).
\]
Indeed \(X_q\le X_q^{-a}\), with length \(a\,d(X)\), so subtraction
gives the signed length of \(X_q^{-a}\wedge n\) relative to \(X_q\).
For \(a'\ge a\) the increment is nonnegative by inclusion and is at
most \(R(n,X_q^{-a})\) when finite. More generally it is at most
\(R(n,\mathcal O_q^{-a})\) by saturation
\(X_q^{-a'}\wedge\mathcal O_q^{-a}=X_q^{-a}\).
The local lattice tail condition makes this last bound tend to zero.
Here \(R(X_q^{-a},n)\le a\,d(X)+R(\mathcal O_q,n)<\infty\)
for lattice points at finite distance. This proves convergence.

Shifts preserve the lattice operations and interval lengths.
For \(A=X_q^{-a}, B=Y_q^{-a}\), modularity gives
\[
 R(A\vee B,n)+R(A\wedge B,n)\le R(A,n)+R(B,n).
\]
Indeed the join of \(A\wedge n,B\wedge n\) is contained in
\((A\vee B)\wedge n\), and their meet equals \(A\wedge B\wedge n\).
Equivalently one can compute lengths after joining both objects
with \(n\), in the finite interval from \(n\) to \(A\vee B\vee n\).
Replacing \(A\vee B\) by \(H_q^{-a}\) contributes at most \(j_q(X,Y)\),
and \(A\wedge B=F_q^{-a}\). Subtract from
\(a(d(X)+d(Y))=a(d(H)+d(F))\) and take the limit to obtain
\[
 b_n(X)+b_n(Y)\le b_n(H)+b_n(F)+j_q(X,Y).
\]
Define \(P_n(X)=\deg X+(\log q)b_n(X)\).
Adding the last estimate times \(\log q\) to \eqref{deg11} yields
\begin{equation}\label{degreeplace11}
 P_n(X)+P_n(Y)+\mathcal J_q(X,Y)\le P_n(H)+P_n(F)+4 .
\end{equation}
Hence \(\Psi_j(X)=P_{n_j}(X)/(\sigma J)\) satisfies
\eqref{psijoin} when \(4\le\delta\sigma J\). The cancellation of
the \(q\)-term accounts for the restriction \(q\nmid u_f\).

\subsection{The degree bound from a change of local point}\label{changeplace}
In this subsection we compare the local lengths of Section~\ref{locallength}
at two points of the filtration space. The change of mean cancels the
corresponding degree term.

We give the filtration argument.
In this and the following sections let
\[
 Q_0=100m^3,\qquad R_0=\lceil t^{b_0}\rceil,
 \qquad r_j=R_0/Q_0^j,\qquad \sigma=\sqrt{\kappa'} .
\]
The \(r_j\) are unrelated to the two family lengths in Section
\ref{lengthsec}. Use the numerical hypotheses
\[
 J,R_0\ge Q_0^{60},\qquad
 R_0^2/3\le\kappa\le\kappa'\le 2R_0^2/5.
\]
Thus \(0.57R_0\le\sigma\le R_0\) and
\begin{equation}\label{small11}
 4\le 3r_2J\le\delta\sigma J,
 \qquad
 3r_2/\delta=3600m^6 R_0/Q_0^2=0.36R_0 .
\end{equation}

\paragraph*{\normalfont\itshape Pairing with a subobject.}
The estimate in Section~\ref{locallength} reduces to a bound for the
pairing with a fixed subobject.

Use decreasing filtrations \(x\), with step \(x(t)\) at \(t\).
For a bounded filtration write \(d=d_{\rm a}\) and put
\[
 B(T,x)=\int_{\mathbb R}
 \big(d(T\wedge x(t))-\mathbf1_{t\le0}d(T)\big)\,dt,\qquad
 B^0(T,x)=B(T,x)-d(T)B(1,x).
\]
For a finite filtration these are finite sums. Indeed if the
weights are \(a_1<\cdots<a_h\) and \(X_j=x(a_j)\),
\(X_{h+1}=0,\ X_1=1\), then
\[
 B(T,x)=\sum_j a_j\big(d(T\wedge X_j)-d(T\wedge X_{j+1})\big).
\]
This follows by integrating the differences of the indicators
of \((-\infty,a_j]\) and \((-\infty,0]\).
Let \(\chi_T\) have weights \(1\) on \(T\) and \(0\) on the quotient.
We use the filtration metric with pairing
\(\langle\chi_T,x\rangle=B(T,x)\).
Write \(x^0\) for the translate subtracting the mean \(B(1,x)\).
Then \(\langle\chi_T^0,x^0\rangle=B^0(T,x)\),
\(\|\chi_T\|^2=d(T)\) and
\(\|\chi_T^0\|^2=d(T)(1-d(T))\le1\).

For clarity, the inequality
\begin{equation}\label{pairlip}
 |B(T,x)-B(T,y)|\le\sqrt{d(T)}\,\operatorname{dist}(x,y)
\end{equation}
can be seen directly in a modular lattice for finite filtrations.
Take increasing flags \(0=X_0\le\cdots\le X_h=1\),
\(0=Y_0\le\cdots\le Y_k=1\), with weights \(a_i,b_j\)
in decreasing order. Put \(D_{ij}=d(X_i\wedge Y_j)\) and
\[
 m_{ij}=D_{ij}-D_{i-1,j}-D_{i,j-1}+D_{i-1,j-1}.
\]
These numbers are nonnegative by modularity, since the join of
\(X_{i-1}\wedge Y_j\) and \(X_i\wedge Y_{j-1}\) lies in
\(X_i\wedge Y_j\). The squared distance is
\(\sum m_{ij}(a_i-b_j)^2\). Intersecting the two flags with \(T\)
gives another array, which need not be bounded entrywise by
\(m_{ij}\).

Instead order the pairs lexicographically and form
the flag of successive joins of \(X_i\wedge Y_j\).
Just before \((i,j)\) the join is
\(X_{i-1}\vee(X_i\wedge Y_{j-1})\). Its intersection with
\(X_i\wedge Y_j\) is
\((X_{i-1}\wedge Y_j)\vee(X_i\wedge Y_{j-1})\) by modularity.
Hence each increment is \(m_{ij}\). Intersecting with \(T\) gives
\[
 0\le u_{ij}\le m_{ij},\quad \sum_{i,j}u_{ij}=d(T),\quad
 \sum_j u_{ij}=d(T\wedge X_i)-d(T\wedge X_{i-1}).
\]

For each \(j\), the sum of the first \(j\) columns is at least
\(d(T\wedge Y_j)\). Indeed at component \(i\) the first \(j\) increments
sum to
\[
 d(T\wedge(X_{i-1}\vee(X_i\wedge Y_j)))-d(T\wedge X_{i-1})
 \ge d(T\wedge X_i\wedge Y_j)-d(T\wedge X_{i-1}\wedge Y_j)
\]
by taking the join of \(T\wedge X_{i-1}\) and \(T\wedge X_i\wedge Y_j\).
Sum over \(i\). Partial summation with \(b_j-b_{j+1}\ge0\) gives
\(\sum b_j u_{ij}\ge B(T,y)\), with summation over both indices.
Thus
\[
 B(T,y)-B(T,x)\le\sum_{ij}(b_j-a_i)u_{ij}
 \le\sqrt{d(T)}\left(\sum_{ij}(b_j-a_i)^2m_{ij}\right)^{1/2}.
\]
Reverse the flags' roles to obtain \eqref{pairlip}. The estimate
extends by continuity to metric limits.

Two elementary consequences of the integral formula will be used.
For \(K\le H\) the difference
\(d(H\wedge x(t))-d(K\wedge x(t))\) lies between zero and
\(d(H)-d(K)\). If \(H\wedge x(c)\le K\), it vanishes for \(t\ge c\).
Subtracting the step at zero and integrating gives
\[
 B(H,x)-B(K,x)\le c(d(H)-d(K)).
\]
This argument works also for \(c<0\). If \(F\le S\le x'(0)\),
the analogous difference equals \(d(S)-d(F)\) for \(t\le0\).
Consequently \(B(F,x')\le B(S,x')\).

\paragraph*{\normalfont\itshape A filtration estimate at the comparison point.}
We apply the filtration bound at the new point before comparing it with the
original point of Section~\ref{locallength}.

Use local points \(n,\Lambda,\xi\) of mean zero at \(q\). The functional on filtrations is
\[
 \mathcal D_n(x)=\mathcal D(x)-(\log q)\,\mathfrak b(x,n)
\]
where \(\mathcal D\) denotes the filtration degree functional
and \(\mathfrak b\) the local pairing. We specify the properties
used in this deduction. For the filtrations below suppose
\begin{align}
 \mathcal D_n(k\chi_T)&=-kP_n(T),\nonumber\\
 |\mathcal D_n(v)-\mathcal D_{n'}(v)|
 &\le(\log q)\|v^0\|\operatorname{dist}(n,n'),\label{loclip11}\\
 \mathcal D_n(x\boxplus k\chi_T)
 &\le\mathcal D_n(x)-kP_n(T)+JQ_0^{-60}.\label{add11}
\end{align}
Here \(\boxplus\) is the filtration sum, with step at \(t\)
the join of \(x(a)\wedge y(b)\) for \(a+b\ge t\).
For integral filtrations of range at most \(R\le J^{1/4}\),
\eqref{boxsum11} in Section~\ref{sum11} gives the error in
\eqref{add11} directly. Indeed
\[
 32R^2\le32J^{1/2}\le JQ_0^{-60},
 \qquad J^{1/2}\ge Q_0^{100}\ge32Q_0^{60}.
\]
In particular \eqref{loclip11} applied to
\(\chi_T\) contributes at most \((\log q)\operatorname{dist}(n,n')\).

Take \(x\) to be the representative filtration of the degree weights
\((0,\widetilde\omega_i)\). Put \(a=\|x^0\|\le Q_0R_0\),
\(k=\lceil r_4\rceil,\ v=x\boxplus k\chi_T\). The following are the
bounds needed for the comparison point and the representative:
\begin{align}
 (\log q)\operatorname{dist}(\xi,\Lambda)&\le J(a+r_{10}),\nonumber\\
 \mathcal D_\xi(y)&\le\mathcal D_\Lambda(y)
 -J\langle y^0,x^0\rangle+r_{10}J\|y^0\|,\label{support11}\\
 \mathcal D_\Lambda(x)&\le 2r_9 R_0 J .\nonumber
\end{align}
Only \(y=x,\chi_U\) will be used. For \(T=S\vee K,S\wedge K\)
assume the upper estimate at \(v\),
\begin{equation}\label{top11}
 -\mathcal D_\Lambda(v)/J
 \le r_{10}\|v^0\|+Q_0^{11}R_0\epsilon_v+r_{40},\qquad
 \epsilon_v\le r_{60}+kQ_0^{-15}+Q_0^{-60}.
\end{equation}

\begin{inputclaim}[Upper estimate for the supporting functional]\label{res:upperxi11}
With the preceding choice of \(v\),
\begin{equation}\label{upperxi11}
 P_\xi(T)\le J B^0(T,x)+r_3J.
\end{equation}
\end{inputclaim}
\begin{proof}
Set \(u=\|v^0\|\). The following calculation uses \(T=S\vee K\) or \(S\wedge K\),
so that \eqref{top11} applies. We have
\[
 u^2=a^2+2kB^0(T,x)+k^2\|\chi_T^0\|^2,\qquad u\le a+k .
\]
For the first identity, use the array \(m_{ij}\) above for \(x\)
and \(k\chi_T\). At each threshold the pairs with sum of weights
at least that threshold form an initial set for the coordinatewise
order. Order this initial set lexicographically. Just before \((i,j)\)
let \(U\) be the join already formed and \(Z=X_i\wedge Y_j\). Then
\[
 (X_{i-1}\wedge Y_j)\vee(X_i\wedge Y_{j-1})
 \le U\wedge Z
 \le \big(X_{i-1}\vee(X_i\wedge Y_{j-1})\big)\wedge Z .
\]
The outer terms agree by modularity, so
\(d(U\vee Z)-d(U)=d(Z)-d(U\wedge Z)=m_{ij}\).

Thus the mean and
second moment of the sum are those of \(a_i+b_j\) with masses
\(m_{ij}\). Subtract the square of the mean and use Cauchy--Schwarz.
Now \(2au\le a^2+u^2\) gives
\[
 (a+r_{10})u-a^2+r_{10}a
 \le kB^0(T,x)+k^2/2+r_{10}(2a+k).
\]
By \eqref{add11}, \eqref{support11} at \(x\), and \eqref{loclip11}
at \(v\),
\begin{align*}
 kP_\xi(T)&\le\mathcal D_\xi(x)-\mathcal D_\xi(v)+JQ_0^{-60}\\
 &\le\mathcal D_\Lambda(x)-\mathcal D_\Lambda(v)
 +J\big((a+r_{10})u-a^2+r_{10}a+Q_0^{-60}\big).
\end{align*}
After subtracting \(JkB^0(T,x)\) and dividing by \(J\), the bound is
\[
 r_{10}(u+2a+k)+Q_0^{11}R_0\epsilon_v+r_{40}
 +2r_9R_0+k^2/2+Q_0^{-60}.
\]
Since \(r_4\le k\le2r_4\), the six terms are at most
\(4,4,1,2,2,1\) times \(R_0^2/Q_0^8\), respectively.
For the second term use
\(\epsilon_v\le4R_0/Q_0^{19}\).
Their sum is at most \(k r_3\), proving \eqref{upperxi11}.
\end{proof}

\paragraph*{\normalfont\itshape Cancellation of the mean and the degree.}
We combine the two terms of Section~\ref{locallength} before estimating
their difference.

Write \(g\) for the action associated with the active point,
\(n_i=g\Lambda,\ n_0=\Lambda\). Assume this action preserves
dimension, filtration distance and degree, and
\(P_{gn}(gU)=P_n(U)\). The geometric estimates used here are
\[
 (\log q)\operatorname{dist}(g\xi,\xi)\le r_{10}J,\qquad
 \operatorname{dist}(gx,x)\le2r_{60}+1,\qquad
 \operatorname{dist}(x,x')\le r_{10},\qquad S\le x'(0).
\]
The chosen integer level \(c\) of the degree atom \(Z=x(c)\) satisfies
\(\gamma\nu\sigma\le c\le\gamma\nu\sigma+2r_4\).
With \(H=S\vee K,\ F=S\wedge K,\ R_1=r_{\rm a}(S,K)\),
Section \ref{arithtransfer} gives \(H\wedge x(c)\le K\).
By \eqref{pairlip} and the two integral bounds,
\begin{align*}
 B(H,x)-B(K,x)&\le cR_1,\\
 B(F,x)-B(g^{-1}S,x)&=B(F,x)-B(S,gx)\\
 &\le2\operatorname{dist}(x,x')+\operatorname{dist}(gx,x).
\end{align*}
The sum of the left sides is unchanged on replacing \(B\) by
\(B^0\), since \(d(H)+d(F)=d(K)+d(g^{-1}S)\).

From \eqref{support11} at \(\chi_U\) we obtain
\(P_\xi(U)\ge P_\Lambda(U)+JB^0(U,x)-r_{10}J\).
Apply this to \(K,g^{-1}S\). For the latter,
\(P_\xi(g^{-1}S)=P_{g\xi}(S)\le P_\xi(S)+r_{10}J\).
Insert both lower bounds and \eqref{upperxi11} of Proposition~\ref{res:upperxi11} in
\eqref{degreeplace11} at \(\xi\). This gives
\begin{align*}
 \mathcal J_q(S,K)+P_{g\Lambda}(S)+P_\Lambda(K)
 &\le JcR_1+4+J(2r_3+5r_{10}+2r_{60}+1)\\
 &\le J\gamma\nu\sigma R_1+r_2 J .
\end{align*}
Indeed \(0\le R_1\le1\) and
\(4/J+2r_3+5r_{10}+2r_{60}+1+2r_4\le r_2\)
by \(Q_0\ge100,\ r_{60}\ge1\).
Divide by \(\sigma J\) and apply \eqref{small11}. This gives
\eqref{cost11}, hence \eqref{globalarith} by \eqref{divsum11},
using the model of Lemma~\ref{family194} and the representatives
of Lemma~\ref{single256} as assembled in Section~\ref{common257}.

\section{A common residue prime and integral representatives}\label{topic13}
The local estimates of Section~\ref{locallength} must hold simultaneously on
a finite list. We specify the integer representatives and the precision
required of a single prime.

\subsection{One residue prime for the entire list}\label{select11}
We select a single prime for the comparisons in
Section~\ref{arithtransfer}. The order in which the integer data are fixed
is essential.

We prove the finite comparison argument. In this subsection \(l\) indexes a graph vector and \(p\)
is a residue prime. The hypotheses about the supply of filtrations
and of the prime \(q\) are recorded explicitly.

\subsubsection{Data fixed before the rational points}\label{sub17part1}
We specify which choices in Section~\ref{lengthsec} are independent of the
numerators and denominators.

Fix the index sets of the variables, relations and entries first.
Zero relations can be inserted in unused positions. Their
coefficients need only be specified after choosing \(q\).
The two weights \(\omega_i\), the graph depths, \(\tau^*\), and
the list of positions in each family are already fixed. Write
\[
 \mu=J^6,\qquad \pi_0=J^{-1/2},\qquad D_0'=J^2,\qquad h_0=t^2 .
\]
Use a finite set \(\mathcal P\) of primes with
\begin{equation}\label{supply11}
 |\mathcal P|>Q_0^{60}\mu,\qquad R_0^3\le p\le2J^{10}
 \quad(p\in\mathcal P),\qquad
 Q_0^{60}\exp(d\log p-h_0)\le\pi_0 .
\end{equation}
These are consequences of the numerical level conditions,
whose construction is required below. The number of primes dividing
\(M'\) is at most \(h(M')/\log2\le2Q_0J\), by multiplying the
distinct prime divisors. In particular \(\mathcal P\) contains a
prime avoiding \(M'\). Choosing one that also carries the local
point and actions of Section \ref{changeplace} is a further condition.

Assume we have such a \(q\) and integers \(k_l\ge0\) with
\(\tau_l^*J\le k_l\log q\le2J\).
Write \((Y_{vl},D_{vl})\) for the numerators and exponents at
each named center, as in Section \ref{comparison}. Put
\[
 Z_{vl}=Y_{vl}q^{k_l-D_{vl}},\qquad H_0'=\exp(J/Q_0^{12}).
\]
Indeed \(D_{vl}\log q\le(\tau_l^*-\eta)J\le k_l\log q\).
Since \(F\ge Q_0^{12}\) by the threshold formula,
\[
 |Y_{vl}|\le q^{D_{vl}}\exp(J/F),\quad
 |Z_{vl}|\le q^{k_l}H_0'\le\exp(3J).
\]
At small centers \(D_{vl}=0\), so \(Z_{vl}=q^{k_l}Y_{vl}\)
with \(|Y_{vl}|\le H_0'\). The origin maps to zero.
At the active center \(v_i\), the coordinate \(l=U_{if}\) has
depth one and \(Z_{v_i l}>0\) is a multiple of \(w_{if}\).
\(\omega_i(l)\ne\tau_l^*\ \Longrightarrow\ Z_{v_i l}=0\), because
the disagreement occurs only on inactive copies.

\paragraph*{\normalfont\itshape Uniform variables and their lifts.}
We couple the integral variables with their uniform reductions to control
all the centers in Section~\ref{lengthsec}.

Let \(\mathcal I\) be the \(2b\) indices \((\beta,j)\), \(j=0,1\).
Use independent integer random variables \(F_\alpha\), uniform on
\([-\lfloor\exp z_\alpha\rfloor,\lfloor\exp z_\alpha\rfloor]\cap\Z\)
with \(z_\alpha\ge h_0\). The probability space is understood to
admit independent auxiliary uniform variables on finite sets.
For every \(p\in\mathcal P\) one can couple \(F\bmod p^d\) to an
exactly uniform vector \(E\) modulo \(p^d\) with
\[
 \Pr(E\ne F\bmod p^d)\le2b\,p^d\exp(-h_0)\le\pi_0 .
\]
To see this, partition the interval of length \(L_\alpha\)
into whole blocks of \(p^d\) consecutive integers and a final
remainder. Keep the residue on whole blocks and resample uniformly
on the remainder. Each output is uniform and the probability of
replacement is at most \(p^d/L_\alpha\).

Use independent resampling
and \(L_\alpha\ge\exp z_\alpha\), then the union bound and
\(2b\le Q_0^{60}\). All variables used in this coupling depend on
finitely many original coordinates when the \(F_\alpha\) do.
Call any jointly uniform \(E\) with disagreement probability at most
\(90\pi_0\) admissible for this system of vectors.

For \(Z=Z_v\) introduce the two changes of variables, on each pair
over vector \(l\),
\[
 U_Z(E)=(E_0+Z_l E_1,E_1),\qquad
 A_Z(E)=(E_0+Z_l E_1,q^{k_l}E_1).
\]
The first preserves uniformity, by its inverse \(U_{-Z}\).
The second is invertible for \(p\ne q\). If \(z'_l\) represents
\(Y_{vl}/q^{D_{vl}}\) modulo \(p^d\), then
\begin{equation}\label{lift11}
 U_{z'}(A_0(E))=A_Z(E),
\end{equation}
by the cancellation in Section \ref{arithtransfer}. Here \(A_0(E)\)
means the map \(A_Z(E)\) at \(Z=0\), independently of the earlier
scalar \(A_0\). The same vector \(A_0(E)\) works at every center.
Hence comparisons indexed by \(Z_v\) before choosing \(p\) apply
to all admissible lifts afterwards.

\paragraph*{\normalfont\itshape From a filtration approximation to a step.}
We pass from a bound on filtrations to a bound at a prescribed level for
Section~\ref{rep11}.

For each \(p\) use a dimension-preserving increasing reduction
\(\operatorname{red}_p\) on admissible objects. It acts on
filtrations by reduction of steps. Assume the local reduction
inequality
\begin{equation}\label{redlaw11}
 d_p(\operatorname{red}_p(X\vee Y))-
 d_p(\operatorname{red}_p X\vee\operatorname{red}_p Y)
 \le j_p(X,Y) .
\end{equation}
Here \(d_p\) is dimension in the residue lattice. This follows
from \eqref{truncdef} at depth one if reduction is the interval
model at depth one. In general use the image comparison
for the matrix \((1\ \ 1)\) on \(X\oplus Y\).
The corresponding difference for the meet, with reversed sign,
is identical by modularity.

Write \(\mathcal F_p(E,a)\) and \(\mathcal G_p(E,a)\) for the
approximate and exact filtrations. The weight array \(a\)
has the two entries \(s_\beta,t_\beta\) at level \(h_\beta\) for
each pair and zero entries elsewhere. The atoms under consideration
satisfy \(0\le s_\beta,t_\beta\le1\), with at least one entry
\(\ge1/2\).

Indeed the order sets are nonempty, and the degree weights
include a unit weight on the terminal vector. The bounding atoms
of \(M,V\) have a unit entry. In particular \(\sum a\le2b\le Q_0^2\).

The following properties will be used. The approximate filtration
is homogeneous in the weights and invariant under independent unit
multiplications of the variables. At uniform inputs its distance
to the exact one is at most \(\xi_0\sum a\), where
\(0\le\xi_0 Q_0^2\le r_{60}\).
The latter filtration has a centered Gaussian distribution with
variance
\[
 v=\kappa'\sum_{\alpha\in\mathcal I}\sum_{j,k=0}^{d-1}
 a_{\alpha j}a_{\alpha k}(1+\min(j,k))\ge R_0^2/12 .
\]
The lower bound uses a single diagonal term and \(\kappa'\ge R_0^2/3\).
The density is bounded by \(1/\sqrt{2\pi v}\le2/R_0\).

Write \(\Delta_p(U,V)=d_p(U\vee V)-d_p(U\wedge V)\) and
use \(\Delta_{\rm a}\) for its arithmetic analogue. This distance
is the sum of the two directed lengths.

\begin{lemma}[Gaussian threshold comparison]\label{res:step11}
For reduced filtrations \(f,g\), with \(g\) having the Gaussian law above, and \(a_1>0\),
\begin{equation}\label{step11}
 \Delta_p(f(c),g(c))\le
 \operatorname{dist}(f,g)^2/a_1^2+4a_1/R_0 .
\end{equation}
\end{lemma}
\begin{proof}
The joint weights of the two flags give a probability
measure on pairs \((u,v')\) with
\(\Pr(u\ge s,v'\ge t)=d_p(f(s)\wedge g(t))\).
For finite flags its masses are the \(m_{ij}\) of Section
\ref{changeplace}. For arbitrary flags use the same rectangle
differences on finite grids.

They are nonnegative, telescope under
subdivision and have the given marginal measures. Put
\(F(s,t)=d_p(f(-s)\wedge g(-t))\). For \(h,k\ge0\),
\[
 0\le F(s+h,t+k)-F(s,t)
 \le d_p(f(-s-h))-d_p(f(-s))+d_p(g(-t-k))-d_p(g(-t)).
\]
Thus \(F\) is continuous from above. Its nonnegative rectangle
increments define a measure by the distribution function
theorem~\cite[Theorem~12.5]{Billingsley}. The marginal limits
give total mass one. Reflecting both coordinates gives the
required joint law.

Its second moment of \(u-v'\) is the squared
filtration distance, by the joint-weight formula, or by approximating
both coordinates with clipped dyadic step functions in \(L^2\).
Writing \(f_{v'}\) for the Gaussian density, we obtain
\begin{align*}
 \Delta_p(f(c),g(c))
 &=\Pr(\mathbf1_{u\ge c}\ne\mathbf1_{v'\ge c})\\
 &\le\Pr(|u-v'|\ge a_1)+\Pr(|v'-c|\le a_1)\\
 &\le a_1^{-2}\mathbb E|u-v'|^2+2a_1\|f_{v'}\|_\infty
 \le a_1^{-2}\operatorname{dist}(f,g)^2+4a_1/R_0 .
\end{align*}
\end{proof}

Suppose an arithmetic filtration \(y\) represents \(N a\), \(N>0\),
on the system of vectors \(U_Z(F)\) to precision \(N r_{52}\). Precisely, away
from an exceptional set of at most \(c_0\mu\) primes, for every
jointly uniform input within disagreement \(90\pi_0\) of this
system of vectors modulo \(p^d\), its approximate filtration is within
\(Nr_{52}\) of the reduction of \(y\).

For admissible \(E\),
\(U_Z(E)\) is such an input. Unit invariance at \(p\ne q\) permits
replacement by \(A_Z(E)\) for the approximate filtration. Therefore
\[
 \operatorname{dist}\big(\operatorname{red}_p(y/N),
             \mathcal G_p(A_Z(E),a)\big)
 \le r_{52}+\xi_0 Q_0^2\le2r_{52}.
\]
Set \(a_1=r_{35}\) in \eqref{step11} of Lemma~\ref{res:step11}. As
\(4Q_0^{-34}+4Q_0^{-35}\le Q_0^{-32}\), for \(|l/N-c|\le h\)
we have
\begin{equation}\label{stepapprox11}
 \Delta_p\big(\operatorname{red}_p(y(l)),
             \mathcal G_p(A_Z(E),a)(c)\big)
 \le Q_0^{-32}+2h/R_0 .
\end{equation}
The additional error is the Gaussian mass between the thresholds,
since two steps of the same filtration are comparable.
In particular an integer level \(l\) with
\(\sigma\alpha\le l\le\sigma\alpha+2r_4\), at \(N=1\), gives
error at most \(5Q_0^{-4}\) at \(c=\sigma\alpha\)
and \(Q_0^{-32}\) at \(c=l\).

\paragraph*{\normalfont\itshape Simultaneous comparison.}
We take the union of the exceptional sets for all the expressions used in
Section~\ref{arithtransfer}.

We say an arithmetic object \(X\) approximates a family \(U_p(E)\)
with bounds \((\rho,c)\) if
\[
 4-\deg X\le cD_0',\qquad
 \Delta_p(\operatorname{red}_p X,U_p(E))\le\rho
\]
for every admissible \(E\) outside at most \(c\mu\) exceptional
primes, with \(q\) counted among the exceptions. Admissibility of
the arithmetic object itself is also required.
In \eqref{stepapprox11} if \(4-\deg y(l)\le(c_0+2)D_0'\), the
second bound holds with \(c=c_0+2\), since \(\mu\ge1\).

\begin{lemma}\label{combine11}
Write \(X\sim_{\rho,c}U\) for the preceding approximation. If
\(X\sim_{\rho,c}U,\ Y\sim_{\rho',c'}V\) and \(c+c'\le Q_0^9\), put
\(\eta=\rho+\rho'+Q_0^{-60}\). Then
\[
 X\star Y\sim_{\eta,c+c'+1}U\star V
 \quad(\star\in\{\vee,\wedge\}),\qquad
 U=V\ \Longrightarrow\ \Delta_{\rm a}(X,Y)\le2\eta .
\]
\end{lemma}
\begin{proof}
By \eqref{deg11},
\[
 \max\{4-\deg(X\vee Y),4-\deg(X\wedge Y),\mathcal J(X,Y)\}
 \le(c+c')D_0'.
\]
Thus
\[
 \#\{p:j_p(X,Y)>Q_0^{-60}\}
 \le 2(c+c')D_0'Q_0^{60}\le2Q_0^{69}J^2\le\mu ,
\]
since \(\log p>1/2,\ J\ge Q_0^{60}\).
Use \eqref{redlaw11} outside this set and discard the two original
exceptional sets. Joining or meeting with a fixed element contracts
\(\Delta_p\). For comparable arguments this follows by exchange,
and for general arguments pass through their meet. The triangle
inequality gives the stated bounds.

When \(U=V\), select a prime
outside both new exceptional sets using \eqref{supply11}, and use
the coupling above. The dimensions of the reduced join and meet
are each within \(\rho+\rho'+Q_0^{-60}\) of \(d_p(U)\).
Subtract and use preservation of dimensions.
\end{proof}

For the list in Section \ref{arithtransfer} we check the size bound.
Before expansion put \(G=1+(B_0+1)^{D_0}\), counting a possible
extra grid point, so \(G\le2u^{20dA}\).
Then \(L_1\) has at most \(G+2\) atoms and \(K_1\) at most
\(1+u(G+3)\). Thus \(L_2\) has at most \(G+3+u(G+3)\)
and \(K_2\) at most \(1+u((u+1)(G+3)+1)\).

All are at most
\(P_*=(2u+2)^{154Ad+40}\).
The expressions \(M,V\) have \(2b,3b+1\) atoms,
respectively. Each original atom expands to \(5b+2\le7m\)
atoms. Each tested expression therefore has at most \(14mP_*\)
atoms and the list for two families has at most \(4+4u\) entries.
The total is bounded by
\[
 (4+4u)14mP_*\le35m^3=w,
\]
since \(m\ge P_*\ge4(1+u)\). This also proves the pair size
conditions of Section \ref{arithtransfer}.

Suppose each expanded atom has the preceding approximation with
bounds \((5Q_0^{-4},3)\). Induction by Lemma \ref{combine11} gives
for \(s\) atoms
\[
 \rho_s=5sQ_0^{-4}+(s-1)Q_0^{-60},\qquad c_s=4s-1 .
\]
Indeed \(4w\le4Q_0\le Q_0^9\) suffices at every node.
The union of exceptional sets over the list and primes dividing
\(qM'\) has size at most \(4Q_0\mu+2Q_0J+1<Q_0^{60}\mu\).
Choose \(p\) outside it and one admissible \(E\).
As \(|d_p(U)-d_p(V)|\le\Delta_p(U,V)\), the dimension error is
at most \(6sQ_0^{-4}\le s\delta\).

This proves \eqref{arithdim}
from the atom estimates. We have \(p\ge R_0^3\ge\sigma^3\) and
\(\sigma\ge m\); \eqref{lift11} makes the conclusion simultaneous
for all lifts. The exact filtration \(\mathcal G_p\) in this
argument must be the one used in (U) and (L).

\subsection{Representatives, integer levels and the bounds on slopes}\label{rep11}
We pass from the simultaneous approximation of Section~\ref{select11} to
individual filtration steps by choosing integral levels.

Here we reduce the representative estimates to the properties of the system of vectors and the approximation and degree estimates of the level.
Write \(\rho=\lfloor J^{1/10}\rfloor\) and suppose \(R_0\le\rho\).

\paragraph*{\normalfont\itshape Size of the prime set.}
We need a lower bound of Chebyshev's order~\cite{Chebyshev}
for the number of primes in \eqref{supply11}
(Section~\ref{sub17part1}). We give the constants using the
central binomial coefficient as in Rijke~\cite[\S~17.3]{Rijke}.

If all primes in \([R_0^3,2J^{10}]\) are available, they suffice.
Indeed, for \(n=\lfloor J^{10}\rfloor\),
\[
 \frac{4^n}{2n+1}\le\binom{2n}{n}\le (2n)^{\#\{p\le2n\}} .
\]
The first inequality uses the largest summand in the binomial
expansion. Counting multiples of each \(p^j\) gives Legendre's
formula and hence, for each prime \(p\le 2n\),
\[
 v_p\binom{2n}{n}
 =\sum_{j\ge1}(\lfloor2n/p^j\rfloor-2\lfloor n/p^j\rfloor)
 \le\lfloor\log_p(2n)\rfloor
\]
since each summand is \(0\) or \(1\) and vanishes for \(p^j>2n\)
\cite[Theorem~5.4.2 and Corollary~5.4.6]{Rijke}.
Thus \(p^{v_p\binom{2n}{n}}\le 2n\), proving the second inequality. Hence
\(\#\{p\le2n\}\ge n/\log(2n)\) for \(n\ge10\),
since \(\log(2n+1)\le(\log4-1)n\) there.
For \(J\ge100^{60}\), \(n\ge J^{10}/2\) and
\(\log(2n)\le11\log J\le J\). Removing at most \(J^{3/10}\)
small primes leaves more than \(J^7\ge Q_0^{60}\mu\).
Also \eqref{choose} gives \(10\log J\le\sqrt t\) and
\(Q_0^{200}\le t\). Hence for \(p\le2J^{10}\)
\[
 60\log Q_0+d\log p+\tfrac12\log J
 \le\log t+d(1+\sqrt t)+\sqrt t\le t^2 ,
\]
using \(d\le Q_0\). This proves the last bound of
\eqref{supply11}. The existence of the filtrations on the prime
set is independent of this counting argument.

\subsubsection{The two estimates at the base point}\label{sub18part2}
We compare the two approximations in Section~\ref{select11} at the same
base point.

For an integral filtration we take the range bound \(R\in\Z_{\ge0}\).
Thus \(y(t)=y(\lceil t\rceil)\),
\(y(-R)=1,\ y(R+1)=0\). We use
\[
 \mathcal D(y)=-\int_{\mathbb R}\deg y(t)\,dt
 =-\sum_{j=-R+1}^{R}\deg y(j).
\]
At a mean-zero local point \(n\), use the corresponding formula
\(\mathcal D_n(y)=-\sum_j P_n(y(j))\).
Here \(\deg 0=\deg1=P_n(0)=P_n(1)=0\).
These conventions give \(\mathcal D(k\chi_T)=-k\deg T\).
Since each summand in \(\mathcal D\) is nonnegative,
\(-\deg y(l)\le\mathcal D(y)\) for every integer \(l\).

For a system of vectors \(F\) of Section \ref{select11}, call a filtration
\(y\) approximable with error \(\epsilon_y\) if, except at most
\(Q_0^{10}\mu\) primes, for every uniform \(E\) agreeing with \(F\)
modulo \(p^d\) outside a set of probability \(10\pi_0\) or less,
there exists a residue filtration within \(\epsilon_y\) of
\(\operatorname{red}_p y\), fixed by every symmetry fixing \(E\).
We use the following two
properties of the chosen \(\Lambda\).
\begin{enumerate}
\item For every such integral \(y\) with admissible steps, range
at most \(Q_0^{10}\rho\) and
\(\mathcal D(y)\le Q_0^{10}\rho D_0'\),
\begin{equation}\label{frameupper11}
 -\mathcal D_\Lambda(y)\le J\left(
 r_{10}\|y^0\|+Q_0^{11}R_0\epsilon_y+r_{40}\right).
\end{equation}
\item For the array \(a\) of Section \ref{select11}, put
\[
 H(a)=\kappa\sum_{\alpha,j}(j+1)a_{\alpha j} z_\alpha .
\]
For a representative \(y\) of \(Na\) on \(F\), with \(N\ge1\),
error \(Nr_{50}\), disagreement tolerance \(10\pi_0\), at most
\(Q_0^{10}\mu\) exceptional primes, range \(\le Q_0^{10}\rho\)
and \(\mathcal D(y)\le Q_0^{10}D_0'\), require
\begin{equation}\label{framelower11}
 (\log q)\mathfrak b(y,\Lambda)\ge N(H(a)-r_9R_0J).
\end{equation}
\end{enumerate}
A representative is approximable with its specified error because
the approximate filtration at input \(E\) is equivariant and
therefore fixed by the stabilizer of \(E\).

The approximate filtration is assumed centered with the same
covariance formula as in Section \ref{select11} using \(\kappa\).
Its norm at \(a\) is at most
\[
 \sqrt{2bd\kappa}\le\sqrt{4bd/5}\,R_0\le0.9Q_0 R_0
\]
since \(b,d\le Q_0\). Here there is only one nonzero level per
component. Reduction of individual steps preserves the marginal
distribution of weights, hence the norm and mean. Select a prime
outside the exceptional set and a uniform coupling there.
The centered norm is the distance to the constant filtrations
by completing the square in the scalar mean. It changes by at
most the distance. Thus \(\|y^0\|\le NQ_0 R_0\).
By \eqref{frameupper11},
\[
 -\mathcal D_\Lambda(y)\le JN(r_9 R_0+r_{39}R_0+r_{40})
 \le 2N r_9R_0 J .
\]
Adding \eqref{framelower11} to the resulting lower bound for
\(\mathcal D_\Lambda(y)\) gives
\begin{equation}\label{heightlower11}
 \mathcal D(y)\ge N(H(a)-3r_9R_0 J).
\end{equation}

\paragraph*{\normalfont\itshape Selection of levels.}
Suppose that for each \(a\) there is an integral representative \(x=x_a\) on
\(F\) of range at most \(\rho\), with \(\mathcal D(x)\le D_0'\), error
\(r_{60}\), tolerance \(100\pi_0\), at most \(\mu\) exceptional primes and
\(\mathcal D(x)\le H(a)+r_{60}R_0J\). Then \(\|x^0\|\le Q_0R_0\) as above,
and \eqref{framelower11} (Section~\ref{sub18part2}) with \(N=1\) yields
\(\mathcal D_\Lambda(x)\le2r_9 R_0J\), as used in \eqref{support11}.

For any real \(\alpha\), set \(A'=\lfloor\sigma\alpha\rfloor\),
\(L=\lceil r_4\rceil\) and compress the interval of weights
\([A',A'+L]\) by the map
\[
 f(t)=\max\{\min(t,A'),t-L\},\qquad x'=f(x).
\]
This deletes \(L\) successive steps. More precisely, at integral
\(j\le A'\) the new step is \(x(j)\), and at \(j>A'\) it is
\(x(j+L)\). Thus \(x'\) has range at most \(\rho+L\le2\rho\),
\(\mathcal D(x')\le\mathcal D(x)\), and
\begin{equation}\label{delete11}
 \mathcal D_\Lambda(x')-\mathcal D_\Lambda(x)
 =\sum_{A'<j\le A'+L}P_\Lambda(x(j)).
\end{equation}
The function \(f\) is increasing and \(1\)-Lipschitz. In the joint
distribution of two filtrations, applying \(f\) to both coordinates
can only decrease the integral of their squared difference.
It commutes with symmetries and with reduction by the step formula.
Consequently \(x'\) remains approximable with error \(r_{60}\),
and \(\|(x')^0\|\le\|x^0\|\) by comparison to the transformed
constant mean of \(x\).
Now \eqref{frameupper11} gives
\[
 -\mathcal D_\Lambda(x')\le J(r_9R_0+r_{49}R_0+r_{40})
 \le 2r_9R_0 J.
\]
Choose the largest summand of \eqref{delete11}, at \(l=l(a,\alpha)\).
The inequalities \(L\ge r_4,\ 4r_9R_0\le r_4^2\) give
\begin{equation}\label{level11}
 \sigma\alpha\le l\le\sigma\alpha+2r_4,\qquad
 P_\Lambda(x(l))\ge-4r_9R_0J/L\ge-r_4J .
\end{equation}
The same integer is used for every translate of this atom.

\subsubsection{Translation of atoms}\label{sub18part4}
We transport the chosen levels to the centers of Section~\ref{lengthsec}.

For each admissible integer center \(Z\) assume a measure-preserving
symmetry \(g_Z\), with \(g_0=1\), such that
\(\Pr(g_Z F\ne U_Z(F))\le\pi_0\).
The action is isometric on both types of filtrations and on local
points, fixes the origin \(o\) of the local space, and commutes
with reduction. Suppose \(q,\Lambda\) also satisfy
\[
 (\log q)\operatorname{dist}(\Lambda,o)\le Q_0^8 R_0 J .
\]
Define the value of the atom at \(Z\) to be \(g_Z x_a(l)\).
It is admissible and has \(4-\deg(g_Z x_a(l))\le 4+D_0'\le3D_0'\).
For any uniform input within \(90\pi_0\) of \(U_Z(F)\),
pulling it back by \(g_Z^{-1}\) gives one within \(91\pi_0\) of \(F\).
Equivariance gives the representative estimate for \(g_Zx_a\).
Apply \eqref{stepapprox11} to obtain both comparisons used above,
with bounds \((Q_0^{-32},3)\) at the integer level and
\((5Q_0^{-4},3)\) at the original real level.

Here and below we use the shear invariance of the approximate
filtration on a pair if \(s_\beta\le t_\beta\) or the shear is zero.
For \(s\le t\), the integer-level comparison also holds at \(Z=0\)
for \(g_Zx_a(l)\) by that invariance, before passing to the exact
filtration. Lemma \ref{combine11} therefore gives
\begin{equation}\label{smalldiff11}
 \Delta_{\rm a}(g_Z x_a(l),x_a(l))
 \le2(2Q_0^{-32}+Q_0^{-60})\le Q_0^{-30}.
\end{equation}
The same conclusion holds for two actions implementing the same
shear to tolerance \(\pi_0\), with no ordering of \(s,t\).

For the lower bounds on compatible atoms use the local continuity
property
\[
 |b_n(X)-b_n(Y)|\le
 \sqrt{\Delta_{\rm a}(X,Y)}\,\operatorname{dist}(n,o).
\]
For equal degrees, at \(n=\Lambda\) or \(g_Z\Lambda\), the error
in \(P_n\) from \eqref{smalldiff11} is at most
\(Q_0^{-15}Q_0^8 R_0J=r_7J\).
There are three cases.
\begin{enumerate}
\item At the matching center, \(P_{g_Z\Lambda}(g_Zx_a(l))=
P_\Lambda(x_a(l))\ge-r_4J\).
\item At the origin with \(s\le t\), compare \(x_a(l)\) to
\(g_Zx_a(l)\) at \(g_Z\Lambda\). The lower bound is
\(-(r_4+r_7)J\).
\item For a small center \(Z\), assume the additional symmetry
\(h\) implementing the same shear to tolerance \(\pi_0\), with
\((\log q)\operatorname{dist}(h\Lambda,\Lambda)\le r_{10}J\).
Compare \(g_Z x_a(l)\) with \(hx_a(l)\) at \(\Lambda\), and then
change the point to \(h\Lambda\) using \eqref{loclip11}.
The lower bound is \(-(r_4+r_7+r_{10})J\).
\end{enumerate}
These cases exhaust the marked atoms, since in \(M,V\) the center
is zero and \(s\le t\). All three bounds are at least \(-r_2J\).

\paragraph*{\normalfont\itshape The upper estimate on expressions.}
We sum the errors over the occurrences in each expression of
Section~\ref{arithtransfer}.

Use the integer-level comparison on an expression \(T\) of at most
\(Q_0\) expanded atoms. Outside \(4Q_0\mu\) exceptions its reduction
is within \(Q_0(Q_0^{-32}+Q_0^{-60})\le Q_0^{-30}\) in
\(\Delta_p\) of an object fixed by the stabilizer of \(E\).
Indeed the exact filtration is equivariant, and all input variables
\(A_Z(E)\) are fixed by that stabilizer.

The squared distance
between the two indicator filtrations is precisely \(\Delta_p\),
by the probability of unequal indicators. Thus \(N\chi_T\)
is approximable to \(NQ_0^{-15}\), even at tolerance \(90\pi_0\).
Moreover \(-\deg T\le4Q_0D_0'\).

For \(g=g_Z\) and uniform \(E\) within \(10\pi_0\) of \(F\),
\(U_{-Z}(gE)\) is uniform within \(11\pi_0\) of \(F\).
Its stabilizer equals that of \(gE\) since the shear is invertible.
Pulling back the approximating filtration by \(g^{-1}\) proves
approximability of \(g^{-1}\chi_T\) with error \(Q_0^{-15}\).
Equation \eqref{frameupper11} gives
\[
 P_{g\Lambda}(T)=-\mathcal D_\Lambda(g^{-1}\chi_T)
 \le J(r_{10}+r_4+r_{40})\le r_2 J .
\]
Together with \eqref{small11}, this proves both bounds
\eqref{psibounds} from the hypotheses on the system of vectors.

Finally, for \(k=\lceil r_4\rceil\), the filtration
\(v=x\boxplus k\chi_T\) has range at most \(2\rho\).
Using the degree sum bound at the base degree, with error
\(JQ_0^{-60}\), gives
\[
 \mathcal D(v)\le D_0'+4kQ_0D_0'+JQ_0^{-60}
 \le Q_0^{10}\rho D_0'.
\]
To apply \eqref{frameupper11} here one further needs the estimate
for reducing a filtration sum. If outside \(\mu\) additional primes
the distance between its reduction and the sum of the reductions
is at most \(Q_0^{-60}\), and filtration addition contracts
distance in each argument, the sum of the two invariant approximants
gives error \(r_{60}+kQ_0^{-15}+Q_0^{-60}\). Its exceptional set
has size at most \((2+4Q_0)\mu\le Q_0^{10}\mu\).
This proves \eqref{top11} under that estimate. To check the
range in Section~\ref{sub21part2}, use
\(2\rho\le 2J^{1/10}\le J^{1/4}\).
The reduction estimate there concerns the summands separately,
so it suffices to bound \(\mathcal D(x)\) and \(-k\deg T\)
by \(J^3\). Indeed
\[
 \mathcal D(x)\le D_0'=J^2,\qquad
 -k\deg T\le4kQ_0J^2\le4Q_0J^{21/10}\le J^3
\]
since \(k\le\rho\) and \(J\ge Q_0^{200}\).

\section{Interpolation filtrations and divisibility}\label{topic14}
For the representatives of Section~\ref{rep11}, local divisibility is
expressed by orders at interpolation points. We compare the filtration
defined by these orders with the degree filtration after reduction.

\subsection{Polynomial interpolation and the local divisibility estimate}\label{nodes11}
Taylor coefficients bound the local lengths in
Section~\ref{locallength}. The two order conditions require different
translates of the evaluation filtration.

We next prove the length estimate for the particular
nodes. We use the integral matrix degree inequalities
of the arithmetic model. We specialize to translations, so that
jets of ordinary univariate polynomials suffice. The auxiliary
variable here is independent of the Witt variables.

\paragraph*{\normalfont\itshape The evaluation filtration.}
We filter the space of polynomials by their values at the centers in
Section~\ref{rep11}.

Let \(k\ge2\) and \(r\ge1\) be integers. At the nodes
\(v=1,\ldots,k\) let \(x_v\) be integral filtrations of range at most
\(r\) with admissible steps. Put \(R=kr\).
We use the coefficient spaces and matrix actions of the arithmetic
model over \(\mathbb Q\). Thus an object of \(e\) coefficients
is a subobject in the \(e\)-fold direct sum. Coefficient operations
below are rational matrices. The arguments with individual
polynomials express inclusions of images of these matrices.
Define
\[
 W_e=\left\{P:\deg P<e,\quad
 [T^j]P(v+T)\in x_v(r-j)\quad(1\le v\le k,\ 0\le j<e)\right\}.
\]
The symbol \(\deg P\) is polynomial degree, while \(\deg W_e\)
is arithmetic degree. The constraints with \(j\ge2r\) are
vacuous. Equivalently at \(v\) the coefficient tuple belongs to
the image of \(\bigoplus_{j<e}x_v(r-j)\) under the matrix for
\(T^j\mapsto(T-v)^j\). This is the intersection of the resulting spaces with matrices \(\left(\begin{smallmatrix}1&-v\\0&1\end{smallmatrix}\right)\).
For \(z\in\mathbb Q\setminus\{1,\ldots,k\}\) put
\[
 X_z(a)=\operatorname{ev}_z W_{\max(0,R-\lceil a\rceil+1)} .
\]
The spaces \(W_e\) are nested by padding with zero. Multiplication
by any scalar polynomial preserves the jet conditions, since the
coefficient of order \(j\) uses coefficients of orders \(i\le j\),
and \(x_v(r-i)\le x_v(r-j)\). The polynomial
\(\prod_v(T-v)^{2r}\) takes a nonzero value at \(z\).
It follows that \(X_z(-R)=1,\ X_z(R+1)=0\), so \(X_z\) is an
integral filtration of range \(R\).

\begin{lemma}[Exact sequence for evaluation]\label{res:sequence11}
For \(e\ge0\) and \(z\in\mathbb Q\setminus\{1,\ldots,k\}\) there is an exact sequence
\begin{equation}\label{sequence11}
 0\longrightarrow W_e\xrightarrow{\ T-z\ } W_{e+1}
 \xrightarrow{\ \operatorname{ev}_z\ } X_z(R-e)\longrightarrow0 .
\end{equation}
\end{lemma}
\begin{proof}
Evaluation is onto by definition. Multiplication by \(T-z\) is
injective and preserves the jet conditions. Indeed at each \(v\),
\[
 P=(T-z)Q\quad\Longrightarrow\quad
 p_j=(v-z)q_j+q_{j-1},\qquad q_{-1}=0 .
\]
Here \(p_j,q_j\) are Taylor coefficients, and
\(x_v(r-j+1)\subseteq x_v(r-j)\).
Conversely, \(P\in W_{e+1}\), \(P(z)=0\) give a quotient of degree
less than \(e\). Since \(v-z\ne0\), induction gives
\(q_j=(p_j-q_{j-1})/(v-z)\in x_v(r-j)\), hence \(Q\in W_e\).
In particular the step dimensions do not depend on \(z\), by
the dimension identity for kernel and image. This argument also
holds in a residue field when the nodes are distinct and avoid \(z\).
\end{proof}

\paragraph*{\normalfont\itshape Taylor coefficients and the integral image.}
We compute the change in the integral image of Section~\ref{nodes11} under
extraction of a Taylor coefficient.

For \(P\in W_{j+1}\) let \(P^{[i]}(T)=[U^i]P(T+U)\).
For \(0\le i\le j\),
\[
 P^{[i]}(z)\in X_z(R-j-ik).
\]
Indeed, set \(B(T)=\prod_v(T-v)\). In \(P^{[i]}(v+T)\) the
coefficient of order \(h\) is \(\binom{h+i}{i}[T^{h+i}]P(v+T)\).
Since \(T^i\mid B(v+T)^i\), the coefficient of
order \(h\) in \(B^iP^{[i]}\) uses only original coefficients
of orders at most \(h\). Thus \(B^iP^{[i]}\in W_{j+1+(k-1)i}\).
Evaluation at \(z\) and cancellation of \(B(z)^i\) give the result
even with \(ik\) replaced by \((k-1)i\).
Cancellation is performed over the field before taking integral
objects. No invertibility of \(B(z)\) at a specified prime is needed.

Fix \(s\in\Z_{>0},\ u\mid s,\ u>0,\ G\in\mathbb Z_{\ge0}\).
For every prime \(l\) and integer \(j\ge0\), define
\[
 e_{lj}=[X_0(R-j)_l:\operatorname{ev}_0((W_{j+1})_l)]_l .
\]
This is the local image defect of the integral covector
\((1,0,\ldots,0)\) on \(W_{j+1}\). Thus \(e_{lj}\ge0\) and
\(\sum_l(\log l)e_{lj}<\infty\) for each \(j\) by the summability
property of Section \ref{locallength}. In particular the full
prime sum bounds its restriction to \(l\mid u\).
We use the local compatibility that an integral matrix maps the
integral object into the integral object of its rational image,
and multiplication by an integer of valuation \(b\) on
\(\mathcal O_l\) has image in \(B_b\). Then
\begin{equation}\label{taylor11}
 L_l(Gv_l(u);X_0(R-j),X_{-s}(R-j-Gk))\le e_{lj}.
\end{equation}
In fact \(P(0)=\sum_{i=0}^j s^i P^{[i]}(-s)\).
The Taylor maps have integral entries. For \(i<G\) the corresponding
term from the integral object lies in \(X_{-s}(R-j-Gk)_l\) by
the preceding inclusion and monotonicity. For \(i\ge G\),
\(iv_l(s)\ge Gv_l(u)\), so it lies in \(B_{Gv_l(u)}\).
Thus the integral image of evaluation at zero lies in the join
of those two objects.

Taking its colength gives \eqref{taylor11}.
If \(G=0\) or \(l\nmid u\), then \(B_{Gv_l(u)}=\mathcal O_l\)
and the left side is zero. No vanishing of \(e_{lj}\) is needed.

\subsubsection{Bounding the evaluation defects}\label{sub19part3}
We record precisely the higher dimensional forms of the matrix
inequalities used in Section \ref{locallength}.

Write \(d(U)\)
for the dimension, normalized so the full object on \(n\)
coordinates has dimension \(n\) and degree zero. For an injective
integral matrix \(g\) whose maximum absolute entry is \(H\ge1\)
and with \(n_i\) nonzero entries in component \(i\), use
\[
 \deg(gU)\ge\deg U-d(U)\log H-\sum_i\log(1+n_i).
\]
For the projection onto the first block of a total of \(n\)
coordinates use
\[
 \deg U+\sum_l(\log l)[(\operatorname{pr}U)_l:
                    \operatorname{pr}(U_l)]_l
 \le\deg U_0+\deg(\operatorname{pr}U)+n\log2 .
\]
The degree of a direct sum is the sum of degrees. These are
the injective matrix and cut assumptions.

At \(z=0\), the evaluation map in \eqref{sequence11} of Lemma~\ref{res:sequence11} is the projection on
the constant coefficient. Its kernel in the remaining coordinates
is \(W_j\), since multiplication by \(T\) inserts an initial zero.
Hence
\[
 \sum_l(\log l)e_{lj}
 \le\deg W_j-\deg W_{j+1}+\deg X_0(R-j)+(j+1)\log2 .
\]
Sum from \(j=0\) to \(2R-1\). Since \(W_0=0\), we get
\begin{equation}\label{tel11}
 \sum_{0\le j<2R}\sum_l(\log l)e_{lj}
 \le-\deg W_{2R}-\mathcal D(X_0)+R(2R+1)\log2 .
\end{equation}

For the remaining degree use the integral \(2R\)-by-\(2R\) jet matrix
\[
 A_{(v,h),i}=\begin{cases}\binom ih v^{i-h}&h\le i,\\0&h>i,\end{cases}
 \qquad 0\le h<2r,\quad0\le i<2R .
\]
Set \(U=\bigoplus_{v,h}x_v(r-h)\). On the direct sum of the full
coefficient object with \(U\), apply the integral isomorphism
\((P,Y)\mapsto(AP-Y,P)\), whose inverse is
\((C,P)\mapsto(P,AP-C)\). The kernel over the first block is
\(W_{2R}\) in the second block. Its source has degree
\(-\sum_v\mathcal D(x_v)\) and dimension at most \(4R\).

The entries have absolute value at most \((2k)^{2R}\) by
\(\binom ih\le2^i\), and each component has at most \(2R+1\) nonzero
entries. Apply the two matrix estimates, dropping the nonnegative
defect and using nonpositivity of the projected degree. This gives
\[
 -\deg W_{2R}\le\sum_v\mathcal D(x_v)
 +8R^2\log(2k)+4R\log(2R+2)+4R\log2 .
\]
The explicit matrix avoids a separate estimate for a change of
coordinates at every node. Since \(R\ge k\ge2\),
\(2R+2\le2kR\), and the total error including \eqref{tel11}
is at most \(19R^2\log(2kR)\). We retain the larger constant
\(186\).

\begin{lemma}\label{pencil11}
For \(a_0\in\Z,\ L\in\Z_{>0}\) there exists
\(c\in(a_0,a_0+L]\cap\Z\) such that
\[
 L\,L(u,G;X_0(c),X_{-s}(c-Gk))
 \le\sum_{v=1}^k\mathcal D(x_v)-\mathcal D(X_0)
       +186 R^2\log(2kR).
\]
\end{lemma}
\begin{proof}
Write \(\lambda_c=L(u,G;X_0(c),X_{-s}(c-Gk))\).
For \(c\le-R\) both steps are full, and for \(c>R\) the source is zero.
Thus \(\lambda_c=0\) unless \(c=R-j,\ 0\le j<2R\).
Multiply \eqref{taylor11} by \(\log l\), sum over \(l\mid u\)
and sum over the interval. Nonnegativity permits extension to
all \(j<2R\) and all primes on the right of \eqref{tel11}.
Conclude by
\[
 L\min_{a_0<c\le a_0+L}\lambda_c
 \le\sum_{a_0<c\le a_0+L}\lambda_c
 \le\sum_{0\le j<2R}\lambda_{R-j}.\qedhere
\]
\end{proof}

\paragraph*{\normalfont\itshape Return to the two order atoms.}
We apply the evaluation estimates separately to the two translates used in
Section~\ref{arithtransfer}.

At \(l=U_{if}\) write
\(s=Z_{v_i l},\ u=w_{if}\), so \(0<s\le\exp(3J)\), \(u\mid s\).
Write \(a\) for the array with its only nonzero entry one on
the first member of the unique pair over \(l\) at level zero.
Put \(g=(1-e)G_{if}\nu\), \(0\le g\le Q_0\).

The two atoms \(Y_f,Y'_f\) have parameters \(\alpha,\alpha-g\)
where \(\alpha=A_0-((1-e)\theta-e)\nu\).
Let \(l_1,l_2\) be their integer levels from \eqref{level11}.
Take \(k=Q_0^{122}\) and node filtrations that are translates
of \(g_{Z_{v_i}}x_a\), of common range \(r\), with
\(R=kr\le J^{1/10}\). We shall use the following representation
property of the interpolation construction:
\begin{itemize}
\item \(X_0\) represents \(ka\) on the moved system of vectors and \(X_{-s}\)
represents \(ka\) after subtracting \(s\) times the second
coordinate from the first at the indicated pair. Errors are at
most \(2kr_{60}\), tolerance \(98\pi_0\), with at most \(2\mu\)
exceptions and degrees \(\mathcal D\le2D_0'\).
\end{itemize}
The last estimate in Section~\ref{interp11} gives these two
representatives by applying \eqref{reducejet11} and \eqref{resp11}
at \(z=0,-s\). Section~\ref{common257} verifies \(u\mid s\)
and the size bound for these choices.

Since
\(2r_{60}\le r_{52}\), changing from the moved system of vectors to
\(U_{Z_{v_i}}F\) contributes at most \(\pi_0\) in disagreement.
After the subtraction the corresponding shear coefficient is zero.
At all other pairs the two weights are zero, so shear invariance
there gives the unshifted system of vectors for \(X_{-s}\).

Pulling \(X_0\) back by \(g_{Z_{v_i}}^{-1}\) permits use of
\eqref{heightlower11} with \(N=k\). Invariance of degree gives
\[
 \sum_v\mathcal D(x_v)-\mathcal D(X_0)
 \le k(r_{60}+3r_9)R_0J\le4kr_9R_0J .
\]
Moreover \(186R^2\log(2kR)\le J\), since \(k\le R\le J^{1/10}\)
and \(186J^{1/5}\log(2J^{1/5})\le J\) for \(J\ge100^{60}\).

Take \(G=\lceil g\sigma\rceil,\ L=k\lceil r_4\rceil\),
\(a_0=kl_1-L\) in Lemma \ref{pencil11}. With
\(A=X_0(c),\ B=X_{-s}(c-Gk)\), monotonicity in the depth gives
\[
 L(u,g\sigma;A,B)\le L(u,G;A,B)
 \le\frac{5kr_9R_0J}{kr_4}=5r_5J .
\]
Here \(kr_9R_0\ge1\). We have
\[
 |c/k-l_1|\le2r_4,\qquad
 |c/k-G-l_2|\le 2r_4+1+2r_4\le5r_4 ,
\]
because \(l_1-\sigma\alpha\) and \(l_2-\sigma(\alpha-g)\)
both belong to \([0,2r_4]\).
Use \eqref{stepapprox11} with \(N=k\) at \(l_1,l_2\).
The approximations of \(A,B\) have errors \(Q_0^{-32}+4Q_0^{-4}\)
and \(Q_0^{-32}+10Q_0^{-4}\), each with parameter \(4\).
The corresponding original atoms have error \(Q_0^{-32}\)
and parameter \(3\) at those same levels. Lemma \ref{combine11}
twice gives
\[
 r_{\rm a}(Y_f,A)+r_{\rm a}(B,Y'_f)
 \le28Q_0^{-4}+8Q_0^{-32}+4Q_0^{-60}\le30Q_0^{-4}.
\]
Thus by the triangle inequality and the local dimension bound,
\begin{align*}
 L(u,g\sigma;Y_f,Y'_f)
 &\le5r_5J+(\log u)g\sigma\cdot30Q_0^{-4}\\
 &\le5r_5J+90r_3J\le3r_2J .
\end{align*}
Divide by \(\sigma J\) and use \eqref{small11} to get
\(\lambda_f(Y_f,Y'_f)\le\delta\).

\subsection{Continuity and reduction of the interpolation filtration}\label{interp11}
We compare the jet equations of Section~\ref{nodes11} before and after
reduction, with the Frobenius action normalized by the depth.

We prove the representation property used in Section \ref{nodes11}
up to a pairing estimate for the residue model. We work only with
distinct finite nodes and an evaluation point away from them.
This permits a direct argument for the continuity assertion and the reduction step.

\paragraph*{\normalfont\itshape Mean, translations and contraction.}
We isolate the constant direction before applying contraction to the
filtrations of Section~\ref{nodes11}.

Allow different integral ranges \(r_v\ge0\) in the definition of
\(W_e\), replacing \(R\) by \(\sum_v r_v\). Write
\(\mathcal I_z((x_v)_v)=X_z\). Denote the mean of a filtration by
\(\operatorname{av}(x)=B(1,x)\).

\begin{lemma}[Mean of an interpolated filtration]\label{res:mean11}
For integral input filtrations of ranges \(r_v\) and \(z\) outside the nodes,
\begin{equation}\label{mean11}
 \operatorname{av}(X_z)=\sum_v\operatorname{av}(x_v).
\end{equation}
\end{lemma}
\begin{proof}
Indeed \(W_{2R}\) is carried isomorphically onto
\(\bigoplus_v\bigoplus_{0\le j<2r_v}x_v(r_v-j)\) by the jet matrix.
The scalar matrix is invertible by the Chinese remainder
theorem~\cite[\S~7.6, Theorem~17]{DF} for the relatively prime powers \((T-v)^{2r_v}\). Its inverse acts
on coefficient objects as well. Consequently
\[
 d(W_{2R})=\sum_v(r_v+\operatorname{av}(x_v)).
\]
For unequal ranges the proof of Lemma~\ref{res:sequence11}
uses \(r_v\) in place of \(r\) at each \(v\). Summing the dimension equalities of \eqref{sequence11} gives
\(d(W_{2R})=R+\operatorname{av}(X_z)\), as claimed.
For \(R=0\) all filtrations are zero.
\end{proof}

Increasing \(r_v\) by one for the same filtration forces \(P(v)=0\)
at that node. Division by \(T-v\) restores precisely the original
conditions there and at the other nodes, by the recurrence used in
\eqref{sequence11}. The increase of \(R\) by one compensates for
the degree change, and \(z-v\ne0\).

Thus the result is independent
of the chosen ranges. Translating the weights of one input by
\(h\in\Z\) translates the output weights by \(h\). To see this
choose the old range large enough and change it to \(r_v+h\).
The local steps in the jet conditions do not change, and the
degree cutoff moves by \(h\).

Finally the output is increasing
in every input under stepwise inclusion, using common ranges.

\begin{inputclaim}[Contraction of interpolation]\label{res:interplip11}
For two lists \(x,y\) of integral filtrations at the same nodes
and an evaluation point \(z\) distinct from them,
\begin{equation}\label{interplip11}
 \operatorname{dist}(\mathcal I_z(x),\mathcal I_z(y))
 \le\sum_v\operatorname{dist}(x_v,y_v),\qquad
 \|\mathcal I_z(x)\|\le\sum_v\|x_v\|.
\end{equation}
\end{inputclaim}
\begin{proof}
Fix all nodes except one, writing \(P(x)\) for the resulting output.
For integer \(h\ge0\), let \(y+h\) denote translation of weights.
The filtration \(w(t)=x(t)\wedge y(t-h)\) is integral of bounded range.
By monotonicity, \(P(w)(t)\le P(x)(t)\wedge P(y)(t-h)\).
For any two filtrations \(x,y\) write \((U,V)\) for their joint
weights as in Section \ref{select11}. Then
\[
 \mathbb E(U-V-h)_+=
 \int_{\mathbb R}\big(d(x(t))-d(x(t)\wedge y(t-h))\big)\,dt
 =\operatorname{av}(x)-\operatorname{av}(w).
\]
This follows by measuring the interval \(V+h<t\le U\) for each
pair. If \(U',V'\) are the joint output weights, we get
\[
 \mathbb E(U'-V'-h)_+\le
 \operatorname{av}(P(x))-\operatorname{av}(P(w))
 =\mathbb E(U-V-h)_+ .
\]
Indeed the contribution of the fixed nodes cancels by
Lemma~\ref{res:mean11}. Both sides are affine between successive
integers since \(U-V\) and \(U'-V'\) are integer valued. Thus the
inequality holds for all \(h\ge0\). Interchange the two inputs,
add and integrate, using \(2\int_0^\infty (a-h)_+\,dh=(a_+)^2\).
The result is \(\operatorname{dist}(P(x),P(y))\le
\operatorname{dist}(x,y)\). Changing the inputs one at a time gives the first inequality.
For the second inequality use zero inputs with ranges zero,
whose output is zero.
\end{proof}

\paragraph*{\normalfont\itshape The Frobenius normalization.}
We account for the powers of the residue characteristic in the jet
coordinates of Section~\ref{nodes11}.

Over characteristic \(p\) suppose all the nodes and \(z\) belong to
\(\F_p\). If \(D=p^f\), then
\begin{equation}\label{froblip11}
 \mathcal I_z((Dx_v)_v)=D\mathcal I_z((x_v)_v)
\end{equation}
for integral inputs, where dilation multiplies all weights by \(D\).
Use ranges \(Dr_v\) and decompose uniquely
\[
 P(T)=\sum_{i=0}^{D-1}T^i P_i(T^D).
\]
At \(v\), \(T^D=v+(T-v)^D\). The \(D\) successive coefficients
of orders \(Dj,\ldots,Dj+D-1\) must all lie in
\(x_v(r_v-j)\), since \(\lceil r_v-j-i/D\rceil=r_v-j\)
for \(0\le i<D\). More generally, if \(w^D=v\), put
\(c_{ij}=[U^j]P_i(v+U)\). The Frobenius identity gives
\[
 P(w+T)=\sum_{i<D}(w+T)^i\sum_{j\ge0}c_{ij}T^{Dj},
 \quad
 [T^{Dj+s}]P(w+T)=
 \sum_{i=s}^{D-1}\binom is w^{i-s}c_{ij}\quad(0\le s<D).
\]
Indeed each factor \((w+T)^i\) has degree less than \(D\),
so different \(j\)'s contribute in disjoint intervals.
For a fixed \(j\), if the \(D\) coefficients on the left lie in
the given step, descending from \(s=D-1\) to \(s=0\) recovers
each \(c_{sj}\) in that step by subtracting the terms with \(i>s\).

The diagonal is one in every characteristic. The converse follows
by addition, so the new conditions are equivalent to the original
ones on every \(P_i\). Here \(w=v\).
At output level \(a\), the degree bound on \(P_i\) is
\[
 \deg P_i\le
 \left\lfloor\frac{DR-\lceil a\rceil-i}{D}\right\rfloor
 =R-\left\lceil\frac{a+i}{D}\right\rceil
 \le R-\lceil a/D\rceil .
\]
Indeed \(Dj+i\le DR-\lceil a\rceil\) is equivalent to
\(D(R-j)\ge a+i\) for integral \(j\). A negative cutoff forces
\(P_i=0\), and \(i=0\) attains the largest cutoff.

Since \(z^D=z\), evaluation of every summand belongs to \(X_z(a/D)\),
and the zeroth summand alone realizes all of it. This proves
\eqref{froblip11}.

For real filtrations of finite second moment, dilate by \(p^f\),
clip at \(\pm fp^f\) and round to integral weights.
After rescaling each input, the distance to its original value
is at most \(p^{-f}+\|(|U|-f)_+\|_2\), tending to zero by dominated
convergence~\cite[Theorem~2.24]{Folland}, since
\((|U|-f)_+^2\le |U|^2\in L^1\).

At two different stages dilate the earlier integral
data to the later scale using \eqref{froblip11}. Now
\eqref{interplip11} of Proposition~\ref{res:interplip11} proves that the normalized outputs are Cauchy
and independent of rounding conventions. In the complete filtration
space their limit gives the interpolation filtration.

Frobenius fixes all the evaluation points involved.
The two inequalities \eqref{interplip11} persist in the limit, and
on integral data the limit agrees with the ordinary jet construction.

\paragraph*{\normalfont\itshape Reduction of the jet equations.}
We prove a version of the reduction estimate sufficient for the
negative translations. Use \(z=0\) or \(-s\), \(0<s\le\exp(3J)\),
and the ranges \(R=kr\le J^{1/10}\) of Section \ref{nodes11}.

Suppose all the \(x_v\) have \(\mathcal D(x_v)\le J^{5/4}\).
Write \(\overline X\) for reduction and use the following
integral matrix property of the model for every integral matrix \(B\):
\[
 \overline{B}\,\overline U\le\overline{BU},\qquad
 d_p(\overline{BU})-d_p(\overline B\,\overline U)
 \le [(BU)_p:B(U_p)]_p .
\]
These assertions follow from \eqref{cost192}. For a unimodular
matrix apply the inclusion also to the inverse to obtain equality.
For direct sums write \(U=\bigoplus_j U_j\), with integral
injections \(\iota_j\) and projections \(\pi_j\). Then
\[
 \bar\iota_j\overline{U_j}\le\overline{\iota_jU_j}\le\overline U,
 \qquad
 \bar\pi_j\overline U\le\overline{\pi_jU}=\overline{U_j}.
\]
Taking the sum of the first inclusions and the intersection of the
inverse images in the second gives
\(\overline U=\bigoplus_j\overline{U_j}\).
The degree inequality for projection in Section \ref{nodes11}
controls the weighted sum of the right sides for projections.

Let \(W'_e\) be the residue equations on the reduced input
filtrations. For \(1\le e\le2R\), apply the same graph matrix as
before with \(A_e\) consisting of the first \(e\) columns of \(A\).
Write \(V_e\) for the image of the full \(e\)-coordinate object
and the jet object \(U\) under \((P,Y)\mapsto(A_eP-Y,P)\).

It has \(e+2R\le4R\) coordinates.
Write \(\pi\) for projection onto the first \(2R\) coordinates and
\(\iota\) for insertion into the last block. Since the inverse graph
matrix sends \((C,P)\) to \((P,A_eP-C)\), it too is integral. Hence
\(\overline{V_e}\) is exactly the graph construction on the reduced
direct sum. In particular
\[
 V_e\cap\ker\pi=\iota W_e,\qquad
 \overline{V_e}\cap\ker\bar\pi=\bar\iota W'_e,\qquad
 \bar\iota\overline{W_e}\le\overline{\iota W_e}\le\overline{V_e}.
\]
This proves \(\overline{W_e}\le W'_e\) even at primes at which nodes
coincide. Using preservation of dimension twice, we obtain
\begin{align*}
 d_p(W'_e)-d_p(\overline{W_e})
 &=d_p(\overline{V_e})-d_p(\bar\pi\overline{V_e})
   -d(V_e)+d(\pi V_e)\\
 &=d_p(\overline{\pi V_e})-d_p(\bar\pi\overline{V_e})\\
 &\le[(\pi V_e)_p:\pi((V_e)_p)]_p .
\end{align*}
Therefore
\begin{align}
 \sum_p(\log p)\big(d_p(W'_e)-d_p(\overline{W_e})\big)
 &\le-\deg V_e+4R\log2\nonumber\\
 &\le kJ^{5/4}+16R^2\log(2kR).\label{kernjet11}
\end{align}
Indeed both degree terms on the right of the projection inequality
are nonpositive. For the second line the matrix loss is at most
\(8R^2\log(2k)+4R\log(2R+2)\).

For evaluation at \(z\), make the unimodular change
\[
 P\longmapsto \left(P(z),\frac{P(T)-P(z)}{T-z}\right).
\]
The inverse is \((c,Q)\mapsto c+(T-z)Q\). The entries of the
forward matrix have absolute value at most
\(\max(1,|z|)^{e-1}\) by the geometric sum formula.
Let \(b_{pe}\) be the dimension of
\(\overline{\operatorname{ev}_z W_e}\) minus that of
\(\operatorname{ev}_{\bar z}\overline{W_e}\). Applying the matrix
and projection bounds successively gives
\begin{align*}
 \sum_p(\log p)b_{pe}
 &\le \deg W_{e-1}-\deg W_e+\deg X_z(R-e+1)\\
 &\hspace{12mm}{}+3Je(e-1)+e\log(1+e)+e\log2 .
\end{align*}
Here \eqref{sequence11} identifies the kernel in the new coordinates
with \(W_{e-1}\). Both sides of the defining dimension difference
come from the same projection since the change is unimodular.
Summing and using the bound on \(-\deg W_{2R}\) gives
\begin{equation}\label{jetcharge11}
 \sum_{p,e}(\log p)b_{pe}+\mathcal D(X_z)
 \le kJ^{5/4}+50JR^3\le J^{3/2}.
\end{equation}
Indeed \(\sum_{e\le2R}e^2\le8R^3,\ \log(2kR)\le J,\ R\ge2,\ J^{27/20}+50J^{13/10}\le J^{3/2}\) at the stated scale.
In particular the degree bound for the output holds.

We give a uniform bound for the reduction error. For \(p>2k+8\)
put
\[
 \Delta_{pe}=d_p(W'_e)-d_p(\overline{W_e}),\qquad
 H_p=2\sum_{e=1}^{2R}\Delta_{pe}.
\]
These quantities are independent of the evaluation point, and
\(\Delta_{p0}=\Delta_{p,2R}=0\). Indeed at \(e=0\) both spaces
vanish, and at \(2R\) the jet matrix is invertible in both fields
by distinctness of the nodes, so both dimensions equal the sum
of the step dimensions.

Let \(z\) be any integer with \(\bar z\) distinct from the reduced
nodes and set \(X'_z=\mathcal I_{\bar z}((\overline{x_v})_v)\).
For \(1\le e\le2R\) write
\[
 A_e^z=\overline X_z(R-e+1),\quad
 B_e^z=X'_z(R-e+1),\quad
 C_e^z=\operatorname{ev}_{\bar z}\overline{W_e}
 \le A_e^z\cap B_e^z .
\]
The inclusion uses integrality of evaluation and
\(\overline{W_e}\le W'_e\). The image of a subobject under a
linear map loses at most its codimension in the source, so
\(d_p(B_e^z)-d_p(C_e^z)\le\Delta_{pe}\). Subtracting
\eqref{sequence11} in the two fields gives exactly
\[
 d_p(B_e^z)-d_p(A_e^z)=\Delta_{pe}-\Delta_{p,e-1}.
\]
Thus \(b_{pe}=d_p(A_e^z)-d_p(C_e^z)\le\Delta_{p,e-1}\).
In particular the first step has \(b_{p1}=0\). The sum \(B_p\)
of the dimension distances between corresponding steps satisfies
\[
 B_p\le\sum_{e=1}^{2R}(\Delta_{pe}+\Delta_{p,e-1})=H_p .
\]
By \eqref{kernjet11}, \(k\le R\le J^{1/10}\) and
\(\log(2kR)\le J\),
\[
 \sum_{p>2k+8}(\log p)H_p
 \le4R(kJ^{5/4}+16R^2\log(2kR))
 \le4J^{29/20}+64J^{13/10}\le J^2 .
\]
Since both filtrations have weights in \([-R,R]\), their squared
distance is at most \(2RB_p\). Indeed the integral of the step
distances equals \(\mathbb E|U-V|\) by the joint distribution,
and the integral equals the sum \(B_p\) for integer weights.
Thus outside at most \(2J^4\) more primes we have
\begin{equation}\label{reducejet11}
 \operatorname{dist}(\overline X_z,X'_z)\le\sqrt{2R}/J .
\end{equation}
Here we discard primes with \(H_p>J^{-2}\), using
\(\log p>1/2\). This single exceptional set works simultaneously
for all integers \(z\) avoiding the nodes modulo the prime.
For a fixed \(z=0\) or \(-s\) in the stated range we must also
exclude primes dividing \(\prod_v(z-v)\).

At most \(2k(3J+\log(k+1))\) primes divide the product above,
since \(|z-v|\le(k+1)\exp(3J)\). In our prime set
\(p\ge R_0^3\ge Q_0^{180}>2k+8\).
The total number discarded is at most \(J^5\).
This proof trades the sharper general height estimates in the
source for the available bound on \(s\).

\paragraph*{\normalfont\itshape The residue pairing needed for the negative translations.}
We state the pairing needed to treat the other sign in
Section~\ref{nodes11}.

Write \(F'=g_{Z_{v_i}}F\). Its coordinates are independent and have
the same joint law as \(F\). Call the active pair \(\alpha,\gamma\),
in that order. Let \(U_v\) here denote the single shear by \(v\)
from \(\gamma\) into \(\alpha\), leaving all other coordinates
unchanged. Assume \(z_\alpha\ge z_\gamma+t^2\).

For \(1\le v\le k\), add \(vF'_\gamma\) to \(F'_\alpha\) cyclically
on its defining interval. This permutes the possible tuples
with equal probabilities. On a finite product model it permutes
the corresponding equal-size fibers. More generally the same
construction uses a measure-preserving identification of the
fibers, which is required to belong to the symmetry group of the
model. The probability of wraparound is bounded by
\[
 \frac{v\lfloor\exp z_\gamma\rfloor}
 {2\lfloor\exp z_\alpha\rfloor+1}
 \le k\exp(-t^2)\le\pi_0
\]
by \(k=Q_0^{122}\le t\) and \(\log J\le t\).
Use these permutations \(h_v\) to form
\(x_v=h_v g_{Z_{v_i}}x_a\). In addition to \eqref{level11}
we require the original representative to have range
\(r=\lfloor t^{b_0+16}\rfloor\), where \(b_0\) is the level
exponent, and degree \(\le J^{5/4}\). We use
\(t^{10(b_0+30)}\le J\), so \(kr\le J^{1/10}\).
The range and degree bounds follow from Section~\ref{liftsec11}.

Fix \(z=0,-s\) and a uniform input \(E'\) within \(98\pi_0\)
of \(U_z F'\) modulo \(p^d\). Set \(E=U_{-z}E'\).
For every node \(v\), \(U_v E\) is within \(99\pi_0\) of
\(h_v F'\). Thus outside the original exceptional set,
\[
 \operatorname{dist}(\overline{x_v},y_v)\le r_{60},
 \quad y_v=\mathcal F_p(U_v E,a),\qquad
 y_z=\mathcal F_p(E',a).
\]
The exceptional set is the same for all \(v\) by equivariance:
pull back the input by the symmetry at the node.
Put \(Y=\mathcal I_{\bar z}((y_v)_v)\).
These residue filtrations have the same norm \(n\) by their
common covariance. The estimate is
\begin{equation}\label{resp11}
 \langle Y,y_z\rangle\ge k n^2-\kappa-\epsilon_*,
 \qquad 0\le\epsilon_*\le dR_0^2/(2t^2).
\end{equation}
Here the active weight sequence is \((1,0,\ldots,0)\), the second
one is zero. The tail sums of the first sequence are \(1,0,\ldots\),
so the interlacing inequalities hold and the difference
of the two weighted first moments is exactly \(\kappa\).
Section~\ref{pairinterval11} proves the pairing bound for
these interlacing sequences. Section~\ref{common257} applies it
to the moved pair.

By \eqref{interplip11}, \(\|Y\|\le kn\). Consequently
\[
 \operatorname{dist}(Y/k,y_z)^2
 =\|Y\|^2/k^2+n^2-2\langle Y,y_z\rangle/k
 \le2(\kappa+\epsilon_*)/k\le R_0^2/k .
\]
Here \(d/t^2\le1/5\). Applying \eqref{interplip11}
again and \eqref{reducejet11} gives
\[
 \operatorname{dist}(\overline X_z,k y_z)
 \le\sqrt{2R}/J+kr_{60}+\sqrt{k}R_0\le2kr_{60}.
\]
Indeed \(\sqrt{k}=Q_0^{61}\) and
\(\sqrt{2R}/J\le1\le(1-Q_0^{-1})kr_{60}\).
At most \(\mu+J^5\le2\mu\) primes have been excluded for each
\(z\). Thus the representation property of Section \ref{nodes11}
follows from the matrix, symmetry and residue hypotheses above.

\subsection{Sums of filtrations and the nearby degree filtration}\label{sum11}
We control sums of the filtration steps of Section~\ref{rep11} and the
degree condition used in Section~\ref{arithtransfer}.

We verify the estimates for sums used in Sections \ref{changeplace}
and \ref{rep11}. The argument here uses the large margin between
the range of the integral filtrations and \(J\). It suffices for
the present specialization.

\subsubsection{A summation identity}\label{sub21part1}
We express the dimension change for the sums in Section~\ref{arithtransfer}
as a sum of successive differences.

Let \(x,y\) be integral filtrations of range at most \(R\ge1\);
write \(X_i=x(i), Y_j=y(j)\). For \(-2R<t\le2R\) integral put
\[
 Z_i(t)=\bigvee_{h=-R}^i (X_h\wedge Y_{t-h})\quad(-R\le i\le R).
\]
Then \(Z_{-R}(t)=Y_{t+R}\), \(Z_R(t)=(x\boxplus y)(t)\).
For \(i>-R\),
\[
 Z_{i-1}(t)\wedge X_i\wedge Y_{t-i}=X_i\wedge Y_{t-i+1}.
\]
Indeed \(Z_{i-1}(t)\le Y_{t-i+1}\) and its last summand
contains the right side. For \(P=P_n\), or \(P=\deg\), equations
\eqref{degreeplace11} and \eqref{deg11} imply
\[
 P(Z_i(t))\ge P(Z_{i-1}(t))
 +P(X_i\wedge Y_{t-i})-P(X_i\wedge Y_{t-i+1})-4 .
\]
Sum first over \(i\), then over \(t\). For each \(i>-R\) the
two end terms are \(P(X_i)\) and \(P(0)\), and the initial
terms sum to \(\sum_{j=-R+1}^R P(Y_j)\), since \(P(0)=P(1)=0\).
Thus
\begin{equation}\label{boxsum11}
 \mathcal D_n(x\boxplus y)
 \le\mathcal D_n(x)+\mathcal D_n(y)+32R^2 .
\end{equation}
The same bound holds for \(\mathcal D\).
For \(R\le J^{1/4}\), \(32R^2\le JQ_0^{-60}\)
since \(J\ge Q_0^{200}\). This proves \eqref{add11}.
With \(P=d_{\rm a}\) the identity is exact with zero defect,
after subtracting the step at zero. In particular the mean of a
sum is the sum of the means.

Addition contracts the filtration distance in each variable.
Indeed for fixed \(y\), the map \(x\mapsto x\boxplus y\) is
increasing, commutes with weight translation, and adds the
constant \(\operatorname{av}(y)\) to the mean. The proof of
\eqref{interplip11} with the input \(x\wedge(x'+h)\) now applies
verbatim to integral filtrations.

For finite real weights one
can take all real \(h\ge0\) in the proof, since mean additivity
follows from the array formula of Section \ref{changeplace}.
Approximation and completion give the assertion for finite second
moments. This argument does not require associativity of arbitrary
sums. Below a sum of more than two filtrations uses a fixed order.

\subsubsection{Exceptional primes for sums and distances}\label{sub21part2}
A single exceptional set suffices for both operations in the comparison of
Section~\ref{select11}.

For integral filtrations \(x,y\) assume
\[
 R\le J^{1/4},\qquad
 \mathcal D(x),\mathcal D(y)\le J^3.
\]
At each internal node of an expression formed from their steps
put \(j_p(U,V)\) for the defect of its two arithmetic operands.
Each evaluation after reduction differs from the reduction of
the evaluation by at most the sum of these defects in \(\Delta_p\).

This follows by induction from \eqref{redlaw11} and the proof of
Lemma \ref{combine11}. In an expression with \(s\) atoms,
\(4-\deg U\le s(4+J^3)\) at its root, by \eqref{deg11}.
Therefore at any of its internal nodes
\[
 \sum_p(\log p)j_p(U,V)\le s(4+J^3).
\]
For one \(Z_R(t)\), \(s=2(2R+1)\le6R\).
Sum over \(4R\) thresholds and fewer than \(6R\) internal nodes
per threshold. If \(B_p\) denotes the sum of step distances between
\(\operatorname{red}_p(x\boxplus y)\) and
\(\operatorname{red}_p x\boxplus\operatorname{red}_p y\), then
\[
 \sum_p(\log p) B_p\le144R^3(4+J^3).
\]
The squared filtration distance is at most \(4RB_p\), since both
ranges are at most \(2R\). Hence the primes where the distance
exceeds \(Q_0^{-60}\) number at most
\[
 1152R^4(4+J^3)Q_0^{120}\le J^6=\mu .
\]
This supplies the reduction estimate at the end of Section \ref{rep11}.

For the distance of the two original filtrations the loss in
squared distance upon reduction is exactly
\[
 2\sum_{i,j=-R+1}^{R}
 \left(d_p(\overline X_i\wedge\overline Y_j)
       -d_{\rm a}(X_i\wedge Y_j)\right).
\]
In fact write each weight as \(-R+\sum_{i=-R+1}^R\mathbf1_{U\ge i}\).
All marginal terms in the squared difference agree before and
after reduction. The cross terms give the display.
Each summand is between zero and \(j_p(X_i,Y_j)\).
The weighted sum of losses over primes is bounded by
\(8R^2(4+2J^3)\). Each loss exceeding one contributes
at least \(\log 2>1/2\). Hence, except at most
\(16R^2(4+2J^3)\le\mu\) primes,
\begin{equation}\label{distcompare11}
 \operatorname{dist}(x,y)
 \le\operatorname{dist}(\operatorname{red}_p x,\operatorname{red}_p y)+1 ,
\end{equation}
since \(a^2\le b^2+1\) for \(a,b\ge0\) implies \(a\le b+1\).

\paragraph*{\normalfont\itshape Construction at weight zero.}
We treat the endpoint of the degree filtration used in
Section~\ref{arithtransfer}.

Use the additivity and Gram identities of the approximate
filtration on the same uniform system of vectors. In particular
\[
 \mathcal F_p(E,a+a')=\mathcal F_p(E,a)\boxplus\mathcal F_p(E,a'),
\]\[
 \operatorname{dist}(\mathcal F_p(E,a),\mathcal F_p(E,a'))^2
 =\kappa\sum_{\alpha,j,l}
 (1+\min(j,l))(a-a')_{\alpha j}(a-a')_{\alpha l}.
\]
Let \(t_\beta=\omega_i(l_\beta)\), \(x=x_{(0,t)}\) and
\(x_\beta=x_{(0,e_\beta)}\). Take \(N=Q_0^{20}\),
\(n_\beta=\lfloor Nt_\beta\rfloor\), and form
\[
 y=\mathop{\boxplus}_{\beta} n_\beta x_\beta,\qquad x'=y/N .
\]
For vanishing coefficients the summand is the zero filtration.
Since \(S\le x_\beta(l_\beta')\) with \(l_\beta'=l((0,e_\beta),0)
\ge0\) by \eqref{level11}, \(S\le x_\beta(0)\).
At each addition the zero step contains the intersection of the
two zero steps. It follows that \(S\le x'(0)\).

Every partial sum and \(Nx\) has range at most
\(bN\rho\le Q_0^{21}J^{1/10}\le J^{1/4}\).
By \eqref{boxsum11} its degree functional is at most
\(bND_0'+bJQ_0^{-60}\le J^3\).
The same bounds apply to single dilates, using
\(\mathcal D(cx)=c\mathcal D(x)\) by change of variable.
Select a prime good for all \(b+1\) representatives, at most
\(b\) additions and \eqref{distcompare11}.

This excludes at most
\((2b+2)\mu<|\mathcal P|\) primes. Use the common coupling
of Section \ref{select11}. By contraction of sums,
the reduced \(y\) differs from the approximate filtration for
\((0,n)\) by at most \(b(Nr_{60}+Q_0^{-60})\).
The reduced \(Nx\) differs from the one for \((0,Nt)\) by
at most \(Nr_{60}\).

The Gram formula bounds the distance
between the two approximants by
\(\sqrt{\kappa bd}\le Q_0R_0\), since there is at most one
nonzero level per component and the rounding error is less than one.
Thus
\[
 \operatorname{dist}(x,x')\le
 (b+1)r_{60}+\frac{1+bQ_0^{-60}+Q_0 R_0}{Q_0^{20}}
 \le r_{10}.
\]
This constructs the \(x'\) of Section \ref{changeplace}.

Finally \(g_Zx\) represents the same degree array on the original
system of vectors with tolerance \(90\pi_0\). Indeed the first component has
weight zero, so deleting that component leaves all weighted
coordinates unchanged under the shear. More explicitly, apply
the restriction identity to the injection of the second
components.

For a uniform input close to \(F\), shear it by \(Z\),
pull back by \(g_Z^{-1}\), and use the \(100\pi_0\) tolerance of
\(x\). Equation \eqref{distcompare11} for \(x,g_Zx\) and a prime
good for both representatives gives
\(\operatorname{dist}(g_Zx,x)\le2r_{60}+1\).
This establishes the remaining filtration distance estimate of
Section \ref{changeplace}.

\section{The local pairing under translation}\label{topic15}
The uniform choice in Section~\ref{select11} depends on how the local
pairing varies with the base point. We bound this variation before choosing
the prime for all positive translates.

\subsection{The local metric and the pairing at a prime}\label{metric11}
We describe the local pairing behind Section~\ref{changeplace} by passing
from finite flags to rays.

We derive the finite versions of the metric statements. All local points used below are bounded. This
allows us to work in finite intervals of the lattice throughout.

\subsubsection{Calculus of flags}\label{sub22part1}
In a modular interval with additive dimension, write \(o_f\)
for the constant filtration of weight zero. Use dimension zero
at the bottom. The mass at the top can be arbitrary. For finite
flags \(x,y\) write \(\langle x,y\rangle=\sum m_{ij}a_i b_j\)
with the array of Section \ref{changeplace}.

The norm squared
is the second moment. If \(x+c\) adds the scalar \(c\) to all
weights, then
\[
 H(x,y;s)=\int_{\mathbb R}\partial(x(t),y(t-s))\,dt
 =\sum m_{ij}(a_i-b_j-s)_+,
\]
where \(u_+=\max(u,0)\). Indeed the summands in the directed
length are the masses for \(a_i\ge t>b_j+s\).

\begin{lemma}[Integral formula and triangle inequality]\label{res:flagintegral11}
For finite flags \(x,y\) the distance satisfies
\begin{equation}\label{flagintegral11}
 \operatorname{dist}(x,y)^2=2\int_0^\infty
 \big(H(x,y;s)+H(y,x;s)\big)\,ds .
\end{equation}
For every finite flag \(z\),
\[
 \operatorname{dist}(x,y)\le\operatorname{dist}(x,z)+\operatorname{dist}(z,y).
\]
\end{lemma}
\begin{proof}
Integrate the preceding positive parts using \(2\int_0^\infty(a-s)_+\,ds=(a_+)^2\).
For \(0<c<1\), insert \(z(t-cs)\) between the two steps to
obtain \(H(x,y;s)\le H(x,z;cs)+H(z,y;(1-c)s)\).
For the reverse direction use \(1-c\) first. Integration bounds
the squared distance by
\(\operatorname{dist}(x,z)^2/c+\operatorname{dist}(z,y)^2/(1-c)\).
For \(a=\operatorname{dist}(x,z)\), \(b=\operatorname{dist}(z,y)\), use
\[
 \frac{a^2}c+\frac{b^2}{1-c}=(a+b)^2+
 \frac{((1-c)a-cb)^2}{c(1-c)},\qquad 0<c<1 .
\]
The infimum is \((a+b)^2\), also when \(ab=0\) by a limit.
We identify points at distance zero.
Distance zero forces equality of steps up to zero length at each
threshold by the array formula.
\end{proof}

For \(S\) in the interval let \(P(U)=d(S\wedge U)\).
Then \(P(U\vee V)+P(U\wedge V)\ge P(U)+P(V)\), by taking the
join of \(S\wedge U,S\wedge V\) inside \(S\wedge(U\vee V)\).
For integral flags of range at most \(R\), use \(Z_i(t)\)
from Section \ref{sum11}. The intersection identity there gives
\[
 P(Z_i(t))-P(Z_{i-1}(t))
 \ge P(X_i\wedge Y_{t-i})-P(X_i\wedge Y_{t-i+1}).
\]
For \(-R<i\le R\), summing over \(-2R<t\le2R\) leaves
\(P(X_i)\) on the right since \(-2R+1-i\le-R\) and
\(2R+1-i>R\). The initial term is \(P(Y_{t+R})\), with
\(Y_{t+R}=0\) for \(t>0\). Hence
\[
 \sum_{t=-2R+1}^{2R}P(Z_R(t))
 \ge \sum_{i=-R+1}^R P(X_i)+\sum_{j=-R+1}^R P(Y_j).
\]
The integral for the output subtracts \(2RP(1)\) on the left,
and those for the inputs subtract \(RP(1)\) each on the right.
Thus \(B(S,x\boxplus y)\ge B(S,x)+B(S,y)\) for integer weights.
Common rescaling proves it for rational weights. Rounding each
weight down to a multiple of \(1/h\) moves the two flags by at
most \(1/h\) in weight and their sum by at most \(2/h\), by
monotonicity and translation.

The integral defining \(B\) then
changes by at most \(2d(S)/h\) for the sum. This proves the real
case. Expand any flag \(z\) by its lowest weight and its successive
positive gaps times the corresponding indicators. The contribution
of the lowest weight is additive by the mean identity. Thus
\begin{equation}\label{superflag11}
 \langle z,x\boxplus y\rangle\ge\langle z,x\rangle+\langle z,y\rangle.
\end{equation}

\paragraph{The defect for a supermodular degree.}\label{greedy22}
Here is a more precise finite form of the preceding calculation. Let \(P(0)=0\) and suppose
\(P(U\vee V)+P(U\wedge V)\ge P(U)+P(V)\).
Write \(X_i,Y_j\) for the decreasing steps at strictly increasing
weights \(a_i,b_j\), starting with the top and appending a zero
step beyond each list. On the product \(I\) of the two index
sets of weights, put
\[
 F(D)=\bigvee_{(i,j)\in D}(X_i\wedge Y_j),\qquad g(D)=P(F(D)).
\]
On upper sets \(F\) preserves joins and meets. Indeed, when a
corner \((i,j)\) is added to an upper set \(D\) to give an upper
set, \(F(D)\le X_{i+1}\vee Y_{j+1}\). Modularity twice gives
\[
 (X_i\wedge Y_j)\wedge(X_{i+1}\vee Y_{j+1})
 =(X_{i+1}\wedge Y_j)\vee(X_i\wedge Y_{j+1})\le F(D).
\]
Thus the dimension increment is the joint mass \(m_{ij}\).
It follows by summation that \(d(F(D))=\sum_D m_{ij}\).
Joins are immediate, and the inclusion
\(F(D\cap E)\le F(D)\wedge F(E)\) is equality by dimension.
In particular \(g\) is supermodular on upper sets.

List the cells \(p_k\) in decreasing order of \(a_i+b_j\),
breaking ties arbitrarily. Each initial segment \(D_k\) is upper.
Set \(D_0=\varnothing\), \(c_{p_k}=g(D_k)-g(D_{k-1})\).
For any upper \(E\) define
\[
 e(E)=\sum_{p\in E}c_p-g(E)\ge0 .
\]
Indeed for \(p_k\in E\), supermodularity on \(D_{k-1}\)
and \(E\cap D_k\) bounds the increment of \(g(E\cap D_k)\)
by \(c_{p_k}\). All initial segments have zero error. For an increasing
weight \(f\) on \(I\), put \(E_t=\{f\ge t\}\). Since
\(\int_{\mathbb R}(\mathbf1_{t\le s}-\mathbf1_{t\le0})\,dt=s\),
\[
 L(f):=\int_{\mathbb R}(g(E_t)-\mathbf1_{t\le0}g(I))\,dt
 =\sum_{p\in I}c_p f(p)-\int_{\mathbb R}e(E_t)\,dt .
\]
The last integrand vanishes outside the weight range. With
\(a(i,j)=a_i,\ b(i,j)=b_j\), the cuts for \(a+b\) are initial segments,
even at ties. Consequently
\[
 L(a+b)-L(a)-L(b)=
 \int_{\mathbb R}\big(e(\{a\ge t\})+e(\{b\ge t\})\big)\,dt .
\]
The three flags here are \(x\boxplus y,x,y\), respectively.
For \(P(U)=d(S\wedge U)\) this computes the full surplus in
the indicator inequality.

\paragraph{Metric consequences.}

\begin{lemma}[Convexity of squared distance]\label{res:convexflag11}
For flags \(x,y,z\) and \(x_c=((1-c)x)\boxplus(cy)\), \(0\le c\le1\),
\begin{equation}\label{convexflag11}
 \operatorname{dist}(z,x_c)^2\le
 (1-c)\operatorname{dist}(z,x)^2+c\operatorname{dist}(z,y)^2
 -c(1-c)\operatorname{dist}(x,y)^2 .
\end{equation}
\[
 \bigl(\operatorname{dist}(x,x_c),\operatorname{dist}(x_c,y)\bigr)
 =\operatorname{dist}(x,y)(c,1-c).
\]
\end{lemma}
\begin{proof}
Write \(d=\operatorname{dist}\). The second moment formula and
\eqref{superflag11} give
\[
 \begin{aligned}
 \|x_c\|^2&=(1-c)\|x\|^2+c\|y\|^2-c(1-c)d(x,y)^2,\\
 \langle z,x_c\rangle&\ge(1-c)\langle z,x\rangle+c\langle z,y\rangle .
 \end{aligned}
\]
Subtract twice the second line from the first and add \(\|z\|^2\).
Taking \(z=x,y\) gives \(d(x,x_c)\le c\,d(x,y)\)
and \(d(x_c,y)\le(1-c)d(x,y)\). Their sum is at least
\(d(x,y)\), so both bounds are equalities.
\end{proof}
Also
\[
 |\langle z,x\rangle-\langle z,y\rangle|
 \le\|z\|\operatorname{dist}(x,y).
\]
Indeed subtract the squared distances to \(Tz\), divide by \(2T\)
and let \(T\to\infty\), using the triangle inequality in both
directions. Subtracting the mean from flags of mass one contracts
distance since the squared distance drops by the square of the
difference of the means.

\paragraph{Completeness for flags.}
We give the passage to arbitrary second moments used in the
residue spaces, including the step convention.
Assume that the dimension interval is complete for
\(\Delta(U,V)=d(U)+d(V)-2d(U\wedge V)\), identifying distance
zero. Write \(M=d(1)\). A decreasing left-continuous flag has
limits \(1,0\) at \(-\infty,+\infty\), respectively.
The joint measure of two such flags has upper rectangle masses
\[
 \mu_{x,y}([a,\infty)\times[b,\infty))=d(x(a)\wedge y(b)).
\]
Indeed finite rectangle differences are the nonnegative masses
of the finite array, and the right hand side is left continuous
in both arguments by contraction of meets. Apply the distribution
function theorem~\cite[Theorem~12.5]{Billingsley} to
\(F(s,t)=d(x(-s)\wedge y(-t))\) and reflect both coordinates.
The limits at infinity give mass \(M\) and the specified marginals.

For clarity, put \(k_s(t)=\mathbf1_{t\le s}-\mathbf1_{t\le0}\).
This is the signed indicator of the interval between \(0\)
and \(s\), open on the left and closed on the right.
For \(\mu=\mu_{x,y}\), \((u,v)\) its coordinates, and
\(G\in L^2(\mu)\), Tonelli's theorem~\cite[Theorem~2.37]{Folland} gives
\[
 \iint |G(u,v)k_u(t)|\,dt\,d\mu
 =\int |Gu|\,d\mu\le\|G\|_2\|x\|.
\]
Thus \(Gk_u\) is absolutely integrable on the product.
Since \(G\in L^1(\mu)\), Fubini's theorem gives
\[
 \int_{\mathbb R}\left(\int_{\{u\ge t\}}G\,d\mu
 -\mathbf1_{t\le0}\int G\,d\mu\right)dt=\int Gu\,d\mu .
\]
In particular \(G=v\) recovers the pairing. Equivalently it
is the integral over \(t,s\) of \(\int k_u(t)k_v(s)\,d\mu\),
since the integral of the absolute product over all three
variables is \(\int |uv|\,d\mu\le\|x\|\|y\|\).
The subtraction at zero must be kept inside the integrals.
Equation \eqref{flagintegral11} of Lemma~\ref{res:flagintegral11} follows by Tonelli applied to
\(\mathbf1_{v+s<t\le u}\) and its transpose for \(s>0\),
and the triangle proof is unchanged.
In particular
\begin{align*}
 \int_{\mathbb R}\Delta(x(t),y(t))\,dt
 &=\int |u-v|\,d\mu_{x,y}\le\sqrt M\operatorname{dist}(x,y),\\
 \Delta(x(t),y(t))&\le
 \mu_x([t-h,t+h])+\operatorname{dist}(x,y)^2/h^2\quad(h>0).
\end{align*}
The integrand in the first line is the mass for which exactly
one of \(u,v\) is at least \(t\). On this event either
\(|u-t|\le h\) or \(|u-v|>h\). Hence convergence in distance
implies convergence of steps at every nonatom of the limiting
law, along the full sequence.

For a Cauchy sequence \(x_i\) choose a subsequence with summable
successive distances. The first estimate gives a full-measure
set \(E\) of thresholds where successive step distances along
the subsequence are summable. Write \(U(t)\) for the limits
there. They decrease since order is closed. Define
\[
 x(a)=\bigwedge_{t\in E,\ t<a}U(t).
\]
An increasing sequence in \(E\) tending to \(a\) suffices
for this meet, since a nested sequence is Cauchy by successive
dimension differences. This defines a left-continuous chain.
At \(a\in E\), \(x(a)\ge U(a)\ge x(b)\) for every \(b>a\),
so \(U(a)=x(a)\) except at the countably many right jumps
of \(d(x(\cdot))\).

The norms of \(x_i\) are bounded by some
\(K\). The bounds \(d(x_i(t))\le K^2/t^2\) for \(t>0\) and
\(M-d(x_i(t))\le K^2/t^2\) for \(t<0\) pass first on \(E\)
and then by left limits. This gives both end conditions.
Moreover, by Fatou's lemma~\cite[Lemma~2.18]{Folland},
\[
 \|x\|^2=2\int_0^\infty t\big(d(x(t))+M-d(x(-t))\big)\,dt
 \le K^2 .
\]
For each fixed \(j\) apply Fatou again in \eqref{flagintegral11}
to the two nonnegative directed lengths, integrating over
\((t,s)\in\mathbb R\times(0,\infty)\). Almost everywhere
both thresholds \(t,t-s\) avoid the null set of failed step
convergence, by translation invariance and Fubini. Thus
\[
 \operatorname{dist}(x_j,x)^2\le
 \liminf_{i\ \mathrm{in\ the\ subsequence}}
       \operatorname{dist}(x_j,x_i)^2 .
\]
The Cauchy bound proves convergence. Distance zero implies
equality first almost everywhere and then everywhere by left
continuity. Finally clipping and rounding approximate any such
flag, by integrating the squared scalar error against its law.
This identifies the completion used for the continuous
extensions above.

\paragraph*{\normalfont\itshape Local points and bounded intervals.}
Use the superscript convention of Section \ref{locallength}.

Write \(O=\mathcal O_q\). For a bounded point \(A\) we have
\(O^L\le A\le O^{-L}\) for some \(L>0\), and \(A^s\le A\)
for \(s\ge0\). Set
\[
 V(A)=R(A,O)-R(O,A),\quad H_q(A,B;s)=R(A,B^{-s}),
 \qquad V(A^{-s})=V(A)+s .
\]
The shift formula follows by shifting both arguments and using
the rank law at \(O\). Indeed \(R(A,B)-R(B,A)=V(A)-V(B)\)
by subtracting lengths above a common lower bound. Put
\begin{equation}\label{localmetric11}
 D_q(A,B)^2=2\int_0^\infty
 (H_q(A,B;s)+H_q(B,A;s))\,ds .
\end{equation}
The integrands vanish for \(s\ge2L\) for a common bound \(L\).
They are decreasing and \(1\)-Lipschitz since the length between
two shifts of a point is their shift difference. In particular
distance zero implies \(R(A,B)=R(B,A)=0\).
The triangle proof of \eqref{flagintegral11} applies with the
intermediate lattice \(C^{-cs}\). Simultaneous shifts are isometries.

We shall use \eqref{convexflag11} of Lemma~\ref{res:convexflag11} for four local points in the
following form. Put \(D_{AB}=D_q(A,B)\) and
\[
 E_C=(1-c)D_{CA}^2+cD_{CB}^2-c(1-c)D_{AB}^2 .
\]
Then
\begin{equation}\label{fourlocal11}
 E_C,E_Z\ge0,\qquad D_{CZ}\le\sqrt{E_C}+\sqrt{E_Z}.
\end{equation}
Here is a finite approximation proof. Take \(M>4L\) and the
interval \([O^M,O^{-M}]\) with lengths divided by \(2M\). In
this interval use the decreasing family
\[
 f_A(t)=(A^t\vee O^M)\wedge O^{-M}.
\]
It is full for \(t\le-M-L\) and zero for \(t\ge M+L\).
Replace \(t\) by \(\lceil ht\rceil/h\) for positive integers \(h\)
to get finite flags. The change in unnormalized directed length
between two arguments after the replacements is at most \(2/h\),
since joining and meeting fixed elements shorten intervals.

The directed lengths vanish for \(s\ge2L\) even after rounding
if \(2L\) is an integer, as we may arrange by enlarging \(L\).
For fixed \(M\), \eqref{flagintegral11} thus passes to the
unrounded integrals by bounded convergence. For \(0\le s\le2L\)
and \(-M+3L\le t\le M-L\) neither argument is truncated and
\[
 R(f_A(t),f_B(t-s))=R(A^t,B^{t-s})=H_q(A,B;s).
\]
Elsewhere the directed length is at most \(H_q(A,B;s)\le2L\),
by contraction, and is zero outside \([-M-L,M+L]\) in \(t\).
Division by \(2M\) and passage to \(M\to\infty\) therefore give
\eqref{localmetric11} for every pair. For the finite flags use
\eqref{convexflag11} with endpoints \(f_A,f_B\), first for \(f_C\)
and then for \(f_Z\), and apply the triangle inequality through
the same intermediate flag. Passing to the two limits in order
proves \eqref{fourlocal11}.

\paragraph*{\normalfont\itshape Lifting a finite filtration.}
We choose integral representatives for the local steps of
Section~\ref{locallength}.

Write \(X(t)=x(t)_q\) and put
\[
 M_q(x)=\bigvee_t X(t)^{-t},\qquad [x]_q=M_q(x^0).
\]
Only the weight endpoints enter the join. It is bounded between
the shifts of \(O\) by the negatives of the least and greatest
weights. Take an increasing grid \(a_0<\cdots<a_h\) containing
all weights, with \(x(a_0)=1\). In the successive join, just
before adding \(X(a_i)^{-a_i}\) the previous point lies below
\(O^{-a_{i-1}}\) and contains \(X(a_i)^{-a_{i-1}}\).
By saturation the latter is its exact intersection with the
new term. Thus
\[
 V(M_q(x))=a_0+\sum_{i=1}^h(a_i-a_{i-1})d_{\rm a}(x(a_i))
 =\operatorname{av}(x).
\]
To estimate \(R(M_q(x),M_q(y))\), include \(M_q(y)\) at the
start and use a common grid. The first term at \(a_0\) contributes
zero. The intersection at step \(i\) now contains in addition
\((x(a_i)\wedge y(a_i))_q^{-a_i}\), whose increment over the preceding
intersection is at least
\((a_i-a_{i-1})d_{\rm a}(x(a_i)\wedge y(a_i))\)
when measured over \(X(a_i)^{-a_{i-1}}\), by saturation again.
Consequently \(R(M_q(x),M_q(y))\le H(x,y;0)\).
Weight translation by \(s\) gives shift \(-s\), proving
\[
 D_q(M_q(x),M_q(y))\le\operatorname{dist}(x,y),\qquad
 D_q([x]_q,[y]_q)\le\operatorname{dist}(x^0,y^0).
\]
For \(y\) constant of weight \(s\) the first directed comparison
is exact since \(M_q(x)\vee O^{-s}=M_q(\max(x,s))\), where the
weights below \(s\) are raised to \(s\). Take volumes and subtract
\(s\). The reverse direction is exact by the volume difference.
It follows that \(D_q([x]_q,O)=\|x^0\|\). The reverse triangle
inequality and contraction now give
\(D_q([Tx]_q,[Ux]_q)=|T-U|\|x^0\|\) for \(T,U\ge0\).

\paragraph*{\normalfont\itshape The limit along a ray.}
We pass from the bounded intervals to the pairing used in
Section~\ref{changeplace}.

For \(V(n)=0\) define
\[
 \mathfrak b(y,n)=\lim_{T\to\infty}
 \frac{T^2\|y^0\|^2-D_q([Ty]_q,n)^2}{2T}.
\]
We prove existence and the identification
\begin{equation}\label{localpair11}
 \mathfrak b(y,n)=\int_{\mathbb R} b_n(y(t))\,dt .
\end{equation}
The integral is unchanged by translating the weights since
\(b_n(1)=V(n)=0=b_n(0)\). Take \(y\) centered, \(A=M_q(Ty)\)
and \(O^L\le n\le O^{-L}\). By the volume difference,
\[
 R(n,A^{-s})=R(A,n^s)+V(n)-V(A)-s .
\]
Subtract the two integrals in \eqref{localmetric11} to obtain
\[
 \frac{D_q(A,O)^2-D_q(A,n)^2}{2}
 =\int_{\mathbb R}\big(R(A,O^{-s})-R(A,n^{-s})\big)\,ds .
\]
For \(s\) at distance greater than \(L\) from every scaled weight,
let \(X=y(s/T)\). All terms of the join below \(s\) lie inside
both reference points. If the first weight above \(s\) is \(a\)
in the scaled flag, the two degrees of adding its term are
\[
 (a-s)d_{\rm a}(X),\qquad
 R(X_q^{-(a-s)},n)=(a-s)d_{\rm a}(X)-b_n(X).
\]
The defining limit for \(b_n\) has stabilized by \(L\) since
\(n\le O^{-L}\). Subsequent increments agree by the same
saturation calculation as for the volume. With no weight above
\(s\) the difference is zero. In the exceptional intervals the
absolute difference is at most \(L\) by the two directed triangle
inequalities, and \(|b_n(X)|\le Ld_{\rm a}(X)\) by comparison
with \(O^{\pm L}\).

For \(h\) weights the error in the whole
integral is at most \(4hL^2\). Divide by \(T\) and substitute
\(t=s/T\) to obtain \eqref{localpair11}.

Subtracting squared distances to the same ray and using the
triangle inequality gives
\begin{align}
 |\mathfrak b(y,n)-\mathfrak b(y,n')|
 &\le\|y^0\|D_q(n,n'),\label{lipray11}\\
 \langle y^0,x^0\rangle\le\mathfrak b(y,[x]_q)
 &\le\|y^0\|\|x^0\|.\label{lowray11}
\end{align}
For the lower bound use
\(D_q([Ty]_q,[x]_q)^2\le\operatorname{dist}(Ty^0,x^0)^2\)
before dividing. These identities prove \eqref{loclip11} and
the step formula for \(\mathcal D_n\) in Section \ref{rep11}.

\subsection{Quantitative change of the base point}\label{supportproof11}
We estimate how the pairing of Section~\ref{metric11} varies with its base
point and with the subobject.

We prove both estimates for finite filtrations.

\paragraph*{\normalfont\itshape The error in the local pairing.}
We estimate the effect of the translation on the pairing of
Section~\ref{metric11}.

Put \(p_i=[w\boxplus i\theta]_q\) for nonnegative integers \(i\),
\(r=\|\theta^0\|\) and
\[
 e=\mathfrak b(\theta,p_0)-\langle w^0,\theta^0\rangle\ge0 .
\]
Contraction gives \(D_q(p_i,p_j)\le|i-j|r\), since centering
commutes with addition after subtracting the two means. We claim
\begin{equation}\label{tangent11}
 \mathfrak b(y,p_1)\ge\mathfrak b(y,p_0)+
 \langle y^0,\theta^0\rangle-\|y^0\|\sqrt{2e}.
\end{equation}
For every integer \(N\ge1\) put \(D=D_q(p_0,p_N)\).
By \eqref{lipray11}, \eqref{lowray11} and \eqref{superflag11},
\[
 rD\ge\mathfrak b(\theta,p_N)-\mathfrak b(\theta,p_0)
 \ge Nr^2-e.
\]
Completing a square, even for \(r=0\), gives
\[
 N^2r^2-D^2=2N(Nr^2-rD)-(Nr-D)^2\le2Ne.
\]
In \eqref{fourlocal11} take \(A=p_0,B=p_N,C=p_1,c=1/N\).
Then
\begin{align*}
 E_C&\le(1-c)r^2+c(N-1)^2r^2-c(1-c)D^2\\
 &=c(1-c)(N^2r^2-D^2)\le 2(1-c)e\le2e .
\end{align*}
Take \(Z=[Ty]_q\) and square \(D_{CZ}\le\sqrt{E_Z}+\sqrt{2e}\).
Here \(\sqrt{E_Z}/T\to\|y^0\|\) by the triangle inequality.
Subtract from \(T^2\|y^0\|^2\), divide by \(2T\) and pass to the
limit. This gives
\[
 \mathfrak b(y,p_1)\ge(1-c)\mathfrak b(y,p_0)+
 c\mathfrak b(y,p_N)-\|y^0\|\sqrt{2e}.
\]
The second pairing is at least
\(\langle y^0,w^0\rangle+N\langle y^0,\theta^0\rangle\).
Let \(N\to\infty\) to obtain \eqref{tangent11}.

For integral filtrations \(u,v\) define the local defect
\[
 I_q(u,v)=\sum_t R\left((u\boxplus v)(t)_q,\
 \bigvee_i (u(i)\wedge v(t-i))_q\right).
\]
The sums over \(t\) and joins over \(i\) use integers. The same
formula integrated over real \(t\) gives the same local defect,
since rounding \(i\) upwards preserves \(u(i)\) and can only
enlarge \(v(t-i)\). Terms with \(t\) outside the sum range vanish.

\begin{lemma}[Defect under addition]\label{res:defb11}
For integral filtrations \(u,v\),
\begin{equation}\label{defb11}
 \mathfrak b(u,n)+\mathfrak b(v,n)
 \le\mathfrak b(u\boxplus v,n)+ I_q(u,v).
\end{equation}
\end{lemma}
\begin{proof}
Use \(Z_i(t)\) of Section \ref{sum11} and put
\(C_i=(u(i)\wedge v(t-i))_q,\ A_i=\bigvee_{h\le i} C_h\)
with the same index limits. Then
\(A_{i-1}\wedge C_i=(u(i)\wedge v(t-i+1))_q\)
by the two inclusions used there and preservation of meets.
Use submodularity of \(R(\,\cdot\,,n)\) on the shifts by
\(-a\) of these objects.

Writing \(F_a(C)=R(C^{-a},n)\) and \(i_0=-R\), we obtain
\[
 F_a(A_R)\le F_a(C_{i_0})+
 \sum_{i=i_0+1}^R\bigl(F_a(C_i)-F_a(A_{i-1}\wedge C_i)\bigr).
\] Enlarging to \(Z_R(t)_q^{-a}\)
contributes at most the summand of \(I_q\). Subtract this upper bound
from \(a d_{\rm a}(Z_R(t))\), expanding the dimension by the
exact arithmetic summation identity. Let \(a\to\infty\) and sum
over \(t\). The same telescoping and \eqref{localpair11} give
\eqref{defb11}.
\end{proof}

For integral \(w,\theta\), \(m_0\ge0\) real and \(N\ge1\) integral,
take \(n=[m_0 w]_q,\ W=\|w^0\|,\ U=\|\theta^0\|,\ B=\|(Nw\boxplus\theta)^0\|,\ P=\langle w^0,\theta^0\rangle\).
Then
\[
 B^2=N^2W^2+2NP+U^2,\qquad
 NW^2+P+\frac{U^2}{2N}-WB=\frac{(NW-B)^2}{2N}\ge0 .
\]
Also
\(\mathfrak b(Nw,n)=Nm_0W^2\) by the ray identity.
The right pairing in \eqref{defb11} of Lemma~\ref{res:defb11} is at most \(m_0WB\).
Since \(\mathfrak b\) is homogeneous in its first argument, we get
\begin{equation}\label{defscaled11}
 \mathfrak b(m_0\theta,n)-m_0^2P
 \le m_0 I_q(Nw,\theta)+m_0^2 U^2/(2N).
\end{equation}

\paragraph*{\normalfont\itshape Excluding primes and estimating the support.}
We bound the primes at which the support comparison of
Section~\ref{metric11} can fail.

For the range and degree bounds of Section \ref{sum11},
\[
 \sum_q(\log q) I_q(u,v)\le144R^3(4+J^3).
\]
In fact the length from \(Z_i(t)_q\) to \(A_i\) increases by
at most \(j_q(Z_{i-1}(t),u(i)\wedge v(t-i))\) at step \(i\),
since adjoining a term shortens the previous interval. Use the
same expression size bound and sum over \(t\). Thus at most
\(288J^2R^3(4+J^3)\le\mu\) primes have \(I_q>J^{-2}\).

Now suppose
\[
 D=J/Q_0^{13},\qquad D-J/Q_0^{60}\le m_0\log q\le D,\quad
 m_0\ge1,\quad N=Q_0^{24},\quad I_q(Nw,\Theta)\le J^{-2}.
\]
Let \(x\) be the degree representative, \(a=\|x^0\|\le Q_0R_0\).
Assume
\begin{equation}\label{thetaclose11}
 \operatorname{dist}(\Theta^0,Q_0^{13}x^0)\le Q_0^2R_0 .
\end{equation}
Set \(\Lambda=[m_0w]_q,\ \xi=[m_0(w\boxplus\Theta)]_q\).
With \(U=\|\Theta^0\|\le Q_0^{13}a+Q_0^2R_0\), we obtain
\[
 (\log q)D_q(\Lambda,\xi)\le D U\le J(a+r_{11}) .
\]
For \eqref{tangent11} applied to \(m_0w,m_0\Theta\),
\eqref{defscaled11} gives
\[
 \sqrt{2e}\le m_0(2/J+U/Q_0^{12})\le3m_0 Q_0^2R_0 .
\]
Put \(s=m_0\log q\). The triangle inequality and homogeneity give
\[
 \operatorname{dist}(s\Theta^0,Jx^0)
 \le s\operatorname{dist}(\Theta^0,Q_0^{13}x^0)
      +(D-s)Q_0^{13}a .
\]
Here \(s\le D\) in the first term and \(0\le D-s\le J/Q_0^{60}\)
in the second. Hence the pairing with \(y^0\) changes by at most
\[
 \|y^0\|\big(D Q_0^2R_0+JQ_0^{-47}a\big)\le2Jr_{11}\|y^0\|.
\]
Thus the combined error is at most \(5Jr_{11}\|y^0\|\).
This proves the first two estimates of \eqref{support11} under
\eqref{thetaclose11} and the stated prime exclusion.

\paragraph*{\normalfont\itshape Continuity in a subobject.}
We supply also the estimate used after \eqref{smalldiff11}
(Section~\ref{sub18part4}). For four points in a flag space write
\[
 [A,B;C,D]=\tfrac12\big(
 d(A,D)^2+d(B,C)^2-d(A,C)^2-d(B,D)^2\big)
\]
with \(d\) denoting distance here. Let \(M\) be the midpoint
of \(A,D\). By \(d(B,C)^2\le2d(B,M)^2+2d(C,M)^2\)
and \eqref{convexflag11} we have
\(2[A,B;C,D]\le d(A,B)^2+d(C,D)^2\).
Subdivide \(AB\) into \(h\) equal segments and \(CD\) into \(k\)
equal segments. This is possible by successive interpolation
from the last point to the endpoint using \eqref{convexflag11}.
The bracket telescopes in each pair, so summing the bound gives
\[
 2[A,B;C,D]\le(k/h)d(A,B)^2+(h/k)d(C,D)^2.
\]
Minimize over positive rational ratios and reverse one pair to
obtain the absolute bound by \(d(A,B)d(C,D)\) for the bracket.
By the finite interval approximation the same holds for \(D_q\).
Take \(A=[T\chi_X]_q,B=[T\chi_Y]_q,C=O,D=n\). Divide by \(T\)
and let \(T\to\infty\). By \eqref{localpair11} and contraction,
\[
 |b_n(X)-b_n(Y)|\le
 D_q(O,n)\operatorname{dist}(\chi_X,\chi_Y)
 =D_q(O,n)\sqrt{\Delta_{\rm a}(X,Y)}.
\]

\subsection{A prime uniform in the positive translations}\label{pos11}
We separate the exceptional primes in Section~\ref{supportproof11} from the
positive translates to which the estimate will be applied.

We now treat the other sign of the interpolation.
For the local comparison we give
a direct calculation using all Taylor coefficients at once.
We use the level bounds
\[
 Q_0^{200}\le t,\quad b_0\ge20,\quad
 R_0=\lceil t^{b_0}\rceil,\quad t^{10(b_0+30)}\le J,\quad
 \log J\le t,
\]\[
 k=Q_0^{122},\quad r=\lfloor t^{b_0+16}\rfloor,\quad R=kr .
\]
We use the same representative condition as in Section \ref{rep11}
on a system of vectors of at most \(Q_0^{15}\) independent coordinates.
A short representative has range \(r\), degree functional at most
\(J^{5/4}\), error \(r_{60}\), disagreement tolerance \(100\pi_0\)
and at most \(\mu\) exceptional primes. Write \(U_u\) for the shear
adding \(uF_\gamma\) to \(F_\alpha\), \(\gamma\ne\alpha\),
where \(z_\alpha\ge z_\gamma+t^2\).

\paragraph*{\normalfont\itshape Interlacing.}
We place the translated steps between two levels of the filtration of
Section~\ref{supportproof11}.

For a nonnegative array \(a\) of sum at most \(Q_0^{28}\), set
\(A_i=\sum_{j\ge i}a_{\alpha j},\ C_i=\sum_{j\ge i}a_{\gamma j}\).
Suppose
\begin{equation}\label{interlace11}
 C_i\le A_i\le C_i+1,\qquad A_{i+1}\le C_i \qquad(0\le i<d).
\end{equation}
Let \(y\) be a short representative. Use nodes \(-1,\ldots,-k\),
cyclic permutations implementing \(U_{-v}\) on the system of vectors and the
corresponding translates of \(y\). The wrap probability is at most
\(k\exp(-t^2)\le\pi_0\) at each node. For \(0\le u\le\exp J\)
integral form \(X_u\) by evaluation at \(u\).
The residue hypothesis for these arrays
is \eqref{resp11} with loss
\[
 \kappa\sum_j(j+1)(a_{\alpha j}-a_{\gamma j})+\epsilon_*
 =\kappa\sum_{i=0}^{d-1}(A_i-C_i)+\epsilon_*
 \le d(\kappa+R_0^2/(2t^2)).
\]
Indeed take node multipliers \(-v\), terminal multipliers \(1,u\)
and evaluation parameter \(\bar u\). The norms are constant by
uniformity. All estimates of Section \ref{interp11} apply since
the absolute values of the nodes are unchanged and the product
excluded there is now \(\prod_v(u+v)\ne0\).
For any uniform \(E'\) agreeing with \(U_u F\) outside probability
\(98\pi_0\), use \(U_{-v}U_{-u}E'\) at the \(v\)-th node.
As \(2(\kappa+R_0^2/(2t^2))\le R_0^2\), the error in representing
\(ka\) on \(U_u F\) is at most
\[
 \sqrt{2R}/J+kr_{60}+\sqrt{kd}R_0\le2kr_{60},
\]
using \(d\le Q_0,\ \sqrt k=Q_0^{61}\). For each \(u\) this
excludes at most \(2\mu\) primes, and
\(\mathcal D(X_u)\le J^{3/2}\) by \eqref{jetcharge11}.

\paragraph*{\normalfont\itshape A simultaneous local estimate.}
Put \(\tau_q=\sum_{j=0}^{2R-1}e_{qj}\), using evaluation at zero and the
negative nodes. By \eqref{tel11} (Section~\ref{sub19part3}) and the graph
bound,
\[
 \sum_q(\log q)\tau_q
 \le kJ^{5/4}+186R^2\log(2kR)\le J^{3/2}.
\]
Thus \(\tau_q\le1\) except at most \(2J^{3/2}\le\mu\) primes.
Fix any such good \(q\), any integer \(m_0\ge1\), and put
\(u=q^{m_0}\). Write \(c=\operatorname{av}(X_0)=\operatorname{av}(X_u)\)
by \eqref{mean11} of Lemma~\ref{res:mean11}. Consider
\[
 A=[(m_0/k)X_0]_q,\qquad B=[(m_0/k)X_u]_q .
\]
Use the compatibility of integral scalar multiplication by
\(q^i\) with shift by \(i\) on the local integral objects.
For \(a=R-j\) and \(P\) in the integral object of \(W_{j+1}\),
\[
 P(0)=\sum_{i=0}^j(-u)^iP^{[i]}(u),\qquad
 P^{[i]}(u)\in X_u(a-ik)_q .
\]
After shifting the entire evaluation image by \(-m_0(a-c)/k\)
each term belongs to
\[
 (X_u(a-ik)_q)^{-m_0(a-c)/k+im_0}
 =(X_u(a-ik)_q)^{-m_0(a-ik-c)/k}\le B.
\]
This uses the Taylor inclusion of Section \ref{nodes11} before
taking the integral image. Enlarging to the corresponding full
step in \(A\) contributes \(e_{qj}\), by shift invariance. The step
at \(-R\) is already in \(B\). Subadditivity of directed length
under joins and equality of volumes give
\(R(B,A)=R(A,B)\le\tau_q\). Both points are bounded by shifts
of size \(2m_0r\), so \eqref{localmetric11} yields
\[
 D_q(A,B)^2\le16m_0r\tau_q\le m_0^2 r_{60}^2.
\]
Indeed \(16Q_0^{120}\le t^{b_0-16}\) and \(R_0\ge t^{b_0}\).
At \(m_0=0\) both lifts are \(O\).

If \(m_0\log q+z_\gamma+t^2\le z_\alpha\) and \(u\le\exp J\),
let \(g\) be the cyclic permutation implementing \(U_u\).
The disagreement probability is at most \(\exp(-t^2)\).
We have
\[
 \operatorname{dist}(X_0,ky),\
 \operatorname{dist}(X_u,kgy)\le3kr_{60}+1 .
\]
For each comparison use \eqref{distcompare11} at a prime good
for both representatives. A uniform input coupled to the original
system of vectors, followed by the required shear, works for both since
the total disagreement is at most \(2\pi_0\). The ranges are
at most \(J^{1/10}\) and the degree functionals at most \(J^2\).
The comparison primes may depend on \(u\). By contraction and
equivariance of the lift,
\begin{equation}\label{moveadj11}
 D_q(g[m_0y]_q,[m_0y]_q)
 \le m_0(7r_{60}+2/k)\le m_0r_{59}.
\end{equation}
Only the exclusion \(\tau_q>1\) concerned the prime \(q\) itself.
This is why \eqref{moveadj11} holds simultaneously for all the
allowed exponents.

\section{Simultaneous approximation and residue interpolation}\label{topic16}
We construct the vectors required in Section~\ref{select11} from
representatives on individual intervals. The comparison of two sets of
interpolation points controls the errors when the intervals are combined.

\subsection{Construction of the system of vectors and the distinguished prime}\label{frames11}
We construct the independent variables of Section~\ref{select11}. Their
reductions must give the same action at all the specified centers.

We use the following lifting property, proved in Section~\ref{liftsec11}.
For any of the independent integer systems of vectors below of cardinality
at most \(Q_0^{15}\), and any nonnegative array of total weight
at most \(Q_0^{28}\), there is a short representative \(y\) with
\begin{equation}\label{short11}
 \mathcal D(y)\le H(a)+r_{60}R_0J,\qquad
 H(a)=\kappa\sum_{\alpha,j}(j+1)a_{\alpha j}z_\alpha .
\end{equation}
The allowed logarithmic sizes are \(t^2\) and \(B+jD\), where
\[
 B=J/Q_0^{12}+2t^2,\qquad D=J/Q_0^{13},\qquad
 0\le j\le Q_0^{13}+1 .
\]
The lifting requirement and the residue properties are used as
hypotheses in this subsection.

\paragraph*{\normalfont\itshape The independent variables.}
We specify the independent coordinates needed for the simultaneous
approximation of Section~\ref{select11}.

Take the product space with coordinates \((i,j)\in
\mathbb N^2\), each uniform on \(\{0,\ldots,i+1\}\).
Use the group of arbitrary permutations of the tuples
on a finite set of coordinates, extended by the identity elsewhere.
These preserve measure since the atoms of every finite coordinate
block have equal probability.

Any finite collection of these
permutations lies in a finite group by taking the union of their
supports. Any prescribed finite list of independent uniform
variables on sets of cardinality at least two can be obtained
by distinct coordinates, using \(i\) equal to the cardinality
minus two.

This also provides all the extra variables in the
couplings. A permutation of the values of a uniformly distributed
finite tuple of finite-coordinate functions is realized by a
permutation on their union of supports, by matching the equal
cardinalities of its fibers. We act on functions by pullback
by the inverse permutation.

Index a pair by \(\beta=(l,h)\), \(0\le h<\operatorname{dep}(l)\le d\).
Use independent interval variables
\[
 F_{\beta,j}\ (0\le j\le Q_0^{13}+1),\quad F_{\beta,*},
 \qquad z_{\beta,j}=B+jD,\quad z_{\beta,*}=t^2 .
\]
Let \(I\) be the block of coordinates for \(j\ge1\) only.
Put \(n_l=\lceil\tau_l^* Q_0^{13}\rceil+1\).
Then \(1\le n_l\le Q_0^{13}+1\).
The system of vectors of Section \ref{select11} is the subtuple
\(F=(F_{\beta,n_l},F_{\beta,*})_\beta\), with components numbered
zero and one there. Call the entire tuple \(\widehat F\).
For a level index \(0\le i<d\) put
\[
 a_h(j)_i=\begin{cases}
 1&i<h,\\ j&i=h,\\0&i>h.
 \end{cases}
\]
Choose the following short representatives by \eqref{short11}.
All unlisted weights are zero.
\begin{enumerate}
\item On \(I\) take \(w\) with weights \(a_h(j)\) at
\(F_{\beta,j}\), \(1\le j\le n_l\).
\item On \(\widehat F\) take \(w_+\) with the same weights and
also \(a_h(0)\) at \(F_{\beta,0}\).
\item On \(F\), for each degree \(\omega=\omega_i\), take
\(\Theta_\omega\) with \(a_h(n_l)\) at \(F_{\beta,*}\)
when \(\omega(l)=\tau_l^*\).
\item On \(F\) take \(x_a\) for each of the test arrays in
Section \ref{select11}.
\end{enumerate}
Indeed \(b(Q_0^{13}+3)\le Q_0^{15}\) and the weight sum for
the first three is bounded by
\(b(Q_0^{13}+2)(Q_0^{13}+1+d)\le Q_0^{28}\).
The test arrays have sum at most \(2b\).
By restriction of uniform inputs and the zero-weight restriction
identity for the approximate filtration, all representatives
also work on \(\widehat F\) after extension of the arrays by zero.

For later use the Gram norm of an array \(v\) is
\[
 |v|_\kappa^2=\kappa\sum_{\alpha,i}
 \left(\sum_{j\ge i}v_{\alpha j}\right)^2 .
\]
This is the covariance formula since \(1+\min(j,l)\) counts
the common indices \(i\). One weight function \(a_h(j)\) has norm
at most \(\sqrt{\kappa d}(j+d)\). Thus for the array \(a_w\)
of \(w\),
\[
 |a_w|_\kappa\le\sqrt{\kappa b(Q_0^{13}+1)d}(Q_0^{13}+1+d)
 \le\tfrac12 Q_0^{21}R_0 .
\]
Here \(b,d\le Q_0,\ Q_0\ge100\).
By one good reduction \(\|w^0\|\le Q_0^{21}R_0\).
For \(w_+,w\) use a common good reduction with
\eqref{distcompare11}, obtaining
\begin{equation}\label{wclose11}
 \operatorname{dist}(w_+,w)\le\sqrt{\kappa bd}\,d+2r_{60}+1
 \le0.7Q_0^2R_0.
\end{equation}

In particular, for two short representatives \(x,y\) of the
same array on the same system, exclude the two exceptional sets
and that of \eqref{distcompare11}. Their union has size at most
\(3\mu<|\mathcal P|\). At a remaining prime \(p\) both reductions
are within \(r_{60}\) of the same flag by the common coupling
of Section~\ref{select11}. Thus
\[
 \operatorname{dist}(x,y)\le2r_{60}+1,\qquad
 D_q([m_0x]_q,[m_0y]_q)\le m_0(2r_{60}+1)
\]
by contraction. Only \(p\) needs to be chosen for this pair.

For the degree \(x=x_{(0,\widetilde\omega)}\), compare
\(\Theta_\omega\) with \(Q_0^{13}x\). On an included star
the entry at \(h\) differs by at most two and the entries below
\(h\) by one. On an omitted star \(\omega(l)=0\), by the
choice of degrees. Thus the distance before centering is at most
\[
 \sqrt{\kappa bd}(d+2)+(1+Q_0^{13})r_{60}+1\le Q_0^2R_0 .
\]
The dilated range and degree are at most \(Q_0^{13}r\le J^{1/4}\)
and \(Q_0^{13}J^{5/4}\le J^3\), so the same reduction argument
applies. This proves \eqref{thetaclose11}.

\paragraph*{\normalfont\itshape Choosing the prime before the centers.}
For the shear from \(j-1\) to \(j\), \(1\le j\le n_l\), apply
Section \ref{pos11} to \(w_+\).

Indeed the tails of \(a_h(j)\)
are \(h-i+j\) for \(i\le h\) and zero afterwards. At \(i<h\)
the next tail equals the preceding weight function's tail at \(i\), and
at \(i=h\) it is zero. This proves \eqref{interlace11}.
The size difference \(D\) exceeds \(t^2\). Discard the at most
\(b(Q_0^{13}+1)\mu\) primes of the simultaneous local estimates.

For each of the two degrees also discard the exceptional set for
\(I_q(Q_0^{24}w,\Theta_\omega)\le J^{-2}\), using range
\(Q_0^{24}r\le J^{1/4}\) and degree at most
\(Q_0^{24}J^{5/4}\le J^3\). Finally discard the divisors of \(M'\).
The total is at most
\[
 (Q_0^{15}+2)\mu+2Q_0J<Q_0^{60}\mu .
\]
Choose \(q\) in the remaining part of \(\mathcal P\). Define
\[
 m_0=\left\lfloor\frac{D-t^2}{\log q}\right\rfloor,\qquad
 u=q^{m_0},\qquad k_l=m_0 n_l.
\]
As \(t^2+\log q\le t^2+11t\le J/Q_0^{60}\),
\[
 D-J/Q_0^{60}\le m_0\log q\le D-t^2,\qquad m_0\ge1 .
\]
Since \(0\le\tau_l^*\le1\) and \(Q_0^{13}\) is integral,
\[
 \tau_l^*Q_0^{13}+1\le n_l=\lceil\tau_l^*Q_0^{13}\rceil+1
 \le Q_0^{13}+1 .
\]
Multiplying the upper bound by \(D\) and the lower by
\(D-J/Q_0^{60}\) gives
\[
 k_l\log q\ge\tau_l^*J+D-(Q_0^{13}+1)J/Q_0^{60}\ge\tau_l^*J,
 \qquad k_l\log q\le J+D\le2J .
\]
Take \(\Lambda=[m_0w]_q,\ \xi_\omega=[m_0(w\boxplus\Theta_\omega)]_q\).
The change-of-point estimates now follow from Section
\ref{supportproof11}, and
\((\log q)D_q(O,\Lambda)\le DQ_0^{21}R_0=Q_0^8R_0J\).

\paragraph*{\normalfont\itshape Actions at the centers.}
We realize the translations of Section~\ref{pos11} on a single tuple.

Use the cyclic shear \(g_Z\) from \(F_{\beta,*}\) into
\(F_{\beta,n_l}\) with coefficient \(Z_l\), independently for
each \(\beta\). Its wrap probability on the entire tuple is at most
\[
 \sum_\beta |Z_l|\exp(t^2-B-n_lD)
 \le b\exp(-t^2)\le\pi_0/4
\]
by \(|Z_l|\le q^{k_l}\exp(J/Q_0^{12})\). Use the identity at zero.
When \(Z_l=0\) for every \(\omega(l)\ne\tau_l^*\), the approximate
filtration of the sum array for \(w,\Theta_\omega\) is unchanged
by the shear. Indeed every changed pair has equal weight functions on
both coordinates, so the tail comparison holds.

The
individual shears preserve joint uniformity and act on disjoint
pairs. At a common good reduction the sum \(w\boxplus\Theta_\omega\)
has error \(2r_{60}+Q_0^{-60}\) by Section \ref{sum11}. For its
translate use the sheared uniform input and pull back, which contributes
at most \(\pi_0/4\) in disagreement. The same reduction argument
and \eqref{distcompare11} give
\[
 D_q(g_Z\xi_\omega,\xi_\omega)
 \le m_0(4r_{60}+2Q_0^{-60}+1)\le7m_0r_{60}.
\]
Here the two representatives, one sum and the distance comparison
exclude at most \(4\mu\) primes since reduction commutes with
symmetries. The range and degree of the sum are bounded by
\(2r\) and \(2J^{5/4}+32r^2\) by \eqref{boxsum11}.
Multiplication by \(\log q\) gives the required \(r_{10}J\)
bound at the active center.

There is another transformation, denoted by \(G\), formed from
the adjacent shears of coefficient \(u\). On tuples its matrix
\(T\) applies the additions from \(j-1\) into \(j\) in increasing
order of \(j\), up to \(n_l\) on each chain. Thus
\[
 (T\widehat F)_{\beta,j}=\sum_{i=0}^j u^{j-i}F_{\beta,i}
 \qquad(0\le j\le n_l),
\]
and all other coordinates stay fixed. This follows by substituting
the updated entry at \(j-1\). The inverse subtracts \(u\) times
the original preceding entry simultaneously at every \(1\le j\le n_l\).
Choose the product of the group elements so that
\(G\widehat F=T\widehat F\) away from wraparound.

In this convention
\(g(h\widehat F)=T_hT_g\widehat F\) wherever both formulas apply,
since a symmetry commutes with fixed linear combinations.
For products the failure probabilities add by measure preservation.
The failure for \(G\) and also for \(G^{-1}\) is at most
\(Q_0^{15}\exp(-t^2)\le\pi_0/4\).
The triangle inequality for products of isometries, \eqref{moveadj11}
and \eqref{wclose11} give
\begin{align}
 D_q(G\Lambda,\Lambda)
 &\le 2m_0\operatorname{dist}(w_+,w)+Q_0^{15}m_0 r_{59}
 \le2m_0Q_0^2R_0 .\label{bigmove11}
\end{align}

\begin{lemma}[Stability under the pointwise stabilizer]\label{res:fixI11}
Any symmetry \(H\) fixing the block \(I\) pointwise satisfies
\begin{equation}\label{fixI11}
 D_q(H\Lambda,\Lambda)\le m_0(2r_{60}+1)\le3m_0r_{60}.
\end{equation}
\end{lemma}
\begin{proof}
Indeed \(Hw,w\) represent the same array on the same \(I\)
variables and we may apply \eqref{distcompare11}.
\end{proof}

At a small center let \(H\) add \(Y_lF_{\beta,*}\) cyclically
to \(F_{\beta,0}\). It fixes \(I\), and
\(|Y_l|\le\exp(J/Q_0^{12})\) gives total failure at most
\(b\exp(-t^2)\le\pi_0/4\). Put \(h=G^{-1}HG\).
Its matrix is \(T T_H T^{-1}\). In fact \(T^{-1}\) leaves
the star unchanged, \(T_H\) adds the increment at index zero,
and \(T\) propagates that increment to index \(j\) with factor
\(u^j\).

In the final system of vectors this adds exactly
\(q^{k_l}Y_lF_{\beta,*}=Z_lF_{\beta,*}\), with total failure
at most \(3\pi_0/4\). By \eqref{bigmove11} and \eqref{fixI11} of Lemma~\ref{res:fixI11},
\[
 (\log q)D_q(h\Lambda,\Lambda)
 \le D(4Q_0^2R_0+3r_{60})\le r_{10}J.
\]
This supplies the additional symmetry of Section \ref{rep11}.

\subsection{The two estimates for a common system of vectors}\label{base11}
Successive enlargements of the independent block in Section~\ref{frames11}
give \eqref{framelower11} and \eqref{frameupper11}. The first estimate
uses the height calculation. For the second we take an independent
copy and use the product property of the arithmetic model.

Admissible steps have finite coordinate support, and for objects
on disjoint supports the dimension of their intersection is the
product of their dimensions.

Here is how the hypotheses apply.
Use admissibility in the sense of Section \ref{degcons11}.
A generating cut has the finite support of its defining random
variable. A rational matrix introduces no coordinates of the
probability space. For all finite sums, products and intersections
take the union of the supports, and for a translate transport that
union by the finite permutation, enlarging by its support if
necessary.

Thus the finitely many steps of an integral filtration
of bounded range have one common finite support. For arity one
the array in \eqref{ind166eq} has just one entry, so that
\(S\boxtimes T=S\wedge T\). The transfer in Section \ref{all186}
therefore supplies precisely
\[
 d_{\rm a}(S\wedge T)=d_{\rm a}(S)d_{\rm a}(T)
\]
on disjoint blocks. This assertion concerns the rational steps.
The residue representatives below are controlled by their stabilizers.

\paragraph*{\normalfont\itshape The lower bound.}
Set \(\ell=m_0\log q\). Extend \(Na\) on the final system of
vectors by zeros to \(\widehat F\). Choose a common good residue prime for
\(y,w\) and the squared distance estimate preceding \eqref{distcompare11}
(Section~\ref{sub21part2}).

Such a prime exists by \eqref{supply11}.
Use a simultaneous coupling of \(\widehat F\) with the uniform
residue system of vectors as in Section \ref{select11}, with probability of
failure at most \(Q_0^{15}p^d\exp(-t^2)\le\pi_0\).
The centered norms are unchanged by reduction and the squared
distance drops by at most one.

Thus the centered pairing drops
by at most \(1/2\) on passing from the residue back to the arithmetic
lattice. By the pairing Lipschitz bound of Section \ref{metric11},
\[
 \langle y^0,w^0\rangle\ge N\langle a,a_w\rangle_\kappa
 -Nr_{50} Q_0^{21}R_0-NQ_0R_0 r_{60}-1 .
\]
Here \(\langle\, ,\,\rangle_\kappa\) is the bilinear form of the
Gram norm. We replaced first the reduced \(y^0\), then \(w^0\),
using \(|a|_\kappa\le Q_0R_0\). Centering does not increase
either error. Only the coordinate \(F_{\beta,n_l}\) contributes
to the pairing for each \(\beta\), hence
\[
 \langle a,a_w\rangle_\kappa
 =\kappa\sum_{\beta=(l,h)}s_\beta
 \left((h+1)n_l+\frac{h(h+1)}2\right).
\]
On the other hand
\[
 H(a)=\kappa\sum_{\beta=(l,h)}(h+1)
 \big(s_\beta(B+n_lD)+t_\beta t^2\big).
\]
Since \(n_l(D-\ell)\le (Q_0^{13}+1)J/Q_0^{60}\) and
\(B\le2J/Q_0^{12}\), we have
\[
 H(a)-\ell\langle a,a_w\rangle_\kappa
 \le 3\kappa bdJ/Q_0^{12}\le2r_{10}R_0J .
\]
Multiplication of the preceding pairing error by \(\ell\le D\)
contributes at most \(Nr_{10}R_0J\), since \(R_0\ge Q_0^{60}\).
Now \eqref{lowray11} gives
\[
 (\log q)\mathfrak b(y,\Lambda)\ge
 \ell\langle y^0,w^0\rangle\ge N(H(a)-3r_{10}R_0J).
\]
This proves \eqref{framelower11}.

\paragraph*{\normalfont\itshape Independence from the block of the base point.}
We vary the coordinates outside the distinguished block in
Section~\ref{frames11}.

Put \(\Phi(y)=-\mathcal D_\Lambda(y)\) and
\[
 A_1=Q_0^8 R_0 J,\quad A_2=r_{60}J,\quad
 \delta_1=Q_0^{-60},\quad \delta_2=JQ_0^{-60}.
\]
Under the bounds \(R\le J^{1/4},\ \mathcal D\le J^3\) on the
inputs, \eqref{boxsum11}, \eqref{lipray11} and \eqref{fixI11}
give
\begin{align*}
 \Phi(y\boxplus z)&\ge\Phi(y)+\Phi(z)-\delta_2,\\
 \Phi(Hy)&\ge\Phi(y)-A_2\|y^0\|\qquad(H\text{ supported outside }I),\\
 \Phi(y)&\le A_1\|y^0\|.
\end{align*}
Indeed the second line uses \(3m_0r_{60}\log q\le A_2\), and
the last uses \(\mathcal D\ge0\) and the radius of \(\Lambda\).

For \(y\) as in \eqref{frameupper11} let \(z=Gy\). At each good
prime \(p\ne q\) we construct a uniform tuple \(E\) independent
of \(I\) and a residue filtration \(v\) fixed by every symmetry
fixing \(E\), with \(\operatorname{dist}(\overline z,v)\le\epsilon_y\).
Couple the coordinates \(F_{\beta,0},F_{\beta,*}\) of
\(\widehat F\) to uniform residues \(U_{\beta,0},U_{\beta,*}\)
using only coordinates off \(I\). Set
\[
 E_{\beta,0}=q^{k_l}U_{\beta,0}
 +\sum_{j=1}^{n_l}u^{n_l-j} F_{\beta,j}\pmod {p^d},
 \qquad E_{\beta,1}=U_{\beta,*}.
\]
Conditionally on \(I\) the sum is fixed and \(q^{k_l}\) is a
unit. Hence the conditional law is the same uniform product
for every \(I\). Except with probability at most
\(\pi_0+\pi_0/4\) this tuple agrees with \(GF\) by the formula
for \(T\). Use \(G^{-1}E\) in the approximability of \(y\),
then apply \(G\) to the representative. Conjugation of the stabilizers
gives the assertion. The number of excluded primes is at most
\(Q_0^{10}\mu+1\).

\paragraph*{\normalfont\itshape Doubling while fixing the block.}
We take two copies agreeing on the base coordinates of
Section~\ref{frames11}.

Suppose \(z\) has the preceding property with error \(e\) outside
\(m'\) primes. The representatives may now use arbitrary finite-valued
tuples \(E_p\) of finite support independent of \(I\). Let \(K\)
contain all their supports outside \(I\), with \(K\cap I=\varnothing\).
Select a fresh copy \(K'\) of the same coordinate sizes and let
\(H\) exchange \(K,K'\).

Conditionally on \(I\), \(E_p,HE_p\)
use disjoint independent blocks with the same conditional law,
which is independent of \(I\). Thus they are independent and
their pair is independent of \(I\). By contraction of sums and
the reduction estimate of Section \ref{sum11},
\[
 z'=z\boxplus Hz,\qquad
 E'_p=(E_p,HE_p),\qquad v'_p=v_p\boxplus Hv_p
\]
have the required property with error \(2e+\delta_1\) and at
most \(m'+\mu\) excluded primes. Indeed a symmetry fixing the
pair fixes both summands of \(v'_p\).

We verify the crucial norm bound. Let \(H'\) exchange
all coordinates of \(I\cup K\) and a support of the finitely many
steps of \(z\), taken together, with an entirely fresh block.
Let \(X_i\) be the increasing flag of \(z\) at its successive
weights \(a_i\) in decreasing order, and \(p_i=d_{\rm a}(X_i)-
d_{\rm a}(X_{i-1})\). For \(z,H'z\) the joint masses are
\[
 m_{ij}=\sum_{\epsilon,\epsilon'=0}^1(-1)^{\epsilon+\epsilon'}
 d_{\rm a}(X_{i-\epsilon}\wedge H'X_{j-\epsilon'})
 =p_i p_j.
\]
Thus \(\sum_{ij}m_{ij}(a_i-a_j)^2
=2\sum_i p_i a_i^2-2(\sum_i p_i a_i)^2\), giving
\[
 \operatorname{dist}(z,H'z)=\sqrt2\,\|z^0\|.
\]
At a prime good for the representative and for comparison of this
distance we have
\[
 \operatorname{dist}(v_p,Hv_p)=\operatorname{dist}(v_p,H'v_p).
\]
Indeed the tuples \((E_p,HE_p)\) and \((E_p,H'E_p)\) have
identical laws. Matching equal fibers on the union of their
supports gives a symmetry \(L\) fixing \(E_p\) and taking \(HE_p\)
to \(H'E_p\). Thus \(Lv_p=v_p\) and \(H'^{-1}LH\) fixes \(v_p\).
The comparison prime can be chosen with loss at most \(\delta_1\)
in distance, since by Section \ref{sum11} the number with loss
in squared distance greater than \(\delta_1^2\) is at most
\(16R^2(4+2J^3)Q_0^{120}\le\mu\).
Using contraction of reduction for \(z,Hz\) and the four
representative errors we obtain
\[
 \operatorname{dist}(z,Hz)\ge\sqrt2\,\|z^0\|-4e-\delta_1 .
\]
The second moment identity gives
\(\|(z')^0\|^2+\operatorname{dist}(z,Hz)^2=4\|z^0\|^2\).
Writing \(a=\sqrt2\|z^0\|,\ b=4e+\delta_1\), we have
\(2a^2-(a-b)_+^2\le(a+b)^2\), separately for \(b\le a\)
and \(b>a\). Hence
\begin{equation}\label{double11}
 \|(z')^0\|\le\sqrt2\,\|z^0\|+4e+\delta_1,\qquad
 \Phi(z')\ge2\Phi(z)-A_2\|z^0\|-\delta_2 .
\end{equation}

\paragraph*{\normalfont\itshape Iteration.}
Take \(j=2\lceil19\log_2 Q_0\rceil\). Then
\[
 Q_0^{19}\le 2^{j/2}<2Q_0^{19},\qquad
 2^{j+1}<8Q_0^{38}\le Q_0^{50},\qquad j\le38Q_0.
\]
Starting with
\(z_0=Gy\), perform \(j\) doublings. At step \(i\le j\) the range is at most
\(2^i Q_0^{10}\rho\le Q_0^{60}\rho\le J^{1/4}\). The bound \eqref{boxsum11}
(Section~\ref{sub21part1}) for \(\mathcal D\) gives
\[
 \mathcal D(z_i)\le2^i(Q_0^{10}\rho J^2+\delta_2)
 \le Q_0^{60}\rho J^2\le J^3 .
\]
These inequalities follow inductively since the preceding range
permits the error \(\delta_2\). At every step the representative and
comparison exclusions total at most \(Q_0^{10}\mu+1+(j+1)\mu\),
less than \(|\mathcal P|\). The representative errors satisfy
\(e_i\le2^i(\epsilon_y+\delta_1)-\delta_1\).
For \(s_i=2^{-i}\|z_i^0\|\), \eqref{double11} implies
\[
 s_{i+1}\le s_i/\sqrt2+2(\epsilon_y+\delta_1),
 \qquad s_i\le2^{-i/2}s_0+2i(\epsilon_y+\delta_1).
\]
Divide the second inequality of \eqref{double11} by \(2^{i+1}\)
and sum. Since \(\sum_{i\ge0}2^{-i/2}<4\), this yields
\begin{align*}
 \Phi(Gy)&\le A_1s_j+\tfrac12 A_2\sum_{i<j}s_i+\delta_2\\
 &\le(A_1Q_0^{-19}+2A_2)s_0
 +(2jA_1+j^2 A_2)(\epsilon_y+\delta_1)+\delta_2 .
\end{align*}
By \eqref{bigmove11} the return to \(y\) contributes at most
\(2Jr_{11}s_0\), and \(s_0=\|y^0\|\).
As \(2jA_1+j^2A_2\le Q_0^{11}R_0J\),
\(Q_0^{11}R_0J\delta_1+\delta_2\le Jr_{40}\) and
\(3r_{11}+2r_{60}\le r_{10}\), this proves \eqref{frameupper11}.

\subsection{From single intervals to short representatives}\label{liftsec11}
In this subsection we reduce the simultaneous construction in
Section~\ref{frames11} to estimates on a single interval and compare the
resulting variances.

We now prove the lifting implication used in \eqref{short11}.
We combine the two rounding operations into one. This is possible
because the arrays needed here have at most \(Q_0^{16}\) entries.

\paragraph*{\normalfont\itshape Numerical parameters and the supply of primes.}
We verify that the exclusions in Section~\ref{frames11} leave sufficiently
many primes.

Take
\[
 b_0=84d+94+\max(d,2000),\quad C_0=530b_0=\lambda,\qquad
 L=t^{b_0},\quad J=t^{C_0},\quad R_0=\lceil L\rceil .
\]
Here \(C_0\) denotes the exponent in the error term.
By \eqref{choose}, \(t\ge Q_0^{200}\) and
\(5(2\log J+4)^d\le\sqrt t\). In particular \(b_0\ge20\),
\(C_0\ge10(b_0+30)\) and
\[
 10^6(\max(d,2000)+1)^3\le Q_0^9\le t,\qquad
 C_0\le t,\qquad 11d+20\le t.
\]
Indeed \(Q_0\ge100,\ d\le Q_0\) imply
\(\max(d,2000)+1\le Q_0^2\) and \(b_0\le 3Q_0^2\).
For the set \(\mathcal S\) of sizes in Section \ref{frames11},
\[
 t^2\le z\le2J,\quad C_0t\le z,\qquad
 100d|\mathcal S|\le100Q_0(Q_0^{13}+3)\le t^3 .
\]
The upper bound uses \(B+(Q_0^{13}+1)D\le2J\).
All range and power comparisons made above follow in particular
from \(J^{1/10}\ge t^{b_0+30}\) and \(Q_0^{200}\le t\).

We need many primes in the narrower interval
\(\mathcal P_0=\{p:J^{10}\le p\le2J^{10}\}\).
For \(x\ge1\) let \(\vartheta(x)=\sum_{p\le x}\log p\).
The estimate \(\vartheta(x)\le2x\log2\) follows by induction
on \(\lfloor x\rfloor\). For \(2a\) the primes in \((a,2a]\)
divide \(\binom{2a}a\le2^{2a}\). For \(2a+1\), \(a\ge1\), the
primes in \((a+1,2a+1]\) divide \(\binom{2a+1}a\le2^{2a}\),
using the equal adjacent middle coefficients.

Add the induction
bound on the remaining primes in each case.
With \(n=\lfloor J^{10}\rfloor\), the prime powers with primes
at most \(\sqrt{2n}\) in \(\binom{2n}n\) contribute at most
\(\sqrt{2n}\log(2n)\) to its logarithm by the valuation formula
of Section \ref{rep11}. Larger primes occur to exponent at most
one, and those in \((2n/3,n]\) have exponent zero. Thus
\[
 \vartheta(2n)-\vartheta(n)\ge
 \tfrac23 n\log2-\log(2n+1)-\sqrt{2n}\log(2n)\ge n/4.
\]
For the last inequality use \(\log(2n+1)\le n^{1/4}\) for
\(n\ge10^8\), by differentiation. Every prime counted on the left
lies in \(\mathcal P_0\). Therefore
\[
 |\mathcal P_0|\ge n/(4\log(2n))\ge J^9,
\]
since \(n\ge J^{10}/2\) and \(8\log(2n)\le88\log J\le J\).

\paragraph*{\normalfont\itshape The intervals and the two variances.}
We compute the variances before and after the normalization of
Section~\ref{frames11}.

In this subsection put
\[
 \eta_0=t^{-2},\quad \lambda_0=\frac{1+\eta_0/2}{1-\eta_0/4},
 \quad h=\log\lambda_0,\qquad K=\lfloor(\log2)/h\rfloor .
\]
Then \(1<\lambda_0\le1+\eta_0\) and
\(\eta_0/2\le1-\lambda_0^{-1}\le h\le\eta_0\). For \(0\le i<K\)
put
\[
 L_i=(L/2)\lambda_0^i,\qquad U_i=\lambda_0 L_i,\qquad
 l_i=L_i/(1-\eta_0/4).
\]
The intervals \((L_i,U_i)\) are disjoint, \(U_i=l_i(1+\eta_0/2)\),
\(L/2\le l_i\le L\) and \(1\le K\le2t^2\).
Write \(L_K=(L/2)\lambda_0^K\), so \(L/\lambda_0<L_K\le L\).
The two parameters are
\[
 \kappa=h\sum_{i<K}L_i^2,\qquad
 \kappa'=\tfrac12\sum_{i<K}(U_i^2-L_i^2)
 =\tfrac12(L_K^2-L^2/4).
\]
Since \(\int_{L_i}^{U_i}x^2\,dx/x=(U_i^2-L_i^2)/2\),
\(\kappa\le\kappa'\le\lambda_0^2\kappa\le(1+3/t^2)\kappa\).
We have
\[
 \frac{R_0^2}{3}\le
 \frac{L^2}{2\lambda_0^2}(\lambda_0^{-2}-1/4)
 \le\kappa\le\kappa'\le3L^2/8\le2R_0^2/5 .
\]
For the first inequality use \(R_0\le(1+t^{-2})L\),
\(\lambda_0\le1+t^{-2}\) and \(t\ge100\).

\subsubsection{The precise single-interval assumptions}\label{sub27part3}
We list the local estimates from which the construction in
Section~\ref{frames11} follows.

We spell out the part
needed for this implication. For \(p\in\mathcal P_0\) let
\(\mathcal C_p(E,c)\) be the residue filtration for a uniform
tuple modulo \(p^d\) and nonnegative \(c_{\alpha i j}\)
indexed by coordinate, interval and level \(0\le j<d\).
Assume it is centered, additive and homogeneous in \(c\), commutes
with the symmetries and restriction to the coordinates carrying
the weights, and has pairing
\[
 \langle\mathcal C_p(E,c),\mathcal C_p(E,c')\rangle
 =h\sum_{\alpha,i,j,j'} c_{\alpha i j}c'_{\alpha i j'}
 (1+\min(j,j')).
\]
It is invariant under coordinatewise units, and under adding
a multiple of coordinate \(\gamma\) into \(\alpha\) if at each
interval the tails on \(\alpha\) are bounded by the corresponding
tails on \(\gamma\). For a single uniform variable and the unit
array at \(i,j\) write \(C_{pij}(E)\). We use the modulus
\begin{equation}\label{entmod11}
 \operatorname{dist}(C_{pij}(E),C_{pij}(E'))
 \le4\sqrt{\operatorname{Ent}(E-E')},
 \qquad \operatorname{Ent}(X)=-\sum_x\Pr(X=x)\log\Pr(X=x)
\end{equation}
with \(0\log0=0\). Define
\(\mathcal F_p(E,a)=\mathcal C_p(E,(L_i a_{\alpha j})_{\alpha i j})\).
All the stated operations pass to \(\mathcal F_p\), and its
pairing is the Gram form with coefficient \(\kappa\).
The exact filtration property requires the existence
of \(\mathcal G_p\) with the exact realization and parameter
\(\kappa'\) and with the estimate
\[
 \operatorname{dist}(\mathcal G_p(E,a),\mathcal F_p(E,a))^2
 \le d(\sum a)^2(\eta_0R_0)^2 K h .
\]
This implies the error in Section \ref{select11} with
\(\xi_0=\sqrt{2d}R_0/t^2\), since \(Kh\le\log 2\) and
\(\sqrt{2d}Q_0^{62}\le t^2\).

For each size \(z\in\mathcal S\) choose one canonical uniform
integer variable \(F_z\) on the defining interval. Its discrepancy
from the interval law tested on any subset of \(\mathbb Z\) is
zero, hence at most \(J^{-5}\).
The single-interval lifting assertion is that for each \(z,i,j\)
there is a finite admissible centered filtration \(Y_{zij}\)
of weights in \([-(t+2),t+2]\), satisfying
\begin{equation}\label{intervalheight11}
 \mathcal D(Y_{zij})\le(1+3/\sqrt t)(j+1)L_i h z+t^{C_0},
\end{equation}
and, outside \(t^{-5}|\mathcal P_0|\) primes, for every uniform
\(E\) with \(\Pr(E\ne F_z\bmod p^d)\le J^{-4}\),
\begin{equation}\label{intervalred11}
 \operatorname{dist}(\operatorname{red}_p Y_{zij},C_{pij}(E))
 \le 2t^{-5}.
\end{equation}
Lemma~\ref{single256} proves both estimates with length \(j+1\).
We next deduce
the multi-coordinate assertion from them.

\paragraph*{\normalfont\itshape One prime set and all lifts of an input.}
Remove the exceptions in \eqref{intervalred11} (Section~\ref{sub27part3})
simultaneously for all \(z,i,j\). The fraction removed is at most
\[
 |\mathcal S|Kd\,t^{-5}\le1/50 .
\]
Call the remainder \(\mathcal P\). It has cardinality at least
\(J^9/2>Q_0^{60}\mu\), and \(J^{10}\ge R_0^3\), proving
\eqref{supply11} for this choice. Transport \(Y_{zij}\) by
a permutation carrying \(F_z\) to any other interval variable
of the same law and finite support. Such a permutation exists
by matching fibers. Equivariance transports \eqref{intervalred11}
with the same set of primes and \eqref{intervalheight11} without
any change.

For any such variable \(F_\alpha\), the block coupling yields
a uniform \(E_0\) with disagreement at most
\(p^d\exp(-t^2)\le J^{-4}\) since \(d\log p+4\log J\le t^2\).
For any uniform input \(E\) within \(100\pi_0\) of this integer
coordinate modulo \(p^d\), write
\(a'=\Pr(E-E_0\ne0)\le101J^{-1/2}\le J^{-1/3}\).
Splitting off the zero atom, the entropy is at most
\[
 -a'\log a'-(1-a')\log(1-a')+a'd\log p
 \le3\sqrt{a'}+11a'dt\le t^{-12}.
\]
Indeed the conditional entropy on at most \(p^d\) values is at
most \(\log(p^d)\) by concavity of the logarithm,
\(-(1-a')\log(1-a')\le a'\), and
\(-a'\log a'\le2\sqrt{a'}\) by \(\log u\le u\)
at \(u=1/\sqrt{a'}\), with the limiting convention at zero.
The final inequality uses \(J\ge t^{500}\) and \(d\le t\).
By \eqref{entmod11} the transported filtration \(Y_{\alpha i j}\)
then satisfies
\begin{equation}\label{allinput11}
 \operatorname{dist}(\overline{Y_{\alpha i j}},C_{pij}(E))
 \le2t^{-5}+4t^{-6}\le3t^{-5}.
\end{equation}

\paragraph*{\normalfont\itshape Rounding without a degree loss.}
The passage to integer levels in Section~\ref{rep11} must preserve the
degree bound.

For a finite admissible filtration \(Y\) of weights in \([-A,A]\)
and \(c\ge0\), choose \(0\le v<1\) and replace every weight \(a\)
by \(\lfloor ca+v\rfloor\), obtaining \(Y_v\).
The range is at most \(\lceil cA\rceil\), and its distance to
\(cY\) before and after reduction is at most one, since the
flags have the same steps up to repetitions. For \(c>0\),
\[
 \int_0^1\mathcal D(Y_v)\,dv
 =-\sum_{j\in\mathbb Z}\int_0^1\deg Y((j-v)/c)\,dv
 =c\mathcal D(Y).
\]
Only a bounded set of integers contributes. The intervals
\(((j-1)/c,j/c]\) partition the line. Therefore some \(v\)
satisfies \(\mathcal D(Y_v)\le c\mathcal D(Y)\).
For \(c=0\) take the zero filtration.

Apply this to \(Y_{\alpha i j}\) with \(c=L_i a_{\alpha j}\)
and sum the rounded terms in a fixed order to get \(y\).
Write \(s=\sum a_{\alpha j}\le Q_0^{28}\), and let \(M\) count
the terms. We have \(M\le2t^2 Q_0^{16}\le t^3\) and
\(\sum c\le2t^2 Ls\). Every partial sum has integral range at most
\[
 M+(t+2)2t^2 Ls\le t^{b_0+16},
\]
so its range is at most \(r\). The degree bound from
\eqref{boxsum11} and \eqref{intervalheight11}, also valid for
every partial sum by nonnegativity of the individual bounds, is
\[
 \mathcal D(y)\le (1+3/\sqrt t)H(a)+2t^2 LsJ+32Mr^2.
\]
Here the leading term uses \(\sum_i L_i^2h=\kappa\) and
\(t^{C_0}=J\). With \(X=R_0^2J\),
\[
 H(a)\le2d\kappa Js\le Q_0^{29}X,\qquad
 \frac{3H(a)}{\sqrt t}+\!2t^2 LsJ+32Mr^2
 \le X\left(3Q_0^{-71}+2t^{3-b_0}+32t^{35}/J\right)
 \le XQ_0^{-60}.
\]
Thus \eqref{short11} holds, and \(\mathcal D(y)\le2Q_0^{29}X
\le J^{5/4}\), since \(2Q_0^{29}R_0^2\le8t^{2b_0+1}
\le J^{1/4}\). This verifies the size requirements at each use
of the sum estimates.

For this last stage we use the sharper exception count available
from Section \ref{sum11}. At each addition at most
\[
 1152J(4+J^3)Q_0^{120}\le J^5
\]
primes have reduction error above \(Q_0^{-60}\). Thus all additions
exclude at most \(MJ^5\le\mu\) primes. For any jointly uniform
input with disagreement at most \(100\pi_0\) the marginal
conditions of \eqref{allinput11} hold simultaneously. By restriction,
homogeneity, additivity and contraction, the total error is
\[
 \operatorname{dist}(\overline y,\mathcal F_p(E,a))
 \le M(1+Q_0^{-60})+3t^{-5}\sum c
 \le2t^3+6Ls/t^3\le r_{60}.
\]
The last inequality uses \(s\le t,\ L\ge t^{20},\ t\ge Q_0^{200}\).
With no terms take \(y=0\). This completes the deduction of the
short representatives from the single-interval hypotheses.

\subsection{A comparison for two disjoint sets of nodes}\label{jets11}
We compare jets on two disjoint sets of nodes. The pairing obtained here
will be used for the residue estimates in Section~\ref{pairinterval11}.

We next derive the interpolation inequality underlying
\eqref{resp11}. The general argument uses filtrations over the function field. For the
applications here we give the calculation on spaces of
polynomials of bounded degree and then take the Frobenius limit.
We only evaluate outside both sets of nodes. This restriction
will remove one point in choosing the second set.

\paragraph*{\normalfont\itshape A family of polynomial subobjects.}
Use the coefficient calculus of Section \ref{nodes11} over
the residue field, writing \(\dim\) for its normalized dimension,
additive on direct sums.

All operations with polynomial
coefficients in this subsection are images, inverse images, sums
and intersections under scalar matrices. We assume the modular
dimension and kernel identities on these objects and identify
objects differing by length zero. The notation of elements in a
linear relation refers to the image of its solution object under
the indicated projection. In particular quotient dimensions
below mean differences of dimensions in a nested pair.

Let \(N\) be a finite set of distinct finite nodes, \(n=|N|\),
\(q_v\) integral filtrations of range \(r_v\), and
\(R=\sum_{v\in N}r_v\). In this subsection \(q_v\) is a filtration.
Write \(W_e\) for the jet equations with these inputs and let
\(Y_s=\mathcal I_s((q_v)_{v\in N})\), \(s\notin N\). Use variable
\(T\) and put
\[
 P_N=\prod_{v\in N}(T-v)^{2r_v}.
\]
For an integer \(-R\le a\le R\), put \(m=R-a+1\),
\(d_a=\dim W_m-\dim W_{m-1}=\dim Y_s(a)\).
For \(e\ge m\) form the subobject in \(e\) coefficients
\[
 S_a(e)=\sum_{i=0}^{e-m}T^i W_m\le W_e .
\]
Its evaluation at \(s\notin N\) equals \(Y_s(a)\).

\begin{lemma}[Dimension growth of polynomial multiples]\label{res:hilbert11}
For \(e\ge m\),
\begin{equation}\label{hilbert11}
 \dim S_a(e)=\dim W_m+(e-m)d_a .
\end{equation}
\end{lemma}
\begin{proof}
Indeed \(S_a(e+1)\) contains \((T-s)S_a(e)\) in its evaluation
kernel, giving an increment at least \(d_a\). The one new
summand \(T^{e+1-m}W_m\) already meets the previous space in
at least \(T^{e+1-m}W_{m-1}\). For \(m>1\) this inclusion follows
from \(TW_{m-1}\le W_m\), and for \(m=1\) it is vacuous.
Thus the increment is also at most \(d_a\).
\end{proof}

\begin{lemma}[Division at a prescribed node]\label{res:cancel11}
For every finite point \(v\), including \(v\in N\), and \(e>m\),
\begin{equation}\label{cancel11}
 S_a(e)\cap (T-v)W_{e-1}=(T-v)S_a(e-1).
\end{equation}
\end{lemma}
\begin{proof}
Put \(D=(T-v)W_{e-1}\). Degree comparison gives
\[
 W_m\cap D=(T-v)W_{m-1},\qquad
 \dim((W_m+D)/D)=d_a.
\]
Since \(W_m\subseteq S_a(e)\), Lemma~\ref{res:hilbert11} gives
\[
 \dim(S_a(e)\cap D)\le\dim S_a(e)-d_a
 =\dim S_a(e-1)
\]
by \eqref{hilbert11}. The reverse inclusion
\((T-v)S_a(e-1)\subseteq S_a(e)\cap D\) follows from the definition.
At \(v\in N\), membership in \(D\) in \eqref{cancel11} imposes
the jet conditions on the quotient. Vanishing at \(v\) alone is insufficient.
\end{proof}

For \(e\ge1\) define
\[
 B_a(e)=\{P:\deg P<e,\ P_N P\in S_a(e+2R)\},\qquad B_a(0)=0 .
\]
The index \(e+2R\) is at least \(m\). These objects are nested
under padding, and polynomial multiplication by degree \(j\)
maps \(B_a(e)\) into \(B_a(e+j)\). They decrease in \(a\), since
\(W_m\) and \(TW_m\) are contained in \(W_{m+1}\). Extend by
zero for \(a>R\). At \(a=-R\), \(W_{2R+1}\) contains the
multiples of \(P_N\) by constants, so \(B_{-R}(e)\) is full.
Extend it constantly below \(-R\).
For \(e\ge m\) we have
\begin{equation}\label{saturate11}
 W_e\cap B_a(e)=S_a(e).
\end{equation}
One inclusion follows by multiplication by \(P_N\). Conversely,
if \(P\in W_e\) and \(P_NP\in S_a(e+2R)\), cancel one linear
factor at a time by \eqref{cancel11} of Lemma~\ref{res:cancel11}. All intermediate quotients
remain in \(W\) since they are polynomial multiples of \(P\).

For \(e\ge2\) evaluation at any finite \(v\) on \(B_a(e)\) has
kernel \((T-v)B_a(e-1)\). In fact if \(P=(T-v)Q\) then
\(P_NQ\in W_{e-1+2R}\) automatically. Apply \eqref{cancel11}
to \(P_NP\), since \(e+2R>m\). The formula holds for \(e=1\)
as well. At any \(s\notin N\), the evaluation image equals
\(Y_s(a)\) for \(e\ge m\), since \(P_N(s)\ne0\) and
\(W_m\le B_a(e)\).

Therefore the increments of \(\dim B_a(e)\)
are \(d_a\) for \(e\ge m\), and at most \(d_a\) for smaller
positive \(e\), by nesting of the evaluation images. Put
\[
 H_a=e d_a-\dim B_a(e)\quad(e\ge m).
\]
This number is independent of \(e\), nonnegative and zero at
full and zero steps. Indeed if \(d_a=0\) all the increments
vanish. If \(d_a=1\), then for \(i\ge m\) evaluation of \(W_i\)
at \(s\) is full by nesting. Hence the increments of
\(\dim W_i\) are one and \eqref{hilbert11} gives \(S_a(i)=W_i\).
In particular every \(P_N P\) of degree less than \(e+2R\) belongs
to \(S_a(e+2R)\) for \(e\ge m\).

\paragraph*{\normalfont\itshape Jets and their dimensions.}
By counting independent conditions, we compute the dimensions of the jet
spaces used in Section~\ref{nodes11}.

At any finite \(v\) denote the first \(l\) Taylor coefficients
of \(B_a(e)\), for \(e\ge m+l\), by \(B_{a,v}[l]\).
Repeated division shows that the kernel is
\((T-v)^lB_a(e-l)\), so the image has dimension \(ld_a\)
and is independent of the sufficiently large \(e\) by nesting.
Write \(B_{a,v}=B_{a,v}[1]\).

For \(v\notin N\) this is \(Y_v(a)\).
The projections to shorter jets are onto, and the subobject of
jets starting with \(i\) zero coefficients is the shift by \(i\)
of \(B_{a,v}[l-i]\), by division. The same conclusions hold
with zero length jets interpreted as zero.

For finitely many distinct points and lengths \(l_v\), the
joint map to the direct sum of the jets is onto for
\(e\ge m+\sum_v l_v\). Its kernel is multiplication by
\(\prod_v(T-v)^{l_v}\) on \(B_a(e-\sum_v l_v)\), by successively
dividing, since the other factors are units at a given point.
The image dimension is therefore \(\sum_v l_v d_a\), the whole
target dimension.

For an integral filtration \(z\) of range \(r\) define
\[
 J_v(a,z)=\dim\left(B_{a,v}[2r]\cap
 \bigoplus_{i=0}^{2r-1} z(r-i)\right)-r d_a .
\]
For range zero take \(J_v(a,0)=0\). Increasing \(r\) by one
forces the initial coefficient to vanish, permits division
by \(T-v\), and introduces a free last coefficient of dimension
\(d_a\). This proves independence of range.
Filter the intersection by order of vanishing. At index \(i\)
its leading coefficient lies in \(B_{a,v}\cap z(r-i)\).
Summing the dimensions gives
\begin{equation}\label{jetupper11}
 J_v(a,z)\le B(B_{a,v},z).
\end{equation}

\begin{lemma}[Dimension after imposing new jets]\label{res:jetrank11}
For a finite set \(M\) of distinct nodes with integral inputs
\(z_v\) of ranges \(s_v\), let \(R'=\sum s_v\) and \(W'_e\)
be its polynomial system. For \(e\ge m+2R^\prime\),
\begin{equation}\label{jetrank11}
 \dim(B_a(e)\cap W'_e)=(e-R')d_a-H_a+\sum_{v\in M}J_v(a,z_v).
\end{equation}
\end{lemma}
\begin{proof}
The joint jet map has kernel
\(\prod_{v\in M}(T-v)^{2s_v}B_a(e-2R')\). Since \(e-2R'\ge m\),
its rank is
\[
 (ed_a-H_a)-((e-2R')d_a-H_a)=2R'd_a
 =\sum_{v\in M}\dim B_{a,v}[2s_v].
\]
Thus it is onto the direct sum of the jet images.
At \(v\) the codimension is \(2s_vd_a-(s_vd_a+J_v(a,z_v))\).
Subtracting the sum of these codimensions from
\(\dim B_a(e)=ed_a-H_a\) gives \eqref{jetrank11}.
\end{proof}

Take \(s\notin M\cup N\), \(X_s=\mathcal I_s((z_v)_{v\in M})\).
In passing from degree bound \(i-1\) to \(i\), evaluation on
\(B_a(i)\cap W'_i\) has kernel \((T-s)(B_a(i-1)\cap W'_{i-1})\)
by both division identities. Its image is contained in
\(Y_s(a)\cap X_s(R'-i+1)\). For \(e\ge m+2R'\),
\[
 \sum_{i=1}^e\dim(Y_s(a)\cap X_s(R'-i+1))
 =(e-R')d_a+B(Y_s(a),X_s),
\]
since the last \(e-2R'\) terms equal \(d_a\) and the
first \(2R'\) include \(R'\) nonpositive thresholds.
Subtract \((e-R')d_a\) from both sides of the resulting
bound on \eqref{jetrank11} to obtain
\begin{equation}\label{jettest11}
 \sum_{v\in M}J_v(a,z_v)-H_a\le B(Y_s(a),X_s).
\end{equation}
For the original system \(M=N,\ z_v=q_v\) there is equality.
Indeed \eqref{saturate11} and \eqref{hilbert11} give the left
side as \(\dim W_m+(R-m)d_a\). This is precisely
\(B(Y_s(a),Y_s)\), since
\(\sum_{i=1}^m\dim Y_s(R-i+1)=\dim W_m\) and the subsequent
intersections have dimension \(d_a\).

\subsubsection{Pairings on the jets}\label{sub28part3}
We express the pairing of Section~\ref{interp11} by successive dimensions
of jets.

Define
\[
 J_v(z)=\sum_{a=-R+1}^R
 \big(J_v(a,z)-\mathbf1_{a\le0}\operatorname{av}(z)\big),
 \qquad H=\sum_{a=-R+1}^R H_a .
\]
These depend on the original data on \(N\). Denote by \(B_v[l]\)
the flag with steps \(B_{a,v}[l]\). Its weight masses are \(l\)
times those of \(Y_s\). Summing \eqref{jetupper11} and
\eqref{jettest11}, subtracting the means, gives
\begin{align}
 J_v(z)&\le\langle B_v[1],z\rangle,\label{Jup11}\\
 \sum_{v\in M}J_v(z_v)-H&\le\langle Y_s,X_s\rangle,\qquad
 \sum_{v\in N}J_v(q_v)-H=\|Y_s\|^2 .\label{Jenergy11}
\end{align}
Indeed each of the \(R\) nonpositive thresholds contributes
the same correction on the two sides, since \eqref{mean11} gives
\[
 \sum_{a=1-R}^R\mathbf1_{a\le0}\sum_{v\in M}\operatorname{av}(z_v)
 =R\operatorname{av}(X_s).
\]
For the original list every step attains equality in
\eqref{jettest11}. Since \(\|B_v[1]\|=\|Y_s\|\),
\eqref{Jup11} and Cauchy--Schwarz yield
\begin{equation}\label{jetheight11}
 0\le H\le \|Y_s\|\left(\sum_{v\in N}\|q_v\|-\|Y_s\|\right).
\end{equation}

\begin{lemma}[Constant test for interpolation]\label{res:consttest11}
For any integral flag \(z\),
\begin{equation}\label{consttest11}
 \langle Y_s,z\rangle\ge\sum_{v\in N}\langle q_v,z\rangle .
\end{equation}
\end{lemma}
\begin{proof}
For an indicator \(\chi_U\), restrict the original equations to
coefficients in \(U\), using \(U\wedge q_v(t)\). The evaluation
image is contained in \(U\wedge Y_s(t)\). Apply \eqref{mean11}
in the interval of mass \(\dim U\), subtracting \(\dim U\)
on the negative half-line. This gives
\(B(U,Y_s)\ge\sum_v B(U,q_v)\). Expand \(z\) by its positive
gaps and use equality for constants.
\end{proof}

\begin{inputclaim}[Recovery of the jet pairing]\label{res:averagejet11}
For an integral flag \(z\) and \(l\ge1\) put \(D_l(z)=\bigoplus_{i=0}^{l-1}(z+i)\),
where each summand is translated in weight. Then
\begin{equation}\label{averagejet11}
 J_v(z)=\lim_{l\to\infty}\frac1l
 \big(\langle B_v[l],D_l(z)\rangle-\langle B_v[l],D_l(0)\rangle\big).
\end{equation}
\end{inputclaim}
\begin{proof}
First test \(D_l(z)\) against the indicator of
\(B_{a,v}[l]\) and subtract the test of \(D_l(0)\). At an integer
threshold \(j\) the intersection involves the conditions
\(P_i\in z(j-i)\). For \(r\le j\le l-r\) the first \(j-r\)
coefficients vanish, the next \(2r\) carry the conditions of
\(J_v(a,z)\), and the remaining \(l-j-r\) are free.

By division
and truncation the dimension is \(J_v(a,z)+(l-j)d_a\).
The difference from the zero test is \(J_v(a,z)\).
\paragraph{Exact increments of the finite jet pairing.}
We give the recurrence and a one-sided
error bound. Fix \(a,v\) and write
\[
 U_l(j,z)=B_{a,v}[l]\cap\bigoplus_{i=0}^{l-1}z(j-i),
 \quad \Delta_l(j)=\dim U_l(j,z)-\dim U_l(j,0),
 \quad F_l=\sum_{j\in\mathbb Z}\Delta_l(j).
\]
These sums are finite, with \(F_0=0\). Indeed the zero test
dimension is \(d_a\min(l,\max(0,l-j))\) and
\(\Delta_l(j)=0\) outside \(1-r\le j\le l-1+r\).
For \(r\ge1,\ l\ge2r-1\) we have
\[
 \Delta_{l+1}(j)=
 \begin{cases}
 \Delta_l(j)&j<r,\\
 J_v(a,z)&j=r,\\
 \Delta_l(j-1)&j>r .
 \end{cases}
\]
In the first case the last coefficient is unrestricted
since \(j-l\le-r\). Truncation is onto with kernel
of dimension \(d_a\) in both tests. In the last case
the first coefficient must vanish, so shift by one.
The middle case is the central calculation above at
length \(l+1\). Therefore \(F_{l+1}-F_l=J_v(a,z)\).

For any \(l\ge0\), let \(E_l(j,z)\) be the image of
\(U_{l+1}(j,z)\) on its first coefficient. Division
identifies the kernel with \(U_l(j-1,z)\), and
\(E_l(j,0)\) is \(B_{a,v}\) for \(j\le0\) and zero otherwise.
Reindexing the finite difference gives
\[
 F_{l+1}-F_l=\sum_j\left(\dim E_l(j,z)-
       \mathbf1_{j\le0}d_a\right).
\]
Here the summands vanish for \(j\le-r\) or \(j>r\).
Truncation gives \(E_{l+1}(j,z)\subseteq E_l(j,z)\),
so the increments decrease from \(F_1=B(B_{a,v},z)\)
to \(J_v(a,z)\).

\paragraph{A sharp bound at one step.}
Write \(E(j)=E_{2r}(j,z)\), \(m_b=\dim E(b)-\dim E(b+1)\).
Then \(m_b\ge0\) is supported on \([-r,r]\), with
\(\sum_bm_b=d_a\). In fact \(E_l(j,z)=E(j)\)
whenever \(j\le l+1-r\). To see this for \(j\le r\),
extend a jet of length \(l+1\) by truncation surjectivity.
Every further condition is vacuous since \(j-i\le-r\)
for \(i\ge l+1\).

The same applies starting at length
\(2r+1\), so both images agree at any common larger length.
For \(j>r\) the first coefficient is zero. Thus for
\(c=l+1-r\) we have
\[
 E(j)\subseteq E_l(j,z)\subseteq E(\min(j,c)).
\]
For the second inclusion use nesting in \(j\).
Subtract the stabilized increment and sum over \(j\).
Each mass \(m_b\) with \(b\ge c\) can contribute only
for \(b<j\le r\). Consequently
\begin{align*}
 0&\le F_{l+1}-F_l-J_v(a,z)
   \le \sum_{b\ge l+1-r}(r-b)m_b,\\
 0&\le F_l-lJ_v(a,z)
   \le \sum_b\min(l,b+r)(r-b)m_b
   \le r^2d_a-\sum_b b^2m_b .
\end{align*}
Indeed among the first \(l\) increments at most \(b+r\)
contain this mass. The correction is constant once
\(l\ge2r-1\). Summing over \(a\) and subtracting the
full-step contributions \(l\operatorname{av}(z)\) proves
\eqref{averagejet11}. For every \(l\ge1\) the normalized
expression minus its limit lies in \([0,2Rr^2/l]\),
since \(d_a\le1\). For \(r=0\) both sides vanish.
\end{proof}

For sharpness take three finite nodes \(0,b,1\), with
\(b\ne0,1\), over a field \(K\) with at least four elements. Use the
plane over this field with dimension normalized by \(\dim K^2=1\). Fix integers \(r\ge1\) and \(1\le s\le2r\). Give the first
axis at zero and the second at \(b\) weight \(s\), and the diagonal
at \(1\) weight one. Give the corresponding quotients weight zero.
Then \(R=2s+1\). At \(a=R-s\) the conditions on a pair of degree
at most \(s\) are
\[
 T^s\mid Q,\qquad (T-b)^s\mid P,\qquad P(1)=Q(1).
\]
Thus \(W_{s+1}\) is generated by
\( (P,Q)=((T-b)^s,(1-b)^sT^s)\), and \(W_s=0\), so \(d_a=1/2\).
The two entries are coprime. Consequently saturation adds no
polynomial direction, since \(P_N\) cancels in the determinant
with \((P,Q)\). As \(P(0)\ne0\), the jets at zero are precisely
\[
 B_{a,0}[l]=\{(u,T^s V u)\bmod T^l\},\qquad
 V=(1-b)^s/(T-b)^s .
\]
Indeed polynomial multiples of the generator realize every first
component. Multiplication of the second component by the unit
\(V^{-1}\) preserves every order condition on it.

Give the test \(z\) weights \(r,-r\) on the two axes. For the
coefficient \(u_i\) the zero test gives weight \(i\), while the
test with \(z\) gives
\[
 \begin{cases}
 i+r,& i+s\ge l,\\
 \min(i+r,i+s-r),&i+s<l .
 \end{cases}
\]
In the defining jet of length \(2r\), the second component
must vanish, so \(T^{2r-s}\mid u\). This leaves \(s\) coefficients.
Consequently
\begin{align*}
 J_0(a,z)&=(s-r)d_a,\\
 F_l&=d_a\big(lr-(l-s)_+(2r-s)\big),\\
 F_l-lJ_0(a,z)&=d_a\min(l,s)(2r-s).
\end{align*}
For \(s=r\) and \(l\ge r\) the last expression equals \(r^2d_a\).
For \(s=2r-1\) it first stabilizes at \(l=2r-1\).

Return to the general jet pairing, with \(s\) again the evaluation point.
As \(\|B_v[l]\|=\sqrt l\|Y_s\|\) and
\(\operatorname{dist}(D_l(z),D_l(z'))=\sqrt l\operatorname{dist}(z,z')\),
Section \ref{metric11} implies
\begin{equation}\label{jetlip11}
 |J_v(z)-J_v(z')|\le\|Y_s\|\operatorname{dist}(z,z').
\end{equation}

\begin{lemma}[Superadditivity away from the nodes]\label{res:jetsuper11}
If \(v\notin N\) and \(z,r'\) are integral filtrations, then
\begin{equation}\label{jetsuper11}
 J_v(z\boxplus r')\ge J_v(z)+\sum_{t\in N}\langle q_t,r'\rangle.
\end{equation}
\end{lemma}
\begin{proof}
To see this, \(D_l(z\boxplus r')=D_l(z)\boxplus(r')^{\oplus l}\)
by taking intersections and joins componentwise. The extra term
in \eqref{averagejet11} of Proposition~\ref{res:averagejet11} is at least
\(l^{-1}\langle B_v[l],(r')^{\oplus l}\rangle\) by
\eqref{superflag11}. For \(r'=\chi_U\) this term is at least
\(B(U,Y_v^U)\), where \(Y_v^U\) is the interpolation with
coefficients restricted to \(U\).

Indeed the image of the
restricted \(W_m\) at \(v\) is \(Y_v^U(a)\). The first \(l\)
jets of its multiples by \((T-v)^i\), \(0\le i<l\), are in
\(B_{a,v}[l]\cap U^{\oplus l}\) because the multiples belong
to \(S_a(e)\) for large \(e\). For each order \(i\) they supply
leading coefficient space \(Y_v^U(a)\), so this intersection has
dimension at least \(l\dim Y_v^U(a)\).

Subtract the full terms
and sum in \(a\). The restricted mean is
\(\sum_{t\in N}B(U,q_t)\). For a general \(r'\), expand into
indicator tests with positive gaps and a constant, for which
the mean identity is exact. This proves \eqref{jetsuper11}.
\end{proof}

\paragraph*{\normalfont\itshape A Taylor test outside the nodes.}
We sharpen the degree calculation of Section \ref{nodes11}.
Put \(\rho=\max(0,n-2)\). For \(P\in W_{D+1},\ D\ge0,\ v\notin N\), we claim
\begin{equation}\label{sharpjet28}
 [X^i]P(v+X)\in Y_v(R-D-\rho i).
\end{equation}
For \(n\le1\) the earlier calculation suffices (for \(n=0\)
the indicated steps are full). Otherwise fix \(u\in N\) and set
\[
 B_u(T)=\prod_{w\in N\setminus\{u\}}(T-w),\qquad
 L_iP(T)=[Z^i](1+Z)^D P\left(u+\frac{T-u}{1+Z}\right).
\]
Writing \(P(T)=\sum_{k=0}^D p_k(T-u)^k\) gives
\[
 L_iP(T)=\sum_{k=0}^{D-i}\binom{D-k}{i}p_k(T-u)^k .
\]
Thus \(B_u^i L_iP\) has degree at most \(D+(n-2)i\) and
satisfies the jet conditions at \(u\), since its coefficient
of order \(h\) uses only \(p_k\) with \(k\le h\).
For any \(w\), put \(p_{w,k}=[X^k]P(w+X)\). Then
\[
 L_iP(w+X)=[Z^i]\sum_{k=0}^D
 p_{w,k}(X+(u-w)Z)^k(1+Z)^{D-k}.
\]
The coefficient of \(X^b\) uses only \(k\le b+i\). At every
other node \(w\), the factor \(B_u(w+X)^i\) is divisible by
\(X^i\), so again the coefficient of order \(h\) uses only
\(k\le h\). This proves \(B_u^i L_iP\in W_{D+1+\rho i}\).
At the test point we can cancel \(B_u(v)^i\), giving
\[
 \sum_{k=0}^i\binom{D-k}{i-k}(u-v)^k p_{v,k}
 \in Y_v(R-D-\rho i)\qquad(0\le i\le D).
\]
Induct on \(i\), using nesting for the earlier terms and the
unit \((u-v)^i\) on the diagonal. This proves \eqref{sharpjet28}
in every characteristic. For \(i>D\) the coefficient is zero.

For \(v\notin N,\ \xi>0,\ \xi\ge\rho\), round every weight of
\(Y_v/\xi\) down to an integer and call the result \(Z\).
We claim
\begin{equation}\label{taylorjet11}
 J_v(Z)=\langle Y_v,Z\rangle\ge\|Y_s\|^2/\xi-\|Y_s\|.
\end{equation}
At any step \(a'\), a polynomial of the defining space
\(W_{R-a'+1}\) has Taylor coefficients of order \(i\) at \(v\)
in \(Y_v(a'-\rho i)\) by \eqref{sharpjet28} with \(D=R-a'\)
when \(a'\le R\). Let \(r'\) be an integral range of \(Z\).
At position \(i\) of the \(2r'\)-jet for \(J_v(a,Z)\), take
\(a'=\max(a,\lceil\xi(r'-i)\rceil)\).

For \(a'\le R\) use
multiples by \((T-v)^i\) of this polynomial space, which
belong to \(B_a(e)\) for sufficiently large \(e\).
At every later position \(i+j\) the coefficient is in
\(Y_v(a'-\rho j)\le Z(r'-i-j)\).
The leading coefficients fill
\(Y_v(a')=Y_v(a)\cap Z(r'-i)\). If \(a'>R\) this last space
is zero.

Thus all the upper bounds of \eqref{jetupper11} are
equalities. Sum and use the rounding error at most one and
\(\|Y_v\|=\|Y_s\|\) to obtain \eqref{taylorjet11}.

\paragraph*{\normalfont\itshape Extension to real arguments.}
We extend the comparison of Section~\ref{interp11} from rational data by
continuity.

Let \(M,N\) be disjoint finite subsets of \(\F_p\),
\(s\in\F_p\setminus(M\cup N)\). For arbitrary finite second
moment flags \(a_v,r_v'\) on \(M\) and \(q_t\) on \(N\) put
\[
 X_s=\mathcal I_s((a_v\boxplus r'_v)_{v\in M}),\qquad
 Y_x=\mathcal I_x((q_t)_{t\in N}),\qquad G=\|Y_s\|.
\]
For \(\xi>0,\ \xi\ge|N|-2\), we obtain
\begin{align}
 \langle X_s,Y_s\rangle
 &\ge\sum_{v\in M}\left(
 \frac{G^2}{\xi}-G\operatorname{dist}(a_v,Y_v/\xi)
 +\sum_{t\in N}\langle q_t,r'_v\rangle\right)
 \nonumber\\
 &\hspace{10mm}{}-G\left(\sum_{t\in N}\|q_t\|-G\right).\label{twosets11}
\end{align}
For integral inputs this holds with an additional loss
\(2|M|G\). Indeed use \eqref{Jenergy11}, \eqref{jetsuper11} of Lemma~\ref{res:jetsuper11},
\eqref{jetlip11} and \eqref{taylorjet11} at each \(v\).
The rounding of \(Y_v/\xi\) contributes \(G\) in its own pairing and
at most \(G\) more in the distance comparison. Apply
\eqref{jetheight11} at the end.

For real inputs approximate all data simultaneously at scale
\(p^f\) by integral flags as in Section \ref{interp11}.
Divide the integral inequality by \(p^{2f}\). The extra error
is \(2|M|p^{-f}\) times the normalized output norm, which is
bounded by the sum of the normalized input norms.

It tends to
zero. Contraction of sums, \eqref{interplip11} and the pairing
Lipschitz inequality pass all terms to the limit. The same
argument proves \eqref{consttest11} of Lemma~\ref{res:consttest11} for real inputs.
This is the case needed here.

\subsection{The interlacing estimate for residue interpolation}\label{pairinterval11}
We compare the neighboring levels that occur in the residue pairing of
Section~\ref{interp11}.

We use Sections \ref{liftsec11} and \ref{jets11} to deduce the
pairing estimates for both signs of translation.

\subsubsection{A single interval and two neighboring levels}\label{sub29part1}
Continue with the notation \(L_i,U_i,h,K\) of Section
\ref{liftsec11}. For an array \(c\) write
\[
 c_{\delta i}^{\ge j}=\sum_{j'\ge j}c_{\delta i j'},\quad
 \partial_{ij}c=c_{\alpha i}^{\ge j}-c_{\gamma i}^{\ge j},
 \qquad
 (c,c')_h=h\sum_{\delta,i,j} c_{\delta i}^{\ge j}(c')_{\delta i}^{\ge j}.
\]
This is the Gram form for \(\mathcal C_p\).
In addition to the stated shear property use its second case. A shear by a multiple of \(p\) into \(\alpha\) is allowed
if \(c_{\alpha i}^{\ge j+1}\le c_{\gamma i}^{\ge j}\) for all \(i,j\).

Thus for \(w_{\delta i j}=L_i a_{\delta j}\) with
\eqref{interlace11} the filtration on \(U_uE\) depends on \(u\)
only modulo \(p\). Here \(E\) is a uniform tuple modulo \(p^d\),
and \(U_u\) adds \(uE_\gamma\) into \(E_\alpha\). Write
\(C_v(c)=\mathcal C_p(U_{\tilde v}E,c)\) for fixed lifts of
\(v\in\F_p\).

Let \(e_{\alpha i j}\) denote a unit array, with
the convention \(e_{\gamma i,-1}=0\). Put
\[
 P_{ij}=L_i(e_{\alpha i j}+e_{\gamma i,j-1}),\qquad
 Q_v=C_v(P_{ij}).
\]
In particular \(\partial_{i'j'}P_{ij}=L_i\mathbf1_{(i',j')=(i,j)}\)
and \(\|Q_v\|^2=(2j+1)L_i^2h=:b^2\).
The following interval identity is proved in Section~\ref{output70}.
For \(N\subset\F_p,\ n=|N|\ge3,\ x\notin N\),
put \(Y_x=\mathcal I_x((Q_t)_{t\in N})\). Then
\begin{equation}\label{elementarypair11}
 \|Y_x\|^2=n^2b^2-2nA+B^2,\qquad
 \operatorname{dist}(Y_x,nQ_x)=B,\qquad
 A=L_i(U_i-L_i),\quad B=\sqrt{U_i^2-L_i^2}.
\end{equation}
We first show exactly how much of the general pairing claim
follows from this identity.

\begin{lemma}[Pairing of two distinct directions]\label{res:cross11}
Let \(v\ne t\) in \(\F_p\), and \(R\) be any nonnegative array
with all \(\partial_{i'j'}R\ge0\) and \(\partial_{ij}R=0\).
Then
\begin{equation}\label{cross11}
 \langle Q_t,C_v(R)\rangle=(P_{ij},R)_h .
\end{equation}
\end{lemma}
\begin{proof}
Replace the pair in the uniform system of vectors by
\(E_\alpha+\tilde v E_\gamma,E_\alpha+\tilde t E_\gamma\).
The determinant \(\tilde t-\tilde v\) is a unit. For \(C_v(R)\)
the second variable may be replaced in this way by multiplying it
by the determinant and adding the first, since the tails on
\(\gamma\) are bounded by those on \(\alpha\).

For \(Q_t\) use
the same argument in the reverse order. Thus the pairing in
the new system of vectors is the Gram pairing with the two coordinates of
\(P_{ij}\) interchanged. If \(\iota\) interchanges them, then
\[
 (P_{ij},R)_h-(\iota P_{ij},R)_h
 =h\sum_{i',j'}(\partial_{i'j'}P_{ij})(\partial_{i'j'}R)=0 .
\]
This proves \eqref{cross11} without requiring independence of
the original sheared systems of vectors.
\end{proof}

\paragraph*{\normalfont\itshape A large auxiliary set.}
Let the actual node set be \(M\subset\F_p,\ |M|=k\), with \(s\notin M\) and
\(2k+8\le p\). Take \(N=\F_p\setminus(M\cup\{s\})\), so \(n\ge p/2\) and
\(n\ge3\). Fix \(P=P_{ij},\ 0<c\le1,\ w=cP+R\), with \(R\) as in
\eqref{cross11} of Lemma~\ref{res:cross11} (Section~\ref{sub29part1}).

Set \(X=\mathcal I_s((C_v(w))_{v\in M})\).
Apply \eqref{twosets11} with \(a_v=cQ_v,\ r'_v=C_v(R)\)
and \(\xi=n/c\). Write \(G=\|Y_s\|\), \(H=\|X\|\).
Using \eqref{elementarypair11} and \eqref{cross11} gives
\[
 \langle X,Y_s\rangle\ge
 k\left(\frac{cG^2}{n}-\frac{cBG}{n}+n(P,R)_h\right)-G(nb-G).
\]
The other direction is
\(\langle X,Y_s\rangle\le n\langle X,Q_s\rangle+HB\).
Here \(G\le nb\) by contraction, and
\[
 2G(nb-G)=n^2b^2-G^2-(nb-G)^2\le2nA,\qquad
 cG^2/n-cBG/n\ge cnb^2-2A-Bb .
\]
Combining and multiplying by \(c/n\) proves
\begin{equation}\label{component11}
 \langle X,C_s(cP)\rangle\ge
 k(cP,w)_h-cA-\frac{k(2A+Bb)+HB}{n}.
\end{equation}
It also holds at \(c=0\) by nonnegativity of the error.
The bounds \(A\le(1+\eta_0)L_i^2 h,\ B\le L,\ b\le2dL\) follow from
\(1-\lambda_0^{-1}\le h\), \(U_i\le L,\ h\le1\).
In particular the final fraction is at most
\(2(k(2+2d)L^2+HL)/p\).

\paragraph*{\normalfont\itshape All the components.}
We add the comparisons for the disjoint components of
Section~\ref{liftsec11}.

For \eqref{interlace11} set \(c_j=A_j-C_j\in[0,1]\).
Then
\[
 w=w_*+\sum_{i,j}c_j P_{ij},\qquad
 \partial_{ij}w_*=0 .
\]
The residual array \(w_*\) is nonnegative. Indeed after division
by \(L_i\) its entries at level \(j\) on \(\alpha,\gamma\)
are respectively
\[
 a_{\alpha j}-c_j=C_j-A_{j+1},\qquad
 a_{\gamma j}-c_{j+1}=C_j-A_{j+1},
\]
where \(c_d=0\). The other coordinates are unchanged.
Removing just one component \(c_jP_{ij}\) leaves a nonnegative
array satisfying the hypotheses of \eqref{cross11}.
The residual filtration \(C_s(w_*)\) is constant in \(s\)
by the first shear property. Hence by \eqref{consttest11}
\(\langle X,C_s(w_*)\rangle\ge k(w_*,w)_h\).
Add \eqref{component11} over \(i,j\) and use \eqref{superflag11}
on the test flag to obtain
\begin{align*}
 \langle X,C_s(w)\rangle
 &\ge k(w,w)_h-\kappa\sum_j c_j-\epsilon_*,\\
 \epsilon_*&=\eta_0\kappa\sum_j c_j
 +\frac{2Kd}{p}\big(k(2+2d)L^2+HL\big).
\end{align*}
Since \(H\le k\sqrt{(w,w)_h}\le k\sqrt{d\kappa}\sum a_{\delta j}\),
\(k,\sum a_{\delta j}\le J,\ K\le2t^2,\ p\ge J^{10}\),
the second error is at most
\[
 4t^2 d R_0^2 J^{-10}\big(J(2+2d)+J^2\sqrt d\big)
 \le dR_0^2/(10t^2)
\]
by \(d\le t,\ J\ge t^{500}\).
The first error is at most \(2dR_0^2/(5t^2)\), proving
\(\epsilon_*\le dR_0^2/(2t^2)\). Finally
\[
 \sum_j c_j=\sum_j(j+1)(a_{\alpha j}-a_{\gamma j}),\qquad
 (w,w)_h=\|\mathcal F_p(E,a)\|^2 .
\]
This proves the residue estimate in Section \ref{pos11} and its
special case \eqref{resp11} with only \(c_0=1\). For the
interval identity see Section~\ref{output70}, and for the
properties of \(\mathcal C_p\) see Sections~\ref{assemble256}
and~\ref{sub256part2}.

\part{Graded representations and Witt operators}\label{partgraded}

\section{Graded modules and the Witt action}\label{topic17}
The coefficient maps of Section~\ref{ressec} require an action on a graded
module. We choose the grading using the Gaussian decomposition and show how
passage to the quotient gives the required relations.

\subsection{Comparison with a graded module}\label{grade11}
We realize the comparison of Section~\ref{dualsec} by a graded module and
control the dimension lost on passing to it.

We return to (U) and (L). We derive the bounds in Section
\ref{dualsec} from the more elementary projection and action
properties. We use \(A'=da\sigma\),
\(N_0=\nu\sigma,\ D=\epsilon_0 N_0,\ h=\lceil N_0\rceil\)
as in Section \ref{ressec}. In particular \(D\ge80b\),
\(8D\le N_0,\ 24N_0\le\sigma,\ 2bD=eN_0\).
The first bound follows from
\(D=e^2\sigma/(4b^2da)\) and \eqref{boxmass}.
For the others use \(\epsilon_0=e/(2b)\le1/8\),
\(N_0/\sigma=\epsilon_0/(da)\) and \(da\ge3\).
The cutoff on each \(Y_\beta\) will be written \(\sigma^2\)
to avoid confusion with the interval parameter \(R_0\).

\paragraph*{\normalfont\itshape The first evaluation.}
Let \(C(E)\) be a Boolean family of complemented subobjects indexed
by measurable sets in the Gaussian space of Section \ref{ressec},
preserving intersections, unions and complements, modulo null sets,
with \(d_0(C(E))=\Pr(E)\).

In this subsection \(C(E)\) with one argument
denotes a cell. Put \(S_\beta=X_\beta+Y_\beta\) and define
\begin{align*}
 M&=C(S_\beta\ge A',\ Y_\beta\ge0\ \forall\beta),\\
 V&=M\wedge C\left(\exists\beta:S_\beta\ge A'+D\
                     \text{ or }\ \sum_\beta Y_\beta\ge N_0\right),\\
 C_*&=M\wedge C(\mathcal D^c),\qquad
 \mathcal D=\{A'\le S_\beta<A'+D,\ 0\le Y_\beta<\sigma^2\ \forall\beta\}.
\end{align*}
Thus \(C_*\le V\le M\) since \(\sigma^2\ge N_0\). This displays
the \(2b,3b+1\) atoms of \(M,V\) in Section \ref{select11}.
For a uniform system of vectors let
\[
 Y(z,s,t;c)=\mathcal G_p(U_z E,(s,t))(c),
\]
with the single occupied level \(h_\beta\) on each pair.
Here \(E\) denotes the common system of vectors after applying \(A_0\) of
\eqref{lift11}. Allow a different integer multiplier \(z_\beta\)
on every pair. We use the exact filtration identity
\begin{equation}\label{cellid11}
 Y(0,s,t;c)=C\left(\sum_\beta s_\beta X_\beta+t_\beta Y_\beta
                         \ge c\right),
\end{equation}
where the sum includes both terms. Lemma~\ref{exact256}
and Sections~\ref{gausssplit11} and~\ref{common258} give this
identity at zero. Let \(g_z\) implement the shear on the uniform
tuple. Equivariance gives \(Y(z,s,t;c)=g_zY(0,s,t;c)\) for
all \(s,t\). Only for the bounding cells do we need invariance.
The weights of \(S_\beta,Y_\beta\) are respectively \((1,1)\)
and \((0,1)\), so \(s\le t\) for each of them. Hence \(g_z\)
fixes \(M,V,C_*\). Applying \(g_z^{-1}\) to both intersections
and using invariance of dimension gives, for \(Y=Y(z,s,t;c)\),
\begin{equation}\label{cellmass11}
 d_0(M\wedge Y)-d_0(C_*\wedge Y)
 =\Pr\left(\mathcal D,\ \sum_\beta(s_\beta X_\beta+t_\beta Y_\beta)\ge c\right).
\end{equation}
For an order atom use \(s=\mathbf1_T,\ t=0,\ c=b_T A'-xN_0\),
without assuming that this atom is fixed. Here \(T\) is expanded
into the individual coordinates and \(z\)
is repeated over the levels of a vector. For a degree atom use
\(s=0,\ t_\beta=\omega_{l_\beta},\ c=xN_0\).
The first evaluation of either atom is \((Y\wedge M)\vee V\).
This is precisely the expansion used for \eqref{arithdim}, since
the individual thresholds there are divided by \(\sigma\).

\subsubsection{What is required of the lift}\label{sub30part2}
We specify the conditions needed to apply the maps of Section~\ref{ressec}
to the lifted spaces.

Write \(\delta_0=1/(4\sigma)\) and \(\tau_\beta(t)=t_\beta/p^{h_\beta}\).
We use the following properties of a map \(\Lambda\) to a finite
grading \(G\), with dimension \(d'\). Here \(\Lambda\) denotes the
module lift, independently of the local point at \(q\).
\begin{enumerate}
\item It is increasing, depends only on \((U\wedge M)\vee C_*\),
and preserves \(U\wedge U'\) if \(U'\ge C_*\). Further,
\begin{equation}\label{lifterror11}
 0\le d'(\Lambda U)-d_0(U\wedge M)+d_0(U\wedge C_*)\le\delta_0 .
\end{equation}
If \(U\) splits under every cell projection then \(\Lambda U\)
is graded, that is, stable under the projections of \(G\).
Splitting means \(U=(U\wedge C(E))\vee(U\wedge C(E^c))\)
for every measurable \(E\).
\item With \(y_\beta=A'+D-X_\beta\), put
\(E_t=\{\omega\in\mathcal D: |y_\beta-\tau_\beta(t)|\le3\
\forall\beta\}\). We require
\begin{equation}\label{neargrade11}
 G(\{t\})\le\Lambda C(E_t),\qquad
 \Lambda C(E)\le G(\{t:E_t\cap E\ne\varnothing\}).
\end{equation}
For this statement one uses the specified sets before passage
to null classes.
\item The triangular action of Section \ref{ressec} satisfies
\begin{align}
 \rho(E_z)G(\{t\})&\le\Lambda Y(z,\mathbf1_T,0;c)
 \quad\text{if } c\le\sum_{\beta\in T}(A'+D-6-\tau_\beta(t)).
 \label{movegrade11}
\end{align}
For each \(\beta\) put \(g=\nu_\beta^{p^{h_\beta}}\) and
\(Z_\beta(c)=Y(p^{h_\beta}\mathbf e_\beta,\mathbf e_\beta,0;c)\).
There is a polynomial \(f\) with \(f(0)=1\) such that
\begin{equation}\label{lastgrade11}
 f(g)G(\{t\})\le\Lambda Z_\beta(c)
 \quad\text{if }c\le A'+D-6-\tau_\beta(t).
\end{equation}
In \eqref{movegrade11} the point polynomials must be the same
as those of Lemma \ref{duality}.
\end{enumerate}

\paragraph*{\normalfont\itshape Dimension losses for atoms and expressions.}
For \(C_*\le U,U'\le M\), the lifted relative dimension differs from
\(r(U,U')\) by at most \(\delta_0\), by subtracting \eqref{lifterror11}
(Section~\ref{sub30part2}) for \(U,U\wedge U'\).

\begin{lemma}[Error in lifting a join]\label{res:joinlift11}
For \(C_*\le U,U^\prime\le M\),
\begin{equation}\label{joinlift11}
 0\le d'(\Lambda(U\vee U'))-d'(\Lambda U\vee\Lambda U')\le2\delta_0 .
\end{equation}
\end{lemma}
\begin{proof}
For \(C_*\le W\le M\) put
\(\epsilon(W)=d'(\Lambda W)-d_0(W)+d_0(C_*)\in[0,\delta_0]\)
by \eqref{lifterror11}. Meet preservation and modularity give
\begin{align*}
 &d'(\Lambda(U\vee U'))-d'(\Lambda U\vee\Lambda U')\\
 &\qquad=\epsilon(U\vee U')+\epsilon(U\wedge U')
 -\epsilon(U)-\epsilon(U')\le2\delta_0 .
\end{align*}
The lower bound follows from monotonicity. For \(U'\le U\le M\) the same
subtraction directly gives
\(d'(\Lambda U)-d'(\Lambda U')\le d_0(U)-d_0(U')+\delta_0\),
since the intersection with \(C_*\) increases.
\end{proof}

On \(\mathcal D\), \(Y_\beta\le y_\beta\le Y_\beta+D\). Thus for
\(\omega\in E_t\) and any weights \(0\le u_\beta\le1\),
\[
 \left|\sum_\beta u_\beta(Y_\beta-\tau_\beta(t))\right|
 \le b(D+3)\le eN_0 .
\]
Use the two inclusions of \eqref{neargrade11} successively.
For \(V'=\Lambda V\) we get
\[
 G(w\ge(1+e)N_0)\le V'\le G(w\ge N_*).
\]
In fact \(V\) on \(\mathcal D\) is just \(\sum Y_\beta\ge N_0\).
The degree atom on \(\mathcal D\) has the additional alternative
\(\sum_\beta\omega_{l_\beta}Y_\beta\ge xN_0\).
Taking its actual lift as the second evaluation gives exactly
the degree inclusion of Section \ref{dualsec}.

For the order atom put \(c=b_T A'-xN_0\),
\(H_T=\{t:w_T(t)-b_T(D-6)\le xN_0\}\).
By \eqref{movegrade11}, \(\rho(E_z)G(H_T)\le\Lambda Y\).
The operator is invertible because its constant term is one
and every nonconstant term raises full weight strictly in a
finite grading. Its inverse is the finite geometric series in
the negative of the nonconstant part. Hence the image has
dimension \(d'(G(H_T))\).
If \(\omega\in E_t\) and \(\sum_{\beta\in T}X_\beta\ge c+9b_T\),
then
\[
 \sum_{\beta\in T}(\tau_\beta(t)-D+6)
 \le\sum_{\beta\in T}(A'+9-X_\beta)\le xN_0 .
\]
By \eqref{neargrade11} the lift of this narrower half-space is
in \(G(H_T)\). By \eqref{lifterror11} and \eqref{cellmass11}
the excess of \(d'(\Lambda Y)\) over the image dimension is at
most \(\delta_0\) plus the probability of
\(c\le\sum_{\beta\in T}X_\beta\le c+9b_T\).
For nonempty \(T\) this is at most \(\delta_0+18b_T/(5\sigma)\)
by the density bound of Section \ref{ressec}.

More precisely
the strip in the subtraction is half open at \(c+9b_T\).
For empty \(T\) it is empty even if \(c=0\), since both tests
are then identical.
Adjoining \(V'\) can only decrease that difference. Passing from
\(\Lambda Y\vee V'\) to \(\Lambda((Y\wedge M)\vee V)\) contributes at
most \(2\delta_0\) by \eqref{joinlift11} of Lemma~\ref{res:joinlift11} applied to
\((Y\wedge M)\vee C_*,V\). This proves the one-atom loss
\((18b/5+3/4)/\sigma\) and the required inclusion.

For a binary expression the two previous losses add, by contraction
of joins and meets for the dimension distance. A meet is preserved
and a join contributes at most \(2\delta_0\) more. All intermediate first
evaluations lie in \([V,M]\). Hence the loss at \(s\) atoms is at most
\[
 s(18b/5+3/4)/\sigma+(s-1)/(2\sigma)\le5bs/\sigma .
\]
The inclusion follows by monotonicity at every step. This proves
parts 1 and 2 of Section \ref{dualsec} from the lift properties.
Finally the inner region of \eqref{inner} lifts into the box by
the second inclusion of \eqref{neargrade11}, with no loss of
dimension by \eqref{lifterror11}, since it lies inside \(\mathcal D\).

\subsection{The Gaussian cells and the last shift}\label{gausssplit11}
We identify the graded pieces for Section~\ref{grade11} and bound the
kernel of the shift used in Section~\ref{ressec}.

We explain the exact-model part
and the dimension argument. This makes explicit which
structure of the exact residue model is needed in addition to
the one-dimensional Gaussian laws.

\subsubsection{Opposite filtrations}\label{sub31part1}
We choose the opposite filtrations in Section~\ref{grade11} in a common
splitting.

We use Lemma~\ref{exact256} for the following properties.
At a uniform tuple the exact flags are additive in the array,
have the stated Gram law with coefficient \(\sigma^2=\kappa'\),
and every nonnegative combination has centered Gaussian law with
variance its squared norm. There are also blocks indexed by \(\beta\).

For \(j=h_\beta\), set \(R_j=\mathbb Z/p^{j+1}\mathbb Z\)
and \(L_j=\bigoplus_{i\ge0} R_j e_i\).
There are flags \(Z(N)\) in the common residue lattice attached
to finitely generated submodules and submodules containing all
but finitely many standard basis vectors. We use
\begin{align}
 Z(0)=Z(L_j)&=0,\qquad
 Z(N)\boxplus Z(N')=Z(N+N')\boxplus Z(N\cap N'),\label{modZ11}\\
 \langle Z(U),Z(V)\rangle&=\sigma^2\log_p|U\cap V|,\nonumber\\
 \langle Z(U),Z(H)\rangle&=-\sigma^2\log_p|U/(U\cap H)|.\nonumber
\end{align}
Here \(U,V\) are finite and \(H\) contains a tail of the basis.
Pairings between different blocks vanish. The flags of
\(R_jp^{j-i}(e_0+z e_1)\) and \(R_jp^{j-i}e_1\), \(0\le i\le j\),
are the exact flags at level \(i\) of the first sheared coordinate
and the second coordinate respectively.

These identifications
include their images in the common model. We assume its lattice
is complete for the dimension distance, with finite direct sums
and projections as in the coefficient calculus.

Here are the splitting facts used below. Call \(x^-\) opposite
to \(x\) when \(x\boxplus x^-=0\). The joint weight coupling is
supported on \(u+v=0\), by the second moment formula. Thus
\(x(c)\) and the step of \(x^-\) for weights strictly greater
than \(-c\) are complementary. The latter step is the increasing
limit of \(x^-(-c+1/k)\). Denote the two projections by the
upper and lower parts of the cut. For an object \(U\) the
deficit
\[
 d_0(U)-d_0(U\wedge x(c))-d_0(U\wedge x^-(>-c))
\]
is nonnegative, since the intersections are disjoint. Its integral
in \(c\) is \(-B(U,x)-B(U,x^-)\), by reversing the second
integration variable. Atom endpoints have measure zero.

\begin{lemma}[Splitting at opposite cuts]\label{res:opp11}
For opposite flags \(x,x^-\) and any flag \(z\),
\begin{equation}\label{opp11}
 \langle z,x\rangle+\langle z,x^-\rangle=0
 \quad\Longrightarrow\quad
 \text{each step of }z\text{ splits at every cut of }x .
\end{equation}
\end{lemma}
\begin{proof}
Integrate the deficit for \(U=z(t)\) also in \(t\).
The constant full-step correction vanishes since the two means
sum to zero. For finite flags the result is the pairing formula.
For general flags first integrate over \(-A\le t\le A\), which
replaces \(z\) by its clipping to \([-A,A]\).

Then let \(A\)
increase, using monotone convergence~\cite[Theorem~2.14]{Folland}
on the nonnegative side
and convergence in second moment on the pairing side. Zero
integral gives zero deficit almost everywhere. At any desired
pair of cuts take a sequence of good pairs with both thresholds
increasing to them from below.

The upper steps converge in
dimension distance by left continuity, and the complementary
lower steps do also, by their dimensions and nesting. Thus the
deficit vanishes at the desired cuts. Zero deficit is exactly
the asserted splitting.
\end{proof}

For \(i=0,1\) the line \(R_j e_i\) and the hyperplane omitting
\(e_i\) are complementary, so their flags are opposite by
\eqref{modZ11}. The two lines and the two hyperplanes form
compatible cuts. More precisely, a finite \(U\) decomposing
along \(R_j e_i\) and its coordinate complement satisfies
\[
 \log_p|U\cap R_j e_i|=\log_p|U/(U\cap H_i)|,
\]
so \eqref{opp11} applies. For \(i\ne i'\) the opposite flag
\(Z(H_{i'})\) also splits at these cuts, since \(R_j e_i\le H_{i'}\)
and \(H_i+H_{i'}=L_j\). Here we use the remaining pairing formula,
\(\langle Z(H),Z(H')\rangle=\sigma^2\log_p|L_j/(H+H')|\).
For different blocks both pairings vanish. Cuts of the same
coordinate commute by nesting of the upper spaces and reverse
nesting of the complementary spaces.

For distinct coordinates
the two complementary spaces at either cut are preserved by
the other projection, hence the projections commute.

The resulting intersections for finite rectangular partitions
give a direct sum decomposition, with masses their dimensions.
They are consistent under refinement. For completeness take a
countable dense set of endpoints, successively refining finite
grids and including tails. The consistent finite probabilities
give a measure on nested choices of intervals, for example by
assigning successive subintervals of \([0,1]\) in proportion
to the masses.

Marginal tails tend to zero and the marginals
are continuous Gaussians, so almost every choice determines a
point of \(\mathbb R^{2b}\) with the specified interval memberships.
The dimensions therefore define a joint law. Finite unions of
grid cells give a Boolean algebra of subobjects, isometric for
the probability of symmetric difference.

Every measurable set
is approximable in that distance by finite unions, since the
approximable sets contain the generating algebra and are closed
under complement and countable disjoint union by truncation.
Metric completeness extends the cells, preserving joins and meets
by contraction. If a subobject splits at every generating cut it
splits for every cell, by finite refinement and continuity.

The same argument applies with an additional compatible flag,
using upper steps and their intersections with cells. In that case
the masses for an interval of the additional flag are differences
of intersection dimensions at its two endpoints. Additivity across
cells follows from splitting. This construction needs no choice
of an opposite for the additional flag.

Denote the line weights in this probability law by \(X_\beta,Y_\beta\).
Weight sums computed by \(\boxplus\) on the cell algebra are
ordinary sums, first for finite partitions by the definition
of the sum filtration and then by approximation in second moment.
Thus every linear combination with nonnegative coefficients is
centered Gaussian with variance
\(\sum_\beta(h_\beta+1)\sigma^2(s_\beta^2+t_\beta^2)\).

This determines the joint law. Indeed the moment generating
function is finite in every direction by H\"older's
inequality~\cite[6.2]{Folland} and the Gaussian marginals.
The product Gaussian law has the same transform on the
positive real orthant. Apply the identity theorem
\cite[Theorem~10.18]{Rudin} successively in each coordinate
and restrict to purely imaginary arguments. Uniqueness of
characteristic functions~\cite[Theorem~3.5.7]{Dembo} proves
independence and \eqref{cellid11}.

\paragraph*{\normalfont\itshape The auxiliary flag.}
We refine the splitting of Section~\ref{grade11} to separate the shifts.

Fix \(\beta,\ j=h_\beta\). Within its block write
\[
 L=R_j e_0,\quad L'=R_j(e_0+p^j e_1),\quad
 U=pR_j e_0+p^jR_j e_1 .
\]
Then \(L\cap L'=pR_j e_0=L\cap U\) and
\(L+L'=R_j e_0+p^jR_j e_1=L+U\).
For the intersection use \(cp^j=0\) if and only if \(p\mid c\)
in \(R_j\), also when \(j=0\). Therefore
\begin{equation}\label{Xi11}
 \Xi=Z(L)\boxplus Z(L')=Z(L)\boxplus Z(U),
 \qquad Z(U)=Z(pR_j e_0)\boxplus Z(p^jR_j e_1).
\end{equation}
The first flag on the first side has weights \(X_\beta\), the
second has steps \(Z_\beta(c)\) of \eqref{lastgrade11}.
Write \(\Xi(c)\) for the step at \(c\). Thus
\[
 C(X_\beta\ge a_0)\wedge Z_\beta(a')\le\Xi(a_0+a').
\]
For finite flags this inclusion follows from the definition of
the sum. For general flags, clip at integer bounds tending to
infinity and round the weights upwards in multiples of \(1/m\)
with \(m\to\infty\). For bounds above \(\max(|a_0|,|a'|)\)
the fixed intersection on the left lies in the approximating
sum at \(a_0+a'\). If \(z_m\to z\) in filtration distance,
then for every \(\delta>0\)
\[
 r(z_m(c),z(c-\delta))
 \le \Pr(U_m\ge c,\ U<c-\delta)
 \le \operatorname{dist}(z_m,z)^2/\delta^2 ,
\]
where \(r(A,B)=d_0(A)-d_0(A\wedge B)\) and the probability
uses the two-flag joint law. Apply this to the approximating
sums, using contraction, and then let \(\delta\downarrow0\)
by left continuity. This proves the inclusion also at atoms.

Since \(U\) splits along both coordinate axes and has vanishing
pairings with other blocks, its flag splits under all coordinate
cuts by \eqref{opp11} of Lemma~\ref{res:opp11}. Its sum with \(Z(L)\) also splits,
by the sum formula on each direct summand of any finite cell
partition and passage to the limit.

Furthermore \(Z(L')\)
splits under cells of the vector \((S_\gamma)_\gamma\).
Indeed the flag of \(S_\beta\) is \(Z(R_j e_0+R_j e_1)\) by
\eqref{modZ11}, with opposite the flag of the span of the remaining
basis vectors. The finite line \(L'\) lies in that plane, giving
\eqref{opp11}. The other blocks give zero pairings.

In the joint law of the cells and \(\Xi\), write \(W\) for its
additional weight. Its sums with nonnegative multiples of the
coordinate flags have the ordinary joint distribution of these
sums. For a finite cell partition this follows by splitting
\(\Xi\) across the partition and translating on each summand.

Approximate the coordinate weights by clipped steps to obtain
the assertion in general. By \eqref{Xi11} every such sum with
nonnegative coefficient of \(W\) is an exact array on the original
system of vectors. Its law is Gaussian. As above the joint law is Gaussian,
and the Gram formula gives
\begin{align*}
 \operatorname{Var}(W)&=(4j+2)\sigma^2,&
 \operatorname{Cov}(W,X_\beta)&=(2j+1)\sigma^2,&
 \operatorname{Cov}(W,Y_\beta)&=\sigma^2 .
\end{align*}
Indeed the first-coordinate levels are \(j,j-1\) with the
negative index omitted, and the second-coordinate level is zero.
The first-coordinate contribution to the variance is
\((j+1)+j+2j\) in units of \(\sigma^2\). Other blocks have zero
covariance. Thus
\[
 W=X_\beta+\frac{jX_\beta+Y_\beta}{j+1}+W_0,\qquad
 \operatorname{Var}(W_0)
 =\left(4j+2-\frac{(2j+1)^2+1}{j+1}\right)\sigma^2
 =\frac{2j}{j+1}\sigma^2 .
\]
The residual \(W_0\) has zero covariance with every cell coordinate
and is independent of them by joint normality. For \(u\ge0\)
apply the exponential moment bound at \(u/(2\sigma^2)\) to get
\(\Pr(W_0\ge u)\le\exp(-u^2/(4\sigma^2))\), also for \(j=0\).
It follows that whenever
\(X_\beta+(jX_\beta+Y_\beta)/(j+1)+u\le c\) on \(E\),
\begin{equation}\label{Xitail11}
 d_0(C(E)\wedge\Xi(c))\le
 \exp(-u^2/(4\sigma^2))\Pr(E).
\end{equation}

\paragraph*{\normalfont\itshape The kernel of an individual shift.}
Let \(B_I\) be the shifted box of Section \ref{ressec},
\(\beta\notin I,\ g=\nu_\beta^{p^j}\), and
\(U_0=B_I\wedge\ker g^h\). Put \(W'=f(g)U_0\) using
\eqref{lastgrade11}, and let \(P_I\) project onto \(B_I\).

\begin{lemma}[Injectivity of the projected shift]\label{res:pinject11}
With \(W^\prime=f(g)U_0\) as above,
\begin{equation}\label{pinject11}
 d'(P_I W')=d'(U_0).
\end{equation}
\end{lemma}
\begin{proof}
Indeed \(g\) raises the normalized \(\beta\)-coordinate by one
and fixes the others. On \(B_I\) the operator \(P_I f(g)\)
is the identity plus a strictly raising operator, hence invertible
by the finite geometric series. Also \(f(g)\) on \(U_0\) uses
only the powers \(0,\ldots,h-1\).
\end{proof}

Define
\begin{align*}
 a_0&=A'-D-h-6,\qquad a'=A'-D-9,\qquad
 Z=Z_\beta(a'),\qquad \Xi_*=\Xi(a_0+a'),\\
 E&=\mathcal D\cap\{X_\beta\ge a_0\},\\
 F&=\mathcal D\cap\{D\le y_\gamma-h\mathbf1_{\gamma\in I}
                               \le2D+6\ \forall\gamma\},\\
 T&=\{\exists\gamma:Y_\gamma\ge\sigma^2\},\qquad
 L_0=\{A'\le S_\gamma<A'+D\ \forall\gamma\}.
\end{align*}
On \(B_I\), \(\tau_\beta<2D+3\). Hence \eqref{lastgrade11}
gives \(W'\le\Lambda Z\). In the shifted pieces contributing
to \(W'\), \(\tau_\beta<2D+3+h\). By \eqref{neargrade11},
\(y_\beta<2D+6+h\) on their associated cells, so
\(W'\le\Lambda C(E)\). Consequently \(W'\le\Lambda Q\) with
\[
 Q=C(E)\wedge((Z\wedge M)\vee C_*),
\]
by the meet rule for the second argument containing \(C_*\).

Since \(C_*\le C(L_0^c)\vee C(T)\) and \(Z\) splits along
\(C(L_0)\), we have
\[
 d_0(Q)\le d_0(C(E)\wedge Z)+\Pr(T).
\]
Indeed replace \(Z\wedge M\) by \(Z\) and \(C_*\) by the larger
join. Removing the \(C(T)\) summand can decrease the intersection
dimension by at most \(\Pr(T)\) by modularity. The remaining
intersection is \(C(E)\wedge Z\), by \(E\subset L_0\) and the
splitting. But \(C(E)\wedge Z\le Q\wedge\Xi_*\) by
\eqref{Xi11}. Thus \eqref{lifterror11} for nested subobjects
of \(M\) and monotonicity imply
\[
 r'(W',\Lambda\Xi_*)\le d'(\Lambda Q)-d'(\Lambda(Q\wedge\Xi_*))
 \le\Pr(T)+\delta_0 .
\]

On the other hand \(B_I\le\Lambda C(F)\) by \eqref{neargrade11}.
Hence \(B_I\wedge\Lambda\Xi_*\le\Lambda(C(F)\wedge\Xi_*)\):
replace \(\Xi_*\) first by \((\Xi_*\wedge M)\vee C_*\) to take
the meet. The added \(C_*\) is disjoint from \(C(F)\), and
\(\Xi_*\) splits under this cell, so the intersection is unchanged.
On \(F\) we have \(X_\beta\le A'\), \(Y_\beta\le2D+6\).
With \(u=(a-1)\sigma\) we get
\[
 X_\beta+\frac{jX_\beta+Y_\beta}{j+1}+u
 \le2A'-\frac{A'}{j+1}+2D+6+u
 \le2A'-2D-h-15=a_0+a'.
\]
The last inequality uses \(j+1\le d\) and
\(4D+h+21\le\sigma\), a consequence of \(8D\le N_0\),
\(h\le N_0+1,\ 24N_0\le\sigma,\ D\ge80\).
Applying \eqref{Xitail11} and \eqref{lifterror11} gives
\[
 d'(B_I\wedge\Lambda\Xi_*)\le
 \exp(-(a-1)^2/4)\Pr(F)+\delta_0 .
\]
Since \(\Lambda\Xi_*\) is graded, the projection of
\(W'\wedge\Lambda\Xi_*\) lies in \(B_I\wedge\Lambda\Xi_*\).
The dimension of the remaining image is at most the relative
dimension of \(W'\) modulo its intersection with \(\Lambda\Xi_*\).
By \eqref{pinject11} of Lemma~\ref{res:pinject11} we obtain
\[
 d'(B_I\wedge\ker\nu_\beta^{H_\beta})\le
 \exp(-(a-1)^2/4)\Pr(F)+\Pr(T)+1/(2\sigma).
\]
This is the individual shift bound of Section \ref{ressec}.
Together with Section \ref{grade11} it finishes the two
comparisons (U) and (L) once Lemma~\ref{exact256} gives the
residue structure and Sections~\ref{linearize11} and~\ref{sub258part2}
give the lift and the two action inclusions.

\subsection{From an approximate Witt action to a graded representation}\label{linearize11}
In this subsection we pass to successive gradings so that the polynomial
action needed in Section~\ref{grade11} is exact on the quotient.

We first pass to the subquotient specified by the Gaussian region,
then use polynomials in an auxiliary Witt variable to obtain
an exact representation. The dimensions on the new spaces
will be given explicitly.

\paragraph*{\normalfont\itshape The action required before taking the quotient.}
We describe the relations needed on the module of Section~\ref{grade11}
before the final grading.

Work over \(k=\overline{\mathbb F}_p\). Set \(j_\beta=h_\beta\),
\(q_\beta=p^{j_\beta}\), and let
\(\mathcal W=\prod_\beta\W_{j_\beta+1}(k)\).
For a monomial \(x^I\) in these Witt coordinates write
\[
 |I|_\beta=\sum_{a=0}^{j_\beta}p^a I_{\beta a},\qquad
 |I|=(|I|_\beta)_\beta .
\]
Each coordinate \(a\) of \(x+y\) is homogeneous of weight \(p^a\)
in the two sets of variables for its block. This follows inductively
from the integral ghost identities, first over \(\mathbb Q\) and
then by reduction. Write \(\bar z\in\mathcal W\) for the vector of
integers \(z_\beta\) under the ring maps into the Witt rings.

Suppose there
is an integer \(c\ge0\) such that for arbitrarily large integers
\(f\), with \(P=p^f\), there are invertible operators \(U(x)\)
on the first module satisfying the following conditions.
Use \(e_k\) for the projection onto the cell
\(\lfloor P X_\beta\rfloor=k_\beta\) for all \(\beta\), with
multi-index \(k\in\mathbb Z^b\).
\begin{enumerate}
\item \(U(0)=1\). Each block \(e_{k'}U(x)^{\pm1}e_k\) is
polynomial in \(x\), with all terms satisfying
\(|I|_\beta=(k_\beta-k'_\beta)q_\beta\) for all \(\beta\).
\item \(U(x)\) commutes with the cell projections for
\((S_\beta)_\beta\), and maps \(C(Y_\beta\ge a)\) onto itself
for every \(\beta,a\).
\item For \(H(x,y)=U(y)^{-1}U(x)^{-1}U(x+y)\),
\begin{align}
 H(x,y)C(X_\beta\ge a)&\le C(X_\beta\ge a-c/P),\label{defectact11}\\
 U(\bar z)Y(0,\mathbf1_T,0;a)&\le Y(z,\mathbf1_T,0;a-c/P).
 \label{rawpoint11}
\end{align}
\end{enumerate}
All polynomial assertions can be tested by evaluation because
\(k\) is infinite. For any finite list of distinct monomials their
evaluation vectors span the full coordinate space. Otherwise a
nonzero linear combination would vanish everywhere, impossible
by induction on the number of variables using the univariate
root bound. In particular a coefficient of a vector-valued
polynomial is a finite scalar combination of its values.

\paragraph*{\normalfont\itshape The first grading.}
We begin by separating the levels on which the operators of
Section~\ref{gausssplit11} act.

The second condition shows that \(M,C_*\) are preserved in both
directions, since their definitions use intersections and unions
of the specified cells. Write \(M_1=M/C_*\). Its subobjects
are identified with the interval \([C_*,M]\) and dimension is
the difference from \(d_0(C_*)\). Put
\[
 L_1(S)=((S\wedge M)\vee C_*)/C_* .
\]
It is increasing, has dimension \(d_0(S\wedge M)-d_0(S\wedge C_*)\),
and preserves meets with \(S'\ge C_*\). Indeed before taking
the quotient the required identity is
\[
 ((S\wedge M)\vee C_*)\wedge(S'\wedge M)
 = (S\wedge S'\wedge M)\vee C_* ,
\]
by the modular law with \(C_*\le S'\wedge M\). Here
\((S'\wedge M)\vee C_*=S'\wedge M\). The containment is
essential for this calculation.
Cell projections descend since they preserve both defining
objects. On \(M_1\) use the grading by
\[
 k^*_\beta=\lfloor P(A'+D)\rfloor-\lfloor PX_\beta\rfloor .
\]
Only the region \(\mathcal D\) remains, so \(k^*_\beta\ge0,\ 0\le y_\beta\le\sigma^2+D,\ \left|k^*_\beta/P-y_\beta\right|<1/P\).
In particular there are finitely many grades. The projection
onto any set of them has image the quotient cell for that set.
If \(S\) splits under every cell projection then its quotient
\(L_1(S)\) is graded, because both intersection with \(M\) and
passage modulo \(C_*\) preserve stability under these projections.

Write \(U\) also for the induced operators. The polynomial block
condition descends to \(M_1\). Indeed the projections commute with
passage to the quotient, and their polynomial coefficients
preserve the defining objects since they are finite linear
combinations of values. There are only finitely many blocks on
the quotient.

Index the grade \(k^*\) by
\(b_\beta'=k^*_\beta q_\beta\). In these indices a coefficient
\(U_I\) or \((U^{-1})_I\) shifts the grade by exactly \(|I|\).
The coefficients of \(H(x,y)\) thus shift it by
\(|I|+|J|\) for the term \(x^I y^J\), by weighted homogeneity
of Witt addition. By \eqref{defectact11} an input with given
\(k^*_\beta\) can have output only with index at most
\(k^*_\beta+c+1\).

In fact the input satisfies
\(X_\beta\ge(\lfloor P(A'+D)\rfloor-k^*_\beta)/P\);
apply \eqref{defectact11} and take floors. The extra unit is
harmless. Consequently
\begin{equation}\label{boundeddef11}
 [x^I y^J]H(x,y)=0\quad\text{unless}\quad
 |I|_\beta+|J|_\beta\le C_\beta:=(c+1)q_\beta
 \quad\text{for all }\beta.
\end{equation}
To see this coefficientwise project to each forbidden pair of
grades and use polynomial uniqueness. In particular the bound
is independent of \(f\).

\paragraph*{\normalfont\itshape The polynomial space.}
We identify the monomial subspaces corresponding to the box of
Section~\ref{ressec}.

\begin{lemma}[Growth of the monomial count]\label{res:countpoly11}
For a vector \(s\) of nonnegative integers let
\(N(s)=\#\{I:|I|_\beta\le s_\beta\ \forall\beta\}\).
For every \(\delta_0>0\) one can choose \(s=mC\), independently of \(f\), with
\begin{equation}\label{countpoly11}
 N(s+C)\le(1+\delta_0)N(s).
\end{equation}
\end{lemma}
\begin{proof}
For \(r=\sum_\beta(j_\beta+1)\) variables, failure for all \(m\ge0\) gives
\[
 1=N(0),\qquad
 1<\frac{N(mC)}{(1+\delta_0)^m}
 \le\frac{(1+m\max_\beta C_\beta)^r}{(1+\delta_0)^m}
 \longrightarrow 0\quad(m\to\infty,\ m\ge1).
\]
\end{proof}
Choose \(f\) so large that
\[
 P\ge 2c+4,\qquad P\ge 1+\max_\beta(s_\beta+C_\beta).
\]
Let \(\mathcal P_s(M_1)\) denote the direct sum of copies of
\(M_1\) indexed by those monomials. On all polynomial functions
consider
\[
 (T_y F)(x)=U(x)^{-1}U(x+y)F(x+y)=U(y)H(x,y)F(x+y).
\]
Then \(T_0=1\) and
\[
 (T_yT_zF)(x)=U(x)^{-1}U(x+y)U(x+y)^{-1}
 U(x+y+z)F(x+y+z)=(T_{y+z}F)(x).
\]
By \eqref{boundeddef11} and homogeneity in \(x,y\),
\(T_y\mathcal P_s(M_1)\subset\mathcal P_{s+C}(M_1)\).
Take the subobject
\[
 M_2=\sum_{y\in\mathcal W} T_y\mathcal P_s(M_1)
 \quad\text{inside }\mathcal P_{s+C}(M_1).
\]
Only a finite sum is needed. The coefficients in \(y\) are
finitely many matrix maps on \(\mathcal P_s\), and polynomial
uniqueness gives the same sum of images. Thus \(M_2\) is an
allowed subobject, contains \(\mathcal P_s(M_1)\) and is
stable under all \(T_y\).

The polynomial action on \(M_2\)
is well defined coefficientwise: expand the formula on the
larger space, where it can initially take values in still
larger degrees. Each coefficient maps \(M_2\) into \(M_2\) by
the same finite evaluation argument. This proves the exact
representation identity on \(M_2\).

Give \(M_2\) dimension \(d'\) equal to the direct sum dimension
divided by \(N(s)\). For a subobject \(V_1\le M_1\) take
\[
 L_2(V_1)=M_2\cap\mathcal P_{s+C}(V_1).
\]
It preserves intersections, by the coefficientwise condition,
and maps the full object to the full object. The two spaces
\(\mathcal P_s(V_1)\) and \(\mathcal P_{s+C}(V_1)\) bound it
from below and above. Hence
\[
 d_1(V_1)\le d'(L_2(V_1))\le(1+\delta_0)d_1(V_1).
\]
Since \(d_1(M_1)\le1\), \(\Lambda=L_2 L_1\) has precisely
\eqref{lifterror11} and the meet and quotient properties of
Section \ref{grade11}.

\paragraph*{\normalfont\itshape The refined and final gradings.}
We pass to the quotient on which the shifts of Section~\ref{gausssplit11}
have the required degrees.

For a monomial \(x^I\) with coefficient in grade \(b'\) of
\(M_1\) give it the new grade
\[
 \mathbf d=b'+s+C-|I| .
\]
It is nonnegative on the
larger space. In a term of \(T_y(x^I v)\) with powers
\(x^{I'}y^J\) and output coefficient grade \(b''\), homogeneity
gives \(b''-b'=|I'|+|J|-|I|\). Thus the coefficient of \(y^J\)
raises the new grade by \(|J|\). Since \(M_2\) is generated by
these coefficient images from the graded \(\mathcal P_s\),
it is graded.

For a graded \(V_1\), \(L_2(V_1)\) is graded by
intersection. Write \(G_f\) for this grading and
\(\lambda_\beta(\mathbf d)=\mathbf d_\beta/(Pq_\beta)\).
For any nonzero coefficient at this grade
\[
 0\le\lambda_\beta(\mathbf d)-k^*_\beta/P
 \le (s_\beta+C_\beta)/(Pq_\beta)\le1 .
\]
Therefore the contributing cells on \(\mathcal D\) satisfy
\(\left|\lambda_\beta(\mathbf d)-y_\beta\right|\le2\).
Finally group the grades by \(t_\beta=\lfloor \mathbf d_\beta/P\rfloor\)
to obtain \(G\). Then
\(0\le\lambda_\beta(\mathbf d)-\tau_\beta(t)<1/q_\beta\le1\).
This proves both assertions of \eqref{neargrade11}.
Indeed every coefficient in a fixed grade belongs to the
quotient of the corresponding cell \(E_t\).

Conversely a
coefficient in \(L_1 C(E)\) has projection zero onto any
first grade whose cell on \(\mathcal D\) misses \(E\).
Gradedness for split objects passes to this grouping.

For a fine grade \(\mathbf d\), every value \(F(x+y)\) of a
polynomial in \(G_f(\{\mathbf d\})\) lies in the sum of grades
\(b'\le\mathbf d\) componentwise. By \eqref{boundeddef11},
\(H(x,y)F(x+y)\) lies in grades \(b'\le\mathbf d+C\).
On the corresponding cells,
\[
 X_\beta\ge A'+D-\lambda_\beta(\mathbf d)-(c+2)/P .
\]
The sum of these grade spaces thus lies in the quotient of
the zero-center order condition with threshold the sum of these
lower bounds over \(T\). Apply \(U(\bar z)\) and
\eqref{rawpoint11}, then recover coefficients in \(x\) by
finite evaluations. For nonempty \(T\),
\begin{equation}\label{finepoint11}
 T_{\bar z} G_f(\{\mathbf d\})\le\Lambda Y(z,\mathbf1_T,0;a)
 \quad\text{if }\quad
 a\le\sum_{\beta\in T}(A'+D-3-\lambda_\beta(\mathbf d)).
\end{equation}
In fact \((c+2)/P+c/P\le1\) with the chosen \(P\).
For the empty set the inclusion at \(a\le0\) is automatic.
This proves the fine action estimate. Section~\ref{ah11} relates these
translations to the dual polynomial action and proves
\eqref{movegrade11} and \eqref{lastgrade11}.

\section{Point operators and elementary shears}\label{topic18}
To obtain the action in Section~\ref{linearize11} we express point operators
in terms of elementary transformations. Relations among their products
recover Witt addition.

\subsection{Point operators and the triangular shifts}\label{ah11}
We factor the shift operators of Section~\ref{linearize11} in the
coefficient algebra.

We factor the operators using the Artin--Hasse exponential~\cite{AH}.
We make a single
choice of generators in Lemma \ref{duality} for all the
representations. Throughout this subsection \([u]\) is the Witt
vector with first component \(u\) and all others zero.

\subsubsection{A factorization in a commutative coefficient algebra}\label{sub33part1}
We begin with an identity in the algebra acting on the space of
Section~\ref{linearize11}.

Put
\[
 \mathcal E(T)=\exp\left(\sum_{i\ge0}T^{p^i}/p^i\right)
 =\prod_{p\nmid m,\ m\ge1}(1-T^m)^{-\mu(m)/m}.
\]
Here \(\mu\) is the M\"obius function. For the product formula
see also~\cite[Proposition~27]{AGM}. Taking formal logarithms,
the coefficient of \(T^s\) on the right after taking the logarithm
is \(s^{-1}\sum_{m\mid s,\ p\nmid m}\mu(m)\), proving equality.
For \(a\in\mathbb Z_{(p)}\), choose a nonnegative integer \(a'\)
congruent to \(a\) modulo \(p^{1+v_p(i!)}\) in this ring.

The two falling factorials of length \(i\) are congruent to this
precision. Hence \(\binom ai-\binom{a'}i\in p\mathbb Z_{(p)}\).
This proves integrality at \(p\) of all the coefficients. We
use the same letter for reduction modulo \(p\).

For \(x\) of length \(n\) set
\[
 \Phi_n(x,u)=\prod_{a=0}^{n-1}\mathcal E(x_a u^{p^a}).
\]

\begin{lemma}[Multiplication of truncated Witt series]\label{res:phi11}
For Witt vectors \(x,y\) of length \(n\),
\begin{equation}\label{phi11}
 \Phi_n(x+y,u)=\Phi_n(x,u)\Phi_n(y,u)\pmod {u^{p^n}} .
\end{equation}
\end{lemma}
\begin{proof}
The logarithm up to that cutoff over \(\mathbb Q\) is
\(\sum_{i<n}u^{p^i}p^{-i}\sum_{a\le i}p^a x_a^{p^{i-a}}\).
The inner sum is the additive ghost component. The resulting
identity before reduction has coefficients integral at \(p\)
and so holds over every \(k\)-algebra that is commutative.
\end{proof}

\begin{inputclaim}[Factorization of a graded Witt representation]\label{res:ahrep11}
Let \(T\) be a polynomial representation of the Witt group
\(\W_n\) over \(k\), with the group law holding as a polynomial identity,
and suppose its coefficients of Witt weight \(m\) have degree \(m\)
in a nonnegatively graded algebra with bounded degrees. There are commuting homogeneous \(B_r\)
of degrees \(p^r\) with
\begin{equation}\label{ahrep11}
 B_r^{p^n}=0,\qquad
 T(x)=\prod_{r\ge0}\Phi_n((x_a^{p^r})_{a<n},B_r).
\end{equation}
Here and below only finitely many \(B_r\) are nonzero.
\end{inputclaim}
\begin{proof}
The coefficients commute by comparing the two products
\(T(x)T(y)=T(y)T(x)\).
Write \(T([t])=\sum_{i\ge0}C_i t^i,\ C_0=1\).
The identities \(p^a[t]=V^a[t^{p^a}]\) and
\(x=\sum_{a<n}V^a[x_a]\) give
\[
 C_i^{p^n}=0\quad(i>0),\qquad
 T(V^a[t])=\sum_i C_i^{p^a}t^i.
\]
For the first compare coefficients after raising to \(p^n\).
For the second substitute \(t^{p^a}\) for \(t\) and compare.
More generally let \(C_{i,s}=[t^s]T(V^i[t])\) for
\(0\le i<n,\ s>0\). The coefficient calculation reads
\[
 C_{i,s}^{p^a}=
 \begin{cases}
 C_{i+a,s}&i+a<n,\\
 0&i+a\ge n.
 \end{cases}
\]
Indeed \(p^aV^i[t]=V^{i+a}[t^{p^a}]\), zero beyond
the last digit. Apply \(T\) and compare coefficients of
\(t^{sp^a}\), using commutativity for the Frobenius power.
This applies in the coefficient ring itself, including its
nilpotents. In particular for a digit of index \(i\) the
nilpotence exponent is at most \(p^{n-i}\).

If there is a first positive \(m\) with \(C_m\ne0\), the
lowest positive weight in \(T(x)\) contributes just \(C_m x_0^m\).
The representation identity at this weight gives
\((s+t)^m=s^m+t^m\). Writing \(m=p^r v\), \(p\nmid v\),
the coefficient of \(s^{p^r}t^{m-p^r}\) excludes \(v>1\).
Set \(B_r=C_m\) and divide by the corresponding factor of
\eqref{ahrep11}.

This is again a representation by \eqref{phi11} of Lemma~\ref{res:phi11}
and Frobenius, and the inverse factor is polynomial by nilpotence.
The new least positive degree strictly increases since
\(\mathcal E(T)=1+T+\cdots\). This terminates by boundedness.
If all the remaining \(C_i\) for \(i>0\) vanish, the formulas
on \(V^a[t]\) give the identity representation. This proves
\eqref{ahrep11}.
\end{proof}

\paragraph*{\normalfont\itshape The generators of the dual ring.}
For one vector of length \(n\), apply \eqref{ahrep11} of Proposition~\ref{res:ahrep11}
(Section~\ref{sub33part1}) to \(T(x)=\operatorname{ev}_x\) in the
convolution algebra on polynomials of integral Witt weight \(<p^n\).

Indeed the
addition formula stays within the cutoff in both factors,
and the coefficient functional of each monomial has its
integral Witt weight as degree. Comparing the coefficient of
\(t^{p^r}\) on \([t]\) gives
\[
 D_{0,r}=B_r+[t^{p^r}]\prod_{i<r}\mathcal E(B_i t^{p^i})
 \qquad(0\le r<n).
\]
Thus we may replace the assignment in Lemma \ref{duality} by
\(Z_{lh}\mapsto B_{n_l-1-h}\) in each vector. This is a
triangular change with diagonal one and homogeneous inverse
obtained by the displayed recursion. For example, at depth two
write \(c_p=[T^p]\mathcal E(T)\) in \(k\). Then
\[
 Z_{l1}\longmapsto B_0=D_{0,0},\qquad
 Z_{l0}\longmapsto B_1=D_{0,1}-c_p D_{0,0}^{*p}.
\]
Here \(D_{0,0}^{*p}=D_{1,0}\) has normalized weight one,
the same as \(D_{0,1}\). More generally the coefficient of
\(t^{p^r}\) in the correction is a sum over
\(\sum_{i<r} m_i p^i=p^r\) of scalar multiples of the
convolution products \(\prod_{i<r} B_i^{*m_i}\). Its weight
in vector \(l\) is \(p^{r+1-n_l}\) and its weight in each
other vector is zero. Both changes therefore preserve each
vector multidegree separately.

In particular the automorphism preserves the ideal of terms
of weight at least \(H\), the span cut out by
\(\deg_T^\vee\le x\), and the span cut out by
\(\deg_\omega^\vee\ge x\). It carries the representative
of evaluation to the representative in the other coordinates,
so it transports the translated order annihilator as well.

We use the \(B\)-coordinates throughout the coefficient
construction of Section \ref{ressec} and in Lemma \ref{pointid}.
For an arbitrary point \(v=(v_{la})\) we obtain explicitly
\[
 E_v=\left[
  \prod_l\prod_{h=0}^{n_l-1}\prod_{a=0}^{h}
   \mathcal E\left(v_{la}^{\,p^{n_l-1-h}} Z_{lh}^{\,p^a}\right)
 \right]_{\deg^\vee<p}.
\]
Indeed take \(r=n_l-1-h\) in \eqref{ahrep11}.
A power \(Z_{lh}^{p^a}\) has weight \(p^{a-h}\),
so \(a>h\) contributes only the constant term.
For each fixed \(l,h\) the missing factors may therefore be
restored before using \eqref{phi11}, whose error is divisible
by \(Z_{lh}^{p^{n_l}}\) of weight \(p^{n_l-h}\ge p\).
The map \(v_l\mapsto(v_{la}^{p^r})_a\) respects addition,
as Witt addition is defined over the prime field.
Multiplication across the vectors now gives
\[
 E_{v+w}\equiv E_vE_w,\qquad E_0=1,\qquad
 E_{-v}E_v\equiv1\pmod{\deg^\vee\ge H}
 \qquad(0<H\le p).
\]
Here the congruences are modulo the ideal spanned by the
indicated monomials. All weights are positive on generators,
so no term omitted in one product can contribute below the
cutoff in a subsequent product. The representatives at
\(H=N_*\) and \(H=(1+e)N_0\) are thus reductions of
one polynomial at \(H=p\).

At the integer point
\(z=(z_l)_l\), evaluation is the convolution product of the
\(z_l\)-th powers of evaluation at \([1]\) in the individual
vectors. We can therefore take
\begin{equation}\label{ez11}
 E_z=\left[\prod_{l,j}\mathcal E(Z_{lj})^{z_l}\right]_{\deg^\vee<p}.
\end{equation}
Negative powers use the inverse of a series with constant
coefficient one. This also explains compatibility for distinct
integer representatives of the same truncated Witt point,
since \(Z_{lj}^{p^{n_l}}\) has weight at least \(p\).

\paragraph*{\normalfont\itshape Combining the factors on the refined grading.}
Restrict \(T\) of Section \ref{linearize11} to each block
\(\beta=(l,j)\) in turn.

The algebra of operators shifting
\(\mathbf d\) by nonnegative multi-indices has bounded degrees
on the finite grading. In \eqref{ahrep11} the operators
\(B_{\beta,r}\) shift by \(p^r\mathbf e_\beta\). They all
commute, also across blocks by coefficient comparison. On the
support of \(G_f\),
\[
 \lambda_\beta\le\sigma^2+D+2,\qquad
 b(\sigma^2+D+2)<\sigma^3\le p
\]
by \(D\le\sigma,\ \sigma\ge\Delta\) and \eqref{boxmass}.
Thus each nonnegative shift of weight
\(\sum_\beta\Delta d_\beta/(Pq_\beta)\ge p\) vanishes.
In particular \(B_{(l,j),r}=0\) for \(r>f+j\).

For a fixed \(l\) put \(n=n_l\) and
\(A_{j,k}=B_{(l,j),f+j-k}\) for \(0\le k\le j<n\).
The normalized shift of this element is \(p^{-k}\).
In the length \(n\) Witt ring over the commutative algebra
generated by these operators form
\[
 W=\sum_{0\le k\le j<n} V^{n-1-k}[A_{j,k}],
 \qquad \rho(Z_{lk})=W_{n-1-k}.
\]
The component at digit \(n-1-k\) equals
\(\sum_{j\ge k}A_{j,k}\) plus a polynomial in \(A_{j,i}\)
with \(j\ge i>k\), by triangularity of addition. All its
terms have normalized shift \(p^{-k}\) by homogeneity with
integral weights \(p^{n-1-i}\) divided by \(p^{n-1}\).
Each individual shift is divisible by \(P\), so survives
grouping the grades as the same shift divided by \(P\).

Consequently \(\nu_{(l,k)}=B_{(l,k),f}\) shifts by one in
coordinate \((l,k)\), and all remaining terms are supported on
strictly higher levels of \(l\). This proves exactly the
triangular conditions of Section \ref{ressec}.

Apply \eqref{phi11} to \(W\). The coefficient at \(u^m\)
on either side shifts by normalized weight \(m/p^{n-1}\),
hence vanishes for \(m\ge p^n\). We may set \(u=1\) to obtain
\[
 \prod_{k<n}\mathcal E(\rho(Z_{lk}))
 =\prod_{k\le j<n}\mathcal E(A_{j,k}).
\]
In particular truncating \eqref{ez11} changes nothing after
applying \(\rho\). For \(z_\beta=z_l\), evaluating
\eqref{ahrep11} at the integer multiples of \([1]\) yields
\[
 \rho(E_z)=T_{\bar z}J_z,\qquad
 J_z=\prod_{\beta}\prod_{r<f}\mathcal E(B_{\beta,r})^{-z_\beta}.
\]
Each term of \(J_z\) increases the fine index at \(\beta\) by
at most
\[
 (p^{j+1}-1)\sum_{r<f}p^r
 =(p^{j+1}-1)(P-1)/(p-1)\le2Pq_\beta ,
\]
since \(B_{\beta,r}^{p^{j+1}}=0\).
Starting in grade \(t\), we therefore have
\(\lambda_\beta<\tau_\beta(t)+3\) after this correction.
Equation \eqref{finepoint11} proves \eqref{movegrade11}.

Finally use the integer \(p^j\) on the single block \(\beta\)
and zero elsewhere. For \(r>f\), \(B_{\beta,r}^{p^j}=0\)
by the normalized shift bound. The surviving factor at \(r=f\)
is \(\mathcal E(B_{\beta,f}^{p^j})\) since the series has
coefficients in the prime field. The inverse correction for
\(r<f\) has the same bound as before.

Taking
\(f(g)=\sum_{i<p}([T^i]\mathcal E(T))g^i\), valid since
\(g^p=0\), proves \eqref{lastgrade11}. This completes the
operator comparison. Section~\ref{sub258part2} verifies the
approximate action and the residue identities on the same system.

\subsection{The approximate action as a product of reflections}\label{reflection11}
We express the operators of Section~\ref{ah11} through reflections. This
reduces the action to relations among elementary shears.

We work backwards. Throughout the
construction put \(P=p^f\). For flags write \(x\simeq y\) if
for a fixed \(c\ge0\) and all sufficiently large \(f\),
\[
 x(a)\le y(a-c/P),\qquad y(a)\le x(a-c/P)\quad(a\in\mathbb R).
\]
The bound is uniform in the scalar parameters in each assertion.
It is preserved by simultaneous lattice automorphisms. Constants
add under transitivity and under \(\boxplus\), the latter by
the formula for the steps as joins of intersections and passage
to left limits. An endomorphism has loss \(c/P\) on \(x\) if
it takes each \(x(a)\) into \(x(a-c/P)\). Sums of operators
take the maximum loss and products add losses.

\paragraph*{\normalfont\itshape Spectral operators.}
We describe the factors of Section~\ref{ah11} by their action on the weight
spaces.

We use the operator calculus of the residue model. The rank
of a map is the dimension of its image, and the distance of
two maps is the rank of their difference. Multiplication on
either side contracts this distance. We require completeness
for this distance.

For an opposite pair \(N=(x,x^-)\) and a
Borel function \(h:\mathbb R\to k\), let \(h(N)\) act by
the indicated scalars on the corresponding spectral pieces.
Explicitly approximate \(h\) by retaining finitely many values
and setting all others to zero. This converges in rank since
\(k\) is countable.

The construction of the pieces is the
one-coordinate case of Section \ref{gausssplit11}, using
half-open intervals and the actual masses at endpoints.
The scalar sum and product laws pass to the limit. A subobject
split by all cuts is stable under every \(h(N)\), since an
error of rank \(\delta\) increases relative dimension by at most
\(\delta\). The same argument gives commutation with every
operator commuting with the cuts.

Fix a block, \(n=j+1,\ R=\mathbb Z/p^n\mathbb Z\), and put
\[
 H_i=\bigoplus_{a\ne i}Re_a,\qquad
 N_z=(Z(R(e_0+ze_1)),Z(H_0)),\quad x_z=N_z^{+}.
\]
The superscript \(+\) denotes the first flag. Both summands in
the defining decomposition of the module are complementary, so
these are opposite pairs. Write
\[
 D_z(t)=(u\mapsto t^{\lfloor Pu\rfloor})(N_z)
 \quad(t\in k^\times),\qquad
 B_w=D_{w/2}(-1)D_0(-1).
\]
Here \(p>2\) by the scale assumptions. Define
\begin{align}
 A_w(t)&=D_0(t)^{-1}B_wD_0(t)\quad(t\ne0),\qquad A_w(0)=1,
 \label{reflect11}\\
 U_\beta(\xi)&=\prod_{a=0}^{n-1}A_{p^a}(\xi_a^{p^{n-1-a}}),
 \label{blockU11}
\end{align}
in increasing order from left to right.

For the band projections \(e_i\) of \(N_0\) with
\(\lfloor Pu\rfloor=i\), the sum of bands \(i<r\) is the
step \(Z(H_0)(>-r/P)\), identical for every \(N_z\).
Thus \(D_z(-1)\) preserves this lower filtration and acts by
\((-1)^i\) on successive quotients. Both \(B_w\) and its
inverse are triangular with identity diagonal. Consequently
\[
 e_i A_w(t)^{\pm1} e_l=
 \begin{cases}
 0& l<i,\\
 e_i& l=i,\\
 t^{l-i} e_i B_w^{\pm1}e_l&l>i .
 \end{cases}
\]
This includes zero. Between fixed endpoint bands a product
has only finitely many intermediate indices by monotonicity.
Equivalently one can compute in the quotient of the lower
filtration between the two endpoints. Thus the block from
\(l\) to \(i\) in \(U_\beta^{\pm1}\) is polynomial of Witt
weight \(p^{n-1}(l-i)\). Each drop \(d_a\) contributes
the power \(\xi_a^{p^{n-1-a}d_a}\) of weight \(p^{n-1}d_a\).

\paragraph*{\normalfont\itshape Assembly.}
We multiply the elementary operators and identify the action required in
Section~\ref{linearize11}.

Sections~\ref{ideal11}--\ref{transfer11} treat the two one-block estimates
\begin{equation}\label{blockdef11}
 U_\beta(\xi+\eta)x_0\simeq U_\beta(\xi)U_\beta(\eta)x_0,
 \qquad U_\beta(\bar z)x_0\simeq x_z .
\end{equation}
They may be proved inside the individual block before embedding
in the common model. We use here the embeddings
preserving scalars, products, subspaces, dimensions and finite
lattice operations. They preserve the indicated countable
limits by rank or dimension continuity, so in particular they
transport the spectral operators and both inclusions of each
estimate.

All the \(N_z\) cuts in different blocks commute, by
\eqref{opp11} and the zero cross pairings. Within the block
\(Z(Re_1)\) splits at all the \(N_z\) cuts, since \(Re_1\)
lies in \(H_0\). The plane \(Re_0+Re_1\) and its coordinate
complement both decompose along \(R(e_0+ze_1)\) and \(H_0\).

Their flags split at all the same cuts, by the two intersection
formulas for finite modules and the quotient formulas for
modules containing a tail. The plane flag has weight \(S_\beta\)
and the complementary flag is its opposite. Hence the operators
preserve all the \(Y_\beta\) steps and commute with all the
\(S\)-cell projections, first on rectangles and then by continuity.

Take \(U(x)=\prod_\beta U_\beta(x_\beta)\). The factors commute
across blocks. In a joint band matrix entry we can therefore
put each pair of endpoint projections next to its own factor.
This proves the multidegree assertion of Section \ref{linearize11}.
The defect product regroups in the same way.

On the flag
\(X_\beta\) every other factor and its inverse preserve all
steps. The first assertion of \eqref{blockdef11}, after applying
the inverse of the product on the right, gives \eqref{defectact11}.
For the point assertion the order flag is the sum of the
\(x_{z_\beta}\) for \(\beta\in T\), by additivity on the
sheared tuple.

Each block operator fixes all the other summands.
Replacing one summand at a time therefore gives \eqref{rawpoint11}
with constant \(b\lceil\max_\beta c_\beta\rceil\), taking
\(c_\beta\ge0\) valid for both estimates. The finite maximum
of the starting exponents works simultaneously. This reduces
the entire approximate action to \eqref{blockdef11}.

\subsection{Witt addition from an ideal of relations}\label{ideal11}
We work in the integral monoid algebra to obtain the Witt addition law
required in Section~\ref{reflection11}.

We prove the algebraic reduction.
The scalar parameters can vary over an arbitrary index set
\(\mathcal I\). Work with the perfect ring \(A=k^{\mathcal I}\).
A finite calculation in this ring will give a single constant
in \(\simeq\), even for infinitely many specializations.

\paragraph*{\normalfont\itshape The integral monoid algebra.}
We represent the operations of Section~\ref{reflection11} in an integral
algebra before reduction.

Write \(B=\mathbb Z[A]\) for the monoid algebra for
multiplication, with basis \(\langle t\rangle,\ t\in A\).
In particular \(\langle0\rangle\) is a basis element.
Let \(I\) be the ideal generated by
\[
 d(s,t)=\langle s\rangle+\langle t\rangle-\langle s+t\rangle.
\]
Then \(B/I=A\). Indeed \(t\mapsto\langle t\rangle\bmod I\)
is a ring map inverse to evaluation, including at zero by
\(d(0,0)=\langle0\rangle\). For the map
\(\theta:B\to\W(A)\) taking \(\langle t\rangle\) to \([t]\)
we have
\begin{equation}\label{idealpower11}
 \theta^{-1}(p^r\W(A))=I^r .
\end{equation}
Here \(\W(A)\) denotes the infinite \(p\)-typical Witt ring.
Multiplication by \(p\) shifts digits one step and takes their
\(p\)-th powers. In fact \(p=V(1)\) in characteristic \(p\)
and \(V(1)x=V(Fx)\). Iteration gives
\[
 (p^r x)_i=
 \begin{cases}
  0 & i<r,\\
  x_{i-r}^{p^r} & i\ge r .
 \end{cases}
\]
Frobenius on the product \(A\) is bijective coordinatewise.
Thus \(p^r x=0\ \Longrightarrow\ x=0\), even though \(A\) can have
zero divisors. Conversely, for \(y_0=\cdots=y_{r-1}=0\) take
\(x_i=F^{-r}(y_{i+r})\) in \(A\) to obtain \(p^r x=y\).
The case \(r=1\) follows from evaluation in the first digit.
In particular \(p\in I\) and \(\theta(I^r)\subset p^r\W(A)\).
In \(B/(I^2+pB)\), take \(s=a^p,\ t=b^p\) in \(A\). Then
\[
 d(s,t)=\langle a\rangle^p+\langle b\rangle^p
       -\langle a+b\rangle^p=d(a,b)^p=0
\]
since \(p\ge2\). This gives \(I\subset I^2+pB\). Now
\[
 I\subset I^m+pB
 \ \Longrightarrow\ I\subset I^2+pB
 \subset (I^m+pB)I+pB\subset I^{m+1}+pB .
\]
Start with \(m=1\).
If \(\theta(b)\in p^r\W(A)\), write \(b=b_0+pb_1\)
with \(b_0\in I^r\), possible since \(b\in I\).
Write \(\theta(b)=p^r w,\ \theta(b_0)=p^r w_0\). Then
\[
 p\big(\theta(b_1)-p^{r-1}(w-w_0)\big)=0,\qquad
 \theta(b_1)=p^{r-1}(w-w_0).
\]
Induction gives \(b_1\in I^{r-1}\), so \(pb_1\in I^r\) as
desired. Cancellation here takes place in the infinite Witt
ring before truncation.

As an additive group \(I^n\) is generated by products of
\(n\) defects \(d(s,t)\) with \(s+t\) everywhere nonzero.
Indeed \(\langle u\rangle d(s,t)=d(us,ut)\), and
\[
 d(s,t)=d(t,v)+d(s,t+v)-d(s+t,v).
\]
Choose each \(v(i)\) outside \(\{-t(i),-s(i)-t(i)\}\).
This gives the assertion for \(I\) and expansion gives all powers.

Choose \(h_0\in\mathbb Z\) with \(2h_0\equiv1\bmod p^n\).
For \(\xi\in\W_n(A)\) put
\[
 t_a=\xi_a^{p^{n-1-a}},\qquad
 b(\xi)=\sum_{a<n}p^a h_0(\langle t_a\rangle-\langle-t_a\rangle).
\]
For odd \(p\), \([-t]=-[t]\), as follows from the ghost
identities over a torsion-free polynomial ring. Modulo \(p^n\)
the image of \(b(\xi)\) is
\[
 \sum_{a<n}p^a[t_a]=\sum_{a<n}V^a[\xi_a^{p^{n-1}}]
 =F^{n-1}\xi
\]
where \(F\) is componentwise Frobenius. Since \(F\) is additive
and fixes integers, \eqref{idealpower11} gives
\begin{equation}\label{idealadd11}
 b(\xi+\eta)-b(\xi)-b(\eta)\in I^n,\qquad
 b(\bar z)-z\langle1\rangle\in I^n\quad(z\in\mathbb Z).
\end{equation}

\paragraph*{\normalfont\itshape Shears and words.}
We translate products of the operators in Section~\ref{reflection11} into
words in the shear generators.

Use the equivariant action.
A finite change of basis acts on flags by a dimension-preserving
automorphism taking \(Z(N)\) to the flag of the transformed
module. We use also the induced conjugation on operators,
preserving scalars and taking the operator of a spectral function
to that of the transformed opposite pair. Put
\[
 T_a(t)=(u\mapsto t^{\lfloor Pu\rfloor})(Z(Re_a),Z(H_a)),
 \quad
 S_a(v)e_a=e_a+v,\qquad S_a(v)|_{H_a}=1\qquad(v\in H_a).
\]
We use the same symbol for a change of basis and its action.
Define the following automorphisms of the subobject lattice,
where the parameter \(t\) is evaluated pointwise:
\[
 L_a(v,t)=T_a(t)^{-1}S_a(v)T_a(t)\quad(t\ne0),
 \qquad L_a(v,0)=1.
\]
At fixed \(t\) these multiply by addition in \(v\).
They fix \(Z(N)\) for \(N\le H_a\), since such flags split
at the \(a\)-cuts by \eqref{opp11} and the shear fixes \(N\).
For \(w=2c\in R\) there is the exact identity
\begin{equation}\label{twoshear11}
 A_w(t)=L_0(ce_1,t)L_0(-ce_1,-t)
\end{equation}
on subobjects. At zero this follows by definition. Otherwise
write \(T=T_0,\ S=S_0(ce_1)\). The product equals
\[
 T(t)^{-1}S T(-1)S^{-1}T(-1)T(t).
\]
Conjugation by \(S\) takes \(T(-1)\) to \(D_c(-1)\),
as \(S\) fixes \(H_0\). This proves \eqref{twoshear11}.

For a finite ordered list of pairs \((v,t)\) with \(v\in H_0\),
\(t\in A\), apply the product of the \(L_0(v,t)\) to \(x_0\).
Associate to the list the formal vector
\[
 u=\sum_{(v,t)}\langle t\rangle v
 \in \bigoplus_{a\ne0}(B/p^n B)e_a .
\]
We first use the following two assertions about these words,
to be established below.
\begin{enumerate}
\item Permuting the list changes the flag only up to \(\simeq\).
Thus the flag is well defined up to \(\simeq\) by \(u\), and
will be denoted by \(F(u)\). Indeed one can collect equal
symbols by exact addition in \(H_0\). Left multiplication by
a word of vector \(v'\) takes \(F(u)\) to \(F(v'+u)\) up
to \(\simeq\). In particular \(F(0)=x_0\) and
\(F(\langle1\rangle v)=Z(R(e_0+v))\).
\item For \(a,b\ne0,\ a\ne b\), and \(u_a\) the coefficient
of \(e_a\), one has
\begin{equation}\label{shearword11}
 L_a(e_b,t)^{\pm1} F(u)\simeq F(u\pm\langle t\rangle u_a e_b).
\end{equation}
\end{enumerate}

\paragraph*{\normalfont\itshape The successive powers of the ideal.}
We compare the relations of Section~\ref{reflection11} modulo successive
powers of the defining ideal.

For distinct indices \(a,b\) and \(0\le i<n\), put
\[
 N_i(a,b;r)=Rp^i(e_a+r e_b)+Rp^{i+1}e_b,\qquad
 D_{ab}(s,t)=L_a(e_b,t)^{-1}L_a(e_b,s+t)L_a(e_b,s)^{-1}.
\]
The third assertion needed is the following estimate, uniform
when \(s+t\) is everywhere nonzero:
\begin{equation}\label{ranktwo11}
 D_{ab}(s,t) Z(N_i(a,b;0))\simeq Z(N_i(a,b;0)).
\end{equation}
We show how these three assertions and cancellation of auxiliary
summands imply \eqref{blockdef11}.

Set \(a_i=i+2\) for \(0\le i<n\), \(a_n=1\), and
\(N=\bigoplus_{i<n}Rp^i e_{a_i}\).
For \(N'\le H_0\) finite, consider the set of \(u\) satisfying
\[
 F(u)\boxplus Z(N')\simeq x_0\boxplus Z(N').
\]
It is an additive subgroup. In fact translating such an
equivalence by a word for \(v\) fixes \(Z(N')\) and gives
the corresponding equivalence between \(u+v\) and \(v\).
Taking \(v=-u\) gives negatives, and transitivity gives sums.
For \(N'=N\) this subgroup contains \(\langle1\rangle e_2\)
because \(e_2\in N\) and
\[
 R(e_0+e_2)+N=Re_0+N,\qquad R(e_0+e_2)\cap N=Re_0\cap N=0.
\]
Apply \eqref{modZ11}. If the subgroup contains \(\chi e_{a_i}\),
apply \(D_{a_i a_{i+1}}(s,t)\) to its defining equivalence.
The automorphism fixes \(x_0\) and preserves \(Z(N)\) up to
\(\simeq\), since the two relevant summands together are
\(N_i(a_i,a_{i+1};0)\) and all remaining summands lie in
\(H_{a_i}\). This includes \(i=n-1\), when \(p^n e_1=0\).
By \eqref{shearword11} the resulting vector is
\[
 \chi e_{a_i}-\chi d(s,t)e_{a_{i+1}}.
\]
Subtracting gives \(\chi d(s,t)e_{a_{i+1}}\) in the subgroup.
Induction and additive generation give
\begin{equation}\label{auxideal11}
 F(\chi e_1)\boxplus Z(N)\simeq x_0\boxplus Z(N)
 \qquad(\chi\in I^n).
\end{equation}

\paragraph*{\normalfont\itshape Removing auxiliary summands.}
We restrict the identity to the original summands of
Section~\ref{reflection11}.

Here is the additional extension property. For \(J=Rp^i e_l\)
there is a dimension-preserving embedding as above into a model
in which \(Z(J)\) has an opposite whose pair splits all flags
of finite modules in \(H_l\), all flags of modules containing
a tail and \(e_l\), and all \(Z(Rp^{i'}e_l)\) for \(i'\ge i\).

The property is available in any finite change of basis.
For a flag \(x\) split by this pair, addition of \(Z(J)\) can
be undone by adding the opposite. Indeed for each finite
partition of the pair into bands, \(x\) is the direct sum of
its restrictions.

Replacing the weights on the bands by
opposite constants, the two operations shift the restricted
weights by opposite amounts. Truncate the tails and let the
mesh go to zero, using continuity in second moment.
Consequently one can cancel the same \(Z(J)\) from both sides
of a two-sided loss estimate on split flags, without changing
the loss.

The inclusions descend since the embedding reflects
order, as seen by testing relative dimension zero.

For \(l=a_i\) every step of \(F(\chi e_1)\) splits in this
extension. To see this directly discard zero parameters at a
fixed specialization. Put \(v_r=\sum_{s\le r}v^{(s)}\) for
the successive partial sums of the word, \(v_0=0\), and let
\(D_v(t)\) now denote the spectral operator for
\((Z(R(e_0+v)),Z(H_0))\). Moving all ordinary shears to
the right by conjugation gives
\begin{equation}\label{partial11}
 F(u)=
 \left(\prod_{r=1}^{m}D_{v_{r-1}}(t_r)^{-1}D_{v_r}(t_r)\right)
 Z(R(e_0+v_m))
\end{equation}
for the indicated representative. In the present word all
\(v_r\in Re_1\). Each line lies in \(H_l\) and \(e_l\in H_0\),
so all displayed operators commute with the splitting
projections and the last flag splits. The same is true for
\(x_0\) and the flag of the remaining auxiliary summands.

By \eqref{modZ11} the latter flag plus \(Z(J)\) gives
\(Z(N)\). In forming the triple sum here one must justify
regrouping. The \(J\)-pair splits both other flags, so passage
to the finite bands above reduces regrouping to adding a
constant on each band. This suffices without any general
associativity assertion for three flags.

Cancel and repeat for
the remaining indices. Equation \eqref{auxideal11} now gives
\(F(\chi e_1)\simeq x_0\). Translating both sides yields
\[
 F(\chi e_1)\simeq F(\chi' e_1)\qquad(\chi-\chi'\in I^n).
\]

Finally \eqref{twoshear11} identifies \eqref{blockU11} with
a word of vector \(b(\xi)e_1\). The first inclusion of
\eqref{idealadd11} gives the first estimate of \eqref{blockdef11}
by taking \(\mathcal I=\W_n(k)^2\) and the two universal
coordinates. For the second take the finitely many integer
representatives modulo \(p^n\), since both the Witt argument
and the line depend only on that residue. This proves the
claimed uniformity. The remaining assertions are permutation
of words, \eqref{shearword11}, and \eqref{ranktwo11}.

\subsection{Permutation and transport of shear words}\label{words11}
We transport the shear relations of Section~\ref{ideal11} from independent
directions to arbitrary directions.

We prove the first two word assertions of Section \ref{ideal11}
by the spectral argument. The one-line estimate used in the argument
will be reduced to a two-coordinate calculation in Section~\ref{transfer11}.

\paragraph*{\normalfont\itshape Periodic functions of weights.}
For each coordinate write \(X_a\) for the variable of \((Z(Re_a),Z(H_a))\)
in the joint spectral decomposition. Here subscripts refer to coordinates
within one block. All finite collections of these pairs commute by
\eqref{opp11} (Section~\ref{sub31part1}).

For an integral linear form \(W=\sum k_a X_a\) with finite
support let \(T_W(t)\) act by \(t^{\lfloor PW\rfloor}\).
Say that a flag \(y\) satisfies the periodic estimate for \(W\)
if there is a \(c\ge0\) independent of \(f\) such that
\begin{equation}\label{per11}
 h(W)y(u)\le y(u-c/P)
\end{equation}
for every \(u\), all sufficiently large \(f\), and every
Borel \(k\)-valued \(1/P\)-periodic \(h\). Families of flags
can depend on \(f\), with the same uniformity convention as
for \(\simeq\). A split flag satisfies this with \(c=0\).
Replacing \(y\) by an equivalent flag increases \(c\) by at
most twice the comparison constant. Applying an automorphism
commuting with the spectral operators preserves the estimate.

If \eqref{per11} holds for \(W,W'\) it holds for their negatives
and sum. More generally any Borel function of
\((\{PW\},\{PW'\})\) has loss at most \((c+c')/P\). Indeed
on rectangle indicators this is the product rule. Finite linear
combinations have the same bound and converge in rank to the
desired map by approximation in measure for the joint law,
using countability of \(k\). The loss inclusion is closed under
this convergence. In particular for \(t\ne0\),
\begin{equation}\label{carry11}
 T_{W+W'}(t)y\simeq T_W(t)T_{W'}(t)y .
\end{equation}
The ratio and its inverse depend only on the carry
\(\lfloor\{PW\}+\{PW'\}\rfloor\).
The following change of exponent is used only for flags
independent of \(f\). Fix \(m\ge0\) and suppose that
\eqref{per11} holds on such a flag \(y\) for \(p^mW\), with
constant \(c\) starting at exponent \(f_0\). For \(f\ge f_0+m\)
and \(h\) of period \(p^{-f}\), put \(h_m(u)=h(u/p^m)\).
Then \(h_m\) has period \(p^{-(f-m)}\). At exponent \(f-m\)
the hypothesis gives
\[
 h(W)y(u)=h_m(p^mW)y(u)
 \le y(u-cp^{-(f-m)})=y(u-p^mc/P).
\]
Thus \eqref{per11} holds for \(W\) with constant \(p^mc\).
For a family depending on \(f\), the premise at \(f-m\)
would control the member at \(f-m\) only.

A change of basis preserving each weight submodule
\(\bigoplus_{k_a=l}Re_a\) commutes with the spectral calculus
of \(W\). Indeed for each nonzero \(l\) the sum of the
corresponding \(X_a\) has opposite pair given by this submodule
and its coordinate complement, by \eqref{modZ11}.
Both are preserved. Thus all their joint spectral operators
are preserved. The same reasoning applies to a change carrying
one system of weight submodules to another.

\paragraph*{\normalfont\itshape Independent directions.}
We prove the transport rule of Section~\ref{ideal11} first for linearly
independent directions.

The one-line estimate needed is
\begin{equation}\label{lineper11}
 v_a=1\quad\Longrightarrow\quad
 Z(Rv)\ \text{satisfies \eqref{per11} for }X_a .
\end{equation}

\begin{lemma}[Products at distinct indices]\label{res:indepword11}
Assume \eqref{lineper11}. For pairwise distinct \(a_r\ne0\),
discard terms at which \(t_r=0\) and use the remaining indices
in the identity
\begin{equation}\label{indepword11}
 \left(\prod_r L_0(e_{a_r},t_r)\right)x_0
 \simeq
 \left(\prod_r T_{a_r}(t_r)\right)
 Z\left(R\left(e_0+\sum_r e_{a_r}\right)\right).
\end{equation}
\end{lemma}
\begin{proof}
To prove it inductively let \(a\) be a new index on the left,
\(S=S_0(e_a)\), and write \(y\) for the old right hand side.
The old torus factors commute with \(S\) and with the \(0,a\)
spectral operators. The flag \(y\) splits at \(a\), and
\(Sy\) is obtained by adding \(e_a\) inside the line.
Both \(y,Sy\) satisfy \eqref{per11} at \(0,a\) by splitting
or \eqref{lineper11}. Therefore
\[
 T_0(t)^{-1}S T_0(t)y
 \simeq T_0(t)^{-1}S T_{X_0+X_a}(t)y
 = T_0(t)^{-1}T_{X_0+X_a}(t)Sy
 \simeq T_a(t)Sy .
\]
This proves \eqref{indepword11}. There are only finitely many
subsets of retained terms. The right side is independent of
the ordering and satisfies \eqref{per11} for \(X_0\).
So both assertions hold for the left side, permutation being
understood up to \(\simeq\).
\end{proof}

\paragraph*{\normalfont\itshape Passage to arbitrary directions.}
We reduce the remaining directions to Lemma~\ref{res:indepword11} in
Section~\ref{words11}.

For the given list \(v^{(r)}\in H_0\), choose distinct fresh
indices \(a_r\) outside all their supports and different from
zero. Let \(\pi e_{a_r}=v^{(r)}\), fixing every other basis
vector. This is idempotent with kernel \(K\) freely generated
by \(e_{a_r}-v^{(r)}\), complementary to \(J=\operatorname{im}\pi\).
Use the opposite pair \(m=(Z(K),Z(J))\), and let \(e_i'\)
be its projections on bands of mesh \(\delta=2^{-q}\) indexed
by \(i\in\mathbb Z\). Put \(M_i=Z(K)(i\delta)\) and
\[
 \operatorname{gr}_q U=\bigvee_i e_i'(U\wedge M_i),\qquad
 \operatorname{gr}_q A=\sum_i e_i'Ae_i'
\]
for subobjects \(U\) and maps \(A\) preserving all \(M_i\).
The latter sum converges in rank by truncating the tails.
The subobject operation is monotone and preserves dimension
by telescoping \(d_0(U\wedge M_i)-d_0(U\wedge M_{i+1})\).
The map operation is multiplicative by the induced maps on
the quotients \(M_i/M_{i+1}\). It contracts rank since
\(\operatorname{im}\operatorname{gr}_q A\le
\operatorname{gr}_q(\operatorname{im} A)\).
More generally \(AU\le V\) gives
\((\operatorname{gr}_q A)(\operatorname{gr}_q U)
 \le\operatorname{gr}_q V\), with equality for \(V=AU\)
if \(A,A^{-1}\) preserve the filtration.

For \(v\in H_0\) let \(x=Z(R(e_0+v))\),
\(x'=Z(R(e_0+\pi v))\). We claim
\begin{equation}\label{grconv11}
 \operatorname{gr}_q x(u)\longrightarrow x'(u).
\end{equation}
The second line is contained in \(J\) so \(x'\) splits at
\(m\) by \eqref{opp11}. Both lines are disjoint from \(K\)
and have the same sum with \(K\), hence
\(x\boxplus Z(K)=x'\boxplus Z(K)\).
Now \(x(u)\wedge M_i\) is contained in the step of this
sum at \(u+i\delta\).

Project onto band \(i\) using the
right hand description. The \(Z(K)\)-weight there is below
\((i+1)\delta\), so the projection lies in \(x'(u-\delta)\).
The same holds for their join. Both lines have the same law
by equivariance, hence the distance in \eqref{grconv11} is
at most \(2(d_0(x'(u-\delta))-d_0(x'(u)))\), tending to zero.

The common opposite \(Z(H_0)\) splits at \(m\), since
\(K\subset H_0\) and \(K+J\) is the full module. Its steps
are unchanged by \(\operatorname{gr}_q\).

For every spectral function of \((x,Z(H_0))\) the corresponding
map preserves \(M_i\), by \(K\subset H_0\) and \eqref{opp11}.
Moreover
\begin{equation}\label{grmap11}
 \operatorname{gr}_q h(x,Z(H_0))\longrightarrow h(x',Z(H_0))
 \quad\text{in rank}.
\end{equation}
For an upper cut the graded projection has image and kernel
the graded image and kernel, by the inclusion for maps and the
sum of their dimensions. Convergence of both subobjects implies
rank convergence of the projection, since the two maps agree
on the intersections of the images and of the kernels.

For the strict complementary step use splitting, or approximate
it by increasing closed steps. This proves the assertion on
intervals. Finite simple functions of intervals approximate
every Borel function in rank for the common law, giving
\eqref{grmap11} by contraction.

Apply this operation to \eqref{partial11} with independent
directions \(e_{a_r}\). First fix \(f\) and the specialization
of all scalars. Equations \eqref{grconv11} and \eqref{grmap11}
give precisely the steps for the list \(v^{(r)}\) in the
limit. Indeed multiplication of finitely many maps is
continuous in rank and the distance between the images of the
same subobject under invertible maps is at most twice the rank
of their difference.

Thus the two inclusions for permutation
pass to the limit by monotonicity and closedness of order.
The periodic estimate at \(0\) passes in the same way using
\eqref{grmap11} at \(v=0\). The constants do not change in
this limit. This proves permutation and \eqref{per11} at
\(X_0\) for every word.

\paragraph*{\normalfont\itshape Transport in a nonzero coordinate.}
We use a nonzero component to normalize the relation from
Section~\ref{ideal11}.

Write \(u=\chi e_a+y\) with \(y_a=0\), \(a\ne0\).
Choose a word \(Q\) for \(\chi e_a\) and a word for \(y\)
using only directions with zero \(a\)-component. Write \(Y=F(y)\).
Then \(Y\) splits at \(a\), since its factors commute with
the \(a\)-cuts and \(x_0\) splits there.

Also \(Q\) commutes
with the spectral calculus of \(X_0+X_a\). The estimate at
\(X_0\) for \(Y\) therefore gives the estimate at \(X_0+X_a\)
for \(QY\), and subtracting the estimate at \(X_0\) for \(QY\)
gives it at \(X_a\). Applying \eqref{carry11} twice gives
\[
 T_a(r)QY\simeq T_0(r)^{-1}T_{X_0+X_a}(r)QY
 \simeq T_0(r)^{-1}Q T_0(r)Y
 \simeq F(\langle r\rangle\chi e_a+y)
\]
for an everywhere nonzero \(r\). In the last step conjugation
multiplies every parameter in \(Q\) by \(r\). Ordinary
\(S_a(e_b)\), \(a,b\ne0\), \(a\ne b\), fixes the \(0\)-pair
and transforms every direction \(v\) into \(v+v_a e_b\).
Conjugating this operation by \(T_a(t)\) proves
\eqref{shearword11} for nonzero \(t\), with the inverse shear
giving the minus sign.

On the set \(t=0\), the added terms
can be written with zero parameters, so have no effect.
Restriction to either subset of \(\mathcal I\) amounts to
specializing the word there. Take the larger of the two
constants. This finishes the word calculations using
\eqref{lineper11}, proved in Section~\ref{transfer11}.

\section{Projective interpolation and evaluation}\label{topic19}
The reduction in Section~\ref{words11} leaves two-coordinate flags.
Interpolation on the projective line relates their pairings to the values of
the binomial operators at a fixed point.

\subsection{Reduction to the first two-coordinate flags}\label{transfer11}
We reduce the transport in Section~\ref{words11} to flags on two
coordinates and a congruence for a primitive line.

For a finite module \(B'\) and integer weights \(w_l\), write
\(\mathcal P(B',w)\) for \eqref{per11} on \(Z(B')\) with
\(W=\sum_l w_l X_l\). Only the weights on the support of
\(B'\) matter. Indeed every unused coordinate splits \(Z(B')\),
so adding any integral combination of unused coordinates
preserves the estimate. We can thus restrict to finitely many
weights at each stage.

\paragraph*{\normalfont\itshape Projection, restriction and linear images.}
We give the transfer rules. If \(B'\) is a
direct sum of its weight submodules, the estimate holds with constant zero.
This follows by splitting along each weight group by \eqref{opp11}
(Section~\ref{sub31part1}).

The estimate is
preserved under addition of weights by the rectangle argument.
It passes to a direct sum of disjoint modules satisfying it
for the same weights, by \eqref{modZ11} and the fact that a
map of losses \(\delta,\delta'\) on two flags has loss
\(\delta+\delta'\) on their sum. This last assertion follows
on each intersection in the step formula.

We detail the cancellation for this operator version. If
\(m=(z,z^-)\) splits \(x\) and \(A\) commutes with the cuts
of \(m\), then loss \(\delta\) on \(x\boxplus z\) implies
the same loss on \(x\). Indeed \(A\) preserves \(z^-\), so
add it back and use the band calculation of Section
\ref{ideal11}. In particular if \(C=Re_a\) or \(H_a\), put
\(C'\) equal to its coordinate complement and
\[
 B''=(B'\cap C)\oplus ((B'+C)\cap C').
\]
Then \(B''+C=B'+C,\ B''\cap C=B'\cap C\), so
\[
 Z(B')\boxplus Z(C)=Z(B'')\boxplus Z(C).
\]
The spectral operators of \(W\) preserve \(Z(C)\) and commute
with the \(C\)-cuts. Since \(B''\) is split along \(C,C'\),
cancellation proves \(\mathcal P(B'',w)\).

In both cases \(B''=B_0\oplus Rp^i e_a\) with \(B_0\le H_a\)
and \(0\le i\le n\), since every ideal of \(R\) is a power
of \(p\). For \(i=n\) we already have \(B''=B_0\).
For \(i<n\) first remove \(w_a X_a\) from \(W\),
which is allowed by splitting.

In the extension of Section
\ref{ideal11} for \(Rp^i e_a\) the chosen opposite pair splits
\(Z(B_0)\), and both flags of every other coordinate pair.
Its projections therefore commute with the spectral operators
for the remaining weights. Cancel \(Z(Rp^i e_a)\) and descend.
For \(C=Re_a\) this gives \(\mathcal P\) for the projection
of \(B'\) along \(Re_a\).

For \(C=H_a\) it gives \(\mathcal P\)
for \(B'\cap H_a\). Iteration permits any coordinate projection
or restriction.

If a linear map \(g\) sends each weight group to the group of
the same weight in the target, \(\mathcal P\) passes to \(gB'\).
For disjoint source and target coordinates, extend \(g\) by
zero outside the source. Then \(g^2=0\), so \(1+g\) is a
weight-preserving automorphism with inverse \(1-g\).

Apply equivariance and project away the source. In general
use a fresh copy of the source with the same weights, applying
the disjoint case twice. Only the finite support and its image
are needed. Finally to add two modules which may intersect,
put them on disjoint copies, take their direct sum and apply
the weight-preserving addition map. This proves all the
transfer rules.

\paragraph*{\normalfont\itshape From a congruence to a primitive line.}
We express the congruence of Section~\ref{words11} in a primitive
coordinate.

Use the base estimate proved in Section~\ref{binomial11},
\begin{equation}\label{perbase11}
 \mathcal P(N_0(a,b;1),\mathbf e_a),\qquad a\ne b .
\end{equation}
Scaling \(e_b\) by a unit gives the same assertion at any
unit in place of \(1\). Here the subscript of \(N_i(a,b;r)\)
always refers to the module of Section \ref{ideal11}.
Identify \(e_l\) with \(X^l\) in \(R[X]\), and give it
weight \(l\). We prove the construction.
If a finite \(G\) satisfies \(\mathcal P\) for these weights,
then so does
\[
 (X-1)G+pG .
\]
Indeed put \(G\) on two copies, indexed by \(0,1\), and use
\[
 \widetilde G=\{(-v+pu,v):v,u\in G\}.
\]
For the weights \(l\) on both copies this follows by linear
images and sums. For weights \(0,1\) according to the copy,
take generators \(v\) of \(G\). For each \(v\) map
\(e_a\mapsto(0,v),\ e_b\mapsto(v,0)\) in \eqref{perbase11}
with parameter \(-1\), then sum the images. Thus the estimate
holds for the sum weights \(l,l+1\). The map
\((u,v)\mapsto u+Xv\) preserves them and gives the assertion.

Let \(I_0=(p,X-1)\) and \(q=p^{n-1}\). Then
\[
 X^q-1\in I_0^n .
\]
In fact \(u\in I_0^r,\ r\ge1\) gives
\((1+u)^p-1\in I_0^{r+1}\), since the intermediate binomial
coefficients are divisible by \(p\) and \(pr\ge r+1\).
Starting with \(u=X-1\) gives the claim after \(n-1\) steps.
In fact for every positive integer \(m\),
\[
 X^m-1\in I_0^n\quad\Longleftrightarrow\quad p^{n-1}\mid m.
\]
For necessity, write \(X=1+Y\). Each generator \(p^{n-i}Y^i\)
of \((p,Y)^n\), \(0\le i\le n\), has all its polynomial
multiples with linear coefficient in \(p^{n-1}R\). The linear
coefficient of \((1+Y)^m-1\) is \(m\bmod p^n\). Conversely,
if \(q\mid m\), factor out \(X^q-1\). Thus \(q\) is the
smallest positive exponent for this ideal inclusion.

Every \(f_0\in I_0^r\) belongs to a finite module
\(G\subset I_0^r\) satisfying \(\mathcal P\) for the degree
weights. For \(r=0\) take the coordinate span of its support.
For \(r>0\) write \(f_0=(X-1)g+ph\) with \(g,h\in I_0^{r-1}\),
sum the two modules given by induction and apply the construction
above.

For \(f_0=X^q-1,\ r=n\), restrict to degrees \(0,q\).
Evaluation at \(1\) kills \(I_0^n\) since \(p^n=0\) in \(R\).
The restricted module is therefore exactly \(R(e_q-e_0)\).
The flag \(Z(R(e_q-e_0))\) is independent of \(f\), since
\(q=p^{n-1}\) is fixed by the block length and the residue prime.

Its weights are \(q,0\). The preceding change of exponent with
\(m=n-1\) therefore gives weights \(1,0\). For \(v_a=1\) send
\(e_q\mapsto e_a,\ e_0\mapsto e_a-v\). This preserves weights
with target weight one at \(a\) and zero elsewhere.
The image is \(Rv\), proving \eqref{lineper11}.

\paragraph*{\normalfont\itshape Transport of the two-coordinate relation.}
We transport the normalized relation of Section~\ref{words11} by a linear
change of basis.

For \(S=S_a(e_b)\) and \(r,t\in k^\times\), \(r+t=1\),
the other base estimate needed is
\begin{equation}\label{baseS11}
 S T_a(r)^{-1}Z(N_0(a,b;-1))\simeq
 T_a(t)^{-1}Z(N_0(a,b;1)).
\end{equation}
We show that it implies the analogous statement with \(0\)
replaced by \(i<n\). The periodic estimate
\eqref{perbase11} already passes to \(N_i(a,b;\pm1)\) by
the weight-preserving map multiplying both axes by \(p^i\).

Take fresh \(c,d\), put \(E=Re_c+Re_d,\ Q=p^{n-i}E\),
\(S'=S_c(e_d)\), and use the automorphism
\[
 g e_c=e_c+p^i e_a,\qquad g e_d=e_d+p^i e_b
\]
fixing the other axes. It commutes with \(SS'\) and preserves
the weight groups for \(W=X_a+X_c\).
Start with \eqref{baseS11} on \(c,d\). Replace \(S'\) by
\(SS'\), since \(S\) fixes the two flags and commutes with
\(T_c\). Replace \(T_c\) by \(T_W\) up to \(\simeq\)
using \eqref{carry11} and splitting at \(a\). Apply \(g\).
We now have the estimate for the two flags \(Z(B_\pm)\),
\(B_\pm=gN_0(c,d;\pm1)\), with \(SS'\) and \(T_W\).
The module calculation is
\[
 B_\pm+E=N_i(a,b;\pm1)\oplus E,\qquad B_\pm\cap E=Q.
\]
Indeed the kernel of multiplication by \(p^i\) on \(E\)
is \(Q\subset pE\subset N_0(c,d;\pm1)\).
Since \(N_i(a,b;\pm1)\cap Q=0\) and \(Q\subset E\),
two applications of \eqref{modZ11} give, with \(N_\pm=N_i(a,b;\pm1)\),
\begin{align*}
 Z(B_\pm)\boxplus Z(E)
 &= Z(N_\pm+E)\boxplus Z(Q)\\
 &= (Z(N_\pm)\boxplus Z(Q))\boxplus Z(E).
\end{align*}
The second equality uses \((N_\pm+Q)\cap E=Q\).
Both \(Z(E),Z(Q)\) are fixed by \(SS'\) and \(T_W\).
Adjoin \(Z(E)\) to the two transformed flags and use this
identity. On \(Z(N_\pm)\) replace \(T_W\) by \(T_a\) as
before, and drop \(S'\), which fixes the transformed flag.
Writing \(x=S T_a(r)^{-1}Z(N_-)\),
\(y=T_a(t)^{-1}Z(N_+)\), the result is
\[
 (x\boxplus Z(Q))\boxplus Z(E)\simeq
 (y\boxplus Z(Q))\boxplus Z(E).
\]
The pair for \(E\) and its coordinate complement splits
\(Z(Q),x,y\), by support and commutation, so cancel \(Z(E)\).
Then cancel the two axes of \(Q\) using the extension property.
Indeed \(x,y\) are obtained by spectral operators for a line
in the \(a,b\) plane with opposite \(Z(H_a)\), applied to
flags supported in that plane.

For \(x\) conjugate the torus
by \(S\), which fixes \(H_a\). These data split in each
required extension. This proves the assertion at \(i\).

To deduce \eqref{ranktwo11}, the case of a zero parameter
is exact. Otherwise use \(r=s/(s+t)\), \(t'=t/(s+t)\)
in the last assertion, and apply \(T_a(s+t)^{-1}\).
The flag \(Z(N_i(a,b;0))\) is fixed by \(T_a\), and \(S^{\pm1}\)
takes it to \(Z(N_i(a,b;\pm1))\). Substitution gives
\[
 L_a(e_b,s+t)L_a(e_b,s)^{-1} Z(N_i(a,b;0))
 \simeq L_a(e_b,t) Z(N_i(a,b;0)).
\]
Applying the inverse on the right gives \eqref{ranktwo11}.
Thus all the word estimates reduce to \eqref{perbase11}
and \eqref{baseS11}.

\subsection{Interpolation on the projective line}\label{fiber11}
We compute the two projective identities required for the reduction in
Section~\ref{transfer11}.

The two estimates in Section \ref{transfer11} involve a point
which is itself a node. We extend Sections \ref{interp11}
and \ref{jets11} to this case. The argument works for any finite set of
distinct nodes. The application to the shear words uses three.

\paragraph*{\normalfont\itshape Evaluation after saturation.}
We compare evaluation on the given module and on its saturation for the
reduction of Section~\ref{transfer11}.

Use homogeneous polynomials in two variables of degree \(e-1\)
for \(W_e\), interpreted as zero for \(e\le0\). At a node \(v\)
use as first local variable a linear form \(\ell_v\) vanishing
there and as second variable an independent form. The coefficient
of index \(j\), the power of \(\ell_v\), must belong to
\(x_v(r_v-j)\).

A change of local pair with the same point
changes the coefficients by a triangular matrix with nonzero
diagonal, lower indices contributing to higher indices. The
conditions are unchanged since the allowed spaces increase.
Thus the construction is covariant under projective changes of
coordinates.

In the chart \(T\), the conditions at infinity
read from the highest degree down, using degree \(e-1\) even
when the leading coefficient is zero.

Choose a chart making the finitely many points in question finite,
possible over the infinite field \(k\). The homogeneous versions
of \(S_a(e),B_a(e)\) in Section \ref{jets11} are the products
of \(W_m\) by all forms of degree \(e-m\) and the inverse
image under multiplication by \(\prod_v\ell_v^{2r_v}\),
respectively, where \(m=R-a+1,\ R=\sum r_v\).

These definitions
are chart independent. Define the output
\(\mathcal I_s(x)(a)\) at any point by evaluation of \(B_a(e)\)
for sufficiently large \(e\). By Section \ref{jets11} its
dimension is \(d_a\), independent of \(s\), and off the nodes
it is ordinary evaluation of \(W_m\).
For clarity, evaluation contracts the filtration distance
when the dimension of a polynomial family is measured by
\(\lim_{e\to\infty}\dim B(e)/e\).

For a single step this is
\(d_a\). For the intersection of two saturated families the
same division kernel identity holds, since division is unique.
Its evaluation dimensions are increasing and bounded, so
their limit equals their Ces\`aro limit, the normalized dimension
of the intersection.

More explicitly, put \(D(e)=B(e)\cap C(e)\) for the two
saturated families. In a chart with \(s\) finite,
\[
 \ker(\operatorname{ev}_s|_{D(e)})=(T-s)D(e-1),\qquad
 \frac{\dim D(e)}e=\frac1e\sum_{i=1}^e
           \dim\operatorname{ev}_s D(i).
\]
At a node the kernel identity uses division on the saturated
families, proved after \eqref{saturate11}. The limiting image
is contained in the intersection of the two limiting evaluations.
Thus the individual masses
are unchanged and the intersection masses can only increase.
The joint-weight formula for squared distance, or its finite
sum in terms of intersection dimensions, proves contraction.

The coefficient decomposition below shows that simultaneous
passage to a common Frobenius scale preserves even the normalized
dimensions of the intersections.

Increasing one range by one multiplies \(W_m\) by \(\ell_v\)
and increases \(m\) by one. The saturated step contains the old
one, since its defining multiplier acquires \(\ell_v^2\).
Equality on evaluation follows by equal dimensions off the
nodes and independence of the evaluation dimension.

The same
argument for the translation of weights by a nonnegative
integer \(c\), increasing \(r_v\) by \(c\) and \(a\) by \(c\),
uses unchanged \(W_m\) and the extra multiplier \(\ell_v^{2c}\).
The inverse gives negative translations. Stepwise inclusion
of inputs with common ranges gives inclusion of \(W_m\),
of its multiples and then of the saturated spaces.
Consequently \eqref{mean11} and \eqref{interplip11} hold at
nodes as well.

For dilation by \(D=p^f\) move each point to its unique
\(D\)-th root under Frobenius. For integral inputs the result is
\begin{equation}\label{frobnode11}
 \mathcal I_{s^{1/D}}((D x_v)_{v^{1/D}})=D\mathcal I_s((x_v)_v).
\end{equation}
Here infinity is fixed. Work in a finite chart and use the
corresponding rooted chart on the left. Away from the nodes
the proof of \eqref{froblip11} works with
\(T^D=v+(T-v^{1/D})^D\). For an integer threshold \(a\)
on the left use \(b=\lceil a/D\rceil\) on the right.
In fact, writing primes for the rooted data with dilated weights,
we have for every \(e\ge1\)
\begin{equation}\label{blocks38}
 B'_a(De)=\bigoplus_{i=0}^{D-1} T^i B_b(e)(T^D).
\end{equation}
Here \(V(T^D)=\{P(T^D):P\in V\}\), with no change to the
coefficients. We give the degree checks for the scalar matrices and the residue projections. For \(a>DR\)
both sides vanish and for \(a<-DR\) both are full. Otherwise put
\[
 r=Db-a,\quad m=R-b+1,\quad m'=DR-a+1=D(m-1)+1+r,
 \quad H=e+2R .
\]
Thus \(0\le r<D\) and \(H\ge m\). At each rooted node the
triangular calculation in \eqref{froblip11} gives the original
jet conditions on every component. Counting exponents
\(i+Dj<m'\) gives
\[
 W'_{m'}=\bigoplus_{i=0}^{r}T^i W_m(T^D)
 \ \oplus\!\bigoplus_{i=r+1}^{D-1}T^i W_{m-1}(T^D).
\]
To obtain \(S'_a(DH)\), multiply by \(T^j\) for
\(0\le j\le J=DH-m'=D(H-m)+D-1-r\) and sum. In the first
block the exponents \(i+j\) run through every integer from
\(0\) to \(D(H-m)+D-1\). These terms alone give exactly
\(\bigoplus_{i<D}T^i S_b(H)(T^D)\). In the second block
write \(i+j=Dt+s\), \(0\le s<D\).

Then \(t\le H-m+1\).
For \(t\le H-m\) use \(W_{m-1}\le W_m\), and at the last
index use \(TW_{m-1}\le W_m\). Thus this block adds nothing,
including when \(m=1\). All intermediate products have degree
less than \(DH\), so composition of their coefficient matrices
loses no terms.

Finally the new multiplier is \(P_N(T^D)\).
It acts in each residue class by the old multiplier \(P_N(T)\),
proving \eqref{blocks38} by taking inverse images.

At \(s^{1/D}\) each summand evaluates into the old image at
\(s\), and \(i=0\) gives the entire image. Taking \(e\) large
proves \eqref{frobnode11} even at a node. For two families in
the same chart the decomposition is in the same coefficient
positions, so intersection commutes with the displayed direct sum.
The dimension of the intersection is multiplied by \(D\)
while the number of coefficients changes from \(e\) to \(De\).

For real inputs take the normalized limit of the rounded
integral data at rooted points, exactly as in Section
\ref{interp11}. Formula \eqref{frobnode11} gives consistency
at different stages. Projective covariance follows by taking
the entrywise Frobenius roots of the change of coordinates.
For three fixed nodes \(0,1,\infty\), writing
\(I_s(x,y,z)\) for the output in this order, we obtain
\begin{align}
 I_{1-s}(y,x,z)&=I_s(x,y,z),\nonumber\\
 I_t(Px,Py,Pz)&=P I_{t^P}(x,y,z). \label{scaleI11}
\end{align}
The second identity follows by shifting the approximation
index by \(f\) for \(P=p^f\). The operation is equivariant for
the block automorphisms, since jet conditions, multiplication
and evaluation use scalar matrices. Order and translations by
real constants pass to the limit. For order use common
roundings and the closedness of stepwise inclusion under
metric convergence.

Explicitly, if \(x_i\to x\) then
\(r(x(a),x_i(a-\eta))\le\operatorname{dist}(x,x_i)^2/\eta^2\)
by the joint weights for any \(\eta>0\). Use this twice and
let \(\eta\) decrease to zero. For translations approximate
their dilates by integers. Thus losses in the three arguments
add.

\begin{lemma}[Translation along a common splitting]\label{res:shiftI11}
If all three inputs split at an opposite pair with positive
flag \(z_0\), the output splits there and
\begin{equation}\label{shiftI11}
 I_s(x,y,z\boxplus z_0)=I_s(x,y,z)\boxplus z_0 .
\end{equation}
\end{lemma}
\begin{proof}
The scalar matrix operations respect direct summands.
On finitely many bands with constant weights of \(z_0\) this
is just translation on each summand. Approximate \(z_0\) by
such simple weights and use \eqref{interplip11}. Splitting
passes to limits by the same relative dimension bound and
convergence at continuity points of the limiting weight law,
then by increasing the thresholds to the desired cut.
\end{proof}

\paragraph*{\normalfont\itshape The two projective identities used from the block.}
We isolate the two identities that determine the flags of
Section~\ref{transfer11}.

Write \(x=Z(Re_a),\ z=Z(Re_b),\ x^-=Z(H_a),\ y=Z(N_0(a,b;1)),\ z_0=Z(Re_a+Re_b)\).
The two projection identities are
\begin{align}
 I_s(x,y,z)&=I_s(Z(N_0(a,b;0)),Z(R(e_a+e_b)),z),\label{baseproj11}\\
 I_1(x,y,z)&=y\boxplus z_0 .\label{fiberproj11}
\end{align}
The first is the evaluation of the equality of filtrations
over the function field. In polynomial terms the step for
that filtration is the saturated family \(B_a(e)\) above.
Taking its evaluation commutes with the normalized limit,
as justified below. We retain \eqref{baseproj11} and
\eqref{fiberproj11} as explicit requirements on the block.

Put \(F_s=I_s(x,y,x^-)\). The plane pair splits all three
arguments and \(x^-\boxplus z_0=z\) by \eqref{modZ11}.
Thus \(I_s(x,y,z)=F_s\boxplus z_0\). Cancellation gives
\(F_1=y\). Let \(g\) send \(e_a\) to \(e_a+e_b\) and
\(e_b\) to \(-e_b\), fixing all other basis vectors.
It takes \(N_0(a,b;1)\) to \(N_0(a,b;0)\).
By covariance, interchange of the first two nodes and
\eqref{baseproj11},
\[
 g I_s(x,y,z)=I_{1-s}(Z(N_0(a,b;0)),Z(R(e_a+e_b)),z)
             =I_{1-s}(x,y,z).
\]
It fixes the plane pair, so cancelling again yields
\begin{equation}\label{projective11}
 F_1=y,\qquad gF_s=F_{1-s}.
\end{equation}

\subsection{The binomial operators at a fixed point}\label{binomial11}
We compare the binomial operators with evaluation at a fixed point of the
projective line in Section~\ref{fiber11}.

We prove the estimates in the required case. Let \(x,x^-\) be opposite
flags of finite second moment. Write \(X\) for the spectral
variable of this pair. We allow atoms in its law by shifting
the clipping radius in the coefficient calculation below. Let \(y\) have finite second moment and
assume \(I_1(x,y,x^-)=y\). For \(P=p^f\) we claim
\begin{equation}\label{binloss11}
 \binom{-\lfloor PX\rfloor-1}{m}y(\beta)
 \le y(\beta-m/P)\qquad(m\ge0).
\end{equation}
The binomial coefficient means the spectral operator obtained
from the indicated integer binomial coefficient reduced in \(k\).
Negative upper entries use the formal binomial series.

\paragraph*{\normalfont\itshape A dimension identity.}
We count the dimensions entering the evaluation formula of
Section~\ref{fiber11}.

Take first an integral split pair \(A,-A\) of range \(R\),
where the same letter \(A\) denotes the integer spectral
variable, and an integral flag \(B\) of range \(R\). Denote
the output at \(1\) by \(C\), and use \(W_e\) for the three
homogeneous jet conditions on \(A,B,-A\).
For \(e\le2R\) the endpoint constraints force \(W_e=0\).
For \(e=2R+d,\ d\ge1\), the coefficient of \(T^i\) must be
supported on
\[
 R-i\le A\le R+d-1-i.
\]
Equivalently, in spectral notation, the polynomial is
\begin{equation}\label{bandpoly11}
 Q(T)=T^{R-A}\sum_{j=0}^{d-1}v_j(T-1)^j .
\end{equation}
On each band \(A=l\) the allowed exponents are
\(R-l,\ldots,R-l+d-1\), which proves equivalence.
Write \(q_s=[u^s]Q(1+u)\). The remaining equations are
\(q_s\in B(R-s)\) for \(s\ge0\). The map to
\(q_0,\ldots,q_{d-1}\) is triangular with identity diagonal.
Let \(Y_{s,d-s}\) be the possible \(q_s\) with the preceding
coefficients zero, \(0\le s<d\).

For those polynomials
\(v_0=\cdots=v_{s-1}=0\). After removing \((T-1)^s\)
the remaining polynomial has the form \eqref{bandpoly11} with
\(d-s\) terms and its \(i\)-th Taylor coefficient belongs
to \(B(R-s-i)\). In particular \(Y_{s,d-s}\le B(R-s)\).
Successive kernels of the Taylor maps give
\[
 \sum_{s<d}\big(\dim B(R-s)-\dim Y_{s,d-s}\big)
 =\sum_{s<d}\dim B(R-s)-\dim W_{2R+d}.
\]
On the other hand
\(\dim W_e=\sum_{j<e}\dim C(3R-j)\)
by the evaluation dimension increments, including at the node.
For an integral flag \(D\) of range \(L\) and mass one,
\[
 \sum_{e=1}^{2L}\sum_{j<e}\dim D(L-j)
 =\tfrac12\big(\|D\|^2+(2L+1)\operatorname{av}(D)+L(L+1)\big).
\]
Indeed a weight \(u\) contributes \((L+u)(L+u+1)/2\).
Apply this at \(L=3R\) to \(B,C\), which have equal mean
by \eqref{mean11}. The first \(2R\) summands of each are zero.
We obtain
\begin{equation}\label{defsum11}
 \sum_{s\ge0,\ d'\ge1,\ s+d'\le4R}
   \big(\dim B(R-s)-\dim Y_{s,d'}\big)
 =\tfrac12(\|B\|^2-\|C\|^2).
\end{equation}

\paragraph*{\normalfont\itshape Taking the scales in order.}
We specify the order of limits in the comparison of Section~\ref{fiber11}.

Fix \(P,m,\beta\). Take integers \(a,b\ge1\), and set
\[
 \Lambda_0=Pp^{a+b},\quad q=p^{a+b},\quad W=p^b,\quad
 \theta=W/\Lambda_0=1/(Pp^a).
\]
Here \(\Lambda_0\) is a scalar. Use
\(A=\lfloor\Lambda_0 X\rfloor\) clipped to \([-R,R]\)
and its exact negative, and \(B\) the similarly clipped
floor of \(\Lambda_0 y\). Choose \(J\) with \(p^J>m\).
Take \(R\) arbitrarily large along the progression
\[
 R+W=qp^J h,\qquad h\in\mathbb N .
\]
The shift by \(W\) places the entire interval above the
lower endpoint of the desired binomial block even when
\(PX\) is integral.
For all sufficiently large such \(R\) the three approximation
errors in filtration distance are at most two each, by the
second moment tail estimate. Since
\(I_1(\Lambda_0 x,\Lambda_0 y,\Lambda_0 x^-)=\Lambda_0 y\)
by \eqref{scaleI11}, we have
\[
 \operatorname{dist}(C,\Lambda_0 y)\le6,\qquad
 0\le(\|B\|^2-\|C\|^2)/2\le 8(\|y\|+4)\Lambda_0 .
\]
For the upper bound use \(\|B\|-\|C\|\le8\) and
\(\|B\|+\|C\|\le2\Lambda_0\|y\|+8\).

Take \(s_0=R-\lfloor\Lambda_0\beta\rfloor\), increasing \(R\)
so that \(0\le s_0,\ s_0+2W\le4R\) and
\(|\lfloor\Lambda_0\beta\rfloor|+2W+qm<R\).
In \eqref{defsum11} use the \(W^2\) entries
\(s_0\le s<s_0+W,\ 1\le d'\le W\). Some pair satisfies
\[
 \dim B(l)-\dim Y_{s,d'}\le8(\|y\|+4)\Lambda_0/W^2,
 \qquad l=R-s.
\]
Here \(y(\beta)\le B(l)\) and
\(B(l-qm)\le y(\beta-m/P-\theta)\), since
\(\Lambda_0\beta-W<l\le\Lambda_0\beta\).
For a possible value \(v\in Y_{s,d'}\) use the polynomial
after removing \((T-1)^s\). Call its coefficients \(c_i\).
Then \(\sum_i c_i=v\), while
\[
 \sum_i\binom{i}{qm}c_i\in B(l-qm).
\]
We compare this sum with the operator in \eqref{binloss11}.

Outside the set
\[
 E=\{|X|\ge R/\Lambda_0\}\ \cup\
   \{\{PX\}>1-W/q\}
\]
write \(H=\lfloor PX\rfloor\). There
\[
 qH\le A=qH+\lfloor q\{PX\}\rfloor\le q(H+1)-W .
\]
On the spectral support of \(c_i\) this gives
\[
 R+W-q(H+1)\le R-A\le i\le R-A+d'-1<R+W-qH .
\]
In particular the quotient in division of \(i\) by \(q\)
is \(M-H-1\), with \(M=(R+W)/q\) divisible by \(p^J\).
For \(i=q(M-H-1)+r,\ 0\le r<q\), compare the coefficient
of \(u^{qm}\) in
\((1+u)^i=(1+u^q)^{M-H-1}(1+u)^r\). Only the constant
term of the last factor contributes. Thus in \(k\)
\[
 \binom i{qm}=\binom{M-H-1}{m}=\binom{-H-1}{m}.
\]
The second equality uses
\((1+u)^M\equiv1\bmod u^{p^J}\) in the formal power series
ring and \(m<p^J\).
Thus the difference of the two images lies in the spectral
piece of \(E\). The relative dimension of the left side of
\eqref{binloss11} modulo \(y(\beta-m/P-\theta)\) is at most
\[
 8(\|y\|+4)Pp^{a-b}+\Pr(E).
\]
Indeed restricting to \(Y_{s,d'}\) contributes at most its codimension
in \(B(l)\), and adjoining the exceptional piece contributes at most
its dimension. First let \(R\) tend to infinity along the required
progression. Then send \(b\) to infinity for fixed \(a\).
The target threshold stays fixed and \(W/q=p^{-a}\).

Finally send \(a\) to infinity. The sets
\(\{\{PX\}>1-p^{-a}\}\) decrease to the empty set since
every fractional part is strictly less than one. The target
thresholds increase to \(\beta-m/P\), so left continuity and
continuity of relative dimension give \eqref{binloss11}.

\paragraph*{\normalfont\itshape Periodicity and the point comparison.}
At scale \(Pp^j\) take \(0\le m<p^j\) in \eqref{binloss11}
(Section~\ref{binomial11}).

The functions \(i\mapsto\binom{-i-1}{m}\) form a basis for
all functions on \(\mathbb Z/p^j\mathbb Z\) over \(k\).
Periodicity follows from \((1+u)^{p^j}=1+u^{p^j}\);
on representatives of \(-i-1\) in increasing order the matrix
is triangular with diagonal one. Consequently any function of
\(\lfloor Pp^j X\rfloor\bmod p^j\) has loss at most \(1/P\).

Indeed
\(\lfloor Pp^j X\rfloor\bmod p^j=\lfloor p^j\{PX\}\rfloor\),
so the cells on \([0,1)\) are closed on the left and open
on the right. Their finite unions form a generating algebra.
For the law of \(\{PX\}\), sets approximable in measure by
this algebra form a sigma algebra by finite measure and
truncation of countable unions.

Retain finitely many values
of a Borel function into the countable field \(k\), approximate
their level sets this way and disjointify them in a fixed
order. The disagreement probability is bounded by the
discarded mass plus the sum of the level set errors.

It bounds
the rank distance of the operators, so the loss bound passes
to the limit by continuity of relative dimension.
This proves \eqref{perbase11} with constant one.

For the point comparison put \(A=\lfloor PX\rfloor\) and
\(B=\lfloor Py\rfloor\) without clipping. Write \(D(t)=t^A\).
We show for \(t\ne0,1\)
\begin{equation}\label{integerfib11}
 I_t(A,B,-A)=D(t)^{-1} B .
\end{equation}
First consider bounded integral flags. If every spectral
\(\binom{-A-1}{i}\) has loss \(i\) on \(B\), then so does
\(\binom{R-A}{i}\), by multiplication of series by
\((1+u)^{R+1}\). Similarly \(\binom{A-R}{i}\) has loss
\(i\) by recursively inverting that series of operators with
constant term one. Thus the constraints on \eqref{bandpoly11}
are equivalent to \(v_j\in B(R-j)\) for \(j<d\).

Indeed the forward triangular substitution into the \(q_s\)
preserves all prescribed steps, including \(s\ge d\), and
the inverse substitution preserves them for \(s<d\).
Evaluation at \(t\) gives precisely \(D(t)^{-1}B(R-d+1)\),
since the last coefficient has nonzero multiplier
\(t^R(t-1)^{d-1}\). The output threshold is
\(3R-(2R+d)+1=R-d+1\), as required.

For unbounded \(A,B\) one must account for the fact that
clipping need not preserve the operator inclusions. At any
fixed integral threshold \(l\) the argument can instead be
made with a controlled exceptional dimension, as follows.
Use \eqref{binloss11}, which gives loss \(i\) on the integral
steps of \(B\), and hence the same bound for \(\binom{R-A}{i}\).

Clip \(A,B\) to \([-R,R]\) and take \(R>|l|\).
Use only \(v_{d-1}\) in \eqref{bandpoly11}, with
\(d=R-l+1\), restricting it to
\(B(l)\wedge C(|A|\le R)\), where \(C\) denotes the spectral
piece. On this subobject the original and clipped \(A\) agree.
Thus the Taylor coefficient at \(d-1+i\) belongs to \(B(l-i)\),
which is contained in the clipped step at \(l-i\).

The resulting evaluations fill \(D(t)^{-1}B(l)\) up to
dimension at most \(\Pr(|A|>R)\). The clipped outputs converge
in distance by \eqref{interplip11}. They are integral, so
their steps at \(l\) converge in dimension distance by testing
at \(l-1/2\) (the limiting law is supported on the integers
by convergence in second moment of the coupled weights).

This gives inclusion of \(D(t)^{-1}B\) in the output. Equality
of means by \eqref{mean11} forces equality of all steps, since
the nonnegative dimension differences sum to zero.
This proves \eqref{integerfib11} without any truncation
assumption on the binomial operators.

Each rounded input differs from the corresponding dilated
input by at most one in the two-sided step estimate.
More precisely \(A\le Px\le A+1,\ B\le Py\le B+1\),
and \(-A-1\le Px^-\le -A\), in stepwise order.
Using \eqref{scaleI11} and translation in each argument gives
\[
 D(t)^{-1}B-1\le P F_{t^P}\le D(t)^{-1}B+2 .
\]
Since \(D(t)^{-1}B\le D(t)^{-1}(Py)\le D(t)^{-1}B+1\),
the two-sided loss between \(F_{t^P}\) and
\(T_a(t)^{-1}y\) is at most \(2/P\). At \(t=1\) this follows directly from \(F_1=y\).
Finally for \(r+t=1,\ rt\ne0\), the automorphism \(g\) of
\eqref{projective11} is \(S\) times the sign change at \(b\).
The sign change commutes with \(T_a(r)\) and changes the
parameter of \(y\) from \(1\) to \(-1\). Therefore
\[
 S T_a(r)^{-1} Z(N_0(a,b;-1))
 =g T_a(r)^{-1} y
 \simeq g F_{r^P}=F_{1-r^P}=F_{t^P}
 \simeq T_a(t)^{-1}y .
\]
The total loss is at most \(4/P\). This proves \eqref{baseS11}
and completes the construction of the approximate action from
the stated properties of the exact block.

\subsection{Pairing before and after evaluation}\label{generic11}
We relate the generic pairing to the pairing after evaluation in
Section~\ref{fiber11}. The calculation first treats one interval.

We prepare the passage from a single interval to the two
identities \eqref{baseproj11} and \eqref{fiberproj11}. We give a version using finite-dimensional polynomial indices
and the normalized dimension of Section \ref{fiber11}.

\paragraph*{\normalfont\itshape Generic pairings.}
For integral data \(q\) let \(\mathcal B_q(e)\) be the flag
with steps \(B_a(e)\) of Section \ref{jets11} in the space of
\(e\) coefficients. For polynomial flags write
\[
 [q,q']=\lim_{e\to\infty} e^{-1}
 \langle\mathcal B_q(e),\mathcal B_{q'}(e)\rangle .
\]
This exists by the division argument in Section \ref{fiber11}
applied to all the finitely many steps and their intersections.
Its diagonal value is \(\|\mathcal I_s(q)\|^2\) for every \(s\).
In fact
\begin{equation}\label{cofin11}
 [q,q']=\lim_{s\ \mathrm{cofinite}}
 \langle\mathcal I_s(q),\mathcal I_s(q')\rangle
 \le\langle\mathcal I_v(q),\mathcal I_v(q')\rangle
 \qquad\text{for every }v .
\end{equation}
The limit means that the error is less than any specified
positive number outside a finite set. To prove it take two
steps \(B(e),B'(e)\), with limiting normalized dimensions
\(d,d'\) and intersection dimension \(c\) in the same
normalization. Write \(c_s\) for the intersection dimension
of the evaluated steps at \(s\).

By Section \ref{fiber11},
\(c_s\ge c\). We give a finite bound for the excess.
At indices \(a,b\) let \(H_a,H'_b\) be the two constants
of Section \ref{jets11}. The increments of the dimension of
\(B(e)\cap B'(e)\) increase to \(c\), so this dimension is at
most \(ec\). Consequently for all large \(e\),
\[
 e(d+d'-c)-H_a-H'_b\le\dim(B(e)+B'(e)).
\]
Enlarge any given finite set \(S\) to a set \(S_e\) of
\(e\) distinct points, taking \(e\) at least as large as the
two stabilization indices. Evaluation of forms of degree \(e-1\)
at these points is injective, by the Vandermonde determinant
in a common finite chart. Each image is contained in the sum
of the two evaluated steps. Thus
\[
 \dim(B(e)+B'(e))\le\sum_{s\in S_e}(d+d'-c_s),\qquad
 0\le\sum_{s\in S}(c_s-c)\le H_a+H'_b .
\]
For the two steps the bound \(H_a+H'_b\) can be attained.
Take the coefficient space \(k^2\) with dimension divided by two
and \(k=\overline{\mathbb F}_p\). Fix \(m,n\ge1\) with
\(p\nmid m+n\). At \(2m+1\) distinct finite nodes \(v\) take
the indicators of the lines \(k(1,v^m)\), with ranges one.

At \(a=m+1\) we have \(R-a+1=m+1\). A pair \((f,g)\) of
polynomials of degree at most \(m\) satisfies the equations if
and only if \(g-T^mf\) vanishes at the nodes. Its degree is at
most \(2m\), so \(g=T^mf\) and \(f\) is constant. Hence
\[
 B_a(e)=\{(f,T^mf):\deg f<e-m\},\qquad H_a=m/2\quad(e>m).
\]
Indeed these pairs already occur among the shifts, and the
equation survives saturation by cancellation of \(P_N\).
With \(n\) in place of \(m\) and coordinates reversed the second
family consists of \((T^ng,g)\), with \(H'_b=n/2\).
The intersection is zero since \((1-T^{m+n})g=0\). The
evaluated lines coincide precisely at \(s^{m+n}=1\), each
giving \(c_s=1/2\). At infinity the leading coefficient lines
are distinct. Thus the \(m+n\) simple roots give the whole
bound.

For total integral ranges \(R,R'\) expand the two weights as
\(-R,-R'\) plus their respective sums of step indicators.
The marginal terms cancel. Summing the last estimate over
\(-R<a\le R,\ -R'<b\le R'\) gives
\begin{equation}\label{excess40}
 0\le\sum_{s\in S}
 \big(\langle\mathcal I_s(q),\mathcal I_s(q')\rangle-[q,q']\big)
 \le 2R'H+2RH',\qquad H=\sum_a H_a,\quad H'=\sum_b H'_b .
\end{equation}
In particular at most \((2R'H+2RH')/\delta\) points have
excess at least \(\delta>0\), proving \eqref{cofin11}.

For real data use common integral approximations at powers
\(D\) of \(p\), dividing pairings by \(D^2\). We need only
fixed nodes in \(\mathbb P^1(\F_p)\). Evaluation at the rooted
point \(s^{1/D}\) approximates the desired output after division
by \(D\), uniformly in \(s\) by \eqref{interplip11} and
\eqref{scaleI11}. The root map permutes the points. To make the order of
limits explicit, write \(f_D(s)\) for this normalized pairing
and \(c_D\) for its cofinite limit. Then
\[
 |c_D-c_{D'}|\le\sup_s|f_D(s)-f_{D'}(s)|
\]
by taking the cofinite limit on the common infinite point
set. Hence \(c_D\to c_\infty\). For a prescribed \(\delta>0\)
fix \(D\) with both the uniform approximation error and
\(|c_D-c_\infty|\) less than \(\delta/3\). Outside the finite
exceptional set of \eqref{excess40} at threshold \(D^2\delta/3\)
pulled back by the root map, the limiting pairing differs
from \(c_\infty\) by less than \(\delta\).

The lower bound
at every point passes to the limit directly. This proves
\eqref{cofin11} without any uniform bound on the integral
ranges as \(D\) varies. In particular
these limiting pairings define the same distances as the
iterated limits, first \(e\to\infty\), then \(D\to\infty\).

We use the same notation for the real pairing. Equality at
all points outside a finite set gives zero distance for this
pairing.

\paragraph*{\normalfont\itshape Increasing the data by a second array.}
We enlarge the array of Section~\ref{jets11} to compute a mixed pairing.

For integral \(q,q'\), taking the cofinite limit in
\eqref{Jenergy11} yields
\[
 [q,q']\ge\sum_v J_v(q'_v)-H,\qquad
 [q,q]=\sum_v J_v(q_v)-H
\]
with \(J,H\) computed on \(q\). One may include zero inputs.
The nodes can all be made finite by a change of chart.
We claim that even at a node of \(q\),
\begin{equation}\label{jetinc11}
 J_v(z\boxplus r)\ge J_v(z)+[q,\underline r],
\end{equation}
where \(\underline r\) denotes the constant polynomial family
with steps \(r(a)^{\oplus e}\). Indeed in \eqref{averagejet11}
the increment is at least \(l^{-1}\langle B_v[l],r^{\oplus l}\rangle\)
by \eqref{superflag11}. For a step \(U\) of \(r\), intersect
\(B_a(e)\) with \(U^{\oplus e}\). Its first \(l\) jets have
dimension the difference of the intersection dimensions at
\(e\) and \(e-l\), by division.

As \(e\to\infty\) for fixed
\(l\) this tends to \(l\) times the normalized intersection
dimension, since the increments converge. These jets are
contained in \(B_{a,v}[l]\wedge U^{\oplus l}\). Summing over
the positive gaps with the known marginal dimensions proves
\eqref{jetinc11}. Consequently
\begin{equation}\label{monopair11}
 [q,(q_v\boxplus r_v)_v]\ge [q,q]+\sum_v[q,\underline{r_v}].
\end{equation}
Use common approximations to pass to real flags, since sums
are continuous and their integral approximations may be taken
as sums. The pairing with a constant is the cofinite limit of
the ordinary pairings with that constant, by the same proof
as \eqref{cofin11}.

Here is a sufficient positivity condition for the last terms.
Say a flag is supported on a finite variable \(E\) when it
is fixed by every permutation fixing that variable. Assume the
independence property of the residue model.
For a centered flag \(u(D)\) of the given equivariant family
on a uniform variable \(D\) independent of \(V\), and flags
\(v,w\) supported on \(V\), it gives
\begin{equation}\label{indpair11}
 \langle u(D),w\rangle=0,\qquad
 \langle u(D)\boxplus v,w\rangle=\langle v,w\rangle .
\end{equation}

\begin{lemma}[Positivity by independent translation]\label{res:indpair11}
Let \(u\) be a centered equivariant family satisfying \eqref{indpair11}.
Suppose that for independent uniform \(E,D\) on the same finite abelian group,
\[
 u(E+D)\boxplus u(D)=u(E)\boxplus u(D).
\]
Then \(\langle u(E),w\rangle\ge0\) for every finitely supported \(w\).
\end{lemma}
\begin{proof}
Choose \(D\) independent of the joint
finite variable carrying \(w,E\). Both \(D,E+D\) are separately
independent of this variable. By \eqref{indpair11} and
\eqref{superflag11},
\[
 \langle u(E),w\rangle
 =\langle u(E+D)\boxplus u(D),w\rangle\ge0 .
\]
The conclusion extends to finite sums by the same inequality.
\end{proof}

For \(q\) supported on a finite tuple every evaluated flag is
supported there by equivariance, so Lemma~\ref{res:indpair11} gives the required
nonnegativity whenever the \(r_v\) are such sums.

\paragraph*{\normalfont\itshape Specializing a midpoint.}
We evaluate the comparison of Section~\ref{jets11} at the midpoint before
passing to the limit.

We record a useful way to use a midpoint without presuming
that evaluation preserves sums. Suppose triples \(q,q'\)
and a finite list of triples \(q_i\) satisfy
\[
 [q_i,q]\ge[q_i,q_i],\qquad [q_i,q']\ge[q_i,q_i].
\]
At a point \(v\in\mathbb P^1(\F_p)\) put \(Y_i=\mathcal I_v(q_i)\).
Let \(D_i\) be any comparison flags and \(D_*\) their iterated
sum in a fixed order. Put
\[
 K^2=\tfrac14([q,q]+2[q,q']+[q',q']).
\]
Then
\begin{equation}\label{midtest11}
 \sum_i\|Y_i\|^2\le K\left(\|D_*\|+
                 \sum_i\operatorname{dist}(Y_i,D_i)\right).
\end{equation}
Use integral approximations at scale \(D\) and polynomial
index \(e\), dividing the weights by \(D\) and the dimension
by \(e\). Write \(A,A',A_i\) for the resulting coefficient
flags and \(M=(A\boxplus A')/2\). Its squared norm tends to
\(K^2\) in the indicated order of limits. By superadditivity
\(\langle M,A_i\rangle\ge
(\langle A,A_i\rangle+\langle A',A_i\rangle)/2\).

Pass to the associated graded for order of vanishing at \(v\)
in the \(e\) coefficients. Explicitly for each subobject take
the possible first nonzero coefficients at positions
\(j=0,\ldots,e-1\) after imposing zero at all preceding positions,
and form their direct sum. This preserves dimension and order
by the successive kernel formula.

It therefore increases pairings
weakly, since the image of the intersection lies in the
intersection of the images. Write \(\widetilde M,\widetilde A_i\)
for the new flags. At fixed scale each \(\widetilde A_i\)
agrees with \(e\) copies of the evaluated integral flag, scaled
by \(1/D\), except on a bounded number of summands independent
of \(e\).

Indeed at index \(j\) division gives the evaluation
of \(B_a(e-j)\), which stabilizes for \(e-j\ge m\) for each
of finitely many steps. Thus the distance to \(Y_i^{\oplus e}\)
tends to zero in the two limits. By the pairing Lipschitz
inequality, superadditivity and Cauchy--Schwarz,
\begin{align*}
 \sum_i\langle M,A_i\rangle
 &\le\sum_i\langle\widetilde M,D_i^{\oplus e}\rangle+
 \|M\|\sum_i\operatorname{dist}(\widetilde A_i,D_i^{\oplus e})\\
 &\le\|M\|\left(\|D_*\|+
 \sum_i\operatorname{dist}(\widetilde A_i,D_i^{\oplus e})\right).
\end{align*}
Here \(D_i\) already have their final real weights, and the
norm of \(D_*^{\oplus e}\) in dimension divided by \(e\) is
\(\|D_*\|\). Taking the limits gives \eqref{midtest11}.

\subsubsection{Recovering the projective identities from intervals}\label{sub40part4}
Use the weight function notation. Let
\(U=\bigcup_i(L_i,U_i)\subset(2,p/2)\) be the finite union in
Section \ref{liftsec11}. Write
\[
 d\mu(u)=du/u,\quad \gamma(u)=u\mathbf1_U(u),\quad
 (\alpha,\alpha')_\mu=\int\alpha\alpha'\,d\mu .
\]
Then \((\gamma,\gamma)_\mu=\kappa'\). Use the following
one-variable properties, whose construction is a separate
step. For uniform \(E\bmod p^n\) and \(0\le j\le n\), let
\(G_j^\alpha(E)\) be the flag for a bounded nonnegative
weight function supported on \(U\), depending on \(E\bmod p^j\),
with \(G_0^\alpha=0\). We require equivariance,
\eqref{indpair11}, invariance of the sum of two identical
weight functions and levels under shear, and on every uniform tuple
additivity with the Gram rule
\begin{equation}\label{profilegram11}
 \langle G_j^\alpha(E_i),G_l^{\alpha'}(E_{i'})\rangle
 =\mathbf1_{i=i'}\min(j,l)(\alpha,\alpha')_\mu .
\end{equation}
The rule extends bilinearly to sums on the same tuple,
which are associative there. In particular sums on different
variables of that tuple can be regrouped. Use \(n=m+1\)
within this block. For independent uniform \(E,F\) put
\[
 x_\alpha=G_n^\alpha(E),\quad z_\alpha=G_n^\alpha(F),
 \quad u_\alpha=G_n^\alpha(E+F),\quad v_\alpha=G_m^\alpha(F),
\]
\[
 q(\alpha)=(x_\alpha,u_\alpha\boxplus v_\alpha,z_\alpha),
 \qquad q'(\alpha)=(x_\alpha\boxplus v_\alpha,u_\alpha,z_\alpha),
 \qquad D(\alpha)=(x_\alpha\boxplus z_\alpha)
                    \boxplus(u_\alpha\boxplus v_\alpha).
\]
The triples are indexed by \(0,1,\infty\).
For \(\alpha\le\gamma\), each entry of \(q(\gamma)\) is
the sum of the corresponding entries of \(q(\alpha)\)
and \(q(\gamma-\alpha)\), and likewise for \(q'\).
By \eqref{monopair11} and the independence argument,
\begin{equation}\label{profiletest11}
 [q(\alpha),q(\gamma)]\ge[q(\alpha),q(\alpha)],
 \qquad [q'(\alpha),q'(\gamma)]\ge[q'(\alpha),q'(\alpha)].
\end{equation}
Also \(x_\alpha\boxplus z_\alpha=u_\alpha\boxplus z_\alpha\),
so in the tuple \(E+F,F\) the weight function of \(D(\alpha)\)
is twice the top level on the first variable and the sum
of levels \(n,m\) on the second. Thus \(D\) is additive and
\[
 \langle D(\alpha),D(\alpha')\rangle
 =(4n+n+3m)(\alpha,\alpha')_\mu=(8m+5)(\alpha,\alpha')_\mu .
\]

We use here the following narrower interval estimates. For \(0<\eta<1/4,\ L'=(1-\eta/4)l,\ U'=(1+\eta/2)l\),
\((L',U')\subset U,\ 2\le l\le p/2\), put
\(\alpha=L'\mathbf1_{(L',U')}\) and \(h'=\log(U'/L')\).
The required properties are
\begin{align}
 \mathcal I_s(q(\alpha))&=\mathcal I_s(q'(\alpha))
 \quad(s\notin\{0,1,\infty\}),\label{tinyproj11}\\
 \operatorname{dist}(\mathcal I_1(q(\alpha)),D(\alpha))^2
 &\le2(\eta l)^2 h'.\label{tinyerr11}
\end{align}
These estimates are distinct from \eqref{elementarypair11}.
We show that they suffice, with no uniformity assumption
on the number of subintervals.

Partition each original interval into consecutive intervals
of common ratio \((1+\eta/2)/(1-\eta/4)\), omitting at most
one shorter interval at the right end. Use the weight functions
\(\alpha_i\) of the retained intervals. As \(\eta\downarrow0\),
\[
 \left\|\gamma-\sum_i\alpha_i\right\|_{L^2(\mu)}\to0,\qquad
 \sum_i\sqrt2\eta l_i\sqrt{h'}=O_U(\sqrt\eta).
\]
Indeed the retained lengths in log coordinates lie between
\(\eta/2\) and \(\eta\), the pointwise error there is at most
\(\eta\sup U\), and the omitted log length is at most the
original interval count times \(\eta\). Endpoint values have
zero mass. Thus with \(Y_i=\mathcal I_1(q(\alpha_i)),\ D_i=D(\alpha_i),\ C^2=(8m+5)\kappa'\), we have
\[
 \sum_i\|Y_i\|^2\to C^2,\qquad
 \left\|\mathop{\boxplus}_i D_i\right\|\to C,\qquad
 \sum_i\operatorname{dist}(Y_i,D_i)\to0 .
\]
For the first limit use the triangle inequality on the vector
of norms in Euclidean space and orthogonality of the disjoint
weight functions. By \eqref{tinyproj11} and \eqref{cofin11}, the small
triples have identical pairings with any other triple,
so \eqref{profiletest11} supplies both tests in \eqref{midtest11}
for \(q=q(\gamma),q'=q'(\gamma)\). It follows that \(K\ge C\).

For the opposite inequality use the block identifications
\(x_\gamma=x,\ z_\gamma=z,\ u_\gamma=Z(R(e_a+e_b)),\ u_\gamma\boxplus v_\gamma=y,\ x_\gamma\boxplus z_\gamma=z_0\) as in Section \ref{fiber11}.
The norm bound
\(\|I_s(x,y,x^-)\|\le\|y\|\) follows from
\eqref{defsum11} by approximating with clipped integral opposite
pairs. Alternatively remove the middle input and apply
\eqref{interplip11}, since the opposite pair alone gives zero.

For the latter assertion the formula \eqref{bandpoly11} with
middle flag zero requires divisibility by \((T-1)^R\), so the
first nonzero space occurs at \(d=R+1\) and the output has
all mass at weight zero. For \(F_s=I_s(x,y,x^-)\) the
constant test \eqref{consttest11} with the opposite \(z_0^-\)
gives
\[
 -\langle F_s,z_0\rangle=\langle F_s,z_0^-\rangle
 \ge\langle y,z_0^-\rangle=-\langle y,z_0\rangle .
\]
The terms at \(x,x^-\) cancel by splitting and the constant
test holds off the nodes, which suffices for computing the norm.
Using \eqref{shiftI11} of Lemma~\ref{res:shiftI11} gives
\([q,q]\le\|y\boxplus z_0\|^2=C^2\).
For \(q'\) use \(u_\gamma\) in place of \(x\), also opposite
to \(x^-\), and interchange \(0,1\). The middle flag becomes
\(x_\gamma\boxplus v_\gamma\), and the same computation in the
tuple \(E,F\) gives \([q',q']\le C^2\).
Thus \(K^2\le C^2\), with equality forcing
\([q,q]=[q',q']=[q,q']=C^2\).
By \eqref{cofin11} the evaluations agree everywhere, proving
\eqref{baseproj11}.

Finally at \(1\), superadditivity and \eqref{cofin11} give
\[
 \left\langle\mathcal I_1(q),\mathop{\boxplus}_i D_i\right\rangle
 \ge \sum_i\big(\|Y_i\|^2-C\operatorname{dist}(Y_i,D_i)\big).
\]
Pass to the limit using the weight function Gram rule. Both limiting
flags have norm \(C\), and the pairing is at least \(C^2\).
They coincide, which proves \eqref{fiberproj11}.

\section{Finite modules and opposite flags}\label{topic20}
We construct the flags used in Section~\ref{transfer11} by restricting to
finite modules and choosing opposites. Compatibility under enlargement
determines the action on the generated subspace.

\subsection{Forgetting variables in the residue space}\label{forget11}
We project away independent coordinates while preserving the pairings
needed in Section~\ref{generic11}.

We work out the projection argument. This will allow us to recover the intersection
pairing in \eqref{modZ11} from a one-digit calculation.

\paragraph*{\normalfont\itshape Metric projection.}
In the completed flag space call a closed set containing zero and stable
under positive scalings and \(\boxplus\) a closed cone. For such a cone
\(C\), put \(P_Cx=\arg\min_{u\in C}d(x,u)\), where \(d\) denotes flag
distance. Indeed, applying \eqref{convexflag11} (Section~\ref{sub22part1})
to the midpoints of pairs in a minimizing sequence makes that sequence
Cauchy and gives uniqueness. For \(y=P_Cx,\ u\in C\) we have
\begin{equation}\label{coneineq11}
 \langle x,y\rangle=\|y\|^2,\qquad
 \langle x,u\rangle\le\langle y,u\rangle,\qquad
 d(x,u)^2\ge d(x,y)^2+d(y,u)^2 .
\end{equation}
The first follows by optimizing on the ray of \(y\).
For the second use
\[
 0\le d(x,y\boxplus tu)^2-d(x,y)^2
 \le t^2\|u\|^2+2t(\langle y,u\rangle-\langle x,u\rangle)
\]
and let \(t\downarrow0\). Expanding gives the third.

We will also project onto closed convex hulls in Section
\ref{couple51}. Let \(C\) now be any nonempty closed set
containing the segment between each two of its points. The
midpoint proof of existence and uniqueness still applies.
For \(y=P_Cx,\ u\in C\) and \(0<t<1\), minimality and
\eqref{convexflag11} give
\[
 d(x,y)^2\le d(x,((1-t)y)\boxplus(tu))^2
 \le (1-t)d(x,y)^2+t d(x,u)^2-t(1-t)d(y,u)^2 .
\]
Subtract \((1-t)d(x,y)^2\), divide by \(t\) and let
\(t\downarrow0\). This proves the distance inequality in
\eqref{coneineq11} without using closure under scaling.

For nonexpansion of \(P_C\), define for four flags
\[
 2Q(a,b;c,d)=d(a,d)^2+d(b,c)^2-d(a,c)^2-d(b,d)^2,
\]
where the letter \(d\) in an argument denotes the fourth flag.
The squared lengths of the diagonals of a quadrilateral sum
to at most the sum of its squared sides. In fact apply
\eqref{convexflag11} at the midpoint of one diagonal with the
other two vertices as test points and use
\((s+t)^2\le2s^2+2t^2\). Hence
\(2Q(a,b;c,d)\le d(a,b)^2+d(c,d)^2\).
Subdivide the two directed segments into \(r,s\) equal parts.
Telescoping in both pairs gives
\[
 2Q(a,b;c,d)\le (s/r)d(a,b)^2+(r/s)d(c,d)^2 .
\]
Taking the infimum gives \(Q\le d(a,b)d(c,d)\).
For \(c=P_Ca,d=P_Cb\), \eqref{coneineq11} gives
\(Q\ge d(c,d)^2\), as required.

\subsubsection{The symmetries and the support of a projection}\label{sub41part2}
Invariance under the stabilizer determines the support needed in
Section~\ref{generic11}.

Use the probability space
\[
 \Omega=\prod_{q\ge2}\prod_{i\ge0}\{0,\ldots,q-1\}
\]
with independent uniform coordinates. A local variable depends on
finitely many coordinates. A permutation of a finite product of
coordinates, extended by the identity on the others, acts on
variables by inverse substitution. We use the corresponding
isometric action preserving zero on the flags.

Write \(C_V\)
for the flags fixed by every such permutation preserving \(V\),
and \(P_V=P_{C_V}\). This is a closed cone by uniqueness of
midpoints and preservation of rays. For a finite coordinate set
\(I\) write \(C_I,P_I\) for the analogous objects using just the
permutations acting on sets disjoint from \(I\). Initially this
only gives \(C_V\subset C_I\) if \(V\) depends on \(I\).

Suppose that \(x\in C_{I\cup D}\) and \(I,D,J\) are disjoint.
Then
\begin{equation}\label{forgetcoords11}
 P_{I\cup J}x=P_I x .
\end{equation}
Project first onto the closure of
\(\bigcup_{K\cap(I\cup D)=\varnothing} C_{I\cup K}\),
where \(K\) ranges over finite sets. This is a directed union,
so its closure is a closed cone. For each permutation \(g\)
acting off \(I\), a minimizing sequence in the union can be
chosen fixed by \(g\).

Indeed move the extra coordinates \(K\)
of each approximant to fresh coordinates of the same respective
sizes outside \(I,D,K\) and the coordinates of \(g\). This swap
fixes \(x\), preserves the distance and places the approximant
in the fixed set of \(g\). By the projection inequality the
squared distance from each approximant to the minimizer is at most
the excess of its squared distance from \(x\) over the minimum.
Thus the minimizer is fixed by each such \(g\), hence belongs to
\(C_I\). The intermediate cone \(C_{I\cup J}\) therefore has
the same minimizer, proving \eqref{forgetcoords11}.

\begin{lemma}[Projection onto a coordinate block]\label{res:forgetpair11}
If \(V\) depends on \(I\), \(W\) on disjoint \(D\), and
\(x\in C_{(V,W)}\), then
\begin{equation}\label{forgetpair11}
 P_I x=P_V x .
\end{equation}
\end{lemma}
\begin{proof}
For any \(g\) preserving \(V\) and acting on \(J\), swap \(D\)
to \(D'\) disjoint from \(I,D,J\) by \(\tau\) off \(I\).
Then \(P_Ix=P_I(\tau x)=P_{I\cup J}(\tau x)\) by
\eqref{forgetcoords11} with \(J\setminus I\).
Now \(g\) fixes \(\tau x\) and preserves \(C_{I\cup J}\)
since it commutes with permutations off \(I\cup J\). Hence it fixes \(P_Ix\). Thus \(P_Ix\in C_V\subseteq C_I\),
and minimizing distance over \(C_V\) gives the same point.
\end{proof}

\begin{lemma}[Projection under conditional independence]\label{res:forgetcond11}
Suppose \(A,B\) are local and conditionally independent given
\(H=f(A)\). For \(x\in C_B\),
\begin{equation}\label{forgetcond11}
 P_A x=P_H x .
\end{equation}
\end{lemma}
\begin{proof}
Let \(I\) carry \(A\), enlarge to a finite set carrying
both variables, and take a fresh uniform coordinate \(D\) of
size divisible by the denominators of all conditional probabilities
of \(B\) given \(H\). For each value of \(H\), partition that
alphabet in the indicated proportions to obtain \(B'=b(H,D)\).

The pairs \((A,B),(A,B')\) have the same counts on the enlarged
finite product including \(D\). Matching corresponding fibers
gives a permutation fixing \(A,H\) and carrying \(B\) to \(B'\).
After this change, apply \eqref{forgetpair11} of Lemma~\ref{res:forgetpair11} both to \((A,D)\)
and to \((H,D)\). Both projections equal \(P_I\) on the
transformed flag. Undo the change.
\end{proof}

\subsubsection{Adding a flag on independent coordinates}\label{sub41part3}
We compare the projection of Section~\ref{generic11} before and after
adjoining an independent flag.

For this argument the part of the residue construction we use
is the following orthogonality. For the flags \(x\in C_A\)
under consideration and \(B\) independent of \(A\),
\begin{equation}\label{orthcore11}
 \langle x,y\rangle=0\qquad(y\in C_B).
\end{equation}
In particular we will need this for single flags defined by weight functions.
The assertion for independent sums follows from the calculation
below. The vanishing is a property of the model. Merely knowing
\(P_B x=0\) gives only an upper bound in \eqref{coneineq11}.

Here is a direct proof of the addition rule from this vanishing.
For \(y,z\in C_B\) write \(v=x\boxplus y\). Then
\[
 \|y\|^2+t\langle v,z\rangle
 \le\langle v,y\boxplus tz\rangle
 \le d(v,x)\|y\boxplus tz\|
 =\|y\|\sqrt{\|y\|^2+2t\langle y,z\rangle+t^2\|z\|^2}.
\]
Here \(t\ge0\). Superadditivity gives
\(\langle v,y\rangle\ge\|y\|^2\), whereas contraction gives
\(d(v,x)\le\|y\|\). Since \(\langle x,y\rangle=0\), the pairing
Lipschitz inequality gives
\[
 \|y\|^2\le\langle v,y\rangle\le d(v,x)\|y\|\le\|y\|^2.
\]
For \(y=0\) one has \(v=x\). The upper bound for the general
test uses \eqref{orthcore11} at \(y\boxplus tz\).
Differentiating the right side from the right at zero
gives \(\langle v,z\rangle\le\langle y,z\rangle\) if \(y\ne0\).
For \(y=0\) use \eqref{orthcore11}. Superadditivity gives the
reverse inequality. This proves \eqref{indpair11}, and also
\(P_Bv=y\), since \(d(v,z)^2=\|x\|^2+d(y,z)^2\).
For an independent tuple \(A_1,\ldots,A_s\) independent jointly
of \(B\), apply this calculation with \(C_{(A_2,\ldots,A_s,B)}\)
and continue by induction to obtain \eqref{orthcore11} for
the sum.

For \(y,z\in C_B\), superadditivity and the second moment formula
give \(d(x\boxplus y,x\boxplus z)\le d(y,z)\). Projecting onto
\(C_B\) proves equality. Thus
\[
 \langle x\boxplus y,x\boxplus z\rangle=\|x\|^2+\langle y,z\rangle .
\]
Moreover \((x\boxplus y)\boxplus z=x\boxplus(y\boxplus z)\).
The two squared norms equal \(\|x\|^2+\|y\boxplus z\|^2\)
by the addition rule and the mutual pairing is at least this
number by expanding both sides with \eqref{superflag11}.

\begin{lemma}[Projection after independent addition]\label{res:forgetadd11}
Let \(A,B\) be independent, \(x\in C_A\), \(y\in C_B\), and
\(H=f(B)\). If \(x\) satisfies \eqref{orthcore11}, then
\begin{equation}\label{forgetadd11}
 P_{(A,H)}(x\boxplus y)=x\boxplus P_H y .
\end{equation}
\end{lemma}
\begin{proof}
For \(\Pr(H=h)>0\), independence and \(H=f(B)\) give
\[
 \Pr(A=a,B=b\mid H=h)=\Pr(A=a)\Pr(B=b\mid H=h).
\]
Thus \((A,H)\) and \(B\) are conditionally independent given \(H\).
For \(u\in C_{(A,H)}\), \eqref{forgetcond11} of Lemma~\ref{res:forgetcond11} gives \(P_Bu=P_Hu\).
Since \(P_B(x\boxplus y)=y\), contraction and the preceding isometry give
\[
 d(x\boxplus y,u)\ge d(y,P_Hu)\ge d(y,P_Hy)
 =d(x\boxplus y,x\boxplus P_Hy).
\]
The minimizer \(x\boxplus P_Hy\) belongs to \(C_{(A,H)}\).
\end{proof}

\subsection{Flags of finite modules}\label{finmod11}
In this subsection we define flags of finite modules by elementary divisors
and prove independence of the diagonalization. Section~\ref{cof11} extends
the construction.

Let \(n\ge1,\ R=\mathbb Z/p^n\mathbb Z,\ L=\bigoplus_{a\ge0}Re_a\).
Choose independent local uniform \(R\)-variables \(E_a\).
Put \(E_v=\sum_a v_a E_a\), \(V_N=(E_v)_{v\in N}\)
for a finite submodule \(N\), and
\(\ell(N)=\log_p|N|\). Abbreviate \(G_j^\gamma\) by \(G_j\).
We specify the hypotheses on a single variable.
In addition to \eqref{profilegram11}, equivariance, dependence
on reduction and \eqref{orthcore11}, use for independent
uniform \(A,B\) the two shears
\begin{align}
 G_i(A+p^r B)\boxplus G_j(B)&=G_i(A)\boxplus G_j(B)
       &&(r=0,1,\ i\le j+r),\label{shearone11}\\
 P_{A\bmod p^{i-1}}G_i(A)&=G_{i-1}(A)
       &&(1\le i\le n).\label{dropdigit11}
\end{align}
The second line is the projection asserted. Only the upper estimate below uses it.

\paragraph*{\normalfont\itshape Shears of arbitrary depth.}
We claim that \eqref{shearone11} (Section~\ref{finmod11}) holds with
coefficient \(c\) whenever \(c\in p^{\max(i-j,0)}R\).

Integer iteration suffices
when \(i-j\le1\), since the triangular changes preserve uniform
product measure. If \(i-j\ge2\) put \(k=i-1,\ c=pb\) with
\(b\in p^{k-j}R\). Adjoin an independent uniform \(D\).
In the sum for \((A,D,B)\) of lengths \(i,k,j\), make the
successive substitutions on the current coordinates
\[
 A\gets A-pD,\quad D\gets D+bB,\quad A\gets A+pD,
 \quad D\gets D-bB .
\]
Each preserves the sum by the two-variable result for a smaller
gap, using the tuple regrouping in \eqref{profilegram11}.
The resulting tuple is \((A+cB,D,B)\). Cancel \(G_k(D)\)
by the isometry in Section \ref{forget11}. This proves the
claim by induction.

\paragraph*{\normalfont\itshape Independence of diagonalization.}
We show that the construction in Section~\ref{finmod11} depends only on the
submodule.

Work inside a finite initial free summand \(W\) containing \(N\).
There is a basis \(v_1,\ldots,v_d\) of \(W\) with
\[
 N=\bigoplus_{l=1}^d p^{n-j_l}Rv_l,\qquad
 0\le j_l\le n,\qquad \ell(N)=\sum_l j_l .
\]
Indeed take the least valuation \(h<n\) of a coordinate occurring
in \(N\) if \(N\ne0\). Divide a vector realizing it by \(p^h\)
to get a primitive \(v_1\). It extends to a basis by replacing
the standard vector at a unit coordinate. Since \(N\subset p^hW\)
one can now eliminate the \(v_1\)-coordinate using \(p^hv_1\).

Induction gives the assertion, with zero lengths on unused
coordinates. In particular the tuple \((E_{v_l})_l\) is uniform
by the invertible matrix change. Define provisionally
\[
 Z(N)=\mathop{\boxplus}_{l=1}^d G_{j_l}(E_{v_l}).
\]
The variable \(V_N\) is equivalent, in the sense of mutual
determination, to \((E_{v_l}\bmod p^{j_l})_l\). Thus
\(Z(N)\in C_{V_N}\) and \(\|Z(N)\|^2=\kappa'\ell(N)\).
Enlarging \(W\) by zero lengths has no effect.

For a primitive \(v\in W\) and \(p^{n-i}v\in N\), write
\(v=\sum c_l v_l\). Comparing coordinates gives
\(c_l\in p^{\max(i-j_l,0)}R\). With \(A=E_v\) and a fresh
uniform \(D\), put \(X=G_i(D),\ Y=G_i(A),\ T=G_i(D+A)\).
Successive shears in the enlarged uniform tuple give
\[
 T\boxplus Z(N)=X\boxplus Z(N),\qquad
 T\boxplus X=Y\boxplus X .
\]
Here \(A\) is uniform by primitivity. In the second identity
we used a shear of equal lengths. Put \(V=T\boxplus Z(N)=X\boxplus Z(N)\).
The variable \(D+A\) is independent of the original tuple,
since conditionally on that tuple it is a translate of the
uniform variable \(D\). Hence
\(\langle Z(N),T\rangle=\langle Z(N),X\rangle=0\)
by \eqref{orthcore11}. Use the two presentations of \(V\)
separately in \eqref{superflag11}:
\begin{align*}
 \langle V,T\rangle&\ge\|T\|^2+\langle Z(N),T\rangle=\kappa'i,\\
 \langle V,X\rangle&\ge\|X\|^2+\langle Z(N),X\rangle=\kappa'i.
\end{align*}
Now the independent addition isometry of Section \ref{forget11}
with common summand \(X\) gives
\begin{align*}
 \kappa'i+\langle Z(N),Y\rangle
 &=\langle X\boxplus Z(N),X\boxplus Y\rangle\\
 &=\langle V,T\boxplus X\rangle
 \ge\langle V,T\rangle+\langle V,X\rangle\ge2\kappa'i .
\end{align*}
This proves the cyclic lower bound.
For \(B\subset N\), use
this estimate on every nonzero cyclic summand of a chosen
diagonalization of \(B\). Superadditivity gives
\begin{equation}\label{nestedlow11}
 \langle Z(N),Z(B)\rangle\ge\kappa'\ell(B).
\end{equation}
Taking two presentations of the same module makes their squared
distance at most zero. This proves well-definedness, including
invariance under all the allowed changes of generators.

\paragraph*{\normalfont\itshape The upper estimate.}
We compare the flag in Section~\ref{finmod11} with the sum attached to a
set of generators.

If \(B\subset N\) has index \(p\), write \(B=\ker f\) for
a surjection \(f:N\to\mathbb F_p\). Among
\(b_l=p^{n-j_l}v_l\) with \(f(b_l)\ne0\), select one of least
length, say \(b_1\). For each other such \(l\) choose \(a_l\)
lifting \(f(b_l)/f(b_1)\) and replace
\[
 v_l\longmapsto v_l-a_l p^{j_l-j_1}v_1 .
\]
This invertible change replaces \(b_l\) by \(b_l-a_l b_1\).
The new basis diagonalizes \(N,B\) simultaneously, with \(j_1\)
lowered by one in \(B\). Let \(A\) be the tuple of all other
reduced coordinates and \(D=E_{v_1}\). The flag contributed by
\(A\) satisfies \eqref{orthcore11} by independence and the
addition rule. Apply \eqref{forgetadd11} of Lemma~\ref{res:forgetadd11} with \(H=D\bmod p^{j_1-1}\)
and then \eqref{dropdigit11}. This gives \(P_{V_B}Z(N)=Z(B)\).

For general \(B\subset N\) choose a chain with successive indices
\(p\). Such a chain exists since any nonzero finite quotient
\(Q\) here has \(Q/pQ\ne0\) by \(p^nQ=0\), hence admits a
quotient of order \(p\). Every \(u\in C_{V_B}\) lies in all
the intermediate cones. Applying \eqref{coneineq11} at each
step gives
\[
 \langle Z(N),u\rangle\le\langle Z(B),u\rangle .
\]
At \(u=Z(B)\) equality follows from \eqref{nestedlow11}.
Expanding distances now gives
\[
 d(Z(N),u)^2\ge d(Z(N),Z(B))^2+d(Z(B),u)^2,\qquad
 P_{V_B}Z(N)=Z(B).
\]
No transitivity of arbitrary metric projections is required.

\paragraph*{\normalfont\itshape Arbitrary intersections.}
We extend the comparison of Section~\ref{finmod11} to intersections by
finite-dimensional stabilization.

For finite \(B,N\) put \(J=B\cap N,\ S=B+N\).
The variable \(V_B\) is uniform on \(|B|\) values by the
diagonal description, and similarly for \(N,J,S\).
The pair \((V_B,V_N)\) determines \(V_S\) and conversely.
Each value of \(V_J\) has \(|B|/|J|\) extensions to \(V_B\)
and \(|N|/|J|\) to \(V_N\), by uniformity.

The number of
compatible pairs is therefore \(|B||N|/|J|=|S|\), since
\((b,v)\mapsto b+v\) has kernel \(\{(t,-t):t\in J\}\).
All compatible pairs occur equally often. This is conditional
independence given \(V_J\). Thus \eqref{forgetcond11} gives
\(P_{V_B}Z(N)=P_{V_J}Z(N)=Z(J)\), and
\[
 \langle Z(N),Z(B)\rangle\le
 \langle Z(J),Z(B)\rangle=\kappa'\ell(J).
\]
Set \(a=Z(B)\boxplus Z(N),\ b=Z(S)\boxplus Z(J)\).
Using \(\ell(B)+\ell(N)=\ell(S)+\ell(J)\) we obtain
\[
 \|a\|^2\le\kappa'(\ell(S)+3\ell(J))=\|b\|^2,\qquad
 \langle a,b\rangle\ge\kappa'(\ell(B)+\ell(N)+2\ell(J))=\|b\|^2.
\]
The second inequality expands both sums and uses the four
nested pairings. Consequently \(d(a,b)^2\le0\). Equality
throughout gives both finite identities of \eqref{modZ11}.

\subsection{Opposites and modules containing a tail}\label{cof11}
We construct opposite flags for the modules of Section~\ref{finmod11} and
pass to modules containing a fixed tail.

We next give the extension. Here it matters that the chosen opposite of an entropy
flag is attached to a coordinate set. We spell out where it
enters the argument.

\paragraph*{\normalfont\itshape Orthogonal cones.}
If \(K,K'\) are cones of flags with all cross pairings zero,
the map \((x,y)\mapsto x\boxplus y\) preserves the product
distance and sums. Indeed the proof of the addition rule in
Section \ref{forget11} works for \(x\in K,\ y,z\in K'\)
using just orthogonality to \(y\boxplus tz\).

It gives the
isometry in each variable separately, since
\(d(x\boxplus y,z)^2=\|x\|^2+d(y,z)^2\) for \(z\in K'\)
identifies the projection onto the closure of \(K'\).
The same applies with the factors reversed.

For \(x,x'\in K,\ y,y'\in K'\) put \(a=d(x,x'), b=d(y,y')\).
The two diagonals of the rectangle of images have squares
\(D_1,D_2\le a^2+b^2\) by superadditivity. The two sides
of length \(a\) have midpoints at distance \(b\), by the
separate isometries and uniqueness of midpoints. Applying
\eqref{convexflag11} first to one midpoint then to the other gives
\[
 b^2\le (D_1+D_2+2b^2)/4-a^2/2 .
\]
Thus both bounds are equalities. This gives the product
pairing by polarization, and preservation of sums by taking
twice the midpoint. This is the rectangle argument.

\paragraph*{\normalfont\itshape The entropy data used for the extension.}
We specify the identities used to complement the flags of
Section~\ref{finmod11}.

Take \(E_a\) now to be actual coordinates of size \(p^n\).
Write \(T_I\) for the entropy flag of the tuple on a finite
coordinate set \(I\), and \(T_I^-\) for the opposite coming
from the complementary coordinates. Write \(T(E)\) for the
entropy flag of a variable. The following are the entropy and
weight function properties used here.
\begin{enumerate}
\item Equivalent variables have the same entropy flag. The flag
of an independent tuple is the sum of its entropy flags.
The opposite \(T_I^-\) is in \(C_I\), and \((T_I,T_I^-)\)
splits every flag in \(C_I\). The opposite for a disjoint
union is the sum of the opposites.
\item The weight function rules, including the two shears, hold on
\(V=(2,p/2)\) for the bounded nonnegative weight functions used below.
There is a remainder \(D(E)\in C_E\) with
\begin{equation}\label{entropyrem11}
 T(E)=G_n^{\mathbf1_V}(E)\boxplus D(E),\qquad
 \langle T(E),G_j^\alpha(E)\rangle=j\int_V\alpha\,d\mu .
\end{equation}
Here \(D(E)\) is the sum of the complementary one-digit
weight functions. The single-coordinate cone generated by
these weight functions, \(D(E)\) and \(T(E)\) has additive pairings
and satisfies \eqref{orthcore11}. We use also orthogonality
of the entropy opposite to flags on disjoint coordinates.
\end{enumerate}
These are construction requirements at this point.

Orthogonality
for sums with \(T_I^-\) follows whenever the summands and
the test flag split at \((T_I,T_I^-)\). Indeed for split flags
\(u,v\), on each spectral band adding the opposite amounts
to subtracting the positive weight. Consequently
\begin{align}
 (u\boxplus bT_I^-)\boxplus(v\boxplus cT_I^-)
    &=(u\boxplus v)\boxplus(b+c)T_I^-,\nonumber\\
 \langle u\boxplus bT_I^-,v\boxplus cT_I^-\rangle
    &=\langle u,v\rangle-b\langle T_I,v\rangle
      -c\langle u,T_I\rangle+bc\|T_I\|^2 .\label{shiftopp11}
\end{align}
Use finite bands and then approximate the weights in second
moment. This argument applies to any opposite pair. Split
flags form a cone since the splitting projections preserve
intersections, sums and dimension limits. A test flag on
disjoint coordinates splits by \eqref{opp11}.

\paragraph*{\normalfont\itshape Constructing the opposite for a finite free summand.}
We begin by constructing the opposite of a direct summand in the finite
module of Section~\ref{finmod11}.

Fix \(\lambda\ge\sup\gamma\) and put
\[
 \delta=\lambda\mathbf1_V-\gamma,\quad
 C(E)=G_n^\delta(E)\boxplus\lambda D(E),\quad
 G_n^\gamma(E)\boxplus C(E)=\lambda T(E).
\]
The last equality uses additivity in the weight function. For a finite
set \(I\) of our coordinates put
\[
 W_I=\bigoplus_{a\in I}Re_a,\quad X_I=Z(W_I),\quad
 C^*_I=\mathop{\boxplus}_{a\in I} C(E_a),\quad
 O_I=C^*_I\boxplus\lambda T_I^- .
\]
By the orthogonal cone calculation,
\(X_I\boxplus C^*_I=\lambda T_I\).
By splitting at the entropy pair, \(X_I\boxplus O_I=0\).
For disjoint sets \(I,J\) we have \(O_{I\cup J}=O_I\boxplus O_J\).
Indeed the cone of each coordinate generated by the positive
weight functions, the remainder and \(T_{\{a\}}^-\) is orthogonal to
all flags on disjoint coordinates by \eqref{shiftopp11}.

Apply the rectangle rule to these cones and the additivity
of entropy opposites. Inductively the same orthogonality
holds for their sums by the addition rule.

For \(N\subset W_I\) we claim \(Z(N)\) splits at \((X_I,O_I)\).
Put \(m_\gamma=\int_V\gamma\,d\mu\). For a weight function \(\alpha\)
let \(Z^\alpha\) denote the finite construction with that weight function.
Use the same diagonalizing basis for \(N,W_I\), allowed by the
basis independence proof, also for \(\alpha=\delta\).
By \eqref{profilegram11} and \eqref{entropyrem11},
\[
 \langle Z(N),Z^\delta(W_I)\rangle
 =(\lambda m_\gamma-\kappa')\ell(N),\qquad
 \langle Z(N),T_I\rangle=m_\gamma\ell(N).
\]
In the second identity the tuple in the new basis is equivalent
to the original one. Also
\(C^*_I=Z^\delta(W_I)\boxplus\lambda\mathop{\boxplus}_{a\in I}D(E_a)\),
where the iterated sum is understood in the independent cones.
The pairing of \(Z(N)\) with the last sum is nonnegative by
the independent-copy argument following \eqref{indpair11}
applied to each cyclic summand. Thus
\[
 \lambda\langle Z(N),T_I\rangle
 \ge\langle Z(N),X_I\rangle+\langle Z(N),C^*_I\rangle
 \ge\big(\kappa'+\lambda m_\gamma-\kappa'\big)\ell(N).
\]
Both inequalities are equalities. Formula \eqref{shiftopp11}
for the entropy pair gives
\(\langle Z(N),O_I\rangle=-\langle Z(N),X_I\rangle\),
proving the claim by \eqref{opp11}.

\paragraph*{\normalfont\itshape Passage to the tail.}
We extend the finite construction of Section~\ref{finmod11} by leaving all
sufficiently late coordinates unchanged.

Let \(T^R_I=\bigoplus_{a\notin I}Re_a\). For \(H\supset T^R_I\)
define
\[
 Z(H)=Z(H\cap W_I)\boxplus O_I .
\]
On adjoining \(a\notin I\), the finite part acquires \(Re_a\)
since subtraction of the \(a\)-component preserves \(H\).
Its flag acquires \(X_{\{a\}}\), whereas the opposite acquires
\(O_{\{a\}}\). The rectangle rule for the single-coordinate
cone and \(C_I\) cancels these two contributions. Passing
to the union of two choices proves independence of \(I\).
In particular \(Z(L)=0\).

For any finite list of admissible modules choose one \(I\)
containing all finite supports and all tail exceptions. Write
\(N_0=N\cap W_I\), and \(\epsilon_N=0\) for finite \(N\),
\(1\) otherwise. Then \(Z(N)=Z(N_0)\boxplus\epsilon_N O_I\).
The finite parts commute with sums and intersections by the
direct decompositions, and the two new indicators are the
maximum and minimum. Thus \eqref{shiftopp11} for \((X_I,O_I)\)
and the finite identity give \eqref{modZ11}. More explicitly,
\begin{align*}
 \langle Z(N),Z(B)\rangle/\kappa'
 &=\ell(N_0\cap B_0)-\epsilon_N\ell(B_0)
  -\epsilon_B\ell(N_0)+\epsilon_N\epsilon_B\ell(W_I).
\end{align*}
For finite \(N\) and a tail in \(B\) this is
\(-\log_p|N/(N\cap B)|\). For two tails it is
\(\log_p|L/(N+B)|\). All these flags are orthogonal to
flags on a disjoint block. Indeed the finite part has this
property and both that part and any test flag on the disjoint
block split at \((X_I,O_I)\), so \eqref{shiftopp11} applies.

\paragraph*{\normalfont\itshape Partial cyclic summands.}
We handle the elementary divisors between zero and the full cyclic summand
of Section~\ref{finmod11}.

For a single coordinate \(E=E_a\), put \(X=G_j(E)\). Write \(E=(A,B)\) by taking its first \(j\) base-\(p\) digits
and its remaining digits. These are independent uniform
variables since the inverse on representatives is
\((a,b)\mapsto a+p^j b\). With \(C(A)\) defined at length \(j\),
put
\[
 Y=C(A)\boxplus\lambda T(B),\qquad
 O_{a,j}=Y\boxplus\lambda T_{\{a\}}^- .
\]
At length zero use zero for all flags of a constant.
Then \(X\boxplus Y=\lambda T_{\{a\}}\) by the independent
addition rule, so \(O_{a,j}\) is opposite to \(X\).
For \(i\le j\), \(G_i(E)=G_i(A)\) and
\[
 \langle G_i(A),X\rangle+\langle G_i(A),Y\rangle
 =\lambda\langle G_i(A),T(A)\rangle
 =\lambda\langle G_i(A),T_{\{a\}}\rangle .
\]
Use the single-coordinate additive pairing on \(A\) and
orthogonality on \(B\). Hence \eqref{opp11} gives splitting
for all these shorter lines. Both \(X,O_{a,j}\) are orthogonal
to flags on disjoint coordinates, the latter by
\eqref{shiftopp11} at the entropy pair. Finite modules omitting
the coordinate and modules containing a tail and \(e_a\)
can be represented entirely off that coordinate, in the
second case by removing \(a\) from the exceptional set.

This proves precisely the splitting needed for cancellation
in Section \ref{ideal11} in the standard basis.

\paragraph*{\normalfont\itshape The Gaussian law under subtraction.}
Assume the nonnegative combinations of flags defined by weight functions at a
uniform tuple have the centered Gaussian laws of Section
\ref{gausssplit11}.

Consider modules diagonal in one basis
obtained by a finite coordinate change. Enlarge \(I\) to include
the change and all exceptions. Their nonnegative combinations
are \(u\boxplus bO_I\) with \(b\ge0\) and \(u\) in the cone
of finite diagonal flags. Additivity of the pairing on this
cone follows from \eqref{profilegram11} and extends to the
displayed flags by \eqref{shiftopp11}, since \(X_I\) is in
the finite cone.

Let \((S,T)\) have the joint weight measure
of \(u,X_I\). For \(c,d\ge0\), \(cS+dT\) has the law of
\(cu\boxplus dX_I\) by the two-flag formula. Thus
\[
 \mathbb E e^{cS+dT}
 =\exp\big((c^2\|u\|^2+2cd\langle u,X_I\rangle+d^2\|X_I\|^2)/2\big).
\]
Both marginals are Gaussian, so by Cauchy--Schwarz the
integrand is dominated on complex compact sets by an integrable
\(e^{M(|S|+|T|)}\). The identity theorem~\cite[Theorem~10.18]{Rudin},
applied first in one variable and then in the other, extends the formula to complex \(c,d\).
Taking \(c=it,d=-ibt\) gives the characteristic function of
\(S-bT\), which is the weight of \(u\boxplus bO_I\) by
splitting. By uniqueness~\cite[Corollary~3.3.15]{Dembo}, its
law is centered Gaussian with variance \(\|u\boxplus bO_I\|^2\),
including the degenerate case.

\subsection{The action on the generated block}\label{equiv11}
We transport the module operations of Section~\ref{cof11} to a common
invariant subspace.

Here we prove the change-of-basis assertion used in Section
\ref{ideal11}.
The automorphism in question acts on the model generated by
the module flags. The distinction from an action on all the
ambient flags is important for the negative summands.

\paragraph*{\normalfont\itshape Changing a splitting.}
We verify that the action of Section~\ref{cof11} is independent of the
chosen complement.

Fix a flag \(a\) and two opposites \(b,b'\). Let \(v_i\)
be a finite family of flags split by both pairs.
Take \(\epsilon_i\in\{0,1\}\), thresholds \(t_i\), and consider
the two lists of steps
\[
 U_i=(v_i\boxplus\epsilon_i b)(t_i),\qquad
 U'_i=(v_i\boxplus\epsilon_i b')(t_i).
\]
Every finite expression in these steps using finite direct
sums, scalar matrix images and inverse images, sums and
intersections has the same dimension for either list.

First replace the weight of \(a\) by a bounded increasing
step function of that weight with finitely many values, using
the negative of these values on the respective opposite bands.
For cuts \(s_0=-\infty<s_1<\cdots<s_h=+\infty\), the bands
of either splitting identify with the same subquotients
\[
 A_l=a(s_l)/a(s_{l+1}),\qquad 0\le l<h ,
\]
where the extreme steps are full and zero. On a band with
replacement weight \(c_l\) the restriction of the new \(U_i\)
identifies with
\[
 \frac{(v_i(t_i+\epsilon_i c_l)\cap a(s_l))+a(s_{l+1})}
      {a(s_{l+1})}.
\]
Indeed the two complementary projections at the endpoints
preserve all the steps of \(v_i\), and the quotient forgets
the choice of complement. Thus each expression is a direct
sum of the same expressions on \(A_l\) for either splitting.
This follows inductively since a scalar matrix acts identically
on the internal factor of each band. Dimensions add.

For passage to unbounded weights use
\(\Delta(U,V)=d_0(U)+d_0(V)-2d_0(U\cap V)\).
Images, inverse images and taking a sum or intersection with
a fixed object contract this distance by the dimension formula.
For example the quotient of an image by the image of an
intersection is a quotient of the original relative space,
and the quotient of inverse images for nested inputs embeds
in the original quotient.

For two changing arguments insert
one intermediate expression and use the triangle inequality.
In particular each fixed finite expression is continuous.
Clip and refine the weights of \(a\) in second moment.
The resulting sums converge in flag distance by contraction
under addition.

At a continuity threshold the steps then
converge in \(\Delta\), by the relative dimension estimate
after \eqref{scaleI11}, applied in both directions with a
positive margin tending to zero. First take thresholds of
continuity for both lists, then approach each desired threshold
from below outside the countable sets of atoms. Left continuity
proves the assertion even at atoms.

\paragraph*{\normalfont\itshape Transporting expressions.}
Let \(g\) be a linear change on a finite coordinate summand,
extended by the identity. For any finite family of modules
choose \(I\) as in Section \ref{cof11} including that summand.

On \(\Omega\) a finite permutation sends \(E_v\) to \(E_{gv}\)
for \(v\in W_I\). In column coordinates its inverse substitution
is \(E\mapsto g^{\mathsf t}E\). Hence the corresponding
ambient automorphism \(\psi\) carries each \(Z(N_0)\) to
\(Z(gN_0)\) by equivariance of single-variable flags and
the diagonal presentation.

In particular \(\psi X_I=X_I\).
It carries \(O_I\) to some opposite \(\psi O_I\). The flags
\(Z(gN_0)\) split at both pairs, by transport of the original
splitting and the splitting assertion for all submodules of
\(W_I\). The preceding argument with \(a=X_I\) permits
replacement of \(\psi O_I\) by \(O_I\) in the dimensions of
all expressions. We have proved
\begin{equation}\label{expression11}
 d_0\bigl(\mathcal E((Z(N_i)(t_i))_i)\bigr)
 =d_0\bigl(\mathcal E((Z(gN_i)(t_i))_i)\bigr)
\end{equation}
for each finite expression \(\mathcal E\). This includes the
column sums \(\sum_i t_{\bullet i} U_i\) for a
scalar matrix with columns \(t_{\bullet i}\).

For each finite number of copies take the closure in \(\Delta\)
of these expressions, allowing the full and zero objects.
The continuity just proved shows that these closed spaces are
stable under the listed operations. Increasing joins and
decreasing meets are retained by dimension convergence.

For arbitrary joins choose a sequence of finite partial sums
whose dimensions approach the supremum, taking successive
cumulative sums. The limit contains each member since adjoining
one more member cannot increase its dimension. The dual
argument gives meets. In particular, if a map \(f\) preserves
finite joins and dimensions, then for \(V=\bigvee_i U_i\)
and each finite subjoin \(V_F\),
\[
 0\le d_0(fV)-d_0\left(\bigvee_i fU_i\right)
 \le d_0(fV)-d_0(fV_F)=d_0(V)-d_0(V_F).
\]
Taking the infimum over \(F\) proves preservation of the
join by inclusion and equality of dimensions. This also
applies to maps into a larger completed lattice. For a map
preserving finite meets and dimensions, reverse the order and
use codimension. These are the two assertions.

Equation \eqref{expression11} applied
also to intersections shows that substitution preserves
\(\Delta\). It therefore identifies equal expressions, extends
uniquely to their closures, and commutes with all the operations.
Substitution by \(g^{-1}\) gives the inverse. The group law
holds on generators, hence on expressions and limits.

For the operator interpretation use graphs in two copies.
The condition for a graph is that projection to the first
copy has full image and zero kernel. Both are preserved.
Addition of operators is obtained by imposing the two graph
conditions on a common input and adding the two outputs.

Composition is obtained by identifying the intermediate
variables and projecting them out. Rank is the dimension of
the output image. All these constructions thus commute with
the action. In particular projections onto complementary
steps and their finite scalar combinations are retained.
For maps \(S,T\), their graph intersection projects onto
\(\ker(S-T)\), so their graph distance is twice the rank
distance.

A rank limit in the ambient model therefore has
its graph in the closure. This proves the conjugation rule
also for the spectral operators of Section \ref{reflection11}.
All flag constructions using the indicated operations,
including the jet and evaluation limits, agree with their
ambient images. For metric flag limits use continuity
thresholds followed by left limits as above.

To obtain the extension for a partial line in the basis
\(ge_i\), compose the action of \(g^{-1}\) on this generated
model with the inclusion into the ambient model. It takes the
line, its shorter lines and the specified off-coordinate
modules to exactly the standard ones. Section \ref{cof11}
provides the required opposite there. This proves the extension
assertion without requiring the opposite itself to belong to
the generated model.

\paragraph*{\normalfont\itshape Placing all blocks in one model.}
For a finite collection of blocks of lengths \(n_\beta=h_\beta+1\)
choose disjoint infinite lists of coordinates of respective
sizes \(p^{n_\beta}\) in \(\Omega\). This is possible also
for repeated lengths. Form the preceding generated models
separately. The images of their module flags have zero cross
pairings by Section \ref{cof11}.

Given a uniform input tuple
of pairs modulo \(p^n\), \(n_\beta\le n\), reduce each pair
to the corresponding length. The resulting tuple has the
same law as the first two coordinates in every chosen list,
taken jointly. On a finite coordinate product carrying both
tuples match their fibers by bijections.

This gives a single
ambient permutation carrying the chosen first pairs to the
required ones. Compose every inclusion with its action.
All cross pairings are preserved, and the cyclic summand of
length \(i+1\) on \(e_0+ze_1\) now gives
\(G_{i+1}(E_{\beta,0}+z E_{\beta,1})\), by reduction.
The line on \(e_1\) gives \(G_{i+1}(E_{\beta,1})\).

This explains the simultaneous embeddings. If the
construction takes place in a generated entropy submodel,
compose once more with its inclusion.

\section{Digit filtrations and the Gaussian law}\label{topic21}
The grading in Section~\ref{gausssplit11} depends on the joint law of a
finite family of weights. We pass from interval indicators to general
weights and identify the measure governing the covariance.

\subsection{Comparison with the digit filtration}\label{retract11}
We identify the flag of Section~\ref{equiv11} with the digit filtration by
replication.

It is useful to separate what
passing to the associated graded does to a pair of flags from
what it does to either individual flag.

\subsubsection{Translation to large weight}\label{sub45part1}
We translate the weights in Section~\ref{equiv11} to isolate one digit.

For any flag \(\Xi\) put
\[
 d_\Xi(x,y)=\inf_{t\ge0}d(x\boxplus t\Xi,y\boxplus t\Xi),
 \qquad x\sim_\Xi y\quad\Longleftrightarrow\quad d_\Xi(x,y)=0 .
\]
The infimum is a limit as \(t\to\infty\), by contraction
and the addition law along a ray. It is a pseudometric and
is homogeneous when both arguments are scaled. More generally
if \(f,g\) are increasing functions of the same weight,
\[
 (x\boxplus f(\Xi))\boxplus g(\Xi)=x\boxplus(f+g)(\Xi).
\]
Here and below increasing allows equality. For finite steps
one uses the common refinement of the two chains of \(x,\Xi\).
In detail, for each grid rectangle take the quotient of the
intersection of its two upper steps by the sum of the two
intersections one step further up in either direction.

The
dimensions are the joint weight masses by modularity. Sums of
the intersections over upper sets of the grid have dimension
the sum of these masses, by adding one corner at a time.
Indeed the previous intersections are contained in the sum
of the two stricter steps, and intersection of this sum with
the corner gives the two stricter intersections by modularity.

Thus upper sets respect unions and intersections, the latter
by the dimension formula. Both iterated operations select the
upper set with weight \(s+f(r)+g(r)\) above the given cut.
Approximate in second moment to obtain the general assertion
for square-integrable weights.

Choose any finite chain of cuts of \(\Xi\), with the two
extreme steps adjoined, and let \(R\) denote passage to its
associated graded. For \(B\subset A\) successive steps the
component of a subobject \(S\) is
\[
 ((S\cap A)+B)/B .
\]
The sum of the component dimensions is \(d_0(S)\) by telescoping.
The operation preserves order and each individual flag law.
It increases pairings weakly since the graded intersection
embeds in the intersection of the graded objects. This follows
first for finite flags by the positive-gap expansion and then
by continuity.

In particular \(R\) contracts distance. When
\(d(Rx,Ry)=d(x,y)\), \(R\) preserves their midpoint since
the image of the midpoint has distances at most half this
distance from each endpoint. Therefore it preserves their
sum. For \(Z\) constant on the chosen bands in increasing
order, \(R\) preserves the pairing of \(Z\) with every flag
by the component dimension formula. Hence
\[
 R(x\boxplus Z)=Rx\boxplus RZ,\qquad
 d(Rx,Ry)=d(R(x\boxplus Z),R(y\boxplus Z)).
\]
The second identity translates by a scalar on each component.

We claim
\begin{equation}\label{gradedlim11}
 d_\Xi(x,y)\le d(Rx,Ry),\qquad
 d(R_m x,R_m y)\longrightarrow d_\Xi(x,y)
\end{equation}
for any sequence of such chains admitting increasing band
weights \(Z_m\to\Xi\) in second moment. For the first inequality
clip both \(x,y\) into \([-A,A]\). Choose a bounded staircase
\(f\) with a jump greater than \(2A\) at every selected cut
and put \(Z=f(\Xi)\). The steps of either translated flag
now contain the whole chain among them.

Indeed the upper
bands have lowest possible weight greater than the highest
possible weight of the lower bands. Thus \(R\) preserves
their joint pairing, since for two objects comparable to all
cuts their intersections are computed inside the chain
quotients. Explicitly objects lying in different bands are
nested and those between the same \(B,A\) both contain \(B\),
so the quotient respects their intersection. Hence
\[
 d(x\boxplus Z,y\boxplus Z)=d(Rx,Ry).
\]
Replace each jump at \(s\) by a linear rise over
\([s-\epsilon,s]\). The resulting \(f_\epsilon\) converges
also at atoms with the upper-step convention. For \(t\) at
least its Lipschitz constant, \(r\mapsto tr-f_\epsilon(r)\)
is increasing. Addition along the common chain and contraction
give
\[
 d_\Xi(x,y)\le d(x\boxplus f_\epsilon(\Xi),
                         y\boxplus f_\epsilon(\Xi)).
\]
Let \(\epsilon\downarrow0\), then remove the clipping by
contraction. Conversely, for every fixed \(t\ge0\),
\[
 d(R_m x,R_m y)\le d(x\boxplus tZ_m,y\boxplus tZ_m)
 \le d(x\boxplus t\Xi,y\boxplus t\Xi)+2t\,d(Z_m,\Xi).
\]
Take the upper limit and then the infimum in \(t\).

Consequently \(x\sim_\Xi y\) implies equality of the weight
laws, norms and pairings with \(\Xi\). For the laws, couple
the two graded flags. The mean square difference tends to zero
while the marginals are unchanged, so every bounded Lipschitz
test has the same integral. For the last assertion use the
pairing with \(R_m Z_m\) and the Lipschitz estimate.

\begin{lemma}[Pairing under grading]\label{res:grampull11}
If
\(y_i\) all split at a common pair \((\Xi,\Xi^-)\) and
\(x_i\sim_\Xi y_i\), then
\begin{equation}\label{grampull11}
 \langle x_i,x_j\rangle\le\langle y_i,y_j\rangle .
\end{equation}
If equality holds for this pair,
\[
 x_i\boxplus x_j\sim_\Xi y_i\boxplus y_j .
\]
\end{lemma}
\begin{proof}
Splitting preserves the distances of the \(y_i\) on every chain.
Since \(d(R_m x_i,R_m y_i)\to0\), contraction gives
\[
 d(y_i,y_j)=\lim_m d(R_m x_i,R_m x_j)\le d(x_i,x_j).
\]
The norms are unchanged, so polarization gives \eqref{grampull11}.
If equality holds, \(d_\Xi(x_i,x_j)=d(x_i,x_j)\), hence
translation by \(t\Xi\) preserves that distance for every
\(t\ge0\). The midpoint argument shows that the midpoint
translates to the midpoint. It follows by taking \(t\to\infty\)
and scaling by two that the two sums are equivalent under grading.
\end{proof}

If equality holds for every pair and the \(y_i\) generate a
cone with additive pairings, this conclusion extends to any
nonnegative sum. Indeed when adjoining one more term the
pairing is bounded below by the sum of the pairings and above
by \eqref{grampull11} for the partial sum and the new term.

The bounds coincide. Induction on the two expressions gives
the assertion also for their mutual pairing. Thus equal
expressions on the split side give equal expressions on the
original side by the squared distance formula.

\paragraph*{\normalfont\itshape Deleting the top digit by replication.}
Write \(D_\alpha(e)\) for the flag defined by a weight function on a uniform
\(e\in\mathbb F_p\). For now suppose it has the single-digit Gram
rule with measure \(du/u\) on \([1,p)\), \(D_1(e)=T(e)\), equivariance,
additivity for nonnegative weight functions and \eqref{orthcore11}
(Section~\ref{sub41part3}).

For a uniform
\(E\bmod p^n\) denote the digits, starting from the units,
by \(e_0,\ldots,e_{n-1}\). Define
\begin{align}
 B_j^\alpha(E)&=\mathop{\boxplus}_{i<j}D_\alpha(e_i),\nonumber\\
 \Xi_n(E)&=\mathop{\boxplus}_{r=0}^{n-1} T(E\bmod p^r)
 =\mathop{\boxplus}_{i<n}(n-1-i)T(e_i).\label{digitweight11}
\end{align}
The second formula uses independence of the digits.
Their cones are orthogonal and their sums obey the rectangle
rule. They split at an opposite pair for \(\Xi_n\), as do
the analogous cones on any additional independent digits.
To see this, realize the entire finite uniform tuple as actual
coordinates by matching fibers.

Each \(T(e_i)\) has its
coordinate opposite. Its pair splits its own cone by the
entropy hypothesis and the other cones by \eqref{opp11}.
The pairs commute since each opposite also splits at the
other pairs by orthogonality. Sum their opposites with the
same coefficients in \eqref{digitweight11}.

Simultaneous
finite bands give the asserted splitting for the sum, followed
by left limits. Transport the resulting pair back.

The comparison needed for the projection formula is
\begin{equation}\label{digitlift11}
 G_j^\alpha(E)\sim_{\Xi_n(E)} B_j^\alpha(E)
 \qquad(0\le j\le n).
\end{equation}
Assume this and the same-variable Gram rule. To prove
\eqref{dropdigit11} take \(n=j+1,\ A=E\bmod p^j,\ x=G_{j+1}^\alpha(E),\ b=B_j^\alpha(E)\).
Choose \(s\) independent uniform digits \(f_h\), independent
jointly of \(A\), and put \(E_h=A+p^j f_h\) on representatives.
Write \(x_h=G_{j+1}^\alpha(E_h)\), \(y_h=b\boxplus D_\alpha(f_h)\).
Since the top coefficient of \(\Xi_{j+1}\) is zero, its value
\(\Xi\) is common to all copies.

The \(y_h\) split at one
common pair by the preceding construction. For \(u\in C_A\),
equivariance and fiber matching fixing \(A\) give
\(\langle x_h,u\rangle=\langle x,u\rangle\).
Apply a finite grading \(R_m\) as in \eqref{gradedlim11}:
\[
 s\langle x,u\rangle\le\sum_h\langle R_m x_h,R_m u\rangle
 \le\left\|\mathop{\boxplus}_h R_m y_h\right\|\|u\|
       +\|u\|\sum_h d(R_m x_h,R_m y_h).
\]
For fixed \(s\) the error tends to zero by \eqref{digitlift11}.
The first norm is unchanged by grading, since all \(y_h\)
split. Its square is \(s^2\|b\|^2+s\|\alpha\|_{L^2(\mu)}^2\).
Dividing by \(s\) and taking \(s\to\infty\) proves
\[
 \langle x,u\rangle\le\|b\|\|u\| .
\]
For \(u=P_A x\) this gives \(\|P_A x\|\le\|b\|\).
But \(z=G_j^\alpha(E)\in C_A\) satisfies
\[
 \|b\|^2=\|z\|^2=\langle x,z\rangle
 \le\langle P_Ax,z\rangle .
\]
Expansion of \(d(P_Ax,z)^2\) gives \(P_Ax=z\), also if
\(\|b\|=0\). Reduction first to \(j+1\) digits proves the
general case. This argument uses only a finite number of
copies before each grading limit.

\subsection{From interval flags to general weight functions}\label{profcont11}
We extend the interval calculation in Section~\ref{retract11} to bounded
weight functions by computing their pairwise intersections.

We give the passage.
For \(\eta,\ell\) in the range
\(0<\eta<1/4,\ 2\le\ell\le p/2,\ p\ge7\), set
\[
 a=\ell(1-\eta/4),\qquad b=\ell(1+\eta/2),\qquad
 I=(a,b),\qquad h_I=\log(b/a).
\]
Use here the intervals contained in \(V=(2,p/2)\).
Every nonempty subinterval \((c,d)\subset I\) is again of
this form. Indeed
\[
 \ell'=(2c+d)/3,\qquad \eta'=4(d-c)/(2c+d),
 \qquad 5d<6c
\]
give the stated restrictions. The last inequality follows
from \(5b<6a\). Conversely all intervals in \(V\) with
\(5d<6c\) are allowed.

For equivariant families \(X,Y\) of flags on uniform
\(R\)-variables write \(X\preceq Y\) if, for independent
uniform \(A,B\),
\[
 X(A+B)\boxplus Y(B)=X(A)\boxplus Y(B).
\]
In this subsection the individual families satisfy
\eqref{orthcore11}. This relation is transitive on them.
For \(X\preceq Y\preceq Z\) use the commutator of Section
\ref{finmod11} with \(X(A),Y(D),Z(B)\), both coefficients
one, and cancel \(Y(D)\). A negative shear follows by
applying the positive one to the changed tuple.

Regrouping
is legitimate since the three variables at every stage
are independent and each individual flag satisfies the
addition rule. The same argument multiplies shear coefficients
when composing two relations with specified coefficients.
Reduction of the arguments preserves a relation because
the reductions of an independent uniform pair have the same
property at the shorter length.

\subsubsection{The interval hypotheses}\label{sub46part1}
Write \(X_{I,j}(E)\) for the length \(j\) flag of an interval on \(E\bmod
p^j\). We isolate the following assertions of the interval construction, in
addition to equivariance and \eqref{orthcore11} (Section~\ref{sub41part3}):
\begin{align}
 X_{I,j}(E)&\sim_{\Xi_j} B_j^{\mathbf1_I}(E),&
 \langle X_{I,j}(E),T(E\bmod p^j)\rangle&=jh_I,\label{oneint11}\\
 X_{I,j}&\preceq X_{I,j},&
 X_{I,j}&\preceq X_{I,j+1},\label{lenint11}\\
 X_{I,j+1}(A+pB)\boxplus X_{I,j}(B)
 &=X_{I,j+1}(A)\boxplus X_{I,j}(B),\label{pint11}\\
 X_{I,j}&\preceq X_{J,j}\qquad(I\subset J).\label{subint11}
\end{align}
In the first line \(\Xi_j\) uses the reduction to \(j\)
digits. We use \eqref{subint11} only between admissible
intervals. Section~\ref{assemble256} collects these properties.

The comparison in \eqref{oneint11} also holds with \(\Xi_n\)
for \(j\le n\). Split the uniform digit tuple into its lower
and upper parts. On the lower part the new weight is
\(\Xi_j+(n-j)T(E\bmod p^j)\) in the additive cone, and the
upper part contributes a flag on independent digits.

To justify the change on the lower part, match that part
to actual coordinates, so its entropy pair splits every
flag supported there. Addition of any multiple of this
entropy to both translated flags preserves their distance
and commutes with translation by \(\Xi_j\) by the band
calculation of \eqref{shiftopp11}.

The remaining upper
weight adds isometrically by independence. This proves the
comparison at length \(n\). The entropy pairing is also
unchanged by adding the independent upper entropy.

\subsubsection{Exact overlap}\label{sub46part2}
We compute the mixed pairing required to extend the interval identity of
Section~\ref{retract11}.

Let \(i\le j\), with both lengths at most \(n\). Then
\begin{equation}\label{intervalgram11}
 \langle X_{I,i}(E),X_{J,j}(E)\rangle=i\mu(I\cap J).
\end{equation}
The upper bound is \eqref{grampull11} and the digit Gram
rule. \(I\subset J\ \Longrightarrow\ X_{I,i}\preceq X_{J,j}\)
by transitivity. In general \(X\preceq X\preceq Y\ \Longrightarrow\ \langle X(E),Y(E)\rangle\ge\|X(E)\|^2\).
To see this take a fresh uniform \(D\) and pair
\[
 X(D+E)\boxplus Y(E)=X(D)\boxplus Y(E),\qquad
 X(D+E)\boxplus X(D)=X(E)\boxplus X(D).
\]
Write \(V\) for the common value in the first identity.
Pair it with \(X(D+E)\) using its first presentation and
with \(X(D)\) using its second. Both variables are individually
independent of \(E\), so each pairing is at least \(\|X(E)\|^2\)
by \eqref{superflag11} and \eqref{orthcore11}. As in the proof
of \eqref{nestedlow11}, this gives
\[
 2\|X(E)\|^2\le\langle V,X(D+E)\boxplus X(D)\rangle
 =\|X(E)\|^2+\langle Y(E),X(E)\rangle .
\]
This proves the lower bound in the nested case.

If \(I\) is cut into \(I_1,I_2\) at an interior point, the
upper bound gives a nonpositive pairing between the pieces.
The sum \(U=X_{I_1,i}\boxplus X_{I_2,i}\) satisfies
\[
 \|U\|^2\le i(h_{I_1}+h_{I_2})=ih_I,\qquad
 \langle U,X_{I,i}\rangle\ge ih_I=\|X_{I,i}\|^2 .
\]
Thus \(U=X_{I,i}\). For arbitrary \(I,J\) cut \(I\) at
the endpoints of \(J\) lying in its interior. Use the
nested estimate on the overlap and nonnegativity on the
remaining pieces by the independent-copy proof after
\eqref{indpair11}. This includes disjoint intervals and
proves \eqref{intervalgram11}. The same proof permits different
choices of interval families when their nested relations hold
across the choices. Equal intervals and lengths then give
identical flags.

\paragraph*{\normalfont\itshape Completion and the complementary weight function.}
For a nonnegative step weight function \(\alpha=\sum c_r\mathbf1_{I_r}\) put
\(G_j^\alpha=\mathop{\boxplus}_r c_r X_{I_r,j}\). By \eqref{intervalgram11}
(Section~\ref{sub46part2}) the equality case of \eqref{grampull11} of Lemma~\ref{res:grampull11} applies.

Thus the pairing on these sums
is the digit pairing, and \eqref{digitlift11} holds.
In particular
\[
 d(G_j^\alpha,G_j^{\alpha'})^2
 =j\int_V|\alpha-\alpha'|^2\,d\mu .
\]
This proves independence of decomposition and order of
summation. The same argument includes \(T(E)=B_n^1(E)\)
using the entropy pairing in \eqref{oneint11}. It includes
also \(D(E)=B_n^{\mathbf1_{[1,p)\setminus V}}(E)\).
Indeed the latter splits at the digit pair and has pairing
at most zero with an interval flag by \eqref{grampull11},
at least zero by the independent-copy argument.

The digit
pairings among these extra flags are already exact.
It follows in particular that \(G_n^{\mathbf1_V}\boxplus D=T\)
by equality of the corresponding digit expressions.

For use with additional independent coordinates, a sum of
interval flags on \(E\) has nonnegative pairing with any
locally supported flag by superadditivity. For a flag \(w\)
on an independent variable the reverse bound follows by
matching \(E\) to actual digits and the independent variable
to disjoint coordinates.

The latter matching is possible
by realizing its finite rational law on a fresh alphabet
and matching fibers jointly. Now \(w\) splits at the digit
pair by \eqref{opp11}. Apply \eqref{grampull11} with
\(w\sim_{\Xi_n}w\) and use digit orthogonality. This proves
\eqref{orthcore11} for the sums.

For sums including \(D,T\)
use the same upper bound and add their zero pairings for
the lower bound.

For a bounded nonnegative measurable \(\alpha\) on \(V\)
take nonnegative step approximations in \(L^2(\mu)\).
Explicitly round values down in multiples of \(1/k\), then
approximate each of the finitely many level sets in measure
by a finite union of intervals. This follows by inner and
outer regularity on the bounded interval, with \(1/u\le1/2\).

The \(L^2\) error for each indicator is the square root of
the symmetric difference measure, so the weighted sum of
these errors may be made less than \(1/k\). Subdivide
intervals to enforce \(5d<6c\). Completeness gives a unique
limit, with equality almost everywhere sufficient on weight functions.

All the asserted identities pass by continuity, including
\eqref{digitlift11} by \(d_{\Xi_n}\le d\).
This also gives \eqref{entropyrem11} and \eqref{dropdigit11}.

\paragraph*{\normalfont\itshape Shears and joint laws.}
On a uniform tuple the individual cones combine by the rectangle rule,
proving \eqref{profilegram11} (Section~\ref{sub40part4}) for all the sums.

At interval level, for \(i\le j\) the first two relations
of \eqref{lenint11} give the unit shear, hence the shear by
\(p\) by iteration. The only remaining case \(i=j+1\) for
coefficient \(p\) is \eqref{pint11}. For step weight functions,
regroup the sums on \((A+p^r B,B)\) by intervals, apply
the relations separately and regroup on \((A,B)\). Both
tuples are uniform. Passing to the limit gives
\eqref{shearone11}.

For a list of independent variables \(E_a\), write \(u_a\)
for a positive combination of its flags defined by weight functions and \(v_a\)
for the corresponding digit sum. Then
\[
 \mathop{\boxplus}_a u_a\ \sim_{\mathop{\boxplus}_a\Xi_n(E_a)}
 \ \mathop{\boxplus}_a v_a .
\]
For each \(a\) separately use \eqref{digitlift11} for sums
and add the other independent weights isometrically. For
the joint assertion use the equality case of
\eqref{grampull11}, since cross pairings are zero and the
digit pair splits all \(v_a\). Thus the weight law is that
of the digit sum. In particular the Gaussian assertion in
Section \ref{cof11} reduces to the law for one-digit
weight functions on a uniform tuple.

\subsection{The measure on weights and the Gaussian law}\label{stein11}
We determine the measure for the pairing of Section~\ref{profcont11} and
obtain the Gaussian law from its differential equation.

We give the last limit with a second-moment truncation so
that no separate assumption on higher moments is needed.

\subsubsection{Replication}\label{sub47part1}
We take independent copies of the flags of Section~\ref{profcont11} to
determine the scaling of the moments.

Temporarily write \(m\) for the finite measure on \([1,p)\)
in the one-digit Gram formula and assume \(D_1(e)=T(e)\),
\(\|T(e)\|^2=\log p\). Thus \(m([1,p))=\log p\).
Use the following part of the one-digit construction.
For independent uniform digits \(e_i\), the flags defined by weight functions
\(D_\alpha(e_i)\), allowing several weight functions at one digit,
have mutually commuting opposite pairs.

They are equivariant,
additive in the weight function and satisfy the shear identity for equal weight functions.
We use \eqref{orthcore11} and, for \(e\) independent of \(A\)
and \(y\in C_A\), the entropy identity
\begin{equation}\label{prodstep11}
 d_0(T(e)(s)\cap y(t))=d_0(T(e)(s))d_0(y(t)).
\end{equation}
For \(c>0\) let
\[
 r_c(u)=cu\,p^{-\lfloor\log_p(cu)\rfloor}.
\]
The replication assertion is that replacing
each digit \(e_i\) by \(q_i\ge1\) independent uniform digits
\(e_{ih}\), jointly uniform over all indices, and each of its
flags by
\begin{equation}\label{repdigit11}
 q_i^{-1/2}\mathop{\boxplus}_{h=1}^{q_i}
                  D_{\alpha\circ r_{\sqrt{q_i}}}(e_{ih})
\end{equation}
preserves joint weight laws. It suffices to have two
dimension-preserving embeddings of a common family of flags
giving the original and replaced lists. Indeed probabilities
of upper rectangles are dimensions of intersections of the
corresponding steps. These hypotheses concern the construction
of the one-digit flags, prior to identifying \(m\).

To explain the probabilistic notation, for any finite list of
commuting pairs, intersect the bands of the pairs and assign
each resulting box the dimension of that intersection. The
projections commute so these masses sum to one and are
consistent under refinement.

Equivalently, take nested finite
partitions by dyadic cuts on expanding bounded intervals and
the two exterior bands. A random nested sequence of boxes
is obtained by subdividing a unit interval in those proportions
at every stage. Each marginal has the specified weight law
by left continuity and exhaustion, so almost surely every
coordinate has finite limit, with cuts interpreted by the
upper-step convention.

The joint law is determined by these
rectangles. Simultaneous band approximation shows that a
positive combination has weight the same combination of
these real random variables, and pairings are expectations
of products. Probabilities and expectations below refer to
this spectral measure. Independence of the original digits
does not by itself imply independence of these real variables.

Apply \eqref{repdigit11} to one digit with any
integer \(q\ge1\). Orthogonality of the summands gives
\[
 \int\alpha^2\,dm=q^{-1}\sum_{h=1}^q
 \int(\alpha\circ r_{\sqrt q})^2\,dm
 =\int(\alpha\circ r_{\sqrt q})^2\,dm .
\]
Indicators give invariance under \(r_{\sqrt q}\).
In the coordinate \(v=\log u\bmod L,\ L=\log p\),
these are translations by \(\tfrac12\log q\).
Invariance under the translations and their inverses gives
invariance under \(\tfrac12\log(q/q')\) for all positive
integers \(q,q'\). These shifts are dense, so uniform
continuity gives invariance on continuous functions under
every translation. For any finite measure \(\mu\) on this
circle with the same invariances, averaging in the shift gives
\[
 \int f\,d\mu=\frac1L\int_0^L\int f(v+s)\,d\mu(v)\,ds
 =\frac{\mu(\mathbb R/L\mathbb Z)}L\int_0^L f(s)\,ds .
\]
Continuous functions determine finite Borel measures on the
circle. Indeed, for each nonempty closed set \(E\),
\((1-n\,\mathrm{dist}(\,\cdot\,,E))_+\downarrow\mathbf1_E\).
Thus the measures agree on closed sets and hence on Borel sets.
The mass of \(m\) is \(L\), giving \(dm=du/u\). This
argument also works at \(p=2\) under the replication
hypothesis.

\paragraph*{\normalfont\itshape Conditional first and second moments.}
Let \(X\) be the weight of \(D_\alpha(e)\), and let \(Y\)
be the weight of a sum of flags defined by weight functions on the other digits.
Here local support means membership in \(C_A\) for a
finite variable \(A\), using the full stabilizer of \(A\)
in Section \ref{forget11}.

Let \(A\) list the digits defining \(Y\), jointly independent of \(e\).
The line flags on these digits belong to \(C_A\) by Section \ref{single234}.
Their sums belong to \(C_A\) by equivariance, and every
step of any of these flags is fixed by that stabilizer.

For such a step \(U\), or any finite join or meet of them,
its indicator flag belongs to \(C_A\) as well. This is
the support condition used here. Mere invariance under
changes of coordinates disjoint from the supporting block
would give only the larger cone \(C_I\) of Section
\ref{forget11}.

For tests also involving \(e\), the same reasoning puts the
indicator in \(C_{(A,e)}\). Choose \(e'\) uniform and independent of
\((A,e)\). Conditionally on \((A,e)\), each of \(e'\) and \(e+e'\)
is uniform. Applying \eqref{indpair11} separately to them,
the shear identity for equal weight functions and superadditivity gives
\begin{align*}
 \langle D_\alpha(e),\mathbf1_U\rangle
 &=\langle D_\alpha(e)\boxplus D_\alpha(e'),\mathbf1_U\rangle\\
 &=\langle D_\alpha(e+e')\boxplus D_\alpha(e'),\mathbf1_U\rangle\\
 &\ge\langle D_\alpha(e+e'),\mathbf1_U\rangle
       +\langle D_\alpha(e'),\mathbf1_U\rangle=0 .
\end{align*}
On common bands a join of two upper steps selects the union
of their bands, and a meet selects the intersection. This
holds first for the finite decomposition by the tested
cuts and then for any additional spectral coordinates by
refinement. Thus \(\mathbb E[X\mathbf1_C]\ge0\) for all
these events \(C\). For \(C=\{Y\ge t\}\)
this expectation is zero by \eqref{orthcore11} applied to
the indicator itself. Hence \(\mathbb E[X\mid Y]=0\).

We need the following stronger consequence. If \(X'\) is
another weight orthogonal to \(X\) from a line flag on these digits, then
\(\mathbb E[X\mid X',Y]=0\) provided the displayed flags
have a common splitting and \(\mathbb E[XY]=0\).
Indeed for the upper events \(C_s=\{X'\ge s\}\),
\(\mathbb E[X\mathbf1_{C_s}]\ge0\), and integration from
\(-M\) to \(M\) gives
\[
 \int_{-M}^M\mathbb E[X\mathbf1_{C_s}]\,ds
 =\mathbb E[X\max(-M,\min(M,X'))]\longrightarrow0.
\]
Here \(\mathbb E X=0\) by pairing with a constant flag,
and the limit follows in \(L^2\) for the clipped variable.
By nonnegativity and left continuity the integrand vanishes
everywhere. The same applies to \(Y\).
Inclusion-exclusion for \(C_s,\{Y\ge t\}\) now shows that
the two nonnegative expectations for their union and
intersection sum to zero.

The upper rectangles determine
the finite signed measure with density \(X\), giving the
claim. In particular the mixed moment with \(X'\mathbf1_{\{Y\ge t\}}\)
is zero by truncation. This argument applies also to weight functions
on the same digit with disjoint supports.

Fix \(t\) and set \(Q(\alpha)=\mathbb E[X^2\mathbf1_{\{Y\ge t\}}]\).
The measure
\[
 \nu(B)=Q(\mathbf1_B)
\]
is finitely additive by the preceding mixed-moment identity.
It is countably additive since \(0\le\nu(B)\le m(B)\) and
\(m\) is finite. Its total mass is
\(\mathbb P(Y\ge t)\log p\) by \eqref{prodstep11}, first
for bands of \(T(e)\), then for the squared weight by
integration. Replicate just \(e\) with any multiplicity \(q\ge1\),
leaving all other multiplicities one.

With \(B=\{Y\ge t\}\),
denote the new weights by \(X_h\), all using
\(\alpha\circ r_{\sqrt q}\). Each \((X_h,Y)\) has
the law of the rotated weight function on the original digit
together with \(Y\), by simultaneous matching of the tuple.
For distinct \(h,j\) the first moment calculation gives
\(\mathbb E[X_h\mid X_j,Y]=0\), since the two digits
are distinct and disjoint from the digits defining \(Y\).
Truncating \(X_j\) and passing in \(L^2\) eliminates
every mixed term. Consequently
\[
 Q(\alpha)=\frac1q\mathbb E\left[\left(\sum_h X_h\right)^2\mathbf1_B\right]
 =\frac1q\sum_h\mathbb E[X_h^2\mathbf1_B]
 =Q(\alpha\circ r_{\sqrt q}).
\]
The translation argument gives
\(\nu=\mathbb P(Y\ge t)m\), also at zero total mass.
By additivity on disjoint supports and quadratic homogeneity
this gives \(Q(\alpha)=\mathbb P(Y\ge t)\int\alpha^2\,dm\)
for nonnegative simple functions. For the limit use
\[
 |\sqrt{Q(\alpha)}-\sqrt{Q(\alpha')}|
 \le \|D_\alpha(e)-D_{\alpha'}(e)\|_{\rm joint}
 =\|\alpha-\alpha'\|_{L^2(m)},
\]
where the middle expression denotes the \(L^2\) distance
of the joint weights. Upper rays generate the Borel sets,
so altogether
\begin{equation}\label{condmom11}
 \mathbb E[X\mid Y]=0,\qquad
 \mathbb E[X^2\mid Y]=\int\alpha^2\,dm .
\end{equation}

\paragraph*{\normalfont\itshape The limiting differential equation.}
Let \(S\) be the weight of a sum with weight functions \(\alpha_i\) and put
\(v_i=\int\alpha_i^2\,dm,\ v=\sum_i v_i\). Take \(q=p^{2N}\) copies of every
digit. Then \(r_{\sqrt q}\) is the identity on \([1,p)\), and the Gram rule
ignores values outside this interval. By \eqref{repdigit11}
(Section~\ref{sub47part1}),
\[
 S\ \overset{\rm law}=\ S_q=q^{-1/2}\sum_{i,h}X_{ih}.
\]
Write \(Y_{ih}=S_q-X_{ih}/\sqrt q\). This is a positive
combination on the remaining digits, so \eqref{condmom11}
applies. We derive the normal identity
\(\mathbb E[Sf(S)]=v\mathbb E[f'(S)]\) for exponential
test functions. For the corresponding difference in normal
approximation see Stein~\cite[(2.11)]{Stein}.
For \(f(s)=e^{its}\), \(t\) fixed, let
\(\omega(r)=\min(2|t|,t^2r)\), a modulus of continuity of
\(f'\). By integrating the derivative,
\[
 |f(y+z)-f(y)-zf'(y)|\le |z|\omega(|z|).
\]
Using the first conditional identity to remove \(f(Y_{ih})\)
and the second to replace \(X_{ih}^2\) in the linear term
gives
\begin{align*}
 \left|\mathbb E[S_q f(S_q)]-v\mathbb E[f'(S_q)]\right|
 &\le \frac1q\sum_{i,h}
 \mathbb E\big[(X_{ih}^2+v_i)\omega(|X_{ih}|/\sqrt q)\big]\\
 &=\sum_i\mathbb E\big[(X_i^2+v_i)\omega(|X_i|/\sqrt q)\big]
 \longrightarrow0 .
\end{align*}
The \(v_i\) term bounds replacement of \(f'(Y_{ih})\)
by \(f'(S_q)\). The last equality uses equality of marginal
laws and the limit follows by dominated
convergence~\cite[Theorem~2.24]{Folland}.
The left side is independent of \(q\). Therefore the
characteristic function \(\varphi(t)=\mathbb E e^{itS}\)
satisfies, by differentiation under the integral using
\(\mathbb E|S|<\infty\),
\[
 \varphi'(t)=i\mathbb E[S e^{itS}]=-vt\varphi(t),
 \qquad\varphi(0)=1,\qquad \varphi(t)=e^{-vt^2/2}.
\]
Uniqueness of characteristic functions~\cite[Corollary~3.3.15]{Dembo}
gives the centered Gaussian of variance \(v\).

For clarity, this proves the joint Gaussian assertion
even with repeated digits and signed test coefficients.
For a finite list \(X_j\) with indices \((i_j,\alpha_j)\)
let
\[
 C_{jh}=\mathbf1_{i_j=i_h}\int\alpha_j\alpha_h\,dm .
\]
For real \(a_j\ge0\) combine weight functions on a given digit
before applying the preceding calculation. Thus
\(\sum_j a_jX_j\) is centered Gaussian of variance
\(a^{\rm t}Ca\). For \(d\) entries and any \(R>0\),
Hölder's inequality gives
\[
 \mathbb E\exp\!\left(R\sum_j|X_j|\right)
 \le\prod_j(\mathbb E e^{dR|X_j|})^{1/d}<\infty
\]
by the marginal laws. Hence
\(\mathbb E\exp(i\sum_j a_jX_j)\) is entire in each
coefficient, with the others fixed complex, by dominated
differentiation on compact sets. It agrees with
\(\exp(-a^{\rm t}Ca/2)\) on the positive real orthant.
Apply the one-variable identity theorem~\cite[Theorem~10.18]{Rudin}
successively to each coordinate. The formula holds for all real
\(a\), so uniqueness~\cite[Theorem~3.5.7]{Dembo} gives the joint
Gaussian law even when \(C\) is singular.

\part{Arithmetic degree and interval estimates}\label{partinterval}

\section{The arithmetic degree and residue arrays}\label{topic22}
The degree inequality in Section~\ref{changeplace} is obtained by
eliminating coordinates with prescribed weights. For residue arrays we also
need continuity under a small change of the distribution.

\subsection{Constructing the arithmetic degree}\label{degcons11}
In this subsection we construct the degree used in Section~\ref{locallength}
by solving finite systems of linear inequalities.

We return to the degree used in \eqref{deg11}. The argument constructs it by a system of linear inequalities.
We give the underlying elimination argument. Its arithmetic
input is a bound for adjoining integer columns to diagonal
objects, stated in \eqref{coldeg11}.

\paragraph*{\normalfont\itshape The column bound.}
We bound the contribution of one column to the degree of
Section~\ref{locallength}.

Use the integral objects and dimension \(d\) of the rational
model, with \(d(1)=1\) on a single copy. We require saturation
under integral linear equations, compatibility with direct
sums, and the local length calculus used above. In particular
the integral object of a kernel cut out inside \(S\) is the
corresponding kernel inside \(S_l\). Put
\[
 D(g,S)=\sum_l(\log l)[(gS)_l:gS_l]_l\in[0,\infty].
\]
Here \(l\) runs over primes. Initially allow infinite values.
Let \(\mathcal U\) be the generating entropy steps, including
zero and the full object. Admissible objects are finite
expressions in these steps under rational linear operations.
Equivalently one can use direct sums, permutations, injective
integer maps and the two operations
\[
 P(S)=\operatorname{pr}_1 S,\qquad K(S)=\{v:(0,v)\in S\}.
\]
Indeed denominators can be cleared for images and kernels.
Use an injective graph map \(v\mapsto(gv,v)\) followed by
\(P\) for an image, or \(K\) for a kernel. Inverse images
are projections of kernels of \((v,w)\mapsto gv-w\) on
the product with the target subobject. Intersections and
sums follow by the difference and addition maps.

For \(U_j\in\mathcal U\), \(1\le j\le r\), put
\(S_0=\bigoplus_j U_j,\ u_j=d(U_j)\).
For integer columns \(v_i\) let \(S_i=S_{i-1}+v_i1\), ending
at the full object. Set \(b_i=d(S_i)-d(S_{i-1})\).
The column bound asserts that for \(M=[\,1_r\mid v\,]\)
there are weights satisfying
\[
 w_{jk}\ge0,\quad M_{jk}=0\Rightarrow w_{jk}=0,\quad
 \sum_k w_{jk}=1,\quad
 \left(\sum_jw_{jk}\right)_k=((u_j)_j,(b_i)_i)
\]
and
\begin{equation}\label{coldeg11}
 \sum_l(\log l)\sum_i[(S_i)_l:(S_{i-1})_l+v_i\mathcal O_l]_l
 \le\sum_{j,k:w_{jk}>0}w_{jk}\log\frac{|M_{jk}|}{w_{jk}} .
\end{equation}
We shall use this only for triangular lists with diagonal one.
Here and below \(0\log0=0\). Write
\(H(u)=-u\log u-(1-u)\log(1-u)\).

\subsubsection{Elimination with covector weights}\label{sub48part2}
We keep the weights on the linear forms when eliminating variables in
Section~\ref{degcons11}.

Give the coordinates of \(S\) arbitrary real weights \(a_i\).
Eliminate them in some order, reindexed \(1,\ldots,r\).
At stage \(i\) use the map
\[
 B_i:(x_i,x_{i+1},\ldots,x_r)\longmapsto
       (x_j-v_{ji}x_i)_{j>i},\qquad
 v_{ji}\in\Z,\quad v_{ji}\ne0\Rightarrow
 \log|v_{ji}|\le a_i-a_j .
\]
Let \(Q_0=S,\ Q_i=B_iQ_{i-1}\) in this subsection,
\(c_j=\#\{i<j:v_{ji}\ne0\}\). Define the value of this
elimination to be
\begin{equation}\label{elimvalue11}
 \sum_i\bigl(D(B_i,Q_{i-1})+
     a_i(d(Q_{i-1})-d(Q_i))-\log(1+c_i)\bigr).
\end{equation}
Adding \(t\) to all weights increases the value by \(td(S)\).
On diagonal input the value is at most
\begin{equation}\label{diagval11}
 C(U,a)=\sum_j(a_ju_j+H(u_j)).
\end{equation}
For the proof take \(v_i\) with zeros above position \(i\),
entry one there and entries \(v_{ji}\) below it.
The composite through stage \(i\) is a split integral quotient
by the first \(i\) columns, since these columns followed by
the remaining standard vectors form a unimodular matrix.

Thus \(d(Q_i)=d(S_i)-i\), and locally the saturation index
at step \(i\) equals the index in \eqref{coldeg11}.
In detail, the saturated object over \(S_{i-1}\) contains
the full integral kernel of the preceding quotient. Its
image is saturated since the integral section of a point
in the rational image belongs to \(S_{i-1}\).

The same
argument for \(S_i\) and the next quotient identifies the
two lattices in the index after removing the common kernel.

Write \(w_{ji}^*\) for the weights of the added columns.
The identity column at covector \(j\) has weight \(u_j\).
The entry contribution in \eqref{coldeg11} is bounded by
\[
 \sum_{j,i} w_{ji}^*(a_i-a_j)
 =\sum_i b_i a_i-\sum_j(1-u_j)a_j .
\]
In coordinate \(j\) split the entropy at the identity entry. The
remaining mass \(1-u_j\) occupies at most \(1+c_j\) positions,
so the coordinate entropy is at most
\(H(u_j)+(1-u_j)\log(1+c_j)\) by concavity of \(-x\log x\).
Insert these bounds in \eqref{elimvalue11} and use
\(d(Q_{i-1})-d(Q_i)=1-b_i\). This gives \eqref{diagval11}.

\paragraph*{\normalfont\itshape Two ways of composing eliminations.}
We compare successive elimination with elimination on a direct sum in
Section~\ref{degcons11}.

First let \(S\) be in two groups of coordinates. A chosen
elimination on \(K(S)\) followed by one on \(P(S)\) gives
an elimination on \(S\) with value the sum of their values
plus \(D(P,S)\), where \(P\) in a matrix argument means the
coordinate projection.

In fact apply the first elimination
only to the second group, leaving the first group unchanged.
Dimension drops are exactly those on the kernel since the
projected object remains \(P(S)\). At an intermediate stage
let \(Q\) be the current object and \(Q'=BQ\) after a
kernel elimination, with \(B\) the identity on the first
group. Then
\[
 [(Q')_l:BQ_l]_l=
 [(K(Q'))_l:BK(Q)_l]_l+
 [P((Q')_l):P(Q_l)]_l .
\]
Project the quotient onto the quotient of images. The
kernel is the quotient of the two kernels because any
projected component in \(P(Q_l)\) can be subtracted by
an element of \(BQ_l\). The last terms telescope to
\([(P(S))_l:P(S_l)]_l\). This also proves the assertion
with arbitrary extra independent summands allocated to
either group. The coordinate counts are internal to each group.

Second let \(g\) be an injective integer matrix,
\(|g_{ji}|\le e^r\), and put
\[
 L(g)=\sum_j\log(1+\#\{i:g_{ji}\ne0\}).
\]
Given an elimination on \(gS\) of constant weight \(\beta\),
start with \(S\) of weight \(\beta+r\) and zero target
coordinates of weight \(\beta\). Eliminate the source by
adding its \(i\)-th coordinate times the \(i\)-th column
of \(g\) to the target. The final object is \(gS\).

There is no dimension drop because the composite on the
source is injective. All intermediate maps on the rational
objects are injective, so their saturation indices add to
\(D(g,S)\) by the chain formula. Each target equation now has
an additional count \(m_j=\#\{i:g_{ji}\ne0\}\).

The extra
penalty is at most \(L(g)\), since
\(1+c_j+m_j\le(1+c_j)(1+m_j)\). Thus the new value is at
least the old value plus \(D(g,S)-L(g)\). Extra summands
with arbitrary weights can again be carried along unchanged.

\paragraph*{\normalfont\itshape A uniform bound on repeated copies.}
The degree bound of Section~\ref{locallength} must remain linear in the
multiplicity.

Call \(s\) attainable on \(S\) at constant weight \(\alpha\)
if an elimination on \(S\oplus\bigoplus U_i\), with additional
steps \(U_i\in\mathcal U\) of arbitrary weights \(a_i\),
has value at least \(s+C(U,a)\). The empty additional list
is allowed. In particular \(\alpha d(S)\) is attainable by
using all zero coefficients.

Attainable values add on direct
sums by concatenation. Moving a direct summand of generating
steps to the additional list contributes its \(C\) at the assigned
weights. The two composition rules above thus hold for
attainable values as well.

For every admissible \(S\) there is a finite \(B_S\) such that
every attainable value on \(S^{\oplus N}\) at zero weight
is at most \(NB_S\). We prove a stronger replacement statement.
There is a fixed diagonal list \(U\) with weights \(a\)
such that, for every additional object \(T\) with arbitrary
weights, an elimination on \(S\oplus T\) with \(S\) of
weight zero can be replaced by one on
\((\bigoplus U_i)\oplus T\) of value exceeding the original value by at least \(C(U,a)-B_S\).

For a generator take itself with weight zero and
\(B_S=H(d(S))\). Permutations preserve the statement and
direct sums add the bounds by successive replacements.
For \(P(S)\) or \(K(S)\), first adjoin the other part by
the first composition rule using zero coefficients at zero
weight on that part.

This produces an elimination on \(S\)
with the extra object still present and no decrease.

For \(gS\) use the second rule at \(\beta=0\), then shift
all weights down by \(r\), replace \(S\), and shift back.
Writing \(U_*=\bigoplus U_i\), the increment is at least
\[
 -L(g)-r(d(S)+d(T))+C(U,a)-B_S+r(d(U_*)+d(T)).
\]
The fixed new list is \(U\) at \(a+r\), together with the
zero targets at weight zero. Its height is \(C(U,a)+rd(U_*)\),
so \(B_{gS}=B_S+L(g)+rd(S)\) suffices. This proves replacement
by induction. Apply it \(N\) times and use \eqref{diagval11}
to obtain the asserted bound. In particular every elimination
on an admissible object at zero weight has finite value.
The first composition rule then gives \(D(P,S)<\infty\).
For any integral \(s\)-by-\(r\) matrix \(g\) and
\(S\) in arity \(r\), consider
\[
 \mathcal G=\{(y,x)\in 1^s\oplus S:y-gx=0\}.
\]
This is admissible by the kernel construction. By
\eqref{bridge191eq} its integral object is exactly
\(\{(gx,x):x\in S_l\}\), since \(g\) maps the full
integral object into the full integral object. Thus
\(P(\mathcal G)=gS\), \(P(\mathcal G_l)=gS_l\), and
\[
 D(g,S)=D(P,\mathcal G)<\infty .
\]
In particular, all the coordinate constants in the finite systems
below are real before the theorem of alternatives is applied.

\paragraph*{\normalfont\itshape An inequality for a cycle.}
We apply the composition law of Section~\ref{degcons11} to a sequence
returning to its initial space.

Let \(g\) be injective with entries at most \(R\ge1\) in
absolute value, \(R\) integral, and put
\[
 X=gS,\quad I=P(X),\quad K=K(X),\quad
 V=D(g,S)+D(P,X)-d(S)\log R-L(g).
\]
Suppose there is an equality up to coordinate permutation
\begin{equation}\label{cycle11}
 (I\oplus K)\oplus\bigoplus_j U_j=S\oplus T,\qquad
 U_j\in\mathcal U .
\end{equation}
Then
\begin{equation}\label{cycbound11}
 V\le H_*:=\sum_j H(d(U_j)).
\end{equation}
Here \(d(I)+d(K)=d(S)\), hence \(d(T)=\sum d(U_j)\).

We record the iteration explicitly. If \(s\) is attainable
on \(S^{\oplus N}\) at \(\beta=\alpha-\log R\), append
\(T^{\oplus N}\) with value \(\beta N d(T)\), permute and move
the generating steps to the additional list. We obtain
\(s-NH_*\) on \(K^{\oplus N}\oplus I^{\oplus N}\) at \(\beta\).
Write \(X_N=X^{\oplus N}\) grouped by the two parts.
For any value \(w\) attainable on \(K(X_N)\oplus P(X_N)\)
and integer \(L\ge1\), we obtain on \(X_N^{\oplus L}\)
the value
\[
 \beta d(X_N)+(L-1)w+L D(P,X_N).
\]
To verify this with arbitrary interactions in the
elimination attaining \(w\), put
\[
 A=P(X_N),\qquad B=K(X_N),\qquad D=D(P,X_N).
\]
 We claim that
\(X_N^{\oplus h}\oplus A\) admits the value
\[
 \beta d(A)+h(w+D),\qquad 0\le h<L .
\]
Start at \(h=0\) with the trivial elimination. At the next
step project
\[
 X_N^{\oplus h}\oplus X_N\oplus A
   \longrightarrow X_N^{\oplus h}\oplus A
\]
by retaining the first \(h\) factors, applying \(P\) on
the next one and forgetting the last one. Its kernel part
is \(B\oplus A\) and its index is \(D\), by the integral
product formula. The first composition rule uses the
entire elimination attaining \(w\) on the kernel side
and the inductive one on the projection side.

Any
additional generating steps of the two eliminations are
assigned to their respective sides by zero and identity
projection. Their heights therefore subtract unchanged.
This proves the claim even if the elimination for
\(B\oplus A\) mixes these two sets of coordinates.
In the last step project \(X_N^{\oplus L}\) onto
\(X_N^{\oplus(L-1)}\oplus A\), this time with kernel
part \(B\) alone. Add \(\beta d(B)+D\) and use
\(d(A)+d(B)=d(X_N)\).

Apply the second rule with \(NL\) copies of \(g\) to return
to \(S^{\oplus NL}\) at \(\alpha\). All local terms and coordinate
penalties add over the copies. Subtracting \(\alpha NLd(S)\)
from the new attainable value gives
\begin{align*}
 &\beta N d(S)+(L-1)(s-NH_*)+
 NL\big(D(P,X)+D(g,S)-L(g)\big)-\alpha NLd(S)\\
 &\qquad=(L-1)(s-\beta N d(S))+NL(V-H_*)+NH_* .
\end{align*}
Starting with one trivial value and iterating \(k\) times,
with initial weight \(-k\log R\) and final weight zero, gives
\[
 B_S\ge (V-H_*)\sum_{j=0}^{k-1}(1-1/L)^j
\]
after division by \(L^k\) and discarding nonnegative terms.
For \(L=2k\), Bernoulli's inequality bounds each summand
below by \(1-j/(2k)\ge1/2\). A positive \(V-H_*\) is
therefore impossible. This proves \eqref{cycbound11}.

\paragraph*{\normalfont\itshape Simultaneous solution of the inequalities.}
We solve the finite subsystems defining the degree in
Section~\ref{locallength} and then pass to their common solution.

\begin{inputclaim}[Existence of an invariant arithmetic degree]\label{res:deginj11}
Assume \eqref{coldeg11} and the integral model of this subsection.
There is an invariant real function \(f\) on admissible objects,
independent of coordinate permutations, such that
\begin{align}
 f(S)&\le0,\qquad f(U)\ge-H(d(U))\quad(U\in\mathcal U),\nonumber\\
 f(S\oplus T)&=f(S)+f(T),\nonumber\\
 f(gS)-f(S)&\ge D(g,S)-d(S)\log R-L(g),\label{deginj11}\\
 f(P(S))+f(K(S))-f(S)&\ge D(P,S)-r_S\log2,\label{degcut11}
\end{align}
where \(r_S\) is the ambient number of coordinates of \(S\),
and \eqref{deginj11} uses injective \(g\) as above. We can
set \(R=\max(1,\max|g_{ji}|)\). If the source has no
coordinates then its dimension is zero.
\end{inputclaim}
\begin{proof}
In a finite subsystem write each equality
as two inequalities and let \(Af\ge b\) be the resulting system.
By Farkas's lemma~\cite{Farkas}, in the form
of~\cite[Corollary~7.1e]{Schrijver} applied to \(-Af\le-b\),
\[
 \{f:Af\ge b\}=\varnothing
 \quad\Longleftrightarrow\quad
 \exists\,y\ge0:\quad y^{\mathsf T}A=0,\quad y^{\mathsf T}b>0 .
\]
Suppose for a contradiction that the system is infeasible.
Then \(b\notin C=\operatorname{im} A-\mathbb R_{\ge0}^s\),
where \(s\) is the number of inequalities. We recall the
separation argument for the forward implication.

The latter cone is closed since it is generated by the
columns of \(A\), their negatives and the negative coordinate
vectors. A nonnegative representation may be reduced to an
independent subset by subtracting a dependence, with its sign
chosen to have a positive entry, until a coefficient vanishes.

There are finitely many such independent subsets and each
spans a closed simplicial cone. Write \(u\) for the nearest
point of \(C\) to \(b\)
and \(y=b-u\). Minimizing on each segment \([u,z]\subset C\)
gives \(y^{\mathsf T}(z-u)\le0\). Taking \(z=0,2u\) yields
\(y^{\mathsf T}u=0\). Since \(C\) contains the negative coordinate
vectors and both signs of each column of \(A\),
\[
 y\ge0,\qquad y^{\mathsf T}A=0,\qquad
 y^{\mathsf T}b=\|y\|^2>0 .
\]
On the positive support of \(y\) the null equations have integer coefficients, so
rational elimination gives a rational basis of their solutions.

Approximate the coefficients in this basis closely enough to
retain positivity on the support and on \(b\), then clear
denominators. Thus one can use integer multiplicities.

Take that many copies of the covectors. Each matrix covector represents
a transition \(S\to I\oplus K\) as in \eqref{cycle11}.
For \eqref{deginj11} project onto all target coordinates.
For \eqref{degcut11} take the identity matrix, whose penalty
is \(r_S\log2\). The transitions combine into one by direct
sum after putting all projected coordinates first.

To use
a common entry bound take a common multiple \(R_*\) of their
bounds and multiply each matrix by \(q=R_*/R\).
This does not change the rational image or the covector counts.
Locally put \(A=(gS)_l\), \(B=gS_l\), and write

\[
 q=l^a u,\qquad a=v_l(q),\qquad l\nmid u.
\]

Section \ref{pure179} gives \(uB=B\), \(qB=T_a B\).
In particular \(qB\le T_a A\le A\), and
\[
 [A:qB]_l=[A:T_a A]_l+[T_a A:T_a B]_l
          =a\,d(gS)+[A:B]_l
\]
by purity of \(A\), \eqref{bridge191eq} and invariance
of length under simultaneous translation. Summing yields
\[
 D(qg,S)=D(g,S)+\sum_l(\log l)v_l(q)d(gS)
        =D(g,S)+d(S)\log q,
\]
since \(g\) is injective. The additional term is cancelled
by replacing \(d(S)\log R\) by \(d(S)\log R_*\) in the
penalty, while \(P(gS)\) and its defect are unchanged.
Thus the increment
\(V\) is the sum of the increments, with the empty sum represented
by the empty transition.

The generating lower bounds contribute a list \(U_j\) and
height \(H_*\). The nonpositivity equations contribute \(T\) on
the right of \eqref{cycle11}. Each direct sum equality in
either direction contributes objects to the two sides that
are coordinate permutations of one another after concatenation.
Since the formal coefficients cancel, the resulting equality
has the form
\[
 (I\oplus K)\oplus\bigoplus_j U_j\oplus C
 \ \simeq\ S\oplus T\oplus C ,
\]
where \(\simeq\) here denotes coordinate permutation.
To remove the common \(C\), repeat the equality \(k\) times
using the same \(C\) successively. Append the identity
transition on \(C\) just once to the \(k\) copies of the
matrix transition. Formula \eqref{cycbound11} gives
\(kV-r_C\log2\le kH_*\). Divide by \(k\) and let it tend
to infinity. This contradicts the positive right side
\(V-H_*\) of the putative combination.

For each \(S\), finitely many of the inequalities imply a
finite lower bound \(b_S\) on \(f(S)\). This follows by
induction on expressions, starting at the generating bounds,
adding under sums and using \eqref{deginj11} for injections.
In \eqref{degcut11} drop the other output by nonpositivity
to bound either one.

The empty object has value zero by additivity.
By Tychonoff's theorem~\cite[Theorem~4.42]{Folland},
\(\prod_S[b_S,0]\) is compact.
The closed conditions have the finite intersection property.
Indeed, for each finite subsystem include the finite derivations
of the bounds on all its variables before solving it.
Compactness gives a simultaneous solution.

Finally the group of local permutations of \(\Omega\) is
locally finite. Any finite set acts on the union of its
finite coordinate sets. It preserves all equations of the system
as a family, since it preserves dimensions, local indices,
matrix operations and the generating class.

The solution
set is compact and convex. Averaging a solution over the
finite subgroup generated by any finite list gives a solution
fixed by that list. Compactness applied to the fixed sets
gives an invariant solution. Set \(\deg S=f(S)\).
In particular \(\deg0=\deg1=0\) for the one-coordinate
zero and full objects by the endpoint values of \(H\).

This proves the degree properties used for \eqref{deg11}
from \eqref{coldeg11} and the integral model.
\end{proof}

\subsection{The residue arrays and their entropy modulus}\label{array11}
We bound changes in the residue arrays for Section~\ref{degcons11} by a
modulus that is uniform in the number of coordinates.

We now connect the weight function construction to the arrays of
Section \ref{liftsec11}. We use the single-interval properties
of Section \ref{profcont11}, including invariance under
multiplication of the argument by a unit.
In this subsection \(n=d\). Put
\[
 I_i=(L_i,U_i),\qquad \alpha_*=\sum_{i<K}L_i\mathbf1_{I_i},
 \qquad \gamma(u)=u\mathbf1_{\cup_i I_i}(u).
\]
The intervals lie in \(V\) by the bounds on \(p,L\).
For a uniform tuple set
\begin{align*}
 \mathcal C_p(E,c)&=\mathop{\boxplus}_{\alpha,i,j}
 c_{\alpha i j}G_{j+1}^{\mathbf1_{I_i}}(E_\alpha),\\
 \mathcal F_p(E,a)&=\mathop{\boxplus}_{\alpha,j}
 a_{\alpha j}G_{j+1}^{\alpha_*}(E_\alpha),&
 \mathcal G_p(E,a)&=\mathop{\boxplus}_{\alpha,j}
 a_{\alpha j}G_{j+1}^{\gamma}(E_\alpha).
\end{align*}
These sums, their regroupings, equivariance and restriction
to the active coordinates follow from Section \ref{profcont11}.
Dependence only on the requisite residues holds separately
for every term. Their weights have mean zero by
\eqref{orthcore11} tested against constants. Their Gram
rules follow from
\[
 (\mathbf1_{I_i},\mathbf1_{I_{i'}})_\mu
 =h\mathbf1_{i=i'},\qquad
 \|\alpha_*\|_\mu^2=\kappa,\qquad \|\gamma\|_\mu^2=\kappa'.
\]
Since \(0\le\gamma-\alpha_*\le\eta_0 R_0\) on the union
and both vanish elsewhere,
\begin{align*}
 d(\mathcal G_p(E,a),\mathcal F_p(E,a))^2
 &=\|\gamma-\alpha_*\|_\mu^2
 \sum_{\alpha,j,j'}a_{\alpha j}a_{\alpha j'}(1+\min(j,j'))\\
 &\le Kh(\eta_0 R_0)^2 d\left(\sum_{\alpha,j}a_{\alpha j}\right)^2 .
\end{align*}
The module construction of Sections \ref{finmod11}--\ref{equiv11}
applies to \(\gamma\), with \(\lambda=R_0\).
The projective computation uses the small-interval estimates
of Section \ref{generic11} separately.

\paragraph*{\normalfont\itshape Shears of weighted arrays.}
We calculate the variation of a weighted array under the shears of
Section~\ref{retract11}.

For two distinct coordinates \(A,B\), at one interval write
\(a_j,b_j\) for the respective nonnegative coefficients.
Suppose for \(r\in\{0,1\}\)
\[
 \sum_{j\ge m+r}a_j\le\sum_{k\ge m}b_k\qquad(m\ge0).
\]
Process \(j\ge r\) in decreasing order. For each \(j\)
allocate \(a_j\) among the unused amounts of \(b_k\) with
\(k\ge j-r\). The available amount is
\(\sum_{k\ge j-r}b_k-\sum_{l>j}a_l\ge a_j\), so successive
minima suffice. Denote the portions by \(c_{jk}\). For each
portion the flags of lengths \(j+1,k+1\), both scaled by
\(c_{jk}\), have invariant sum under \(A\mapsto A+p^r zB\)
by Section \ref{finmod11}.

The unallocated \(b_k\) do not
change, and for \(j<r\) the argument itself is unchanged
modulo \(p^{j+1}\). Regrouping before and after this operation
is allowed because both tuples are uniform. This proves the
array assertion by treating each interval separately,
and the same proof works for a common general weight function. Unit
multiplication on \(A\) can be performed first.

\paragraph*{\normalfont\itshape The modulus.}
Let \(X(E)=G_{j+1}^{\mathbf1_{I_i}}(E)\). We first verify \(X\preceq T\) on
uniform variables of length \(n\). By \eqref{lenint11}
(Section~\ref{sub46part1}) one has \(X\preceq G_n^{\mathbf1_{I_i}}\).

In \eqref{entropyrem11} split \(\mathbf1_V\) into the
indicator of \(I_i\) and its complement in \(V\). This
expresses \(T(B)\) as \(G_n^{\mathbf1_{I_i}}(B)\) plus
a remainder in the same additive cone. Add the remainder
on both sides of the shear identity. The independent
addition rule justifies regrouping, since both \(A\) and
\(A+B\) are independent of \(B\).

We use the entropy geometry for local variables
\[
 \|T(A)\|^2=\operatorname{Ent}(A),\qquad
 \langle T(A),T(A,B)\rangle=\operatorname{Ent}(A).
\]
These identities give
\(d(T(A),T(A,B))^2=\operatorname{Ent}(A,B)-\operatorname{Ent}(A)\).
For two uniform variables \(E,E'\), take a fresh uniform
\(D\) independent of the pair and set \(D'=D+E-E'\).
Then \(D'\) is also uniform independent of the pair by
conditioning. The bijection \((D,D')\leftrightarrow(D,E-E')\)
and independence give
\[
 d(T(D),T(D'))\le2\sqrt{\operatorname{Ent}(E-E')}.
\]
Add \(T(D)\) to both flags without changing their distance.
Use \(X\preceq T\) to change \(E\) to \(E+D\), replace \(T(D)\)
on that side by \(T(D')\), and use \(E+D=E'+D'\) to change
back to \(E'\). Replacing \(T(D')\) by \(T(D)\) contributes the
same upper bound again by contraction. Thus
\[
 d(X(E),X(E'))\le2d(T(D),T(D'))
 \le4\sqrt{\operatorname{Ent}(E-E')},
\]
as required in \eqref{entmod11}.

\section{Induction on intervals and the height of evaluation}\label{topic23}
The construction in Section~\ref{liftsec11} reduces to two estimates on one
interval. We split long intervals and bound the height introduced when the
interpolation polynomial is evaluated at an integer.

\subsection{The two inductions for a single interval}\label{rec50}
In this subsection we formulate the two inductions needed for the single
interval estimate of Section~\ref{liftsec11}.

Fix \(i\) in Section \ref{liftsec11}, put \(n=d,\ \ell=l_i\), and write
\[
 a=L_i,\quad b=U_i,\quad \sigma_0=(1+3/\sqrt t)ah,\quad
 u=t^{-5}/\sqrt t,\quad W=\ell^{256},
\]
\[ B=2\log J+4,
 \qquad \Delta=\log\lceil J^{10(n+4)+20}\rceil .
\]
We have
\[
 20\le\Delta\le(10n+61)t,\quad t^{b_0-1}\le\ell,\quad
 \ell^{530}\le J,\quad 0<\sigma_0\le\ell,\quad 5B^n\le\sqrt t.
\]
Indeed \(\log J\le t\) follows from the last inequality for \(n\ge1\).
Set \(G_0(E)=0,\ G_j(E)=C_{pi,j-1}(E)\) for \(1\le j\le n\),
suppressing \(p\). Write \(U_z\) for the uniform law on the integers
of absolute value at most \(\lfloor e^z\rfloor\).
Let \(\mathcal L_j(z,e,D)\) mean the following statement.
For every locally constant integer variable \(V\) with
\(\sup_A|\Pr(V\in A)-U_z(A)|\le J^{-5}\) there exists an admissible
finite centered rational filtration \(y\) with
\[
 |{\rm weights}(y)|\le t+1,\quad \mathcal D(y)\le D,
 \quad
 \operatorname{dist}(\operatorname{red}_p y,G_j(E))\le e
\]
for all but at most \(e|\mathcal P_0|\) primes and, at each retained
prime, simultaneously for every uniform \(E\bmod p^n\) differing
from \(V\bmod p^n\) with probability at most \(J^{-4}\).
In particular both bounds
increase monotonically with \(e\).

\begin{lemma}\label{sizeprop50}
The two implications below suffice for
\eqref{intervalheight11} and \eqref{intervalred11}.
\begin{align}
 &\Delta\le z\le30\Delta,\quad 0\le j\le n
 \quad\Longrightarrow\quad\mathcal L_j(z,2t^{-6},W).
 \label{start50}\\
 &30\Delta\le z\le2J,\quad 0\le j<n,\qquad Q=\lfloor e^{z/2}\rfloor,
 \quad e_\nu\le t^{-5},\quad D_\nu\le J^2/2,\notag\\
 &\mathcal L_{j+1}(z/2+\Delta,e_1,D_1),\quad
 \mathcal L_j(z-\log Q,e_2,D_2)\notag\\
 &\qquad\Longrightarrow
 \mathcal L_{j+1}(z,e_1+e_2+4u,D_1+D_2+\sigma_0\log Q+\ell^{219}).
 \label{step50}
\end{align}
\end{lemma}
\begin{proof}
We prove for \(10\Delta\le z\le2J\)
\begin{equation}\label{budget50}
 \mathcal L_j(z,(5B^j-4)u,\sigma_0 jz+(2B^j-1)W).
\end{equation}
All bounds here are admissible as recursive inputs, since
\[
 (5B^j-4)u\le t^{-5},\qquad
 (2B^j-1)W\le t\ell^{256}\le J,\qquad
 (2n\ell+1)J\le J^2/2 .
\]
At \(j=0\) use the zero filtration. Assume \eqref{budget50} at \(j<n\).
For \(0\le r\le\lfloor B-1\rfloor\) impose the additional bound
\(z\le30\Delta(5/3)^r\). At length \(j+1\) we claim bounds
\[
 e(r)=(1+5rB^j)u,\qquad
 D(r,z)=\sigma_0(j+1)z+(1+2rB^j)W .
\]
Since \((B-r)B^j\ge1\),
\[
 1+5rB^j\le5B^{j+1}-4,\qquad 1+2rB^j\le2B^{j+1}-1 ,
\]
as required in \eqref{budget50} at \(j+1\).
For \(z\le30\Delta\) use \eqref{start50} and \(2t^{-6}\le u\).
Otherwise \(r\ge1\), and \(z/2-1\le\log Q\le z/2\) gives
\[
 10\Delta\le z_1=z/2+\Delta\le3z/5,\qquad
 10\Delta\le z_2=z-\log Q\le3z/5 .
\]
Apply the inner induction at \(r-1,z_1\) and the outer induction at
\(j,z_2\). The errors in \eqref{step50} add to
\(e(r-1)+(5B^j-4)u+4u=e(r)\). For the height put
\(\delta=z/2-\log Q\), so \(0\le\delta\le1\).
Then \(z_2=z/2+\delta\), and
\begin{align*}
 (j+1)z_1+jz_2+\log Q
 &= (j+1)z+(j+1)\Delta+(j-1)\delta\\
 &\le (j+1)z+n(\Delta+1),\\
 \sigma_0 n(\Delta+1)+\ell^{219}
 &\le\ell n(10n+62)t+\ell^{219}\le W .
\end{align*}
For the last inequality use \(10n+62\le t,\ n\le t\)
and \(\ell\ge t^2\), so the first term is at most
\(\ell^3\). The remaining bound is exactly one \(W\), since
\[
 1+2(r-1)B^j+2B^j-1=2rB^j .
\]
Consequently
\[
 D(r-1,z_1)+\sigma_0 jz_2+(2B^j-1)W+\sigma_0\log Q+\ell^{219}
 \le D(r,z).
\]
This proves the inner induction. Since \(\log(5/3)>1/2\) and
\(\lfloor B-1\rfloor\ge2\log J\), the last range contains \(2J\).
Finally \(z\in\mathcal S\ \Longrightarrow\ z\ge C_0t\ge10\Delta\).
Use the canonical variable and length \(j+1\) in \eqref{budget50}.
This even gives radius \(t+1\) and distance \(t^{-5}\).
\end{proof}

\subsection{Splitting a long interval and recovering one variable}\label{couple51}
We divide a long interval into shorter intervals and recover the
one-variable estimate of Section~\ref{rec50} by projection.

We prove the probabilistic and projection parts. Use the notation of \eqref{step50}.
Set \(D_*=\exp\Delta,\ H=e^{z/2},\ M=\lfloor H^2\rfloor\)
and take independent uniform integer variables
\[
 X\in[-A,A],\quad Y\in[-B',B'],\qquad
 A=\lfloor HD_*\rfloor,\quad B'=\lfloor H^2/Q\rfloor,\quad
 Z=X+QY .
\]
Thus \(H\ge D_*^{15},\ H/2\le Q\le H,\ H-1\le B'\le2H\).
For \(m=p^n,\ p\in\mathcal P_0\) we have
\(m\le J^{11n}\) and, more precisely,
\[
 m\le2^nJ^{10n}\le J^{10n+1}\le D_*J^{-59},
\]
since \(n\log2\le\log J\).

\paragraph*{\normalfont\itshape Counting the fibers.}
We count the preimages needed to compare the long and short intervals in
Section~\ref{rec50}.

For an integer \(w\), the fiber \(Z=w\) consists of the integers
\(y\in[-B',B']\cap[(w-A)/Q,(w+A)/Q]\), each of equal mass.
Write \(N_w\) for their number. For \(|w|\le QB'-A\),
\[
 |N_w-(2A+1)/Q|\le1,\qquad N_w\ge D_*.
\]
The first estimate counts one congruence class in \(2A+1\)
consecutive integers. The upper bound \(N_w\le(2A+1)/Q+1\)
holds everywhere and \(N_w=0\) for \(|w|>QB'+A\).
On the inner interval the sum of absolute errors in approximating
\(\Pr(Z=w)\) by \(1/[Q(2B'+1)]\) is at most \(Q/(2A+1)\).
The sum of errors in replacing the latter by \(1/(2M+1)\)
there is at most \((3Q+1)/[Q(2B'+1)]\), since \(0\le M-QB'<Q\).
Outside, the two probability laws together have mass at most
\[
 (4A+2Q+4)
 \left(\frac{2}{Q(2B'+1)}+\frac{1}{2M+1}\right)
 \le 100D_*/H .
\]
Consequently the discrepancy of \(Z\) from \(U_z\) is at most
\(2/D_*+100D_*/H\le J^{-5}\).
On each inner fiber keep \(Y\bmod m\) on full blocks of \(m\)
successive values, resampling uniformly on the remainder.
Resample on every outer fiber. The result \(E_2\) is uniform
conditional on \(Z\), and
\[
 \Pr(E_2\ne Y\bmod m)\le m/D_*+100D_*/H\le J^{-5}.
\]
For any local \(V\) of discrepancy at most \(J^{-5}\) at size
\(z\ge\Delta\), its reduction modulo \(m\) has discrepancy
at most \(J^{-5}+m/e^z\le2J^{-5}\) from uniform by the same
block count. Two rational finite laws \(r,s\) can be coupled
with mismatch \(\sup_C|r(C)-s(C)|\). Retain the common masses
\(\min(r_i,s_i)\) on the diagonal and distribute the residual
mass by the product of the two residual laws divided by their
common total if positive. These rational conditional probabilities
are realized on a fresh finite coordinate.

Apply this to \(Z\bmod m\), using randomness independent of
\((Z,E_2)\), to get \(E_0\) uniform within \(2J^{-5}\) of
\(Z\bmod m\) and with \(E_2\) independent of \((Z,E_0)\).
Then
\begin{equation}\label{joint51}
 E_1=E_0-QE_2,\qquad (E_1,E_2)\text{ uniform},\qquad
 \Pr((E_1,E_2)\ne(X,Y)\bmod m)\le3J^{-5}.
\end{equation}
For each integer \(|v|\le\ell\), translating \(X\) cyclically by
\(vY\) on its interval defines a permutation \(g_v\) with
\[
 \Pr(g_v(X,Y)\ne(X+vY,Y))\le\ell B'/(2A+1)\le J^{-5}.
\]
Here the canonical \(X,Y\) are single, distinct uniform coordinates.
It follows that \(g_v^{-1}(E_1+vE_2,E_2)\) agrees with
\((X,Y)\bmod m\) except on mass at most \(4J^{-5}\). In
particular all these variables are permissible tests of the
same two lifts at a good prime. The prime exceptions need only
be counted once.

\paragraph*{\normalfont\itshape Projecting the residue flag.}

\begin{lemma}[Continuity under a change of residue variable]\label{res:mod51}
For uniform residues \(E,E'\bmod m\), put
\(\delta=\Pr(E\ne E')\le5J^{-4}\). Interpret the bound at zero
by \(\lim_{u\downarrow0}u\log(em/u)=0\). Then
\begin{equation}\label{mod51}
 d(G_k(E),G_k(E'))\le4\sqrt{\delta\log(em/\delta)}
 \le\ell^{-2}\qquad(0\le k\le n).
\end{equation}
\end{lemma}
\begin{proof}
Let \(B=\mathbf1_{E\ne E'}\). With \(e=\exp(1)\),
\begin{align*}
 \operatorname{Ent}(E-E')&=\operatorname{Ent}(B)+\operatorname{Ent}(E-E'\mid B)\\
 &\le-\delta\log\delta-(1-\delta)\log(1-\delta)+\delta\log m\\
 &\le\delta\log(em/\delta)\le5J^{-4}(1+\log m+4\log J)\le5J^{-3}.
\end{align*}
Here \(u\log(em/u)\) increases on \([0,m]\). Apply \eqref{entmod11}
(Section~\ref{sub27part3}) and \(4\sqrt5 J^{-3/2}\le\ell^{-2}\)
since \(J\ge\ell^{530}\).
\end{proof}

By \eqref{orthcore11} and the independent addition formula,
\[
 P_{(Z,E_0)}(G_{j+1}(E_0)\boxplus G_j(E_2))=G_{j+1}(E_0).
\]
For the projection onto \(Z\) itself we can argue directly.
For all \(y\in C_Z\),
\[
 d(G_{j+1}(E_0)\boxplus G_j(E_2),y)^2
 =\|G_j(E_2)\|^2+d(G_{j+1}(E_0),y)^2 .
\]
Their minimizers thus agree. To bound \(d(P_ZG_{j+1}(E_0),G_{j+1}(E_0))\),
every \(g\) fixing \(Z\) moves \(E_0\) on mass at most \(4J^{-5}\).
The orbit is in the closed ball of radius \(\ell^{-2}\)
about \(G_{j+1}(E_0)\) by \eqref{mod51} of Lemma~\ref{res:mod51}. This ball is convex
by \eqref{convexflag11}, so it contains the closed convex hull
of the orbit.

The hull contains the projection.
Indeed projection of the fixed point \(P_ZG_{j+1}(E_0)\) onto
that hull is fixed by equivariance and is no farther from
\(G_{j+1}(E_0)\) by nonexpansion. Uniqueness proves membership.
With
\(f_v=G_{j+1}(E_1+vE_2)\boxplus G_j(E_2)\) this proves
\begin{equation}\label{remove51}
 d(P_Zf_Q,G_{j+1}(E))\le2\ell^{-2}
\end{equation}
for every admissible test \(E\) of \(Z\), by one more use of
\eqref{mod51}.

\paragraph*{\normalfont\itshape Changing the representative of a law.}
We check that the bounds of Section~\ref{rec50} are unchanged by the choice
of representative.

For arbitrary \(V\) in the definition of \(\mathcal L_{j+1}\),
the laws of \(V,Z\) differ by at most \(2J^{-5}\).
Realize the preceding optimal coupling by a permutation \(g\)
with \(\Pr(gZ\ne V)\le2J^{-5}\). In fact arrange the desired
joint counts with \(V\) on a finite enlargement, then match
the fibers of \(Z\) with those of the new copy.

For an admissible
test \(E\) of \(V\), \(g^{-1}E\) and \(E_0\) differ on mass
at most \(J^{-4}+4J^{-5}\). Thus a rational lift for \(Z\)
can be moved by \(g\) with no increase of degree height, radius
or exceptional fraction, and distance loss at most \(\ell^{-2}\)
by testing first at \(E_0\). This argument uses equivariance
of reduction and the isometry of the residue inclusion.

\subsection{Rational addition, projection and clipping}\label{avg52}
We approximate addition and projection by rational operations, keeping the
representatives in the range of Section~\ref{couple51}.

We give the estimates in the range
needed here. We use the degree and reduction laws of Sections
\ref{sum11} and \ref{liftsec11}. Write \(\bar x_p\) for reduction
and regard the smaller residue space as embedded isometrically,
equivariantly and compatibly with flag operations in the larger one.
In particular all distances and convex combinations inside the
smaller space are unchanged there.

\paragraph*{\normalfont\itshape Approximating a sum.}
We approximate the summands of Section~\ref{couple51} on a common rational
space.

Let \(1\le c\le6\) be integral. Suppose \(x,y\) are finite
admissible centered flags of radii \(R_x,R_y\le2\ell^c\) and
\(\mathcal D\)-heights at most \(4J^2\) each. Put \(M=\lceil\ell^{6c+5}\rceil\).
There exists a finite admissible centered \(z\) satisfying
\begin{align}
 R_z&\le R_x+R_y+4/M,\qquad
 \mathcal D(z)\le\mathcal D(x)+\mathcal D(y)+\ell^{8c+7},
 \label{roundsum52}\\
 d(z,x\boxplus y)&\le 4/M,\qquad
 d(\bar z_p,\bar x_p\boxplus\bar y_p)\le 5/M
 \quad\text{outside at most }J^6\text{ primes}.\notag
\end{align}
Indeed round \(Mx,My\) separately as in Section \ref{liftsec11},
take their sum, divide by \(M\) and subtract its mean. The integral
inputs have range \(R\le3M\ell^c\le J^{1/4}\) and height at most
\(4MJ^2\le J^3\). Thus \eqref{boxsum11} contributes at most
\(32R^2/M\le288M\ell^{2c}\le\ell^{8c+7}\) extra.
Translation of weights leaves height unchanged since the whole
object has degree zero.

Each rounding contributes at most \(1/M\)
in distance and in the absolute value of the mean. Section
\ref{sum11} bounds the additional reduction error by \(1/M\).
For later use, when \(R_x,R_y\le t+1\), take \(M=\lceil\ell^2\rceil\)
instead. Then \(R\le M(t+2)\) and the extra height is
\(32M(t+2)^2\le\ell^5\), with both errors at most \(\ell^{-1}\).

All these bounds hold for any choice of the two flags before
the exceptional primes are removed.

\paragraph*{\normalfont\itshape A finite approximation to a projection.}
We replace the projection in Section~\ref{couple51} by a finite operation
with controlled error.

For the same \(c\), suppose \(v\) is finite admissible centered
of radius \(R\le\ell^c\), height \(D\le2J^2\). For any local
variable \(Z\) and any family of residue flags \(u_p\), there is
a finite admissible centered \(w\) such that
\begin{align}
 R_w&\le R+1,\quad \mathcal D(w)\le D+\ell^{13c+11},\qquad
 d(w,P_Zv)\le\ell^{-c},\label{proj52}\\
 d(\bar w_p,P_Z u_p)&\le d(\bar v_p,u_p)+\ell^{-c}
 \quad\text{outside a fraction at most }\ell^{-c}.\notag
\end{align}
Here \(P_Zu_p\) is computed inside the residue space containing
\(u_p\). It suffices to take this smaller space when available.

To prove this, exhaust the stabilizer of \(Z\) by the finite
groups preserving \(Z\) on increasing finite coordinate sets.
The projections \(P_i x\) onto their fixed sets tend to \(P_Z x\).
In fact for \(i\le j\) the projection inequality gives
\(d(P_i x,P_j x)^2\le d(x,P_j x)^2-d(x,P_i x)^2\).

The increasing squared distances are bounded by \(\|x\|^2\).
The limit of the projections is fixed by the union and minimizes
distance there. Choose one finite group \(S\) with errors at most
\(\ell^{-c}/8\) for \(v\) and every \(u_p\), a finite list.

For a flag \(x\), let \(b=P_Sx\) and \(F(y)=|S|^{-1}\sum_{g\in S}
d(y,gx)^2\). The minimum of \(F\) is attained at \(b\).
Indeed the midpoint inequality \eqref{convexflag11} makes a
minimizing sequence Cauchy and the unique minimizer is fixed by
\(S\). On the fixed set \(F(y)=d(y,x)^2\). Along the segment
from \(b\) to \(y\) at parameter \(s>0\) we therefore have
\[
 F(b)\le(1-s)F(b)+sF(y)-s(1-s)d(b,y)^2,
 \qquad F(y)\ge F(b)+d(b,y)^2
\]
by letting \(s\downarrow0\).
Choose independent uniform \(g_1,\ldots,g_N\in S\),
\(N=\lceil\ell^{5c+2}\rceil\), and let
\[
 m_1=g_1x,\qquad m_i=((i-1)/i)m_{i-1}\boxplus i^{-1}g_i x .
\]
Conditioning on the first \(i-1\) choices and using the segment
inequality gives
\[
 \mathbb E[d(m_i,b)^2\mid g_1,\ldots,g_{i-1}]
 \le(1-1/i)^2d(m_{i-1},b)^2+i^{-2}F(b).
\]
Multiplication by \(i^2\) and summation bound the expectation by
\(F(b)/N\le\|x\|^2/N\).

Use the same choices for \(v\) and all \(\bar v_p\) in the full
spaces. Each squared error has expectation at most
\(\ell^{-3c-2}\), since reduction preserves the marginal law.
Choose a tuple for which the rational squared error plus the
average residue squared error is at most \(2\ell^{-3c-2}\).
Thus both errors in distance are at most \(\ell^{-c}/4\)
outside a fraction at most \(32\ell^{-c-2}\) of primes.
Moreover
\[
 d(P_S\bar v_p,P_Su_p)\le d(\bar v_p,u_p).
\]
The projection of \(u_p\) in the full space equals its internal
projection. Indeed projection onto the closed convex embedded
space commutes with \(S\) and cannot increase distance to \(u_p\).

Implement this tuple rationally by \eqref{roundsum52} at every
step, using the preceding rational output in the first summand.
The radius is at most \(R+4N/M\), the height at most
\(D+N\ell^{8c+7}\le D+\ell^{13c+11}\), by induction using
homogeneity and invariance under the permutations. In particular
the required bounds \(2\ell^c,4J^2\) hold throughout.
Contraction bounds the two accumulated distance errors by
\(5N/M\le\ell^{-c}/4\) off at most \(NJ^6\) primes. Since
\[
 32\ell^{-c-2}+NJ^6/|\mathcal P_0|\le\ell^{-c},
\]
the triangle inequality proves \eqref{proj52}.

\paragraph*{\normalfont\itshape Restoring the range.}
We truncate the representatives to the interval prescribed in
Section~\ref{couple51}.

For a centered target \(x\) with normal law of variance at most
one, its clipping \(x_t\) to \([-t,t]\) satisfies
\[
 d(x,x_t)^2\le 2\int_t^\infty s^2 e^{-s^2/2}\,ds
 \le 2(t+1/t)e^{-t^2/2}\le\ell^{-4}.
\]
The first bound follows by scaling a standard normal, the second
by integration by parts, the last from \(b_0\le t\),
\(\log\ell\le b_0\log t\) and \(t\ge10^6\).
For a finite centered \(w\) with \(d(\bar w_p,x)\le e'\le1/2\)
at a retained prime, clipping and then subtracting the mean gives
\(w'\) with
\[
 d(\bar w'_p,x)\le e'+\ell^{-2},\qquad R_{w'}\le t+1,\qquad
 \mathcal D(w')\le\mathcal D(w).
\]
Indeed clipping contracts distance by applying the scalar map in
the two-flag array. Centering subtracts the squared mean from
squared distance to a centered target. The absolute clipped mean
is bounded by \(e'+\ell^{-2}\) at any one retained prime, hence
also over the rationals. Clipping deletes two tails of the
nonnegative integrand \(-\deg w(s)\). These arguments apply to
\(G_k\) since its variance is \(kh\le n/t^2\le1\).

\subsubsection{The consequence for the long interval}\label{sub52part4}
We apply the three approximations to the long interval of
Section~\ref{couple51}.

Suppose the two lifts in \eqref{step50} give a finite admissible
centered flag \(v\) of radius \(\ell^4\) or less satisfying
\begin{align}
 \mathcal D(v)&\le D_1+D_2+\sigma_0\log Q+\ell^{21},\label{line52}\\
 d(\bar v_p,f_Q)&\le e_1+e_2+\tfrac72u
 \quad\text{outside a fraction }e_1+e_2+3/\ell .\notag
\end{align}
The height is at most \(2J^2\) by \(\log Q\le J\).
Apply \eqref{proj52} at \(c=4\) to \(Z,f_Q\), then
\eqref{remove51}, clipping and the change of representative
of Section \ref{couple51}. The exceptional fraction and distance
are bounded respectively by
\[
 e_1+e_2+3/\ell+\ell^{-4},\qquad
 e_1+e_2+\tfrac72u+\ell^{-4}+4\ell^{-2}.
\]
Both are at most \(e_1+e_2+4u\) and less than \(1/2\).
The two additive height errors satisfy
\(\ell^{21}+\ell^{63}\le\ell^{219}\).
This deduces \eqref{step50} from \eqref{line52}, proved in
Section~\ref{height54} and applied in Lemma~\ref{single256}.

\subsection{Interpolation with two full weights and half weights}\label{line53}
We compare two weighted interpolation problems for Section~\ref{avg52}.
Equality of the leading terms bounds the norm deficit.

Here we give the estimates. We use the interval formula \eqref{elementarypair11}.
It is enough to evaluate away from the nodes. We are free to
discard the primes where \(Q\) collides with a node and choose
the auxiliary nodes after fixing the prime. Put
\[
 k=\lceil t^7\rceil,\quad W_1=k/2,\quad T=2+W_1,\quad
 M=\{0,-1,\ldots,-k-1\},\]\[
 c_0=c_{-1}=1,\quad c_v=1/2\ (v\in M\setminus\{0,-1\}).
\]
For \(s\notin M\) set
\[
 q_v=af_v,\quad \nu=a\sqrt{(2j+1)h},\quad
 A=a(b-a),\quad B_1=\sqrt{b^2-a^2},\quad
 H_s=\mathcal I_s((c_vq_v)_{v\in M}).
\]
The flags \(f_v\) of Section \ref{couple51} depend only on the
residue of \(v\) modulo \(p\) by the shear rule. We have
\[
 a/(2t)\le\nu\le a,\quad \|q_v\|=\nu,\qquad
 0\le A-a^2h\le a^2t^{-4},\quad B_1\le 3\ell/t .
\]
Indeed \(A=a^2(e^h-1)\), \(e^h-1-h\le h^2\) for \(0\le h\le1\),
and \(b/a\le1+t^{-2}\).

\paragraph*{\normalfont\itshape A lower bound for the pairing.}
Choose \(N\) of size \(m=\lceil\ell\rceil\) disjoint from \(M\cup\{s\}\),
possible since \(p\ge J^{10}\). For \(Y_x=\mathcal I_x((q_v)_{v\in N})\) put
\(\gamma_x=Y_x/m,\ \mu=\|\gamma_x\|\). By \eqref{elementarypair11}
(Section~\ref{sub29part1}) and contraction,
\[
 d(\gamma_x,q_x)=B_1/m\le3/t,\quad
 \nu-3/t\le\mu\le\nu,\qquad
 m(\nu-\mu)=\frac{2A-B_1^2/m}{\nu+\mu}\le\frac{A}{\nu-1}.
\]
For any centered inputs \(z_v\), write
\(F_s=\mathcal I_s((z_v)_{v\in M})\).
Equation \eqref{twosets11} with \(\xi=m,r'_v=0\), divided by \(m\),
gives
\begin{equation}\label{test53}
 \langle F_s,\gamma_s\rangle
 \ge\mu\left(\sum_{v\in M}(\mu-d(z_v,\gamma_v))
               -A/(\nu-1)\right).
\end{equation}
We use this also in the larger residue space where the \(z_v\)
need not belong to the embedded subspace. For this application
the embedding must carry the auxiliary interpolation to the same
flag. This follows for integral inputs from preservation of the
coefficient matrix operations, intersections and images, and for
real inputs from the common normalized approximations.

For \(z_v=c_vq_v\), each summand is at least \(c_v\nu-6/t\).
Also \(\|H_s\|\le T\nu\). By the pairing Lipschitz inequality,
\begin{align}
 \langle H_s,q_s\rangle
 &\ge T\nu^2-A- (6T+6(k+2))\nu/t-A/(\nu-1)\notag\\
 &\ge T\nu^2-A-a^2t^{-4}.\label{ip53}
\end{align}
For the last line use \(T\le k,\ k+2\le 2t^7,\ \nu\le a\),
\(A\le a^2/t^2,\ \nu-1\ge a/(3t)\) and \(a\ge t^{20}/2\).

\paragraph*{\normalfont\itshape Using the two unscaled terms.}
We separate the two terms that retain their original weights in the
comparison of Section~\ref{avg52}.

\begin{lemma}[Distance to the sum of two line flags]\label{res:twoline53}
With \(V=q_0\boxplus q_{-1}\) one has
\begin{equation}\label{twoline53}
 \langle q_s,V\rangle=2\nu^2-a^2h,\qquad
 d(V,2q_s)^2=2a^2h .
\end{equation}
\end{lemma}
\begin{proof}
In the basis \(E_1,E_1-E_2\) the two arrays are interchanged
by \eqref{cross11}'s change of basis. Their sum on each coordinate
is \(a(G_{j+1}\boxplus G_j)\), where this notation means the sum
of the evaluations at that coordinate. Equal tails make \(V\)
invariant under all invertible basis changes.

Over \(\Z/p^n\)
one entry in the first column is a unit, so interchange of covectors, unit
scaling and the two shears suffice by elimination. In the basis
\(E_1+sE_2,E_2\) the first \(j\) tails on both coordinates agree
with those of \(2q_s\), while the last tails are \((a,a)\)
instead of \((2a,0)\). The Gram rule proves both identities.
\end{proof}

With all half-weight inputs replaced by zero the interpolation
equals \(V\). To see this for integral weights, a zero input
of range \(r\) simply factors out \((T-v)^r\) and decreases
the degree bound by \(r\). For two nodes of ranges \(r_1,r_2\)
the image at step \(l\) is spanned by
\(x_1(r_1-i)\cap x_2(r_2-j')\) for \(i+j'=r_1+r_2-l\).

Indeed the polynomials \((T-v_1)^i(T-v_2)^{j'}\) form a basis
of the allowed degree space by triangularity at \(v_1\).
The Taylor conditions at either node impose precisely the stated
conditions on its coefficients by triangular substitution, in
opposite orders. Evaluation gives nonzero scalar factors.
Pass to the limit for real flags. Thus \(d(H_s,V)\le W_1\nu\).
Expanding the square, using superadditivity, \eqref{ip53} and
\eqref{twoline53} of Lemma~\ref{res:twoline53}, gives
\begin{align*}
 d(H_s,W_1q_s\boxplus V)^2
 &\le d(H_s,V)^2+W_1^2\nu^2
       +2W_1(\langle q_s,V\rangle-\langle H_s,q_s\rangle)\\
 &\le 2W_1(A-a^2h+a^2t^{-4})\le4W_1a^2t^{-4}.
\end{align*}
Consequently
\begin{equation}\label{ideal53}
 d(H_s/T,q_s)\le\frac{2\sqrt{W_1}a/t^2+\sqrt{2}a/t}{T}
 \le3a(u+t^{-8}).
\end{equation}

\paragraph*{\normalfont\itshape Stability of the norm deficit.}
We translate the pairing bound of Section~\ref{avg52} into a bound on the
difference of the norms.

Suppose there are centered flags \(y_v\) of common norm \(r\),
\(d(y_v,q_v)\le e-1,\ 1\le e\le\nu/5\), and centered \(z_v\)
with \(d(z_v,c_v y_v)\le2\).
Then \(d(y_v,\gamma_v)\le e\) and \(|r-\mu|\le e\).
For the half weights, expanding via the pairing gives
\[
 d(y_v/2,\gamma_v)^2
 =(\mu-r/2)^2+\tfrac12(d(y_v,\gamma_v)^2-(\mu-r)^2).
\]
Here \(\mu-r/2\ge(\mu-e)/2\ge\nu/4\).
Taking the square root by \(\sqrt{x^2+b}\le x+b/(2x)\)
gives \(\mu-d(y_v/2,\gamma_v)\ge r/2-e^2/\nu\).
For the full weights \(\mu-d(y_v,\gamma_v)\ge r-2e\).
Rounding contributes at most four per node in
\(\|z_v\|-\mu+d(z_v,\gamma_v)\). Hence by \eqref{test53}
and Cauchy--Schwarz,
\begin{equation}\label{stable53}
 \sum_v\|z_v\|-\|F_s\|
 \le A/(\nu-1)+4e+ke^2/\nu+4(k+2).
\end{equation}

For \(0\le\epsilon\le2t^{-5},\ e=a\epsilon+6\), we have
\(e\le3at^{-5}\le\nu/5,\ \nu\ge10\). We record a numerical
bound allowing an additional \(5(k+2)\) of error,
\begin{equation}\label{numeric53}
 (\nu+e+14)\left(A/(\nu-1)+4e+ke^2/\nu+9(k+2)\right)
 \le(1+3/\sqrt t)a^2h .
\end{equation}
In detail \((\nu+e+14)/(\nu-1)\le1+20t^{-4}\) and
\(A/(a^2h)\le1+t^{-2}\). Since \(\nu+e+14\le2\nu\), the
remaining three terms after division by \(a^2h\) are bounded by
\(48t^{-3},72/t,72t^9/a\), respectively, using \(h\ge1/(2t^2)\).
Their sum plus \((1+20t^{-4})(1+t^{-2})-1\) is at most
\(3/\sqrt t\) for \(t\ge10^6\). The square in the half-weight
estimate is essential for the term \(72/t\).

\subsection{Height of evaluation at a positive integer}\label{height54}
We estimate the height of evaluation for Section~\ref{line53} by dividing
by a monic polynomial and comparing integral images.

We prove the specialization. The coefficient of \(\log Q\) matters
here even for very large \(Q\). We retain the local indices in
\eqref{deginj11} and \eqref{degcut11} of Proposition~\ref{res:deginj11}.

\paragraph*{\normalfont\itshape A matrix bound using the dimension of the image.}
We estimate the matrix contribution to Section~\ref{line53} using the
dimension of its image.

Let \(U\) be admissible in \(m\) coordinates, \(g\) an integral
\(b'\)-by-\(m\) matrix with entries bounded in absolute value
by an integer \(H\ge1\), \(K=U\cap\ker g,\ Y=gU\).
Then, writing \(D(g,U)\) as in the degree construction,
\begin{equation}\label{map54}
 \deg U-\deg K-\deg Y+D(g,U)
 \le d(Y)\log H+2(m+b')\log(2(m+b')) .
\end{equation}
In fact inject by \(i:x\mapsto(gx,Hx)\) and project \(iU\)
onto \(Y\). At \(l\) the composite defect satisfies
\[
 D_l(i,U)+D_l(P,iU)
 =D_l(g,U)+v_l(H)d(K),
\]
where \(D_l\) denotes the index length without \(\log l\).
The kernel of projection on \((iU)_l\) is \(K_l\) in the
second block, and on \(i(U_l)\) it is \(HK_l\). The length
of their quotient adds to that of the image quotient by the
kernel and image identity.

Put \(r=m+b'\). For \(m\ge1\),
\[
 L(i)\le b'\log(1+m)+m\log2\le r\log(1+m).
\]
Summing over primes and adding \eqref{deginj11} for \(i\)
to \eqref{degcut11} for the projection gives
\begin{align*}
 \deg U-\deg K-\deg Y+D(g,U)
 &\le (d(U)-d(K))\log H+L(i)+r\log2\\
 &\le d(Y)\log H+2r\log(2r).
\end{align*}
For \(m=0\) the left side of \eqref{map54} vanishes, with \(0\log0=0\)
on the right if \(r=0\).

\paragraph*{\normalfont\itshape Denominators and division by a linear factor.}
We track the denominators that arise in the evaluation used in
Section~\ref{line53}.

To track the normalization,
let \(t\) be rational and choose any integer \(a>0\)
with \(at\) integral. Put \(K=U\cap\ker t,\ Y=tU\) and
\[
 \mathcal H(t,U)=\deg U-\deg K-\deg Y+
                D(at,U)-d(Y)\log a .
\]
For any nonzero integer \(c\), the image lattice
\(B=(at)U_l\) has \(cB=T_{v_l(c)}B\) by
Section \ref{pure179}. With \(A=Y_l\) we have
\(cB\le cA\le A\) and
\[
 [A:cB]_l=[A:cA]_l+[cA:cB]_l
          =v_l(c)d(Y)+[A:B]_l .
\]
In particular the dimension here is that of the image,
even when \(K\ne0\). Summation gives
\(D(cat,U)=D(at,U)+d(Y)\log|c|\).
Taking a common multiple proves independence of \(a\).
For \(q=c/b\ne0\) with \(b>0\), use denominator \(ab\)
for \(qt\) to obtain
\[
 \mathcal H(qt,U)=\mathcal H(t,U)+d(Y)\log|q| .
\]
For two maps use a common denominator. The kernel and
image of their block sum are the products of the two
kernels and images, by the coordinate equations. The local lengths add by the product formula,
so
\[
 \mathcal H(t\oplus t',U\oplus U')
   =\mathcal H(t,U)+\mathcal H(t',U').
\]

\paragraph*{\normalfont\itshape Comparison on a common image.}
We compute both terms of Section~\ref{line53} on the same quotient.

We record the calculation behind the restricted height. It also gives the
comparison for a change of variables of entry bound
one. Let \(U,U'\) be admissible in \(m,m'\) coordinates,
\(n=m+m'>0\), with rational maps \(t,t'\) of common image
\(Y=tU=t'U'\). Suppose \(gU'\subseteq U\),
\(t'=tg\) on \(U'\), and \(|g_{ij}|\le1\). Then
\begin{equation}\label{commonheight54}
 \mathcal H(t',U')-\mathcal H(t,U)
 \le n\log2+n\log(1+n)\le2n\log(2n).
\end{equation}
Write \(K,K'\) for the respective kernels in \(U,U'\). Put
\[
 G=\{(x,x')\in U\oplus U':tx=t'x'\},
 \qquad P(x,x')=x,\quad P'(x,x')=x'.
\]
The two projections of \(G\) are onto, with kernels \(K',K\)
in the remaining positions. Choose a common denominator \(a>0\)
and let \(I=(at)U_l,\ I'=(at')U'_l\). By \eqref{bridge191eq}
the equations for \(G_l\) are precisely \(atx=at'x'\) on
\(U_l\oplus U'_l\). Thus \(P G_l\) is the inverse image of
\(I\cap I'\) under \(at\) on \(U_l\), and similarly for \(P'\).
Hence
\begin{align*}
 D_l(P,G)-D_l(P',G)
 &=[I:I\cap I']_l-[I':I\cap I']_l\\
 &=[Y_l:I']_l-[Y_l:I]_l .
\end{align*}
On adding the degree terms the common \(\deg G\) cancels,
as do the two denominator corrections on \(Y\), giving
\[
 \mathcal H(t',U')-\mathcal H(t,U)
 =\mathcal H(P,G)-\mathcal H(P',G).
\]
The first term on the right is at most \(n\log2\) by
\eqref{degcut11}. For the second use the invertible shear
\(L(k,x')=(k+gx',x')\), taking \(K\oplus U'\) onto \(G\).
For a denominator \(b>0\) of \(g\), project the inclusion
\(bL(K_l\oplus U'_l)\le G_l\) by \(P'\). Its kernel inclusion
is \(bK_l\le K_l\) and its image inclusion is
\(bU'_l\le P'G_l\le U'_l\). Therefore
\[
 D_l(bL,K\oplus U')=v_l(b)(d(K)+d(U'))-D_l(P',G).
\]
It follows that \(\mathcal H(L,K\oplus U')=-\mathcal H(P',G)\).
Apply \eqref{deginj11} to \(bL\) with entry bound \(b\).
The logarithmic term cancels and the coordinate penalty is at most
\(n\log(1+n)\), proving \eqref{commonheight54}.

In particular if \(t'=qtg\) on \(U'\), \(q\ne0\), and
\(gU'\subseteq U_0\), set \(U=U_0\cap t^{-1}(t'U')\).
Then \(tU=t'U'\) by the two inclusions, and comparison
with \(qt\) gives
\[
 \mathcal H(t',U')\le\mathcal H(t,U)+d(t'U')\log|q|+2n\log(2n).
\]
This includes the restriction to a subobject of one output
coordinate. For integer evaluation below we can calculate
the kernel height directly.

\paragraph*{\normalfont\itshape Division by the monic factor.}
Monicity preserves the integral coefficients in
Section~\ref{height54}.

\begin{lemma}[Degree under multiplication by a linear factor]\label{res:divide54}
Let \(B_j\) denote multiplication by \(T-Q\) on polynomials of
degree \(<j\), \(Q\ge1\) integral. For any admissible \(U\)
of \(j\) coefficients,
\begin{equation}\label{divide54}
 \deg(B_jU)\le\deg U-d(U)\log Q+2(2j+1)\log(4j+2).
\end{equation}
\end{lemma}
\begin{proof}
For \(j>0\), a left inverse on coefficients \(c_i\) has
\(i\)-th component \(-\sum_{r=0}^i Q^{r-i-1}c_r\),
\(0\le i<j\). Multiplying by \(Q^j\) gives an integral matrix
of bound \(Q^{j-1}\). On \(B_jU\) its image is \(U\) and the
index term is \(jd(U)\log Q\), since
\((B_jU)_l=B_j(U_l)\) by monic division from the highest
coefficient downwards.

Explicitly, writing \(c=B_jx\),
\(x_{j-1}=c_j\) and \(x_{i-1}=c_i+Qx_i\) for \(1\le i<j\).
These integral formulas give the reverse inclusion on
lattices by \eqref{bridge191eq}. For the rational left inverse \(t\)
and \(g=Q^jt\), the rational image is \(U\), whereas
\[
 g((B_jU)_l)=Q^j U_l,\qquad
 D(g,B_jU)=d(U)\sum_l jv_l(Q)\log l=jd(U)\log Q .
\]
Thus \(\mathcal H(t,B_jU)=\deg(B_jU)-\deg U\), and \eqref{map54} gives
\[
 \deg(B_jU)-\deg U+jd(U)\log Q
 \le (j-1)d(U)\log Q+2(2j+1)\log(4j+2).
\]
The case \(j=0\) is empty.
\end{proof}

\paragraph*{\normalfont\itshape The integral image at a node.}
Take \(m\ge2\) nodes \(v=0,-1,\ldots,1-m\), integral inputs
\(z_v\) of radius \(r\ge1\), \(R=mr,\ X=X_Q\) as in
Section \ref{nodes11}.

Use \(j=0,\ldots,2R-1\),
\(S_j=X(R-j),\ d_j=d(S_j),\ e_j=d(W_j)\).
The evaluation on \(W_{j+1}\) has kernel \(B_jW_j\).
Apply \eqref{map54} with \(H=Q^j\) and \eqref{divide54} of Lemma~\ref{res:divide54} to get
\begin{align}
 \deg S_j&\ge\deg W_{j+1}-\deg W_j
 +(e_j-jd_j)\log Q+D(\operatorname{ev}_Q,W_{j+1})
 -4(4R+1)\log(8R+2).\label{degree54}
\end{align}

\begin{lemma}[Allocation of prime powers to nodes]\label{res:share54}
For each prime dividing some \(Q-v\) choose one such \(v\)
maximizing \(h_l=v_l(Q-v)\). Denote the set assigned to \(v\)
by \(P_v\), and set \(\lambda_v=\sum_{l\in P_v}h_l\log l\).
Then
\begin{equation}\label{share54}
 \log Q-(m-1)\log m\le\lambda_v\le\log Q+\log m .
\end{equation}
\end{lemma}
\begin{proof}
For \(l\mid Q-v\) assigned to \(v'\ne v\),
\(l^{v_l(Q-v)}\mid (Q-v')-(Q-v)=v-v'\).
Consequently
\[
 1\le (Q-v)e^{-\lambda_v}
 \le\prod_{v'\ne v}|v-v'|\le m^{m-1},\qquad Q\le Q-v\le mQ .
\]
Take logarithms.
\end{proof}

Write \(m_v=\operatorname{av}(z_v)\) and
\(N_l=[h_lz_v]_l\) for \(l\in P_v\). Taylor expansion at \(v\)
shows
\[
 \operatorname{ev}_Q((W_{j+1})_l)
 \le\bigvee_{i\ge0} (z_v(r-i)_l)^{ih_l}
 =N_l^{(r-m_v)h_l}.
\]
The coefficients are integral and satisfy the saturated step
equations. Terms with \(i>2r\) are contained in the term at
\(2r\). For \(S=S_j\), put \(c=(r-m_v)h_l\).
The image is also in \(S_l\). Therefore
\[
 D_l(\operatorname{ev}_Q,W_{j+1})
 \ge R(S_l,N_l^c)=R(S_l^{-c},N_l)
 \ge c\,d_j-b_{N_l}(S).
\]
The last inequality follows from the increasing limit defining
\(b_{N_l}\). Sum in \(j\) and \(l\). By \eqref{localpair11},
\(\sum_j b_{N_l}(S_j)=\mathfrak b(X,N_l)\), bounded above by
\(h_l\|X^0\|\|z_v^0\|\) by the triangle inequality along the ray.
Consequently the sum of evaluation defects is at least
\begin{equation}\label{gain54}
 \sum_v\lambda_v\big((r-m_v)(R+\operatorname{av}X)
                          -\|X^0\|\|z_v^0\|\big).
\end{equation}

\paragraph*{\normalfont\itshape Cancellation of the quadratic terms.}
We combine the quadratic terms before estimating the remainder in
Section~\ref{line53}.

Write \(\mu=\operatorname{av}X\). Surjectivity of the full Taylor
matrix at order \(2r\) on \(m\) distinct nodes follows from
divisibility of a polynomial in its kernel by
\(\prod_v(T-v)^{2r}\) and equality of matrix sizes. Thus
\[
 \sum_j d_j=e_{2R}=R+\sum_v m_v=R+\mu .
\]
Moreover
\[
 \sum_{j=0}^{2R-1}(e_j-jd_j)
 =\sum_{j=0}^{2R-1}(2R-1-2j)d_j=\|X\|^2-R^2.
\]
The first equality uses \(e_j=\sum_{i<j}d_i\), the second
telescopes the increments of \(s^2\) from \(-R\) to each
weight. In \eqref{gain54} replacing every \(\lambda_v\) by
\(\log Q\) contributes at most \(5m^2 Rr\log m\) by \eqref{share54} of Lemma~\ref{res:share54}.
The contribution of the first product then combines with the
dimension sum by
\[
 \|X\|^2-R^2+(R+\mu)\sum_v(r-m_v)=\|X^0\|^2.
\]
As in Section \ref{nodes11}, the graph of the jet equations gives
\(-\deg W_{2R}\le\sum_v\mathcal D(z_v)+16R^2\log(2mR)\)
since \(|v|\le m\). Summing \eqref{degree54} now yields
\begin{align}
 \mathcal D(X)&\le\sum_v\mathcal D(z_v)
 +(\log Q)\|X^0\|\left(\sum_v\|z_v^0\|-\|X^0\|\right)
 +E(m,R),\label{height54eq}\\
 E(m,R)&=16R^2\log(2mR)+5mR^2\log m
            +8R(4R+1)\log(8R+2).\notag
\end{align}
In particular \(m\le\ell,\ r\le\ell^2\) give \(E(m,R)\le\ell^{15}\).
This argument requires no sign assumption on the mean of an input.

\paragraph*{\normalfont\itshape Reduction and completion of the recursive step.}
We now prove \eqref{line52} (Section~\ref{sub52part4}).

Let \(y_1,y_2\) be the two lifts
for \(X,Y\) of Section \ref{couple51}, and put \(\epsilon=e_1+e_2\).
Construct \(w\) by the last case of \eqref{roundsum52}. Thus
\[
 R_w\le2t+3,\qquad\mathcal D(w)\le D_1+D_2+\ell^5.
\]
Put \(y_v=a g_vw\) for the permutations of Section \ref{couple51}
at the nodes \(M\) of Section \ref{line53}. They have a common
norm. Outside a fraction \(\epsilon+1/\ell\) of primes,
\begin{equation}\label{node54}
 d(\bar y_{v,p},q_v)\le a(\epsilon+1/\ell)\le a\epsilon+1
 \qquad(v\in M)
\end{equation}
by \eqref{joint51}, contraction and \(J^6/|\mathcal P_0|\le1/\ell\).
For each \(v\) round a weight \(x\) of \(y_v\) to
\(\lfloor c_v x+\theta\rfloor\), writing \(z_{v,\theta}\)
for the resulting flag. By Section~\ref{liftsec11},
\[
 \int_0^1\mathcal D(z_{v,\theta})\,d\theta=c_v\mathcal D(y_v).
\]
Choose \(\theta_v\) with \(\mathcal D(z_v)\le c_v\mathcal D(y_v)\)
for \(z_v=z_{v,\theta_v}\). The weight error is at most one
for every shift. Thus for
\(r=\lceil a(2t+3)+1\rceil\le\ell^2,\ m=k+2\le\ell,\ R=mr\),
\[
 R_{z_v}\le r,\quad d(z_v,c_v y_v)\le1,\quad
 |\operatorname{av}z_v|\le1,\qquad
 \sum_v\mathcal D(z_v)\le Ta(D_1+D_2+\ell^5)\le J^4.
\]
The distance estimate also holds after reduction since the
rounding is on the same flag.

Write \(X_Q\) for the evaluated flag from these inputs, with
the subscript distinguishing it from the random variable \(X\).
For clarity we check the change of size in the reduction estimate
of Section \ref{interp11}. The bounds \eqref{kernjet11} and
\eqref{jetcharge11} hold with \(kJ^{5/4}\) replaced by \(J^4\)
and the node bound \(k\) replaced by \(m\), using
\(\log Q\le J,\ R\le\ell^3\).

The two right sides before the
final simplifications are at most \(2J^4\) each. Discard primes
dividing \(\prod_{v\in M}(Q-v)\), at most \(2m(J+\log m)\).
At the remaining primes let
\(X'_p=\mathcal I_{\bar Q}((\bar z_{v,p})_v)\).
The sum of squared distances weighted by \(\log p\) is at most
\[
 2R(2R+1)2J^4\le J^5 .
\]
Thus, outside an additional fraction at most \(2/\ell\) including
the discarded primes,
\(d(\overline{X_Q}_p,X'_p)\le1\).
Centering commutes with reduction and contracts distance.
Interpolation commutes with translation of one weight list by
an integer \(b'\), translating the output by \(b'\).
Indeed the common radius may first be increased by factoring
out the extra powers of \(T-v\), and the same factorization
with exponent changed by \(-b'\) then gives the translated
degree bound.

For real translations pass to the normalized
limits. The mean is the sum of means by the preceding Taylor
dimension calculation. Hence
\[
 d(\overline{X_Q^0}_p,\mathcal I_{\bar Q}((\bar z_{v,p}^0)_v))\le1.
\]

Choose one prime satisfying both comparisons, possible because
\(\epsilon+3/\ell<1\). Let \(N=\|X_Q^0\|,\ S=\sum_v\|z_v^0\|\).
Apply \eqref{stable53} to the reduced centered flags with
\(e=a\epsilon+6\). All marginal norms are preserved by reduction.
Equation \eqref{node54} and centering give
\[
 S-N\le A/(\nu-1)+4e+ke^2/\nu+4m+1,\qquad
 N\le1+S\le1+m+T(\nu+e)\le T(\nu+e+14).
\]
The second inequality uses contraction of interpolation against
zero and \(m\le2T\). It follows from \eqref{numeric53} that
\(N(S-N)\le Ta\sigma_0\), also if \(S-N<0\). By
\eqref{height54eq} the centered flag \(v_*=X_Q^0/(Ta)\) satisfies
\[
 \mathcal D(v_*)\le D_1+D_2+\ell^5+\sigma_0\log Q+
 \ell^{15}/(Ta),\qquad R_{v_*}\le(R+m)/(Ta)\le\ell^4 .
\]
At every retained prime, \eqref{node54} and contraction give
\[
 d(\overline{X_Q^0}_p,H_{\bar Q})
 \le1+m+T(a\epsilon+1)\le T(a\epsilon+4).
\]
Dividing by \(Ta\) and using \eqref{ideal53} gives
\[
 d(\overline{v_*}_p,f_Q)
 \le\epsilon+4/a+3(u+t^{-8})\le\epsilon+\tfrac72u .
\]
This proves \eqref{line52} and hence \eqref{step50}, under the
arithmetic and residue model properties and the single interval
identity \eqref{elementarypair11}. We next treat the
initial range \eqref{start50}.

\section{Short intervals and projected weights}\label{topic24}
The short-interval case of Section~\ref{rec50} requires a comparison after
projection. We add a uniform variable, estimate the resulting assignment and
specialize the comparison at six.

\subsection{The short interval and the comparison of widths}\label{sand55}
We derive the comparison for a short interval from the estimates of
Section~\ref{height54} and apply it on the diagonal of the induction in
Section~\ref{rec50}.

We turn to \eqref{start50}. The two indices are the
length \(j\) and a number \(k\le j\) of steps already taken.
The comparison below explains the need for both an error in
the shear identity and a bound on projection onto the fixed cone.

\paragraph*{\normalfont\itshape Approximate shear identities.}
We begin by quantifying the failure of the shear identities on the short
interval of Section~\ref{rec50}.

Write \(x\preceq_\delta y\) on a finite abelian group if, for
every independent uniform pair \(E,F\),
\[
 d(x(E+F)\boxplus y(F),x(E)\boxplus y(F))\le\delta .
\]
All assignments are equivariant, hence their values lie in the
fixed cone of the indicated variable. Write \(P_*\) for projection
onto the flags fixed by all local permutations. Suppose \(q\)
satisfies \eqref{orthcore11}. Then
\begin{align}
 y\preceq_\delta q&\Longrightarrow
 \|y(E)\|\le\|q(E)\|+\|P_*y(E)\|+\delta,\label{up55}\\
 q\preceq_\delta y,\quad q\preceq cT
 &\Longrightarrow
 \langle q(E),y(E)\rangle\ge\|q(E)\|^2-\delta\|q(E)\| .
 \label{lo55}
\end{align}
For the second implication we use the entropy splitting in
Section \ref{cof11} on one fresh coordinate, with \(c\ge0\).

For \eqref{up55} project onto \(E+F\). The first sum projects
to \(y(E+F)\) by independence. The second sum has distance
at most \(\|q(F)\|\) from \(y(E)\), whose projection is \(P_*y(E)\)
by \eqref{forgetcond11} with constant \(H\). Apply nonexpansion
and equivariance. For \eqref{lo55} let \(F\) be the fresh coordinate,
\(s=q(E+F)\), \(w=q(F)\boxplus y(E)\). We have
\[
 \|s\|^2-\delta\|s\|\le\langle w,s\rangle,\qquad
 \langle w,s\rangle+\langle w,cT(F)\rangle
 \le\langle w,q(E)\boxplus cT(F)\rangle.
\]
The first follows by replacing \(w\) by \(s\boxplus y(E)\)
and using independence. The second uses \(s\boxplus cT(F)
=q(E)\boxplus cT(F)\). On the right the pairing splits at the
entropy flag of \(F\), since \(q(F)\) and the two flags on \(E\)
split there. Subtract \(\langle w,cT(F)\rangle\) and apply
\eqref{indpair11} to obtain \(\langle y(E),q(E)\rangle\).

The argument also works with \(E\) replaced in \(q\) by a
uniform function \(f(Z)\), \(y(E)\) replaced by a fixed
\(y\in C_Z\), and \(F\) independent of \(Z\), provided
\(d(q(F+f(Z))\boxplus y,q(F)\boxplus y)\le\delta\).
These are the two estimates.

\paragraph*{\normalfont\itshape The bounds to be propagated.}
We state the estimates in a form preserved by the induction of
Section~\ref{rec50}.

Use the following parameters,
\begin{align*}
 C&=8nt^{12},\quad \eta=t^{-2},\quad \eta'=\eta+2/C,\quad
 h(\xi)=\log((1+\xi/2)/(1-\xi/4)),\\
 B_*&=t^{14},\qquad \rho=t^{-28(n+1)-1},\qquad
 e_k=B_*^k\rho\ell,\qquad d_k=B_*^k\sqrt{t\rho}\,\ell,\\
 D_*&=e^\Delta,\qquad M_i=D_*^i+2,\qquad
 s_k=2n+50-k .
\end{align*}
Here \(C\) is a real dilation. We have
\begin{align}
 &202C\le B_*,\quad t^6\le\rho^3\ell,\quad
 B_*^{n+1}\sqrt{t\rho}=1,\quad e_k\le d_k\le t^{-14}\ell,
 \label{sizes55}\\
 &0\le n(h(\eta')-h(\eta))\le t^{-12}/4,\qquad
 nh(\eta')\le1,\quad 2M_i J^{45}\le M_{i+1}.\notag
\end{align}
Indeed \(1616n\le t^2\) and \(b_0-1\ge84(n+1)+9\).
Also \(h'(\xi)=1/(2+\xi)+1/(4-\xi)\in[0,1]\) on \([0,1]\).
Use \(D_*\ge J^{70}\) for the last inequality.
For all auxiliary alphabet sizes up to \(M_{3n+51}\),
\[
 400n\log M_{3n+51}
 \le400n((3n+51)(10n+61)t+2)\le t^2 ,
\]
by \(t\ge10^6(\max(n,2000)+1)^3\).

Denote the interval assignments of lengths \(j\) at widths
\(\eta,\eta'\) and center parameter \(\ell\) by \(G_j,G'_j\),
respectively. They act on variables modulo \(p^j\). For an
assignment \(x\) at length \(i\) define its extension
\[
 (\mathcal E x)(E)=T(E\bmod p)\boxplus
 x(\lfloor E/p\rfloor\bmod p^i)
\]
using least nonnegative representatives at length \(i+1\).
Set \(H_{k,j}=\mathcal E^{j-k}G'_k\).
In particular \(H_{j,j}=G'_j\) and \(H_{0,j}\) is the sum
of the separate digit entropies.

For \(0\le k\le j\le n\) let \(\mathcal B_{k,j}\) mean the
existence, at every prime, of an equivariant assignment \(y_p\)
of length \(j\), with the following two properties.
\begin{enumerate}
\item Outside a fraction \(9e_k/\ell\), one has
\begin{equation}\label{order55}
 \ell G_j\preceq_{d_k} y_p,\qquad y_p\preceq_{d_k}\ell H_{k,j},
 \qquad \|P_* y_p(E)\|\le2e_k
\end{equation}
for every uniform \(E\).
\item For every local integer variable \(V\) with \(|V|\le M_{s_k}\)
such that \(V\bmod p^n\) can at each prime be coupled to a uniform
variable with mismatch \(\le2J^{-5}\), there exists a finite
admissible centered \(u_V\) with
\begin{align}
 R_{u_V}&\le6B_*^k\ell t^2,\quad
 \mathcal D(u_V)\le3B_*^k\ell^{255},\label{lift55}\\
 d(\overline{u_V}_p,y_p(E\bmod p^j))&\le e_k
 \quad\text{outside a fraction }9e_k/\ell\notag
\end{align}
simultaneously for all uniform tests \(E\bmod p^n\) within
\(J^{-4}\) of \(V\bmod p^n\).
\end{enumerate}
The assignment is fixed before \(V\) is supplied. The two
exceptional sets may differ.

\paragraph*{\normalfont\itshape The diagonal of the induction.}
We prove the implication \(\mathcal B_{j,j}\Rightarrow\) \eqref{start50}
(Section~\ref{rec50}).

At a prime satisfying \eqref{order55} put \(x=\ell G_j(E)\)
and \(x'=\ell G'_j(E)\). By \eqref{up55} and \eqref{lo55}
and the entropy domination proved in Section \ref{array11},
\[
 \|y_p(E)\|\le\|x'\|+2e_j+d_j,\qquad
 \langle x,y_p(E)\rangle\ge\|x\|^2-d_j\|x\|.
\]
Since \(\|x\|,\|x'\|\le\ell\), expansion gives
\[
 \ell^{-2}d(y_p(E),x)^2
 \le j(h(\eta')-h(\eta))+8d_j/\ell+9(d_j/\ell)^2
 \le(3t^{-6}/5)^2 .
\]
For \(\Delta\le z\le30\Delta\), take a canonical variable of
law \(U_z\), bounded by \(D_*^{30}\le M_{s_j}\).
Section \ref{couple51} provides the required couplings. Divide
\(u_V\) by \(\ell\). Its height is at most
\(3B_*^j\ell^{254}\le\ell^{256}\), and off a fraction
\(18e_j/\ell\le t^{-6}\) its distance to each requested target
is at most \(3t^{-6}/5+t^{-14}\).

Clip and center by Section
\ref{avg52} and transfer to any law of discrepancy \(J^{-5}\)
as in Section \ref{couple51}. The final distance is at most
\(3t^{-6}/5+t^{-14}+2\ell^{-2}\le2t^{-6}\).
Sections~\ref{initial62} and~\ref{triple59} give, respectively,
\[
 \mathcal B_{0,j}\quad(0\le j\le n),\qquad
 \mathcal B_{k,j+1}\ \&\ \mathcal B_{k,j}
 \ \Longrightarrow\ \mathcal B_{k+1,j+1}
 \quad(0\le k\le j<n).
\]
Induction on \(k\) then gives all entries of the triangle.

\subsection{Projection after adding a uniform variable}\label{source56}
We adjoin an independent uniform variable before projecting. The projected
lower bound complements the upper bound of Section~\ref{upper57}.

We develop the operation used in both
parts of the induction. A uniform variable on \(\Z/q\) is
identified with its representative in \([0,q-1]\) when used
as an integer. We write \([E]\) for this representative when
different moduli occur. For the rest of this argument
\(\Gamma=\Z/p^j,\ 0\le j\le n\). Fix a local variable \(Z\),
a uniform \(X=x(Z)\bmod Q\), and \(b\in C_Z\). Suppose
\[
 2p^j\le m,\quad mJ^5\le Q,\quad
 400\log Q\le t^2,\qquad p\in\mathcal P_0 .
\]
For uniform \(E\) on \(\Gamma\) independent of \(Z\) put
\begin{equation}\label{source56eq}
 Y(E)=P_E\big(b\boxplus\ell T(X+[E]\bmod Q)\big).
\end{equation}
This defines an equivariant assignment on all uniform \(E\).
In fact all independent choices have the same joint law with
\(Z\) and can be carried to one another fixing \(Z\). The
result is fixed by every permutation preserving \(E\), so
transport from any one independent choice is unambiguous.

\begin{lemma}[Distance between nearby entropy flags]\label{res:tiny56}
If \(U,U^\prime\) take values in the same alphabet of size \(N\), \(\Pr(U\ne U^\prime)\le\tau=2J^{-3}\) and \(\log N\le J\), then
\begin{equation}\label{tiny56}
 d(T(U),T(U'))\le2\sqrt{H(\tau)+\tau J}\le1/(8\ell).
\end{equation}
\end{lemma}
\begin{proof}
Let \(B=\mathbf1_{U\ne U'}\) and \(\delta=\Pr(B=1)\le\tau\le1/2\).
Then
\[
 H(U\mid U')=H(B\mid U')+H(U\mid B,U')
 \le H(\delta)+\delta\log N\le H(\tau)+\tau\log N ,
\]
and likewise with \(U,U'\) interchanged. The triangle inequality through the joint
variable gives the first bound. For the second use
\(H(\tau)\le\tau\log(e/\tau)\le\tau J\) and \(32\ell\le J\).
\end{proof}

\begin{lemma}[Transport under a change of uniform variable]\label{res:move56}
Let \(U,U'\) be uniform on the same finite abelian group of order \(N\),
with \(\Pr(U\ne U')\le2J^{-3}\) and \(\log N\le J\).
If \(r\preceq_\delta\ell T\), then
\begin{equation}\label{move56}
 d(r(U),r(U'))\le2\delta+1 .
\end{equation}
\end{lemma}
\begin{proof}
As in the proof of \eqref{entmod11}, take an independent uniform \(B\) on the group and compare the sums
\(r(V)\boxplus\ell T(W)\) for successive pairs
\[
 (U,B),\quad (U+B,B),\quad(U+B,B+U-U'),\quad(U',B+U-U'),\quad(U',B).
\]
Each pair is independent and uniform, since \(B+U-U'\) is uniform
conditionally on \((U,U')\). By the two shears and
\eqref{tiny56} of Lemma~\ref{res:tiny56},
\[
 d(r(U),r(U'))\le2\delta+2\ell\,d(T(B),T(B+U-U'))
 \le2\delta+\tfrac14 .
\]
Here adjoining the common independent term is isometric.
\end{proof}

We say \(b\) satisfies the period estimate with error \(\delta\)
if, whenever a local variable \(D\) is independent of \(Z\)
and \(S=S(D)\) is integral, \(|S|\le m,\ p^j\mid S\), there
is a permutation \(g\) fixing \(D\) such that
\begin{equation}\label{period56}
 \Pr(gX\ne X+S\bmod Q)\le J^{-3},\qquad d(gb,b)\le\delta .
\end{equation}

\subsubsection{Independence of the integer representative}\label{sub56part1}
We show that the projected variable in Section~\ref{sand55} depends only on
the residue class.

\begin{lemma}[Projection modulo a prime power]\label{res:integer56}
Assume \eqref{period56}. For a local integer \(V\) independent of \(Z\), \(2|V|\le m\),
write \(Y_V=P_V(b\boxplus\ell T(X+V\bmod Q))\).
For every uniform \(E\) on \(\Gamma\) differing from \(V\bmod p^j\)
with probability at most \(J^{-4}\), one has
\begin{equation}\label{integer56}
 d(Y_V,Y(E))\le\delta+1 .
\end{equation}
\end{lemma}
\begin{proof}
One may take \((E,V)\) independent of \(Z\).
Sample a new \(E\) from its conditional law given \(V\) on
a fresh variable. It is conjugate to the original one fixing
\(V\), hence fixing \(Y_V\). Take \(D=(E,V)\),
\(S=V-[E]\) on agreement and zero otherwise.

Its absolute
value is at most \(m/2+p^j\le m\). After applying \(g\)
in \eqref{period56}, the variables \(gX+[E]\) and \(X+V\)
agree modulo \(Q\) outside mass \(J^{-3}+J^{-4}\).
Apply \eqref{tiny56} and contraction of sums. Project both
flags onto \(D\). The permutation fixes this projection, and
\eqref{forgetcond11} identifies the two projections with those
onto \(E,V\) respectively, since \(Z\) is independent of
\((E,V)\). This proves \eqref{integer56}.
\end{proof}

\begin{lemma}[An upper bound by the entropy flag]\label{res:upentropy56}
Under the period hypothesis \eqref{period56},
\begin{equation}\label{upentropy56}
 Y\preceq_{\delta+1}\ell T .
\end{equation}
\end{lemma}
\begin{proof}
Take independent uniform \(E,D\) on \(\Gamma\) independent
of \(Z\), put \(E'=E+D\), and use \(S=[E]+[D]-[E']\)
in \eqref{period56} with the pair as the fixed variable.
For \(F=E,E'\), by \eqref{forgetadd11},
\[
 \ell T(D)\boxplus Y(F)
 =P_{(D,E)}\big(b\boxplus\ell T(D,X+[F]\bmod Q)\big).
\]
Here \(D\) is independent of \((Z,F)\), and the pair \((D,F)\)
determines \((D,E)\) and conversely. Apply \(g\) to the expression
for \(E'\). Its entropy variable agrees within \(J^{-3}\) with
\((D,X+[E]+[D]\bmod Q)\), equivalent to
\((D,X+[E]\bmod Q)\). Use \(\log(p^j Q)\le J\) and
\eqref{tiny56}. Projection proves \eqref{upentropy56}.
\end{proof}

\subsubsection{Passing a lower shear bound through the projection}\label{sub56part2}
We retain a lower bound for the translated pairing in Section~\ref{sand55}
after projection.

For a uniform \(A\) on \(\Gamma\) independent of \(Z\),
consider the lower shear estimate
\begin{equation}\label{lowhyp56}
 d(r(A+[X])\boxplus b,r(A)\boxplus b)\le d_0 .
\end{equation}

\begin{lemma}[Shear by a function of a uniform variable]\label{res:arbshear56}
For \(r\) satisfying \eqref{orthcore11} and \(r\preceq\ell T\), and any function \(f(U)\) of a uniform variable \(U\) independent of the uniform \(A\),
\begin{equation}\label{arbshear56}
 r(A+f(U))\boxplus\ell T(U)=r(A)\boxplus\ell T(U).
\end{equation}
\end{lemma}
\begin{proof}
Take \(B\) uniform on \(\Gamma\) independently of \((A,U)\).
Set \(B'=B-f(U)\). Both \(B,B'\) are independent of \(U\), and
\((U,B)\) and \((U,B')\) determine each other. Thus
\begin{align*}
 r(A)\boxplus\ell T(U,B)
 &=r(A+B)\boxplus\ell T(U,B)\\
 &=r(A+f(U)+B')\boxplus\ell T(U,B')\\
 &=r(A+f(U))\boxplus\ell T(U,B).
\end{align*}
The first and last equalities use \(r\preceq\ell T\).
Cancel the common independent summand \(\ell T(B)\) by isometry.
The regroupings use independence of the uniform argument of
\(r\) from \((B,U)\), and additivity of entropy for independent
variables. The same proof applies to arbitrary local \(U\)
by the entropy rule on independent pairs.
\end{proof}

\begin{lemma}[Projection of the lower shear estimate]\label{res:lowhyp56}
Suppose \(r\) satisfies \eqref{orthcore11},
\(r\preceq\ell T\), and \eqref{lowhyp56}. Then \(r\preceq_{d_0+1}Y\).
\end{lemma}
\begin{proof}
Take \(A,E,Z\) independent and put \(D=A-[X]\bmod p^j\),
\(U=X+[E]\bmod Q,\ F=\ell T(U)\).
Both \(D\) and \(D+[U]\) are uniform independent of \((Z,E)\).
Except on probability at most \(p^j/Q\) from wraparound,
\(D+[U]=A+E\bmod p^j\). Thus, with successive errors
\(1,0,d_0\),
\begin{align*}
 r(A+E)\boxplus(b\boxplus F)
 &\ \longrightarrow\ r(D+[U])\boxplus(b\boxplus F)\\
 &= (r(D)\boxplus b)\boxplus F
 \ \longrightarrow\ r(A)\boxplus(b\boxplus F).
\end{align*}
Here are the regroupings.
Given \((Z,E)\), each of \(A,A+E,D,D+[U]\) is a translate
of a uniform variable by a fixed element of \(\Gamma\).
Thus each separately is independent of \((Z,E)\), which
supports both \(b\) and \(F\). The addition rule of
Section \ref{forget11} therefore applies with any one of
these four arguments of \(r\) as the independent term.

Since \(p^j/Q\le J^{-5}\), the first arrow follows from
\eqref{move56} with zero shear error and contraction.
For the equality use
\begin{align*}
 r(D+[U])\boxplus(b\boxplus F)
 &=(r(D+[U])\boxplus F)\boxplus b\\
 &=(r(D)\boxplus F)\boxplus b\\
 &=r(D)\boxplus(b\boxplus F)
   =(r(D)\boxplus b)\boxplus F .
\end{align*}
The middle step is \eqref{arbshear56} of Lemma~\ref{res:arbshear56} with the function
\(U\mapsto[U]\bmod p^j\). For the last arrow,
\(D+[X]=A\) in \(\Gamma\), so \eqref{lowhyp56} at \(D\)
gives a distance at most \(d_0\) between \(r(D)\boxplus b\)
and \(r(A)\boxplus b\). Add \(F\) by contraction and
regroup at \(A\).

Finally \((A+E,E)\) and \((A,E)\) determine each other. Project onto \((A,E)\) and use \eqref{forgetadd11}
with the independent term \(r(A+E)\) on the left and \(r(A)\)
on the right. In both cases \(P_E(b\boxplus F)=Y(E)\), giving
\[
 d\big(r(A+E)\boxplus Y(E),r(A)\boxplus Y(E)\big)\le d_0+1 .
\]
Equivariance carries the estimate to any independent uniform pair.
\end{proof}

\subsubsection{The rational lift and the fixed part}\label{sub56part3}
We first justify the vanishing of the fixed part. Work in the rational closure of the
generating cuts and their finite expressions, as in
Sections \ref{all186} and \ref{bridge191}.

Let \(w\) be a
finite centered flag with admissible steps and \(y\) an
invariant flag in this closure. For \(\varepsilon>0\)
choose a flag \(z\) with finitely many weights and admissible
steps such that \(d(y,z)<\varepsilon\). In detail, clip and
round \(y\) to make its distance from the rounded flag less
than \(\varepsilon/2\).

Write the resulting increasing chain
as \(0=A_0\le A_1\le\cdots\le A_r=1\). Approximate the
interior steps by finite expressions \(B_i\) within
\(\delta\) in dimension distance. Replacing \(B_i\) by
\(\bigvee_{j\le i}B_j\) restores nesting with error at most
\(i\delta\), by contraction and \(\bigvee_{j\le i}A_j=A_i\).
Keep the endpoints and the weights.

With \(M\) the range
of the rounded weights, the squared flag distance is at most
\(2M\) times the integral of the step distances by
\(|u-v|^2\le2M|u-v|\) on \([-M,M]\). It is thus at most
\(4M^2r\delta\). This gives the required approximation.

Now move the finite support of \(w\) by a permutation \(g\)
onto fresh coordinates disjoint from the support of \(z\).
The product identity \eqref{ind166eq} on the two blocks
gives the product law of the two flags, as in Section
\ref{base11}. Consequently
\[
 \langle gw,z\rangle=\operatorname{av}(w)\operatorname{av}(z)=0,
 \qquad
 |\langle w,y\rangle|=|\langle gw,y\rangle-\langle gw,z\rangle|
 \le\|w\|\varepsilon ,
\]
by invariance of \(y\) and the pairing Lipschitz inequality. Let \(\varepsilon\downarrow0\)
and take \(y=P_*w\) in \eqref{coneineq11}. This gives
\(\|P_*w\|^2=0\). The same conclusion holds for limits of
such centered flags by contraction of projection.

For the other estimate we use the centered laws of the
generating entropy flags, their even moments bounded by
those of a normal variable of the same variance, and reduction
of their steps to the corresponding entropy steps.
If \(\operatorname{Ent}(U)\le t^2/400\), there is a finite
admissible centered approximation to \(\ell T(U)\) of radius
at most \(\ell t^2+1/2\), height at most \(2\ell t^2\), distance
at most \(1/2\) over the rationals and after reduction.

Indeed put \(M=\lceil\ell^2\rceil\), clip \(T(U)\) to
\([-t^2/2,t^2/2]\) and round down to mesh \(1/M\).
For \(a=\lfloor t^2\rfloor\) the squared clipping error is
at most
\[
 (t^2/2)^{2-2a}(2a)^a(t^2/400)^a
 \le(t^4/4)50^{-a}\le\ell^{-6}.
\]
Multiply by \(\ell\) and center. Centering contracts the error
and changes all weights by at most \(\ell(\ell^{-3}+1/M)\).
The surviving steps have height at most \(\log 2\) each by the
generating bound \eqref{diagval11} and the degree construction.
Integrate over the weight range. The proof works for any
generating flag with this moment bound.

Suppose \(b=b_p\) is given at each prime, with a common
rational centered representative \(v\) of radius \(R\le\ell^2\),
height at most \(D_0\le J\), such that
\(d(\bar v_p,b_p)\le e\) and \eqref{period56} hold together
off a fraction \(\varsigma\). For every \(V\) as in
\eqref{lift55} with \(2|V|\le m\) one obtains a representative
\(w\) of \(Y\) satisfying
\begin{align}
 R_w&\le R+\ell t^2+2,\quad
 \mathcal D(w)\le D_0+\ell^{138},\label{rat56}\\
 d(\bar w_p,Y(E\bmod p^j))&\le e+\delta+4
 \quad\text{off a fraction }\varsigma+2/\ell\notag
\end{align}
for all admissible tests \(E\bmod p^n\).
First take a copy of \(V\) independent of \(Z\) by permuting
to fresh coordinates. Then \(X+V\bmod Q\) is uniform.
Add the preceding entropy approximation to \(v\) using
\eqref{roundsum52} at \(c=2\), and apply \eqref{proj52}
at \(c=3\) with projection onto \(V\) and targets
\(b_p\boxplus\ell T(X+V\bmod Q)\).

The added height is at most \(2\ell t^2+\ell^{23}+\ell^{50}\).
The distance to \(Y_V\) is at most
\(e+1/2+5/\lceil\ell^{17}\rceil+\ell^{-3}\)
off an additional fraction \(J^6/|\mathcal P_0|+\ell^{-3}\).
Apply \eqref{integer56} of Lemma~\ref{res:integer56} and undo the permutation.

If \(m=2M_i,\ i\ge1\), use \eqref{rat56} at one uniform
\(V\) on \([0,M_i-1]\), with a uniform test \(E_p\) at each
prime by the block count. Then
\begin{equation}\label{fixed56}
 \|P_*Y(E)\|\le e+\delta+5
 \quad\text{off a fraction }\varsigma+3/\ell
\end{equation}
for every uniform \(E\) on \(\Gamma\). Indeed apply
\eqref{proj52} with a constant variable at \(c=4\) to \(w\)
and \(Y(E_p\bmod p^j)\). Since \(P_*w=0\), the projecting
rational flag has norm at most \(\ell^{-4}\), also after
reduction. This bounds the fixed part by \(e+\delta+4+2\ell^{-4}\).
All uniform arguments are conjugate, so the bound is simultaneous.

\subsection{The upper comparison for the projected assignment}\label{upper57}
We prove the upper estimate for the projection in Section~\ref{source56} by
changes of variables on a cyclic group.

For uniform independent \(A,B\) on a finite group \(\Gamma\)
as in Section \ref{source56}, define
\[
 (\mathcal K_\ell q)(A)=P_A(q(B)\boxplus\ell T(A+B)).
\]
Equivariance and independence of the choice of \(B\) follow
by matching fibers fixing \(A\).

\subsubsection{The projection error for two independent groups}\label{sub57part1}
We use the independent addition rule of Section~\ref{sub41part3}
to estimate the effect of projecting the two summands separately.

\begin{lemma}[Projection error for independent variables]\label{res:proj57}
Let \(U,V\) be independent local variables, \(A=f(U), E=g(V)\). Let \(x\in
C_U,\ y\in C_V\), and write \(x_0=P_Ax,\ y_0=P_Ey\). Suppose \(x,x_0\)
satisfy \eqref{orthcore11} (Section~\ref{sub41part3}) on their respective
variables. Then
\begin{equation}\label{proj57}
 d(P_{(A,E)}(x\boxplus y),x_0\boxplus y_0)^2
 \le 2d(x,x_0)\|P_*y_0\| .
\end{equation}
\end{lemma}
\begin{proof}
Set \(P=P_{(A,E)}\). For nested closed cones \(C\subset D\),
the pairing against any \(z\in C\) increases weakly upon projection
onto \(D\), by \eqref{coneineq11}. For \(z=P_Cw\) this gives
\[
 \|z\|^2=\langle w,z\rangle\le\langle P_Dw,z\rangle
 \le\langle P_C P_Dw,z\rangle\le\|P_C P_Dw\|\,\|z\|.
\]
Hence \(\|P_Cw\|\le\|P_C P_Dw\|\), also when \(z=0\).
Project first onto \((U,E)\) by \eqref{forgetadd11} to obtain
\[
 \|P(x\boxplus y)\|\le\|P(x\boxplus y_0)\|.
\]
For \(w\in C_{(A,E)}\), \(P_Uw=P_Aw\) by \eqref{forgetcond11}.
Also \(P_U(x\boxplus y_0)=x\boxplus P_*y_0\) by
\eqref{forgetadd11}. Hence
\[
 d(x\boxplus y_0,w)\ge d(x\boxplus P_*y_0,P_Aw)
 \ge d(x,P_Aw)-\|P_*y_0\|.
\]
Since \(P_Aw\in C_A\) and \(x_0=P_Ax\), we obtain
\[
 d(x\boxplus y_0,w)\ge d(x,x_0)-\|P_*y_0\|.
\]
With \(a=d(x,x_0)\), the square of the left side is at least
\(a^2-2a\|P_*y_0\|\), even if the latter is negative. The norm
identity for a projection onto a cone thus gives
\[
 \|P(x\boxplus y)\|^2
 \le\|x_0\|^2+\|y_0\|^2+2a\|P_*y_0\|.
\]
By superadditivity and orthogonality of the cross terms,
\[
 \langle P(x\boxplus y),x_0\boxplus y_0\rangle
 \ge\langle x\boxplus y,x_0\boxplus y_0\rangle
 \ge\|x_0\|^2+\|y_0\|^2=\|x_0\boxplus y_0\|^2 .
\]
Subtraction proves \eqref{proj57}.
\end{proof}

\paragraph*{\normalfont\itshape The change of variables for the upper estimate.}
Use \(Z,X,b,m,Q,Y\) from Section \ref{source56}.

\begin{inputclaim}[Comparison after the change of variables]\label{res:upper57eq}
Suppose that \(q,\mathcal K_\ell q\) satisfy \eqref{orthcore11},
that \(\|q(B)\|\le2C\ell t,\ C\ge1\), and
\(\|P_*Y(E)\|\le\nu_*\).
Replace the period hypothesis by the following requirement.
For \(D\) independent of \(Z\), integral \(S=S(D)\) with
\(|S|\le m\) and \(S\bmod p^j=B\) uniform, some \(g\) fixing
\(D\) satisfies
\begin{equation}\label{comp57}
 \Pr(gX\ne X+S\bmod Q)\le J^{-3},\qquad
 d(gb\boxplus q(B),b\boxplus q(B))\le\delta .
\end{equation}
Then
\begin{equation}\label{upper57eq}
 Y\preceq_{\delta+1+2\sqrt{6C\ell t\nu_*}}\mathcal K_\ell q .
\end{equation}
\end{inputclaim}
\begin{proof}
To prove it take \(A,B,E\) independent uniform on \(\Gamma\)
independent jointly of \(Z\). For \(F=E,E+A\) use
\[
 x=q(B)\boxplus\ell T(A+B),\qquad
 y_F=b\boxplus\ell T(X+[F]\bmod Q).
\]
Here \((A,B)\) is independent of \((Z,F)\) for each choice.
The flag \(x\) satisfies \eqref{orthcore11} by independence of
\(B,A+B\), and \(\|x\|\le3C\ell t\) by \(j\log p\le t^2\).
By \eqref{proj57} of Lemma~\ref{res:proj57}, the projection of \(x\boxplus y_F\) onto
\((A,E)\), equivalently \((A,F)\), is within
\(\sqrt{6C\ell t\nu_*}\) of
\((\mathcal K_\ell q)(A)\boxplus Y(F)\).
Before projecting, independent addition gives
\[
 x\boxplus y_F=(q(B)\boxplus b)\boxplus
 \ell T(A+B,X+[F]\bmod Q).
\]
Indeed one can move the independent terms on \(B\) and \(A+B\)
separately across the sums on \((Z,F)\), then combine the
independent entropy variables. Set \(D=(A,B,E)\) and
\[
 S=[A+B]+[E]-[E+A].
\]
This has absolute value at most \(2p^j\le m\) and residue \(B\).
Apply \eqref{comp57} to the expression for \(F=E+A\).
The transformed entropy variable agrees off mass \(J^{-3}\)
with \((A+B,X+[E]+[A+B]\bmod Q)\), equivalent to that for
\(F=E\). Apply \eqref{tiny56}. The projection is unchanged by
\(g\), giving distance at most \(\delta+1\) between the two
projections. Adding the two preceding errors proves \eqref{upper57eq}.
\end{proof}

\paragraph*{\normalfont\itshape Obtaining the changes of variables on a cyclic alphabet.}
We realize the substitutions of Section~\ref{source56} by permutations of a
cyclic group.

We give the use explicitly. Suppose \(Z=X\) is itself
uniform modulo \(Q\), \(p^n\le m\), \(b\in C_X\), and an
equivariant assignment \(y\) on \(\Gamma\) satisfies
\begin{equation}\label{close57}
 d(b,y(L\bmod p^j))\le e'
 \quad\text{for every uniform }L\bmod p^n
 \text{ with }\Pr(L\ne[X]\bmod p^n)\le J^{-4}/2 .
\end{equation}
Use the source flag \(Cb\), \(C\ge1\). For every \(D,S\)
as above the cyclic translation \(gX=X+S\bmod Q\) is realized
exactly by matching fibers fixing \(D\). We can take a uniform
\(L\bmod p^n\) within \(p^n/Q\le J^{-5}\) of \([X]\bmod p^n\),
with \((X,L)\) independent of \(D\), by block resampling.
The variable \(L'=L+S\bmod p^n\) is then uniform and differs
from \([gX]\bmod p^n\) with probability at most
\((p^n+m)/Q\le2J^{-5}\). Apply \eqref{close57} also to
\(g^{-1}L'\). We conclude the following.
\begin{enumerate}
\item If \(p^j\mid S\), the two arguments agree modulo \(p^j\).
Thus \eqref{period56} holds with error \(2Ce'\).
\item If \(y\preceq_d q\) and \(S\bmod p^j\) is uniform,
the latter is independent of \(L\bmod p^j\). Apply this shear
between the two replacements. This proves \eqref{comp57}
for \(Cb,Cq\) with error \(C(d+2e')\).
\item If \(r\preceq\ell T,\ r\preceq_d Cy\), then
\eqref{lowhyp56} holds for \(Cb\) with error \(d+2Ce'+1\).
Indeed for independent \(A,X\) choose \((X,L)\) independent of
\(A\). Replace \(r(A+[X])\) by \(r(A+L)\) by \eqref{move56} of Lemma~\ref{res:move56},
and use \eqref{close57} on both sides of the shear.
\end{enumerate}

We record also the composition estimate.
If \(x\preceq_a y\) and \(y\) satisfies \eqref{lowhyp56}
at error \(b_0\), with \(y\) satisfying \eqref{orthcore11},
then \(x\) satisfies \eqref{lowhyp56} at error \(2a+2b_0\).
Indeed adjoin \(y(D)\) on a fresh independent uniform coordinate
isometrically. With the source flag retained throughout, change
the pair of arguments of \(x,y\) in order as follows, writing
\(F=[X]\bmod p^j\),
\[
 (A+F,D)\ \to\ (A+F+D,D)\ \to\ (A+F+D,D+F)\
 \to\ (A,D+F)\ \to\ (A,D).
\]
The heights are \(a,b_0,a,b_0\). At the second change \(A+F+D\)
is independent of \((D,Z)\), and \(D,D+F\) are each independent
of \((A+F+D,Z)\). At the other changes the corresponding
independences follow by the same triangular substitutions.
Regrouping with the independent \(y\) as in Section
\ref{forget11} justifies each comparison. With \(F\) uniform
this gives \(x\preceq_a y,\ y\preceq_b z\Rightarrow
x\preceq_{2a+2b} z\) under the same hypothesis on \(y\).

\subsection{Subtracting entropy and specializing at six}\label{theta58}
We remove the contribution of the independent coordinates in
Section~\ref{source56} and specialize the resulting three-point inequality.

We distinguish the cone \(C_I\) fixed by permutations acting
off a finite coordinate set \(I\) from \(C_{\Omega_I}\) fixed
by all permutations preserving the coordinate tuple \(\Omega_I\).
The latter is contained in the former. In particular an opposite
\(T_I^-\in C_I\) need not be in \(C_{\Omega_I}\). Write
\[
 L_\theta(u)=P_{\Omega_I}(u\boxplus\theta T_I^-),\qquad
 \theta\ge0,\quad u\in C_I .
\]
We use the entropy properties of Section \ref{cof11} for arbitrary
finite coordinate sets, including orthogonality on disjoint
coordinate sets of the flags specified there. The distinction
between the two cones is needed for this operation.

\paragraph*{\normalfont\itshape Independence of the supporting coordinates.}
We verify that the projection in Section~\ref{source56} is independent of
the chosen support.

If \(x\) is fixed by the stabilizer of some finite tuple and
\(E\) is uniform on a finite abelian group, then
\(\langle T(E),x\rangle\ge0\).
Take uniform \(D\) independent of \(E\) and the tuple. By
independent addition,
\[
 \langle T(E),x\rangle
 =\langle T(E)\boxplus T(D),x\rangle
 =\langle T(E+D)\boxplus T(D),x\rangle\ge0
\]
by superadditivity and independence of both variables separately
from the tuple. This applies to any uniform tuple by giving
its alphabet a cyclic group law.

For disjoint \(I,J\) put \(u_K=u\boxplus\theta T_K^-\)
for \(K=I,I\cup J\). For \(x\in C_{\Omega_{I\cup J}}\), splitting
at \(I\cup J\) gives
\[
 \langle u_{I\cup J},x\rangle
 =\langle u,x\rangle+\theta\langle T_{I\cup J}^-,x\rangle
 \le\langle u_I,x\rangle .
\]
Indeed \(T_J\boxplus T_{I\cup J}^-=T_I^-\) by splitting on
\(J\) and the opposite identities. Use superadditivity and
the preceding positivity at \(T_J\). For \(x\in C_I\) the
reverse inequality holds by splitting at \(I\), superadditivity
and \(\langle T_J^-,x\rangle=0\).
Let \(p=P_{\Omega_{I\cup J}}u_{I\cup J}\),
\(p_1=P_{\Omega_I}u_I\). Then
\[
 \|p\|^2\le\langle u_I,p\rangle
 \le\langle u_I,P_I p\rangle
 \le\langle p_1,P_I p\rangle\le\|p_1\|\|p\|,
\]
since \(P_Ip=P_{\Omega_I}p\) by \eqref{forgetpair11}.
Conversely \(\langle p,p_1\rangle\ge
\langle u_{I\cup J},p_1\rangle\ge\|p_1\|^2\). Thus \(p=p_1\).
Taking unions proves the asserted independence. In particular
\(L_\theta\) is nonexpanding by choosing common supports.
It commutes with any local permutation by enlarging \(I\)
to include its coordinates. Such a permutation preserves the
tuple partition and the opposite from the complementary
coordinates. Consequently \(u\in C_Z\ \Longrightarrow\ L_\theta(u)\in C_Z\)
for any local variable \(Z\).

\paragraph*{\normalfont\itshape Projection from coordinate sets onto tuples.}
Let \(I,J\) be disjoint, \(x\in C_I,\ y\in C_J\), and \(A,E\) functions of
\(\Omega_I,\Omega_J\), respectively. The same inequality \eqref{proj57}
(Section~\ref{sub57part1}) holds with \(x_0=P_Ax,\ y_0=P_Ey\) if \(x,x_0\)
are orthogonal to every flag in \(C_K\) for \(K\) disjoint from \(I\).

Here are the details replacing the two nested projections
of that proof. The projection of \(y\) onto the fixed set of
permutations preserving \(E\) and acting off \(I\) equals
\(P_Ey\). Indeed if \(v\) is fixed by that subgroup then
for any finite family of permutations preserving \(E\), swap
\(I\) off their supports and off \(J\).

This fixes \(y,E\)
and moves \(v\) to a point fixed by the family at the same
distance to \(y\). Exhausting the stabilizer as in Section
\ref{avg52} proves equality of the two minimal distances.
In particular \(P_E y\) belongs to the closed convex hull of
that restricted orbit, by the argument of Section \ref{couple51}.

The map \(z\mapsto x\boxplus z\) on the closure of the union
of \(C_K\) for \(K\) disjoint from \(I\) is isometric by the
independent addition calculation in Section \ref{forget11}.
Indeed any finite list from the union is in one such cone,
and the proof there uses only orthogonality to the cone.

It therefore preserves geodesic segments. For \(w\) fixed by
the restricted group, the pairing \(\langle x\boxplus z,w\rangle\)
is concave along those segments by superadditivity and homogeneity.
It follows by taking the orbit hull that
\[
 \langle x\boxplus y,w\rangle\le
 \langle x\boxplus P_E y,w\rangle .
\]
For \(w\in C_{(A,E)}\) this proves the first norm bound in
the proof of \eqref{proj57} by testing at \(P_{(A,E)}(x\boxplus y)\).
For \(E\) constant the inequality for all \(w\in C_I\)
proves \(P_I(x\boxplus y)=x\boxplus P_*y\). In fact the
candidate belongs to \(C_I\) and its pairing with \(x\boxplus y\)
is at least its squared norm by superadditivity and orthogonality,
so the cone projection conditions hold.

Apply this last identity
with \(y_0\) and use \(P_Iw=P_Aw\) for \(w\in C_{(A,E)}\)
by \eqref{forgetpair11}. The remaining square calculation in
\eqref{proj57} is unchanged.

\begin{lemma}[Splitting after projection]\label{res:split58}
Let \(\theta\ge0\), \(u\in C_I,\ v\in C_J\), \(I\cap J=\varnothing\).
Put \(x=u\boxplus\theta T_I^-\), \(x_0=L_\theta(u)\). Assume
\[
 \langle x,w\rangle=\langle x_0,w\rangle=0
 \quad(w\in C_K,\ K\cap I=\varnothing).
\]
Then
\begin{equation}\label{split58}
 d(L_\theta(u\boxplus v),L_\theta(u)\boxplus L_\theta(v))^2
 \le 2(\|u\|+\theta\sqrt{\operatorname{Ent}(\Omega_I)})
       \|P_*L_\theta(v)\|.
\end{equation}
\end{lemma}
\begin{proof}
For \(u\in C_I,\ v\in C_J\) one has
\[
 (u\boxplus v)\boxplus\theta T_{I\cup J}^-
 =(u\boxplus\theta T_I^-)\boxplus(v\boxplus\theta T_J^-).
\]
Both sides add the same weights on simultaneous bands of
the two split entropy pairs, by \eqref{shiftopp11}.
Use the coordinate version of \eqref{proj57} above with
\(A=\Omega_I,\ E=\Omega_J\). Since \(0\in C_{\Omega_I}\),
\[
 d(x,x_0)\le\|x\|\le\|u\|+\theta\|T_I^-\|
 =\|u\|+\theta\sqrt{\operatorname{Ent}(\Omega_I)} .
\]
For independent uniform tuples one may first move them to
actual disjoint coordinate sets by matching fibers, using
equivariance of \(L_\theta\).
\end{proof}

\paragraph*{\normalfont\itshape The three nodes.}
We evaluate the inequality of Section~\ref{upper57} at the three points
needed for subtraction.

Use \(\theta=\ell(2-\eta'/2),\ R'=\ell(1+\eta'/2)\),
so \(\theta+R'=3\ell\). Write
\[
 \mathcal J(c)=L_\theta(\mathcal I_6((c_v)_{v=0,2,3})),\qquad
 A(v)=A_1+vA_2,\qquad E(v)=E_1+vE_2
\]
for the two indicated linear forms.
The map \(\mathcal J\) is equivariant on local flags and changes
by at most \(\sum_v d(c_v,c'_v)\) by contraction. For assignments
\(y,y'\) at lengths \(j+1,j\), suppressing reduction of the
second coordinate to length \(j\), put
\[
 W_y(E_1,E_2)=\mathcal J\big((y(E(v))\boxplus y'(E_2))_v\big),
 \qquad y_4(E(6))=P_{E(6)}W_y(E_1,E_2).
\]
The arguments are independent uniform modulo \(p^{j+1}\).
The last definition is unambiguous since \(E_2\) is independent
of \(E(6)\) and any two such choices are conjugate fixing \(E(6)\).

For comparison let \(x,x',q\) at lengths \(j+1,j,j+1\)
satisfy \eqref{orthcore11}. Suppose for every independent
uniform \(A_1,A_2\) and independent auxiliary data \(c_v\in C_Z\)
that
\begin{align}
 X_v&=\ell x(A(v))\boxplus\ell x'(A_2),\qquad
 U=q(A(6))\boxplus R'x'(A_2),\notag\\
 d(\mathcal J((X_v\boxplus c_v)_v),U\boxplus\mathcal J(c))^2
 &\le20\ell t\|P_*\mathcal J(c)\| .\label{comparison58}
\end{align}
This is the splitting condition. For example it follows
from \eqref{split58} of Lemma~\ref{res:split58} if the unprojected interpolation separates
as the sum of the two interpolations, the first becomes \(U\)
after \(L_\theta\), and the orthogonality requirements there hold
with \(\|x\|,\|x'\|\le t\). Indeed
\(\|\mathcal I_6((X_v)_v)\|\le6\ell t\) and
\(\theta\sqrt{2(j+1)\log p}\le 2\sqrt2\ell t\).
The exact interval calculations giving this condition will be
needed separately.

Suppose \(\|P_*W_y\|\le\pi\). Then, with
\(D=6d+2\sqrt{20\ell t\pi}\),
\begin{align}
 \ell x\preceq_d y,\quad\ell x'\preceq_d y'
 &\Longrightarrow q\preceq_D y_4,\label{forward58}\\
 y\preceq_d\ell x,\quad y'\preceq_d\ell x'
 &\Longrightarrow y_4\preceq_D q.\label{back58}
\end{align}
Take the two pairs \(A,E\) independent. Put
\(c_v=y(E(v))\boxplus y'(E_2)\).
By regrouping the two orthogonal independent summands,
\[
 X_v\boxplus c_v=
 (\ell x'(A_2)\boxplus y'(E_2))\boxplus
 (\ell x(A(v))\boxplus y(E(v))).
\]
Indeed the nonnegative sums of the two \(x\)-terms form a
cone by the rectangle rule of Section \ref{cof11} applied to
their rays. Every element is orthogonal to \(C_{(E_1,E_2)}\)
by \eqref{indpair11} applied first with the other argument
and the whole \(E\)-pair as the independent tuple. Apply
the rectangle rule again to this cone and \(C_{(E_1,E_2)}\).
No vanishing between the two \(y\)-terms is needed.

For the first implication shear the pair \(A\) by \(E\),
for the second shear \(E\) by \(A\). These permutations exist
by matching fibers of the uniform quadruple. Each displayed
sum moves by at most \(2d\) from the hypotheses on the two
pairs of arguments.

Thus \(\mathcal J((X_v\boxplus c_v)_v)\)
moves by at most \(6d\), and \(U\boxplus W_y\) by at most
\(D\), by \eqref{comparison58}. Project onto \((A(6),E(6))\),
whose partition is preserved by both shears. The projection is
\(q(A(6))\boxplus y_4(E(6))\). Indeed first isolate \(q(A(6))\)
by \eqref{forgetadd11}. In the remaining projection onto \(E(6)\)
the independent \(R'x'(A_2)\) adds a constant to all squared
distances and drops out. This proves both assertions.

\subsection{The successor step in the two-index induction}\label{triple59}
We apply the specialization of Section~\ref{theta58} to advance the
two-index induction of Section~\ref{rec50}.

We prove the arithmetic and approximation assertions. For the residue calculation we will need the following
two instances of \eqref{comparison58}, the lower and upper
instances.
\begin{align}
 (x,x',q)&=(G_{j+1},G_j,q_-),&
 \ell G_{j+1}&\preceq Cq_-,\label{minus59}\\
 (x,x',q)&=(H_{k,j+1},H_{k,j},q_+),&
 \mathcal K_\ell(Cq_+)&\preceq\ell H_{k+1,j+1}.
 \label{plus59}
\end{align}
Here \(q_\pm\preceq R'T\), and the assignments \(x,x',q_\pm\)
and \(\mathcal K_\ell(Cq_+)\) satisfy \eqref{orthcore11}. We
keep these interval properties separate from the induction.
Suppose \(0\le k\le j<n\) and use \(\mathcal B_{k,j+1}\)
and \(\mathcal B_{k,j}\) with assignments \(y,y'\).
Write
\[
 e=e_k,\quad d=d_k,\quad s=s_k,\quad
 R=6B_*^k\ell t^2,\quad D=3B_*^k\ell^{255},\quad
 \varsigma=9e/\ell .
\]
By \eqref{sizes55} and \(b_0-1\ge84(n+1)+9\) we have
\(e\ge30,\ 40CB_*^k t^2\le\ell,\ 10CD\le J\).

\paragraph*{\normalfont\itshape The two cyclic coordinates.}
We use two cyclic coordinates to perform the change of variables in
Section~\ref{theta58}.

Take distinct independent coordinate variables \(X,Y\) uniform
modulo \(Q=M_s,\ Q'=M_1\), respectively. For
\(v=0,2,3,6\) let \(g_v\) be the coordinate permutation with
\[
 g_v X=X+v[Y]\bmod Q,\qquad g_vY=Y,\qquad Z=g_6X .
\]
Thus \((Z,Y)\) is also a uniform pair. Use \eqref{lift55} for
\([X],[Y]\), possible by the block count since \(p^n/Q'\le J^{-59}\).
Denote the rational outputs by \(u,u'\).
There are \(a_p\in C_X,\ a'_p\in C_Y\) at distance at most
\(e\) from the respective reductions at good primes.

Indeed choose one admissible test for each variable and project
its assigned flag onto the variable. All its translates fixing
that variable are still admissible and the closed ball about the
rational reduction contains their convex hull. This argument
takes place after the isometric inclusion of the smaller residue
space.

In particular at a good prime, \(a_p,a'_p\) are each
within \(2e\) of the corresponding assigned flag for every
admissible test. Write
\[
 U_p=\mathcal J((g_v(a_p\boxplus a'_p))_{v=0,2,3}),
 \qquad b_p=P_Z U_p.
\]

\paragraph*{\normalfont\itshape The rational calculation.}
We compute the specialization of Section~\ref{theta58} over the rationals
before reduction.

We claim there is a finite admissible centered \(w\) such that
\begin{align}
 R_w&\le6R+4\ell t^2,\qquad
 \mathcal D(w)\le6D+2\ell^{255},\label{arith59}\\
 d(\bar w_p,b_p)&\le7e,\qquad \|P_*U_p\|\le7e
 \quad\text{off a fraction }2\varsigma+1/\ell.\notag
\end{align}
Here the opposite \(T_I^-\) for the two-coordinate set \(I\)
is used as a generating flag with the same moment and reduction
properties as in Section \ref{source56}, with variance
\(\log(QQ')\le t^2/400\).
Indeed take the signed index of Section \ref{opp197} already
over the rationals.

Its weight function has square one on the entropy
interval of the pair and zero elsewhere. Section \ref{all186}
therefore gives the centered Gaussian law with this variance.
Sections \ref{bridge191}--\ref{field193} identify the reductions
of its generating steps, whose individual heights are bounded by
\(\log 2\) as in Section \ref{source56}. Thus the same clipping
works simultaneously at all primes.

First add \(u,u'\) by \eqref{roundsum52} at \(c=2\), obtaining
\(z\) of radius at most \(2R+1\), height at most \(2D+\ell^{23}\)
and reduction within \(2e+1\) of \(a_p\boxplus a'_p\).
Round each \(g_vz\) at unit mesh with height no larger than
\(\mathcal D(z)\). Interpolate the three integral results at \(6\)
over \(\mathbb Q\), and center.

The uncentered radius is at most
\(R_1=3\lceil2R+1\rceil\le 6R+6\), the mean at most three in
absolute value. The additional height beyond \(3\mathcal D(z)\)
is at most \(\ell^{15}\). Indeed use the graph estimate for
\(W_{2R_1}\) in Section \ref{nodes11} and the evaluation
estimate preceding \eqref{jetcharge11} with \(3J\) there
replaced by \(\log6\). The total additional height is bounded by
\[
 16R_1^2\log(6R_1)+8R_1^3\log6+
 4R_1^2\log(4R_1+2)\le\ell^{15}.
\]
The same reduction argument as in Section \ref{height54}
bounds the distance to the interpolation of the reduced inputs
by one off a fraction at most \(2/\ell^2\), since the weighted
sum of squares is at most \(J^5\) and \(p>6\).
Consequently the centered output is within
\(3(2e+1)+3+1+3=6e+10\) of the interpolation before applying
\(L_\theta\).

Approximate \(\theta T_I^-\) by the clipping and mesh argument
of Section \ref{source56} with multiplier \(\theta\le2\ell\).
The radius is at most \(2\ell t^2\), height at most \(4\ell t^2\),
and the error at most one. Add by \eqref{roundsum52} at \(c=3\)
and project onto \(\Omega_I\) by \eqref{proj52} at \(c=4\).

The result \(w_1\) represents \(U_p\) with error at most
\(6e+13\), since the three initial flags are in \(C_{\Omega_I}\).
Project again onto \(Z\) at \(c=4\) to obtain \(w\). Separately
apply \eqref{proj52} to \(w_1\) with constant variable at \(c=4\).
As \(P_*w_1=0\), this bounds \(\|P_*U_p\|\) by
\(6e+13+2\ell^{-4}\).

The total radius is at most
\(6R+12+2\ell t^2\), and the height beyond \(6D\) is at most
\[
 3\ell^{23}+\ell^{15}+4\ell t^2+\ell^{31}+2\ell^{63}.
\]
All intermediate radii are at most \(2\ell^3\) and contributes
at most \(2J^2\). The two additions, reduction of interpolation
and three projections contribute in total at most
\(2J^6/|\mathcal P_0|+2/\ell^2+3/\ell^4\le1/\ell\)
in exceptional fraction. This proves \eqref{arith59}.

\paragraph*{\normalfont\itshape Testing the projection at every lift of the sixth coordinate.}
Fix a retained prime and any uniform \(L\bmod p^n\) within \(J^{-4}/2\) of
\([Z]\bmod p^n\). Move \(L\) fixing \(Z\) so that \((Z,L)\) is independent
of \(Y\), by conditional sampling as in \eqref{integer56}
(Section~\ref{sub56part1}).

This does not change distance of \(y_4(L\bmod p^{j+1})\)
to \(b_p\). Take \(L_2\) uniform modulo \(p^n\) within
\(J^{-59}\) of \([Y]\bmod p^n\) with \((Y,L_2)\) independent
of \((Z,L)\). For each node \(v\),
\[
 L+(v-6)L_2,\quad L_2
\]
are jointly uniform and are admissible tests for \(g_v X,Y\).
Indeed \(g_vX=Z+(v-6)[Y]\bmod Q\), so the mismatch is at most
\(J^{-4}/2+J^{-59}+6Q'/Q\le J^{-4}\) by the uniformity of \(Z\)
and \(Q/Q'\ge J^{45}\).
Pulling back by \(g_v^{-1}\) and using the \(2e\) bounds for
both nodes of the sum shows that
\[
 d(U_p,W_y(L-6L_2,L_2))\le12e ,
\]
where the arguments of \(W_y\) are reduced to length \(j+1\).
The fixed projection is nonexpanding, so by conjugacy
\(\|P_*W_y\|\le19e\) for all independent uniform inputs.
Projection onto \((Z,L)\) gives \(b_p\) on the left and
\(y_4(L\bmod p^{j+1})\) on the right. Indeed \(U_p\in C_{(Z,Y)}\)
and \(W_y\in C_{(L\bmod p^{j+1},L_2)}\), so use
\eqref{forgetcond11} twice. We have proved \eqref{close57}
at length \(j+1\), with \(Z\) taking the role of \(X\),
\(y_4\) that of \(y\), and \(e'=12e\).

\paragraph*{\normalfont\itshape The next assignment and its bounds.}
Use \eqref{source56eq} (Section~\ref{source56}) with source \(Cb_p\),
uniform coordinate \(Z\), modulus \(Q\), length \(j+1\) and \(m=2M_{s-1}\).

Call the result \(Y_*\). We have \(m\ge2p^n,\ mJ^5\le Q\).
By Section \ref{upper57} its period error is \(24Ce\).
The representative \(Cw\) has error \(7Ce\) and meets the
radius and height limits \(\ell^2,J\) by the inequalities at
the start of this subsection. Thus \eqref{rat56} gives error
\(31Ce+4\le32Ce\le e_{k+1}\), and \eqref{fixed56} gives
\(\|P_*Y_*\|\le32Ce\). The new radius and height satisfy
\begin{align*}
 C(6R+4\ell t^2)+\ell t^2+2&\le6B_*^{k+1}\ell t^2,\\
 C(6D+2\ell^{255})+\ell^{138}&\le3B_*^{k+1}\ell^{255}.
\end{align*}
The exceptional fraction for the lift is at most
\(2\varsigma+3/\ell\). For the order conditions we combine
the two old order tests, \eqref{arith59} and \eqref{fixed56}.
Even counting \eqref{arith59} twice gives
\(6\varsigma+5/\ell\le9e_{k+1}/\ell\).

At the remaining primes, \eqref{forward58} and \eqref{back58}
give \(q_-\preceq_{D'}y_4\preceq_{D'}q_+\), with
\[
 D'=6d+2\sqrt{380\ell t e}\le45d,\qquad
 \ell t e=B_*^{-k}d^2.
\]
By composition with \eqref{minus59},
\(\ell G_{j+1}\preceq_{2CD'}Cy_4\).
The last case of Section \ref{upper57} for cyclic alphabets
and the lower comparison of Section \ref{source56} give
\[
 \ell G_{j+1}\preceq_{2CD'+24Ce+2}Y_* .
\]
For the other direction use \eqref{comp57} with \(Cq_+\) and
error \(C(D'+24e)\). By \eqref{up55} and \eqref{orthcore11},
\(\|q_+\|\le R'\sqrt{(j+1)\log p}\le2\ell t\).
Apply \eqref{upper57eq} of Proposition~\ref{res:upper57eq} and then compose with \eqref{plus59}.
The resulting error is at most
\[
 2\left(C(D'+24e)+1+2\sqrt{6C\ell t\cdot32Ce}\right)
 \le 202Cd\le B_*d .
\]
The lower error also fits \(B_*d\). This proves
\(\mathcal B_{k+1,j+1}\) using the two residue comparisons
verified in the proof of Lemma~\ref{single256}.

\section{The initial case and cyclic permutations}\label{topic25}
For the induction of Section~\ref{triple59} the same interpolation points
must work for a family of cyclic permutations. Averaging supplies such a
choice and permits removal of the extra digits.

\subsection{Selecting interpolation points by averaging}\label{sample60}
We choose the interpolation points for the initial case of
Section~\ref{rec50} by averaging over the blocks.

We begin the proof of the initial case \(\mathcal B_{0,j}\).
The averaging takes place over
the rationals. The points at which we subsequently test the
result may depend on the prime.

\paragraph*{\normalfont\itshape One point from each block.}
We select a representative in each block for the initial estimate of
Section~\ref{rec50}.

Let \(u\) be a finite centered rational-model flag with
\[
 R_u\le R\le2\ell t^2,\quad \mathcal D(u)\le D\le J,\qquad
 \|u\|\le3\ell t/2 .
\]
Let \(g:\Z\to\operatorname{Isom}\) be a permutation action
preserving the origin, admissibility and degree and commuting
with reduction. By averaging the offset of the unit mesh,
choose an integral \(w\) of radius at most \(\lceil R\rceil\),
with \(d(w,u)\le1,\ \mathcal D(w)\le D\). Indeed the integral
over offsets of the sum of the sampled step heights is the
original integrated height. Write
\[
 K=\lceil\ell\rceil,\quad m'=\lceil8J^{10}/K\rceil,\quad
 N=Km',\qquad z_s=g(s)w,\quad r=\|w\|.
\]
Partition \(1,\ldots,N\) into \(K\) consecutive blocks of
size \(m'\). Select one point per block to form \(V\). Write
\(H_s=\mathcal I_s((z_v)_{v\in V})\), using saturated evaluation
as in Section \ref{fiber11} even if \(s\in V\). The dimension,
inclusion and division arguments there apply over \(\mathbb Q\)
before any use of Frobenius. In particular \(h=\|H_s\|\) is
independent of \(s\).

\begin{inputclaim}[Mean square error of the sampled interpolant]\label{res:sample60eq}
There exists a choice of \(V\) such that
\begin{equation}\label{sample60eq}
 \Psi:=N^{-1}\sum_{s=1}^N d(z_s,H_s/K)^2
 \le r^2-h^2/K^2+4r^2/K .
\end{equation}
\end{inputclaim}
\begin{proof}
To see this, for each choice use \eqref{Jup11} and
\eqref{Jenergy11} in the rational coefficient spaces. The
one-jet flag \(B_v[1]\) is exactly \(H_v\) by saturated
evaluation. Thus
\[
 \sum_{v\in V}\langle z_v,H_v\rangle\ge h^2+H\ge h^2
\]
where \(H\) is the sum of the defects \(H_a\) of the saturated
spaces. Take the points independently and uniformly. If \(v_i\)
is the selected point in block \(i\), resample just block \(i\)
and denote the resulting outputs by \(H_s^{(i)}\). Then
\(d(H_s,H_s^{(i)})\le2r\) by deleting and inserting the
two inputs, using zero at any unused node. Hence
\begin{align*}
 \mathbb E h^2
 &\le 2Kr^2+\sum_i\mathbb E\langle z_{v_i},H_{v_i}^{(i)}\rangle\\
 &=2Kr^2+\frac K N\sum_{s=1}^N\mathbb E\langle z_s,H_s\rangle .
\end{align*}
The equality uses independence of \(v_i\) and the resampled
array, whose law is unchanged. Since \(h\) may depend on the sample,
we keep it inside the expectation. We obtain
\begin{align*}
 \mathbb E(\Psi+h^2/K^2)
 &=r^2+\frac{2}{K^2}\mathbb E h^2
 -\frac{2}{NK}\sum_{s=1}^N\mathbb E\langle z_s,H_s\rangle\\
 &\le r^2+4r^2/K .
\end{align*}
At least one sample attains at most this upper bound.
\end{proof}

\paragraph*{\normalfont\itshape The output at zero.}
We compute the value of the interpolant at the point required in
Section~\ref{rec50}.

Fix this choice. Center \(H_0/K\) to obtain \(u'\).
Its mean before centering is \(\operatorname{av}(w)\), of
absolute value at most one. In particular
\begin{align}
 R_{u'}&\le R+4,\qquad \mathcal D(u')\le D+\ell^4,\label{cost60}\\
 \|u'\|^2&\le\|u\|^2-\Psi+23\ell t^2 .\label{drop60}
\end{align}
For the last inequality use \(r\le\|u\|+1\), so
\(2\|u\|+1+4r^2/K\le23\ell t^2\).
For the height take \(R_1=K\lceil R\rceil\le3\ell^2t^2\)
(the zero range is immediate). In the graph proof of
\eqref{kernjet11} each entry of the Taylor matrix is bounded
by \((2N)^{2R_1}\), since the nodes have absolute value at
most \(N\). Thus the height of the graph, including the
projection loss, is at most
\[
 A=KD+16R_1^2\log(2NR_1).
\]
The same bound holds for \(-\deg W_{2R_1}\) by the kernel
inequality. Evaluation at zero is coordinate projection.
Summing its degree inequalities and using the kernels
\(T W_{e-1}\) gives
\[
 K\mathcal D(u')=\mathcal D(H_0)
 \le-\deg W_{2R_1}+\sum_{e=1}^{2R_1}e\log 2
 \le KD+20R_1^2\log(2NR_1).
\]
Here \(8J^{10}\le N\le9J^{10},\ \log(2NR_1)\le20t,\ 3600\ell^3t^5\le\ell^4\).

\paragraph*{\normalfont\itshape One exceptional set for all evaluations.}
We make the choice of good primes uniform in the interpolation points of
Section~\ref{sample60}.

Remove primes dividing \(\prod_v v\prod_{v<v'}(v'-v)\).
Their number is at most \(2K^2\log N\). At the other primes put
\[
 c_{pe}=d_p(W'_e)-d_p(\overline{W_e})\ge0,\quad c_{p0}=0,
 \qquad H'_\sigma=\mathcal I_\sigma((\bar z_v)_{\bar v\in\bar V}).
\]
The graph argument gives \(\sum_p(\log p)c_{pe}\le A\).
For each integer \(s\) with \(\bar s\notin\bar V\), the two
steps of \(\overline{H_s}\) and \(H'_{\bar s}\) at
\(R_1-e+1\) contain \(\operatorname{ev}_{\bar s}\overline{W_e}\).
The latter image has dimension at least
\(d(W_e)-d_p(W'_{e-1})\), since the kernel is contained
in \((T-\bar s)W'_{e-1}\). The first step has dimension
\(d(W_e)-d(W_{e-1})\) and the second has dimension
\(d_p(W'_e)-d_p(W'_{e-1})\). The respective losses are
therefore at most \(c_{p,e-1}\) and \(c_{pe}\). This yields
\[
 \sup_{s:\bar s\notin\bar V}d(\overline{H_s},H'_{\bar s})^2
 \le 4R_1\sum_{e=1}^{2R_1} c_{pe}.
\]
The weighted sum of the right side is at most \(8R_1^2A\).
Since \(2K^2\log N+16R_1^2A\le J^4\) and
\(|\mathcal P_0|\ge J^9\), the supremum is at most one
outside a total fraction \(\ell^{-3}\), including collisions.

Suppose now \(d(\bar u_p,b_p)\le e\). At each retained prime,
put \(b'_p=K^{-1}\mathcal I_0((g(v)b_p)_{\bar v\in\bar V})\).
Reduction contracts distances. The preceding bound at zero,
the height of centering in distance, and \eqref{interplip11} give
\[
 d(\bar u'_p,b'_p)\le K^{-1}+1+(1+e)\le e+5.
\]
Also \(N\ge4p,\ K\le p/8\). At least \(N/2\) integers
\(1\le s\le N-p\) have \(\bar s\notin\bar V\), since each
excluded class occurs at most \(N/p\) times in this range.
Writing \(a_s=d(z_s,H_s/K)\), we have
\(\sum_{s=1}^{N-p}(a_s^2+a_{s+p}^2)\le2N\Psi\).
Some allowed \(s\) thus satisfies \(a_s+a_{s+p}\le\sqrt{8\Psi}\).
The two interpolants reduce within \(1/K\), after scaling,
of the same \(H'_{\bar s}/K\). Therefore
\begin{equation}\label{period60}
 d(g(p)b_p,b_p)=d(g(s+p)b_p,g(s)b_p)
 \le 2(e+1)+2/K+\sqrt{8\Psi}\le 3\sqrt\Psi+2e+5.
\end{equation}
This bound concerns the original \(b_p\), an important point
when several cyclic actions are used together.

\subsection{Simultaneous control of the cyclic permutations}\label{abs61}
We impose the cyclic symmetries needed in Section~\ref{sample60} without
losing the simultaneous estimate.

Use \(q_i=M_{3n+51-i}\) for \(0\le i\le n\), and independent
coordinate variables \(X_i\) uniform modulo \(q_i\). Let
\(g_i(v)\) send \(X_i\) to \(X_i+v[X_{i+1}]\bmod q_i\),
fixing all other coordinates. For each \(i<n\) this is an
action of \(\Z\). The variable at index \(n\) will be replaced
when necessary by a fresh one of the same size. Set
\[
 a=\ell(1-\eta/4),\quad b_1=\ell(1+\eta/2),\quad
 v_*=\rho\ell/t,\qquad
 F(E)=\mathop{\boxplus}_{h<n}aG_{n-h}(E_h).
\]
Here all \(E_h\) are independent uniform modulo \(p^n\), and
the indicated reduction is understood. For a coordinate set
\(I\) containing the first \(n\) coordinates write \(Z=\Omega_I\).
For \(b_p\in C_Z\) the estimate to be preserved is
\begin{equation}\label{abs61eq}
 d(F(E+[X])\boxplus b_p,F(E)\boxplus b_p)\le\delta
 \qquad(E\text{ independent of }Z).
\end{equation}
The shift uses the first \(n\) representatives.

\paragraph*{\normalfont\itshape Independent terms in the interpolant.}
We separate the independent contributions to the interpolant of
Section~\ref{sample60}.

\begin{lemma}[An independent constant summand]\label{res:constant61}
Let \(A,B\) be a uniform independent pair modulo \(p^n\),
jointly independent of a variable \(D_1\), and \(c_v\in C_{D_1}\).
For \(0\le j\le n\) and \(a\ge0\), the constant summand \(x=aG_j(A)\) satisfies
\begin{equation}\label{constant61}
 \mathcal I_0((x\boxplus c_v)_{v\in V})
 = Kx\boxplus\mathcal I_0((c_v)_{v\in V}).
\end{equation}
\end{lemma}
\begin{proof}
Realize \(A\) on actual coordinates disjoint from \(D_1\).
For its length \(j\) reduction use the complementary weight function
of Section \ref{cof11}, so \(x\boxplus x^c=aT(A\bmod p^j)\).
Realize the other digits separately. Then
\(x^-=x^c\boxplus aT_{\rm low}^-\) is opposite to \(x\)
and both pair to zero with each \(c_v\) by \eqref{shiftopp11}.

Thus every \(c_v\) splits at this pair by \eqref{opp11}.
On finite bands of the pair apply translation in each input
as in \eqref{shiftI11}. Approximation by simple weights gives
\eqref{constant61}.
\end{proof}

For \(0\le j<n\) put
\[
 x_v=aG_{j+1}(A+vB)\boxplus aG_j(B).
\]
We use the following independent-variable identity, proved by
Lemma~\ref{junction:lift} in Section~\ref{plane68}.
\begin{equation}\label{line61}
 \mathcal I_0((x_v\boxplus c_v)_{v\in V})=
 \mathcal I_0((x_v)_{v\in V})\boxplus\mathcal I_0((c_v)_{v\in V}).
\end{equation}
Here \(V\) is distinct modulo \(p\) and avoids zero.
For the distance statement, the shift by \(pB\)
does not affect the sum, by the second interval shear.
Consequently \eqref{elementarypair11} at length \(j+1\)
gives
\[
 d(\mathcal I_0((x_v)_v),Kx_0)=\sqrt{b_1^2-a^2}
 \le 2\ell/t .
\]
In particular, for a uniform tuple \(E_0,\ldots,E_n\)
independent of \(D_1\), denote by \(E(v)\) its first \(n\)
entries after adding \(vE_{i+1}\) to \(E_i\). Then
\begin{equation}\label{test61}
 d\left(K^{-1}\mathcal I_0((F(E(v))\boxplus c_v)_v),
 F(E(0))\boxplus K^{-1}\mathcal I_0((c_v)_v)\right)\le2/t .
\end{equation}
Separate the summands with indices outside \(\{i,i+1\}\) by \eqref{constant61} of Lemma~\ref{res:constant61},
using the remaining coordinates and \(D_1\) as the independent
variable at each step. Apply \eqref{line61} with \(j=n-i-1\)
and use \(K\ge\ell\). At \(i=n-1\) the second flag is zero.
Regrouping uses the independent addition rule, including
after interpolation since the interpolant is fixed by the
common stabilizer of all its inputs.

\paragraph*{\normalfont\itshape Preservation of the estimate.}
Adjoin the coordinate \(X_n\) to \(I\), writing \(I'\) for the enlarged set.
Assume \eqref{abs61eq} (Section~\ref{abs61}) and fix \(i<n\).

For \(E\) of length \(n+1\) independent of \(\Omega_{I'}\),
apply \eqref{abs61eq} at \(g_i(v)^{-1}E(v)\) and act by
\(g_i(v)\). Independence holds because \(g_i(v)\) permutes
the enlarged coordinate space. The shifted first argument
then agrees with \((E+[X])(v)\) except if
\([X_i]+v[X_{i+1}]\ge q_i\), an event of probability at most
\(Nq_{i+1}/q_i\le J^{-5}\). The two possible arguments in
position \(i\) are both uniform. By \eqref{move56} and entropy
domination, changing this term contributes at most one. Thus
\[
 d(F((E+[X])(v))\boxplus g_i(v)b_p,
   F(E(v))\boxplus g_i(v)b_p)\le\delta+1 .
\]
Interpolate, divide by \(K\) and use \eqref{test61} twice.
The full shifted tuple remains uniform independent of
\(\Omega_{I'}\) by conditioning. Therefore
\[
 b'_p=K^{-1}\mathcal I_0((g_i(v)b_p)_v)\in C_{\Omega_{I'}},
 \qquad \delta'\le\delta+1+4/t\le\delta+2 .
\]
One may adjoin an extra independent uniform variable to any
test of length \(n\), so the conclusion has the full
quantifier of \eqref{abs61eq}. Choose a new \(X_n\) outside
\(I'\) for the next step.

\paragraph*{\normalfont\itshape Termination.}
Start with \(I\) consisting of the first \(n\) coordinates,
\(b_p=aT(\Omega_I)\). Then \(\delta=0\) by \eqref{arbshear56}
(Section~\ref{sub56part2}) applied to each position, regrouping the other
independent terms at every step.

Since
\(\sum_{i<n}\log q_i\le t^2/400\), Section \ref{source56}
gives a centered \(u\) of radius \(\le\ell t^2+1\),
height \(\le2\ell t^2\), norm \(\le\ell t/10\) and reduction
error \(\le1\) everywhere.

At a given stage apply Section \ref{sample60} to each
\(g_i\) with this same \(u\). If every \(\Psi_i\le v_*^2\),
stop. Otherwise replace \(u,b_p\) using one of the indices
with \(\Psi_i>v_*^2\), retaining all the preceding exclusions
and adding those for this index. Define the targets to be
zero at excluded primes. The drop in squared norm is at least
\(v_*^2/2\), since \(v_*^2=\rho^2\ell^2/t^2\ge\ell t^4/\rho\).
There cannot be
\[
 L_*=\lceil8t^4/\rho^2\rceil
\]
such steps, as \(L_*v_*^2/2\ge4\ell^2t^2\). The estimates
were applicable throughout. Indeed \(L_*\le9v_*/t\) by
\eqref{sizes55}, so
\[
 \ell t^2+1+4L_*\le2\ell t^2,\qquad
 2\ell t^2+L_*\ell^4\le\ell^5,\qquad
 1+5L_*\le v_* .
\]
At termination discard also the exceptional sets for the
\(n\) final tests. Their total fraction including the earlier
losses is \(\le(L_*+n)\ell^{-3}\le\rho\).
Thus we have a single \(u\), a single family \(b_p\) and
a coordinate set \(I\) excluding the current \(X_n\), with
\begin{align}
 R_u&\le2\ell t^2,\qquad \mathcal D(u)\le\ell^5,\nonumber\\
 d(\bar u_p,b_p)&\le v_*,\qquad \delta\le v_*,\qquad
 \max_{i<n} d(g_i(p)b_p,b_p)\le6v_* .\label{end61}
\end{align}
The last assertion uses \eqref{period60} at the stopping
stage. This proves the implication under the stated interval hypotheses.

\subsection{From cyclic permutations to the initial case}\label{initial62}
We obtain the initial case of Section~\ref{rec50} from the permutations of
Section~\ref{abs61}.

Take \(1\le j\le n\)
and set
\[
 i=n-j,\quad Q=q_i,\quad m=2M_{2n+50},\quad
 Z=\Omega_{I\cup\{X_n\}},\quad X=X_i,\quad \lambda=\ell/a\le2 .
\]
In the subscript of \(\Omega\) we identify \(X_n\) with its
coordinate index. We have \(2p^j\le m,\ mJ^5\le q_n\le Q\)
and \(400\log Q\le t^2\). Use \(b=\lambda b_p\) in
\eqref{source56eq}.

\paragraph*{\normalfont\itshape Translation by a multiple of \texorpdfstring{\(p^j\)}{p to the j}.}
Let \(D\) be independent of \(Z\), and let \(S=S(D)\) be as in
\eqref{period56} (Section~\ref{source56}).

We may arrange that \(D\) is on
fresh coordinates, by conjugating with a permutation fixing
\(Z\). Put \(s=S/p^j\) and let \(\tau\) send \(X_n\) to
\(X_n+s\bmod q_n\), fixing all other coordinates.
In particular \(\tau b_p=b_p\). On variables take
\[
 h=g_{n-1}(p)\cdots g_i(p),\qquad g=h^{-1}\tau h .
\]
These actions fix \(D\). With \(U_n=X_n\) and
\(U_r=X_r+p[U_{r+1}]\bmod q_r\) for \(i\le r<n\), we have
\(hX_i=U_i\). Each \(U_r\) is uniform conditional on \(D\)
by the independent uniform \(X_r\). We claim
\[
 [\tau U_r]=[U_r]+p^{n-r}s\qquad(i<r\le n)
\]
simultaneously off a set of probability at most
\(\sum_{r=i+1}^n m/q_r\). Indeed exclude at each stage the
values for which the right side is outside \([0,q_r-1]\).
Their conditional fraction is \(|p^{n-r}s|/q_r\), also for
negative \(s\). The equalities now follow downwards by
substitution. At \(r=i\) only the congruence is needed.
Applying \(h^{-1}\) preserves the exceptional probability
and fixes \(S\). Thus
\[
 \Pr(gX\ne X+S\bmod Q)\le nm/q_n\le J^{-3},\qquad
 d(gb,b)\le2\lambda d(hb_p,b_p)\le24nv_* ,
\]
where the last step uses \eqref{end61} for each factor.
This proves \eqref{period56}.

\paragraph*{\normalfont\itshape Projection onto one entry.}
Take \(A\bmod p^j\) uniform independent of \(Z\). Extend \(A\) to \(E_i\bmod
p^n\) by independent higher digits, then supply the other \(E_h\)
independently. In \eqref{abs61eq} (Section~\ref{abs61}) project to
\((A,Z)\).

Conditional on \((A,Z)\) the tuple
\((E_h+[X_h])_{h\ne i}\) is uniform with independent entries,
just as the tuple \((E_h)_{h\ne i}\) is. Their flags therefore
drop out of the respective projections by \eqref{indpair11}.
The remaining summands are fixed by the stabilizer of \((A,Z)\).
Scaling by \(\lambda\) proves
\[
 d(\ell G_j(A+[X])\boxplus b,\ell G_j(A)\boxplus b)
 \le2v_* .
\]
In Section~\ref{source56}, apply Lemma~\ref{res:lowhyp56} with \(d_0=2v_*\) and
Lemma~\ref{res:upentropy56} for the upper bound. This gives
\[
 \ell G_j\preceq_{2v_*+1}Y,\qquad
 Y\preceq_{24nv_*+1}\ell T=\ell H_{0,j}.
\]
The equality follows from the independent digit decomposition
of entropy. Both errors are at most \(d_0=\sqrt{t\rho}\,\ell\).

\paragraph*{\normalfont\itshape The height and the exceptional primes.}
Use \(\lambda u\) for the rational representative of \(b\). Its radius is at
most \(4\ell t^2\le\ell^2\), its height at most \(2\ell^5\le J\) and its
reduction error at most \(2v_*\) outside a fraction \(\rho\). Equations
\eqref{rat56} (Section~\ref{sub56part3}) and \eqref{fixed56} now give
\begin{align*}
 R_{u_V}&\le5\ell t^2+2\le6\ell t^2,\qquad
 \mathcal D(u_V)\le2\ell^5+\ell^{138}\le3\ell^{255},\\
 d(\overline{u_V}_p,Y(E\bmod p^j))&\le(24n+2)v_*+4\le e_0,\\
 \|P_*Y(E\bmod p^j)\|&\le(24n+2)v_*+5\le2e_0 .
\end{align*}
Here \(e_0=tv_*\), and \(t\ge24n+7\). For the order
and fixed-part assertions the combined exclusion is at most
\(2\rho+3/\ell\le9\rho\), and for the lift it is at most
\(\rho+2/\ell\le9\rho\). For \(j=0\) take both flags zero.
This gives every \(\mathcal B_{0,j}\).

In particular, with the model of Lemma~\ref{family194} and the interval
identities \eqref{elementarypair11}, \eqref{line61},
\eqref{minus59} and \eqref{plus59} with \eqref{comparison58},
Sections \ref{triple59} and \ref{sand55} give \eqref{start50}.
Together with the long interval step this supplies the single
interval estimates \eqref{intervalheight11} and
\eqref{intervalred11} as detailed in Lemma~\ref{single256}.

\subsection{Removing the extra digits in the upper comparison}\label{digit63}
We remove the additional digits introduced in the projection argument of
Section~\ref{upper57}.

We reduce \eqref{plus59} to the case \(k=j\). In this subsection all
assignments used in independent sums satisfy \eqref{orthcore11}.
For \(E\bmod p^{r+1}\) write \(E=(N,L)\) in the sense
\([E]=[N]+p[L]\), and put
\[
 (\mathcal E_c x)(E)=cT(N)\boxplus x(L),\qquad
 \mathcal E=\mathcal E_1 .
\]
The construction is equivariant and preserves the orthogonality
condition by independent addition. Reduction to a shorter
positive length commutes with this construction if the length
of \(L\) is reduced by the same amount.

\paragraph*{\normalfont\itshape The carry.}
We isolate the effect of a carry on the projection of
Section~\ref{upper57}.

For an independent uniform pair \(E,E'\) with digits
\((N,L),(N',L')\), assume \(x\preceq cT\). Then
\begin{align}
 &(\mathcal E_c x)(E+vE')\boxplus(\mathcal E_c x')(E')\notag\\
 &\qquad=cT(N,N')\boxplus(x(L+vL')\boxplus x'(L')) .
 \label{carry63}
\end{align}
Indeed the high part of the first argument is
\[
 L+vL'+\left\lfloor([N]+v[N'])/p\right\rfloor\bmod p^r .
\]
It is uniform independent of \((N,N',L')\). The low pair
\((N+vN',N')\) is equivalent to \((N,N')\). Group its entropy
and absorb the displayed carry by \eqref{arbshear56}, using
independence of \(L'\) from \((L+vL',N,N')\) to put \(x'(L')\)
aside. This proves the formula for any integer \(v\).
Comparing \(v=1,0\) gives
\[
 x\preceq x'\ \Longrightarrow\
 \mathcal E_c x\preceq\mathcal E_c x',\qquad
 \mathcal E_c x\preceq cT
\]
where the second assertion uses \(x'=cT\). Also
\(\mathcal E_c(cx)=c\mathcal E x\).

\paragraph*{\normalfont\itshape Passing through the projection.}
We compare the two projections before removing the extra coordinates of
Section~\ref{upper57}.

\begin{lemma}[Interchanging the two projections]\label{res:K63}
For \(CR'\ge\ell\) we have
\begin{equation}\label{K63}
 \mathcal K_\ell(C\mathcal E_{R'} q)
 =\mathcal E_\ell(\mathcal K_\ell(Cq)).
\end{equation}
\end{lemma}
\begin{proof}
To verify it put \(S=L+L'\), \(s=CR'-\ell\ge0\).
The tuples \((N',E+E')\) and \((N',N,S)\) determine each
other, since \(N'\) and the low sum recover \(N\), hence
the carry. Their components in either grouping are independent.
Consequently
\[
 \ell T(N')\boxplus\ell T(E+E')=\ell T(N,N',S).
\]
In the expression to be projected separate \(\ell T(N')\)
from \(sT(N')\boxplus Cq(L')\), using independence of
\(E+E'\) from \(E'\). Apply this equality and regroup to get
\begin{align*}
 &(C\mathcal E_{R'}q)(E')\boxplus\ell T(E+E')\\
 &\qquad=\ell T(N)\boxplus
   (CR'T(N')\boxplus(Cq(L')\boxplus\ell T(S))).
\end{align*}
For the regrouping, \(N,N',L',S\) are jointly independent.
In particular the two multiples of \(T(N')\) combine on
one ray, with the other terms independent of \(N'\).
Project to \((N,L)\). The \(N'\)-term contributes a constant
to all squared distances by \eqref{indpair11}, and
\eqref{forgetadd11} retains \(\ell T(N)\) and projects the
last parenthesis onto \(L\). This proves \eqref{K63}.
\end{proof}

\paragraph*{\normalfont\itshape The three-point inequality after extension.}
We check that the extension preserves the inequality at the three nodes of
Section~\ref{theta58}.

For an independent uniform tuple \(D\) and local data \(z_v\)
on a variable independent of \(D\), we have
\begin{equation}\label{J63}
 \mathcal J((\ell T(D)\boxplus z_v)_v)
 =R'T(D)\boxplus\mathcal J((z_v)_v).
\end{equation}
Move \(D\) to its own coordinate set \(I\) and realize the
remaining variable on a disjoint set \(J_1\). By the split
translation argument of \eqref{constant61} the interpolant
is \(3\ell T_I\boxplus \mathcal I_6((z_v)_v)\).
Add \(\theta T_{I\cup J_1}^-\) before projection. Splitting
at the two coordinate pairs gives
\[
 (3\ell-\theta)T_I\boxplus
 (\mathcal I_6((z_v)_v)\boxplus\theta T_{J_1}^-).
\]
The first term is fixed by the tuple on \(I\) and has the
required orthogonality. Projecting to the full tuple leaves
it intact and projects the second term to \(\Omega_{J_1}\)
by the projection formula of Section \ref{theta58} with
zero first projection error. This gives \eqref{J63}.

Suppose \((x,x',q)\) satisfies \eqref{comparison58},
\(x,x'\preceq T,\ q\preceq R'T\). Replace it by
\[
 (\mathcal E x,\mathcal E x',\mathcal E_{R'}q).
\]
At each of \(0,2,3\), \eqref{carry63} separates the common
term \(\ell T(N,N')\) from the old input on the high parts.
Use \eqref{J63} with \(D=(N,N')\). At \(6\), the same
calculation with \(c=R'\) separates \(R'T(N,N')\) from
the old target. Adding this common term preserves distance
by Section \ref{forget11}. The right side of
\eqref{comparison58} only depends on the auxiliary data,
so the estimate persists unchanged.

It follows that it suffices to construct, at each \(k<n\),
a \(q^{(k)}\) for the triple
\begin{equation}\label{upperbase63}
 (\mathcal E G'_k,G'_k,q^{(k)}),\qquad
 q^{(k)}\preceq R'T,\quad
 \mathcal K_\ell(Cq^{(k)})\preceq\ell G'_{k+1}
\end{equation}
with the indicated orthogonality and \eqref{comparison58}.
Indeed take \(q_+=\mathcal E_{R'}^{j-k}q^{(k)}\). Iterating
\eqref{K63} of Lemma~\ref{res:K63} and the shear implication gives
\[
 \mathcal K_\ell(Cq_+)=
 \mathcal E_\ell^{j-k}(\mathcal K_\ell(Cq^{(k)}))
 \preceq\ell\mathcal E^{j-k}G'_{k+1}
 =\ell H_{k+1,j+1}.
\]
In the iteration the left assignment is dominated by
\(\ell T\) by transitivity through the right assignment.
This proves the reduction.

\section{Comparison of intervals and grading at equality}\label{topic26}
We construct the interval used in Section~\ref{sand55} from a triangular
function. Comparing two intervals identifies the equality case in which the
grading preserves the relevant length.

\subsection{Constructing an interval from a triangular function}\label{lift64}
We construct a short interval by approximating a triangular function.
Section~\ref{nested65} compares the construction at different lengths.

In this subsection the center and width
are arbitrary admissible parameters, written \(l,\xi\).
Set
\[
 a=l(1-\xi/4),\quad b=l(1+\xi/2),\quad
 I=(a,b),\quad h_I=\log(b/a),\quad
 f_I(u)=\max(0,\min(b-u,2u-2a)).
\]
Then \(2a+b=3l,\ 0\le f_I\le b\), and \(f_I>0\) exactly on
\(I\). Write \(d\mu=du/u\) on \([1,p)\).
The projection \(\mathcal K_l\) uses the multiplier \(l\)
in Section \ref{upper57}. For specialization at six we write
\(\mathcal J_{2a}=L_{2a}\mathcal I_6\) at \(0,2,3\).

\subsubsection{The assertions needed about one more digit}\label{sub64part1}
Fix a length \(j\) assignment \(G\) on \(I\). The induction hypotheses are equivariance, \eqref{orthcore11} (Section~\ref{sub41part3}),
invariance under multiplication by units, \(G\preceq G\), \eqref{oneint11},
and \(G^\uparrow\preceq\mathcal E G\), where the arrow means precomposition
with reduction from the next length.

We also use \(G\preceq T\).
For \(r\ge0\) and a bounded measurable nonnegative weight function
\(\gamma\) write \(x\in\mathcal L_G(r,\gamma)\) for a lift
relative to a fixed auxiliary model
for \(G\). It is equivariant, satisfies \eqref{orthcore11},
\(x\preceq rT\) and
\begin{align}
 \langle x(E),G^\uparrow(E)\rangle&=rjh_I,\nonumber\\
 x(E)&\sim_{\Xi_{j+1}}\mathop{\boxplus}_{i=0}^{j}
 D_{\beta_i}(e_i),\label{digit64}\\
 \beta_i&=\mathbf1_{i<j}r\mathbf1_I+
 \mathbf1_{i=0}\gamma\mathbf1_{I^c}+\mathbf1_{i=j}\gamma\mathbf1_I .
 \nonumber
\end{align}
There is also a condition in the auxiliary model, identifying
the new part with a line of weight function \(\gamma\). We specify
this condition below. The two summands indexed by \(0,j\)
must both be included when \(j=0\).

Here is the precise list of lift properties used in the
recursion. See Section~\ref{assemble256} for the order of construction.
\begin{enumerate}
\item The lifts of \((1,0)\) and \((1,1)\) include
\(G^\uparrow,\mathcal E G\), respectively. Lifts are homogeneous,
invariant under units and ordered by \(\preceq\) when both
parameters are ordered. They satisfy the shear by \(pB\) of
\eqref{pint11} with \(x\) in the first position and \(rG^\uparrow\)
in the second. For two lifts \(x,y\) of \((r,\gamma),(s,\psi)\),
\begin{equation}\label{pair64}
 \langle x(E),y(E)\rangle=rsjh_I+\int\gamma\psi\,d\mu .
\end{equation}
The lift conditions pass to simultaneous limits in distance
and in \(L^2(d\mu)\) for the weight functions at fixed \(r\), with a
bounded measurable limiting weight function. The entropy pairing is
\(rjh_I+\int\gamma\,d\mu\).
\item For \(0<c\le r,\ 0\le\gamma\le r,\ \gamma=0\) off \(I\),
\begin{equation}\label{cap64}
 x\in\mathcal L_G(r,\gamma)\ \Longrightarrow\
 \mathcal K_c x\in\mathcal L_G(c,\min(c,\gamma)).
\end{equation}
\item Let \(J_1=(a_1,b_1)\) be another admissible interval
of center \(l_1\), and \(x\in\mathcal L_G(l_1,l_1\mathbf1_S)\)
for a measurable \(S\). For independent uniform \(A,B\)
of length \(j+1\) write
\(X_v=x(A+vB)\boxplus l_1G^\uparrow(B)\).
There is \(q\in\mathcal L_G(b_1,\mathbf1_S f_{J_1})\) with
\begin{equation}\label{triangle64}
 \mathcal J_{2a_1}((X_v)_v)=
 q(A+6B)\boxplus b_1 G^\uparrow(B).
\end{equation}
The unprojected interpolant satisfies the orthogonality
needed for \eqref{split58}, and its interpolation separates
from independent data as in \eqref{line61}. We need this
separation also for general finite node sets with the
corresponding \(x,rG^\uparrow\).
\end{enumerate}
In \eqref{triangle64} the old interval determines \(G\)
and the new interval determines the subtraction. They can
differ.

\paragraph*{\normalfont\itshape The quantitative limit.}
Take
\[
 J_1=I,\qquad S=[1,p),\qquad x=l\mathcal E G.
\]
 Write \(q_I\) for the
resulting lift of \((b,f_I)\). For \(m\ge1\) let \(Z_m=\mathcal K_l(mq_I)\).
Since \(mb\ge l\), \eqref{cap64} (Section~\ref{sub64part1}) gives the
parameters \((l,\gamma_m)\) with \(\gamma_m=\min(l,mf_I)\). Inside \(I\),
\[
 (l-\gamma_m)^2\le(l-m(b-u))_+^2+
 (l-2m(u-a))_+^2 .
\]
The two functions on the right are supported, within \(I\),
on intervals of lengths at most \(l/m,l/(2m)\). Integrate
the squares of the linear functions using \(1/u\le1/a\).
This gives
\begin{equation}\label{tail64}
 \int(\gamma_m-l\mathbf1_I)^2\,d\mu
 \le a^{-1}\left(\frac{l^3}{3m}+\frac{l^3}{6m}\right)
 \le l^2/m .
\end{equation}
By \eqref{pair64} the squared distance between \(Z_m(E)\)
and \(Z_{m'}(E)\) equals \(\int(\gamma_m-\gamma_{m'})^2d\mu\).
Thus for real \(m,m'\ge1\),
\[
 d(Z_m(E),Z_{m'}(E))\le l(m^{-1/2}+{m'}^{-1/2}).
\]
Take the limit in \(m'\) along the positive integers and divide
the limiting flag by \(l\).
This yields a lift \(G_1\) of \((1,\mathbf1_I)\) and, for
every real \(m\ge1\),
\begin{equation}\label{limit64}
 d(\mathcal K_l(mq_I)(E),lG_1(E))^2\le l^2/m,\qquad
 \mathcal K_l(mq_I)\preceq lG_1 .
\end{equation}
The order follows by comparison of parameters. The same
pairing shows uniqueness at fixed parameters in the chosen
model. In particular \eqref{triangle64} holds for this \(q_I\)
whenever constructed from the stated data in that model.

Each \(\beta_i\) for \(G_1\) is \(\mathbf1_I\) and the entropy
pairing is \((j+1)h_I\). Unit invariance and self-comparison
hold, and
\[
 G^\uparrow\preceq G_1\preceq\mathcal E G,\qquad
 G_1^\uparrow\preceq(\mathcal E G)^\uparrow
 =\mathcal E(G^\uparrow)\preceq\mathcal E G_1 .
\]
Here use \eqref{carry63} and reduction. Starting at zero,
this proves \eqref{oneint11}, \eqref{lenint11} and
\eqref{pint11} conditionally on the lift properties, with
the full induction hypotheses preserved at each step.

\paragraph*{\normalfont\itshape Both comparisons at the short interval.}
Restore the notation of Section \ref{sand55}.

For the upper
comparison use the wider interval \(I'\) at \(\eta'\), with
\(G=G'_k,\ l=\ell,\ b=R'\). Then \(q^{(k)}=q_{I'}\)
satisfies \eqref{upperbase63} by \eqref{limit64} with
\(m=C\). For the lower comparison take \(G=G_j\) for the
narrower interval \(I\), \(S=I,\ J_1=I'\), and
\(x=\ell G_{j+1}\). The lift in \eqref{triangle64} now has
parameters \((R',\mathbf1_I f_{I'})\). For \(u\in I\),
\[
 b'-u\ge b'-b=\ell/C,\qquad
 2u-2a'\ge2(a-a')=\ell/C .
\]
Since \(CR'\ge\ell\), parameter comparison gives
\(\ell G_{j+1}\preceq Cq_-\). In both cases the two input
assignments before scaling are dominated by entropy. Their
norms are at most \(\sqrt{(j+1)\log p}\le t\) by
\eqref{up55}, since \eqref{orthcore11} implies zero fixed
projection. The separation and orthogonality in item 3,
followed by \eqref{split58}, give \eqref{comparison58} with
the constant \(20\ell t\) calculated there. This proves
\eqref{minus59} and, by Section \ref{digit63}, \eqref{plus59}
from the listed properties.

\subsection{Comparison of two different intervals}\label{nested65}
We compare the two projections in Section~\ref{lift64} in the order needed
for induction on the interval length.

The two lifts in \eqref{subint11} need not use a common
auxiliary model. We compare them before taking limits by
the projection argument.

\paragraph*{\normalfont\itshape Order under the two projections.}

\begin{lemma}[Preservation of order under projection]\label{res:Korder65}
Suppose \(x\preceq y\) and \(x,y,\mathcal K_c x,\mathcal K_c y\) satisfy
\eqref{orthcore11} (Section~\ref{sub41part3}). Then
\begin{equation}\label{Korder65}
 \mathcal K_c x\preceq\mathcal K_c y .
\end{equation}
\end{lemma}
\begin{proof}
Take independent uniform \(A,B,D,F\) on the common group.
Write \(W_x(A,B)=x(B)\boxplus cT(A+B)\).
The four variables \(B,A+B,F,D+F\) are independent uniform.
Regrouping the \(x,y\) terms together and the entropy terms
together gives
\[
 W_x(A+D,B+F)\boxplus W_y(D,F)
 = W_x(A,B)\boxplus W_y(D,F) .
\]
Indeed \(x(B+F)\boxplus y(F)=x(B)\boxplus y(F)\), and the
two entropy sums are \(cT(A+B,D+F)\) by the invertible shear
on the pair. Project onto \((A,D)\), equivalently \((A+D,D)\).
On either side \eqref{proj57} gives the sum of the individual
projections, since \(P_*(\mathcal K_c y)=0\).
The needed orthogonality of \(W_x\) follows by independence
of \(B,A+B\). This proves \eqref{Korder65}.
\end{proof}

Next let \(X_v,Y_v\) be equivariant assignments on one group
with \(X_v\preceq Y_v\) for \(v=0,2,3\). Suppose the interpolant
on independent inputs \(X_v(A)\boxplus Y_v(B)\) separates
and the hypotheses of \eqref{split58} hold with
\[
 \Phi(A)=\mathcal J_\theta((X_v(A))_v),\qquad
 \Psi(B)=\mathcal J_\theta((Y_v(B))_v),\quad P_*\Psi=0 .
\]
Then the interpolant followed by subtraction on the joint
inputs is exactly \(\Phi(A)\boxplus\Psi(B)\), since the
right side of \eqref{split58} vanishes. Repeat with
\((A+B,B)\). The input at each node is unchanged by the
shear, so \(\Phi\preceq\Psi\).

\paragraph*{\normalfont\itshape Induction on length.}
Write \(I_1\subset I_2\), let \(G_i\) be the corresponding length \(j\)
flags, \(G_i^+\) the next ones, and suppose \(G_1\preceq G_2\). At length
zero this holds. Use the parameters \(a_1,b_1,l_1\) of \(I_1\) for both
calculations. Apply \eqref{triangle64} (Section~\ref{sub64part1}) to
\(l_1\mathcal E G_i\) with the full set \(S\).

Denote the resulting triangular lifts over
\(G_1,G_2\) by \(q_1,q_2\), respectively. Both have parameters
\((b_1,f_{I_1})\). At each node the assignment on the pair is
\[
 X_{i,v}(A,B)=l_1(\mathcal E G_i)(A+vB)
             \boxplus l_1G_i^\uparrow(B).
\]
We have \(X_{1,v}\preceq X_{2,v}\). Indeed for independent
pairs \((A,B),(D,F)\) the four variables
\(A+vB,D+vF,B,F\) are independent. Group the first two
and the last two. Use \eqref{carry63} for the extension
order and reduction for the order of \(G_i^\uparrow\).
Each of the two sums is thus unchanged when the second
pair is added to the first.

Apply the preceding result to \(X_{1,v},X_{2,v}\). The
individual outputs are
\(q_i(A+6B)\boxplus b_1G_i^\uparrow(B)\), with zero fixed
part by independent addition. Project the resulting shear
identity onto \((A+6B,D+6F)\). Indeed the change
\[
 (A,D,B,F)\longmapsto(A+6B,D+6F,B,F)
\]
is invertible over every residue ring. The first block is independent
of both \((B,F)\) and \((B+F,F)\). In each second block the two
entries are independent, so the sum of the two discarded flags
belongs to \(\mathcal N\). Regroup by \eqref{regroup248} and apply
\eqref{indpair11}. This proves \(q_1\preceq q_2\).

For \(m\ge1\) both \(Z_i=\mathcal K_{l_1}(mq_i)\) satisfy
\eqref{cap64}, since \(f_{I_1}\) is supported inside both
intervals in the sense of vanishing on their complements.
Therefore
\[
 Z_1\preceq Z_2\preceq l_1G_2^+ .
\]
The first comparison follows from \eqref{Korder65} of Lemma~\ref{res:Korder65}, the
second from \(\min(l_1,mf_{I_1})\le l_1\mathbf1_{I_2}\)
inside the second model. This use of truncation on both
sides avoids a separate fixed-point computation for
\(\mathcal K_{l_1}\). By \eqref{limit64},
\(Z_1\to l_1G_1^+\). Contraction of addition passes the
identity to the limit, and division by \(l_1>0\) gives
\(G_1^+\preceq G_2^+\). This proves \eqref{subint11} from
the same lift properties as before.

\subsection{Grading in a case of equality}\label{equal66}
We study the equality case of the grading inequality. The resulting
functoriality will be used in Section~\ref{sat67}.

We give a direct argument for the compatibility. All coefficient spaces in this subsection are over the residue field. Let \(P\) denote either
addition of two flags or interpolation at a fixed point
outside a fixed nonempty finite set of distinct rational
nodes.

We write \(z=P((x_i)_i)\). For a subobject \(A\)
write \(x|A\) for the restriction by intersection and
\(x\bmod A\) for the image filtration. Use the original
dimension on each subquotient, without renormalizing.
Write \(\deg_f x\) for the integral of the weights with
respect to this dimension, unrelated to arithmetic degree.

\paragraph*{\normalfont\itshape Two functorial inequalities.}
We compare the maps induced by grading and by restriction for the
construction of Section~\ref{nested65}.

\begin{lemma}[Restriction and quotient inequalities]\label{res:two66}
For a subobject \(A\) and either operation \(P\) above,
\begin{equation}\label{two66}
 P((x_i|A)_i)\le z|A,\qquad z\bmod A\le P((x_i\bmod A)_i).
\end{equation}
\end{lemma}
\begin{proof}
For addition these follow by mapping the intersections
defining the sum of filtrations. For interpolation a polynomial
with all coefficients in \(A\) satisfying the restricted
conditions satisfies the original ones. Mapping a polynomial
to a quotient maps each Taylor coefficient into the indicated
image.

Evaluation commutes with both coefficient maps.
This proves the assertions for integral data. For real data
approximate after common dilation by powers of \(p\). Restriction
and image commute with weight rounding. They are continuous
in distance. Indeed the graded map for the single cut \(A\)
is nonexpanding and its squared distance is the sum of the
two squared distances.

Stepwise order passes to the limit by
the joint weight estimate in Section \ref{fiber11}. This also
proves the assertions on any interval of the subobject lattice.
\end{proof}

Furthermore
\[
 \deg_f z=\sum_i\deg_f x_i,\qquad
 \deg_f(x|A)=\langle\chi_A,x\rangle,\qquad
 \deg_f(x\bmod A)=\deg_f x-\deg_f(x|A).
\]
The first equality uses \eqref{mean11} for interpolation and
the joint law for addition. The other two follow by counting
each step. In particular
\[
 D(A)=\deg_f(z|A)-\sum_i\deg_f(x_i|A)\ge0.
\]

\begin{inputclaim}[Grading at equality]\label{res:comm66}
Let \(P\) be addition or interpolation off the nodes as above,
\(z=P((x_i)_i)\), and \(V\) a flag satisfying
\begin{equation}\label{equal66eq}
 \langle V,z\rangle=\sum_i\langle V,x_i\rangle .
\end{equation}
Then \(D(V(s))=0\) for every \(s\), and on each finite grading
\(R\) at steps of \(V\),
\begin{equation}\label{comm66}
 Rz=P((Rx_i)_i).
\end{equation}
\end{inputclaim}
\begin{proof}
Expand a bounded \(V\) in steps. The constant terms cancel, giving
\[
 0\le\int_{\mathbb R}D(V(s))\,ds
 =\langle V,z\rangle-\sum_i\langle V,x_i\rangle=0 .
\]
For arbitrary \(V\) put \(V_R=\max(-R,\min(V,R))\).
The step expansion before applying \eqref{equal66eq} gives
\[
 0\le\int_{-R}^R D(V(s))\,ds
 =\langle V_R,z\rangle-\sum_i\langle V_R,x_i\rangle
 \le d(V_R,V)\Big(\|z\|+\sum_i\|x_i\|\Big).
\]
Here the last inequality follows from \eqref{equal66eq} and
Cauchy--Schwarz on each joint distribution with \(V\).
Now \(d(V_R,V)\to0\), so monotone convergence gives zero
integral on \(\mathbb R\).

The function \(s\mapsto D(V(s))\) is left continuous.
Indeed the steps converge in dimension from the left, hence
their indicators converge in second moment. Thus
\(D(V(s))=0\) at every cut. Also \(D(0)=D(1)=0\) for the
zero and full objects.

At any two such cuts \(B\le A\), the first inequality of
\eqref{two66} of Lemma~\ref{res:two66} at \(A\) is equality since the means agree.
To see this, integrate the nonnegative step dimension
differences and again use left continuity. Now apply the
second inequality inside \(A\) to the quotient by \(B\).
It reads
\[
 (z|A)\bmod B\le P(((x_i|A)\bmod B)_i).
\]
The difference of means is \(D(A)-D(B)=0\), so this too
is equality.
This proves \eqref{comm66}, since the operations respect the direct sum of the
successive quotients. For \(z=x\boxplus y\) the norm
identity and preservation of all three norms give
\[
 \langle Rx,Ry\rangle=\langle x,y\rangle,\qquad
 d_V(x,y)=d(x,y)
\]
by \eqref{gradedlim11}. This proves the equality criterion
without needing simultaneous splitting of three arbitrary
flags.
\end{proof}

\paragraph*{\normalfont\itshape Repeated grading.}
We determine when a second grading preserves the equality in
Section~\ref{equal66}.

We describe the limiting operation needed.
We use the ultrafilter lemma and the ultrafilter convergence
theorem~\cite[pp.~2--3]{Kruckman}. On an infinite index set,
extend the cofinite filter to obtain a free ultrafilter.
On a directed set the tails have the finite intersection
property, so some ultrafilter contains them all. Every bounded
real family has a unique limit along the chosen ultrafilter,
by compactness and the Hausdorff property of a closed bounded
interval containing its values.

We shall also use families bounded only on a member of the
ultrafilter. Extend their restrictions by zero elsewhere.
For finitely many such families the intersection of the bounding
sets still belongs to the ultrafilter. Consequently every closed
relation on a fixed finite list of values persists in the limit.
This applies separately to each list, even in an uncountable
collection. It does not require the intersection over all lists.

For each \(V_d\) use finite chains with increasing band
weights tending to \(V_d\) in second moment. First take
a nonprincipal ultralimit in this approximation, then a
nonprincipal ultralimit in \(d\). Denote the map on fixed
flags by \(\mathcal R\). The metric identities are
\begin{equation}\label{R66}
 \|\mathcal R x\|=\|x\|,\qquad
 d(\mathcal R x,\mathcal R y)=\lim_{\mathcal U,d}d_{V_d}(x,y).
\end{equation}
Here the constant family of input flags has uniformly
integrable squared weights, since all gradings preserve the
individual laws. We recall how the operations on these
families can be read in the limit. On each finite coefficient
power take sequences of subobjects modulo zero ultralimit
of dimension distance.

Write \(\partial(A,B)=\dim A-\dim(A\cap B)\) and
\(\Delta(A,B)=\partial(A,B)+\partial(B,A)\).
In each factor, modularity and rank-nullity give
\[
 \begin{aligned}
 \partial(A+C,B+C)&\le\partial(A,B),&
 \partial(A\cap C,B\cap C)&\le\partial(A,B),\\
 \partial(TA,TB)&=\partial(A,T^{-1}TB)\le\partial(A,B),&
 \partial(T^{-1}A,T^{-1}B)&=\partial(TT^{-1}A,B)\le\partial(A,B).
 \end{aligned}
\]
For the first inequality use
\(\partial(A+C,B+C)=\partial(A,B+C)\), and for the second use
\(\partial(A\cap C,B\cap C)=\partial(A\cap C,B)\).
Directed distances add on external products. Thus each finite
expression descends, and \(|\dim A-\dim B|\le\Delta(A,B)\)
gives a well-defined dimension. It is strict since for nested
classes the dimension difference is their distance.

In particular the resulting system again admits linear equations
over the same field. Indeed, for coefficient matrices \(P,T\),
\[
 \operatorname{pr}_1\{(x,y)\in A\times B:Tx=Py\}
       =A\cap T^{-1}(PB)
\]
is an identity of finite operations, also with any extra
coordinates retained in \(A\). It holds before taking classes
and hence afterwards. The realization by symbols in
Section~\ref{strict159}, with the coefficient field in place
of \(\mathbb Q\), uses only these projection identities and
finite operations. It applies to this quotient independently
of the construction of the ranks in that section.

Here are details of the completeness and step conventions. Write \([A_i]\) for the class of a
family of subobjects modulo zero dimension distance along
an ultrafilter \(\mathcal U\). At fixed arity the distances
\(\rho_i\) are uniformly bounded. From a Cauchy sequence
of classes select a subsequence \([A_i^n]\), \(n\ge0\),
with successive distances less than \(2^{-n}\). For each
\(i\) take the largest \(N_i\in\mathbb N\cup\{\infty\}\)
such that
\[
 \rho_i(A_i^j,A_i^{j+1})\le2^{-j}\qquad(0\le j<N_i).
\]
\(\{i:N_i\ge n\}\in\mathcal U\) for every \(n\)
by finite intersection. Take \(B_i=A_i^{N_i}\) for finite
\(N_i\), and use the limit in the complete factor otherwise.
On this set \(\rho_i(A_i^n,B_i)\le2^{1-n}\). Hence
\([B_i]\) is the required limit. This works also for the
ultrafilter on a chain in Section \ref{minimal215}.

In particular this proof does not require a decreasing sequence
of members of \(\mathcal U\) with empty intersection.
For a fixed chain of bands in a grading, each quotient \(A/B\)
uses the closed interval \([B^r,A^r]\) in arity \(r\), with
dimension measured from \(B^r\). The finite product of these
intervals is complete for the sum distance. Scalar matrices act
separately on the quotients, and the masses telescope to one.
Thus these gradings supply complete factors for both successive
limits in \eqref{R66}. For fixed \(d\), \eqref{gradedlim11}
identifies the inner distance limit with \(d_{V_d}(x,y)\).
The outer limit exists since this distance is at most \(d(x,y)\).

For flags \(x_i\) of mass one assume
\[
 \lim_{A\to\infty}\lim_{\mathcal U}
 d(x_i,\operatorname{clip}_{[-A,A]}x_i)=0 .
\]
It suffices here and below that for each positive tolerance
the clipping bound hold on a member of \(\mathcal U\).
Clip at the integers \(\pm m\) and round down to the
mesh \(p^{-m}\), obtaining \(x_i^m\). The bounded common
grid gives a flag \(X_m\) by taking the class of each step.
For two such grids the joint masses are finite differences
of dimensions of intersections, so
\[
 d(X_m,X_l)=\lim_{\mathcal U}d(x_i^m,x_i^l).
\]
The right side tends to zero as \(m,l\to\infty\) by the
clipping hypothesis and the rounding bounds. Completeness
gives a flag \(X\). Applying the same calculation to two
families and using the triangle inequality gives
\(d(X,Y)=\lim_{\mathcal U}d(x_i,y_i)\).

\begin{lemma}[Limiting step at an atom]\label{res:ultracut66}
For every real \(a\), including atoms of the limiting law,
\begin{equation}\label{ultracut66}
 X(a)=\bigwedge_{b<a}[x_i(b)] .
\end{equation}
\end{lemma}
\begin{proof}
For fixed \(b<a\) put \(s=(a+b)/2\). For large \(m\),
\(X_m(s)\le[x_i(b)]\), and the dimension of \(X(a)\)
outside \(X_m(s)\) is at most \(d(X,X_m)^2/(a-s)^2\)
by the joint weights. Conversely for \(t<b<a\) and
large \(m\) one has \([x_i(b)]\le X_m((t+b)/2)\).
The same bound with gap \((b-t)/2\) gives
\([x_i(b)]\le X(t)\) on letting \(m\to\infty\).

Take the meet on the right of \eqref{ultracut66} and
use left continuity as \(t\uparrow a\). For instance,
constant weights \(a-1/i\) on the positive integers
give the full limiting step at \(a\) along a free
ultrafilter although every step at \(a\) is zero.
\end{proof}

Two consequences will be useful. If the law is a fixed \(\mu\),
then \(\Delta([x_i(b)],[x_i(a)])=\mu([b,a))\to0\) as \(b\uparrow a\).
Thus \(X(a)=[x_i(a)]\) even when \(\mu\{a\}>0\).
For varying laws a sufficient condition for the clipping hypothesis
is approximation, to each tolerance \(\eta>0\), by flags \(z_i\)
in a common bounded range \([-C,C]\) with
\(\lim_{\mathcal U}d(x_i,z_i)\le\eta\). Indeed for \(A\ge C\),
\[
 d(x_i,\operatorname{clip}_{[-A,A]}x_i)
 \le 2d(x_i,z_i)
\]
by contraction of scalar clipping on the joint distribution.

\begin{junction}[Interpolation in the coefficient limit]\label{junction:limit}
Let \(x_{i,v}\) be flags on the factors above, indexed by a fixed
finite set of distinct nodes over the common infinite perfect field of characteristic \(p\), with
the clipping hypothesis at each node. The nodes and the evaluation
point are independent of the factor.
Write \(X_v\) for their limiting flags. Addition and interpolation
at any fixed point, including a node, commute with this passage to
the limit. In particular the output family satisfies the clipping
hypothesis and has limit \(\mathcal I_s((X_v)_v)\).
\end{junction}
\begin{proof}
For integral inputs of common bounded ranges, the step of a
sum is a finite join of intersections. At an ordinary point
each jet condition is an inverse image under a fixed scalar
matrix, and evaluation is a matrix image of the intersection.
These operations descend to classes by the directed distance
inequalities preceding \eqref{ultracut66}.

At a node the same finiteness holds for the saturated evaluation
in Section~\ref{fiber11}. Indeed fix the integral ranges \(r_v\),
write \(R=\sum_v r_v\), and choose \(e=2R+1\).
At every level \(-R\le a\le R\) we have \(e\ge R-a+1\).
In a common affine chart, division in Section~\ref{jets11}
gives, for \(l\ge1\),
\[
 \ker(\operatorname{ev}_s|_{B_a(l)})=(T-s)B_a(l-1),\qquad
 \dim\operatorname{ev}_s B_a(l)=\dim B_a(l)-\dim B_a(l-1).
\]
The difference is independent of \(s\). Evaluating away from the
nodes gives \(d_a\) for \(l\ge R-a+1\). At the prescribed point
the images are nested by multiplication by a linear form of
value one there. Strictness therefore identifies every image
for \(l\ge e\) with the one for \(l=e\). Thus a single finite expression per level
suffices in every factor, independently of its dimension system.

For a finite list of possibly varying inputs satisfying the
clipping hypothesis, write \(e_{i,v,m}=d(x_{i,v},x_{i,v}^m)\).
For either operation \(P\) the output error is at most
\(\sum_v e_{i,v,m}\), whose ultralimit tends to zero as \(m\to\infty\).
For fixed \(m\) the rounded outputs have a common bounded range
by monotonicity and comparison with constant flags. Thus the
output also satisfies the clipping hypothesis. For fixed \(m\)
let \(D=p^m\). The flags \(D x_{i,v}^m\) have integral range
at most \(mD\). The definition on this mesh and \eqref{frobnode11}
give
\[
 D\mathcal I_s((x_{i,v}^m)_v)
 =\mathcal I_{s^{1/D}}((D x_{i,v}^m)_{v^{1/D}}).
\]
The same rooted points work in every factor and in the limit
(see also \eqref{scaleI11} for three fixed nodes). The integral
calculation followed by division by \(D\) therefore identifies
the limit of the rounded outputs with the operation on the
limiting rounded inputs. For sums use homogeneity instead.

Only now let \(m\to\infty\). Writing \(Z\) for the limiting output
and \(X_v^m\) for the limit of the rounded inputs, we have
\[
 d(Z,P((X_v)_v))\le
 \lim_{\mathcal U,i}\sum_v e_{i,v,m}
 +\sum_v d(X_v^m,X_v)\longrightarrow0 .
\]
\end{proof}

Apply Lemma~\ref{junction:limit} first to the finite gradings,
then to the sequence in \(d\). This proves \eqref{comm66} for \(\mathcal R\)
if \eqref{equal66eq} holds with \(V_d\) for all sufficiently
large \(d\).

It also shows that a group preserving each
\(V_d\) eventually, element by element, acts on these
gradings. Each element acts componentwise where it preserves
\(V_d\), and can be assigned the identity elsewhere. Every
fixed multiplication law then holds on a cofinite set.

For flags \(z_d\) near \(V_d\) one further uses the negative
of the grading weight on each band. If \(Z\) is the staircase
approximating \(V_d\), let \(Z^-\) on the graded object have
the negatives of the band weights. The representative is
\[
 Rz_d\boxplus Z^- .
\]
The notation means translation by the negative weight on
each summand. In particular \(R(x\boxplus Z)\boxplus Z^-=Rx\).
Thus \(z_d=x\boxplus V_d\) represents \(\mathcal R x\),
since the error is at most \(d(Z,V_d)\). For two sequences
the distance after these translations is unchanged on each
grading, so the limiting distance is \(\lim_{\mathcal U,d}
d_{V_d}(z_d,z'_d)\) whenever the translated flags admit the
indicated second moment approximation. We check this
condition for the finite-dimensional subspaces used below.

\subsection{The grading defined by the preceding length}\label{sat67}
We apply Section~\ref{equal66} to the grading defined by the preceding
length and identify a cone of equality.

We construct the part of the auxiliary model which detects equality of the
lifts. Fix \(G\) as in Section \ref{lift64}. Use two
independent sequences \(X_i,Y_i\) of actual coordinates
uniform on \(R=\Z/p^{j+1}\), starting at \(i=0\). For each
finite calculation use \(d\) larger than every index occurring.
Set
\[
 U=G^\uparrow,\qquad W=\mathcal E G,\qquad
 V_d(X)=\mathop{\boxplus}_{i<d} U(X_i),\qquad m_0=jh_I .
\]
Then \(V_d\) is invariant under \({\rm GL}_d(R)\).
Indeed the generators are permutations, unit multiplications
and elementary shears by multiples of one coordinate.
The last are obtained by iterating \(U\preceq U\), with
all the unused independent coordinates grouped separately.
Elimination is possible since a primitive column over this
local ring has a unit entry.

In particular the finitary
linear group acts on the limiting grading of Section
\ref{equal66}. We use \(\mathcal R\) there with \(V_d=V_d(X)\).

\paragraph*{\normalfont\itshape An upper bound with equality on a cone.}
We locate the cone on which the first inequality of Section~\ref{equal66}
is exact.

In a basis \(g\) of the coordinates put, for a finitely
supported nonnegative weight vector \(\beta\),
\[
 B_\beta(Y)=\mathop{\boxplus}_{i<d}\beta_iT((gY)_i).
\]

\begin{inputclaim}[Pairing bound from a simultaneous shear]\label{res:bound67}
For a flag \(u\) on \(X\) and possibly further variables
on disjoint coordinates, suppose the simultaneous shear
\(\sigma:X\mapsto X+Y\), fixing \(Y\) and the further
coordinates, fixes \(u\boxplus B_\beta(Y)\).
Assume \(u\) splits at the entropy pair of the \(X\)-tuple. Then
\begin{equation}\label{bound67}
 \langle V_d(X),u\rangle\le m_0\sum_i\beta_i .
\end{equation}
\end{inputclaim}
\begin{proof}
Write \(z=u\boxplus B_\beta(Y)\).
The \(Y\)-entropy pairs split the flags on the other
coordinates. Hence by orthogonality and the shear,
\[
 \langle V_d(X),u\rangle=\langle V_d(X),z\rangle
 =\langle V_d(X+Y),z\rangle .
\]
Since \(U\preceq T\), adding \(T(X)\) to \(V_d(X+Y)\)
gives \(V_d(Y)\boxplus T(X)\). Pair with \(z\) and use
superadditivity on the first expression and splitting
at the entropy of \(X\) on the second. Cancelling
\(\langle T(X),z\rangle\) gives
\[
 \langle V_d(X+Y),z\rangle\le\langle V_d(Y),z\rangle
 =\langle V_d(Y),B_\beta(Y)\rangle=m_0\sum_i\beta_i .
\]
The last equality uses the basis \(g\), independence and
\eqref{oneint11}.
\end{proof}
In the applications the starting flags are either on \(X\)
alone or on a disjoint coordinate block.

In the first case
use Section \ref{opp197}, and in the second use orthogonality
to both entropy flags and \eqref{opp11}. The condition persists
under sums and interpolation since the cut projections preserve
the input steps and act coefficientwise on the polynomial
equations. We use no splitting assertion for an arbitrary flag
depending jointly on the two blocks.

Call the condition of the shear together with equality
in \eqref{bound67} of Proposition~\ref{res:bound67} the equality condition for \(\beta\).
For any fixed basis, two such flags \(u,v\) with weights
\(\beta,\beta'\) give \(u\boxplus v\) with weights
\(\beta+\beta'\). Indeed on the common \(Y\)-entropy
bands their translations add, so the shear fixes the
required sum.

The upper bound and superadditivity give
equality. The same argument works for interpolation at an
ordinary point with weights \(\sum_v\beta_v\), using
translation on each band and \eqref{consttest11}.
Consequently \eqref{equal66eq} holds for these operations.
For conditions satisfied for all sufficiently large \(d\),
the limiting grading preserves the operations and distances.

The assertion persists for the metric closure of the union
over weights for this basis, by nonexpansion on both sides.

For any lift \(x\) of \((r,\gamma)\), \(x((gX)_i)\) has
the equality condition with \(\beta=r\mathbf e_i\).
The shear follows from \(x\preceq rT\) and the equality
from \eqref{digit64} and independence. The same holds for
\(U,W\) at \(r=1\). Here are the details independent of
the lift assertion.

The norm squared of \(U\) is \(m_0\)
by \eqref{oneint11} and \eqref{gradedlim11}. The flag \(W\)
has norm squared \(m_0+\log p\), and \(W\preceq T\)
by \eqref{carry63}. Its digit representative under
\(\Xi_{j+1}\) is \(T(e_0)\boxplus\boxplus_{i=1}^j
D_{\mathbf1_I}(e_i)\), by the independent high digits.
For \(U\) the digit representative uses \(\mathbf1_I\)
at \(i<j\) and zero at \(j\).

Their digit pairing is
\(m_0\), also when \(j=0\). Thus
\(\langle U,W\rangle\le m_0\) by \eqref{grampull11}.
The reverse follows from \(U\preceq U,\ U\preceq W\)
by the fresh variable test in Section \ref{profcont11}.
This proves the assertion.

\paragraph*{\normalfont\itshape Subspaces over the residue field.}
We apply the equality criterion of Section~\ref{equal66} to subspaces after
reduction.

For a finite subspace \(S\subset\F_p^{(\mathbb N)}\)
choose linear coordinate forms \(A_i=(gX)_i\) whose first
\(r=\dim S\) reductions span \(S\). This is possible by
lifting a basis matrix, whose determinant stays a unit.
Define
\[
 Z_d(S)=\left(\mathop{\boxplus}_{i<r} W(A_i)\right)
 \boxplus\left(\mathop{\boxplus}_{r\le i<d} U(A_i)\right).
\]
This depends only on \(S\). Within either block use unit
invariance and self-shears. For \(W\), a unit multiplication
changes the high part by multiplication by a unit followed
by a function of the low digit, absorbed by its entropy
using \eqref{arbshear56}. Self-shears follow from
\eqref{carry63}.

Adding a first-block coordinate to a
second-block coordinate is allowed by \(U\preceq W\).
In the other direction multiples of \(p\) are allowed since
the low digit is unchanged and the high part acquires a
multiple of the other coordinate reduced to length \(j\);
use \(G\preceq G\).

These generate all changes preserving
\(S\) modulo \(p\). In block form the upper right block
vanishes modulo \(p\), both diagonal blocks are invertible,
and block elimination first clears the lower left block,
then the upper right block by entries in \(pR\).

Grade \(Z_d(S)\) and subtract the band weight of \(V_d\)
as in Section \ref{equal66}. Write \(F(S)\) for the
result in the limit. To justify the limit, \(Z_d(S)\)
and \(V_d\) have additive pairing with \(V_d\) on their
sum by \eqref{bound67}. For control of the tails one can work directly
with the distance and the stepwise order.

Clip \(U,W\) in just the first \(r\) positions to \([-M,M]\).
The sum of the resulting distance errors is bounded by
\(r\) times the sum of the two individual clipping errors,
uniformly in \(d\). The modified flags \(\widetilde Z,\widetilde V\) are within
stepwise translations \(2rM\) of one another, by comparing
each of the first \(r\) terms with the scalar weights \(\pm M\).

Grading preserves these inequalities. Write \(R_0\) for the
finite grading and \(H\) for its staircase approximating \(V_d\).
Clipping to \([-L,L]\) is denoted by \(c_L\). In each band
subtract the scalar \(H\), writing
\(z=R_0Z_d(S)-H,\ \tilde z=R_0\widetilde Z-H\),
\(\tilde v=R_0\widetilde V-H\).
In the joint weight law of \(\tilde z,\tilde v\) the weights
differ by at most \(2rM\), by the two step inequalities.
Consequently
\[
 \begin{aligned}
 d(z,c_{2rM}z)
 &\le 2d(z,\tilde z)+d(\tilde z,c_{2rM}\tilde z)\\
 &\le 2r\,d(W,c_MW)+\|\tilde v\|\\
 &\le 2r\,d(W,c_MW)+r\,d(U,c_MU)+d(V_d,H).
 \end{aligned}
\]
Here clipping contracts by applying the scalar Lipschitz
bound to the joint law. The last term vanishes in the first
limit since \(R_0H=H\) on the bands. The remaining bound
tends to zero with \(M\), independently of \(d\).
On \(|z|>4rM\) the squared clipping error dominates a quarter
of the squared weight. This gives the required control of
the tails. For \(r=0\) the translated flag tends to zero
directly by the staircase approximation.

For \(S,S'\) choose a common adapted basis by extending a
basis of their intersection first inside each space and
then inside the whole space. The equality condition applies
with all weights one. By \eqref{comm66} of Proposition~\ref{res:comm66}, the graded distance
before translation is the original distance. Using independent
pairs on the separate coordinates gives
\begin{align}
 \|F(S)\|^2&=(\dim S)\log p,\qquad
 d(F(S),F(S'))^2=(\dim S+\dim S'-2\dim(S\cap S'))\log p,
 \nonumber\\
 \langle F(S),F(S')\rangle&=\dim(S\cap S')\log p .\label{linegram67}
\end{align}
Indeed a differing position contributes
\(\|W\|^2+\|U\|^2-2m_0=\log p\).
If \(S\cap S'=0\), the same basis gives
\(Z_d(S)\boxplus Z_d(S')=Z_d(S+S')\boxplus V_d\)
by regrouping at each coordinate. This regrouping uses
the rectangle rule for the two single-coordinate pairs,
or the equality of their cross distances under independent
addition. Grading and subtracting twice the common weight
gives \(F(S)\boxplus F(S')=F(S+S')\).

\section{Projective weights and the length construction}\label{topic27}
We compute two weights on the graded lines of Section~\ref{sat67} and their
minimum under projection. The subtraction identity then connects the
interval argument with the length estimates of Section~\ref{lengthsec}.

\subsection{Lifts and lines in the graded model}\label{plane68}
We lift the extremal flags of Section~\ref{sat67} and compute their
restrictions to projective lines.

We spell out the auxiliary condition and its
consequences. Use the notation
of Section \ref{sat67}. If \(A\) is a primitive linear
form on the \(X_i\), write \(d_A\) for its nonzero vector of
coefficients modulo \(p\) and \(U'_A=\mathcal R U(A)\).

The following part of the line construction is needed. For \(d\ne0\) and a nonnegative
bounded measurable function \(\gamma\) on \([1,p)\) we
require flags \(F_\gamma(d)\) in the graded model satisfying
\begin{align}
 F_1(d)&=F(\F_p d),\quad F_0(d)=0,\quad
 F_\gamma(cd)=F_\gamma(d)\quad(c\in\F_p^\times),\nonumber\\
 \langle F_\gamma(d),F_\psi(d)\rangle&=\int\gamma\psi\,d\mu,
 \qquad F_\gamma(d)\boxplus F_\psi(d)=F_{\gamma+\psi}(d),
 \label{line68}\\
 F_\gamma(d+e)\boxplus F_\psi(e)&=
 F_\gamma(d)\boxplus F_\psi(e)\quad
 (d,e\text{ independent},\ \gamma\le\psi).\nonumber
\end{align}
We need equivariance for finitary changes of basis and
the additive Gram rule with zero cross terms on independent
basis vectors. We also need the splitting property that,
in a fixed coordinate basis, the line flags on its span and
the flags on coordinates outside the construction split at
commuting opposite pairs for the \(U'_{X_i}\) and pair to
zero with them.

Outside flags here mean images by \(\mathcal R\)
of flags on a further independent coordinate set. The
splitting extends to their sums and interpolants, with zero
pairings for the line interpolants. These requirements on
the line construction go beyond \eqref{linegram67}.

The remaining condition defining a lift is
\begin{equation}\label{lift68}
 \mathcal R x(X_0)=rU'_{X_0}\boxplus F_\gamma(\mathbf e_0).
\end{equation}
By extending a primitive covector to an invertible matrix over
\(R\), equivariance gives this formula with \(X_0\) replaced
by \(A\) and \(\mathbf e_0\) by \(d_A\). In particular the
pairing of two lifts at the same argument equals the pairing
of their images by Section \ref{sat67}.

Splitting, the norm
of \(U\) and \eqref{line68} now give \eqref{pair64}.
For the entropy pairing use \eqref{digit64}. The entropy
of the tuple splits with the digit grading because it is
the sum of the separate digit entropies. Its pairing with
the digit representative is
\(\sum_{i=0}^j\int\beta_i\,d\mu=rjh_I+\int\gamma\,d\mu\).

For the original flag the pairing is the same. Indeed
the entropy pair splits both flags and the grading flag,
so adding \(t\Xi_{j+1}\) adds the same quantity to each
pairing. The difference tends to zero by the definition
of \(\sim_{\Xi_{j+1}}\).

\paragraph*{\normalfont\itshape The extremal lifts.}
The conditions for \(U\) at \((1,0)\) follow from the
induction hypotheses and Section \ref{sat67}.

For \(W\)
at \((1,1)\) it remains to prove \eqref{lift68}.
For \(S=\F_p\mathbf e_0\) we have
\[
 Z_d(S)\boxplus U(X_0)=V_d(X)\boxplus W(X_0).
\]
Both sides are formed by adjoining the same independent
sum on the other coordinates to \(U(X_0)\boxplus W(X_0)\).
Apply the finite grading for \(V_d\) to both sides, using
the equality condition, and subtract the staircase weight
on the two sides. The graded \(V_d\) differs from this
weight by a quantity tending to zero for each \(d\).
Passing to the two limits gives
\[
 F_1(\mathbf e_0)\boxplus U'_{X_0}=\mathcal R W(X_0),
\]
as required. Homogeneity of lifts follows by scaling all
conditions. For closure suppose \(r\) is fixed,
\(\gamma_i\to\gamma\) in \(L^2\), with \(\gamma\) bounded,
and \(x_i(E)\to x(E)\) for all uniform \(E\). Each shear
identity passes by contraction. Equivariance, orthogonality
and the pairing pass by continuity.

The digit flags converge
by the digit Gram rule and \(\sim_\Xi\) is closed by
\eqref{gradedlim11}. Finally the line flags converge by
\eqref{line68} and \(\mathcal R\) contracts. This verifies
the limit assertion used in \eqref{limit64}.

\paragraph*{\normalfont\itshape Unit changes and the two shears.}
For a unit \(c\) the flags \(x(cX_0)\) and \(x(X_0)\)
have the same weight condition in Section \ref{sat67},
since \(T(cY_0)=T(Y_0)\).

Their images agree by unit
invariance of \(U\) and \eqref{line68}. Hence their
distance is zero. Carry this equality to any uniform input.

Let \(x,y\) have parameters \((r,\gamma),(s,\psi)\) with
\(r\le s\). For an integer \(m\) put \(A=X_0,B=X_1\).
The sums
\[
 z_m=x(A+mB)\boxplus y(B),\qquad z_0=x(A)\boxplus y(B)
\]
satisfy the same equality condition. In the changed basis
the weight on the fresh tuple is
\[
 rT(Y_0+mY_1)\boxplus sT(Y_1)
 =rT(Y_0,Y_1)\boxplus(s-r)T(Y_1).
\]
It is independent of \(m\). The pairing bound has the same
right side, so both sums belong to the cone for the original
basis. Likewise
\[
 rU(A+mB)\boxplus sU(B)=rU(A)\boxplus sU(B).
\]
Indeed \(U\preceq U\) gives the result for \(s=r\).
For \(s>r\) add \((s-r)U(B)\) on both sides, using the
independence of \(A+mB\) and \(B\) for regrouping.
Grade the last equality and use \eqref{lift68} in the two
bases, separating the common old part by splitting. The
two new parts are
\[
 F_\gamma(\mathbf e_0+\bar m\mathbf e_1)\boxplus F_\psi(\mathbf e_1)
 \quad\text{and}\quad
 F_\gamma(\mathbf e_0)\boxplus F_\psi(\mathbf e_1).
\]
They agree for \(m=1,\ \gamma\le\psi\), and for \(m=p\)
with arbitrary weight functions. Isometry on the equality cone
therefore gives \(z_m=z_0\). Taking \(m=1\) gives order,
and taking \(m=p,\ y=rU\) gives the required shift.
This proves item 1 of Section \ref{lift64} using the line
construction of Sections~\ref{action237}--\ref{split239}
and the normalization of Section~\ref{measure250}.

\subsubsection{Interpolation along a line}\label{sub68part3}
We compute the interpolant of two lifted flags in the grading of
Section~\ref{sat67}.

Let \(d=\mathbf e_0,e=\mathbf e_1\),
\(d_v=d+ve\) for finite \(v\), \(d_\infty=e\). Write
\[
 P_0=U'_A\boxplus U'_B,\qquad
 Q_v=x(A+[v]B)\boxplus rU(B),\qquad
 Q_\infty=x(B)\boxplus rU(A).
\]
The choice of the integer representative does not matter
by the shift just proved. Take \(N\subseteq\mathbb P^1(\F_p)\)
of size \(k\ge1\) and \(s\in\mathbb P^1(\F_p)\). Let
\(Y_s=\mathcal I_s((Q_v)_{v\in N})\). Each input has
weights \((r,r)\) on the first two positions and
\(\mathcal R Q_v=rP_0\boxplus F_\gamma(d_v)\).
By \eqref{comm66} and translation on the old bands,
\begin{equation}\label{interp68}
 \mathcal R Y_s=krP_0\boxplus
 \mathcal I_s((F_\gamma(d_v))_{v\in N}).
\end{equation}
For \(c'_v=\mathcal R c_v\) with \(c_v\) supported on
independent coordinates, Lemma~\ref{junction:separate} of
Section~\ref{pieces246} gives
\begin{equation}\label{outside68}
 \mathcal I_s((F_\gamma(d_v)\boxplus c'_v)_v)
 =\mathcal I_s((F_\gamma(d_v))_v)\boxplus\mathcal I_s((c'_v)_v).
\end{equation}

\begin{junction}[Removal of the independent summands]\label{junction:lift}
Let \(x\in\mathcal L_G(r,\gamma)\) as in
Section~\ref{sub64part1} and \eqref{lift68}. Let \(A,B\) be two
members of a coordinate basis, and let all \(c_v\) be supported
on one further block jointly independent of \((A,B)\).
For \(\varnothing\ne N\subseteq\mathbb P^1(\F_p)\) and
\(s\in\mathbb P^1(\F_p)\setminus N\) we have
\[
 \mathcal I_s((Q_v\boxplus c_v)_{v\in N})
 =Y_s\boxplus\mathcal I_s((c_v)_{v\in N}).
\]
\end{junction}
\begin{proof}
By matching fibers we may place the common block on fresh
coordinates. Use \(A,B\) as the first two coordinates. For
finite \(v\), the two summands in \(Q_v\) have weights \(r,r\)
in the basis \((A+[v]B,B)\), by \eqref{digit64} and the calculation
after \eqref{bound67}. The fresh flag in the shear condition is
\[
 rT(Y_0+[v]Y_1)\boxplus rT(Y_1)
 =rT(Y_0,Y_1)=rT(Y_0)\boxplus rT(Y_1).
\]
Indeed the change of the two variables is invertible, and the
joint entropy flag depends only on their common fibers.
At infinity interchange the two coordinates. Since \(V_d\) is
basis invariant, both the shear and equality in \eqref{bound67}
thus hold in one fixed basis for every input.

Put \(C_s=\mathcal I_s((c_v)_v)\) and let \(Z_s\)
be the left side. All the \(c_v\) satisfy the equality condition
of Section~\ref{sat67} in \eqref{bound67} for the zero vector of weights. Indeed
the shear fixes them, and independence gives zero pairing with
\(V_d\). The same holds for \(C_s\). Adding the weights in each
input and then over the nodes gives
\[
 \beta(Z_s)=(kr,kr)=\beta(Y_s\boxplus C_s)
\]
on the first two positions, with all other entries zero.
Here \(\beta\) records the indicated choice of weights.
Set \(J_s=\mathcal I_s((F_\gamma(d_v))_v)\).
By \eqref{comm66}, \eqref{interp68} and \eqref{outside68},
\[
 \begin{aligned}
 \mathcal R Z_s
 &=krP_0\boxplus\mathcal I_s((F_\gamma(d_v)\boxplus c'_v)_v)\\
 &=krP_0\boxplus(J_s\boxplus\mathcal R C_s)\\
 &=(krP_0\boxplus J_s)\boxplus\mathcal R C_s
   =\mathcal R(Y_s\boxplus C_s).
 \end{aligned}
\]
The change of parentheses translates by the scalar weight of
\(krP_0\) on each common band of the old coordinate pairs
(Section~\ref{split239}). Passing from finite subdivisions uses
contraction. Put \(D_s=Y_s\boxplus C_s\). The sum
\(Z_s\boxplus D_s\) has weights \((2kr,2kr)\), whence
\[
 \langle V_d,Z_s\boxplus D_s\rangle=4krm_0
 =\langle V_d,Z_s\rangle+\langle V_d,D_s\rangle .
\]
Thus Proposition~\ref{res:comm66} for this sum and \eqref{R66}
give
\[
 d(Z_s,Y_s\boxplus C_s)
 =d(\mathcal R Z_s,\mathcal R(Y_s\boxplus C_s))=0.
\]
For \eqref{line61} take \(s=0\), \(N=\bar V\) and
\(x=aG_{j+1}\), so \(r=a\) and \(rU(B)=aG_j(B)\)
with the indicated reductions. Indeed reducing both entries
modulo \(p^{j+1}\) gives an independent uniform pair still
jointly independent of the outside block. Match its joint
fibers with the coordinate model, apply the identity there
and transport back by equivariance. When \(j=0\) the second
summand vanishes. The lift at this length is
constructed in Section~\ref{assemble256}.
\end{proof}

These arguments also work at the rational nodes themselves.
For clarity, in \eqref{two66} the saturated polynomial
construction is functorial under the same maps. A map sending
each input step into the corresponding step sends the
polynomial solution spaces, their multiples and the spaces
obtained by division by a fixed scalar form into the
corresponding spaces.

This gives the two inclusions after
evaluation. In particular the lower pairing bound needed to
retain the equality condition holds even at a node. Indeed put
\(Y=\mathcal I_s((x_v)_v)\) and let \(A\) be any step of \(V_d\).
The first inclusion and preservation of means in mass \(d(A)\)
give
\[
 \langle\chi_A,Y\rangle=\deg_f(Y|A)
 \ge\deg_f\big(\mathcal I_s((x_v|A)_v)\big)
 =\sum_v\langle\chi_A,x_v\rangle.
\]
Expanding a rounded truncation of \(V_d\) into a constant
and positive multiples of such indicators gives the inequality
with \(V_d\) in place of \(\chi_A\) by passage to the limit.
On the fresh entropy bands \eqref{shiftI11} gives
\[
 \mathcal I_s((x_v\boxplus B_{\beta_v}(Y_{\rm fresh}))_v)
 =Y\boxplus B_{\sum_v\beta_v}(Y_{\rm fresh}).
\]
Thus the shear fixes the right side. The cut projections
of the original entropy pair preserve the saturated polynomial
spaces by the same functoriality, so \eqref{bound67} applies.
For inputs in the equality condition this gives
\[
 m_0\sum_{i,v}\beta_{v,i}
 \ge\langle V_d,Y\rangle
 \ge\sum_v\langle V_d,x_v\rangle
 =m_0\sum_{i,v}\beta_{v,i}.
\]
The proof of \eqref{comm66} then applies. For
the limiting gradings at an integral range, saturation can
be computed by the fixed finite coefficient operations of
Section \ref{fiber11} at that range. The real assertion
follows by \eqref{frobnode11} and contraction.

\subsection{The scalar calculation on the projective line}\label{scalar69}
We solve the scalar extremal problem for the lines of
Section~\ref{plane68}. Its three-point form explains the specialization at
six.

We compute the functions used to interpolate the line
weight functions.
This calculation takes place over \(\F_p\), with no flags
in the auxiliary model needed for the proof.

\subsubsection{A maximization problem}\label{sub69part1}
We express the extremal value on a projective line of Section~\ref{plane68}
by a scalar maximum.

Let \(N\subset\mathbb P^1(\F_p)\) have \(k\ge3\) elements.
For a rational map \(f=[P:Q]\) take relatively prime
homogeneous forms of the same degree \(D\) with affine
value \(Q/P\). Let \(m_v(f)\) be the vanishing order at
\(v\) of \(Q-vP\) for \(v\) finite, and of \(P\) for
\(v=\infty\), taking order \(+\infty\) for the zero form.
Use a local trivialization of the homogeneous forms.
For \(w\ge0\) define
\[
 S_w(f)=2\sum_{v\in N}\min(w,m_v(f))-kw-2D .
\]
For two different maps \(f,g\) the nonzero determinant
\(P_fQ_g-P_gQ_f\) has degree \(D_f+D_g\) and vanishes at
\(v\) to order at least \(\min(m_v(f),m_v(g))\).
Since \(\min(w,a)+\min(w,b)\le w+\min(a,b)\),
\begin{equation}\label{det69}
 S_w(f)+S_w(g)\le0 .
\end{equation}
Thus any positive value is the unique positive maximum.
Also \(|S_w(f)-S_{w'}(f)|\le k|w-w'|\), because each
contribution \(2\min(w,m)-w\) has slopes \(1,-1\).

For an even integer \(a\ge0\) the maximum \(M(a)\) exists
and is nonnegative. In degree \(D=ka/2\) impose on a pair
of forms vanishing to order at least \(a\) of the indicated
combinations at the nodes. There are \(ka\) linear equations
in \(2D+2\) unknowns.

Cancel the common factor of a nonzero
solution. If it has degree \(b_0\), at most \(b_0\) is lost
from the sum of the truncated orders, leaving score at least
\(2(ka-b_0)-ka-2(D-b_0)=0\). Larger degrees than \(ka/2\)
give strictly negative scores. This proves the assertion.

For \(\omega\ge0,\ P_e=p^e,\ a_e=2\lfloor P_e\omega/2\rfloor\),
set
\[
 \delta_N(\omega)=\lim_{e\to\infty}M(a_e)/P_e .
\]
Here are details of existence and of the associated direction.
Allow the real weight \(P_e\omega\) and take the supremum
of the scores and zero, divided by \(P_e\). These numbers
are increasing since \(f^p\) multiplies the degree and all
orders by \(p\) at rational nodes.

They are bounded by
\(k\omega\). Changing to \(a_e\) contributes at most \(2k/P_e\)
by the Lipschitz estimate and nonnegativity above. If any
map at the real weight has positive score, all later maxima
at the real weights are its Frobenius powers by \eqref{det69}.

For large \(e\) the same maps have positive score at the
rounded weights and hence maximize there. Their values at
each \(s\in\mathbb P^1(\F_p)\) agree because those values
are rational. Denote this stabilized value by
\(\varphi_\omega(s)\), with \(\varphi_\omega(s)=s\)
when the limiting gap is zero.

Thus \(\delta_N\) is
\(k\)-Lipschitz. If the directions at \(s\) differ at
\(\omega,\omega'\) with positive gaps, apply \eqref{det69}
to their maximizing maps at a common large scale, changing
one weight. This gives
\[
 \delta_N(\omega)+\delta_N(\omega')\le k|\omega-\omega'|.
\]
Consequently the gap assigned to any specified direction,
taken as zero when that direction is absent, is also
\(k\)-Lipschitz.

\paragraph*{\normalfont\itshape Identity range and the three-point bound.}
We identify where the maximum of Section~\ref{scalar69} agrees with the
identity and estimate the remaining range.

The identity map has score \(2k\min(\omega,1)-k\omega-2\).
In particular for \(2\le k\omega,\ \omega\le1\),
\begin{equation}\label{id69}
 \delta_N(\omega)=k\omega-2,\qquad
 \varphi_\omega(s)=s .
\end{equation}
For \(k=3,\ 1\le\omega\le4/3\), the corresponding gap is
\(4-3\omega\), also with the identity direction.
At the endpoints with zero score use \eqref{det69} at each
scale with the Frobenius power of the identity.

\begin{lemma}[Three-node estimate outside the open intervals]\label{res:small69}
For \(k=3\) assume that no integer \(i\) satisfies
\(2p^i<3\omega<4p^i\). Then
\begin{equation}\label{small69}
 5\delta_N(\omega)\le3\omega .
\end{equation}
\end{lemma}
\begin{proof}
Constant maps have nonpositive score. A nonconstant
map over \(\F_p\) is \(g^{p^b}\) for a separable map \(g\)
of degree \(D\ge1\). To see this, when the derivative is
zero, coprimality forces both affine polynomials to have
zero derivative, and one extracts \(p\)-th roots repeatedly.

For weight \(P_e\omega\) its score equals \(p^b S_w(g)\),
where \(w=p^{e-b}\omega\). If \(D=1\), the identity has
nonpositive score by the hypothesis, and every other linear
fractional transformation fixes at most two points, each
of local degree one. Its score is at most
\(4\min(w,1)-3w-2\le0\).

For a nonconstant separable \(g=Q/P\) of degree \(D\ge1\),
\[
 W=P Q'-Q P'=P^2g'\ne0,\qquad \deg W\le2D-2 .
\]
Indeed the coefficient of degree \(2D-1\) is
\(D([T^D]P)([T^D]Q)-D([T^D]Q)([T^D]P)=0\).
In the chart at infinity the corresponding polynomial is
\(-T^{2D-2}(P Q'-Q P')(1/T)\) on using the reversed forms.
At a fixed node the local Wronskian vanishes to order at
least \(m_v-1\), as is seen by subtracting \(vP\) from
\(Q\), or exchanging the two forms at infinity.

Consequently
\[
 \sum_{v\in N}(m_v(g)-1)_+\le 2D-2,\qquad
 \sum_{v\in N}m_v(g)\le3+(2D-2)=2D+1 .
\]
For \(D\ge2\) this gives
\[
 S_w(g)\le\sum_v\min(w,m_v(g))-2D\le1,\qquad
 S_w(g)\le3w-4 .
\]
Indeed \(\min(1,3w-4)\le3w/5\) by splitting at \(w=5/3\). Rescale and pass to the limit.
\end{proof}

\paragraph*{\normalfont\itshape The exact three-point gap.}
We retain the exact difference in the three-node comparison of
Section~\ref{theta58}.

For three nodes the preceding calculation gives more.
For \(r\in\mathbb Z\) and positive odd integers \(h\), put
\[
 G_{r,h}(\omega)=p^r-3|\omega-p^rh|.
\]
Then
\begin{equation}\label{exactgap69}
 \delta_N(\omega)=\max\big(\{0\}\cup
 \{G_{r,h}(\omega):r\in\mathbb Z,\ h\ge1\text{ odd}\}\big).
\end{equation}
Here \(p^r\) for negative \(r\) is a real number.
To prove the upper bound, consider a nonconstant separable
\(g\) of degree \(D\). The Wronskian estimate above also holds
for \(D=1\). Since \(2\min(w,m)-w=m-|w-m|\),
\[
 S_w(g)=\sum_{v\in N}m_v(g)-2D-\sum_{v\in N}|w-m_v(g)|
 \le 1-\sum_{v\in N}|w-m_v(g)|.
\]
If two orders differ, their distance is at least one,
so the right side is nonpositive by the triangle inequality.
Positivity forces all three orders to equal a common integer
\(h\) and \(2D<3h\le2D+1\). Thus \(3h=2D+1\) and \(h\)
is positive and odd. Thus \(S_w(g)=1-3|w-h|\)
for every \(w\ge0\). A positive score of \(g^{p^b}\)
at scale \(p^e\), divided by \(p^e\), is precisely
\(G_{b-e,h}(\omega)\).

Conversely, fix \(h\) and take \(D=(3h-1)/2\).
Impose the three contact conditions to order \(h\) on
a pair of degree \(D\). There are \(3h\) scalar equations
and \(3h+1\) unknowns. Cancelling the common factor of
any nonzero solution gives a map \(f\) with \(S_h(f)\ge1\),
by the same degree count as for even weights.

Hence
\(S_w(f)\ge1-3|w-h|\) by Lipschitz continuity. For
\(e\ge\max(0,-r)\), the map \(f^{p^{e+r}}\) at weight
\(p^e\omega\) gives normalized score at least
\(G_{r,h}(\omega)\). This proves the lower bound.
A positive limiting value is attained, since as soon as
one score is positive all subsequent normalized real maxima
agree by \eqref{det69}. This proves \eqref{exactgap69}.

\paragraph{Selecting the scale.}
For a positive gap take the largest \(s\) for which
\(G_{s,k}(\omega)>0\) for some positive odd \(k\).
It exists because \(2p^s<3\omega\), and \(k\) is unique
since successive centers are \(2p^s\) apart.
We claim this pair attains the maximum.
In fact, if \(G_{r,h}(\omega)>0\) with \(r<s\),
put \(q=p^{s-r}\). The two strict inequalities imply
\[
 3|h-qk|<1+q,\qquad 3|h-qk|\le q-1 .
\]
For the second inequality, equality \(3|h-qk|=q\)
would give \(3h=q(3k\pm1)\), impossible by parity.
Consequently for every real \(x\),
\[
 3|x-p^sk|\le3|x-p^rh|+p^r(q-1),\qquad
 G_{r,h}(x)\le G_{s,k}(x).
\]
This also gives a direct attainment argument independent of
stabilization. Alternatively for any \(\eta>0\) the candidates
above \(\eta\) have
\(\eta<p^r<3\omega/2\) and \(p^rh<\omega+p^r/3\),
so only finitely many occur.

Write \((r,h)\) for the selected pair. For the primitive
map \(f\) constructed at \(h\), the lower bound at scale
\(e\ge\max(0,-r)\) is now an equality, since the normalized
real maximum there cannot exceed the limit. In particular
\(S_h(f)=1\), as any strict improvement survives the
Lipschitz estimate and rescaling.

By \eqref{det69} this
map is the unique maximizer at \(h\).
It must be separable. Otherwise
writing \(f=g^{p^b}\) with \(b>0\) and applying the upper
bound to its maximizing power gives the same maximum at
index \(r+b\). Thus \(f\) has degree \((3h-1)/2\) and
contact orders \(h,h,h\). At rational points
\(\varphi_\omega(s)=f(s)\), since the power does not
change the value there.

Under the hypotheses of Lemma~\ref{res:small69}, by \eqref{small69}, the case \(h=1\) is
excluded. For \(h\ge3\),
\[
 3G_{r,h}(\omega)\le p^rh-9|\omega-p^rh|\le\omega .
\]
Thus \(3\delta_N(\omega)\le\omega\), with equality at
\(\omega=3\) for \(p\ge5\) by taking \(r=0,h=3\).

\paragraph{The bound before taking the limit.}
We make explicit the rounding step.
For a nonconstant separable \(g\) of degree \(D\), \(i\ge0\) and
\(Q=p^i\), the score of \(g^Q\) at integral weight \(a\) is
\[
 Q\left(\sum_v m_v(g)-2D\right)-\sum_v|a-Qm_v(g)|.
\]
Hence in the positive case of separable degree \(D>1\)
we have \(h\ge3\) and \(3S_a(g^Q)\le a\). For \(D=1\)
positive score forces \(g\) to fix all three points,
so \(g\) is the identity and \(2Q<3a<4Q\).
Assume the exclusion in \eqref{small69} and take \(a=a_e\).
In the positive degree-one case,
\[
 2Q<3a_e\le3p^e\omega
 \quad\Longrightarrow\quad 4Q\le3p^e\omega<3a_e+6
\]
by exclusion at \(i-e\). Thus \(S_{a_e}(g^Q)\le4Q-3a_e<6\) in
this case. Constant maps have nonpositive score, so altogether
\[
 M(a_e)\le\max\{a_e/3,6\}.
\]
Dividing by \(p^e\) recovers the sharpened estimate
including both endpoints of the excluded intervals.

\paragraph*{\normalfont\itshape Why the point six is used.}
We relate the third point of Section~\ref{theta58} to a projective
involution.

Let \(N=\{0,2,3\},\ p\ge7\). The map
\[
 \tau(z)=4(3-z)/(4-z)
\]
interchanges \(0,3\), fixes \(2,6\) and has order two.
Conjugation by \(\tau\) preserves the degree and permutes
the contact orders, since all the changes of local coordinate
have order one. By uniqueness any positive maximizer commutes
with \(\tau\). Its value at \(6\) must be a fixed point
of \(\tau\), hence \(6\) or \(2\), by the equation
\((z-2)(z-6)=0\).

In fact for the largest \(r\) in \eqref{exactgap69} the
direction is \(6\) for \(h\equiv1\bmod4\) and \(2\) for
\(h\equiv3\bmod4\). Indeed the separable map \(f\) above
commutes with \(\tau\) by uniqueness at weight \(h\).
Conjugate by \(z\mapsto(z-2)/(z-6)\). The involution now
acts by negation, and the transformed map fixes zero.

Write it as \(A/B\) with coprime affine polynomials and
\(B(0)=1\). Oddness and uniqueness of this normalized
fraction give \(A(-z)=-A(z)\), \(B(-z)=B(z)\). Thus the
map takes infinity to infinity if its degree \((3h-1)/2\)
is odd and to zero if it is even. Undoing the change of
coordinates gives the assertion.

Return to \(I=(a,b)\) of Section~\ref{lift64}. For \(0<\xi<1/4\),
\[
 6a-5b=l(1-4\xi)>0,\qquad 2a+b=3l,\qquad
 3l/4<a<b<3l/2 .
\]
Take \(2\le l\le p/2\), \(1\le u<p\) and \(\omega=l/u\).

Assign the common weight \(x=(3l-u\delta_N(\omega))/2\)
to each of the two directions \(6,2\), and the excess
\(u\delta_N(\omega)\) to the direction \(\varphi_\omega(6)\).
Call the resulting weight functions \(P_6,P_2\). They are measurable
by the preceding Lipschitz estimates. We claim
\begin{equation}\label{six69}
 P_6+P_2=3l,\qquad P_2\le2a,\qquad (P_6-2a)_+=f_I .
\end{equation}
If \(2<3\omega<4\), the excess is in direction \(6\)
and is \(\min(3l-2u,4u-3l)\). Thus
\(P_2\le3l/2\le2a\) and
\[
 P_6-2a=\min(3l-u-2a,2u-2a)=\min(b-u,2u-2a).
\]
Otherwise the exclusion in \eqref{small69} holds at \(i=0\) and
at every other index, since
\[
 i<0\ \Longrightarrow\ 4p^i\le4/p<3\omega,\qquad
 i>0\ \Longrightarrow\ 3\omega\le3p/2<2p^i .
\]
Hence \(u\delta_N(\omega)\le l/3\) by \eqref{exactgap69},
so both weights are at most \(5l/3\le2a\)
by \(5b<6a\) and \(2a+b=3l\).
Also \(u\ge3l/2\) or \(u\le3l/4\), so \(f_I(u)=0\).
This proves \eqref{six69}.

\subsection{The two weights and their integrals}\label{output70}
We integrate the two scalar weights from Section~\ref{scalar69} to recover
the projective comparison.

The remaining issue in applying the scalar calculation is
the passage to flags defined by weight functions. We first verify precisely
which scalar problem occurs, then state the compatibility
needed for that passage.

\paragraph*{\normalfont\itshape The ordinary two-dimensional calculation.}
We compute the two weights on a plane before applying the extremal
calculation of Section~\ref{scalar69}.

Use the two-dimensional space with basis \(d,e\) and give
the line \(\F_p d_v\) weight \(a_0\), its quotient weight
zero, at each \(v\in N\). Here \(a_0\) is a nonnegative
even integer. For a pair of homogeneous polynomials of
degree \(D'\) impose
\[
 Q-vP\equiv0\bmod \ell_v^{a_0}
\]
in a local trivialization at \(v\), using \(P\) at infinity.
Here \(\ell_v\) is a linear form cutting out \(v\).
To see the range convention, at range \(a_0\) the first
\(a_0\) coefficients in the original conditions lie on
the specified line and the subsequent coefficients are
unrestricted.

Thus degree \(D'\) corresponds to the step
\(ka_0-D'\). Off the nodes a least-degree nonzero pair
cannot vanish at the evaluation point since one could
divide out that point. The minimum degree is the same over the algebraic closure
since the linear system is defined over \(\F_p\).

A primitive map \(f\) of degree \(D\) needs the additional
common factor of degree
\(\sum_{v\in N}(a_0-m_v(f))_+\), and the product of the
indicated powers of the \(\ell_v\) suffices. Hence
\[
 D_{\min}=\min_f\left(D+\sum_v(a_0-m_v(f))_+\right)
         =(ka_0-M(a_0))/2 .
\]
Here is also the dimension at any degree \(D'\) with
\(2D'<ka_0\). If \(D'<D_{\min}\) it is zero. Otherwise
every nonzero solution has the same primitive map, since
its score is at least \(ka_0-2D'>0\). Coprimality makes
the polynomial pair a homogeneous scalar multiple of the
primitive pair, and the scalar must contain the required
product of linear factors.

The remaining factor is arbitrary
of degree \(D'-D_{\min}\), giving dimension \(D'-D_{\min}+1\).
This argument works for any integral \(a_0\) with a solution
below half the total weight, irrespective of parity.

At degree \(D_{\min}\) the evaluation dimension is
\(\dim W_{D_{\min}+1}-\dim W_{D_{\min}}\), with the second
term zero. It is one if \(2D_{\min}<ka_0\). In the equality case,
the \(ka_0\) linear conditions leave dimension at least
\(2(D_{\min}+1)-ka_0=2\), hence exactly two by evaluation.
Thus the largest weight and, by \eqref{mean11}, the other weight are
\[
 ka_0-D_{\min}=\frac{ka_0+M(a_0)}2,\qquad
 D_{\min}=\frac{ka_0-M(a_0)}2 .
\]
When they differ, the upper line at \(s\) is the value
of the maximizing map. This also holds at a node by
saturation. In fact the least-degree solution, with common
factors removed, gives the primitive polynomial line.

Every polynomial in its saturation has zero determinant
with that primitive pair, and conversely multiplying the
primitive pair back by the removed factors gives a solution.
The primitive pair has nonzero value in every fiber.
Equivalently the saturated one-dimensional family agrees
with this line off the nodes and division at the nodes
gives the same line there.

For coincident weights the
whole two-dimensional step has already appeared.
Approximating with \(a_e\) of Section \ref{scalar69} and
dividing by \(p^e\) gives the two weights
\[
 (k\omega+\delta_N(\omega))/2,\qquad
 (k\omega-\delta_N(\omega))/2
\]
in the real limit. For a positive gap the first direction
is \(\varphi_\omega(s)\).

\paragraph*{\normalfont\itshape The weight function compatibility used below.}
We isolate the statement from the two-dimensional model proved in Section \ref{pieces246}.

Let \(\gamma\) be a bounded nonnegative measurable weight function.
At each \(u\in[1,p)\) take \(\omega=\gamma(u)/u\), and set
\[
 B(u)=\tfrac12(k\gamma(u)-u\delta_N(\omega)),\qquad
 C_t(u)=u\delta_N(\omega)\mathbf1_{\varphi_\omega(s)=t}.
\]
The line interpolation rule takes the common weight function \(B\)
on each of two independent directions and adds \(C_t\)
on direction \(t\). More precisely, in the case of two
distinct directions \(t,t'\) containing every nonzero
excess, the required formula is
\begin{equation}\label{rule70}
 \mathcal I_s((F_\gamma(d_v))_{v\in N})
 =F_{B+C_t}(d_t)\boxplus F_{B+C_{t'}}(d_{t'}).
\end{equation}
This is a statement about the representation of the line
flags. The two-dimensional calculation by itself does not
show that interpolation in the full model has this form.
It suffices to prove the calculation there on weight functions
\(u\omega_0\mathbf1_S(u)\) with \(\omega_0\) constant,
together with separation of interpolations on disjoint
weight function supports.

In fact approximate \(\gamma(u)/u\)
uniformly by nonnegative simple functions, preserving the
sets of the indicated directions by dividing each level
set further according to the direction and choosing a
value actually taken there. At a zero gap one may give
the level the index \(t\).

The weight functions of the common and
excess parts converge in \(L^2(d\mu)\) by the Lipschitz
bounds of Section \ref{scalar69} and \(u\le p\).
Use \eqref{line68} and contraction. For the finite sums
the common basis \(d_t,d_{t'}\) permits regrouping by the
additive Gram rule.

\paragraph*{\normalfont\itshape The elementary interpolation identity.}
Take \(x=aG_1\) in \eqref{interp68} (Section~\ref{sub68part3}), so \(r=a,\
\gamma=a\mathbf1_I\), and let \(k\ge3\).

On \(I\), \(a/u\le1\) and \(ka/u\ge3a/b>2\).
Thus \eqref{id69} and \eqref{rule70} at any finite \(s\)
give the weight functions
\begin{equation}\label{two70}
 (ka-u)\mathbf1_I\quad\text{on }d_s,\qquad
 u\mathbf1_I\quad\text{on }d_\infty .
\end{equation}
For \(kQ_s\) they are \(ka\mathbf1_I,0\). The common old
part \(kaP_0\) has squared norm \(2(ka)^2jh_I\) and
cancels in the distance. Therefore
\begin{align*}
 \|Y_s\|^2&=2(ka)^2jh_I+
 \int_a^b((ka-u)^2+u^2)\frac{du}{u}\\
 &=k^2a^2(2j+1)h_I-2ka(b-a)+b^2-a^2,\\
 d(Y_s,kQ_s)^2&=2\int_a^b u^2\,\frac{du}{u}=b^2-a^2 .
\end{align*}
The comparison uses the isometry for weights \((ka,ka)\)
and the split pairings of Section \ref{plane68}. This is
\eqref{elementarypair11} with \(a=L_i,\ b=U_i\).
It applies also after reduction from any longer uniform
pair, since the shorter pair remains uniform.

\paragraph*{\normalfont\itshape The two triples at zero, one and infinity.}
We normalize both triples in Section~\ref{scalar69} by projective changes
of coordinates.

We check the calculation. Write
\(x=aG_1,\ y=aU\), and use the triples
\[
 (x(A),x(A+B)\boxplus y(B),x(B)),\qquad
 (x(A)\boxplus y(B),x(A+B),x(B)).
\]
For the first, use the basis \(A,B\). The three weights
in the equality condition are
\((a,0),(a,a),(0,a)\). For the second, use \(A+B,B\);
they are \((a,a),(a,0),(0,a)\). In each case the output
has weight \((2a,2a)\), unchanged when expressed in the
original basis by equivalence of the tuple partitions.
Its graded value is
\[
 2aP_0\boxplus \mathcal I_s((F_\gamma(d_v))_{v=0,1,\infty}).
\]
Indeed the old contributions at the three nodes translate
on the two commuting old pairs for the chosen basis.
Their sum is \(2aP_0\) by the self-shear of \(U\). The
new directions in the original coordinates are respectively
\(d,d+e,e\) in both triples. This proves \eqref{tinyproj11}
by isometry.

The grading argument for ordinary \(s\) over
the algebraic closure uses the same scalar matrix operations,
and Frobenius moves the evaluation point on both sides
by the same root map.
Here we compare the two outputs directly in the grading.
Their common new part is the interpolation of the same three
line flags at the same point. We do not need to index line
flags by directions outside \(\mathbb P^1(\F_p)\).

At \(s=1\) the flag \(D(\gamma)\) in Section \ref{generic11}
has the same old part and the new weight functions
\(2a\mathbf1_I,a\mathbf1_I\) on \(d_1,d_\infty\).
Indeed \(x(A)\boxplus x(B)=x(A+B)\boxplus x(B)\)
and the other summands are \(x(A+B),y(B)\).
For the interpolated triple use \eqref{two70} with \(k=3\).
It follows that the squared distance is
\[
 2\int_a^b(u-a)^2\,\frac{du}{u}
 \le2(b-a)^2h_I\le2(\xi l)^2h_I .
\]
This proves \eqref{tinyerr11} under the same hypotheses.
Finally for the inputs of \eqref{triangle64}, \eqref{six69}
and \eqref{rule70} give exactly the weight functions
\(\mathbf1_S P_6,\mathbf1_S P_2\) on \(d_6,d_2\), with
\(P_6,P_2\) computed at the new interval. The further
projection after entropy subtraction is \eqref{extract72}.
Section~\ref{signed251} supplies the signed equality,
\eqref{six254} and \eqref{omit254} control the two errors,
and Section~\ref{support255} identifies the support. Thus the
cancellation in Section~\ref{cut72} gives \eqref{triangle64}.

\subsection{The projection giving the minimum of two weight functions}\label{cap71}
By averaging conjugates and proving the reverse bound, we compute a
projection of the weights in Section~\ref{output70}.

We now prove the truncation step, isolating the positivity needed from the line
model. Write \(A=X_0,\ B_i=X_i\) for \(i\ge1\). For an
equivariant flag \(z(A,B)\) of a uniform independent pair put
\(z_i=z(A,B_i)\) and \(q=P_A z_1\). We first record
a convergence argument used twice below.

\paragraph*{\normalfont\itshape Averages of conjugates.}
Let \(Z_1=z_1\) and let \(Z_{i+1}\) be the point at fraction \(1/(i+1)\)
from \(Z_i\) to \(z_{i+1}\). Then \(Z_i\to q\). Indeed \(P_Az_i=q\) by
equivariance. The projection inequality and superadditivity imply \(\langle
Z_i,q\rangle\ge\|q\|^2\). By \eqref{forgetcond11}
(Section~\ref{sub41part2}), projection of \(z_{i+1}\) onto
\((A,B_1,\ldots,B_i)\) is \(q\). Hence \(\langle
Z_i,z_{i+1}\rangle\le\langle Z_i,q\rangle\). Writing
\(a_i=\|Z_i\|^2-\|q\|^2\) gives
\[
 0\le d(Z_i,q)^2\le a_i,\qquad
 (i+1)^2a_{i+1}\le i(i+1)a_i+\|z_1\|^2-\|q\|^2
\]
by \(2\langle Z_i,q\rangle\le\|Z_i\|^2+\|q\|^2\).
Division by \(i+1\) and summation give \(a_i=O((1+\log i)/i)\).

\paragraph*{\normalfont\itshape The formula for independent digits.}
We begin by computing the projection of the weights of
Section~\ref{output70} on independent coordinates.

Use vectors of independent uniform digits \(L,M\), with
coordinatewise addition modulo \(p\). Put
\(D_\beta(M)=\boxplus_i D_{\beta_i}(M_i)\).
For bounded nonnegative weight functions \(\beta,\gamma\), let
\(m=\min(\beta,\gamma),\ f=\beta-m,\ g=\gamma-m\).
Then
\begin{equation}\label{digit71}
 P_L(D_\beta(M)\boxplus D_\gamma(L+M))=D_m(L).
\end{equation}
Here we use the one-digit shear for ordered weight functions, lifted
to a vector by regrouping the independent coordinate pairs.
In particular \(D_m(M)\boxplus D_m(L+M)=D_m(M)\boxplus D_m(L)\).
Put \(S=L+M,\ b>\sup f,\ a=f/b,\ h=1-a\).
For brevity denote \(D_a,D_h,D_m,D_g\) by \(a,h,x,y\)
in this paragraph. On actual coordinates for the joint tuple,
\(a(M)\) has complement \(C=T(L)\boxplus h(M)\) in the
joint entropy \(T_*=T(L,M)\).

Thus it has opposite
\(C\boxplus T_*^-\). By \eqref{shiftopp11} a flag \(w\)
on the tuple splits at this pair if
\[
 \langle w,T_*\rangle\le\langle w,a(M)\rangle+\langle w,C\rangle .
\]
This holds for every \(w\in C_L\) by independent addition,
and for \(x(M)\) by the digit Gram rule. It holds also for
\(y(S)\). Indeed
\[
 C=(h(S)\boxplus h(M))\boxplus a(L)
\]
by the self-shear of \(h\). Hence its pairing with \(y(S)\)
is at least \(\langle h(S),y(S)\rangle
=\langle T(S),y(S)\rangle\) because \(ag=0\).
The other terms pair to zero by independence, and
\(T_*=T(S)\boxplus T(M)\).

The flag \(w=x(M)\boxplus D_\gamma(S)\) is also
\((x(L)\boxplus x(M))\boxplus y(S)\) by independent
regrouping and the self-shear. It therefore splits.
Moreover \(w=x(L)\boxplus D_\gamma(S)\) by
\(x\preceq D_\gamma\) applied at \(-L,S\) and sign invariance.
The original input is \(w\boxplus b a(M)\) by independence
of \(M,S\). Against every test in \(C_L\) the last term
adds zero to the pairing by splitting.

The pairing of \(w\)
itself against such tests equals that of \(x(L)\) by
\eqref{indpair11}. This proves \eqref{digit71} by the
characterization of projection through squared distances.

\paragraph*{\normalfont\itshape An upper bound before passing to the old grading.}
For a lift \(x\in\mathcal L_G(r,\gamma)\) as in \eqref{cap64}
(Section~\ref{sub64part1}), let \(\beta\) be the digit weight functions in
\eqref{digit64}, \(\delta=\min(c,\gamma)\), and
\(\alpha_i=\min(c,\beta_i)\).

The supports in
\eqref{digit64} give precisely the digit weight functions for
\((c,\delta)\), including \(j=0\). Write \(A_*,B_{i,*}\)
for the digit vectors. Put
\[
 z_i=x(B_i)\boxplus cT(A+B_i),\qquad
 y_i=D_\beta(B_{i,*})\boxplus cT(A_*+B_{i,*}),\quad
 q=P_Az_1,\quad y=D_\alpha(A_*).
\]
For each \(N\) use
\(\Xi=\Xi_{j+1}(A)\boxplus\boxplus_{i=1}^N\Xi_{j+1}(B_i)\).
We have \(z_i\sim_\Xi y_i\) for \(i\le N\).
Here is the application of \eqref{carry248eq}. Take the matrix
which adds block \(B_i\) to block \(A\) and fixes all other blocks.
On the new first block use \(cT\), with constant weight function \(c\)
on every digit.

On block \(B_i\) use \(x\) with digit weight functions
\(\beta_h\) from \eqref{digit64}, and put zero on unused blocks.
The matrix preserves all initial segment partitions and hence \(\Xi\).
For example, at digit \(h\) the first block changes by the carry
\[
 \left\lfloor
 \frac{[A\bmod p^h]+[B_i\bmod p^h]}{p^h}
 \right\rfloor .
\]
This is a function of the initial segment of length \(h\). Giving that
initial segment weight \(t\ge\max(c,\sup_h\|\beta_h\|_\infty)\) absorbs
the change by \eqref{arbshear56}, with bounded representatives
chosen for the weight functions. Summing these comparisons as in
Section \ref{carry248} adds \((N+1)t\Xi\) to both digit sums.
Each side regroups in its own independent digit basis.
Letting \(t\to\infty\) gives the assertion.

Let \(Y_N\) be the successive mean of the \(y_i\). It tends
to \(y\) by \eqref{digit71} and the convergence argument above.
On finite gradings of \(\Xi\), the \(y_i\) all split on
common bands. Indeed each digit pair is changed by an
invertible linear map and its total entropy is unchanged.
Hence grading preserves their successive means. By
superadditivity, using \(R_m\) for the grading,
\[
 \langle R_m q,R_m Y_N\rangle
 \ge N^{-1}\sum_{i=1}^N\langle R_m q,R_m y_i\rangle .
\]
For fixed \(N\) let the mesh tend to zero. Replacing \(R_m y_i\)
by \(R_m z_i\) contributes \(o(1)\), and grading increases pairings.
Each \(\langle q,z_i\rangle=\|q\|^2\). Replace \(Y_N\) by
\(y\) with loss \(\|q\|d(Y_N,y)\). On \(q,y\) the graded
distance is the one for \(\Xi_{j+1}(A)\), since the other
terms translate isometrically on independent coordinates.
Letting \(N\to\infty\) therefore gives
\begin{equation}\label{upper71}
 \|q\|^2+d_{\Xi_{j+1}(A)}(q,y)^2\le\|y\|^2
 =c^2m_0+\int\delta^2\,d\mu .
\end{equation}

\paragraph*{\normalfont\itshape The matching lower bound.}
By testing the projection against the flags of Section~\ref{output70}, we
recover the opposite inequality.

For this calculation we specify the further positivity. A line \(F_\delta(d)\) pairs nonnegatively
with \(\mathcal R v\) for \(v\) fixed by the stabilizer of
a finite initial coordinate tuple. We need it here only for
the complementary digit flag
\[
 H(L)=\mathop{\boxplus}_{i=1}^j D_{1-\mathbf1_I}(e_i(L))
\]
at \(L=A+B_i\). We use the complement identity
\(T(L)=W(L)\boxplus H(L)\), obtained from the old
complement at length \(j\). For completeness, if the latter
is not assumed, its proof is as follows. The norm squared
of the sum of \(G\) and the complementary digit flag is
at most \(j\log p\) by \eqref{grampull11}, and its pairing
with entropy is at least \(jh_I+j(\log p-h_I)=j\log p\).

Equality of flags follows. The digit comparison applies
to the complementary digit flag because it splits at
\(\Xi_j\).

The \(z_i\) satisfy the equality condition for weight \(c\)
on \(A\) and \(r\) on \(B_i\). Indeed in the basis
\(A+B_i,B_i\) this is immediate, and the weights on the
fresh variables give the same flag in the original basis
since \(c\le r\). Split off \(cH(L)\) before grading.
Indeed
\(\langle U(L),H(L)\rangle=0\) by the digit upper bound
\eqref{grampull11} and the following lower bound.
For \(D\) uniform independent of \(L\), pair
\[
 U(D)\boxplus U(L)=U(D)\boxplus U(L+D)
\]
with \(H(L)\). The left pairing is \(\langle U(L),H(L)\rangle\)
by \eqref{indpair11}, and the right pairing is nonnegative
by superadditivity since each argument separately is
independent of \(L\). Thus the pairing with \(V_d\) is additive in this splitting
of \(z_i\), and Section \ref{equal66} applies even though
we have not put \(H\) in the equality cone. With
\(d=\mathbf e_0,\ e=\mathbf e_i\) as directions, we obtain
\begin{align*}
 \mathcal R z_i
 &=\big((rU'_{B_i}\boxplus cU'_A)\boxplus
 (F_\gamma(e)\boxplus F_c(d+e))\big)
 \boxplus c\mathcal R H(L).
\end{align*}
Here \(F_c\) denotes the constant weight function. We used the
weighted self-shear of \(U\) since \(c\le r\).
Set \(Q=cU'_A\boxplus F_\delta(d)\).
We claim
\[
 \langle\mathcal R z_i,Q\rangle\ge c^2m_0+\int\delta^2\,d\mu
 =\|Q\|^2.
\]
The old terms contribute \(c^2m_0\), and the extra term
pairs nonnegatively with both parts of \(Q\) by the
specified positivity and independence of \(A,L\) before
grading. For the two new lines, decompose the weight functions
as \(\gamma=\delta+(\gamma-\delta),\ c=\delta+(c-\delta)\)
on \(e,d+e\). Regroup using the independent basis and
replace \(F_\delta(e)\boxplus F_\delta(d+e)\) by
\(F_\delta(e)\boxplus F_\delta(d)\) by \eqref{line68}.
The remaining terms have nonnegative pairing with
\(F_\delta(d)\) by independence of directions. This proves
the claim.

The successive averages of \(z_i\) belong to the equality
cone, on which the grading preserves their construction.
Hence by superadditivity and convergence,
\(\langle\mathcal R q,Q\rangle\ge\|Q\|^2\).
Equation \eqref{upper71} now yields
\[
 d(\mathcal R q,Q)^2+d_{\Xi_{j+1}(A)}(q,y)^2\le0 .
\]
This proves both graded conditions. Pairing with \(U(A)\)
in the equality cone gives \(cm_0\). The shear \(q\preceq cT\)
follows by projecting
\(cT(D)\boxplus x(B)\boxplus cT(A+B)\)
to \((D,A)\) for an independent uniform \(D\), using
\eqref{forgetadd11} and the equality of the joint entropy
of \(D,A+B\) and \(D,A+D+B\).

For orthogonality to a test
on a variable independent of \(A\), choose all \(B_i\)
independent also of that variable. Superadditivity in the
successive averages gives the lower bound zero. For the
upper bound use the digit representative \(y\) against
the independent test as in Section \ref{profcont11}.

Equivariance supplies the same conditions at every uniform
argument. This establishes \eqref{cap64} under the indicated
model properties.

\subsection{The subtraction at six in the two gradings}\label{cut72}
We compare the two gradings at six and extract the single coordinate
required in Section~\ref{theta58}.

We now separate the limiting and projection arguments from the estimates used
to take the limit. This will also specify which of the
components of \eqref{six69} survives.

\paragraph*{\normalfont\itshape Choice of coordinates.}
We choose coordinates in which the projection of Section~\ref{cap71} can be
applied to both gradings.

In \eqref{triangle64} choose as the first two coordinates
\[
 A_0=A+6B,\qquad A_1=A+2B .
\]
The determinant \(-4\) is a unit. In this basis put
\(V'=U'_{A_0}\boxplus U'_{A_1}\),
\(\theta_1=2a_1,\ b_1=3l_1-\theta_1\), and
\[
 P=\mathbf1_S P_6,\quad Q=\mathbf1_S P_2,\quad
 \psi=\mathbf1_S f_{J_1},\quad
 P\psi=\psi^2+\theta_1\psi,\quad Q\le\theta_1 .
\]
The identity and inequality follow from \eqref{six69}
at \(J_1\). Let \(u\) be the unprojected interpolant at
six. Then \eqref{interp68} gives
\begin{equation}\label{u72}
 \mathcal R u=3l_1 V'\boxplus
 (F_P(\mathbf e_0)\boxplus F_Q(\mathbf e_1)).
\end{equation}
The equality condition for \(u\) has weights
\((3l_1,3l_1)\). We write \(D(r,\beta;L)\) for the digit
representative in \eqref{digit64} with parameters \(r,\beta\)
on \(L\). The target in the two gradings is
\begin{align*}
 Z&=b_1V'\boxplus F_\psi(\mathbf e_0),\\
 \zeta&=D(b_1,\psi;A_0)\boxplus D(b_1,0;A_1),\\
 \|Z\|^2&=\|\zeta\|^2=2b_1^2m_0+\int\psi^2\,d\mu .
\end{align*}
Indeed the new parts in \eqref{digit64} are disjoint from
the old parts at each digit. The two new positions divide the
support into \(I^c,I\), with both terms in one position if \(j=0\).
In particular subtracting \(\theta_1\) from each digit
weight function of \(D(3l_1,P;A_0),D(3l_1,Q;A_1)\) and taking
positive parts gives exactly the weight functions of \(\zeta\).

\paragraph*{\normalfont\itshape Estimates required for the limit.}
We isolate the errors that must tend to zero in the subtraction of
Section~\ref{theta58}.

Take fresh independent pairs \(B_i=(X_{2i+2},X_{2i+3})\),
put \(A_*=(A_0,A_1)\), and write \(T_{*,i}^-\) for the
coordinate opposite on the four positions. Define
\[
 n_i=T(A_*+B_i)\boxplus T_{*,i}^-,\qquad
 z_i=u\boxplus\theta_1 n_i.
\]
Then \(n_i\) is opposite to \(T(A_*)\), since
\((A_*,A_*+B_i)\) is an equivalent uniform tuple. It
uses the complementary variable \(A_*+B_i\), which is
independent of \(A_*\). Consequently
\(P_{A_*}z_i=L_{\theta_1}u\) by the equivariance and
support independence in Section \ref{theta58}.

Here are the precise additional estimates used below.
\begin{enumerate}
\item Use the signed version of the equality condition for
\(n_i\), with weights \((-1,-1)\) on the first two positions
in the basis with complementary variable \(A_*+B_i\).
The entropy opposite of a tuple has weight minus the sum
of its coordinate weights. The complementary entropy cancels
the two other negative weights.

In particular \(z_i\)
belongs to the common equality cone with weights
\((b_1,b_1)\) and grading preserves the indicated sum.
Here is the weight calculation. Transport the coordinate
entropy pairs to the basis \((A_*,A_*+B_i)\) by its
invertible linear substitution. The opposite of the
whole block is unchanged since this substitution fixes
the complementary coordinates.

In these pairs \(n_i\)
is the sum of the two opposites for the first pair of
positions. Each of those opposites, added to the corresponding
opposite on the fresh copy in \eqref{bound67}, gives the
opposite of the joint two-position entropy. The simultaneous
shear preserves this joint opposite, since it acts only
inside those two positions. Its pairing calculation is
\[
 \langle V_d,n_i\rangle
 =\langle V_d,T(A_*+B_i)\rangle
   -\langle V_d,T(A_*,B_i)\rangle
 =2m_0-4m_0=-2m_0 .
\]
Indeed express \(V_d\) in the transported basis and
use the whole-block entropy splitting. For \(z_i\) the
fresh weight on each first position is then
\(3l_1-\theta_1=b_1\). After cancellation this weight is
positive, so its expression no longer depends on the
choice of complementary coordinates.

The argument of
\eqref{bound67} gives the matching upper bound, and
superadditivity gives the lower bound with the same
value \(2b_1m_0\). This explains the grading of the sum
under the transported entropy-pair hypotheses.

We need the line estimate
\begin{equation}\label{neg72}
 \langle\mathcal R n_i,F_\psi(\mathbf e_0)\rangle
 \ge-\int\psi\,d\mu .
\end{equation}
This is the opposite-coordinate pairing. It uses the dual hyperplane
in the line model.
\item The digit comparison for \(u\) is
\[
 u\sim_\Xi D(3l_1,P;A_0)\boxplus D(3l_1,Q;A_1),\qquad
 \Xi=\Xi_{j+1}(A_0)\boxplus\Xi_{j+1}(A_1).
\]
The quantitative assertion needed is as follows. For the equal-weight barycenter
\(Z_{m,N}\) of \(z_m,\ldots,z_{m+N-1}\) there is a constant
\(C_1\) independent of \(m,N\), and \(r_{m,N}\ge0\), with
\begin{align}
 \|Z_{m,N}\|^2+r_{m,N}^2&\le\|\zeta\|^2+C_1/N,\label{dig72}\\
 d_\Xi(v,\zeta)&\le d(v,Z_{m,N})+r_{m,N}+\sqrt{C_1/N}\notag
\end{align}
for every \(v\) weakly supported on the first two coordinates.
\end{enumerate}
In particular \eqref{dig72} concerns averages of different
opposites. Replacing them all by one fixed opposite would
require a different estimate.

\paragraph*{\normalfont\itshape The lower bound and the limit.}
We pass to the limit in the lower estimate from Section~\ref{cap71}.

By contraction of the grading and the entropy pairing,
\[
 \langle\mathcal R n_i,V'\rangle
 \ge\langle n_i,U(A_0)\boxplus U(A_1)\rangle=-2m_0 .
\]
Here the joint entropy opposite subtracts \(2m_0\)
and the independent \(T(A_*+B_i)\) contributes zero.
By \eqref{u72}, splitting and the line Gram rule,
\begin{align*}
 \langle\mathcal R u,V'\rangle&=3l_1(2m_0),\\
 \langle\mathcal R u,F_\psi(\mathbf e_0)\rangle
 &=\int P\psi\,d\mu=\int(\psi^2+\theta_1\psi)\,d\mu .
\end{align*}
Thus \eqref{neg72} and superadditivity imply
\[
 \langle\mathcal R z_i,Z\rangle\ge
 b_1(3l_1-\theta_1)2m_0+\int\psi^2\,d\mu=\|Z\|^2.
\]
The same inequality holds for each graded barycenter by
\eqref{var252}, since grading is isometric on this cone.
Subtract twice this lower bound in \eqref{dig72} to get
\begin{equation}\label{conv72}
 d(\mathcal R Z_{m,N},Z)^2+r_{m,N}^2\le C_1/N .
\end{equation}
In particular any two such means have distance bounded by
the sum of their two square-root bounds, by isometry.
Completeness gives one limit \(\Phi\), independent of \(m\),
with \(\mathcal R\Phi=Z\). For every permutation with finite
support disjoint from the first two coordinates, a sufficiently
late tail is fixed term by term. Hence \(\Phi\) is weakly
supported there. Taking \(v=\Phi\) in \eqref{dig72} shows
\(\Phi\sim_\Xi\zeta\).

\paragraph*{\normalfont\itshape From weak support to tuple support.}
We detail the use of the linear changes of basis. We use the
signed equality cone for the moved copies and the orthogonality of \(\Phi\)
to flags on disjoint coordinates. Indeed
\(\zeta\) splits at the digit grading pair and belongs to \(\mathcal N\) by
independent addition. Thus \(\Phi\sim_\Xi\zeta\ \Longrightarrow\ \Phi\in\mathcal
N\) by \eqref{forward248} (Section~\ref{sub248part1}) at \(t=0\).

Apply \eqref{off196} on disjoint coordinate blocks, as
detailed in Section \ref{support255}. This uses only weak
support at this stage. Denote the copy
with the two positions exchanged with a fresh pair \(B_i\)
by \(\Phi_i\). Denote by \(\widetilde\Phi_i\) its transform
in the basis with first pair \(A_*+B_i\) and complementary
pair \(A_*\). Then
\[
 \widetilde\Phi_i\boxplus\Phi_i=\Phi\boxplus\Phi_i .
\]
Indeed both sides have the same total weight on the four
positions by invariance of joint entropy. In the grading the
old parts agree by the self-shear of \(U\), and the two
line parts agree by \eqref{line68} with the same weight function
\(\psi\) on both first entries. Isometry gives the identity.

For a local permutation \(\tau\) fixing \(A_*\), choose
\(B_i\) off its support. The permutation fixes \(\Phi_i\).
It fixes \(\widetilde\Phi_i\) as well. In the coordinates
\(A_*+B_i,A_*\) and the remaining variables, it fixes the
sums and acts on the other variables independently of the
sums, since it does not use \(B_i\).

Thus weak support in
this changed basis suffices. Applying \(\tau\)
and cancelling the independent summand \(\Phi_i\) shows
\(\tau\Phi=\Phi\). The cancellation uses independent
addition for weak supports, obtained by the proof of
\eqref{indpair11} on disjoint coordinate cones.

Now \(P_{A_*}z_i=P_{\rm cut}=L_{\theta_1}u\) for every \(i\).
Equation \eqref{var252} gives \(\langle\Phi,P_{\rm cut}\rangle\ge\|P_{\rm cut}\|^2\)
by averaging. Conversely
\[
 \langle P_{\rm cut},\Phi\rangle\ge\langle z_i,\Phi\rangle
 =\langle\mathcal R z_i,Z\rangle\ge\|\Phi\|^2 .
\]
Thus \(P_{\rm cut}=\Phi\). This step uses the full tuple support just
proved.

\paragraph*{\normalfont\itshape Extracting one coordinate.}
We recover the one-variable comparison of Section~\ref{theta58} from the
support on a tuple.

\begin{lemma}[Projection onto one coordinate]\label{res:extract72}
With \(A_2\) fresh, let \(\Phi_{02}\) be the copy after
swapping the second and third coordinates. Then
\begin{equation}\label{swap72}
 \Phi\boxplus b_1U(A_2)=\Phi_{02}\boxplus b_1U(A_1).
\end{equation}
For \(q(A_0)=P_{A_0}\Phi\) one has
\begin{equation}\label{extract72}
 \Phi=q(A_0)\boxplus b_1 U(A_1).
\end{equation}
Moreover \(\langle q(A_0),U(A_0)\rangle=b_1m_0\).
\end{lemma}
\begin{proof}
For \eqref{swap72}, all three old positions have coefficient \(b_1\)
on both sides, and both graded line terms are
\(F_\psi(\mathbf e_0)\). Apply isometry and project to
\((A_0,A_1)\). The independent term on the left disappears.
The right side projects by \eqref{forgetadd11} and
\eqref{forgetcond11}. Using \(q(A_0)=P_{A_0}\Phi\)
and transporting by equivariance gives \eqref{extract72}.
Here \(P_{A_0}\Phi_{02}=P_{A_0}\Phi\) because the swap fixes
\(A_0\). Pairing with \(U(A_0)\) gives
\(\langle q(A_0),U(A_0)\rangle=b_1m_0\) by grading
\(\Phi\) and using \eqref{indpair11}.
\end{proof}

For the shear of \(q\), the original interpolant \(u\)
satisfies the equality condition with weights \(3l_1\)
on both coordinates. Thus \(u\boxplus 3l_1T(A_2)\)
is unchanged by adding \(A_2\) to \(A_0\). Indeed for each node the line \(A+vB\)
and the complementary argument can be chosen so only
one changes.

The coordinate \(A_1=A+2B\) is fixed. For \(v\ne2\)
choose it as the complementary argument. The change of
complement is allowed by \(l_1U\preceq x\), unit invariance
and the self-shear on the old part. At \(v=2\) the first
argument is already fixed. Use \eqref{arbshear56} with
\(l_1T(A_2)\) and interpolate using the constant entropy
translation. The order \(l_1U\preceq x\) follows from the zero weight function.

Apply \(L_{\theta_1}\). The calculation of \eqref{J63}
after interpolation takes \(3l_1T(A_2)\) to \(b_1T(A_2)\).
Use \eqref{extract72} of Lemma~\ref{res:extract72} and cancel the common independent
term \(b_1 U(A_1)\). This gives \(q\preceq b_1 T\).
The digit relation for \(q\) follows by translating
\eqref{extract72} and \(\zeta\) by \(t\Xi\), projecting
onto \(A_0\), and taking the infimum over \(t\).

Indeed
the other terms are \(b_1U(A_1)\boxplus t\Xi_{j+1}(A_1)\)
and its digit counterpart. Their orthogonality on disjoint
coordinates follows by the digit comparison, with the
same orthogonality requirement for entropy translates. The projection gives the two translated
first terms. Orthogonality of \(q\) follows from that of
\(\Phi\) by \eqref{extract72} and independent addition,
realizing any additional test on fresh coordinates.

Now \(q(A_0)\) belongs to the equality cone for weight
\(b_1\) in the first position. Grading \eqref{extract72} and
cancelling \(b_1U'_{A_1}\) on its split bands gives
\[
 \mathcal R q(A_0)=b_1 U'_{A_0}\boxplus F_\psi(\mathbf e_0).
\]
This verifies all the lift conditions.

Finally \(A_1=A_0-4B\). Replace \(U(A_1)\) by \(U(B)\)
in \eqref{extract72} using \(b_1U\preceq q\) and unit
invariance. This proves \eqref{triangle64} using the signed grading,
digit estimates and orthogonality of Sections~\ref{signed251},
\ref{rows253}, \ref{average254} and~\ref{support255}. The distinction between the two coordinate
systems is essential here. The interpolation produces
directions six and two, while the induction uses direction
six and the original second variable.

\subsection{Proof dependencies for the prime and length construction}\label{status73}
In this subsection we give the order of the deductions leading to
Proposition~\ref{length}. Section~\ref{common258} makes the final
comparison with the arithmetic construction.

Sections \ref{comparison}--\ref{cut72} reduced Proposition
\ref{length} to several constructions. We collect the
implications in the order in which they are used.
In particular Section~\ref{output70} supplies the two input
weights before the projection of Section~\ref{cut72}.
For the reverse order, start with Lemma \ref{family194}
for the simultaneous arithmetic model, then use Lemmas
\ref{exact256} and \ref{single256} for the exact residue
flags and the rational representatives. Section
\ref{common257} chooses the primes. Section \ref{common258}
identifies the evaluations and proves Theorem \ref{conclude258}.
The tables specify the deferred hypotheses and where each is
proved. They are grouped by hypothesis.
The two applications of the weight function model are distinguished
in Section~\ref{assemble256}.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.43\linewidth}>{\raggedright\arraybackslash}p{.51\linewidth}@{}}
\toprule
Tensor and arithmetic hypotheses & Proofs\\ \midrule
Finite obstruction \eqref{ob101} &
Theorem~\ref{res:ob101}, Sections~\ref{rank113}--\ref{end149}\\
Existence of the flat in Section~\ref{min92} &
Section~\ref{four101} applied to \eqref{ob101}\\
Arithmetic inequality \eqref{arith77} &
Sections~\ref{liou91}, \ref{cong83}--\ref{end90} and \ref{weight150}\\
Rank and cut realizations &
Sections~\ref{tag154}--\ref{finish172}, in particular \eqref{real158eq}\\
Rational limit in Sections~\ref{type77} and~\ref{ctx152} &
\eqref{inner153} and \eqref{laplace153} in Sections~\ref{lap153} and~\ref{finish172}\\
Local column bound \eqref{coldeg11} and simultaneous model &
Sections~\ref{pull173}--\ref{complete194}, Lemma~\ref{family194}\\
Arithmetic and representative bounds in \eqref{cost11} &
Lemmas~\ref{family194} and~\ref{single256}, Section~\ref{common257}\\
\bottomrule
\end{tabular}
\end{center}

The next deductions take place at a fixed residue prime. The
construction up to \eqref{outside68} uses the abstract measure.
Its identification in Section~\ref{measure250} does not assume the
assignment being constructed at the next digit length.
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.43\linewidth}>{\raggedright\arraybackslash}p{.51\linewidth}@{}}
\toprule
Residue and interpolation hypotheses & Proofs\\ \midrule
Limits of coefficient systems &
Lemma~\ref{junction:limit}, \eqref{ultracut66}\\
Three conditions in Section~\ref{combine216} &
Lemma~\ref{junction:rigid}, Sections~\ref{build220}, \ref{other221} and \ref{match224}, especially \eqref{pair224}\\
Compatible family and \eqref{sand201} &
Sections~\ref{chain210} and~\ref{descend233} using \eqref{contact207}\\
Line construction \eqref{line68} &
Sections~\ref{comp236}--\ref{split239} for the action, Section~\ref{measure250} for the measure\\
Separation \eqref{outside68} and \eqref{line61} &
Lemmas~\ref{junction:bands}, \ref{junction:separate} and~\ref{junction:lift}, using Section~\ref{limit245}\\
Weights \eqref{rule70} and interval identity \eqref{elementarypair11} &
Proposition~\ref{res:energy246}, \eqref{two70} and Section~\ref{output70}\\
Projection and subtraction in Section~\ref{lift64} &
Proposition~\ref{res:six254}, Lemma~\ref{res:omit254}, Sections~\ref{cap71}, \ref{cut72} and \ref{support255}\\
\bottomrule
\end{tabular}
\end{center}

Finally the interval induction gives both the exact flags and
the rational representatives. Only after their construction do
we specialize to the common prime.
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.43\linewidth}>{\raggedright\arraybackslash}p{.51\linewidth}@{}}
\toprule
Interval and operator hypotheses & Proofs\\ \midrule
Two comparisons \eqref{minus59}, \eqref{plus59} &
Lemma~\ref{single256} using \eqref{limit64}, \eqref{upperbase63} and Section~\ref{digit63}\\
Initial estimate \eqref{start50} &
Sections~\ref{initial62}, \ref{triple59}, \ref{sand55} and Lemma~\ref{single256}\\
Long interval \eqref{line52} and \eqref{step50} &
\eqref{height54eq} and \eqref{node54} in Section~\ref{height54}, Lemma~\ref{single256}\\
Residue comparison \eqref{resp11} &
\eqref{elementarypair11}, Sections~\ref{array11} and~\ref{assemble256}, Lemma~\ref{exact256}\\
Base estimate \eqref{perbase11} &
Lemma~\ref{exact256} and Section~\ref{binomial11}\\
Approximate action \eqref{defectact11} and \eqref{rawpoint11} &
Sections~\ref{reflection11}, \ref{generic11} and~\ref{sub258part2}\\
Common evaluation for (U), (L), (R) &
Sections~\ref{common257} and~\ref{common258}, Theorem~\ref{conclude258}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph*{\normalfont\itshape Where the three bounds enter.}
The rational grid is fixed before the residue prime is
chosen. For the family of tests in Section \ref{lengthsec},
the construction in Section \ref{comparison} requires a
single relative dimension function \(r\) on the generated
expressions.

The comparison with vanishing on the prescribed
centers supplies the small length in part 1 of Proposition
\ref{length}. The lower comparison on a translate of the
box supplies the normalization in part 2. Part 3 is the
arithmetic estimate for this same function. Using a new
residue prime for each of the separate estimates would not
produce the asserted length function.

\begin{enumerate}
\item Sections \ref{dualsec}--\ref{ressec} and
\ref{grade11}--\ref{generic11} treat the two dimension
comparisons. The successive reductions are to a compatible
graded action, an approximate polynomial action of the Witt
coordinates, the relations among the elementary shears,
and the two comparisons \eqref{tinyproj11}, \eqref{tinyerr11}
of projective interpolation. Sections \ref{forget11}--\ref{stein11}
and \ref{array11} give the corresponding module, digit and
probability calculations under their stated hypotheses.
\item Sections \ref{arithtransfer}--\ref{base11} treat the
arithmetic comparison, including the local sum of lengths
and the simultaneous selection in Section \ref{select11}.
The degree construction is in Section \ref{degcons11}.
Section \ref{liftsec11} passes from individual intervals
to the representatives used for the finite list. The
residue pairing it uses is treated in Sections
\ref{jets11}--\ref{pairinterval11}.
\item Sections \ref{rec50}--\ref{height54} give the
long interval step. For the initial range use Sections
\ref{sample60}--\ref{initial62} for the initial case,
Section \ref{triple59} for the successor and Section
\ref{sand55} on the diagonal. The two comparison triples
are treated in Sections \ref{digit63}--\ref{lift64}.
\item Sections \ref{lift64}--\ref{cut72} are common to
these arguments. The shears and digit law follow from
the one-step lifts. The elementary pairing and both
projective estimates follow from the same scalar weights
in Section \ref{output70}. The two projections in Sections
\ref{cap71} and \ref{cut72} have different roles. The first
replaces \(\gamma\) by \(\min(c,\gamma)\), and the second
extracts \((P_6-2a)_+\) after interpolation.
\end{enumerate}

\paragraph*{\normalfont\itshape Construction of the common models and the interval flags.}
The following four groups of results are needed for Proposition \ref{length}
(Section~\ref{sub10part1}). We record the corresponding constructions.
\begin{enumerate}
\item The common arithmetic and residue models must be
constructed with the dimension, integral image, reduction,
symmetry and generating entropy properties used above.
Section \ref{shift74} reduces the column estimate
\eqref{coldeg11} to \eqref{sg74}--\eqref{clip74}.
Section \ref{local75} treats the local comparison under
the local realization hypotheses.

Sections \ref{add76}--\ref{geom78}
treat simultaneous additivity and the weight limit.
Sections \ref{label79}--\ref{unique82} derive the geometric
rules from the tensor laws and Euclidean metric.
Sections \ref{cong83}--\ref{grid84} reduce \eqref{arith77}
to the flat hypotheses there, including \eqref{liou84},
and the boundary estimate. Sections \ref{node85}--\ref{end90}
prove the latter under those hypotheses.

The construction
of the required flat is reduced to the finite obstruction
\eqref{ob101} in Section \ref{four101}. Indeed Section
\ref{liou91} gives \eqref{liou84} using \eqref{cert91}
from Sections \ref{aux93}--\ref{para100} and \eqref{half91}
from Sections \ref{half102}--\ref{close107}.
Sections \ref{cubic108}--\ref{cut112} treat consequences
of the failure of \eqref{ob101}. The rank contradiction
in Sections \ref{rank113}--\ref{box121} uses the routing
proved in Section \ref{route122}.

Sections \ref{plan123}--\ref{port134}
derive the conversion \eqref{conv118} from those
consequences subject to their size hypotheses. Sections
\ref{bad135}--\ref{assembly137} reduce \eqref{local121}
to \eqref{match137} and \eqref{cons137}. Sections
\ref{color138}--\ref{global144} prove \eqref{match137}
under the table and size hypotheses of Section \ref{assembly137}.
Sections \ref{radix145}--\ref{rec146} prove \eqref{cons137}
under the corresponding hypotheses.

Sections \ref{scale147}--\ref{end149} verify the simultaneous
choice of parameters, completing the argument for \eqref{ob101}.
Sections \ref{weight150}--\ref{ctx152} give the preliminary
local comparisons conditional on the rational limit in
Section \ref{type77}. Section \ref{lap153} gives this
limit from \eqref{scalar153}, \eqref{slice153} and
\eqref{inner153} with the stated realization hypotheses.

Sections \ref{tag154}--\ref{rank155} prove \eqref{inner153}
and construct the rank. Sections \ref{eu156}--\ref{prod157}
establish the Euclidean and product comparisons for ordinary
tags. Sections \ref{real158}--\ref{agree160} give the realization
and invariance of cut expressions. Sections
\ref{sort161}--\ref{gauss164} prove \eqref{scalar153}
and the Gaussian flag laws. Sections \ref{source165}
and \ref{ind166} reduce the remaining rank requirements
to the extended tags satisfying \eqref{test165},
\eqref{bothslice165}, domination and paired multiplication.

Sections \ref{move167}--\ref{finish172} establish these
properties and finish the rational limit.
Sections \ref{pull173}--\ref{signed175} pass to finite
alphabets and signed levels. Sections \ref{int176}--\ref{rat180}
construct the lattices and realize the signed rational
values. Sections \ref{detect181}--\ref{signedprod184}
establish the distance, translation, independence and
addition laws in that realization.

Sections
\ref{copies185}--\ref{all186} give the final power and
Gaussian laws. Sections \ref{cube187}--\ref{pair188}
give the local pair identity and Sections
\ref{sat189}--\ref{bridge191} the integral realization,
completing the derivation of \eqref{coldeg11}.
Sections \ref{red192}--\ref{complete194} supply reduction,
extension of scalars and the local metric realization.
All dimensions are normalized by \(d(1)=1\).

We now prove seven arithmetic estimates.
Write \(\mathcal D(y)=-\int\deg y(t)\,dt\) on finite admissible
flags, with the full and zero steps of degree zero.

\textit{(1) Nonnegativity.} All error constants can be taken
nonnegative. In particular Section~\ref{degcons11} gives
\[
 0\le-\deg U\le H(d(U))\le\log2
 \quad(U\in\mathcal U),\qquad \mathcal D(y)\ge0 .
\]
For general admissible steps the sign follows from \(f\le0\)
in the construction of the degree.

\textit{(2) Rounded generators.} For a generating flag \(F\),
mesh \(\delta>0\), origin \(\theta\) and cutoff \(a\ge0\), put
\[
 Y(t)=\begin{cases}
 1&t\le-a,\\
 F(\theta+\delta\lceil(t-\theta)/\delta\rceil)&-a<t\le a,\\
 0&t>a .
 \end{cases}
\]
Each intermediate step is a generator. Thus
\[
 \mathcal D(Y)\le 2a\log2 .
\]
This range bound suffices in Section~\ref{sub56part3}, where the
cutoff is \(t^2/2\) and the mesh is \(1/M\), \(M=\lceil\ell^2\rceil\).
Clipping first and then rounding moves either endpoint by at most
\(1/M\). Centering preserves the integral, so after dilation by
\(\ell\) the height is at most
\[
 \ell(t^2+2/M)\log 2\le 2\ell t^2 .
\] The same argument applies to the signed generator
in \eqref{arith59}.

For completeness the bound can be made independent of \(a\).
For a centered Gaussian generator of norm \(\sigma\), put
\(b=\sigma+\delta\). When \(|t|\ge2b\), the rounded level
has the sign of \(t\) and magnitude at least \(|t|/2\).
By the fourth moment \(3\sigma^4\) of Section~\ref{all186},
\(q=\min(d(Y(t)),1-d(Y(t)))\le48\sigma^4/|t|^4\).
Since \(-q\log q\le(2/e)\sqrt q\) and
\(-(1-q)\log(1-q)\le q\), we get
\[
 \mathcal D(Y)\le4b\log2+
 4\sqrt{48}\,\sigma^2\int_{2b}^\infty t^{-2}\,dt
 \le 18b .
\]

\textit{(3) Sums.} For integral inputs of radius \(R\ge1\) use
\eqref{boxsum11} and the estimate following \eqref{defscaled11},
in their respective ranges,
\[
 \mathcal D_n(u\boxplus v)\le\mathcal D_n(u)+\mathcal D_n(v)+32R^2,
 \qquad
 \sum_q I_q(u,v)\log q\le144R^3(4+J^3).
\]
The first bound includes the unmodified degree by taking the
base point. For the second, each successive local index is
bounded by the defect of adjoining one intersection, as in
Section~\ref{supportproof11}. Only this polynomial bound for
the exceptional primes is needed.

\textit{(4) Evaluation away from the nodes.} For the \(k\) inputs
and integer \(z\) of Section~\ref{interp11}, \eqref{jetcharge11}
and \(b_{pe}\ge0\) give
\[
 \mathcal D(X_z)\le kJ^{5/4}+50JR^3\le J^{3/2}.
\]
The proof uses the graph of the jet equations and the projection
inequality \eqref{degcut11}.

\textit{(5) Height at a positive integer.} For the nodes and
\(Q\) of Section~\ref{height54} set \(x=\|X_Q^0\|\),
\(b=\sum_v\|z_v^0\|\). By \eqref{degree54} and \eqref{share54}
the bound \eqref{height54eq} reads
\[
 \mathcal D(X_Q)+(\log Q)x^2
 \le\sum_v\mathcal D(z_v)+(\log Q)bx+E(m,R),
 \qquad E(m,R)\le\ell^{15}
\]
when \(m\le\ell,\ r\le\ell^2\). This is the combined estimate
used in \eqref{line52}.

\textit{(6) Reduction.} For \(p>2k+8\) put
\(\Delta_{pe}=d_p(W'_e)-d_p(\overline{W_e})\) and
\(H_p=2\sum_{e=1}^{2R}\Delta_{pe}\).
For every \(z\) avoiding the nodes modulo \(p\),
\[
 d(\overline X_z,X'_z)^2\le2R H_p,\qquad
 \sum_{p>2k+8} H_p\log p\le J^2 .
\]
Indeed the step at \(e\) contributes at most
\(\Delta_{pe}+\Delta_{p,e-1}\) by \eqref{sequence11}.
Sum and apply \eqref{kernjet11} as in \eqref{reducejet11}.
The error set for \(H_p\) is independent of \(z\).

\textit{(7) Local divisibility.} With \(u\ne0,\ u\mid s\)
and the data of Section~\ref{nodes11}, put
\(\tau_l=\sum_{0\le j<2R}e_{lj}\).
Equations \eqref{taylor11} and \eqref{tel11} give
\begin{align*}
 \sum_{j<2R}L_l(Gv_l(u);X_0(R-j),X_{-s}(R-j-Gk))&\le\tau_l
 \quad(l\mid u),\\
 \sum_l\tau_l\log l&\le\sum_v\mathcal D(x_v)-\mathcal D(X_0)
 +186R^2\log(2kR).
\end{align*}
The bound on \(-\deg W_{2R}\)
before Lemma~\ref{pencil11} gives the second inequality. Taking
the minimum over the prescribed interval gives that lemma.

The permutation argument uses the invariant degree constructed
at the end of Section~\ref{degcons11}. For reduction we discard
prime divisors of the differences from the nodes before applying
(6). For the positive evaluation we use (5) directly. Thus these
steps require neither a separate permutation estimate nor reduction
at an arbitrary node nor an inequality for four specified covectors.
\item On the residue side we need the digit weight functions and
replication in the specified model.
Sections \ref{off195}--\ref{opp197} treat independence
including \eqref{orthcore11} and \eqref{prodstep11}
and the entropy opposites. Sections \ref{lines198}--\ref{order200}
construct the initial digit systems and their order
test. Sections \ref{inc201}--\ref{unit202} derive
weight functions from \eqref{sand201}, with the extremality
and order arguments in Sections \ref{generic203}--\ref{improve209}.

Sections \ref{chain210}--\ref{match224} construct
the finite extension and the countable
family after an equivariant weak map. Sections
\ref{test225}--\ref{descend233} give the descent. Sections \ref{single234}
and \ref{rep235} treat the single digit and
\eqref{repdigit11}. These are used in the Gaussian calculation
of Section \ref{stein11}.
\item Sections \ref{comp236}--\ref{split239} construct
the auxiliary line and hyperplane system and give
splitting and positivity. Sections \ref{three240}--\ref{pieces246}
derive the interpolation laws \eqref{outside68} and
\eqref{rule70} from the scalar calculation of
Section \ref{scalar69}. Sections \ref{norm247}--\ref{measure250}
compare with the digit grading and identify the measure
in \eqref{line68}. The off-node equality statement
\eqref{attain249} applies in the subtraction at six.
\item Sections \ref{signed251}--\ref{support255} give
the signed equality condition, \eqref{neg72}, the
digit comparison, \eqref{dig72}, and the support
and orthogonality arguments at six. Section
\ref{assemble256} assembles the interval induction.
\end{enumerate}
The distinction between intermediate primes and the final
residue prime is used in Section \ref{common257}.

A rational dimension bound obtained at an auxiliary
prime survives after that prime is discarded. In contrast,
the list in \eqref{arithdim} is tested simultaneously.
The relative dimension of this last evaluation supplies
(R), and its realization by Lemma \ref{exact256} supplies
(U) and (L) in Section \ref{common258}.

\part{Tensor comparisons and congruences}\label{parttensor}

\section{The column estimate and its tensor formulation}\label{topic28}
The arithmetic degree of Section~\ref{degcons11} requires simultaneous
inequalities at finite sets of primes. We express these inequalities in
terms of shifted flags and obtain the candidate weights from finite tensors.

\subsection{From shifted flags to the column estimate}\label{shift74}
By varying the shifts one at a time, we translate the filtration
inequalities of Section~\ref{locallength} into a condition on column sums.

The two limiting operations have different effects.
Large dilation selects a step of each generating flag. Large
spacing recovers the entire local index.

\subsubsection{Data needed from the model}\label{sub74part1}
Use the notation of Section \ref{degcons11}.

Write
\(U_j=y_j(\tau_j)\) with \(y_j\) a decreasing generating flag,
left continuous in dimension. Denote the columns of \(M\) by \(M_k\).
For flags \(z_k\) and shifts \(\beta_k\) put
\begin{equation}\label{J74}
 H_\beta(a)=\bigvee_k M_k z_k(a-\beta_k),\qquad
 J(\beta)=\int_{\mathbb R}
 \bigl(d(H_\beta(a))-r{\bf1}_{a<0}\bigr)\,da .
\end{equation}
The positive tail is bounded by the sum of the shifted dimension
tails. On the negative half-line the deficiency is at most
\(\sum_{j=1}^r(1-d(z_j(a-\beta_j)))\) by the identity block.
Thus finite absolute first moments suffice. For \(\theta>0\),
\(\xi=e^t\), take
\[
 z_j(a)=y_j(a/\xi),\quad \beta_j=-\xi\tau_j,\qquad
 z_{r+i}(a)={\bf1}_{a\le0}1,\quad \beta_{r+i}=-i\theta
 \quad(1\le i\le n).
\]
For each finite prime set \(E\) and \(\epsilon>0\) assume there are
weights
\[
 w_{jk}\ge0,\qquad \operatorname{supp}w\subseteq\operatorname{supp}M,
 \qquad \sum_k w_{jk}=1,\qquad s_k=\sum_jw_{jk}
\]
such that
\begin{align}
 \sum_k s_k(\beta'_k-\beta_k)&\le J(\beta')-J(\beta)
                    \qquad(\beta'\in\mathbb R^{r+n}),\label{sg74}\\
 \sum_{l\in E}(\log l)(J(\beta)-\Delta_l(\beta))
 &\le {\cal H}_M(w)+\epsilon,\qquad
 {\cal H}_M(w)=\sum_{w_{jk}>0}w_{jk}\log\frac{|M_{jk}|}{w_{jk}} .
 \label{star74}
\end{align}
Here \(\Delta_l\) is the local value of the shifted sum.
We specify precisely the local comparison needed with this value.
Suppress \(l\), write \(O=\mathcal O_l^r,\ P_i=(S_i)_l,\ V_i=v_i\mathcal O_l\), and use contracting translations \(T_h\)
for \(h\ge0\). Put \(\lambda(X,Y)=[X:X\wedge Y]_l\).
The integral objects satisfy \(V_i\le P_i\),
\(P_i\wedge T_hO=T_hP_i\). We require integral objects \(B,D\)
with
\begin{align}
 T_{i\theta}P_i&\le B\quad(0\le i\le n),&
 \lambda(B,D)&\le J(\beta)-\Delta_l(\beta),\label{bd74}\\
 D&=\bigvee_j e_jD_{j,t}\vee\bigvee_{i=1}^n T_{i\theta}V_i,&
 \lambda(D_{j,t},(U_j)_l\vee T_\phi\mathcal O_l)&\longrightarrow0
 \quad(t\to\infty)\label{clip74}
\end{align}
for every fixed \(\phi>0\). In the matrix sum the last \(n\)
terms are already integral. If the first \(r\) terms before
intersection with \(O\) are \(e_jL_j\), modularity gives
\[
 O\wedge\left(\bigoplus_j e_j L_j\vee Y\right)
 =\bigoplus_j e_j(L_j\wedge\mathcal O_l)\vee Y,\qquad
 Y=\bigvee_i T_{i\theta}V_i\le O .
\]
This explains the individual truncations \(D_{j,t}\).
Also \(H_\beta(-i\theta)\ge S_i\), since the identity block
contains \(S_0\) there and columns \(1,\ldots,i\) of \(v\)
are present. Thus the first inclusion of \eqref{bd74} holds
for the integral part of \(\bigvee_a T_{-a}(H_\beta(a))_l\).

\paragraph*{\normalfont\itshape One-sided variations.}
We vary a single shift in the comparison of Section~\ref{status73} to bound
its coefficient.

\begin{lemma}[Bounds from one-sided variations]\label{res:sg74}
For weights satisfying \eqref{sg74}, the column sums satisfy
\[
 s_{r+i}\le b_i,\qquad
 s_j\le d\bigl(y_j(\tau_j-(n\theta+1)/\xi)\bigr)
 \quad(1\le i\le n,\ 1\le j\le r).
\]
\end{lemma}
\begin{proof}
Increase only \(\beta_{r+i}\) by \(\theta\). The change occurs on
\((-i\theta,-(i-1)\theta]\), where the old sum contains \(S_{i-1}\).
For \(X\ge S_{i-1}\), modularity gives
\[
 d(X\vee v_i1)-d(X)=d(v_i1)-d(X\wedge v_i1)\le b_i .
\]
By \eqref{sg74}, \(\theta s_{r+i}\le\theta b_i\).
Next increase only \(\beta_j\) by one. Set \(c=-n\theta\) and
\(g(a)=d(y_j(\tau_j+a/\xi))\). On \(a\le c\) the old sum
already contains \(S_n=1^r\). Elsewhere the increment is at most
\(g(a-1)-g(a)\) by the same dimension identity. Hence
\[
 s_j\le\lim_{R\to\infty}\left(\int_{c-1}^c g(a)\,da-
                 \int_{R-1}^R g(a)\,da\right)
 \le d\left(y_j\left(\tau_j-\frac{n\theta+1}{\xi}\right)\right)
 \longrightarrow u_j .
\]
\end{proof}

More precisely, a positive increment \(h\) in place of
one gives
\[
 s_j\le h^{-1}\int_{c-h}^{c}g(a)\,da
 \le d\big(y_j(\tau_j-(n\theta+h)/\xi)\big).
\]
Let \(h\downarrow0\) for the same weights in \eqref{sg74}.
By left continuity the last bound holds also with \(h=0\).
With the notation of Lemma~\ref{res:sg74}, put \(m=(u_1,\ldots,u_r,b_1,\ldots,b_n)\). Since both
\(s\) and \(m\) have sum \(r\), and \(s_{r+i}\le b_i\),
\begin{equation}\label{margins74}
 \sum_k |s_k-m_k|=2\sum_k(s_k-m_k)_+
 \le2\sum_{j=1}^r
 \big[d(y_j(\tau_j-n\theta/\xi))-u_j\big].
\end{equation}
In particular the margins converge for any
\(\theta=o(\xi)\) with \(\xi\to\infty\).

\paragraph*{\normalfont\itshape Separating the local indices.}
We distinguish the local contributions to the variation in
Section~\ref{shift74} before fixing the weights.

Fix \(l,\theta\) and put
\[
 N=P_0\vee Y\vee T_{(n+1)\theta}O,\qquad
 A_i=N\vee\bigvee_{k=0}^i T_{k\theta}P_k .
\]
For \(1\le i\le n\) the terms with \(k<i\) lie in \(P_{i-1}\)
and those of \(Y\) with \(k>i\) lie in \(T_{(i+1)\theta}O\).
Thus
\begin{align*}
 A_{i-1}&\le P_{i-1}\vee T_{i\theta}V_i\vee T_{(i+1)\theta}O,\\
 A_{i-1}\wedge T_{i\theta}O
 &\le (P_{i-1}\wedge T_{i\theta}O)\vee T_{i\theta}V_i
                   \vee T_{(i+1)\theta}O\\
 &=T_{i\theta}(P_{i-1}\vee V_i\vee T_\theta O).
\end{align*}
The second line uses modularity with both final summands
inside \(T_{i\theta}O\). Translation invariance and the
isomorphism of the two quotient intervals give
\[
 \lambda(P_i,P_{i-1}\vee V_i\vee T_\theta O)
 \le\lambda(T_{i\theta}P_i,A_{i-1})=[A_i:A_{i-1}]_l .
\]
Write \(L_l(\theta)\) for the sum on the left over \(i\).
Since \(A_0=N\) and \(A_n\le B\vee N\),
\begin{align*}
 L_l(\theta)&\le[A_n:N]_l\le\lambda(B,N)
 \le\lambda(B,D)+\lambda(D,N)\\
 &\le J(\beta)-\Delta_l(\beta)
 +\sum_j\lambda(D_{j,t},(U_j)_l\vee T_{(n+1)\theta}\mathcal O_l).
\end{align*}
Indeed one may enlarge \(N\) by \(D\) and then by \(B\) for
the triangle inequality. Adjoining the coordinate terms of
\(D\) successively contributes at most their indicated indices
because \(N\) contains \(Y\) and the indicated denominators.

\paragraph*{\normalfont\itshape A single choice of weights.}
Fix \(E,\theta\), take \(t\to\infty,\ \epsilon\to0\), and pass to a
convergent subsequence in the product of simplices of probability vectors,
one for each first index. The limiting column sums are bounded above by
\(u_j,b_i\). Their sum is \(r\), and \(\sum_j u_j+\sum_i
b_i=d(S_0)+d(S_n)-d(S_0)=r\). Each bound is therefore an equality. By
\eqref{clip74} (Section~\ref{sub74part1}) and continuity of \(x\log x\) at
zero with the stated convention,
\[
 \sum_{l\in E}(\log l)L_l(\theta)\le {\cal H}_M(w_\infty).
\]
The compact set of weights with these exact margins is now
nonempty. Choose a maximizer of \({\cal H}_M\) on it once for
all \(E,\theta\). By continuity of local length under decreasing
truncation,
\[
 L_l(\theta)\uparrow\sum_i[P_i:P_{i-1}\vee V_i]_l
 \qquad(\theta\to\infty).
\]
First take this limit for finite \(E\), then take the supremum
over \(E\). This proves \eqref{coldeg11} under
\eqref{sg74}--\eqref{clip74}, including finiteness of the sum.

\subsection{Local reconstruction from the two-column law}\label{local75}
We recover the local estimate of Section~\ref{shift74} from the two-column
law, first on integral steps and then by passage to the limit.

We give the local argument. Write \(O_m=\mathcal O_l^m\), \(O_1=o\).
For a lattice \(L\) put
\[
 v(L)=\lambda(L,O_m)-\lambda(O_m,L).
\]
For comparable lattices \(L\ge K\), \(v(L)-v(K)=[L:K]_l\)
by additivity through \(L\wedge K\wedge O_m\).
We use the following properties of the local realization.
Translations are order automorphisms preserving lengths,
commute with integral matrices, and satisfy \(T_hA\le A\)
for every subgroup \(A\) and \(h\ge0\), as proved in
Section \ref{sep178}. For pure \(P\le O_m\)
of rank \(\rho(P)\),
\[
 P\wedge T_hO_m=T_hP,\qquad [P:T_hP]_l=h\rho(P)\quad(h\ge0).
\]
We use completeness for monotone sequences of lattices of
bounded volume in the direction of the limit, with continuity
of volume, and separation by truncations
\(\bigwedge_{k\ge1}(X\vee T_kO_m)=X\).
For decreasing integral objects we use existence of their
meet and continuity after adjoining \(T_hO_m\).
These are local model requirements.

\paragraph*{\normalfont\itshape Volume of the lattice attached to a flag.}
We express the volume in Section~\ref{shift74} by summing the lengths of
the filtration steps.

Let \(A(a)\le O_m\) be decreasing and pure, \(f(a)=\rho(A(a))\),
and \(f(a)-m{\bf1}_{a<0}\in L^1(\mathbb R)\).
We claim
\begin{equation}\label{vol75}
 C=\bigvee_{a\in\mathbb R}T_{-a}A(a),\qquad
 v(C)=\int_{\mathbb R}(f(a)-m{\bf1}_{a<0})\,da .
\end{equation}
Fix \(c\le0\) and a partition \(c=a_0<\cdots<a_q\).
Start with \(C_0=T_{-c}O_m\) and adjoin \(T_{-a_i}A(a_i)\)
successively to obtain \(C_i\). Since
\[
 T_{-a_{i-1}}A(a_i)\le C_{i-1}\le T_{-a_{i-1}}O_m,
\]
purity after translating by \(a_i\) yields
\(C_{i-1}\wedge T_{-a_i}A(a_i)=T_{-a_{i-1}}A(a_i)\).
Consequently
\[
 v(C_q)=mc+\sum_{i=1}^q(a_i-a_{i-1})f(a_i).
\]
Take nested dyadic partitions from \(c\) to \(c+2^k\)
with mesh \(2^{-k}\). The sums differ from the integrals on
these intervals by at most \(m2^{-k}\) by telescoping.
The increasing limit \(C(c)\) has volume
\(mc+\int_c^\infty f\). It contains every \(T_{-a}A(a)\).
For \(a\le c\) this follows from the initial lattice. For
\(a>c\), take partition points \(b\uparrow a\) from below.
The missing length is bounded by
\[
 \lambda(T_{-a}A(a),C(c))\le
 [T_{-a}A(a):T_{-b}A(a)]_l=(a-b)f(a).
\]
Thus \(C(c)\) is the least upper bound with \(T_{-c}O_m\)
included. Now \(C(-k)\) decreases and its volume tends to
the integral in \eqref{vol75}. Its meet contains all the
terms, and is contained in \(X\vee T_kO_m\) for every
upper bound \(X\) and every \(k\). Separation proves the claim.

\subsubsection{The integral steps of a local generator}\label{sub75part2}
We compute the integral steps used to approximate the variation in
Section~\ref{shift74}.

Let \(L(x)\) be the local lattice of a generator,
\(L(0)=o\), and write \(L_s=L(sx)\) for \(s\ge0\).
Here \(sx\) denotes dilation of the generator. Put
\(\sigma=\|x\|\), let \(Z\) be standard real Gaussian, and write
\(G_d(b)=\mathbb E(dZ-b)_+\). The special case of the
two-column law needed here is
\begin{equation}\label{ray75}
 \lambda(L_s,T_{-b}L_u)=G_{|s-u|\sigma}(b)
 \quad(s,u\ge0,\ b\in\mathbb R).
\end{equation}
In particular \(v(L_s)=0\). We give a direct length proof of the inclusion
obtained from the segment formula.
For \(0<u\le s\) put \(A=T_{sa}L_s,\ B=T_{ua}L_u\).
By translation invariance and \eqref{ray75},
\[
 \lambda(A,o)=sG_\sigma(a)
 =(s-u)G_\sigma(a)+uG_\sigma(a)
 =\lambda(A,B)+\lambda(B,o).
\]
In the proof of this triangle inequality,
\[
 \lambda(A,o)\le\lambda(A+B,o)
  =\lambda(A,B+o)+\lambda(B,o)
  \le\lambda(A,B)+\lambda(B,o).
\]
Thus \(A\cap(B+o)=A\cap B\) by successive
additivity and strictness. In particular
\(A\cap o\le B\), or
\[
 D_s(a):=o\wedge T_{sa}L_s\le T_{ua}L_u,\qquad
 D_s(a)\le D_u(a).
\]
Set \(P_x(a)=\bigwedge_{s>0}D_s(a)\). The positive integers
are cofinal. For \(\phi>0\), continuity in the truncated interval
\([T_\phi o,o]\) gives
\begin{equation}\label{trunc75}
 \lambda(D_s(a),P_x(a)\vee T_\phi o)
 =[D_s(a)\vee T_\phi o:P_x(a)\vee T_\phi o]_l\longrightarrow0 .
\end{equation}
The numerator length above \(T_\phi o\) can be calculated exactly.
For \(W=T_{sa}L_s\), subtract the length from \(W\) down to
\(W\wedge o\) from the length down to \(W\wedge T_\phi o\).
Thus
\begin{align*}
 \lambda(D_s(a),T_\phi o)
 &=G_{s\sigma}(sa-\phi)-G_{s\sigma}(sa)\\
 &=\mathbb E\big[(s(\sigma Z-a)+\phi)_+-(s(\sigma Z-a))_+\big]
 \longrightarrow\phi\,\mathbb P(\sigma Z\ge a).
\end{align*}
The difference is in \([0,\phi]\) and equals \(\phi\) on
the equality event. In particular
\(\lambda(P_x(a),T_\phi o)=\phi\,\mathbb P(\sigma Z\ge a)\).
In fact subtracting the limiting length gives the exact error
for \(s>0\). With \(X=\sigma Z\) it is
\begin{align}
 \lambda(D_s(a),P_x(a)\vee T_\phi o)
 &=\mathbb E\big[{\bf1}_{X<a}(\phi-s(a-X))_+\big]\nonumber\\
 &=\int_0^\phi\mathbb P(a-v/s\le X<a)\,dv .
 \label{error75}
\end{align}
Indeed \(P_x(a)\le D_s(a)\), so one subtracts the two
lengths above \(T_\phi o\). The last integral counts, for
each \(X<a\), the length of \([s(a-X),\phi]\) when nonempty.
For \(\sigma>0\) the density bound gives
\(\phi^2/(2s\sigma\sqrt{2\pi})\) as an upper bound.
For \(\sigma=0\) the error is zero if \(a\le0\) or
\(sa\ge\phi\).

To see purity directly, put \(P=P_x(a)\), \(Q=P\wedge T_h o\)
for \(h\ge0\). Then \(T_hP\le Q\), and for every \(k>0\)
\[
 \lambda(Q,T_{h+k}o)
 =\lambda(P,T_{h+k}o)-\lambda(P,T_ho)
 =k\mathbb P(\sigma Z\ge a)=\lambda(T_hP,T_{h+k}o).
\]
The comparable truncations coincide, hence \(Q=T_hP\).
This proves purity and the stated rank. The steps decrease
in \(a\), and \(P_{ux}(ua)=P_x(a)\) for \(u>0\) by
replacing \(s\) by \(su\) in the meet.

Apply \eqref{vol75} to \(P_x\). The volume integral is
\(\mathbb E(\sigma Z)_+-\mathbb E(-\sigma Z)_+=0\).
Every \(T_{-a}P_x(a)\le L(x)\) by taking \(s=1\).
The join and \(L(x)\) therefore coincide by equality of volumes.
We have proved
\begin{equation}\label{recover75}
 L(x)=\bigvee_a T_{-a}P_x(a).
\end{equation}

\paragraph*{\normalfont\itshape The matrix comparison.}
We compare the two lattice presentations of the same flag in
Section~\ref{shift74}.

Suppose the rational steps have integral realizations
\((y_x(a))_l=P_x(a)\), with rank equal to dimension also on
the sums \(H_\beta(a)\). Suppose further that integral images
are contained in the integral realizations of rational images
and that the local value is
\[
 \Delta_l(\beta)=v(W),\qquad
 W=\bigvee_k M_k T_{-\beta_k}L(x_k),\qquad z_k=y_{x_k}.
\]
Use \eqref{vol75} for \(A(a)=(H_\beta(a))_l\). Its lattice
\(C\) has volume \(J(\beta)\). For each \(b\),
\[
 T_{-b-\beta_k} M_k P_{x_k}(b)
 \le T_{-(b+\beta_k)} A(b+\beta_k)\le C .
\]
Taking the join gives \(W\le C\) by \eqref{recover75}.
Equivalently, the inverse image of \(T_{\beta_k}C\) under
\(M_k\), intersected with \(L(x_k)\), contains every term
of \eqref{recover75}, hence all of \(L(x_k)\).
For \(B=C\wedge O_r,\ D=W\wedge O_r\),
\[
 [B:D]_l=[B\vee W:W]_l\le[C:W]_l=J(\beta)-\Delta_l(\beta).
\]
This proves \eqref{bd74} since the indicated \(T_{i\theta}P_i\)
are integral. The clipping identity of Section \ref{shift74}
and \eqref{trunc75} with \(s=e^t,\ a=\tau_j\) prove
\eqref{clip74}. The compatibility of the rational and local
realizations and the two-column law remain hypotheses here.

\paragraph*{\normalfont\itshape Taking the two limits together.}
In this Gaussian model one can also take a single sequence
of scales in Section \ref{shift74}.

Fix a finite prime set
\(E\) and take
\[
 \xi=s\to\infty,\qquad \theta=s^{1/3},\qquad \phi=(n+1)\theta.
\]
 For \(\sigma_j=\|x_j\|>0\) the
\(j\)-th summand on the right of \eqref{margins74},
including the factor two, is at most
\(2n s^{-2/3}/(\sigma_j\sqrt{2\pi})\).
The corresponding local error in \eqref{error75} is at most
\((n+1)^2s^{-1/3}/(2\sigma_j\sqrt{2\pi})\).
When \(\sigma_j=0\) both errors vanish eventually, since
\(\tau_j\) is fixed and an atom at \(\tau_j=0\) is
included in the step.

Thus summing the local errors with
weights \(\log l\) over \(E\) gives \(o(1)\).
Along a convergent subsequence of covector weights with
\(\epsilon\to0\), the margins converge to \(m\) while
\(L_l(\theta)\) increases to the full index for every
\(l\in E\). This gives the finite-set bound directly.
Maximizing over the fixed margins before enlarging \(E\)
again gives \eqref{coldeg11}.

\subsection{Simultaneous additivity at the finite sets of primes}\label{add76}
In this subsection we choose additive local functions simultaneously for the
primes in Section~\ref{local75}. A common auxiliary sum permits
cancellation.

The preliminary local functions need only be
subadditive on direct sums. We prove the passage to additive functions by finite separation.
It is important to retain all primes in the same inequality.

Fix a nonempty finite set \(E\) of primes, put \(p_l=\log l\)
and \(p=\sum_{l\in E}p_l\). A test \(a\) consists of an integer
matrix, a generator for each column and a vector of shifts.
Require the matrix to contain the coordinate columns. Fix the
allowed generators for now.

Take tests up to covector and column
reindexing, transporting the generator and shift with the
column. They form a commutative monoid under block sum, denoted
by \(+\), with empty test \(0\). Write \(J(a)\) for the rational
value, additive by \eqref{J74}. For a diagonal test \(d\) with
identity matrix assume \(J(d)=r(d)\), the sum of its shifts.
This holds for centered generating flags by integrating each
coordinate separately.

Suppose the preliminary real functions \(q_l\) satisfy
\begin{equation}\label{pre76}
 q_l(a+b)\le q_l(a)+q_l(b),\qquad q_l(a)\le J(a).
\end{equation}
Write \(a\preceq_l b+c\) for the assertion
\(q_l(a+t)\le q_l(b+t)+c\) for every test \(t\), with \(c\)
a real number. Assume that selecting the identity columns
gives \(d_a\preceq_l a+0\) for every \(l\). Finally suppose
\eqref{sg74}, \eqref{star74} hold for all tests with \(q_l\)
in place of \(\Delta_l\). We shall obtain additive \(\Delta_l\)
satisfying the same bounds, with
\[
 \Delta_l(d)=r(d),\qquad
 a\preceq_l b+c\ \Longrightarrow\ \Delta_l(a)\le\Delta_l(b)+c .
\]

\paragraph*{\normalfont\itshape The joint bound as a maximum.}
Let \(M(a)\) denote the matrix associated to \(a\). With the notation
of Section~\ref{shift74}, let \(K(a)\) consist of the matrices \(w\) with
\[
 w\ge0,\quad \operatorname{supp}w\subseteq\operatorname{supp}M(a),
 \quad\sum_k w_{jk}=1,\quad
 s_k=\sum_j w_{jk},
\]
where \(s\) satisfies \eqref{sg74}.

It is nonempty by hypothesis and compact by the closed
inequalities for each shift. Define
\[
 h(a)=\max_{w\in K(a)}{\cal H}_{M(a)}(w),\qquad
 R(a)=pJ(a)-h(a).
\]
For a block sum all off-block weights vanish. Varying shifts
in just one block gives its subgradient inequality, and
adding the two inequalities gives the converse. Thus
\(K(a+b)=K(a)\times K(b)\), so \(h,R\) are additive.
Moreover \(h(d)=0\) since the identity forces unit weights.
Taking the maximum and letting the error decrease to zero gives
\begin{equation}\label{joint76}
 R(a)\le\sum_{l\in E}p_l q_l(a).
\end{equation}
Conversely a maximizer attains the original bound with
zero error. For diagonal \(d\), since each \(q_l(d)\le r(d)\)
and \(R(d)=p r(d)\), positivity gives \(q_l(d)=r(d)\) for
every \(l\).

\paragraph*{\normalfont\itshape Removing the effect of adjoining diagonal tests.}
We normalize by diagonal summands so that the local functions of
Section~\ref{local75} do not depend on the presentation.

Put
\[
 Q_l(a)=\inf_{d\ {\rm diagonal}}\{q_l(a+d)-r(d)\}.
\]
The empty diagonal gives \(Q_l(a)\le q_l(a)\).
The comparison with \(d_a+d\) gives \(Q_l(a)\ge r(d_a)\).
Adding two trial diagonals proves subadditivity, and
\(a\preceq_l b+c\ \Longrightarrow\ Q_l(a+t)\le Q_l(b+t)+c\)
by using the same diagonal on both sides. For diagonal \(d_0\),
\(Q_l(a+d_0)\ge Q_l(a)+r(d_0)\) by restricting the infimum
to diagonals containing \(d_0\). The reverse follows by
subadditivity. In particular
\begin{equation}\label{lower76}
 Q_l(a+b)\ge Q_l(a)+r(d_b).
\end{equation}
For arbitrary trial diagonals \(d_l\) put \(D=\sum_l d_l\).
Then
\[
 R(a)\le\sum_l p_l(q_l(a+D)-r(D))
 \le\sum_l p_l(q_l(a+d_l)-r(d_l)).
\]
The first inequality is \eqref{joint76} at \(a+D\), the second
uses subadditivity with the other diagonals. Taking independent
infima proves \eqref{joint76} for \(Q_l\).

\paragraph*{\normalfont\itshape Finite separation and cancellation.}
We separate finitely many comparisons of Section~\ref{local75} and cancel
their common auxiliary summand.

Use unknowns \(z_l(a)=p_l\Delta_l(a)\). Impose additivity,
\(z_l(0)=0\), and
\begin{equation}\label{sep76}
 z_l(a)-z_l(b)\le p_l c\quad(a\preceq_l b+c),\qquad
 -\sum_l z_l(x)\le-R(x).
\end{equation}
All coefficients on the unknowns are integers. If a finite
subsystem were infeasible, Fourier--Motzkin
elimination~\cite[\S~12.2]{Schrijver} would give a nonnegative
integer combination of inequalities with left side zero and
right side strictly negative, counting each equality in both
directions. Indeed to eliminate one variable pair each positive
coefficient with each negative one, multiplying by the absolute
opposite coefficients before adding.

Retain the zero coefficients.
The resulting inequalities say exactly that every lower bound
is at most every upper bound. A missing side is unrestricted.
Iterating gives the asserted certificate even for real right sides.

Let \(X\) be the sum with multiplicities of the tests in the
joint inequalities of the certificate. For each \(l\) let
\(A_l,B_l,c_l\) be the sums of the left tests, right tests and
constants in its comparison inequalities. The comparisons
compose by using the remaining summands as auxiliary tests.
Hence for every \(t\)
\[
 q_l(A_l+t)\le q_l(B_l+t)+c_l,\qquad
 \sum_l p_l c_l<R(X).
\]
Cancellation of the formal coefficients gives, for some \(U_l\),
\[
 A_l+U_l=B_l+X+U_l .
\]
Indeed each additivity equality contributes the difference
of two formal lists with identical monoid sum. The equality
of the resulting lists of positive and negative symbols gives
the displayed identity with the common sum of these auxiliary
lists on both sides. The empty test contributes zero.
Put \(V_l=B_l+U_l\). The comparison just obtained,
applied with auxiliary test \(U_l+t\), reads
\[
 q_l(V_l+X+t)\le q_l(V_l+t)+c_l .
\]
Use the \emph{same} test \(V=\sum_{l\in E}V_l\)
at all primes. Taking \(t=\sum_{l'\ne l}V_{l'}+kX\)
and summing over \(0\le k<n\) gives
\[
 q_l(V+nX)\le q_l(V)+nc_l .
\]
Consequently \eqref{joint76} and additivity of \(R\) give
\[
 n\Big(R(X)-\sum_l p_l c_l\Big)
 \le\sum_l p_l q_l(V)-R(V)
 \qquad(n\ge1).
\]
The left side tends to infinity and the right side is
fixed. This proves feasibility without assuming
\(q_l(2a)=2q_l(a)\).

For the more general joint constraints one can
instead use the normalized functions \(Q_l\) above.
The same iteration holds for them. In this version only
the bound at \(nX\) is needed, since \eqref{lower76} gives
\[
 nR(X)\le\sum_l p_l Q_l(nX)
 \le\sum_l p_l\big(Q_l(V)+nc_l-r(d_V)\big).
\]
For constraints indexed by an additive submonoid of
pairs \((a,r)\), replace \(R(X)\) here by the sum of
the prescribed lower bounds in the certificate. The
pair consisting of \(nX\) and \(n\) times that sum
belongs to the submonoid. The proof of the normalized
bound uses only addition of the diagonal pairs, so
the same contradiction follows.

For compactness, the upper comparison \(a\preceq_l 0+q_l(a)\)
follows from subadditivity. The diagonal constraints and the
comparison with \(d_a\) force
\(p_l r(d_a)\le z_l(a)\le p_l q_l(a)\).
For each finite subsystem these bounds on its variables can
be enforced by adding finitely many of the original constraints.

The product of these intervals is compact by Tychonoff's
theorem~\cite[Theorem~4.42]{Folland}. The closed constraints
have the finite intersection property.
A common point divided coordinatewise by \(p_l\) gives the
claimed \(\Delta_l\), with \(\Delta_l\le q_l\le J\).

\paragraph*{\normalfont\itshape Compatibility and exhaustion.}
We pass from the finite systems of Section~\ref{add76} to all the
prescribed primes.

For clarity, the comparisons transferred by this argument include the following operations whenever the
corresponding preliminary laws hold.
\begin{itemize}
\item If \(M'=PMQ\) with \(P\) integrally invertible,
\(Q\) an integer matrix, and \(Q_{ik}\ne0\) requiring
equal generators and
\(\beta'_k\le\beta_i\), the comparison persists on adjoining
\(t\) by replacing \(P,Q\) by \(P\oplus I,Q\oplus I\).
This includes the selection of identity columns.
\item The inequality from a block diagonal matrix to the
upper block triangular matrix with the same diagonal persists
by adjoining \(t\) to the second diagonal block and extending
the off-diagonal block by zero columns. Multiplying a single
column by \(l\) and increasing its shift by one acts on that
column alone in the larger matrix, provided both tests are
admissible.
\item Invariance under renaming, adjoining independent data
to the generators, and the increment \(m c\) for raising all
shifts in a block of \(m\) covectors by \(c\), transfer by the two
opposite comparisons when the preliminary laws hold with
an arbitrary untouched block.
\end{itemize}
For the exhaustion direct the finite sets of names,
positive levels and primes by inclusion, assuming each fixed
test and each fixed comparison eventually admissible.

Use one
ultrafilter containing all tails. For each fixed \(a,l\) the
additive values eventually belong to \([r(d_a),J(a)]\),
independent of the finite sets. Take their limits. All fixed
equalities and comparisons persist. For a fixed finite prime
subset the omitted terms \(p_l(J(a)-\Delta_l(a))\) are
nonnegative, so its sum is at most \(h(a)\) already before
passing to the limit.

The same bound holds afterwards.
For the empty subset only existence of a weight in \(K(a)\)
is needed. This completes the additivity argument conditional
on the preliminary functions and their simultaneous estimate
of Section~\ref{finish172}.

\subsection{The finite tensors and the limiting weights}\label{type77}
We associate finite tensors to the tests of Section~\ref{add76} and express
the limiting weights by counting words of fixed multiplicity.

This subsection gives the reduction of the preliminary
joint bound to a tensor inequality and a geometric estimate.
We specify the normalizations since the factor equal to the
number of covectors affects both the subgradient and the entropy.

\paragraph*{\normalfont\itshape The test tensor.}
We encode a matrix and the flags of Section~\ref{add76} in a tensor with
two distinguished factors.

Fix a finite set \(I\) of binary coordinates, a finite set
\(E_0\subset(0,\infty)\) of levels, and \(j\ge |I|\). Put
\(N=2^j,\ \alpha_j=\sqrt{2/N},\ A=\{0,1\}^I\), and
\[
 \Omega_j=\{\omega:[N]\to A:\ \#\omega^{-1}(a)=N/|A|
                         \text{ for all }a\in A\},\qquad
 b_j=\log\frac{N!}{((N/|A|)!)^{|A|}} .
\]
Here \([N]=\{1,\ldots,N\}\). For a partition \(Y\) write
\(Y\omega\) for the word of its classes. If the class sizes
are \(d_1,\ldots,d_s\), then
\[
 B_j(Y)=\log|\{Y\omega:\omega\in\Omega_j\}|
 =\log N!-\sum_{\nu=1}^s\log (Nd_\nu/|A|)! .
\]
Indeed every word with these counts can be refined by splitting
its positions for class \(\nu\) equally among the \(d_\nu\)
letters. For a partition flag \(x_i\) supported on \(I\)
with steps at \(E_0\), set
\[
 c_i=\frac{\alpha_j}{2}\int_0^\infty B_j(x_i(t))\,dt.
\]
For \(0=e_0<e_1<\cdots<e_s\) listing zero and the levels,
the integral is \(\sum_{\nu=1}^s(e_\nu-e_{\nu-1})
B_j(x_i(e_\nu))\), with trivial partition above the last level.

Let \(M\) have \(m>0\) covectors and \(k\) columns. Denote the
tensor legs by \(u,v\) and \(e\in E_0\), placed respectively at
\[
 y_u=(0,0),\qquad y_v=(0,L),\qquad y_e=(\alpha_j e,0).
\]
Write \(\delta_z\) for the coordinate vector indexed by \(z\).
After identifying singleton factors with the ground field, the
tensor is
\[
 T=\sum_{r=1}^m\sum_{i=1}^k\sum_{\omega\in\Omega_j}
 M_{ri}\,\delta_{(i,\omega)}\otimes\delta_{(r,\omega)}
          \otimes\bigotimes_{e\in E_0}\delta_{(i,x_i(e)\omega)} .
\]
The first two legs determine the summand.
Thus the entries are integers, and \(T\ne0\) by the identity
columns. In \(T^{\otimes n}\) restrict to prescribed counts
of the first index at each leg, setting the other entries to
zero. Call the result \(X\). For \(X\ne0\) all column legs
have the same counts \(a_i\), and the factor at \(v\) has counts
\(b_r\), with \(\sum_i a_i=\sum_r b_r=n\).
Put \(p_i=a_i/n,\ q_r=b_r/n\).

\paragraph*{\normalfont\itshape Values used on a type.}
We evaluate the tensor of Section~\ref{type77} after fixing the
multiplicities of the indices.

Write \(F(X;y)\) for the real tensor functional of the flat. To specify its local counterpart put
\[
 G=\frac12\int_0^{2\pi}\max_d
       \langle y_d,(\cos t,\sin t)\rangle\,dt .
\]
In particular \(G\ge L\) by using just \(u,v\).
With positions understood, the three operations are
\begin{align*}
 A_l(X)&=\inf_{X=\sum_\nu X_\nu}
 G\log\sum_\nu\exp((F(X_\nu)-h_\nu)/G),\\
 B_l(X)&=\inf_{b\ge1} b^{-1} A_l(X^{\otimes b}),\\
 F_l(X)&=\inf_Z\{B_l(X\otimes Z)-F(Z)\}.
\end{align*}
The first infimum uses finite decompositions into nonzero
rational tensors and integers \(h_\nu\) such that all entries
of \(X_\nu\) have \(l\)-adic norm at most \(l^{-h_\nu}\).
The last infimum uses finite tensor products of indicators
that the letters on a chosen subset of legs agree, allowing
arbitrary positive alphabet sizes and the empty product.

Here products group the factors at each leg. For integral
\(X\ne0\) the single summand with \(h=0\), \(b=1\) and the
trivial auxiliary tensor give \(F_l(X)\le F(X)\) with the
unit normalization. Finiteness from below requires a separate
argument.

For \(\Phi=F,F_l\) write
\[
 C_\Phi(X)=\frac{\Phi(X)-\sum_i a_i c_i}{n}
                    -L(\log m+b_j),\qquad
 V_\Phi(\beta)=m\sup_{n,X\ne0}\{C_\Phi(X)+p\cdot\beta\},
\]
where \(n\ge1\) and the supremum is over the preceding types.
We use the type formula for the weighted tensor value.
It follows if each type gives a lower bound and the upper
bound at power \(n\) differs from its largest type by at most
\(mG(|E_0|+2)(m+k)\log(n+1)/n\).

Indeed the latter tends to zero for fixed \(j,L\). The count
of types is at most \((n+1)^{(|E_0|+2)(m+k)}\) by listing
the counts on each leg. The validity of the weighted tensor
bounds is a hypothesis at this stage.

\subsubsection{Two estimates needed for the types}\label{sub77part3}
We state separately the support and value inequalities used in the limit of
Section~\ref{type77}.

Let \(H(q)=-\sum_r q_r\log q_r\). The first estimate
needed below is, uniformly in \(n,j,L\ge2\) with \(j\ge|I|\),
\begin{equation}\label{geom77}
 F(X)\le nL(b_j+H(q))+\sum_i a_i c_i+K n .
\end{equation}
The second concerns a type satisfying
\begin{equation}\label{large77}
 F(X)\ge nL(b_j+\log m)+\sum_i a_i c_i-D,\qquad D\ge0 .
\end{equation}
Let \(A_v(X)\) be the set of words at \(v\) in its support, including
their \(\Omega_j\) indices. For a finite nonempty set \(B\)
duplicate each leg on \(B\), requiring all its copies to carry
the same letter and retaining the original coefficient once.
Denote this tensor by \(X^{[B]}\). For positions \(z_b\)
write \(G(z)\) for the same half-integral as above.
The geometric hypothesis is that every flat \(F'\) with
\(F'(X;y)\ge F(X;y)-1\) satisfies
\begin{equation}\label{copy77}
 F'(X^{[B]};(y_d+z_b)_{d,b})\ge F'(X;y)
 +\bigl(\log|A_v(X)|-\eta\bigr)G(z),\qquad
 \eta=K(D+n)/L .
\end{equation}
The arithmetic implication used here is
\begin{equation}\label{arith77}
 \eqref{copy77},\quad
 \max_a\sum_{x:x_v=a}|X(x)|\le e^h
 \quad\Longrightarrow\quad
 \sum_{l\in E}(\log l)(F(X)-F_l(X))\le h+\eta .
\end{equation}
We next compute \(h\) and pass to the limit. The geometric estimates
are in Section~\ref{geom78}, the simultaneous comparison in
Section~\ref{cong83} and their application in Section~\ref{finish172}.

\subsubsection{Counting the fibre over a fixed word}\label{sub77part4}
We count the possible first factors when the second factor in
Section~\ref{type77} is fixed.

Fix a word at \(v\). Its \(n\) balanced words are fixed. A column
word determines every other letter, and its contribution in
absolute value is the product of the corresponding
\(|M_{ri}|\). Group column words by their joint counts
\(N_{ri}\) with the fixed word at \(v\).

The admissible tables
are supported on \(M_{ri}\ne0\), with margins \(b_r,a_i\).
Their number is at most \((n+1)^{mk}\), and at least one
exists by nonvanishing. The contribution of a table is at most
\[
 \prod_{r:b_r>0}\frac{b_r!}{\prod_i N_{ri}!}
                 \prod_{i:N_{ri}>0}|M_{ri}|^{N_{ri}} .
\]
For each \(b_r>0\) we use the upper bound of Cover and
Thomas~\cite[Theorem~11.1.3]{CT} with frequencies \(N_{ri}/b_r\).
Indeed, in the multinomial expansion of
\((\sum_i N_{ri}/b_r)^{b_r}=1\) the term with these exponents
is at most one. Taking logarithms and putting
\(\pi_{ri}=N_{ri}/n\) gives the bound
\(n({\cal H}_M(\pi)-H(q))\) for the logarithm of this
contribution. Take a maximizing table for this last bound.
It depends only on the margins and the matrix, hence works
for every word at \(v\) and every prime. We can use
\[
 h=n({\cal H}_M(\pi)-H(q))+mk\log(n+1)
\]
in \eqref{arith77}.

There is a sharper bound if the table is allowed real
entries. Let \(\Pi\) be the compact set of nonnegative
tables with margins \(q,p\) vanishing wherever \(M\) vanishes.
The preceding normalized tables belong to \(\Pi\).

\begin{lemma}[Fibre sum with prescribed margins]\label{res:realrow77}
If \(\pi^*\) maximizes \({\cal H}_M\) on \(\Pi\), one may take
\begin{equation}\label{realrow77}
 h=n\big({\cal H}_M(\pi^*)-H(q)\big).
\end{equation}
\end{lemma}
\begin{proof}
Fix a word at \(v\) and let \(A\) be its absolute fibre
sum. The case \(A=0\) is immediate. Concatenate \(a\)
copies of the word at \(v\) and choose a compatible column
word independently in each copy. The resulting words are
distinct for distinct ordered choices, have margins
\(ab_r,aa_i\), and their weights multiply.

Their total
weight is \(A^a\). Applying the preceding count at length
\(an\) bounds even the sum over all words with these
margins. Every table divided by \(an\) belongs to \(\Pi\).
Hence
\[
 \log A\le n\big({\cal H}_M(\pi^*)-H(q)\big)
                   +mk\,\frac{\log(an+1)}a .
\]
Let \(a\to\infty\). This argument concerns only the
integer entries of the tensor. It uses no tensor power
identity for the local functions.
\end{proof}

\paragraph*{\normalfont\itshape The limit.}
Use the product ultrafilter of Section~\ref{finish172},
first in \(j\) for fixed \(L\), then in \(L\). Assume the rational
comparison \(V_F(\beta')\to J(\beta')\) at every fixed shift. For fixed
\(\beta\) choose a type within \(1/L\) of the supremum before multiplication
by \(m\). We may take \(n\ge2\) as required in \eqref{geom77}.
With \eqref{realrow77} of Lemma~\ref{res:realrow77}
(Section~\ref{sub77part4}) this is the only lower bound on
the power. For the integer tables also require
\(mk\log(n+1)/n\le1/L\). To meet either requirement take
a type \(X_0\) at some power \(n_0\)
within \(1/L\) of the supremum, and then use the type
\(X\) with all its counts multiplied by \(a\) at power
\(n=an_0\). Restrict each leg separately to words whose
successive blocks of length \(n_0\) have the prescribed
original counts.

This gives exactly \(X_0^{\otimes a}\).
Hence \(F(X)\ge aF(X_0)\), with the same proportions and
centering per factor. Taking \(a\) large gives the logarithmic
error bound without requiring the supremum to be attained.
Then
\[
 C_F(X)\ge V_F(\beta)/m-\|\beta\|_\infty-1/L\ge-C
\]
eventually for a fixed \(C\ge0\). Use \(D=nC\) in
\eqref{large77}. By \eqref{geom77},
\[
 0\le\log m-H(q)\le(K+C)/L.
\]
The first inequality and equality criterion follow by applying
strict convexity of \(t\log t\) to the \(m\) numbers \(m q_r\).
Thus \(q_r\to1/m\) by compactness. Use \(\pi=\pi^*\)
from \eqref{realrow77} and put \(w=m\lim\pi\), taking the limit
in the compact probability simplex. The nearly maximizing type
\(X\) and the maximizing table are chosen before any prime or
alternative shift. In particular
\[
 \sum_i w_{ri}=m\lim q_r=1,\qquad
 s_i=\sum_r w_{ri}=m\lim p_i,\qquad
 \operatorname{supp}w\subseteq\operatorname{supp}M .
\]
Using the same type at \(\beta'\) yields
\[
 V_F(\beta')\ge V_F(\beta)+m p\cdot(\beta'-\beta)-m/L .
\]
Passing to the limit proves \eqref{sg74} simultaneously for
all shifts since the ultrafilter and the tables were fixed
before choosing \(\beta'\).

For each \(l\), using that type in the local supremum gives
\[
 0\le V_F(\beta)-V_{F_l}(\beta)
 \le m\big((F(X)-F_l(X))/n+1/L\big).
\]
Consequently \eqref{arith77} implies
\begin{align*}
 \sum_{l\in E}(\log l)(V_F-V_{F_l})
 &\le m({\cal H}_M(\pi)-H(q))\\
 &\quad+\frac mL\left(K(C+1)+\sum_{l\in E}\log l\right).
\end{align*}
For \(E=\{l\}\) the right side is bounded by continuity on
the simplex. Thus each local value has a finite ultralimit
\(q_l(a)\) for the test \(a\). For general finite \(E\) take
the limit using
\[
 {\cal H}_M(w)=m{\cal H}_M(w/m)-m\log m,\qquad H(q)\to\log m.
\]
All limits here are along the common ultrafilter. On the
support of \(M\) each summand \(x\log(|M_{ri}|/x)\) extends
continuously by zero at \(x=0\). Hence
\[
 \sum_{l\in E}(\log l)\bigl(J(\beta)-q_l(a)\bigr)
 \le m\bigl({\cal H}_M(w/m)-\log m\bigr)={\cal H}_M(w).
\]
This gives \eqref{star74} for the preliminary functions with
zero error. For tests with no covectors the normalized values and all
weights are zero. The remaining preliminary laws required
by Section \ref{add76} concern operations on tests and do
not follow from the entropy limit alone.

\section{Common variables and Euclidean tensor distances}\label{topic29}
The tensor comparison in Section~\ref{type77} depends on the positions of
the factors in a Euclidean plane. We estimate the effect of adjoining a
common variable and determine the values on diagonals.

\subsection{The two geometric estimates for a chain}\label{geom78}
We estimate the values of the tensors of Section~\ref{type77} by placing
successive factors along a planar chain.

We derive \eqref{geom77} and \eqref{copy77} from the elementary
rules for the flat. This is the chain argument. We use \(G(S)\) for the
half-integral of the support function of a nonempty finite
set of planar points.

Thus \(G\) is translation invariant,
monotone, homogeneous for nonnegative dilations, and additive
on Minkowski sums, directly by taking maxima inside the
integral. A segment has value its length. For a convex polygon
\(G\) is half the perimeter by Cauchy's projection
formula~\cite{Cauchy}, in the planar form of
\cite[Theorem~1, \(n=2\)]{TV}. Indeed the width in direction
\(\theta\) is half the sum of the absolute projections of
the oriented sides, since the two boundary paths between
extreme points each traverse the projected interval once.

Integrating the width over \([0,\pi]\) gives the perimeter.
In particular \(G\) bounds the diameter.

\paragraph*{\normalfont\itshape Rules used for a flat.}
We specify the operations on the functional used to estimate the tensor of
Section~\ref{type77}.

Regard the support points of a tensor as a finite set with
nonzero rational weights. Each leg records a partition of
this set. Equal tuples of recorded classes have their weights
added. For a partition \(P\) put \(h(P)=\log\#P\).
We use convexity in positions, translation invariance, zero
value with only one active leg, and the bound \(h(P)|z-z'|\)
for the increase on moving that leg.

We use monotonicity
under projection, including merging coincident
copies of a common variable. For comparison, the shared index in OpenAI~\cite{OpenAItensor}
contributes \(G(S)\log_2\#P\). In our normalization the
corresponding expression is \(G(S)h(P)\). The two rules concern its increment.
\begin{enumerate}
\item If each leg in a nonempty collection with positions
\(S\) determines \(P\), adjoining the common variable \(P\) at positions
\(D\) increases the value by at most
\((G(S\cup D)-G(S))h(P)\).
\item If the old common variables jointly separate the support, take
\(S\) to comprise all active legs. Suppose a weight-preserving
group respects all the partitions, preserves \(P\), and acts
transitively on its classes. If one old leg determines \(P\),
adjoining \(P\) at new legs with positions \(D\) increases
the value by at least \((G(S\cup D)-G(S))h(P)\).
\end{enumerate}
For either rule a set of new positions can be handled one
at a time by adding the previous positions to \(S\), since
the increments telescope.

\paragraph*{\normalfont\itshape Support sizes.}
We bound the projections of the support by the multiplicities of
Section~\ref{type77}.

Write \(U,V,H_e\) for the log support sizes on \(u,v,e\),
\(x_e=\alpha_j e\), and \(Y=\alpha_j\max(E_0\cup\{0\})\).
The partitions on \(u\) and then on the \(e\)'s in increasing
order form a chain from finer to coarser. The permutations
of the \(n\) factors and independent permutations of the
\(N\) positions within their balanced words preserve the
coefficients.

They act transitively on the common variables of each
individual leg. Indeed first match the sequences of first
common variables by their counts, then match the balanced words by
letter counts, using any lifts for a partition leg.
Consequently, writing \(A_0=\log(n!/\prod_i a_i!)\),
\[
 U=nb_j+A_0,\quad V=nb_j+\log(n!/\prod_r b_r!),\qquad
 H_e=A_0+\sum_i a_i B_j(x_i(e)).
\]
The same transitivity shows that no word of the indicated
type is lost on projecting the support. In particular
\[
 U\le V+\delta,\quad\delta=n\log k,\qquad
 V\le n(b_j+H(q)),
\]
\[
 \max(U,V)Y^2\le Q:=2n(\log|A|+\log m+\log k)
                  \max(E_0\cup\{0\})^2.
\]
Here \(b_j\le N\log|A|\), and the multinomial estimate for the second factor
is the one in Section \ref{type77}. Write \(x_0=0\) and
\(x_\nu=\alpha_j e_\nu\). Integration of the step functions gives
\[
 W=\tfrac12\sum_{\nu=1}^s(x_\nu-x_{\nu-1})H_{e_\nu}
   =\sum_i a_i c_i+YA_0/2 .
\]

\paragraph*{\normalfont\itshape Upper estimate.}
We add the factors in the order of their positions in the chain of
Section~\ref{geom78}.

For any flat let \(f(t)\) be the value with \(v\) at height
\(t>0\). Temporarily put the full support point at \(v\).
Add the common variable of \(u\) at the origin with an increase of at most \(tU\).
Now add the horizontal common variables in order. The origin, the
previous horizontal point and the full common variable at \(v\) each
determine the next common variable. Thus the value at step \(\nu\)
is at most
\[
 \frac{H_{e_\nu}}2\left(x_\nu-x_{\nu-1}
 +\sqrt{t^2+x_\nu^2}-\sqrt{t^2+x_{\nu-1}^2}\right)
\]
by the triangle perimeter formula. Project at \(v\) to the original variable. Using \(H_e\le U\) and
\(\sqrt{t^2+Y^2}-t\le Y^2/(2t)\) gives
\begin{equation}\label{two78}
 f(t)\le tU+W+UY^2/(4t),\qquad
 f(t)\le(t-1)V+U+W+UY^2/4\quad(t\ge1).
\end{equation}
The second estimate moves \(v\) from height one.
Substituting the support bounds proves \eqref{geom77} with
\(Kn\ge\delta+Yn\log k/2+Q/4\), possible uniformly in \(j\).

\paragraph*{\normalfont\itshape A lower bound after duplication.}
Let \(f\) now be the value for any flat as in \eqref{copy77}
(Section~\ref{sub77part3}). By \eqref{large77} and \(V\le n(b_j+\log m)\),
\[
 f(L)\ge LV+W-D_0,\qquad D_0=D+1+Yn\log k/2 .
\]
Use the first inequality of \eqref{two78} at \(L\), and the
second at \(L/2\). Since \(L\ge2\), convexity gives
\begin{align}
 U&\ge V-(D_0+Q/8)/L,\nonumber\\
 f(L+a)&\ge f(L)+a\big(V-2(D_0+\delta+Q/4)/L\big)
                       \quad(a\ge0).\label{slope78}
\end{align}
Indeed the right secant slope is at least
\(2(f(L)-f(L/2))/L\).

Translate the copy positions \(Z=\{z_b\}\) so that their
largest first coordinate and smallest second coordinate are
zero. Let \(-w\) be the smallest first coordinate, choose
\((0,a)\in Z\), and put \(g=G(Z)\).
Let \(g_+,g_-\) be the two half-integrals over \([0,\pi]\)
and \([\pi,2\pi]\). Then \(g_+\ge a,\ g_-\ge0\) by comparison
with a point of height \(a\) and a point of height zero.

In particular \(w,a,g_-\le g\).
Enlarge the copy positions for the horizontal chain alone
by adjoining \(0,(-w,0)\), obtaining \(\widehat Z\).
The upper support function is unchanged, since both endpoints
are dominated in upward directions by points directly above.
In downward directions the new support is that of the bottom
segment. Hence
\[
 G(\widehat Z)-G(Z)=w/2-g_- .
\]

Write \(f_Z\) for the duplicated value and \(\widehat f_Z\)
for the enlarged one. We claim
\begin{equation}\label{hat78}
 \widehat f_Z\le f_Z+(w/2-g_-)U .
\end{equation}
List the distinct chain partitions from coarsest to finest,
starting with the trivial partition. For consecutive partitions
\(P,P'\) with \(P'\) finer, each \(P\)-class contains the same
number of \(P'\)-classes by transitivity and invariance.
Number them within each class. The enumerating variable has log size
\(h(P')-h(P)\) and with \(P\) determines \(P'\).

At this step update the extra copies of every leg at least as
fine as \(P'\), which so far carry \(P\). If \(D\) is the
set of their original horizontal positions, the old copies
at \(D+Z\) already determine the enumerating variable. The upper
rule charges at most
\[
 (G(D+\widehat Z)-G(D+Z))(h(P')-h(P))
 =(w/2-g_-)(h(P')-h(P)).
\]
Summation up to the partition at \(u\) proves \eqref{hat78}.

For a lower bound start with the horizontal legs at their
original positions and the vertical leg at \((0,L+a)\).
These are among the enlarged copies and separate the support.
Adjoin the common variable of \(u\) at \((-w,0)\). The half-perimeter
increment is at least \(w/2\), since the base extends by \(w\)
and the left edge length increases. Now adjoin all the
vertical copies. Their half-perimeter increment is at least
\begin{equation}\label{arc78}
 g_+-a-g(Y/L)^2-gw/L .
\end{equation}
Indeed in the upper semicircle the support increment relative to
the old apex alone integrates, with factor \(1/2\), to
\(g_+-a\). The old base can prevent this increment only where
\((L+a)\sin\theta\le\max(Y\cos\theta,-w\cos\theta)\).
On the left the exceptional arc has length at most \(w/L\)
and the lost increment is at most \(g\) pointwise by the diameter
bound.

On the right its length is at most \(Y/L\), and the
increment over the apex is at most \(g\sin\theta\le gY/L\) since
all horizontal displacements are nonpositive. The lower
semicircle gives a nonnegative increment. This proves \eqref{arc78}.

The lower rule applies twice, with the partition at \(u\)
and then at \(v\). Forgetting the other copies cannot increase
the enlarged value. Combining with \eqref{hat78} yields
\[
 f_Z\ge f(L+a)+g_- U+
             (g_+-a-g(Y/L)^2-gw/L)V .
\]
Using \eqref{slope78}, \(VY^2\le Q\) and \(L\ge2\), we get
\[
 f_Z\ge f(L)+\left(V-\frac{4(D_0+\delta+Q)}L\right)g
                       -\frac VL g^2 .
\]
Indeed the linear loss times \(L\) is bounded by
\(2(D_0+\delta+Q/4)+D_0+Q/8+Q/2\).
Replace \(Z\) by \(\tau Z\) for \(0<\tau<1\).
Convexity and merging coincident copies give
\(f_{\tau Z}\le(1-\tau)f(L)+\tau f_Z\).
Divide the resulting inequality by \(\tau\) and let
\(\tau\downarrow0\). The quadratic term disappears.
Since \(4(D_0+\delta+Q)\le K(D+n)\) for a constant depending
only on the fixed test, this proves \eqref{copy77}.

\subsection{Transport of a common variable}\label{label79}
We prove the two rules for adjoining a common variable used in
Section~\ref{geom78}.

We use the following tensor laws and the geometric identifications. At fixed positions \(y\) the value
\(F\) is monotone under separate rational linear maps on
the legs, additive on tensor products of nonzero tensors,
and unchanged on grouping legs at coincident positions.

A nonzero tensor at one point has value zero. A diagonal
tensor \(D_S(d)=\sum_{i=1}^d\bigotimes_{s\in S}\delta_i\)
on nonempty \(S\), with trivial factors elsewhere, has value
\(G(y_S)\log d\). For a sum of two nonzero tensors with
nonzero sum the value is at most the larger value plus
\(G(y)\log2\).

We use convexity in positions and the Euclidean
two-point normalization. The arguments below concern nonzero
tensors. A zero summand may always be discarded.

\paragraph*{\normalfont\itshape Consequences of the laws.}
We derive the estimates for sums and direct sums used in
Section~\ref{geom78}.

The diagonal formula for integral \(d\) follows from the
binary one. Restricting the diagonal gives monotonicity in
\(d\), and grouping gives additivity for multiplication of
alphabet sizes. Compare \(d^n\) with the two consecutive
powers of two bracketing it and divide by \(n\).

A nonzero tensor has nonnegative value by extracting one
nonzero coefficient. Adding or deleting trivial factors
does not change its value by grouping or adjoining empty
groups. The value changes by at most \(\log d\) times
the distance on moving a leg with \(d\) active letters.

Indeed tensor with a two-point diagonal of size \(d\) from
its old to its new position and contract the old letter with
the corresponding diagonal index using the Kronecker pairing.
Reverse the two positions for the other bound. In particular
all the position functions used below are continuous.

\begin{lemma}[Sums of tensors]\label{res:sum79}
Let \(T_1,\ldots,T_s\) be nonzero tensors with the same leg positions \(y\).
If they lie in a common tensor space and \(T=\sum_iT_i\ne0\), then
\begin{equation}\label{sum79}
 F(T)\le\max_i F(T_i)+G(y)\log s .
\end{equation}
For a direct sum, with the summand index visible at every leg,
\begin{equation}\label{direct79}
 F(\bigoplus_i T_i)\ge\min_i F(T_i)+G(y)\log s .
\end{equation}
\end{lemma}
\begin{proof}
In a balanced binary sum omit any zero intermediate sum.
For \(M=\max_i F(T_i)\), expansion into \(s^n\) terms gives
\[
 nF(T)=F(T^{\otimes n})\le nM+\lceil n\log_2s\rceil G(y)\log2 .
\]
Divide by \(n\) and pass to the limit to obtain \eqref{sum79}.
For the direct sum, among the words of length \(n\) in the expansion
of its power a common count vector occurs at least
\(s^n/(n+1)^s\) times. Retain just those blocks and permute
the factors within each block to the same order, possible
independently at each leg. The result is the common product times a diagonal of multiplicity \(m\ge s^n/(n+1)^s\). Thus
\[
 nF\Bigl(\bigoplus_i T_i\Bigr)
 \ge n\min_iF(T_i)+G(y)\log m
 \ge n\min_iF(T_i)+G(y)(n\log s-s\log(n+1)).
\]
Division by \(n\) gives \eqref{direct79} in the limit.
\end{proof}

\begin{inputclaim}[Exact value of a direct sum]\label{res:directexact79}
Let \(T_1,\ldots,T_s\ne0\) have the same leg positions \(y\).
For \(G=G(y)>0\),
\begin{equation}\label{directexact79}
 F\left(\sum_i T_i\right)
 \le G\log\sum_i e^{F(T_i)/G}
 =F\left(\bigoplus_i T_i\right)
\end{equation}
where the inequality assumes that the ordinary sum is defined and nonzero.
For \(G=0\) replace the middle expression by \(\max_i F(T_i)\).
\end{inputclaim}
\begin{proof}
For \(G>0\) expand the \(n\)-th tensor power of the direct sum.
The block of words with counts \(a=(a_i)_i\) is locally
isomorphic to the product of the \(T_i^{\otimes a_i}\)
times a diagonal of size \(m_a=n!/\prod_i a_i!\).
Its value is \(V_a=\sum_i a_iF(T_i)+G\log m_a\).
Projection to one block and \eqref{sum79} on all blocks give
\[
 \max_a V_a\le nF\left(\bigoplus_i T_i\right)
 \le\max_a V_a+sG\log(n+1).
\]
The multinomial identity
\(\sum_a e^{V_a/G}=(\sum_i e^{F(T_i)/G})^n\)
puts \(nG\log\sum_i e^{F(T_i)/G}\) in the same interval.
Divide by \(n\) and pass to the limit. Forgetting the
summand index by the linear map from each direct sum to
the common leg space gives the inequality. For \(G=0\),
projection and \eqref{sum79} give the maximum in place
of the logarithmic expression.
\end{proof}

For the polynomial specialization we use
Bini's interpolation argument~\cite{Bini}.
If polynomial matrices on the legs applied to \(T\) give
\(t^e S+O(t^{e+1})\), then \(F(S)\le F(T)\).
In the \(n\)-th power the coefficient of \(t^{ne}\) is
\(S^{\otimes n}\). Interpolation at \(nD+1\) distinct rational
points extracts it by a linear combination of evaluations,
where \(D\) bounds the original degree. Absorb each scalar
in one leg. By \eqref{sum79} of Lemma~\ref{res:sum79} the error after division by \(n\)
is at most \(G(y)\log(nD+1)/n\).

\paragraph*{\normalfont\itshape Upper rule by interpolation.}
We place a common variable at an additional point in the configuration of
Section~\ref{geom78}.

Suppose every leg in \(S\ne\varnothing\) determines a common variable \(c\in\{0,\ldots,M-1\}\) on the support of \(T\).
Write \(T'\) for \(T\) with that common variable also recorded at \(q\).
If \(q\in S\) the operation is local. Otherwise we show that
\(T'\otimes D_S(M)\) is a polynomial specialization of
\(T\otimes D_{S\cup\{q\}}(2|S|M+1)\).

Choose \(s_0\in S\), put \(d=(|S|-1)M\), and let \(L_b(z)\)
be the Lagrange polynomials on \(0,\ldots,M-1\).
For new letters \(b_s\) of the diagonal on \(S\) form
\[
 P(z)=\prod_{s\ne s_0,\ s\in S}L_{b_s}(z),\qquad
 R(z)=\sum_{i=0}^d b_{s_0}^i z^{d-i}.
\]
Then \([z^d]RP=P(b_{s_0})={\bf1}_{\text{all }b_s\text{ equal}}\),
with \(0^0=1\). For proposed common variable \(b\) at \(q\) take
\begin{equation}\label{coeff79}
 t^{(M-b)^2+c(2M+2d-c)}
 [z^{b+d}]\, z^c (RP)(zt^{2(M-c)}).
\end{equation}
This is a sum of products of local factors indexed by the
large diagonal. Indeed the degree in \(z\) is at most
\(M-1+2d\). Interpolate on \(2|S|M+1\) distinct rational
numbers. At a node \(z_\rho\), the leg \(q\) contributes
\(t^{(M-b)^2}\) times the coefficient of \(z^{b+d}\) in
the corresponding interpolation polynomial.

The remaining factors are
\[
 \begin{cases}
 t^{c(2M+2d-c)}z_\rho^c R(z_\rho t^{2(M-c)}) & (s=s_0),\\
 L_{b_s}(z_\rho t^{2(M-c)}) & (s\in S\setminus\{s_0\}).
 \end{cases}
\]
Keep the old letters.
All occurrences of \(c\) are available locally.
For a nonzero coefficient the power of \(t\) equals
\[
 (M-b)^2+c(2M+2d-c)+2(M-c)(b+d-c)
 =M^2+2Md+(b-c)^2 .
\]
Thus the first possible coefficient forces \(b=c\) and
then forces the \(b_s\)'s to agree, with coefficient one.
This proves the specialization. Apply it to \(T^{\otimes n}\)
with the \(M^n\) word common variables. The desired increase per copy
is at most
\[
 G(y_{S\cup\{q\}})\frac{\log(2|S|M^n+1)}n-G(y_S)\log M .
\]
The limit gives the upper rule.

\paragraph*{\normalfont\itshape Lower rule by transitivity.}
Transitivity on a fixed type in Section~\ref{type77} gives the reverse comparison.

Here \(S\) contains all old legs and a leg \(u\) determines
\(c\) in a transitive alphabet of size \(M\). The group acts
by permutations of the old letters preserving \(T\) and
acting equivariantly on \(c\). We can use its finite image.
Write \(T_z\) for the tensor with a copy of \(c\) at \(z\),
\(f(z)=F(T_z)\), and \(g(z)=G(y_S\cup\{z\})\).

\begin{inputclaim}[Midpoint estimate for a moving leg]\label{res:mid79}
For consecutive equally spaced points \(a,p,b\) on the
segment from \(y_u\) to the new position, in that order,
one has
\begin{equation}\label{mid79}
 f(b)-f(p)\ge(g(p)-g(a))\log M .
\end{equation}
\end{inputclaim}
\begin{proof}
Take \(m=\lceil M/2\rceil\) permutations \(\gamma_j\) from
the group and subsets \(A_j\) of size at least \(M/2\) such
that for fixed \(i\) the images \(\gamma_j i\) with
\(i\in A_j\) are distinct. To construct them choose the
next permutation uniformly. With \(j-1\) previous permutations
the expected number of letters colliding with a previous
image is at most \(M(j-1)/M=j-1\) by transitivity.

Choose a permutation with at most that many collisions
and remove the colliding letters. Also \(R\) translates
of any \(A_j\) cover the alphabet if \(2^R>M\), for a
suitable choice of translates. The expected number missed
by \(R\) independent translates is at most \(M2^{-R}<1\).

Partition the alphabet among these translates. Restricting
\(T_p\) to each piece gives a restriction of a reindexed
copy of \(T_p|_{c\in A_j}\). Hence by \eqref{sum79}
\[
 F(T_p|_{c\in A_j})\ge f(p)-g(p)\log R .
\]

Define \(W(z)\) as the value of the tensor with a common
index \(j\) on every old leg, old coefficient \(T(x)\),
and two additional letters \(c(x_u)\) at \(p\) and
\(\gamma_j c(x_u)\) at \(z\). When \(z=p\) group these
two legs. Restrict at \(u\) to \(c\in A_j\). The grouped
pair determines \(j\) by the collision condition, so the
result is the direct sum of the restricted \(T_p\)'s.
By \eqref{direct79},
\[
 W(p)\ge f(p)+g(p)(\log m-\log R).
\]
For the endpoint \(a\), begin with \(T_p\) and a second
copy of \(c\) at \(a\). This has value \(f(p)\), since
moving that copy between \(y_u\) and \(p\) is convex with
both endpoint values \(f(p)\), and deleting the copy
recovers \(T_p\). Tensor with a diagonal of size \(m\) on
the old legs and \(a\).

Apply \(\gamma_j\) to the letter
at \(a\) and discard its \(j\) by summation. Thus
\(W(a)\le f(p)+g(a)\log m\).
At \(b\) start with \(T_b\) and an intermediate copy at
\(p\), of value \(f(b)\) by the same argument. Supply the
diagonal index on the old legs and \(p\).

Apply
\(\gamma_j^{-1}\) to the old letters and to the copy at
\(p\), leaving the letter at \(b\) unchanged. Invariance
and equivariance give \(W(b)\le f(b)+g(p)\log m\).
Convexity \(2W(p)\le W(a)+W(b)\) now gives
\[
 f(b)-f(p)\ge (g(p)-g(a))\log m-2g(p)\log R .
\]
Repeat for the \(n\)-th power with the coordinatewise group,
\(m=\lceil M^n/2\rceil\), \(R=1+\lceil n\log_2 M\rceil\).
The position values for the powered tensor are \(nf\), while
the diagonal coefficient \(g\) is unchanged. Thus
\[
 f(b)-f(p)\ge(g(p)-g(a))\frac{\log m}{n}
 -2g(p)\frac{\log R}{n}.
\]
Since \(M^n/2\le m\le M^n\) and \(R=O_M(n+1)\), the limit gives \eqref{mid79}.
\end{proof}

Finally partition the segment into \(N\) equal pieces,
with points \(z_0=y_u,\ldots,z_N\). Sum \eqref{mid79} of Proposition~\ref{res:mid79}
over the interior points to get
\[
 f(z_N)-f(z_1)\ge (g(z_{N-1})-g(z_0))\log M .
\]
Continuity and \(f(z_0)=F(T)\) give the lower rule.
For the support description in Section \ref{geom78},
a group preserving the partitions acts on their classes,
and the separating property makes each old coefficient
the weight of its unique support point. Thus the action
used here is indeed by tensor symmetries.

\subsection{The diagonal value on a Euclidean plane}\label{flat80}
We determine the coefficient of the logarithm of the diagonal size in
Section~\ref{label79} from the geometry of the convex hull.

Here we remove the polygon normalization from the hypotheses
of Section \ref{label79}. For a functional
define \(g(S)=F(D_S(2))/\log2\), with the positions understood.
It depends only on the finite set of points by grouping
coincident legs and deleting unused coordinates. Assume
\(g(\{x,y\})=|x-y|\). We derive the formula
using finite polygons.

\paragraph*{\normalfont\itshape Convexity and translations.}
We begin by establishing invariance under simultaneous translation for the
functional of Section~\ref{label79}.

For this step we record exactly the two general results. The first is extension by an
average. Given two placements \(x_i,y_i\) of a finite set
of new names and \(0\le r\le1\), there is a functional on
the old points and the new names extending the original,
dominated on every test by the weighted average of the two
values obtained by substituting \(x_i,y_i\) for the names,
with weights \(1-r,r\).

The second result is uniqueness of division points up to
distance zero. For the distance \(d\) given by the two-point
diagonal and \(0\le r\le1\),
\[
 \left.
 \begin{aligned}
 d(x,c)=d(x,c')&=r\,d(x,y)\\
 d(c,y)=d(c',y)&=(1-r)d(x,y)
 \end{aligned}
 \right\}\quad\Longrightarrow\quad d(c,c')=0 .
\]
Sections \ref{avg81} and \ref{unique82} prove the extension
and this implication from the tensor laws.

In the extension the new name \(i\) has distances to
\(x_i,y_i\) at most \(r|x_i-y_i|,(1-r)|x_i-y_i|\) by
applying domination to the binary diagonals. Both are
equalities by the triangle inequality, which also follows
by transporting the two-point diagonal as in Section
\ref{label79}. Thus the distance to \(z_i=(1-r)x_i+r y_i\)
is zero. Moving the new names to \(z_i\) contributes zero on
every tensor. Domination gives
\[
 F(T;z)\le(1-r)F(T;x)+rF(T;y).
\]
In particular \(b\mapsto F(T;(x_i+b)_i)\) is convex.
Moving all legs from the common point \(b\) gives the
uniform upper bound \(\sum_i|x_i|\log d_i\), where \(d_i\)
are the alphabet sizes. A convex function on a line
bounded above is constant by monotonicity of secant slopes.
This gives translation invariance.

\subsubsection{Submodularity and triangles}\label{sub80part2}
The diagonal and sum arguments of Section \ref{label79}
through \eqref{coeff79} apply with \(g\) in place of \(G\).

They use only the tensor laws and the definition of \(g\).
For \(S\subset T\), \(g(S)\le g(T)\) by contracting the
unwanted diagonal legs against the all-ones covector.
For \(S\cap T\ne\varnothing\) start with the binary
diagonal on \(S\). Copy its common variable from the legs \(S\cap T\)
to \(T\setminus S\) by the upper rule. This gives
\begin{equation}\label{sub80}
 g(S\cup T)+g(S\cap T)\le g(S)+g(T).
\end{equation}
This use of the rule precedes the identification \(g=G\).

For three points \(a,b,c\), take the product of the three
edge diagonals of size \(2k+1\), with edge letters \(i,j,h\)
on \(ab,bc,ca\), respectively. Restrict \(i,j\) to
\(\{0,\ldots,k\}\) and \(h\) to \(\{0,\ldots,2k\}\).
Multiply the coefficients by \(t^{(i+j-h)^2}\) using separate
diagonal matrices at the vertices. Indeed the exponent splits as
\[
 (i^2-2ih)+(j^2+2ij)+(h^2-2jh).
\]
One may add \(4k^2\) to each summand to make all exponents
nonnegative. The coefficient at the resulting common shift
keeps precisely \(h=i+j\). Each pair of incident letters
then determines \((i,j)\), so the retained tensor is
a diagonal of size \((k+1)^2\) after reindexing. Polynomial
specialization gives
\[
 2g(\{a,b,c\})\log(k+1)
 \le (|a-b|+|b-c|+|c-a|)\log(2k+1).
\]
Let \(k\to\infty\). This is the triangle bound.

\paragraph*{\normalfont\itshape Polygons and the reverse inequality.}
Adding a point in the convex hull leaves \(g\) unchanged. Indeed as a
function of the added position it is convex, and at each old position its
value is the old value. For a polygon with cyclic vertices
\(v_0,\ldots,v_n\), adjoin triangles \((v_0,v_i,v_{i+1})\) successively. By
\eqref{sub80} (Section~\ref{sub80part2}) each shared diagonal subtracts
\(|v_0-v_i|\), cancelling its two half contributions.

This proves \(g(S)\le G(S)\), with the segment and singleton
cases following from normalization.

For a vector \(s\) set \(S_n=\bigcup_{j=0}^n(S+js)\),
\(a_n=g(S_n)\). Apply \eqref{sub80} to \(S_{n+1}\) and
\(S_{n+1}+s\). Their intersection contains \(S_n+s\).
Translation invariance gives \(a_{n+2}+a_n\le2a_{n+1}\).
Hence
\[
 n|s|\le a_n\le a_0+n(a_1-a_0),
 \qquad g(S+\{0,s\})\ge g(S)+|s|.
\]
The first lower bound uses the endpoints of a translated
segment. Iteration gives \(g\ge\sum_i|s_i|\) on the subset
sums of any finite list \(s_i\). Its convex hull is the
Minkowski sum of the segments \([0,s_i]\), on which
\(G=\sum_i|s_i|\).

Let \(K=\operatorname{conv} S\).
The polygon \((K-K)/2\) is centrally symmetric, hence a
translate of such a sum of segments. To see this, combine
consecutive parallel edges and take the directed edge
vectors \(s_i\) from one half of its boundary. The remaining
vectors are their negatives in the same order.

In the
Minkowski sum, a supporting vertex selects \(s_i\) exactly
when its scalar product with the outward normal is positive.
Rotating the normal changes one choice at a time, giving
exactly the same cyclic edge vectors. This determines the
polygon up to translation.

The degenerate cases are immediate.
Thus joint convexity on the list indexed by \(S\times S\)
gives
\[
 G(S)=G((S-S)/2)=g((S-S)/2)
 \le\tfrac12(g(S)+g(-S))\le G(S).
\]
Both upper bounds are equalities. This proves the desired
normalization without assuming invariance of the functional
under reflection.

\subsection{Extending a functional under an average}\label{avg81}
We extend the functional of Section~\ref{label79} to additional positions
with an upper bound given by a finite average.

We prove the extension assertion used in Section \ref{flat80}.
The construction follows the contraction bounds. We give the selection of a multiplicative
functional by a compact convex fixed point argument.

\paragraph*{\normalfont\itshape Exponential normalization.}
We exponentiate the value of Section~\ref{label79} so that tensor products
become ordinary products.

First let \(P\ne\varnothing\) be a finite set of old names
and \(Z\) a finite set of new names. Group all legs at
each name, supplying one-dimensional factors at unused
names. Work with finite-dimensional rational coordinate
spaces, taking representatives indexed by their dimensions.
For a tensor \(T\) on \(P\) put
\[
 C=1+g(P),\qquad \phi(T)=\exp(F(T)/C)\quad(T\ne0),
 \qquad \phi(0)=0 .
\]
We use only the tensor laws before the geometric identification
of \(g\). In particular \(\phi\) is multiplicative, equals
one on nonzero simple tensors, and is monotone under local
linear maps. For the role of multiplicativity and monotonicity
under restriction in the asymptotic spectrum of tensors, see
Strassen~\cite{Strassen}.

We prove subadditivity of \(\phi\). Group the expansion
of \((S+T)^{\otimes n}\) by the number \(i\) of \(S\)-factors.
Each group is a sum of \(\binom ni\) permutations of the
same product. By \eqref{sum79} with \(g(P)\) the value of
each nonzero group is at most
\[
 iF(S)+(n-i)F(T)+g(P)\log\binom ni
 \le C\log\bigl((\phi(S)+\phi(T))^n\bigr) .
\]
The last bound uses the binomial theorem. A second use of
\eqref{sum79} contributes at most \(g(P)\log(n+1)\).
Divide by \(nC\) and exponentiate in the limit. Zero cases
are immediate.

Let \(\sigma_\omega:Z\to P\) be finitely many assignments
with positive weights \(\lambda_\omega\) summing to one,
omitting zero weights. For tensors on \(P\sqcup Z\) let
\(W_\omega\) denote grouping according to the assignment,
fixing \(P\). Define
\[
 A(W)=\prod_\omega\phi(W_\omega)^{\lambda_\omega}.
\]
Grouping is a reindexing of entries. Thus \(A\) is positive
on nonzero tensors, multiplicative, and agrees with \(\phi\)
on old tensors extended by trivial factors. For a family of
covectors \(f=(f_z)_{z\in Z}\) write \(C_f W\) for their
contraction against the new legs. For each assignment this
is a separate linear operation at the old names, so
\(\phi(C_f W)\le A(W)\).

\subsubsection{Selection}\label{sub81part2}
We select a multiplicative functional satisfying the average bound of
Section~\ref{avg81}.

For any \(U\) on the enlarged set put
\[
 \psi_0(U)=\sup_{W\ne0,f}
     \frac{\phi(C_f(U\otimes W))}{A(W)} .
\]
Here \(f_z\) acts on the product of the two spaces at \(z\)
and need not split. The contraction bound gives
\(\psi_0(U)\le A(U)\), with equality at the unit tensor.
The supremum preserves subadditivity and monotonicity under
local linear maps, since maps at new legs are absorbed into
the covectors and maps at old legs pass through contraction.
For a tensor \(B\) on the enlarged set and an old tensor \(T\),
\begin{equation}\label{stab81}
 \psi_0(B\otimes U)\le A(B)\psi_0(U),\qquad
 \psi_0(T\otimes U)=\phi(T)\psi_0(U).
\end{equation}
The first inequality uses \(B\otimes W\) as auxiliary tensor
and multiplicativity of \(A\). For the second, \(T\) factors
out of every contraction, and the extra one-dimensional
spaces do not change the available covectors.

Take the set \(\mathcal K\) of functions \(\psi\) satisfying
these same two relations, monotonicity, subadditivity,
\(\psi(1)=1\) and \(0\le\psi(U)\le A(U)\). It is nonempty,
compact by Tychonoff's theorem~\cite[Theorem~4.42]{Folland}
and convex, since the constraints are closed affine equalities
or inequalities in \(\prod_U[0,A(U)]\).
For \(B\ne0\) one has \(\psi(B)\ge1\) by extracting a
nonzero coefficient and rescaling it. Consequently
\[
 R_B\psi(U)=\psi(B\otimes U)/\psi(B)
\]
is a continuous self-map of \(\mathcal K\). For the upper
bound use the first inequality of \eqref{stab81} with \(U\)
as the first factor. The other conditions follow by adjoining
\(B\) to every test. Permutations of factors are local
isomorphisms, so the maps commute.

For precision, the fixed point assertion used here for a
continuous self-map \(R\) of a nonempty compact convex
subset of a product of real intervals is the Schauder--Tychonoff
theorem~\cite[Theorem~3.2]{Bonsall}, since the ambient product
of real lines is locally convex and Hausdorff.
We deduce it from Brouwer's finite-dimensional fixed point
theorem~\cite[Satz~4]{Brouwer}.
For a finite coordinate set \(D\) and \(\epsilon>0\), take
a finite \(\epsilon\)-net of points \(x_i\) for the projected
sup norm, with open balls.

Approximate \(x\) by the convex
combination \(P(x)\) of the \(x_i\) with weights proportional
to \((\epsilon-\|x-x_i\|_D)_+\). Their sum is positive.
On the finite-dimensional compact convex hull of the \(x_i\),
\(P\circ R\) is a continuous self-map. By the convex form
of Brouwer's theorem~\cite[Lemma~2.4]{Bonsall} it fixes some
\(x\). Hence
\[
 \|x-R(x)\|_D=\|P(R(x))-R(x)\|_D<\epsilon .
\]
For finitely many closed constraints \(\|x-R(x)\|_{D_i}\le
\epsilon_i\), take \(D=\bigcup_iD_i\) and
\(\epsilon=\min_i\epsilon_i>0\). Compactness now gives a
common solution to all the constraints, hence a fixed point.

Apply this assertion to \(R_B\). At a fixed point let
\(\mu_B=\psi(B)\). Restrict to the nonempty closed convex
subset defined by
\(\psi(B\otimes U)=\mu_B\psi(U)\) for every \(U\).
For \(B'\ne0\), the same equations hold for \(R_{B'}\psi\), since
\[
 (R_{B'}\psi)(B\otimes U)
 =\frac{\psi(B\otimes B'\otimes U)}{\psi(B')}
 =\mu_B(R_{B'}\psi)(U).
\]
In particular the value at \(B\) remains \(\mu_B\).
Repeat on this compact convex subset for each successive tensor
in a finite list.
Thus the closed fixed point sets of all \(R_B\) have the
finite intersection property. A common fixed point \(\psi\)
is multiplicative, including the zero case by its upper bound.

\paragraph*{\normalfont\itshape Returning to logarithms.}
Define \(\widetilde F(U)=C\log\psi(U)\) for \(U\ne0\) and zero at zero. This
gives the required domination and old values by \eqref{stab81}
(Section~\ref{sub81part2}).

Monotonicity, grouping and
additivity on products hold by construction. At a single
active name every nonzero tensor is simple. To check the
sum law, let \(d=\widetilde F(D_{P\sqcup Z}(2))/\log2\).
The power comparison of Section \ref{label79} gives
\(\widetilde F(D_{P\sqcup Z}(s))=d\log s\).
For the group with \(i\) occurrences of \(S\) in the power
of \(S+T\), use a diagonal index of size \(\binom ni\) to
choose the permutation of \(S^{\otimes i}\otimes
T^{\otimes(n-i)}\) at each leg.

Summing out that common
index produces the entire group by local maps. Its \(\psi\)
value is at most
\[
 \binom ni^{d/C}\max(\psi(S),\psi(T))^n .
\]
Adding the \(n+1\) groups by subadditivity of \(\psi\)
and using \(\binom ni\le2^n\) gives
\[
 \widetilde F(S+T)\le\max(\widetilde F(S),\widetilde F(T))
                      +d\log2+C\log(n+1)/n .
\]
Let \(n\to\infty\). For a test using only a subset of names,
perform this same calculation with the diagonal on that
subset, leaving the unused factors trivial. This proves
the exact sum law on every test.

Finally for an arbitrary old set of points, any finite
list of tests involves only finitely many names and their
finitely many assigned images. Include one old point if
necessary. The preceding construction satisfies all constraints
on that list. Each test value lies in the compact interval
between zero and its prescribed average.

The closed tensor
laws, domination and agreement on old tests therefore have
a simultaneous solution by compactness. Taking the two
assignments with weights \(1-r,r\) proves the extension
used in Section \ref{flat80}.

\subsection{Uniqueness of division points in the tensor metric}\label{unique82}
We prove that the division points obtained in Section~\ref{avg81} are
unique up to distance zero.

For the convexity argument in Section \ref{flat80} we now
prove the required uniqueness.
No curvature inequality for arbitrary triangles is needed.
Use \(d\) for the two-point diagonal divided by \(\log2\).
It is a pseudometric by the two-edge contraction. Work
with the tensor laws alone, without convexity or a planar
realization. Write \(ab=d(a,b)\) in this subsection.

\paragraph*{\normalfont\itshape A six-point inequality.}
We compare the two possible division points in the extension of
Section~\ref{avg81}.

Suppose
\[
 ab+bb'+b'c=ac=ae+ee'+e'c,\qquad bb'=ee'=s .
\]
We prove
\begin{equation}\label{six82}
 2be\le b'e+be'.
\end{equation}
Here and in the proof below, distinct names with the same
position may be kept as separate legs and grouped at the end.
Let \(m\ge1,\ 0\le v\le m\) be integers,
\(N=2^m,\ k=2^{m-v}\). Denote by \(\mathcal S_j\)
the multisets of size \(j\) on \(N\) letters. Write

\[
 D_j=|\mathcal S_j|=\binom{N+j-1}j,\qquad D=D_k,\qquad \ell=\log_2 D.
\]
 Then
\[
 D_{k+1}/D=(N+k)/(k+1)\le 2^{v+1},\qquad
 D_{k-1}/D=k/(N+k-1)\le2^{-v}.
\]
Let \(x,z\in\mathcal S_k\) be the letters at \(a,c\) and
\(y,w\in[N]\) those at \(b,e\). For a multiset \(t\)
denote its multiplicity of \(y\) by \(t_y\), and denote
adjoining \(y\) by \(+ [y]\). The elementary identity is
\begin{align*}
 {\bf1}_{x=z}{\bf1}_{y=w}
 &=
 \sum_{t\in\mathcal S_{k+1}}
 {\bf1}_{x+[y]=t}\,t_y\,{\bf1}_{z+[w]=t}\\
 &\quad-
 \sum_{t\in\mathcal S_{k-1}}
 {\bf1}_{x=t+[w]}\,{\bf1}_{z=t+[y]}\,z_y .
\end{align*}
Both sums vanish unless \(x+[y]=z+[w]\).
When \(y\ne w\) this equality forces \(z_y>0\) and the
two terms both equal \(z_y\). When \(y=w\) it forces
\(x=z\), and the difference is \(z_y+1-z_y\), including
the case \(z_y=0\).

For the first sum use the edge diagonals
\[
 (ab,D),\quad(bb',D_{k+1}),\quad(b'c,D),\quad(b'e,N).
\] At \(b\), for input \(x,t\) and
output \(y\), use the matrix entry
\({\bf1}_{x+[y]=t}t_y\). At \(b'\) contract \(t,z,w\)
against \({\bf1}_{z+[w]=t}\). The other endpoints keep
their letters.

For the second sum take the four edges \(ae,ee',e'c,e'b\)
with respective sizes \(D,D_{k-1},D,N\). At \(e\) use
\({\bf1}_{x=t+[w]}\), and at \(e'\) contract against
\({\bf1}_{z=t+[y]}z_y\). The sign can be applied at a
single leg. Thus the difference is a product of two edge
diagonals on \(ac,be\). With \(g_6\) the normalized binary
diagonal value on all six names, the sum law, divided by
\(\log2\), gives
\begin{align*}
 \ell\,ac+m\,be\le g_6+\max\{&
 \ell(ab+bb'+b'c)+m\,b'e+(v+1)s,\\
 &\ell(ae+ee'+e'c)+m\,be'-vs\}.
\end{align*}
Crucially \(g_6\) depends only on the six names. Cancel
\(\ell\,ac\). For \(s=0\) the assertion is immediate.
Otherwise interchange the two paths if necessary so that
\(b'e\le be'\). By the triangle inequality
\(0\le be'-b'e\le2s\). Take
\(v=\lfloor m(be'-b'e)/(2s)\rfloor\). Both remaining
arguments of the maximum are at most
\(m(b'e+be')/2+s\). Divide by \(m\) and let \(m\to\infty\)
to obtain \eqref{six82}.

\paragraph*{\normalfont\itshape Subdivision without assuming unique segments.}
Suppose \(c,c'\) both have distances \(r\,xy,(1-r)xy\)
from \(x,y\), respectively. Put \(\rho=(1-r)xy\).
For an integer \(M\ge1\) use Section \ref{avg81} to adjoin
two lists \(p_i,q_i\), \(0\le i\le M\).

For each of the
\(M\) equally weighted choices \(h=1,\ldots,M\), place
\(p_i\) at \(c\) if \(h\le i\) and at \(y\) otherwise,
and do the same with \(q_i,c'\). The extension bounds give
\[
 yp_i\le i\rho/M,\quad p_i c\le(M-i)\rho/M,\quad
 p_i p_{i-1}\le\rho/M .
\]
The first two sum to the old distance \(yc\), forcing
equality. The third is then equality by subtraction of
distances to \(y\). The same holds for the \(q_i\).
Writing \(h_0=\rho/M\), the path
\(x,p_i,p_{i-1},y\) has length \(xy\), since
\(xp_i\le xc+cp_i=xy-i h_0\) and the opposite inequality
follows through \(y\). Likewise for \(x,q_j,q_{j-1},y\).
Hence \(D_{ij}=d(p_i,q_j)\) satisfies
\[
 2D_{ij}\le D_{i-1,j}+D_{i,j-1}\quad(i,j>0),\qquad
 D_{i0}=i h_0,\quad D_{0j}=j h_0 .
\]
By induction on \(i+j\),
\[
 D_{ij}^2\le h_0^2((i-j)^2+i+j).
\]
On the axes this is immediate. In the interior the square
of the average is at most the average of the squares, and
\[
 \tfrac12((i-j-1)^2+(i-j+1)^2)+i+j-1=(i-j)^2+i+j .
\]
Thus \(d(c,c')^2=D_{MM}^2\le2\rho^2/M\) for every \(M\).
This proves uniqueness up to distance zero. Together with
Section \ref{avg81} it supplies both ingredients actually
used for convexity in Section \ref{flat80}.

\section{Simultaneous congruences on a finite grid}\label{topic30}
We pass from the planar estimates of Section~\ref{geom78} to congruences at
several primes. A grid of evaluation points permits a single comparison for
all the congruences.

\subsection{From local tensor values to simultaneous congruences}\label{cong83}
We combine the local bounds for the tensor of Section~\ref{type77} at
finitely many primes by a common choice of auxiliary factors.

We reduce \eqref{arith77} to the finite congruence estimate. The symbols \(A_l,B_l,F_l,G\) are those
of Section \ref{type77}, with \(G>0\). Write \(v_l(T)\)
for the minimum entry valuation of a nonzero rational tensor,
normalized by \(v_l(l)=1\).

\paragraph*{\normalfont\itshape Regularization and truncation.}
We pass to powers of a local approximation to obtain the strict inequality
needed in Section~\ref{type77}.

For \(T\ne0\) each decomposition in \(A_l(T)\) contains
a term with \(h_\nu\le v_l(T)\) by the ultrametric inequality.
Consequently
\[
 -v_l(T)\le A_l(T)\le F(T)-v_l(T).
\]
For the upper bound take one summand. Taking all pairwise
products of two decompositions adds their allowed valuations
and multiplies their exponential sums. Hence
\(A_l(T\otimes U)\le A_l(T)+A_l(U)\).
The lower bound on powers is linear because
\(v_l(T^{\otimes n})=nv_l(T)\). Fekete's subadditivity
lemma~\cite{Fekete} gives the limit, and the product inequality
then passes to the limit.
\[
 B_l(T)=\lim_{n\to\infty} A_l(T^{\otimes n})/n,\qquad
 B_l(T\otimes U)\le B_l(T)+B_l(U).
\]
Indeed write \(n=ak+b,\ 0\le b<k\), bound the remainder
by the largest value for \(0\le b<k\) with unit value zero,
take the upper limit, then the infimum over \(k\).
For nonzero integral \(U\) it follows that
\begin{equation}\label{inc83}
 F(T\otimes U)-B_l(T\otimes U)\ge F(T)-B_l(T).
\end{equation}

For a nonzero sum \(R=\sum_\nu T_\nu\) we need the sharper
form of \eqref{sum79},
\[
 F(R)\le G\log\sum_\nu e^{F(T_\nu)/G}.
\]
This follows from \eqref{directexact79} of Proposition~\ref{res:directexact79} with the summand
index on every leg. Here the normalized diagonal of the
full set is \(G\) by Section \ref{flat80}.

Let \(T\) be integral, \(\epsilon>0\). For all sufficiently
large \(n\) take a decomposition of \(T^{\otimes n}\)
with value at most \(n(B_l(T)+\epsilon)\).
For a real \(\eta>0\) put
\[
 b_*=n(F(T)-B_l(T)-\epsilon)-\eta.
\]
If \(b_*\le0\), take \(b=0,\ U=0\). Otherwise set
\(b=\lceil b_*\rceil\) and retain in \(R\) exactly the
terms with \(h_\nu<b_*\). The discarded sum has entry
valuations at least \(b\), so \(R\) is integral at \(l\).
If \(R\ne0\), the sharper sum bound gives
\[
 F(R)\le b_*+G\log\sum_\nu
          \exp((F(T_\nu)-h_\nu)/G)\le nF(T)-\eta .
\]
A common denominator \(d\) of \(R\) can be chosen prime
to \(l\). Choose a nonzero multiple \(M\) of \(d\) congruent
to one modulo \(l^b\). Then \(U=MR\) is integral and has
the same value as \(R\) when nonzero, since multiplication
by a nonzero rational scalar is invertible on a single leg.
In all cases
\begin{equation}\label{approx83}
 b\ge b_*,\qquad T^{\otimes n}\equiv U\pmod{l^b},
 \qquad U\ne0\ \Longrightarrow\ F(U)\le nF(T)-\eta .
\end{equation}
For finitely many primes the same \(n\) works by taking the
largest threshold.

\subsubsection{The finite congruence assertion}\label{sub83part2}
We formulate the congruence estimate on a fixed ordered set of factors for
use in Section~\ref{grid84}.

Let \(E\) be a finite set of primes. Order the nonempty set
of legs and write their letters
as \((a_v,b_v)\in X_v\times Y_v\). Put \(H=\sum_v\log|Y_v|\).
Assume
\begin{equation}\label{orient83}
 |T(a,b)|\le e^h\prod_v p_v(a_v\mid (a_u,b_u)_{u<v}),
 \qquad p_v\ge0,\qquad\sum_{a_v}p_v(a_v\mid\cdot)\le1.
\end{equation}
Fix \(c\in\mathbb R\) and \(\delta>0\). Assume that every flat \(F'\)
with \(F'(T)\ge F(T)-\delta\) satisfies
\[
 F'(T^{[B]};y+z)\ge F'(T;y)+cG(z)
\]
for all duplicates as in \eqref{copy77}. Let \(R\ge1\) be
an integer with \(H\le c+\log R\).
The finite assertion for nonzero integral \(T\) is
\begin{equation}\label{finite83}
 (1-\kappa)\sum_{l\in E} b_l\log l\le h+\log R
\end{equation}
if \(0<\kappa<1,\ \kappa\eta>G H_2(\kappa)\), where
\(H_2(x)=-x\log x-(1-x)\log(1-x)\) with \(0\log0=0\),
and for each
\(l\in E\) there is an integral \(U_l\equiv T\bmod l^{b_l}\)
with \(b_l\ge0\) integral and either \(U_l=0\) or
\(F(U_l)\le F(T)-\eta\).
If all \(U_l=0\), a nonzero entry has absolute value at
least \(\prod_l l^{b_l}\) and at most \(e^h\), proving the
assertion directly.

The other case is the substantive input.
Here \(H_2(\kappa)\le\log2\) by concavity and symmetry.
Thus \(\kappa\eta>G\log4\) suffices for the numerical condition
in \eqref{finite83}. A second expansion of the retained terms
gives the sharper condition involving \(H_2(\kappa)\).

Assume \eqref{finite83}. Suppose \(c=H-j_0,\ j_0\ge0\).
On \(T^{\otimes n}\) multiply the conditional probabilities
over the \(n\) factors. The new parameters are \(nh,nH\).
The duplication inequality holds with \(nc\) and the same
\(\delta\), since \(nF'(T)\ge nF(T)-\delta\ \Longrightarrow\ F'(T)\ge F(T)-\delta\) and duplication commutes with
products. Take \(R_n=\lceil e^{nj_0}\rceil\), so
\(\log R_n\le nj_0+\log2\).
Fix \(\kappa\), choose \(\eta=(G\log4+1)/\kappa\), and use
\eqref{approx83} with \(\epsilon=\kappa\). Then
\[
 (1-\kappa)\sum_{l\in E}(\log l)
 \big(n(F(T)-B_l(T)-\kappa)-\eta\big)
 \le n(h+j_0)+\log2 .
\]
Divide by \(n\), take \(n\to\infty\), then
\(\kappa\downarrow0\). This proves
\begin{equation}\label{joint83}
 \sum_{l\in E}(\log l)(F(T)-B_l(T))\le h+j_0 .
\end{equation}

\paragraph*{\normalfont\itshape Common auxiliary factors.}
Take \(T=X\) in \eqref{arith77} (Section~\ref{sub77part3}).

Order the factors starting with the distinguished factor at \(v\), retaining only its active alphabet as \(Y_v\).
At other legs use trivial \(Y\)'s and put their letters in
the \(X\)'s. For each letter at \(v\) the mass function
\(e^{-h}|X(x)|\) on the remaining letters has sum at most
one.

It factors as in \eqref{orient83} by taking successive
initial segment masses divided by their predecessor, using initial
denominator one and zero for a zero denominator. The first
leg has trivial \(X_v\) and probability one. If there are
no other legs the entry bound suffices. Now \(H=\log|A_v(X)|\),
and \eqref{copy77} gives \(j_0=\eta\) in the notation of
that formula.

For a diagonal on a nonempty subset \(S\) of alphabet size
\(d\), use a free \(Y\)-letter at the first leg of \(S\)
and at every leg outside \(S\). On later legs of \(S\)
use \(X\)-letters forced to equal the first letter.
Thus \(h=0,\ H=(1+|S^c|)\log d\).

For empty \(S\) take
all letters free. Duplication makes one diagonal on
\(S\times B\) and one on \(\{v\}\times B\) for each
\(v\notin S\). The diagonal formula and
\(G(y_S+z)=G(y_S)+G(z)\) give the exact increment \(HG(z)\),
also for empty \(S\) using only the singleton blocks.
The value before duplication is independent of the flat.

Consequently for any auxiliary product \(Z\) from Section
\ref{type77}, \(X\otimes Z\) satisfies \eqref{joint83}
with the original \(h,j_0\). Indeed the conditional probabilities
multiply and the added \(H\) is exactly offset by the added
duplication coefficient. The near-equality condition on a
flat is unchanged. Choose \(Z_l\) independently for \(l\in E\),
and put \(Z=\bigotimes_{l\in E} Z_l\). By \eqref{inc83} with the
integral product over \(E\setminus\{l\}\),
\[
 F(X)+F(Z_l)-B_l(X\otimes Z_l)
 \le F(X)+F(Z)-B_l(X\otimes Z).
\]
Only \(B_l(U)\le F(U)\) for that product \(U\) is needed here.
Multiply by \(\log l\), sum and apply \eqref{joint83} to
\(X\otimes Z\). This yields
\[
 \sum_{l\in E}(\log l)
 \left(F(X)-\big(B_l(X\otimes Z_l)-F(Z_l)\big)\right)
 \le h+j_0 .
\]
In particular the singleton inequality bounds the defining
infimum for \(F_l(X)\) from below. Choose each
\(B_l(X\otimes Z_l)-F(Z_l)<F_l(X)+\epsilon\).
The resulting error is at most \(\epsilon\sum_{l\in E}\log l\),
which tends to zero for fixed \(E\), proving \eqref{arith77}.
Applying the same argument
to the unit tensor with \(h=j_0=0\) gives
\(B_l(Z)=F(Z)\) for every auxiliary product, since the
opposite inequality holds by integrality.

\subsection{The grid argument for the finite congruence bound}\label{grid84}
We reduce the congruence estimate of Section~\ref{cong83} to an interior
inequality and a boundary comparison.

We specify the two construction results
needed in this implication.

\paragraph*{\normalfont\itshape Hypotheses on the distinguished flat.}
We state the two properties of the flat needed for the congruences of
Section~\ref{cong83}.

Let \(\mathcal K\) be a compact family of flats homogeneous
under simultaneous nonnegative dilations of the positions,
in the topology of pointwise evaluation. Suppose \(F\in
\mathcal K\) is minimal for pointwise comparison. For every
test \(T\) and \(\epsilon>0\) there are finitely many tests
\(L_i\) and \(\delta_0>0\) such that the compact neighborhood
\[
 \mathcal K_0=\{F'\in\mathcal K:F'(L_i)\le F(L_i)+\delta_0
                  \text{ for all }i\}
\]
satisfies \(F'(T)>F(T)-\epsilon\).
Indeed each \(F'\) in the compact complementary level set
\(F'(T)\le F(T)-\epsilon\) has some value strictly greater
than that of \(F\). Take a finite subcover using half those
strict gaps and their minimum. More precisely, for a
separating test divide its positions by the larger of one
and their maximum norm.

By homogeneity the gap is divided
by the same number and remains positive. Use the open
half-gap conditions for these normalized tests in the
finite cover, then take \(\delta_0\) to be the smallest of
the resulting half-gaps. For an empty complementary set
use no tests and \(\delta_0=1\).

The first construction hypothesis is the Liouville property. For such a neighborhood and any \(\lambda>0\)
there is \(C_0\) with the following implication. Suppose
\(P\) is a nonzero integral tensor at positions of norm at
most one, with sum of logarithms of active alphabet sizes
at most \(N_0\ge1\), and \(F'(P)\ge v_0\) throughout
\(\mathcal K_0\).

Suppose for arbitrarily large \(n\) there
are integral tensors \(P_l\) and nonnegative integers \(d_l\)
for \(l\in E\) such that
\begin{align*}
 P_l&\equiv P^{\otimes n}\pmod{l^{d_l}},&
 \|P_l\|_\infty&\le e^{H_0 n},&
 P_l\ne0&\ \Longrightarrow\ F(P_l)\le s_0 n,\\
 \|P^{\otimes n}\|_\infty e^{C_0N_0 n}
 &\le\prod_{l\in E} l^{d_l}.
\end{align*}
Here \(H_0\) and the finite set of primes \(E\) are fixed
as \(n\) varies. Then
\begin{equation}\label{liou84}
 v_0-\lambda N_0\le\max(s_0,0).
\end{equation}
We may increase \(C_0\) to be nonnegative.

\paragraph*{\normalfont\itshape Interior and boundary.}
Use the notation of \eqref{finite83} (Section~\ref{sub83part2}), with
\(d\ge1\) legs ordered \(1,\ldots,d\), positions \(y_v\), and letters
\((a_v,b_v)\in X_v\times Y_v\). For \(m\ge1\) put
\[
 \mathcal T=\{0,\ldots,m\}^d,\quad B=(m+1)^d,\quad
 \mathcal Q=\{0,\ldots,m-1\}^d,\qquad
 t(q,v)=q+{\bf1}-e_v .
\]
At \(t\in\mathcal T\) place a copy of \(T\) translated
by \(\sum_u t_u y_u\). For fixed \(q\in\mathcal Q\) all
the legs \((t(q,v),v)\) are at the same position
\(\sum_u(q_u+1)y_u\). Call this collection a node.
The nodes are disjoint by injectivity for each \(v\).
The remaining legs form the boundary \(\partial\), at
positions \(p_{tv}=\sum_u t_u y_u+y_v\), with
\[
 1\le|\partial|=d((m+1)^d-m^d)\le d^2 B/(m+1).
\]

Take \(\nu\) parallel copies. At each node \(q\) sum over
\(z_q\in((\prod_v X_v)\times[R])^\nu\), with a multiplier
\(\theta_q(z_q)\in\{0,1\}\), setting the \(Y\)-letters
equal to an arbitrary function \(u_q(z_q)\in(\prod_vY_v)^\nu\).
The \(X\)-letters are read directly from \(z_q\). Write \(A\)
for the resulting boundary tensor, explicitly
\[
 A(x)=\sum_{(z_q)}\prod_q\theta_q(z_q)
       \prod_{t\in\mathcal T}\prod_{i=1}^\nu
        T((a_{tvi},b_{tvi})_{v=1}^d),
\]
where the boundary letters are \(x\). This is integral.

\begin{lemma}[Height of the boundary tensor]\label{res:height84}
The integral tensor \(A\) constructed above satisfies
\begin{equation}\label{height84}
 \|A\|_\infty\le e^{\nu B(h+\log R)} .
\end{equation}
\end{lemma}
\begin{proof}
Fix the auxiliary \([R]\)-indices and drop the multipliers
after taking absolute values. In \eqref{orient83} each
earlier leg \(u<v\) at the site \(t(q,v)\) is on the
boundary or is at \(q'=q+e_u-e_v\). In the second case
\(\sum_i i q'_i<\sum_i i q_i\). Hence all conditional
probabilities for the current node depend only on earlier
nodes in this order and on their own \(X\)-letter.

Bound the boundary probabilities by one. In reverse order the
one-letter bounds sum to at most one at each node. Thus
\[
 |A(x)|\le e^{\nu Bh}R^{\nu|\mathcal Q|}
 =e^{\nu Bh}R^{\nu m^d}\le e^{\nu B(h+\log R)},
\]
which gives \eqref{height84}.
\end{proof}

The second construction hypothesis is that under the duplication condition
of Section \ref{cong83} and \(H\le c+\log R\), for every
flat \(F'\) satisfying that condition and every \(\epsilon'>0\)
there are \(\nu\ge1\) and a nonzero such \(A\) with
\begin{equation}\label{boundary84}
 F'(A;p)\ge\nu(BF'(T;y)-\epsilon').
\end{equation}
Products of boundary tensors are again of this form by
concatenating the arrays, applying the functions on their
respective blocks and multiplying the indicators.

\paragraph*{\normalfont\itshape Approximating the boundary tensor.}
We estimate the contribution of the outer cells separately from the
congruence construction of Section~\ref{cong83}.

Put
\[
 f=F(T;y),\qquad G=G(y),\qquad G_\partial=G(p).
\]

Fix \(l\), write \(T=U_l+E_l\), and expand the grid of
\(k\) parallel copies. Retain the terms having at least
\(\kappa kB\) factors \(U_l\). The omitted terms have at
least \(\lfloor(1-\kappa)kB\rfloor\) factors \(E_l\).
After the same node sums the retained tensor is therefore
congruent to the original one modulo
\(l^{b_l\lfloor(1-\kappa)kB\rfloor}\).
Its entries have size at most
\[
 (R\prod_v|X_v|)^{km^d}
 (2\max(1,\|U_l\|_\infty,\|E_l\|_\infty))^{kB}.
\]
This bound needs no control on the functions \(u_q\).

For the value estimate expand each remaining \(E_l\)
back into \(T-U_l\) before the node contractions. Number
the \(kB\) factors and put \(a=\lceil\kappa kB\rceil\).
A term with \(U_l\) on precisely the set \(I\) and \(T\)
elsewhere now has coefficient
\[
 c_{|I|}=\sum_{j=a}^{|I|}(-1)^{|I|-j}\binom{|I|}{j}.
\]
Indeed its original set of \(U_l\)-factors must be a subset
of \(I\) of size \(j\ge a\). All remaining members of
\(I\) contribute the minus sign. This is an identity of
integral tensors, so the congruence and height bound proved
in the first expansion are unchanged.

Group by the number \(i_t\) of \(U_l\)'s at each site.
For a given count vector put \(r=\sum_t i_t\ge a\) and
\(x=r/(kB)\). The scalar \(c_r\) is common to this group.
Discard zero sums. Multiplication by a nonzero rational
scalar preserves the value. Apart from this scalar the group
is the product of the site sums.

At each site use
\eqref{sum79} on the \(\binom{k}{i_t}\) choices, each
of value at most \(kf-i_t\eta\) by translation invariance
and additivity. Their product over the sites has value at most
\[
 kB f-r\eta+G\sum_t\log\binom{k}{i_t}
 \le kB\big(f-x\eta+G H_2(x)\big).
\]
Indeed \(\prod_t\binom{k}{i_t}\le\binom{kB}{r}\) by counting
subsets. For \(x<1\) use
\(\binom{kB}{r}x^r(1-x)^{kB-r}\le1\), and for \(x=1\)
the binomial coefficient is one. Concavity and \(H_2(0)=0\)
give \(H_2(x)\le(x/\kappa)H_2(\kappa)\). Thus
\[
 x\eta-GH_2(x)\ge
 \frac{x}{\kappa}\big(\kappa\eta-GH_2(\kappa)\big)
 \ge \kappa\eta-GH_2(\kappa)>0 .
\]
At a node the summation
with the specified functions and indicators is a single
linear functional on the grouped space at that position.
It cannot increase the value. At most \((k+1)^B\) count
vectors occur. Thus the nonzero retained tensor has value
at most
\begin{equation}\label{retain84}
 kB(f+G H_2(\kappa)-\kappa\eta)+G_\partial B\log(k+1).
\end{equation}
Grouping by sites before contraction keeps \(G_\partial\)
out of the term linear in \(k\).

\paragraph*{\normalfont\itshape Choice of parameters and contradiction.}
We fix the geometric parameters before taking the powers in
Section~\ref{cong83}.

Suppose some \(U_l\ne0\), so \(f\ge\eta\). Write
\[
 \Sigma=\sum_l b_l\log l,\quad
 \gamma=(1-\kappa)\Sigma-h-\log R,\quad
 D=1+\sum_v |y_v|,\quad C_1=1+\sum_v\log|X_v\times Y_v|.
\]
All prime sums here are over \(E\). Assume \(\gamma>0\).
Choose \(0<\epsilon\le\delta\) with
\(8\epsilon\le\kappa\eta-G H_2(\kappa)\).
Take \(\mathcal K_0\) as above for \(T,\epsilon\).
Apply the Liouville property with
\(\lambda=\epsilon/(d^2 D C_1)\), obtaining \(C_0\).
Only now choose \(m\) large enough that
\[
 (m+1)\gamma\ge C_0 d^2 C_1+\Sigma .
\]
For each \(F'\in\mathcal K_0\) use \eqref{boundary84}
with \(\epsilon'=\epsilon/2\) to get a strict bound
\(F'(A;p)>\nu B(f-2\epsilon)\).
By continuity in the flat and compactness take finitely
many such choices, say \(r\) of them. Raise each to a
suitable tensor power to use a common multiple \(\nu\)
of their exponents, large enough that
\[
 r\le\nu,\qquad G_\partial\log(k+1)\le\epsilon k
                        \quad(k\ge\nu).
\]
Let \(P\) be the direct sum of the \(r\) resulting tensors
at positions \(tp\), where \(t=1/((m+1)D)\).
These positions have norm at most one. Restriction to
one block and homogeneity yield
\[
 v_0=t\nu B(f-2\epsilon)\le F'(P)\quad(F'\in\mathcal K_0).
\]
The logarithm of the alphabet size at \((s,v)\in\partial\)
is \(\log r+\nu\log|X_v\times Y_v|\le\nu C_1\).
Use \(N_0=|\partial|\nu C_1\), so
\(\lambda N_0\le t\nu B\epsilon\).

In \(P^{\otimes n}\) each of the \(r^n\) direct summands
is a grid with \(k=n\nu\). Apply \eqref{retain84} separately
and take the direct sum of the retained tensors. This gives
integral \(P_l\) with \(d_l=b_l\lfloor(1-\kappa)n\nu B\rfloor\)
and an entry bound \(e^{H_0n}\) for fixed \(H_0\).
Indeed the blocks have disjoint supports, and all entries
outside them vanish in both tensors. The preceding height
estimate therefore gives, for \(E\ne\varnothing\),
\[
 H_0=\nu m^d\log\Bigl(R\prod_v|X_v|\Bigr)
 +\nu B\log\Bigl(2\max_{l\in E}
       \{1,\|U_l\|_\infty,\|E_l\|_\infty\}\Bigr).
\]
For the value, the \(r^n\) blocks contribute at most
\(tG_\partial\log(r^n)=ntG_\partial\log r\) beyond their maximum.
By \eqref{sum79} and homogeneity, the nonzero values are
at most \(n s_0\), where
\[
 s_0=t\{\nu B(f+G H_2(\kappa)-\kappa\eta+\epsilon)
                  +G_\partial\log r\}
 \le t\nu B(f-6\epsilon).
\]
Finally \(\nu B\gamma\ge C_0N_0+\Sigma\) by the choice of
\(m\) and \(B\ge m+1\). Applying Lemma~\ref{res:height84} to the original boundary blocks gives
\begin{align*}
 \log\|P^{\otimes n}\|_\infty+C_0N_0 n
 &\le n\nu B(h+\log R)+C_0N_0n\\
 &\le (1-\kappa)n\nu B\Sigma-\Sigma
 \le\sum_l d_l\log l .
\end{align*}
Equation \eqref{liou84} now implies
\(t\nu B(f-3\epsilon)\le\max(s_0,0)\), impossible since
\(f\ge\eta\ge8\epsilon\). This proves \eqref{finite83}
under the two construction hypotheses.

\section{Contraction at the nodes of a tensor}\label{topic31}
The boundary estimate in Section~\ref{grid84} reduces to a contraction at
each node. We vary the positions of the common variables and compare the
contracted tensor with a tensor power.

\subsection{Reduction of the boundary estimate to contraction at nodes}\label{node85}
We express the boundary term of Section~\ref{grid84} as a supremum over
rational contractions.

We distinguish making both letters
visible from summing over the first with the second
prescribed as a function of it.

\subsubsection{An abstract tensor with nodes}\label{sub85part1}
We separate the ordinary tensor factors of Section~\ref{grid84} from those
that are contracted.

Let \(D(z,w;x)\ne0\) have ordinary legs at \(p_v\)
and nodes indexed by \(b\in\mathcal B\), with letters
\(z_b\in Z,\ w_b\in W\). For finite nonempty lists \(P_b\)
of points let \(D[P]\) have additional ordinary legs at the
points of \(P_b\), each recording the same pair \((z_b,w_b)\).
Its entry is zero on inconsistent copies and \(D(z,w;x)\)
otherwise. Let
\[
 C_{u,\theta}(D)(x)=\sum_z\left(\prod_b\theta_b(z_b)\right)
                         D(z,(u_b(z_b))_b;x).
\]
For the \(n\)-th power the node alphabets are \(Z^n,W^n\).
The contraction assertion used here is that
\begin{equation}\label{show85}
 F(D[P])\ge s+\sum_b G(P_b)\log|W|
                      \quad\text{for all lists }P_b
\end{equation}
implies, for every \(\epsilon>0\), the existence of
\(n\ge1,\ u,\theta\) with
\begin{equation}\label{hide85}
 \theta_b\in\{0,1\}^{Z^n},\quad
 C_{u,\theta}(D^{\otimes n})\ne0,\qquad
 F(C_{u,\theta}(D^{\otimes n}))\ge n(s-\epsilon).
\end{equation}
If \(G(p)=0\) all ordinary positions coincide and placing
all copies there gives \(s\le0\). Single out any nonzero
entry with singleton indicators and constant functions.
The same choice works if \(s\le0\) in general.

\paragraph*{\normalfont\itshape The hypothesis for the grid.}
For Section \ref{grid84} let \(D\) be the grid product
before summation, \(Z=(\prod_v X_v)\times[R]\),
\(W=\prod_vY_v,\ \mathcal B=\mathcal Q\).

The extra index in \([R]\) is ignored by \(D\).
Thus \(D\ne0\) by repeating a nonzero entry of \(T\).
Use the flat \(F'\) of \eqref{boundary84}. Let
\(\mathcal A=\prod_q P_q\), with repeated points distinguished
by their indices. For each site \(t\) form \(T^{[\mathcal A]}\).
Position its leg \((v,\alpha)\) at
\[
 p^t_{v,\alpha}=
 \begin{cases}
 \alpha_q & t=t(q,v),\\
 \sum_u t_u y_u+y_v & (t,v)\in\partial .
 \end{cases}
\]
Here \(\alpha_q\) denotes the point of the selected index.

\begin{lemma}[Separating the duplicated sites]\label{res:split85}
For the lists and duplicated tensors above,
\begin{equation}\label{split85}
 F'(D[P])\ge \sum_t F'(T^{[\mathcal A]};p^t)
                          +\sum_q G(P_q)\log R.
\end{equation}
\end{lemma}
\begin{proof}
At each copy of node \(q\), separate its tuple into
the letters belonging to the \(d\) sites and the spare
index. Copy each site letter locally to every \(\alpha\)
choosing this index of \(P_q\). Copy a boundary letter at
its original position to every \(\alpha\).

Every node copy
is used since the other lists are nonempty. The consistency
conditions give exactly the product of the duplicated site
tensors and one diagonal of size \(R\) on each \(P_q\).
All operations are local linear maps after grouping
coincident positions.
\end{proof}

Put \(r_q=\sum_u(q_u+1)y_u\). For fixed \(v,\alpha\),
subtract the site translations and average over \(t\).
Each \(q\) occurs exactly once in the interior for this \(v\),
so
\[
 \frac1B\sum_t\left(p^t_{v,\alpha}-\sum_u t_u y_u\right)
 =y_v+k_\alpha,\qquad
 k_\alpha=\frac1B\sum_q(\alpha_q-r_q).
\]
The set of shifts is a translated and scaled Minkowski sum,
so \(BG(k)=\sum_qG(P_q)\). By convexity, translation invariance
and the duplication hypothesis,
\[
 \sum_t F'(T^{[\mathcal A]};p^t)
 \ge B F'(T^{[\mathcal A]};y+k)
 \ge B F'(T;y)+c\sum_qG(P_q).
\]
Substitution in \eqref{split85} of Lemma~\ref{res:split85} proves \eqref{show85} with
\(s=B F'(T;y)\), since \(c+\log R\ge\log|W|\).
The conclusion \eqref{hide85} is precisely
\eqref{boundary84}.

\paragraph*{\normalfont\itshape Removing rational multipliers.}
In proving \eqref{hide85} (Section~\ref{sub85part1}) we may allow rational
multipliers and an arbitrarily small further error.

Indeed let \(A\ne0\)
be such a contraction at power \(n\). In \(A^{\otimes k}\)
group the \(k\) input letters of each node by their counts
\(N_{b,z}\), \(z\in Z^n\). Each group is a contraction at
power \(nk\) with the indicator of these counts, multiplied
by the scalar \(\prod_{b,z}\theta_b(z)^{N_{b,z}}\).

Use \(u_b\) on successive blocks of length \(n\).
There are at most \((k+1)^{|\mathcal B||Z|^n}\) groups.
By \eqref{sum79} some nonzero group after removing its scalar
has value at least
\[
 k F(A)-G(p)|\mathcal B||Z|^n\log(k+1).
\]
Divide by \(nk\) and let \(k\) grow with \(n\) fixed.

\paragraph*{\normalfont\itshape An extremal value on lists.}
We optimize over the positions of the additional variables in
Section~\ref{node85}.

For finite nonempty lists \(P_b\subset K=\operatorname{conv}\{p_v\}\)
allow auxiliary alphabets \(M_b\) and put a common index
\(i_b\in M_b\) at all the points of \(P_b\). The slice of
the resulting tensor \(A\) at consistent indices is
\[
 A_i(x)=\sum_z\prod_b\theta_b(i_b,z_b)\,
         D^{\otimes n}(z,(u_b(i_b,z_b))_b;x).
\]
Define
\begin{equation}\label{cap85}
 E(P)=\sup_{n,M,u,\theta,\ A\ne0}
      \frac{F(A)-\sum_b G(P_b)\log|M_b|}{n}.
\end{equation}

\begin{lemma}[Dependence on the convex hulls]\label{res:cap85}
The value in \eqref{cap85} depends only on the convex hull of
each list and satisfies \(0\le E(P)\le F(D[P])\).
\end{lemma}
\begin{proof}
All multipliers here may be rational. The lower bound follows
by the singleton choice. It is bounded above by \(F(D[P])\)
because the visible copy of \((z_b,w_b)\) at each point,
together with an independent diagonal \(i_b\), permits the
test \(w_b=u_b(i_b,z_b)\) and multiplication by \(\theta_b\)
at one copy, followed by summation of the old letters at
all copies.

The upper bound for a common variable shows that \(E(P)\) decreases
under enlargement of any list. In particular adding points
in its convex hull leaves it unchanged for each fixed choice
of tensor, by convexity and by deletion of copies. Thus
\(E(P)\) depends only on the convex hulls.
\end{proof}

If each \(P_b\) contains all \(p_v\) and lies in \(K\),
\(E(P)\) equals the supremum of the normalized values of
the ordinary contractions. By Lemma~\ref{res:cap85} it suffices to take the lists of original points. Expand by the indices
\(i_b\). Each term is a contraction times a simple tensor,
and \eqref{sum79} contributes at most \(G(p)\sum_b\log|M_b|\),
exactly the subtraction in \eqref{cap85}. The reverse
inequality uses singleton alphabets.

For nonempty compact convex \(K_b\subset K\) let
\(E((K_b)_b)\) be the infimum of \(E(P)\) over finite
nonempty \(P_b\subset K_b\). The following compactness
observation will be useful. If \(K^{(n)}_b\to K_b\) in
Hausdorff distance, the fixed-tensor continuity argument
alone gives lower semicontinuity for fixed finite lists.
To pass to varying cardinalities one needs uniform control
on the value of adjoining points. We give that control
separately below.

\subsection{A variational formula for contractions}\label{dual86}
We compute the supremum of Section~\ref{node85} by varying the positions at
which the common variables are recorded.

We give a version of the extension argument for the values of \eqref{cap85}.
Let \(K=\operatorname{conv}\{p_v\}\), \(G_0=G(K)>0\).
The ordinary functional \(F\) is restricted to positions
in \(K\). We allow extra names \(J\) at which all ordinary
legs are to be contracted before evaluating the result.

\paragraph*{\normalfont\itshape Extension with nodes.}
A test now has ordinary legs at points in \(K\sqcup J\)
and node variables \((z_b,w_b)\). Products pair the two
input alphabets and the two output alphabets separately
at each node. A reduction to an ordinary tensor on \(K\)
consists of a contraction \(C_{u,\theta}\) with rational
weights as in Section \ref{node85} and an arbitrary covector
at each extra name after grouping all its legs.

The order
does not matter by finite summation. An ordinary tensor is
viewed as a test with singleton node alphabets.

Let \(\mathcal L\) be a collection of pairs \((U,a)\)
of nonzero tests and real values, containing the unit with
value zero and closed under products with addition of values.
Suppose every nonzero reduction of each \(U\) has value
at most \(a\). There is then a function \(\Psi\) on tests
with the following properties.
\begin{enumerate}
\item It equals \(F\) on ordinary tests on \(K\), is zero
on zero tests, is nonnegative, and is additive on products
of nonzero tests. It respects grouping at equal names and
is monotone under local linear maps on ordinary legs.
\item At node \(b\) one may replace the old input \(z\)
by \(z'=f_b(z)\), summing over its preimages, and substitute
\(w=k_b(z,w')\) with rational weight \(c_b(z,w')\).
Such a change cannot increase the value. In particular
one can select a single pair of letters or contract a node.
\item On tensors with the same alphabets the function
\(\exp(\Psi/G_0)\), assigned value zero at the zero tensor,
is subadditive. On ordinary tensors throughout \(K\sqcup J\)
the logarithmic tensor laws of Section \ref{label79} hold.
Finally \(\Psi(U)\le a\) for every listed pair.
\end{enumerate}

To prove this, let \(\phi=\exp(F/G_0)\) with zero convention.
It is subadditive by Section \ref{avg81} since any finite
set of old positions has diagonal value at most \(G_0\).
Define
\[
 P(X)=\sup_{(U,a)\in\mathcal L,\ C}
       e^{-a/G_0}\phi(C(X\otimes U)),
\]
where \(C\) ranges over reductions of the product.
Then \(P(1)=1\). For any nonzero \(X\), \(P(X)\ge1\)
by selecting a nonzero entry using the unit auxiliary test.
To bound \(P(X)\) above, expand \(X\) in elementary entries.
For a single fixed entry, the old node input in \(X\)
is fixed.

The prescribed output of the joint contraction
must match the fixed output there. Enforce this by a zero
multiplier on the other inputs of \(U\). The remaining
component of the prescribed output is a function of the
input of \(U\) alone. Similarly, evaluating the covectors
on fixed extra letters of \(X\) leaves covectors on \(U\).

The ordinary old factors of the entry are simple.
Thus each entry contributes at most one to the normalized
bound, and \(P(X)\le\#\operatorname{supp}X\).

Subadditivity follows by keeping the same reduction and
auxiliary tensor for both summands. The node operation
in item 2 can be absorbed in a reduction. In a product
with an auxiliary input \(\zeta\), first use
\((f_b(z),\zeta)\) in the prescribed output function,
then apply \(k_b\) to the first output and multiply the
weight by \(c_b\).

This gives a permitted function of
\((z,\zeta)\). Local maps at extra names are absorbed into
the covectors. Those at old names act on the resulting
ordinary tensor. As in \eqref{stab81},
\[
 P(X\otimes U)\le e^{a/G_0}P(X),\qquad
 P(X\otimes S)=P(X)\phi(S)
\]
for listed \(U\) and ordinary old \(S\), respectively.
Take all normalized functions satisfying these properties
and the entry bound. The compact convex argument of Section
\ref{avg81} applies to this family. Indeed normalized
translation by any nonzero test preserves the listed
inequalities. It preserves the entry bound because each
individual elementary entry times the translating test
is obtained from it by local maps and node operations
using fixed new letters.

Subadditivity gives the bound
for their sum. The common fixed point is multiplicative.
Its \(G_0\)-scaled logarithm is \(\Psi\), with the ordinary
sum law obtained by the diagonal block argument of
Section \ref{avg81}. This proves the extension assertion.

\paragraph*{\normalfont\itshape Values of a variable at a node.}
We compute the effect of adjoining a single variable before contracting as
in Section~\ref{node85}.

Let \(I_b(P)\) denote the \(\Psi\)-value divided by \(\log2\)
of a free binary input at \(b\), recorded at all ordinary
positions of the nonempty list \(P\), with no other data.
The corresponding value for \(M\) letters is
\(I_b(P)\log M\) by the power comparison. Contracting the
node by summation gives the ordinary diagonal. Thus
\[
 I_b(P)\ge g(P),\qquad
 I_b(P\cup Q)-I_b(P)\le g(P\cup Q)-g(P),
\]
where \(g\) is the normalized ordinary diagonal of the
extension. For the second inequality use the interpolation
proof of Section \ref{label79} at the ordinary copies,
which already determine the common input. Polynomial
specialization is valid with nodes, since after taking
powers the subadditive exponential law contributes at most
\(G_0\log(nD+1)\).

Deleting copies shows monotonicity.
Moving a recorded letter contributes at most its log size times
the ordinary distance by the two-point diagonal contraction.
In particular on \(K\), \(I_b\) is unchanged by taking
the convex hull in the sense of adding finitely many
points inside it.

For \(J=\varnothing\) let \(\mathcal P\) be the family
of extensions with properties 1--3 except the listed
bounds. This family is compact. Indeed expanding a test
in elementary entries and using subadditivity gives the
uniform interval \([0,G_0\log\#\operatorname{supp}X]\)
for each nonzero test, and all the laws are closed in
the product topology. For finite lists \(P_b\subset K\)
one has
\begin{equation}\label{dual86eq}
 E(P)=\min\{\Psi(D):\Psi\in\mathcal P,\
                  I_b(P_b)=G(P_b)\ \text{for every }b\}.
\end{equation}
For the lower bound on \(\Psi(D)\), tensor \(D^{\otimes n}\)
with the free node common variables of sizes \(|M_b|\) and contract
using \(u_b,\theta_b\) from \eqref{cap85}. This contributes at
most \(n\Psi(D)+\sum_b G(P_b)\log|M_b|\).
Conversely list precisely these products, allowing arbitrary
\(n\ge0\) and alphabet sizes, with value
\(nE(P)+\sum_bG(P_b)\log|M_b|\).

For \(n>0\) the
reduction bound is the definition of \(E(P)\). When \(n=0\)
the reduction is a product of diagonals with weights on
their letters, a local restriction of the unweighted product.
The extension assertion gives the required upper bound at
\(n=1\) with singleton common variables and equality on each binary
common variable at \(n=0\).

\paragraph*{\normalfont\itshape Passage to compact convex sets.}
We extend the variational problem of Section~\ref{node85} from finite lists
to their convex hulls.

For a tuple \(L=(L_b)_b\) of nonempty compact convex
subsets of \(K\), set
\[
 I_b(L_b)=\sup_{P\subset L_b,\ P\ {\rm finite,\ nonempty}} I_b(P).
\]
For any such \(P\),
\[
 0\le I_b(L_b)-I_b(P)\le G(L_b)-G(P).
\]
Indeed enlarge \(P\) by any other finite list and use the
second common variable inequality. The same estimate applies to
\(G\), defined by the support integral for compact sets.
Finite nets approximate it, since a Hausdorff error \(r\)
changes each support function by at most \(r\), hence
the integral by at most \(\pi r\). In fact for compact convex \(A\subset B\subset K\)
we have
\[
 0\le I_b(B)-I_b(A)\le G(B)-G(A).
\]
Indeed take a finite \(r\)-net \(P\subset A\).
For every finite nonempty \(Q\subset B\),
\[
 I_b(Q)\le I_b(P\cup Q)
 \le I_b(A)+G(B)-G(P).
\]
Take the supremum over \(Q\), then let \(r\downarrow0\).
For arbitrary \(A,B\) apply this result twice with
\(C=\operatorname{conv}(A\cup B)\). Since \(h_C\) is the
maximum of their support functions, we obtain
\begin{equation}\label{net86}
 |I_b(A)-I_b(B)|
 \le\max\{G(C)-G(A),G(C)-G(B)\}
 \le\pi d_{\rm H}(A,B)
\end{equation}
uniformly over \(\mathcal P\). For fixed \(A\), the
functions \(\Psi\mapsto I_b^\Psi(P)\) on finite
\(r\)-nets in \(A\) are continuous evaluations and
approximate \(I_b^\Psi(A)\) within \(\pi r\).
This proves continuity in \(\Psi\), and \eqref{net86}
then gives joint continuity, including for convergent nets.

It follows that \eqref{dual86eq} holds with \(L\) in place
of \(P\). For one direction take minimizers on increasingly
fine finite nets with values approaching the infimum,
adjoining nets to near minimizers by monotonicity. A cluster
point has the desired equalities by joint continuity.

For the converse take any \(\Psi\) with \(I_b(L_b)=G(L_b)\).
Choose \(c_b\) in the relative interior of \(L_b\).
For \(0<\tau<1\) there is a finite \(P_b\subset L_b\)
whose convex hull contains
\((1-\tau)L_b+\tau c_b\). Indeed if a relative ball of
radius \(r>0\) about \(c_b\) lies in \(L_b\), an
\(r\tau/2\)-net has support function at least that of the
contracted set in every unit direction parallel to the
affine hull. Separation gives the inclusion. For a singleton
use the singleton itself.

Take finite nets \(S_b\) of \(L_b\) and put
\(Q_b=(1-\tau)S_b+\tau c_b\).
Given the data in \eqref{cap85} on \(Q\), place the same
recorded indices first at \(S_b\), then at \(c_b\).
Convexity bounds the value at \(Q\) by the corresponding
weighted average. The first value is at most
\(n\Psi(D)+\sum_b G(L_b)\log|M_b|\). The second is at
most \(n C_*\), \(C_*=F(D[(\{c_b\})_b])\), by the
visible tensor bound at singletons. Thus the extension
argument with these enlarged values gives \(\Psi_S\) with
\[
 \Psi_S(D)\le(1-\tau)\Psi(D)+\tau C_*,
 \qquad I_b^{\Psi_S}(Q_b)\le(1-\tau)G(L_b).
\]
For \(n=0\) this value is allowed since
\(G(Q_b)\le(1-\tau)G(L_b)\). Take a cluster point as
the net radii tend to zero. Joint continuity gives equality
of its common variable values with \(G\) on the contracted sets.
Write \(\Psi_*\) for this limit and \(L_b^\tau=(1-\tau)L_b+\tau c_b\).
Since \(L_b^\tau\subset\operatorname{conv}P_b\), the common variable
inequality gives
\[
 0\le I_b^{\Psi_*}(\operatorname{conv}P_b)-G(P_b)
 \le I_b^{\Psi_*}(L_b^\tau)-G(L_b^\tau)=0.
\] Thus
\(E(L)\le E(P)\le(1-\tau)\Psi(D)+\tau C_*\).
Letting \(\tau\downarrow0\) proves the converse without
an alphabet bound.

In particular \(E(L)\) is lower semicontinuous. Along
a converging family take a cluster point of minimizers
realizing the lower limit and use joint continuity of
the constraints. The space of tuples \(L\) is compact.
Indeed the distance functions on the compact \(K\) are
uniformly bounded and \(1\)-Lipschitz.

A uniformly convergent
subsequence has limit the distance to its zero set, by
taking limits of nearest points. The zero set is nonempty
and convex by passage to the limit. Uniform distance
convergence is Hausdorff convergence. Hence among minimizers
of \(E\) we can choose one minimizing \(\sum_b G(L_b)\).

\subsection{Deleting small groups of recorded positions}\label{geo87}
We estimate the decrease in the functional of Section~\ref{dual86} when a
group of positions is removed.

\begin{inputclaim}[Finite configurations with controlled displacement]\label{res:move87}
Fix \(\epsilon>0\) and a tuple \(L\)
as in Section~\ref{dual86}. There exists \(\gamma_0=\gamma_0(L,\epsilon)>0\)
such that any prescribed
finite subsets of the \(L_b\) can be enlarged to finite
nonempty \(P_b\subset L_b\) with the following properties.

For nonsingleton \(L_b\) some points of \(P_b\) are marked,
in disjoint groups \(H_i\), \(b(i)=b\). Write \(P_b^*\)
for their union and \(P_b^0\) for the unmarked points.
If \(|L_b|=1\), put \(P_b^*=P_b^0=P_b\) and use no groups.
Then
\[
 P_b^*,P_b^0\ne\varnothing,\qquad
 G(P_b^*)\ge G(P_b)-\epsilon,\qquad \sum_i G(H_i)\le\epsilon.
\]
For each group there are directed segments \(j\) from
\(p_j\in H_i\) to \(y_j\in P_{b(i)}\setminus H_i\),
of lengths \(d_j>0\) and weights \(\gamma_j\ge0\).
Write \(i(j)=i,\ b(j)=b(i)\). Every marked point occurs
as a source. With \(b=b(i)\) we have
\begin{equation}\label{del87}
 \Gamma_i=\sum_{i(j)=i}\gamma_j
          =G(P_b)-G(P_b\setminus H_i)\ge\gamma_0 .
\end{equation}
For \(0\le t_j\le1\) set \(p_j(t)=(1-t_j)p_j+t_jy_j\),
\(P_b(t)=P_b^0\cup\{p_j(t):b(j)=b\}\). Then for all \(t\),
\begin{equation}\label{move87}
 0\le G(P_b)-G(P_b(t))\le\sum_{b(j)=b}t_j\gamma_j .
\end{equation}
\end{inputclaim}
\begin{proof}
Put
\[
 u_\alpha=(\cos\alpha,\sin\alpha),\qquad
 h_S(\alpha)=\max_{x\in S}x\cdot u_\alpha,\qquad
 G(S)=\frac12\int_0^{2\pi}h_S(\alpha)\,d\alpha .
\]
If \(L_b=\{x\}\), take \(P_b=P_b^*=P_b^0=\{x\}\) even when
the prescribed subset is empty. Then \(G(P_b(t))=G(P_b)=0\).
For a nonsingleton \(L_b\) choose finitely many distinct
exposed points \(x_i\) with
\(G(\{x_i:b(i)=b\})\ge G(L_b)-\epsilon\).
Indeed directions with a unique maximizing point are dense.
On the chart \((1,t)\) let \(\phi(t)=\max_{x\in L_b}(x_1+tx_2)\).
At a differentiability point of this convex function,
\[
 x\in L_b,\quad x_1+tx_2=\phi(t)\quad\Longrightarrow\quad
 x_2=\phi'(t),\quad x_1=\phi(t)-t\phi'(t).
\]
The exceptional
points are countable since the open intervals between
left and right slopes are disjoint. Use also the opposite
chart and interchanged coordinates. Taking a finite
\(\delta\)-net of such directions approximates the support
function uniformly within \(2\delta\max_{x\in K}|x|\)
by the triangle inequality.

Choose a relative interior point at each nonsingleton.
Take a common \(r>0\) so the balls about the chosen \(x_i\)
at each node are disjoint, miss this interior point and
satisfy \(\pi r\#\{i\}\le\epsilon\). Include all these
points and the prescribed points in \(P_b\), and take
\(H_i=P_b\cap B(x_i,r)\). Monotonicity gives both asserted
perimeter estimates. For each \(i\), in the exposing
direction the projection of \(x_i\) strictly exceeds
the support of the compact \(L_b\setminus B(x_i,r)\).
Thus
\[
 \tfrac12\int_0^{2\pi}
 (x_i\cdot u_\alpha-h_{L_b\setminus B(x_i,r)}(\alpha))_+
 \,d\alpha>0 .
\]
More explicitly let \(\delta_i>0\) be the gap at the
exposing direction and \(D=\operatorname{diam}K>0\).
The gap is the minimum over \(y\in L_b\setminus B(x_i,r)\)
of \((x_i-y)\cdot u_\alpha\), hence changes by at most
\(D|t|\) on rotating by \(t\). Integration of
\((\delta_i-D|t|)_+\) over \(|t|\le\delta_i/D\le1\)
gives a lower bound \(\delta_i^2/(2D)\) for the displayed
half-integral. The minimum of these lower bounds is a
permissible \(\gamma_0\) in \eqref{del87}, independently
of the prescribed points. Use \(1\) if there are no groups.

Take all ordered pairs from \(H_i\) to its complement in
\(P_b\). Fix an ordering to break ties. At each direction
choose a maximizer on \(P_b\). When it is marked, pair
it with a maximizer on the complement of its group.
For the measurable set \(A_j\) of directions choosing
pair \(j\), put
\[
 \gamma_j=\tfrac12\int_{A_j}(p_j-y_j)\cdot u_\alpha\,d\alpha .
\]
The integrand is nonnegative. Outside the directions
choosing group \(i\), deleting it does not lower the
support. On its directions the loss is precisely the
integrand. This proves \eqref{del87}. On \(A_j\) the moved
support is at least \(p_j(t)\cdot u_\alpha\). Outside \(\bigcup_j A_j\)
the chosen maximizer is unmarked and remains fixed. Since all moved
points stay in the convex hull,
\[
 0\le h_{P_b}(\alpha)-h_{P_b(t)}(\alpha)
 \le\sum_{b(j)=b}\mathbf1_{A_j}(\alpha)t_j(p_j-y_j)\cdot u_\alpha .
\]
Integration gives \eqref{move87}.
\end{proof}

\subsection{Constructing the action on the marked positions}\label{act88}
By marking the positions selected in Section~\ref{geo87}, we construct the
simultaneous action needed in Section~\ref{node85}.

We give the estimate, using the extension of
Section \ref{dual86}. Keep the configuration of Section
\ref{geo87}. Suppose \(\kappa\ge0\) and
\begin{equation}\label{prem88}
 E(P(t))\ge e_0+\kappa\Delta(t),\qquad
 \Delta(t)=\sum_b(G(P_b)-G(P_b(t)))\quad(0\le t_j\le1).
\end{equation}
Fix \(\delta>0\) and a positive integer \(q\).

\paragraph*{\normalfont\itshape The required tensor.}
We specify the action that realizes the lower estimate of
Section~\ref{dual86}.

For a positive multiple \(N\) of \(q\), take finite
nonempty alphabets \(L,B,C_j\) of sizes \(l,m,r_j\).
At all points of \(P_b^0\) record a common letter \(i_b\in L\).
Put \(c_j\in C_j\) at \(p_j\) and \(h_j\in B\) at \(y_j\).
At consistent recorded letters let
\[
 A(i,c,h;x)=
 \prod_j\eta_j(i_{b(j)},c_j,h_j)
 \sum_{z\in (Z^N)^{\mathcal B}}
 \left(\prod_b\theta_b(i_b,z_b)\right)
 D^{\otimes N}(z,(u_b(i_b,z_b))_b;x),
\]
and put zero elsewhere. Here \(\eta_j,\theta_b\) are rational
arrays and \(u_b:L\times Z^N\to W^N\).
Define
\begin{align*}
 T_b&=G(P_b)\log l+\sum_{b(j)=b}d_j\log m,\qquad T=\sum_b T_b,\\
 S_i&=\Gamma_i\log l+\sum_{i(j)=i}d_j(\log m-\log r_j).
\end{align*}
We claim that the power, alphabets and arrays can be chosen with
\begin{equation}\label{claim88}
 A\ne0,\qquad F(A)\ge T+N(e_0-\delta),\qquad
 S_i\ge N\kappa\Gamma_i\quad\text{for every }i .
\end{equation}

\paragraph*{\normalfont\itshape A uniform penalty.}
We convert the strict decrease of Section~\ref{geo87} into a bound valid
for every placement.

Choose \(\lambda=\log l_1\ge\kappa\), \(l_1\) an integer,
so large that for every \(\Psi\in\mathcal P\) and every \(t\),
\begin{equation}\label{pen88}
 \Psi(D)+\lambda\sum_b(I_b(P_b(t))-G(P_b(t)))
 \ge e_0-\delta/3+\kappa\Delta(t).
\end{equation}
Otherwise take violations with \(\lambda\to\infty\).
The sum of nonnegative differences tends to zero since
the right side is bounded and \(\Psi(D)\ge0\). At a cluster
point in the product of the cube and \(\mathcal P\) all
differences vanish by continuity, and
\(\Psi(D)\le e_0-\delta/3+\kappa\Delta(t)\), contradicting
\eqref{dual86eq} and \eqref{prem88}.

\paragraph*{\normalfont\itshape An extra name for each segment.}
Adjoin distinct names \(J_j\) and write \(d\) for the
ordinary distance of any extension of Section \ref{dual86}.
Set
\[
 a_j=d(p_j,J_j),\quad b_j=d(J_j,y_j),\qquad
 t_j=\min(1,a_j/d_j),\qquad v_j=d(J_j,p_j(t)).
\]
Each distance is at most \(G_0\) by the two-entry expansion
of a binary diagonal. As \(a_j+b_j-d_j\to0\), \(v_j\to0\)
uniformly over the extensions. Indeed their ordinary
restrictions lie in the product of the closed intervals given
by the entry bounds. This product is compact~\cite[Theorem~4.42]{Folland},
and the tensor laws and prescribed old values are closed conditions.

Pass to a cluster point with \(t_j\to t_j^*\). The distance
to the moving point differs from that to the limiting point
by at most \(d_j|t_j-t_j^*|\). In the limit \(J_j\) and
the limiting point divide \(p_j,y_j\) in the same ratio.
Section \ref{unique82} gives distance zero.

Put \(M=\log m_1\) for a large integer \(m_1\), and
\[
 R_j=\left\lfloor\exp\left(M+
                 (\lambda-\kappa)\gamma_j/d_j\right)\right\rfloor .
\]
For \(M\ge\log2\) the error in the logarithm is between
\(-2e^{-M}\) and zero, by integrating \(1/x\) over the
rounding interval.

\begin{lemma}[Simultaneous rounding of the lengths]\label{res:edge88}
For sufficiently large \(M\), simultaneously for all \(j\),
\begin{equation}\label{edge88}
 a_j\log R_j+b_j M\ge
 d_j M+t_j(\lambda-\kappa)\gamma_j+\lambda v_j
 -\frac{\delta}{3(1+\#\{j\})}.
\end{equation}
\end{lemma}
\begin{proof}
Indeed \(a_j/d_j\ge t_j\). For
\(\xi=\delta/(3(1+\#\{j\}))\) first choose \(\rho>0\)
so that \(a_j+b_j-d_j<\rho\ \Longrightarrow\ \lambda v_j\le\xi/2\). Then take
\(M\rho\ge\lambda G_0,\ 2G_0e^{-M}\le\xi/2\).
Writing \(u_j=a_j+b_j-d_j\ge0\), we have
\[
 \lambda v_j\le
 \begin{cases}\xi/2&u_j<\rho,\\ Mu_j&u_j\ge\rho.\end{cases}
 \qquad
 a_j\log R_j+b_jM-d_jM
 \ge t_j(\lambda-\kappa)\gamma_j+Mu_j-\xi/2 .
\]
\end{proof}

\paragraph*{\normalfont\itshape The test before contraction.}
We compare values before applying the contraction of Section~\ref{node85}.

Multiply \(D\) by the following independent factors.
At node \(b\) take a free input of size \(l_1\) recorded
on \(P_b^0\) and at every \(J_j\) with \(b(j)=b\).
For each \(j\) take edge diagonals of sizes \(R_j,m_1\)
on \((p_j,J_j),(J_j,y_j)\), respectively. Call the product
\(U\) and put \(T_1=\lambda\sum_bG(P_b)+M\sum_jd_j\).
Moving each extra recording to \(p_j(t)\) contributes at most
\(\lambda v_j\). Thus by \eqref{edge88} of Lemma~\ref{res:edge88} and \eqref{pen88},
applied to the restriction to the old names with nodes,
\begin{align*}
 \Psi(U)&\ge\Psi(D)+\lambda\sum_b I_b(P_b(t))
     +M\sum_jd_j+(\lambda-\kappa)\sum_j t_j\gamma_j-\delta/3\\
 &\ge T_1+e_0-2\delta/3+
      (\lambda-\kappa)\left(\sum_jt_j\gamma_j-\Delta(t)\right)\\
 &\ge T_1+e_0-2\delta/3
\end{align*}
by \eqref{move87} of Proposition~\ref{res:move87}.

List \(U^{\otimes N}\) with value \(N(T_1+e_0-\delta)\)
for nonnegative multiples \(N\) of \(q\). If every nonzero
reduction satisfied its listed bound, Section \ref{dual86}
would give \(q\Psi(U)\le q(T_1+e_0-\delta)\), impossible.
The unit satisfies its bound, so some \(N>0\) gives a
nonzero reduction exceeding the bound.

At \(J_j\) the
covector is precisely an array on the three incoming
letters. At \(b\) the input is the pair of the recorded
letter and \(z_b\). Hence the reduction has the displayed
form of \(A\) with \(l=l_1^N,\ m=m_1^N,\ r_j=R_j^N\).
Now \(T=NT_1\) and
\[
 S_i/N\ge\lambda\Gamma_i-
                 (\lambda-\kappa)\sum_{i(j)=i}\gamma_j
            =\kappa\Gamma_i ,
\]
which proves \eqref{claim88}.

\subsection{Comparison with a visible power}\label{comp89}
We compare the tensor of Section~\ref{act88} with a power in which the
common indices are retained.

We use the notation of
Section \ref{act88}. Let \(D_0=D^{\otimes n}\),
\(Z_0=Z^n,\ W_0=W^n,\ k=|Z_0|,\ g=\#\{i\}\).
Suppose \(A\ne0\) and \(S_i\ge G_0\log k\) for all \(i\).
Then
\begin{align}
 F(D_0[P])+F(A)&\le (N+n)E(P)+T+
                   \sum_bG(P_b)\log|W_0|\notag\\
 &\quad +(1+|\mathcal B|)\epsilon\log k+gG_0\log2 .
 \label{comp89eq}
\end{align}

\paragraph*{\normalfont\itshape Independent copies at each node.}
We begin by placing independent copies of the tensor in Section~\ref{act88}
at the different nodes.

For each \(b\) use the tensor
\[
 H_b'=D_{P_b}(l)\otimes
        \bigotimes_{b(j)=b}D_{\{p_j,y_j\}}(m),\qquad F(H_b')=T_b .
\]
Use one independent copy for every \(\iota\in Z_0\).
Its common letter is \(a_{b,\iota}\), and its edge letters
are \(h_{j,\iota}\). We distinguish the left and right ends
of each edge even when several legs occupy one position.

Here is an explicit family of tensors indexed by a subset
\(I\) of the groups and arbitrary subsets \(U_b\subset Z_0\).
Sum over the letters of all these copies, over \(v_b\in U_b\)
and \(w_b\in W_0\), with ordinary tensor coefficient
\[
 D_0(v,w;\cdot)\otimes
 \sum_z\left(\prod_b\theta_b(a_{b,v_b},z_b)\right)
 D^{\otimes N}(z,(u_b(a_{b,v_b},z_b))_b;\cdot).
\]
The other factors of a summand are basis vectors at the
recorded letters, with the following conventions.
\begin{enumerate}
\item Record \(w_b\) on \(P_b\), and \(v_b\) as well at
singleton nodes. Initially retain every letter in every copy
of \(H_b'\) at its original positions.
\item At each point of \(H_i\), \(i\in I,\ b=b(i)\),
record \(v_b\) and omit the common letter in position \(v_b\).
At the left end of every edge of this group replace
\(h_{j,v_b}\) by \(c_j\), summing over \(c_j\) with
coefficient \(\eta_j(a_{b,v_b},c_j,h_{j,v_b})\).
All other positions stay unchanged.

Right ends always retain
the full array of edge letters.
\end{enumerate}
An omitted position can equivalently be filled with a fixed
symbol since its index is recorded. Denote this
tensor by \(X(I,U)\). We claim, whenever it is nonzero,
\begin{align}
 F(X(I,U))&\le B(I),\notag\\
 B(I)&=(N+n)E(P)+\sum_b G(P_b)\log|W_0|+kT
       +\sum_{i\in I}(G(H_i)\log k+G_0\log2).
 \label{ind89}
\end{align}
For \(I=\varnothing\) apply \eqref{cap85} to
\(D^{\otimes(N+n)}\). The auxiliary letter at node \(b\)
is \(((a_{b,\iota})_\iota,w_b)\), augmented at a singleton
by an auxiliary value of \(v_b\) whose equality is enforced by an
indicator. This augmentation contributes zero. For input
\((z_b,v_b)\) prescribe output \((u_b(a_{b,v_b},z_b),w_b)\)
and weight \(\theta_b(a_{b,v_b},z_b){\bf1}_{v_b\in U_b}\)
times the singleton indicator when present. This gives
exactly the required coefficient and recordings apart from
the edges. Their independent value is \(k\sum_jd_j\log m\),
giving \eqref{ind89}.

\paragraph*{\normalfont\itshape One further group.}
We retain one more group to compare with the uncontracted tensor of
Section~\ref{act88}.

Let \(i\notin I,\ b=b(i)\). Tensor with a diagonal of size
\(k\) across \(H_i\), using its letter \(\iota\) instead of
\(v_b\) throughout the new operation in item 2. This is a
local map at each point. In particular all the needed
\(a_{b,\iota}\) are present before the operation and one
may use a letter in several coefficients at a common point.

The resulting tensor \(Y\), if nonzero, has value at most
\(B(I)+G(H_i)\log k\). By partitioning the summation,
\[
 X(I\cup\{i\},U)=Y-\sum_{\iota\in Z_0}Y_\iota ,
\]
where \(Y_\iota\) uses this fixed value and the restriction
\(v_b\in U_b\setminus\{\iota\}\). Write \(U'\) for these
restricted sets with the other nodes unchanged.

In \(X(I,U')\) the position \(\iota\) at \(b\) is independent.
Indeed all coefficients involving a selected position use
\(v_b\ne\iota\), and previously processed groups have
retained position \(\iota\) in its entirety. Extracting this
position by rearranging legs gives \(R\otimes H_b'\). In
\(Y_\iota\) the same rearrangement gives \(R\) times a
modified copy, with the fixed value written as trivial
factors. The latter copy has value at most
\[
 G(P_b\setminus H_i)\log l+
 \sum_{i(j)=i}d_j\log r_j+
 \sum_{\substack{b(j)=b\\i(j)\ne i}}d_j\log m=T_b-S_i .
\]
In fact use the common diagonal on \(P_b\setminus H_i\).
Each \(y_j\) of the group belongs to this complement.
Use an edge diagonal on \(c_j\) and at the right end apply
\[
 e_a\otimes e_c\longmapsto
     \sum_h\eta_j(a,c,h)e_a\otimes e_h .
\]
For several right ends take the product of the coefficients
with the same \(a\). This is exactly the modified position,
since the old left letter equalled the right one. The value
identity is \eqref{del87}.

Consequently if \(Y_\iota\ne0\), then \(R\ne0\),
\(X(I,U')\ne0\) and
\[
 F(Y_\iota)\le F(R)+T_b-S_i
               =F(X(I,U'))-S_i\le B(I)-G_0\log k .
\]
All positions are in \(K\). By \eqref{sum79} the sum of
the terms with an incorrect index has value at most \(B(I)\) when
nonzero. Combining it with \(Y\) contributes at most \(G_0\log2\).
If either term vanishes, use the bound on the other.
This proves \eqref{ind89} by induction.

\paragraph*{\normalfont\itshape Recovering the factors.}
Take all groups and \(U_b=Z_0\). The letter \(v_b\) is now
recorded on \(P_b^*\). Copy it to \(P_b\) by Section
\ref{label79}.

This contributes at most
\((G(P_b)-G(P_b^*))\log k\le\epsilon\log k\)
per node. To justify nonvanishing before this operation,
view the copying operation as the linear map on consistent
basis words which appends the indicated common variables. Its composite
with deletion of the new common variables is the identity. Moreover the
following description proves that the output is nonzero,
so the input is nonzero as required for the upper bound for a common variable.

At every position, including the right ends, permute positions
so \(v_b\) is first and list the others in a fixed order
on \(Z_0\setminus\{v_b\}\). This is reversible using the
recorded \(v_b\). The first common letter remains precisely
at \(P_b^0\), with left and right letters \(c_j,h_j\).
After the permutation the sum over the first letters is
independent of \(v,w\). The other \(k-1\) copies have
no coefficient depending on them. Thus the result is
\[
 D_0[P]\otimes A\otimes\bigotimes_b(H_b')^{\otimes(k-1)} .
\]
Subtract \((k-1)T\) from the bound after copying and use
\(\sum_i G(H_i)\le\epsilon\). This proves \eqref{comp89eq}.

\subsection{Completion of the node contraction argument}\label{end90}
We combine Sections~\ref{act88} and~\ref{comp89} and take the limits in the
order needed for the boundary estimate.

We finish the deduction of \eqref{hide85} from
\eqref{show85}.
The cases \(G_0=0\) and \(s\le0\) were settled in
Section \ref{node85}. Choose \(L\) minimizing \(E\)
and then \(H(L)=\sum_bG(L_b)\), as in Section \ref{dual86}.
By monotonicity \(e=E(L)=E((K)_b)\).

Fix \(\epsilon>0\). Take \(\gamma_0\) from Section
\ref{geo87} and choose \(c>0\) with
\(c\gamma_0\ge G_0\log|Z|\). There is a \(\theta>0\) with
\[
 H(L')\le H(L)-\epsilon/c\quad\Longrightarrow\quad
 E(L')\ge e+\theta .
\]
Indeed the closed sublevel of \(H\) is compact. If nonempty,
the lower semicontinuous \(E\) attains its minimum there
and equality with \(e\) contradicts the choice of \(L\).
If empty take \(\theta=1\). Fix a positive integer \(q\)
so large that \(\kappa=c/q\) satisfies
\(\kappa H(L)\le\theta\). Put
\[
 e_0=e-\epsilon/q,\qquad \delta=\epsilon/(2q+1).
\]
By the infimum definition choose finite lists in \(L_b\)
giving \(E\le e+\delta\). Enlarge them by Section
\ref{geo87}, retaining \(E(P)\le e+\delta\).

For each \(t\), \(\Delta(t)\le\epsilon/c\ \Longrightarrow\ e_0+\kappa\Delta(t)\le e\). Otherwise the convex hulls
of \(P_b(t)\) have total \(G\) at most
\(H(L)-\epsilon/c\), so
\(E(P(t))\ge e+\theta\ge e_0+\kappa\Delta(t)\).
Thus \eqref{prem88} holds in both cases. For any positive
integer \(h\) apply Section \ref{act88} with divisibility
by \(qh\), keeping \(\kappa,e_0,\delta\) fixed. Write
\(N=qn,\ n\ge h\). Then
\[
 S_i\ge N\kappa\Gamma_i\ge nc\gamma_0\ge G_0\log|Z^n| .
\]
The visible tensor \(D_0[P]\) is \(D[P]^{\otimes n}\)
after grouping. Use \eqref{show85}, \eqref{claim88}
and \eqref{comp89eq}, cancelling \(T\) and
\(n\sum_bG(P_b)\log|W|\). Division by \(n\) gives
\begin{align*}
 s&\le(q+1)(e+\delta)-q(e_0-\delta)
       +(1+|\mathcal B|)\epsilon\log|Z|+gG_0(\log2)/n\\
  &\le e+2\epsilon+(1+|\mathcal B|)\epsilon\log|Z|
            +gG_0(\log2)/h .
\end{align*}
First let \(h\to\infty\) with the groups fixed, then let
\(\epsilon\downarrow0\). This gives \(s\le e\). The full
hull is generated by the original positions. Consequently
Section \ref{node85} identifies \(e\) with the supremum
over ordinary rational contractions. Approximate it within
half the desired error and use the count decomposition of
that section for the other half. This proves \eqref{hide85}
and hence \eqref{boundary84} under the flat hypotheses
of Section \ref{grid84}.

\part{Euclidean geometry and the four-cycle problem}\label{partgeometry}

\section{Approximation modulo one and integral comparison}\label{topic32}
The congruences in Section~\ref{cong83} lead to an approximation problem
modulo one. We study the resulting comparison near a Euclidean flat by
adjoining an auxiliary tensor.

\subsection{From congruences to approximation modulo one}\label{liou91}
In this subsection we derive the Liouville estimate of Section~\ref{grid84} by
approximating all real multiples at a common sequence of powers.

The approximation used
in this part has a uniformity in the scalar which is
important when substituting one approximation into another.

\subsubsection{The comparison on integral tensors}\label{sub91part1}
We specify the uniformity in the scalar needed to substitute the
approximations of Section~\ref{grid84}.

On a common finite list of legs write \(S\preceq T\)
if for every \(\eta>0,\ C\ge1\), for every sufficiently
large \(m\) and every \(\theta\in\mathbb R\), there exist
\(J\le e^{\eta m}\), integers \(h_j\ge0\) and matrices
\(A_{j,v}\) with entries in \(\{-1,0,1\}\) such that
\begin{equation}\label{sign91}
 \left\|\theta S^{\otimes m}-
    \sum_{j=1}^J 2^{-h_j}
       \left(\bigotimes_v A_{j,v}\right)T^{\otimes m}
 \right\|_{\mathbb R/\mathbb Z,\infty}\le e^{-Cm}.
\end{equation}
The norm takes the largest distance of a coordinate to
the nearest integer. The matrices take letters of the
power of \(T\) to those of the power of \(S\). The threshold
may depend arbitrarily on \(C\). Call a flat
admissible if \(F(S)\le F(T)\) for such nonzero integral
tensors at any common positions. The family used below
is the family of all homogeneous admissible flats.

Let \(R_w\) be the product of two diagonals of size \(w\)
on the two opposite pairs of the four positions
\[
 u_{i,\pm}=(0,-3)\pm8e_i\qquad (i=1,2).
\]
Thus \(F(R_w)=32\log w\). We isolate the two assertions
needed for the Liouville inequality.
\begin{enumerate}
\item For each \(K'>0,\ \alpha>0\), for all sufficiently
large \(w\), every rational tensor \(D\) on these letters
satisfies
\begin{equation}\label{half91}
 \|R_w/2-D\|_{\mathbb R/\mathbb Z,\infty}\le w^{-6},
 \quad\|D\|_\infty\le w^{K'}
 \quad\Longrightarrow\quad F(D)\ge(32-\alpha)\log w .
\end{equation}
\item For \(F,\mathcal K_0\) as in Section \ref{grid84}
and \(0<r\le1\), there exist a fixed finite list of positions
\(\Lambda\) containing the four displayed positions,
a map \(\pi\) from the unit ball into that list moving
each point by at most \(r\), an integer \(a\ge1\) and
\(B\ge1\) as follows.

For every \(P,N_0,v_0\) as in that
section, discard inactive letters, move the legs by \(\pi\),
group them at the list positions, and take the \(a\)-th
power. Denote the result by \(X\). There exist \(w\ge2\)
and an integral tensor \(Y\) on the list with
\begin{align}
 R_w&\preceq X\otimes Y,\qquad
 F(Y)\le32\log w-a(v_0-rN_0),\label{cert91}\\
 &\max\left(\log w,\log\max(1,\|Y\|_\infty),
       \sum_v\log|\mathcal X_v|,\sum_v\log|\mathcal Y_v|\right)
 \le BN_0 .\notag
\end{align}
Here \(\mathcal X_v,\mathcal Y_v\) are the respective
alphabets. Padding the four-point tensor by unused indices
means its entries are independent of those indices.
One may likewise keep a full tuple of the original letters
at each list position, using only the assigned coordinates.

Such padding is a
local duplication of entries with a local left inverse.
The bound on the first alphabet sum in this convention
follows by taking \(B\ge a|\Lambda|\).
\end{enumerate}
The first assertion is the rescaled estimate,
the second the auxiliary tensor assertion.
We first prove the implication from them.

\paragraph*{\normalfont\itshape Uniform scalar approximation.}
We combine the congruences of Section~\ref{grid84} by the Chinese remainder
theorem~\cite[\S~7.6, Theorem~17]{DF}.

For a nonzero integral tensor \(P\) write
\(\mathcal A(P;s,H,c)\) if for arbitrarily large \(n\)
and \emph{every} real \(\theta\) there is a rational \(D\)
with
\[
 \|\theta P^{\otimes n}-D\|_{\mathbb R/\mathbb Z,\infty}
 \le e^{-cn},\qquad \|D\|_\infty\le e^{Hn},\qquad F(D)\le sn .
\]
We set \(F(0)=0\).

\begin{lemma}[Uniform approximation from congruences]\label{res:crt91}
The congruences of Section \ref{grid84}
give, for any \(\tau>0\),
\begin{equation}\label{crt91}
 \mathcal A(P;\max(s_0,0)+\tau,H_0+\tau,C_0N_0).
\end{equation}
\end{lemma}
\begin{proof}
Put \(q_l=l^{d_l},\ Q=\prod_l q_l\) and choose
an integer \(b\) within \(1/2\) of \(Q\theta\).
For \(q_l>1\) choose \(0\le b_l<q_l\) with
\(b_l Q/q_l\equiv b\bmod q_l\), and use zero for \(q_l=1\).
Coprimality gives \(b/Q-\sum_l b_l/q_l\in\Z\). Hence for
\(D=\sum_l(b_l/q_l)P_l\), the congruences and \eqref{sum79} give
\[
 \begin{aligned}
 \|\theta P^{\otimes n}-D\|_{\mathbb R/\mathbb Z,\infty}
 &\le \|P^{\otimes n}\|_\infty/(2Q),\\
 \|D\|_\infty&\le |E|e^{H_0n},\\
 F(D)&\le n\max(s_0,0)+G(y)\log\max(1,|E|).
 \end{aligned}
\]
For \(D=0\) use \(F(0)=0\). The constant terms are at most
\(\tau n\) on the logarithmic scale for large \(n\). Projection to
active letters preserves the bounds.
\end{proof}

Moving the positions by at most \(r\) increases \(s\)
by at most \(rN_0\) by the movement bound on the power.
Grouping and padding duplicate the same approximation.
For fixed \(a\) one then has
\begin{equation}\label{pow91}
 \mathcal A(X;a(s+rN_0)+\tau,aH+\tau,ac-\tau)
\end{equation}
if \(\mathcal A(P;s,H,c)\) holds. Indeed let
\(m=\lceil n/a\rceil,\ j=am-n\). Tensor the approximation
with \(j\) exact copies of the moved tensor \(P'\).
The integer error term stays integral, the absolute error
and the height acquire factors at most
\(\max(1,\|P'\|_\infty)^j\), and the value increases by
at most \(jF(P')\). Since \(j<a\), replacing \(n\) by
\(am-j\) contributes a bounded additive amount in each exponent
or value. For large \(m\) each is at most \(\tau m\).

\paragraph*{\normalfont\itshape Substitution.}
Set \(B'=BN_0\). We claim that if \eqref{cert91} (Section~\ref{sub91part1})
holds and \(\mathcal A(X;s',H',c')\) holds with \(c'\ge10B'\), then
\begin{equation}\label{sub91}
 32\log w\le s'+F(Y).
\end{equation}
In fact \(Y\ne0\), since otherwise \eqref{sign91} with
\(\theta=1/2\) fails at a diagonal entry for large powers.
Put
\[
 L=\sum_v\log|\mathcal X_v|+\log\sum_y|Y(y)|\le3B'.
\]
We prove \eqref{sub91} whenever \(c'>L+6\log w\), which
holds under the stated hypothesis. Fix
\(0<\eta<c'-L-6\log w\), and use \eqref{sign91} with
\(C=6\log w+1,\ \theta=1/2\) at arbitrarily large exponents
\(m\) supplied by \(\mathcal A\). In summand \(j\) replace
\(2^{-h_j}X^{\otimes m}\) by the rational approximation
\(D_j\) for this scalar.

All entries of \(Y^{\otimes m}\)
and of the matrices are integers. Hence the discarded
integer parts give only integers. For a fixed output
coordinate \(z\) the product \(A_j(z;x,y)\) of the sign
entries has modulus at most one. For every array \(E\)
on the input words of \(X\),
\[
 \left|\sum_{x,y} A_j(z;x,y)E(x)Y^{\otimes m}(y)\right|
 \le\|E\|_\infty\left(\prod_v|\mathcal X_v|
                    \sum_y |Y(y)|\right)^m
 =\|E\|_\infty e^{Lm}.
\]
Use this first for the error after subtracting the integer
parts and then for \(D_j\) itself. Fix the unused output coordinates and call
the resulting sum on four legs \(D\). After identifying
words with single letters we have
\begin{align*}
 \|R_{w^m}/2-D\|_{\mathbb R/\mathbb Z,\infty}
 &\le e^{-(6\log w+1)m}+e^{(\eta+L-c')m}\le w^{-6m},\\
 \|D\|_\infty&\le e^{(\eta+L+H')m},\\
 F(D)&\le m(s'+F(Y)+\eta G(\Lambda)).
\end{align*}
Indeed after multiplication by \(w^{6m}\) the error bound
tends to zero. For the last line, \(D\ne0\) by the accuracy
at a diagonal entry. Hence some \(D_j\ne0\). Omit zero
images and use \eqref{sum79} on the list before restriction,
then remove the singleton legs. Choose \(K'>0\) with
\(K'\log w\ge\eta+L+H'\). Apply \eqref{half91} at
\(w^m\), divide by \(m\), then let \(\alpha,\eta\downarrow0\).
This proves \eqref{sub91}.

Finally take \(r=\min(1,\lambda/4)\),
\(C_0=10B+1\). Apply \eqref{crt91} of Lemma~\ref{res:crt91} and \eqref{pow91}
with \(0<\tau<1\). Then \(aC_0N_0-\tau\ge10BN_0\).
Equations \eqref{cert91} and \eqref{sub91} give
\[
 a(v_0-rN_0)\le a(\max(s_0,0)+\tau+rN_0)+\tau .
\]
Let \(\tau\downarrow0\). Since \(2r\le\lambda\) this
proves \eqref{liou84} from the two assertions.

\subsection{Homogeneity and pointwise minimality}\label{min92}
We obtain the minimal homogeneous functional of Section~\ref{grid84} by
dilation and compactness.

Here is the compactness step. Assume for now
that an admissible flat \(F_0\) exists. For any rational
tensor \(T\) at positions \(y\) with alphabet sizes \(n_v\),
\[
 0\le F_0(T;y)\le\sum_v |y_v|\log n_v
\]
when \(T\ne0\), by moving all legs to zero. One may restrict
the alphabets to letters appearing in the support, since
the inclusion and restriction maps recover the same tensor.
For \(t>0\) the functions \(t^{-1}F_0(T;ty)\) are admissible
flats. Convexity and the value zero at coincident positions
give, for \(0<t\le u\),
\[
 t^{-1}F_0(T;ty)\le u^{-1}F_0(T;uy).
\]
Thus the pointwise limit as \(t\downarrow0\) exists. All
tensor laws, the two-point metric and admissibility pass
to the limit since each instance is a closed condition on
finitely many evaluations. Replacing \(t\) by \(ct\) shows
homogeneity for \(c>0\), and at \(c=0\) it is immediate.

The same proof works for a functional on a ball about zero
with Euclidean distances there. Evaluate each finite test
only for \(t\) small enough that all positions belong to
the ball. Convexity on the ball follows by the argument
of Sections \ref{avg81}--\ref{unique82} on segments in it.
On this ball the limiting flat is bounded above by the
original functional.

Under the existence hypothesis above, the family \(\mathcal K\)
of homogeneous admissible flats is therefore nonempty. It is
closed in the product of the compact coordinate intervals just
obtained, using \(\{0\}\) for a zero tensor. Indeed, for each
fixed comparison \(S\preceq T\) and placement \(y\) the condition
\[
 F(S;y)-F(T;y)\le0
\]
defines a closed set. The quantifiers in \eqref{sign91} determine
which comparisons to impose independently of \(F\).
Finite alphabets can be numbered, so these conditions form a set.

For any chain in
pointwise order the closed subsets of \(\mathcal K\)
lying below individual members have the finite intersection
property, by taking the least of finitely many members.
Compactness gives a lower bound in \(\mathcal K\), also for
the empty chain by nonemptiness. In fact the coordinate infima
are attained simultaneously in the limit along the chain directed
downwards. Given finitely many coordinates and \(\epsilon>0\),
take a member within \(\epsilon\) of each infimum separately
and then the least of those members. Every smaller member has
the same accuracy in all the chosen coordinates. Closedness
puts the resulting function in \(\mathcal K\).
The minimal element principle gives the \(F\) required in
Section \ref{grid84}. This argument reduces nonemptiness
to existence of a single admissible Euclidean flat.

\subsection{An auxiliary tensor for a neighborhood of a flat}\label{aux93}
We construct the auxiliary tensor of Section~\ref{liou91} by taking a
direct sum indexed by the tests and the edges of a finite set.

We prove \eqref{cert91} from the two assertions below.
We include the
center of the four positions in the list, so the bound
on the sum of the two distances also follows directly
from the triangle inequality. On a finite set of names
an admissible functional means one satisfying the tensor
laws and the comparison \eqref{sign91}, with no prescribed
metric. Write \(d_f\) for its two-point pseudometric.
\begin{enumerate}
\item The separation assertion is
\begin{equation}\label{sep93}
 (\forall f\ {\rm admissible})\quad f(S)\le f(T)
 \qquad\Longrightarrow\qquad S\preceq T
\end{equation}
for nonzero integral tensors on a common nonempty set of
names, one leg per name.
\item The approximation assertion is the following.
Given \(\xi>0\) there is \(\gamma>0\) for any finite list
of distinct positions \(\Lambda\) containing the four
\(u_{i,\pm}\). Let \(\mathcal E\) consist of all unordered
pairs of distinct points except the two opposite pairs.
Suppose \(f\) is admissible on the list and
\begin{equation}\label{near93}
 d_f(p,q)\le |p-q|\quad(\{p,q\}\in\mathcal E),\qquad
 D(f):=\sum_i d_f(u_{i,+},u_{i,-})\ge32-\gamma .
\end{equation}
Then there is a homogeneous admissible Euclidean flat \(G\)
such that on the list positions in the unit ball
\begin{equation}\label{flat93}
 G(U)\le f(U)+\xi\sum_v\log n_v
\end{equation}
for every nonzero tensor \(U\) with leg sizes \(n_v\).
Here one can repeat positions and group the corresponding
legs. The error uses the original leg sizes.
\end{enumerate}

\paragraph*{\normalfont\itshape The finite list.}
We choose a finite set of positions adapted to the neighborhood of
Section~\ref{grid84}.

Use \(L_i,\delta_0\) defining \(\mathcal K_0\) and adjoin
a one-point unit tensor \(L_0\). Discard zero tests. Let
\(M_i\) be the sum of the logarithms of the leg sizes
of \(L_i\). Choose \(0<\xi\le r/4\) so that
\(4\xi M_i\le\delta_0\) for every \(i\). Use a finite
\(\xi\)-net inside the unit ball, the four positions and
their center, with repetitions removed.

Let \(\pi\)
choose a net point within \(\xi\) of each point in the ball.
Move the tests by \(\pi\), clear denominators by nonzero
integer factors, and group them on the list, obtaining
integral \(U_i\). Write \(P'\) for the moved and grouped
\(P\). By movement and the hypothesis at \(F\),
\[
 |F(U_i)-F(L_i)|\le\xi M_i,\qquad
 v_0\le F(P)\le N_0 .
\]
If \(f\) satisfies the edge bounds of \eqref{near93},
then \(D(f)\le32\) by using the center. Moreover at least
one of the following holds.
\begin{align}
 D(f)&\le32-\gamma,\notag\\
 f(U_i)&\ge F(U_i)+\delta_0/4\quad\text{for some }i,\notag\\
 f(P')&\ge u:=\max(0,v_0-2\xi N_0).\label{cases93}
\end{align}
Indeed if the first two fail use \eqref{flat93}. Movement
back to the original positions gives
\[
 G(L_i)\le f(U_i)+2\xi M_i
        \le F(L_i)+\delta_0/4+3\xi M_i\le F(L_i)+\delta_0 .
\]
Consequently \(v_0\le G(P)\le f(P')+2\xi N_0\),
which gives the third alternative.

\paragraph*{\normalfont\itshape Bounds for every edge and test.}
We include one summand for every pair consisting of an edge and a test of
Section~\ref{grid84}.

Let \(b\ge1\) be integral and \(\Gamma\ge b\max_i F(U_i)\).
For \(e=\{p,q\}\in\mathcal E\) write \(d_e=|p-q|\) and
\[
 k_{ie}=\left\lceil\exp((\Gamma-bF(U_i))/d_e)\right\rceil,\qquad
 Y=\bigoplus_{i,e}\left(U_i^{\otimes b}\otimes D_e(k_{ie})\right).
\]
Use a separate block at every name, inserting singleton
legs as necessary. Projection to a block is a local map.
If \(\sigma=\max_{e\in\mathcal E}d_f(p,q)/d_e\),
projection to a maximizing edge for each \(i\) yields
\begin{equation}\label{lower93}
 f(Y)\ge b f(U_i)+\sigma(\Gamma-bF(U_i)).
\end{equation}
In the given flat each block has value at most
\(\Gamma+\max_e d_e\log2\). Thus for a fixed \(C_1\ge1\)
depending only on the list and tests,
\[
 F(Y)\le\Gamma+C_1,\qquad
 \max(\log\|Y\|_\infty,\sum_p\log|\mathcal Y_p|)
 \le C_1(\Gamma+b+1).
\]
Indeed the first constant can be taken at least
\(\max_e d_e\log2+G(\Lambda)\log(\#\{(i,e)\})\)
by \eqref{sum79}. The height is at most
\(\max_i\|U_i\|_\infty^b\). If \(A\) bounds all the fixed
leg sizes, each new alphabet size is at most
\(2\#\{(i,e)\}A^b\exp(\Gamma/\min_e d_e)\).
These estimates establish the asserted uniformity.

\paragraph*{\normalfont\itshape Choice of the exponents.}
We choose the powers so that the comparison of Section~\ref{liou91} holds
for every admissible functional.

Fix an integer \(a>2C_1/r\), and take
\[
 b=\lceil4aN_0/\delta_0\rceil,\quad
 t=a/\gamma+a+(4a/\delta_0+1)\max_i F(U_i),\quad
 w=\lceil e^{tN_0}\rceil,\quad \Gamma=32\log w-au .
\]
Since \(0\le u\le N_0,\ b\le(4a/\delta_0+1)N_0\),
we have \(\Gamma\ge b\max_i F(U_i),\ \gamma\log w\ge aN_0,\ \log w\le(t+1)N_0\).
In particular \(Y\) is nonzero and integral, since its summands
have disjoint supports and each \(U_i\) is nonzero and integral.
For the uniformity in \eqref{cert91}, put \(b_*=4a/\delta_0+1\).
Even with the padding of Section~\ref{sub91part1},
\[
 \sum_v\log|\mathcal X_v|\le a|\Lambda|N_0,\qquad
 \Gamma+b+1\le\big(32(t+1)+b_*+1\big)N_0 .
\]
Thus one may fix, before choosing \(P,N_0,v_0\),
\[
 B=\max\{a|\Lambda|,t+1,C_1(32(t+1)+b_*+1)\}.
\]
Since \(2\xi\le r/2\) and \(C_1<ar/2\le arN_0/2\),
\[
 F(Y)\le32\log w-a(v_0-2\xi N_0)+C_1
       \le32\log w-a(v_0-rN_0).
\]

It remains to check \eqref{sep93} with
\(S=R_w,\ T=(P')^{\otimes a}\otimes Y\).
If \(\sigma=0\), passage through the center gives
\(f(R_w)=0\). Otherwise replace \(f\) by \(f/\sigma\),
which preserves all laws and comparisons. Now \(\sigma=1\)
and \eqref{lower93} at the unit test gives \(f(Y)\ge\Gamma\).
We need \(D(f)\log w\le a f(P')+f(Y)\). In the first
case of \eqref{cases93},
\[
 D(f)\log w\le32\log w-aN_0\le\Gamma .
\]
In the second, \eqref{lower93} gives
\(f(Y)\ge\Gamma+b\delta_0/4\ge32\log w\).
In the third, \(af(P')+f(Y)\ge au+\Gamma=32\log w\).
Thus \eqref{sep93} proves the required comparison.

\subsection{Calculus of the integral comparison}\label{ord94}
We establish the operations on integral tensors that preserve the
comparison of Section~\ref{liou91}.

We prove the properties of \eqref{sign91} used in the
separation argument. We use the unrestricted
threshold in Section \ref{liou91}. Throughout there is
at least one name. We only need integral tensors and
identify a tensor with any nonzero rational multiple
which is again integral. Indeed scaling the left side
is absorbed in \(\theta\), and scaling the right side
is justified below.

\paragraph*{\normalfont\itshape Equivalent approximations.}
We show that bounded integral matrices give the same relation as the sign
matrices of Section~\ref{liou91}.

One can replace the sign matrices by integer matrices
whose entries have absolute value at most \(e^{An}\)
at power \(n\), and the dyadic coefficients by arbitrary
real numbers. Here \(A\) can depend on the required error
rate and the allowed exponential rate of the term count,
but is independent of \(n,\theta\).

To prove the converse,
use accuracy \(e^{-(C+1)n}\) and at most \(e^{\eta n/2}\)
terms in this relaxed assertion. Each matrix is a sum of
\(O(1+n)\) sign matrices with integer coefficients by signed
binary expansion. With a fixed number of names this adds
only a polynomial factor.

The resulting images of the
integral \(T^{\otimes n}\) are integral with entries bounded by
\[
 \left(\max(1,\|T\|_\infty)\prod_v\max(1,|Y_v|)\right)^n
 =e^{Hn},
\]
where \(Y_v\) are its original alphabets. Reduce each
coefficient modulo one and keep
\(\lceil(C+H+\eta+2)n/\log2\rceil\) binary digits.
The total further error is at most \(e^{-(C+1)n}\)
eventually and the resulting term count is at most
\(e^{\eta n}\). In particular scalar factors on the right
can be absorbed in these coefficients. Rational tensors
in a comparison below are understood via integral multiples.

A fixed rational local linear image \(S\) of \(T\)
satisfies \(S\preceq T\). Clear denominators in each local
matrix and take tensor powers, absorbing the denominator
and \(\theta\) into one coefficient. The resulting entries
are exponentially bounded. For transitivity suppose
\(S\preceq T\preceq U\).

In a sign approximation to
\(\theta S^{\otimes n}\) replace each
\(2^{-h_j}T^{\otimes n}\) by its own sign approximation
from \(U^{\otimes n}\). The initial error may be taken
\(e^{-(C+1)n}\). If each comparison uses rate \(\eta/4\)
for the count, take the inner accuracy
\[
 \exp(-(C+2+\eta+\textstyle\sum_v\log|Y_v|)n).
\]
Here \(T\ne0\), since comparison with zero forces the
left tensor to vanish by choosing the scalar to give
\(1/2\) at a nonzero entry of its power. Integral errors
remain integral under the outer matrices, and the covector
sum bound for their tensor product is \(\prod_v|Y_v|^n\).
Thus the resulting error is at most \(e^{-Cn}\) eventually.
The composed local matrices have exponentially bounded
integer entries. The preceding equivalence proves
transitivity, with zero tensors handled separately.

\(S\preceq T\ \Longrightarrow\ S\otimes U\preceq T\otimes U\)
for integral \(U\). Tensor the approximation with
\(U^{\otimes n}\), increasing the accuracy exponent by
\(\log\max(1,\|U\|_\infty)\). Grouping names also preserves
the comparison, by taking tensor products of the local
sign matrices at names mapped to the same place.
Insert singleton legs at unused names. Combining grouping,
local images and scalar invariance allows arbitrary finite
alphabets before or after grouping.

\paragraph*{\normalfont\itshape Sums and separate blocks.}
We group words by multiplicity before applying the comparison of
Section~\ref{liou91} to each factor.

For a fixed finite nonempty family of integral \(T_i\ne0\)
and \(S_i\preceq T_i\) with common output alphabets we have
\begin{equation}\label{ds94}
 \sum_i S_i\preceq\bigoplus_i T_i .
\end{equation}
We may clear a common denominator on all \(S_i\).
At power \(n\) group words by their counts \(n_i\),
\(\sum_i n_i=n\). First we explain how to approximate
\(\theta\bigotimes_i S_i^{\otimes n_i}\) by images of
\(\bigotimes_i T_i^{\otimes n_i}\), with error \(e^{-Dn}\)
for any fixed \(D>0\) and count at most \(e^{\eta n}\)
uniformly over the counts for large \(n\).

Use sign approximations factor by factor, starting with
scalar \(\theta\), and at each subsequent step using as
scalar the coefficient of the preceding branch. To see
the error explicitly choose \(H\ge1\) so that every entry
of \(S_i\), and every entry of \(T_i\) times the product
of its alphabet sizes, has absolute value at most \(e^H\).

An error at one step is multiplied by entries of previous
integral sign images and later exact \(S_i\) powers, hence
by at most \(e^{Hn}\). Integer parts therefore still
disappear modulo one. It suffices to use error
\(e^{-(D+H+\eta+2)n}\) at each step and total branch
count at most \(e^{\eta n}\), since the number of steps
is fixed.

For \(n_i\ge\beta n\) use \eqref{sign91} with exponent
\((D+H+\eta+2)/\beta+1\) and count rate \(\eta/2\).
For \(n_i<\beta n\), select a single nonzero entry of
\(T_i^{\otimes n_i}\) and send it to each output coordinate
separately by sign maps. Approximate the required scalar
multiple at that coordinate by binary digits after dividing
by the selected integer and reducing the quotient modulo one.

The selected entry has magnitude at most \(e^{Hn}\), so
\(O(1+n)\) digits suffice. This takes at most
\(O(1+n)e^{H' n_i}\) terms, where \(H'\ge1\) bounds the
logarithms of the output alphabet products. The same
argument works at \(n_i=0\). Choose \(\beta\) so small
that the number of factors times \(\beta H'\) is less
than \(\eta/4\).

The product of the counts is then at
most \(e^{\eta n}\) eventually. The matrices on disjoint
factors tensor to sign matrices.

Now for each count vector and each term use the same
coefficient on all words of that type. At each name the
input block of the direct sum specifies the word. On that
block apply the term's matrix conjugated by the coordinate
reorderings for that word, and put zero on other types.

This is one sign matrix at each name since input columns
are disjoint. Only consistent words contribute, so this
sums the desired terms over all words of that type.
With \(k\) summands use \(D=C+\log k+1\) to cover the
\(k^n\) word errors and use \(\eta/2\) for the preceding
count rate to cover the \((n+1)^k\) possible count vectors.
This proves \eqref{ds94}.

\paragraph*{\normalfont\itshape Removing a small diagonal.}
We absorb a diagonal of subexponential size into the number of terms
allowed in Section~\ref{liou91}.

Let \(D_J\) denote the common diagonal on all names.
For nonzero integral \(T\), suppose for each \(\xi>0\)
there exist \(m\ge1,\ 1\le J\le e^{\xi m}\) with
\[
 S^{\otimes m}\preceq D_J\otimes T^{\otimes m}.
\]
Then \(S\preceq T\). Indeed choose \(\xi=\eta/4\) and fix
\(m,J\). Write \(n=lm+r,\ 0\le r<m\). In the comparison
at power \(l\) take accuracy \(e^{-2m(C+1)l}\) and count
at most \(e^{\xi l}\). Expand the common diagonal in
\(J^l\) entries, giving that many sign restrictions per
term with no error.

For the last \(r\) factors select
one nonzero entry \(t_r\) of \(T^{\otimes r}\). For each
coordinate \(z\) of the output on these factors use the
preceding comparison with scalar
\(\theta S^{\otimes r}(z)/t_r\), mapping the selected
entry to \(z\). The error is multiplied by at most
\(\max_{r<m}|t_r|\) and the count by a constant depending
only on \(m,S\) and the alphabets.

Since
\(\xi l+l\log J\le\eta n/2\), both requested bounds hold
eventually.

\section{Separation and the parallelogram law}\label{topic33}
We extend the comparison of Section~\ref{ord94} by separation. A rescaling
argument and two rank bounds yield the parallelogram law needed for the
Euclidean realization.

\subsection{Separation by an admissible functional}\label{separ95}
We separate two tensors that fail the comparison in Section~\ref{ord94} by
a multiplicative functional.

We now prove \eqref{sep93}. Suppose
\(S\not\preceq T\) with \(S,T\) nonzero integral on a
fixed finite nonempty set of names. For integral \(B\ne0\)
and a rational tensor \(U\) on those names put
\[
 \nu_B(U)=\min\{J\ge0:U\preceq D_J\otimes B\},
\]
using \(J=0\) for the zero tensor only. The minimum exists.
If \(U\) has \(k>0\) nonzero entries, extract a fixed
nonzero coefficient of \(B\) and use the \(k\) diagonal
letters to produce the \(k\) corresponding elementary
tensors by local maps, inserting their scalar coefficients
at one name. Thus \(\nu_B(U)\le k\).

By Section \ref{ord94}, \(\nu_B\) is monotone for the
comparison and for local maps. It is subadditive on common
alphabets by \eqref{ds94}, since the direct sum of the two
resources with gaps \(J,J'\) is locally isomorphic to
\(D_{J+J'}\otimes B\). If one summand vanishes the claim
is immediate. For every \(U\) and every nonzero integral
\(T\), tensoring a comparison by \(T\) gives
\[
 \nu_{B\otimes T}(U\otimes T)\le\nu_B(U).
\]

By the last part of Section \ref{ord94} there is
\(\xi>0\) such that
\(\nu_{T^{\otimes m}}(S^{\otimes m})>e^{\xi m}\)
for every positive \(m\). Put \(l=e^\xi\) and
\[
 p_m(W)=l^{-m}\nu_{T^{\otimes m}}(S^{\otimes m}\otimes W).
\]
Then \(p_m(1)\ge1\), including \(m=0\), and
\(l p_{m+1}(T\otimes W)\le p_m(S\otimes W)\).
Each \(p_m\) is monotone and subadditive, since comparison
is preserved on tensoring and tensor product distributes
over addition. For any such function vanishing at zero,
\[
 p_m(W)\le\#\operatorname{supp}W\ p_m(1)
\]
by elementary expansion. Hence
\(f_M=(\sum_{m=0}^M p_m)/(\sum_{m=0}^M p_m(1))\)
has a cluster point \(f\) as \(M\to\infty\) in the product
of the intervals \([0,\#\operatorname{supp}W]\).
It is monotone, subadditive, normalized at \(1\), and
\begin{equation}\label{sep95}
 l f(T\otimes W)\le f(S\otimes W)
\end{equation}
for all \(W\). In fact, writing \(H_M=\sum_{m=0}^M p_m(1)\ge M+1\),
we have
\begin{align*}
 H_M\big(l f_M(T\otimes W)-f_M(S\otimes W)\big)
 &\le l p_0(T\otimes W)-p_M(S\otimes W)\\
 &\le l p_0(T\otimes W).
\end{align*}
Divide by \(H_M\) and pass to the same cluster point for all \(W\).

Take all functions with these properties and coordinate
bounds. This nonempty compact convex set is preserved by
normalized translations \(f\mapsto f(B\otimes\cdot)/f(B)\)
for every nonzero \(B\). Indeed \(f(B)\ge1\) by extraction,
the coordinate bounds follow again by elementary expansion,
and \eqref{sep95} holds with \(B\otimes W\) in place of \(W\).
Each coordinate of \(R_B\) is continuous since the denominator
is at least one. Apply Schauder--Tychonoff as in
Section~\ref{avg81} to one
normalized translation \(R_B\). At a fixed point \(f\) freeze
\(\mu=f(B)\) and impose \(g(B\otimes W)=\mu g(W)\) for every \(W\).
This cuts out a nonempty closed convex set preserved by every
\(R_D\), since the factors commute up to local permutations.
Induction gives a fixed point for each finite list. Compactness
of the original set and closedness of the fixed point sets give
a common fixed point \(\phi\). In particular
\(\phi\) is multiplicative on nonzero tensors and
\(\phi(S)\ge l\phi(T)>\phi(T)\).

For any assignment of legs to these names group the legs
at each name and take the logarithm of \(\phi\) on the
result, with value zero for a zero tensor. This satisfies
the tensor laws. Local maps and products follow directly,
grouping in stages only permutes local coordinates, and
a nonzero tensor at one name is locally equivalent to the
unit.

For a nonempty set \(V\) of occupied names write \(D_V(d)\)
for the diagonal with trivial letters elsewhere. Define
\(g(V)=\log\phi(D_V(2))/\log 2\). For \(b=\lfloor m\log_2 d\rfloor\),
restriction and multiplicativity give
\[
 \phi(D_V(2))^b\le\phi(D_V(d))^m\le\phi(D_V(2))^{b+1}.
\]
Thus \(\log\phi(D_V(d))=g(V)\log d\), including \(d=1\).

For nonzero \(A,B\) on these legs,
\(A+B\) is a local image of \(A\oplus B\). In the \(m\)-th
power of the direct sum, words with \(k\) copies of \(A\)
form a block locally isomorphic to
\[
 A^{\otimes k}\otimes B^{\otimes(m-k)}
                  \otimes D_V\left(\binom mk\right).
\]
Each block embeds by local maps into the output alphabets
and \(\binom mk\le2^m\). Subadditivity gives
\[
 \phi(A+B)^m\le (m+1)\max(\phi(A),\phi(B))^m\phi(D_V(2))^m .
\]
Take logarithms for \(A+B\ne0\), divide by \(m\) and let
\(m\to\infty\). The additional term tends to \(g(V)\log 2\).
With no occupied names the law is automatic. Finally admissibility
follows from preservation of comparison under grouping.
This gives an admissible functional strictly separating
\(S\) from \(T\), as required.

\subsection{Preserving integral comparison under extension}\label{adm96}
We show that the extension in Section~\ref{avg81} preserves the integral
comparison of Section~\ref{ord94}.

For the geometric assertion \eqref{flat93} we need the
average extension of Section \ref{avg81} to be admissible.
Take the notation \(P,Z,\sigma_\omega,
\lambda_\omega,C,\phi,A\) of Section \ref{avg81}, with
\(F\) admissible, and set \(A(0)=0\). Write \(\bar B\)
for an old tensor supplied with singleton legs on \(Z\).

\paragraph*{\normalfont\itshape A bound with several possible groupings.}
We reduce the possible assignments of Section~\ref{avg81} to a finite
direct sum indexed by multiplicities.

We first show that for \(B\ne0\) and integral \(T_j\ne0\),
\(1\le j\le k\),
\begin{equation}\label{many96}
 \bar B\preceq\bigoplus_j T_j
 \quad\Longrightarrow\quad \phi(B)\le\sum_j A(T_j).
\end{equation}
Take \(B\) integral by rescaling. Put \(c_j=A(T_j)\ge1\)
and \(H=\sum_j c_j\). Fix \(L\ge1\). For each
\(b\in\{0,\ldots,L\}^k\) with \(\sum_j b_j\le L\), set
\[
 M_b=\left\lceil H^L/\prod_j c_j^{b_j}\right\rceil,\qquad
 V_b=\bigotimes_j T_j^{\otimes(b_j+1)} .
\]
Choose a single assignment \(\omega_b\) minimizing
\(F((V_b)_\omega)\). It gives
\(F((V_b)_{\omega_b})\le C\sum_j(b_j+1)\log c_j\)
by averaging. On the old names form
\[
 W_L=\bigoplus_b D_{M_b}\otimes (V_b)_{\omega_b}.
\]
We claim \(B^{\otimes L}\preceq W_L\).

Indeed apply the assumed comparison at power \(nL\).
At that power a word in the direct sum with multiplicities
\(m_j\) has type \(b_j=\lfloor m_j/n\rfloor\).
The number of words of one type is at most \(M_b^n\)
since each has weight \(\prod_j c_j^{m_j}\ge
\prod_j c_j^{nb_j}\) and the total weight is \(H^{nL}\).

In \(W_L^{\otimes n}\) keep only the constant block \(b\)
in all \(n\) factors. Its diagonal can assign a distinct
index to every such word. For fixed multiplicities,
\(n(b_j+1)\ge m_j\). At all surplus factors select fixed
nonzero entries \(t_j\) of \(T_j\), multiplying the desired
tensor by \(\prod_j t_j^{n(b_j+1)-m_j}\). This nonzero
scalar is common to the multiplicity vector.

For each term of the given approximation and each fixed
multiplicity vector, restrict its local matrices to the
input columns of a word. The outputs at the new names are
singletons, so their covectors can be tensored into the old
matrices according to \(\sigma_{\omega_b}\).

Reorder the
factors to match the word, and include the selections on
surplus factors. At each old name use these matrices on
the columns of the corresponding diagonal index, setting
all other columns to zero. The common diagonal sums the
word contributions exactly.

Divide the term coefficient
by the surplus scalar. This is allowed by the equivalent
form of Section \ref{ord94}. There are at most
\((nL+1)^k\) multiplicity vectors and all matrices still
have entries in \(\{-1,0,1\}\). Here is the precision calculation for this
regrouping.

Fix \(\eta>0\)
and \(C'\ge1\). Use rate \(\eta/(4L)\) and exponent
\(C'+1\) at power \(nL\). Before rounding, the error
is unchanged, since all terms of each multiplicity
vector were divided by exactly the integer supplied by
its surplus factors. The number of terms is at most
\[
 J_n=(nL+1)^k e^{\eta n/4}\le e^{\eta n/2}
\]
for large \(n\), with \(L,k\) fixed. Write \(Y_p\)
for the alphabet of \(W_L\) at \(p\) and set
\[
 H_L=\log\left(\max(1,\|W_L\|_\infty)
                       \prod_{p\in P}\max(1,|Y_p|)\right).
\]
Every regrouped sign image of \(W_L^{\otimes n}\)
is integral with entries of magnitude at most
\(e^{H_Ln}\). Thus the divided coefficient, even if
negative, can first be reduced modulo one. Truncate its
fractional part after
\[
 b_n=\left\lceil (C'+H_L+\eta+2)n/\log2\right\rceil
\]
binary places and use one copy of the image per nonzero
digit. The count and total error now satisfy
\[
 b_nJ_n\le e^{\eta n},\qquad
 e^{-(C'+1)nL}+J_ne^{H_Ln}2^{-b_n}\le e^{-C'n}.
\]
These estimates also hold uniformly for \(1\le C'\le
n^{1/3}\) once \(n\) exceeds a fixed threshold, since
\(b_n=O_{L,\eta,W_L}(n^{4/3})\) in this range. For the
cubic comparison of Section \ref{cubic108}, the initial
threshold \(nL\ge A_{\eta/(4L)}(C'+1)^3\) follows from
\(n\ge 8A_{\eta/(4L)}(C')^3\). This proves the claimed
comparison in both versions.

Admissibility gives \(LF(B)\le F(W_L)\). Since
\(\prod_j c_j^{b_j}\le H^L\), rounding up introduces at most
a factor of two. Hence
\[
 \begin{aligned}
 F(D_{M_b}\otimes(V_b)_{\omega_b})
 &\le g(P)\log M_b+C\sum_j(b_j+1)\log c_j\\
 &\le C\left(L\log H+\log2+\sum_j\log c_j\right),
 \end{aligned}
\]
using \(g(P)\le C\). Embed each block by zero extension
and apply \eqref{sum79} to at most \((L+1)^k\) blocks to get
\[
 LF(B)\le C\left(L\log H+\log2+\sum_j\log c_j\right)
                      +g(P)k\log(L+1).
\]
Divide by \(LC\) and let \(L\to\infty\) to get
\eqref{many96}.

\paragraph*{\normalfont\itshape An infimum and normalized translations.}
We normalize the infimum so that the extension agrees with the original
functional of Section~\ref{avg81}.

For nonzero \(U\) on the enlarged list put
\[
 p(U)=\inf\left\{
 \frac{\sum_j A(T_j)}{\phi(B)}:
 B\ne0,\quad \bar B\otimes U\preceq\bigoplus_j T_j
 \right\},
\]
taking nonzero integral resources and setting \(p(0)=0\).
The unit choice gives \(p(U)\le A(U)\) after clearing
denominators. Equation \eqref{many96} gives \(p(1)=1\).
Transitivity gives monotonicity for comparison and local
maps. To prove subadditivity take data \((B,T_j)\) for
\(U\) and \((B',T_i')\) for \(U'\). Tensor the first
comparison with \(\bar B'\), the second with \(\bar B\),
and use \eqref{ds94}. The new denominator is
\(\phi(B)\phi(B')\) and the numerator is
\[
 \phi(B')\sum_j A(T_j)+\phi(B)\sum_i A(T_i').
\]
Taking the two infima proves subadditivity. Also
\[
 p(U\otimes W)\le A(W)p(U),\qquad
 p(U\otimes\bar V)=\phi(V)p(U)
\]
for old \(V\). The first inequality tensors every resource
with \(W\), distributing it over the direct sum. For the
reverse inequality in the second formula absorb \(V\ne0\)
into \(B\) in data for \(U\otimes\bar V\).

The compact convex family of normalized functions with
these properties and \(0\le p\le A\) is invariant under
normalized translations by nonzero tensors. In particular
comparison monotonicity is preserved by Section \ref{ord94}.
The argument of Section \ref{avg81} gives a multiplicative
member and its \(C\)-scaled logarithm is the desired
extension. The exact sum law follows as in Section
\ref{separ95}. Thus under the average bound the extension
can be chosen admissible.

For arbitrary sets of names impose the laws, old values
and average bounds on finite tests. Every finite collection
uses only finitely many new names and finitely many old
names including all their images. Include a fixed old
name if necessary. The finite result applies on that list.

Every nonzero test has the prescribed average as a finite
upper bound and zero as lower bound, so compactness of the
product of these intervals proves the extension in general.

\subsection{The metric obtained by rescaling a ruled triangle}\label{tan97}
We study a tangent metric obtained from three points. The parallelogram
identity of Section~\ref{para100} will imply the squared distance
inequality.

We take the base point
where the distance function is differentiable. This allows
both signs of the horizontal coordinate in the same limit.

\subsubsection{Adjoining segments}\label{sub97part1}
To realize division points for all pairs simultaneously, we use the
extension of Section~\ref{adm96}.

Start with a tensor functional on any set of names.
Admissibility, when assumed, will be preserved. Adjoin for
every \(x,y\) and \(r\in[0,1]\) a name \([x,y]_r\) at
distances \(r d(x,y),(1-r)d(x,y)\) from \(x,y\).
Indeed for any finite set of requirements take a common
uniform variable on \([0,1]\) and assign the new name to
\(y\) if the variable is at most \(r\), and to \(x\)
otherwise.

This is a finite mixture after partition at
the finitely many thresholds. Sections \ref{avg81} and
\ref{adm96} give the upper bounds, which must be equalities
by the triangle inequality. For arbitrary finite sets of
requirements the distances between any two names are
bounded by the sums of their distance bounds to a fixed
old point.

Moving legs there gives compact coordinate
intervals as in Section \ref{min92}. Compactness therefore
gives a simultaneous extension. Iterate countably often
and take the union, evaluating a finite test in any stage
containing all its names. Identify points of distance zero,
which does not affect values by the movement bound.

Section \ref{unique82} gives uniqueness. In particular
subsegments have the expected parameters. The average
extension applied once more, with two assignments of
weights \(1-r,r\), gives for any placed tensor
\begin{equation}\label{conv97}
 F(T;([x_v,y_v]_r)_v)\le(1-r)F(T;x)+rF(T;y)
\end{equation}
because the newly adjoined points must coincide up to
distance zero with the existing division points.
For the binary diagonal this gives convexity of the
distance between two segments with a common parameter.

\paragraph*{\normalfont\itshape The limit at a differentiability point.}
We choose a point of differentiability so that the two horizontal
directions in Section~\ref{tan97} have the same first variation.

Let \(\gamma\) be a unit speed segment parametrized on
an interval about zero. Let \(z\) be a point and put
\(L(s)=d(\gamma(s),z)\), \(h=L(0)>0\).
Suppose \(L'(0)=\beta\). This convex \(1\)-Lipschitz
function is differentiable except at countably many
interior points. For \(s\in\mathbb R,\ t\ge0\) take
\[
 X_\epsilon(s,t)=[\gamma(\epsilon s),z]_{\epsilon t}
 \qquad(\epsilon\downarrow0).
\]
For small enough \(\epsilon\) every fixed finite list
is defined. More generally allow names given by paths
\(x_\epsilon\) with \(d(x_\epsilon,\gamma(0))=O(\epsilon)\).
The functionals \(\epsilon^{-1}F\) at such names have
a common cluster limit \(F_*\) by the movement bound.
One may take a subnet tending to zero in the product of
the eventual compact intervals, filling undefined or
initially unbounded coordinates by zero until their
bounds hold.

The tensor laws and admissibility are closed
and preserved. Denote the limiting distance by \(d_*\)
and omit path subscripts in it. Pointwise division along
paths gives division in the limit, with uniqueness as above.

We claim the map \(X\) takes affine division to metric
division. For \(u=(s,t)=(1-r)u_1+ru_2\) put
\(Z_\epsilon=[X_\epsilon(u_1),X_\epsilon(u_2)]_r\),
\(A_\epsilon=\gamma(\epsilon s)\). Convexity gives
\begin{align*}
 d(A_\epsilon,Z_\epsilon)&\le
 \epsilon\sum_{i=1}^2 r_i t_i L(\epsilon s_i)
                         =\epsilon th+o(\epsilon),\\
 d(Z_\epsilon,z)&\le\sum_{i=1}^2r_i(1-\epsilon t_i)L(\epsilon s_i)
                  =L(\epsilon s)-\epsilon th+o(\epsilon),
\end{align*}
where \(r_1=1-r,r_2=r\). The linear terms in \(s_i\)
combine by differentiability. Both bounds are equalities
up to \(o(\epsilon)\) by the triangle inequality.
They hold also for \(Z_\epsilon'=X_\epsilon(u)\).

For either path \(V=Z,Z'\) set
\(V_\epsilon^+=[V_\epsilon,z]_{\epsilon t}\).
Then
\[
 d_*(A,V)=d_*(V,V^+)=th,\qquad d_*(A,V^+)=2th .
\]
The last lower bound follows by subtracting
\(d(V_\epsilon^+,z)=(1-\epsilon t)d(V_\epsilon,z)\)
from \(L(\epsilon s)\). Thus each \(V\) is a midpoint
and
\[
 d_*(Z,Z')\le\tfrac12d_*(Z^+,(Z')^+)
                   \le\tfrac12d_*(Z,Z')
\]
by convexity first in the limit and then before passage
to the limit. This proves the claim, including \(t=0\).

\paragraph*{\normalfont\itshape Translation invariance on the half-plane.}
Affine division shows that the distance in Section~\ref{tan97}
depends only on the difference of the two arguments.

Write \(w(u,v)=d_*(X(u),X(v))\).
Vertical distances are \(h|t-t'|\) and horizontal distances
at height zero are \(|s-s'|\). At equal height the latter
is an upper bound by convexity before passage to the limit.
Simultaneous horizontal translation leaves \(w\) unchanged,
since the resulting function on the entire real line is
convex by the claim and bounded by \(|s-s'|+h|t-t'|\).

For \(t<t'\), extend the straight line through \(u,v\)
to height zero and to any larger height. By affine division
the distance per unit height is constant along it.
Horizontal translation shows this constant depends only
on its slope. Thus simultaneous vertical translation also
preserves the distance of the pair.

For \(t=t'\) use
continuity, perturbing the second height upwards. It follows
that \(w(u,v)=N(u-v)\) for a seminorm on \(\mathbb R^2\).
Indeed translate any finite configuration into the half-plane.
The triangle inequality there gives subadditivity, affine
division gives positive homogeneity and symmetry gives
evenness.

The seminorm distance is itself realized by a
tensor functional on the whole plane by taking a cluster
limit after translating the positions up by integers tending
to infinity. The coordinate bounds again follow by moving
to a common point.

We have
\begin{equation}\label{N97}
 N(1,0)=1,\quad N(0,1)=h,\qquad
 |\beta s-ht|\le N(s,t),\qquad N(s,-1)\le L(s)
\end{equation}
with the last inequality on the original interval.
The lower bound follows by subtracting distances to \(z\)
for two paths, using
\((1-\epsilon t)L(\epsilon s)=h+\epsilon(\beta s-ht)+o(\epsilon)\).
For the last bound compare
\(\gamma(\epsilon s)=[\gamma(0),\gamma(s)]_\epsilon\)
with \([\gamma(0),z]_\epsilon\).

\subsubsection{Consequence of the parallelogram identity}\label{sub97part4}
We turn the identity of Section~\ref{para100} into a supporting affine
function for the squared distance after subtraction of the quadratic term.

For a seminorm realized by a tensor functional we need the parallelogram law
\begin{equation}\label{para97}
 N(u+v)^2+N(u-v)^2=2N(u)^2+2N(v)^2 .
\end{equation}

\begin{inputclaim}[Quadratic convexity along segments]\label{res:cat97}
Assume \eqref{para97} for the seminorms of this construction.
For \(0\le r\le1\),
\begin{equation}\label{cat97}
 d([x,y]_r,z)^2\le(1-r)d(x,z)^2+rd(y,z)^2
                              -r(1-r)d(x,y)^2 .
\end{equation}
\end{inputclaim}
\begin{proof}
By polarization \(N(s,t)^2=s^2+2bst+h^2t^2\).
Indeed the parallelogram identity makes
\((N(u+v)^2-N(u-v)^2)/4\) additive in \(u\) by the
midpoint equation and vanishing at zero, hence linear
by continuity, and symmetric in \(u,v\).
The lower bound in \eqref{N97} implies
\((1-\beta^2)s^2+2(b+\beta h)st\ge0\) for all \(s,t\),
so \(b=-\beta h\). Consequently
\[
 L(s)^2\ge h^2+2h\beta s+s^2 .
\]
Set \(H(s)=L(s)^2-s^2\). Translating the origin to any interior
differentiability point \(a\) of \(L\) with \(L(a)>0\) gives
\[
 H(s)\ge H(a)+2(L(a)L'(a)-a)(s-a).
\]
At a zero \(a\), \(L(s)=|s-a|\), so \(H\) is affine.
Otherwise \(H\) agrees with the supremum of its affine supports
at the dense set of differentiability points. Each support lies
below every chord on its interval, hence so does \(H\) by continuity.
Rescaling the unit-speed parameter gives \eqref{cat97}.
For \(d(x,y)=0\) the segment is constant.
\end{proof}

\subsection{From nearly maximal opposite distances to a flat}\label{approx98}
We apply the tangent construction of Section~\ref{tan97} to nearly maximal
opposite distances and control the error uniformly in the other points.

We prove \eqref{flat93} assuming \eqref{para97}. We use
the extra center of Section \ref{aux93}, which may always
be included in the application. Alternatively in the
absence of a center, \eqref{cat97} at the midpoint \(m\)
of \(a,b\) gives
\begin{align*}
 d(q,q')^2&\le2d(q,m)^2+2d(q',m)^2\\
 &\le d(q,a)^2+d(q,b)^2+d(q',a)^2+d(q',b)^2-d(a,b)^2 .
\end{align*}
Use \(a,b,q,q'\) for the images of the left, right, upper
and lower vertices in \eqref{near93}. The last calculation
shows \(d(a,b)^2+d(q,q')^2\le512\), since the side
lengths are at most \(8\sqrt2\). In particular the sum
of the two lengths is at most \(32\).

\paragraph*{\normalfont\itshape A uniform choice of the tangent triangle.}
We quantify the nondegeneracy of the tangent metric of Section~\ref{tan97}
using the two diagonal lengths.

We show that for each \(\rho>0\), if \(\gamma\) in
\eqref{near93} is sufficiently small, the construction
of Section \ref{tan97} gives a Euclidean half-plane with
three points \(A,B,Q\) within \(\rho\) respectively of
\[
 A_0=(-8,0),\qquad B_0=(8,0),\qquad Q_0=(0,8).
\]
Work in the segment extension of the given admissible
functional \(f\). To make the choice explicit, take
\[
 0<\delta\le\min(1/2,\rho/10),\qquad \gamma=\delta^2/32.
\]
Write \(x=d(a,b)\), \(y=d(q,q')\). Then
\[
 (x-16)^2+(y-16)^2=x^2+y^2+512-32(x+y)
                  \le32\gamma=\delta^2 .
\]
At the midpoint \(m\) of \(a,b\) we have
\[
 d(m,q)^2,\ d(m,q')^2\le128-x^2/4\le64+8\delta
                   \le(8+\delta/2)^2 .
\]
Since the distances sum to at least \(16-\delta\), each
is at least \(8-3\delta/2\). Parametrize the base by arc
length and choose a differentiability point \(o\) of the
distance to \(q\) within \(\delta/2\) of \(m\). With \(o\)
as origin write \(-u,v\) for the endpoint parameters.
Then
\[
 |u-8|,\ |v-8|\le\delta,\qquad |h-8|\le2\delta,\qquad
 h=d(o,q)\ge7 .
\]
By \eqref{N97} and the quadratic formula of Section
\ref{tan97},
\[
 h^2-2h\beta u+u^2\le128,\qquad
 h^2+2h\beta v+v^2\le128 .
\]
For \(z=u,v\) we have
\(128-h^2-z^2\le128-(8-2\delta)^2-(8-\delta)^2
\le48\delta\). Thus \(2\min(u,v)|\beta|h\le48\delta\),
so \(|\beta|h\le4\delta\) and \(|\beta|<1\).
The map
\[
 (s,t)\longmapsto (s-\beta ht,\ h\sqrt{1-\beta^2}\,t)
\]
identifies the limiting half-plane with the ordinary upper
half-plane. Its points \(A=(-u,0),\ B=(v,0)\) are within
\(\delta\) of their targets. For
\(Q=(-\beta h,h\sqrt{1-\beta^2})\), use
\(1-\sqrt{1-\beta^2}\le|\beta|\) to obtain
\[
 |Q-Q_0|\le |h-8|+2h|\beta|\le10\delta\le\rho .
\]

\paragraph*{\normalfont\itshape Control of all the other names.}
In the same limit use for each old point \(x\) the path \([o,x]_\epsilon\),
denoted by \(x^*\) in the limit. By \eqref{conv97}
(Section~\ref{sub97part1}) and the zero value at a common point,
\begin{equation}\label{rad98}
 F_*(U;x^*)\le f(U;x),\qquad
 d_*(x^*,y^*)\le d(x,y).
\end{equation}
For \(x=a,b,q\) these are precisely \(A,B,Q\).
Set \(c=(0,3)\). For a list point \(p\) in the unit
ball put \(w=p+c\). It belongs to the triangle with
vertices \(A_0,B_0,Q_0\), since \(w_2\ge0\) and
\(|w_1|+w_2\le5<8\). Its barycentric weights are
\[
 \lambda_Q=w_2/8,\quad
 \lambda_A=(1-\lambda_Q-w_1/8)/2,\quad
 \lambda_B=(1-\lambda_Q+w_1/8)/2.
\]
Let \(w'=\sum_{V=A,B,Q}\lambda_V V\), so
\(|w-w'|\le\rho\). By \eqref{cat97} of Proposition~\ref{res:cat97} on the limit space,
\[
 d_*(p^*,w')^2\le\sum_V\lambda_V
        (d_*(p^*,V)^2-|w'-V|^2).
\]
Indeed on the Euclidean half-plane the function
\(x\mapsto d_*(p^*,x)^2-|x|^2\) is convex by
\eqref{cat97}, and
\(\sum_V\lambda_V|w'-V|^2=\sum_V\lambda_V|V|^2-|w'|^2\).
The bound \eqref{rad98} and the original edge inequalities
give \(d_*(p^*,V)\le|w-V_0|\le12\). Since
\(\big||w'-V|-|w-V_0|\big|\le2\rho\), put
\(a_V=|w-V_0|\), \(b_V=|w'-V|\). Then
\[
 d_*(p^*,V)^2-b_V^2
 \le (a_V-b_V)_+\,2a_V\le48\rho .
\]
Summing with the barycentric weights and using \(|w-w'|\le\rho\) gives
\[
 d_*(p^*,p+c)\le\sqrt{48\rho}+\rho .
\]
In particular we may use
\[
 \delta=\min(1/2,\xi/20,\xi^2/1920),\quad
 \gamma=\delta^2/32,\quad \rho=10\delta,
\]
since then \(\sqrt{48\rho}\le\xi/2\) and \(\rho\le\xi/2\).

Restrict \(F_*\) to the half-plane and center coordinates
at \(c\). The ball of radius two about \(c\) lies in the
half-plane. Section \ref{min92} gives a homogeneous
admissible flat \(G\) bounded there by the centered
functional. Thus movement and \eqref{rad98} give
\[
 G(U;p)\le F_*(U;p+c)\le F_*(U;p^*)+\xi\sum_v\log n_v
             \le f(U;p)+\xi\sum_v\log n_v .
\]
All choices were independent of \(U\) and its alphabet
sizes. This proves \eqref{flat93} and completes the
deduction of \eqref{cert91} from \eqref{para97}.

\subsection{A polynomial decomposition with two rank bounds}\label{poly99}
We decompose the identity into coefficients of a polynomial matrix.
Section~\ref{para100} uses the ranks of two different arrangements of the
same coefficients.

We prove the identity.
For a vector \(I=(I_0,\ldots,I_{n-1})\) of nonnegative
integers put
\[
 |I|=\sum_r I_r,\qquad w(I)=\sum_r(2r+1)I_r,\qquad
 \mathcal P(n,m,l)=\{I:w(I)=m,\ |I|=l\}.
\]
Write \(\mathcal A=\mathcal P(n,m,l)^2,\ \mathcal B=\mathcal P(n',m',l')^2,\ D=4(m+m')\).
Let \(R(j)\) count ordered pairs of finitely supported
vectors of nonnegative integers of total weight at most
\(j\), with indices starting at zero. There are rational
matrices \(\Psi_j\) indexed by \(\mathcal A\times\mathcal B\)
satisfying
\begin{align}
 \sum_{j=0}^D\Psi_j&=\operatorname{Id},\qquad
 \operatorname{rank}\Psi_j\le(j+1)R(j),\notag\\
 \operatorname{rank}\Psi_j^\natural&\le(D-j+1)R(D-j),\qquad
 \Psi_j^\natural((x,y),(z,w))=\Psi_j((x,w),(z,y)).
 \label{rank99}
\end{align}

\paragraph*{\normalfont\itshape The one-particle matrix.}
We construct the matrix whose symmetric powers give the decomposition of
Section~\ref{poly99}.

Use an indeterminate \(T\). Define
\[
 H_{rb}=[v^b]\frac{(1+v)^r}{(1+T^2v)^{r+1}} .
\]
It has degree at most \(2b\) in \(T\). This is the
recursion \(H(r,b+1)\), since multiplication
by \(1+T^2v\) gives \(1\) at \(r=0\) and \(1+v\) times
the preceding series for \(r>0\).

\begin{lemma}[Orthogonality of the coefficient arrays]\label{res:gram99}
For all integers \(a,b\ge0\),
\begin{equation}\label{gram99}
 \sum_{r\ge0}(1-T^2)T^{2r+1}H_{ra}H_{rb}
       ={\bf1}_{a=b}T^{2a+1}.
\end{equation}
\end{lemma}
\begin{proof}
Summing with variables \(u^av^b\) gives
\[
 \frac{(1-T^2)T}
 {(1+T^2u)(1+T^2v)-T^2(1+u)(1+v)}
 =\frac{T}{1-T^2uv}.
\]
The \(r\)-th term is divisible by \(T^{2r+1}\), so summation is
coefficientwise finite in \(T\). Extracting \([u^av^b]\) from
\(\sum_{j\ge0}T^{2j+1}(uv)^j\) gives \eqref{gram99}.
\end{proof}

Use indices \(A_i\) for \(0\le i<n\) and \(B_b\) for
\(0\le b<n'\). Define a matrix \(P\) by
\[
 \begin{array}{ll}
 P_{A_i A_k}={\bf1}_{i=k}T^{2i+1},&
 P_{A_i B_b}=T^{2i+1}H_{ib},\\
 P_{B_b A_i}=(1-T^2)H_{ib}T^{2i+1},&
 P_{B_b B_c}={\bf1}_{b=c}T^{2b+1}.
 \end{array}
\]
By \eqref{gram99} of Lemma~\ref{res:gram99},
\[
 P_{de}=\sum_{r\ge0}T^{2r+1}L_{dr}K_{re},\qquad
 \begin{array}{ll}
 L_{A_i r}=K_{r A_i}={\bf1}_{i=r},\\
 L_{B_b r}=(1-T^2)H_{rb},\quad K_{r B_b}=H_{rb}.
 \end{array}
\]
Assign weights on the first and second indices
\[
 (u_{A_i},v_{A_i})=(2i+1,2i+1),\qquad
 (u_{B_b},v_{B_b})=(2b+2,2b).
\]
By the degree bound on \(H\),
\(P^*_{de}=T^{u_d+v_e}P_{de}(T^{-1})\) is polynomial.
For indices of the same kind \(P^*_{de}=P_{de}\).
Double the indices with a binary digit \(\sigma\in\{0,1\}\).
Define
\[
 M_{\sigma d,\tau e}=
 \begin{cases}
 P_{de}&\sigma\ne\tau,\\
 P^*_{de}&\sigma=\tau,\ d,e\text{ of different kinds},\\
 0&\text{otherwise}.
 \end{cases}
\]
Flipping the binary digit on all \(B\)-indices only, in covectors and
columns, replaces every entry by its reversal of degree
\(u_d+v_e\). This follows by considering the two kinds
separately and using that reversal twice is the identity.

\paragraph*{\normalfont\itshape Passing to monomials.}
We take coefficients of monomials to obtain the identity on the index sets
of Section~\ref{poly99}.

Write \(x=(x_1,x_2),y=(y_1,y_2)\), and similarly for
\(z,w\). Define multiplicities on the first and second indices by
\[
 \begin{array}{c|cccc}
 &0A&0B&1A&1B\\\hline
 I&x_1&y_1&z_2&w_2\\
 J&x_2&y_2&z_1&w_1 .
 \end{array}
\]
With commuting variables \(Z_{\tau e}\) let
\[
 \Phi((x,y),(z,w);T)=
 [Z^J]\prod_{\sigma,d}
      \left(\sum_{\tau,e}M_{\sigma d,\tau e}Z_{\tau e}\right)^{I_{\sigma d}},
 \qquad \Psi_j=[T^j]\Phi .
\]
The sum of weights on the first and second indices in each contributing
product is \(D\). The \(A\)-indices contribute \(4m\),
and the \(B\)-indices contribute \(2(m'+l')+2(m'-l')\).
Thus the degree is at most \(D\). At \(T=1\) every covector
of kind \(B\) must go to a column of kind \(B\), because
the other entries have the factor \(1-T^2\) before
reversal.

The number of \(B\)-letters is \(2l'\) on
both sides, so every \(A\)-covector must also preserve its
kind. The only remaining entries flip the binary digit and preserve
the index, with coefficient one. The monomial condition
is then \(x=z,\ y=w\), proving the sum formula.

Reversal of the whole coefficient reverses each factor
with its indicated degree. The binary digit flip on \(B\) exchanges
the binary digits in both \(B\)-multiplicities. Thus in the reversed
expression the digit-zero data depend on \(x,w\) and the
digit-one data on \(z,y\).

More precisely, for arbitrary
multiplicities let \(\mathcal M(I,J;T)\) denote the coefficient
in the definition of \(\Phi\). To compute the entry of
\(\Psi_j^\natural\), first substitute \((x,w),(z,y)\) for
the two arguments, and only then exchange the \(B\)-binary digits.
The resulting arrays are
\[
 \begin{array}{c|cccc}
       &0A&0B&1A&1B\\\hline
 \widetilde I&x_1&y_2&z_2&w_1\\
 \widetilde J&x_2&y_1&z_1&w_2 .
 \end{array}
\]
Thus for \(0\le j\le D\),
\[
 \Psi_j^\natural((x,y),(z,w))
 =[T^{D-j}]\mathcal M(\widetilde I,\widetilde J;T).
\]
Indeed, for covector-to-column counts \(n_{de}\) (including
binary digits in the indices), the reversal multiplies a term
evaluated at \(T^{-1}\) by
\(T^{\sum_{de}n_{de}(u_d+v_e)}=T^D\).
The simultaneous permutation of covectors and columns preserves
the product of covector multinomial coefficients. In particular
this uses reversal at the fixed bound \(D\), even for an
entry whose degree is strictly smaller. After both
permutations the data of digit zero are \((x_1,y_2;x_2,y_1)\)
and those of digit one are \((z_2,w_1;z_1,w_2)\).

\paragraph*{\normalfont\itshape Counting the intermediate monomials.}
By counting the possible intermediate exponents, we bound the two ranks in
Section~\ref{poly99}.

For the coefficient of any degree \(h\ge0\) one may
first restrict the sum in the factorization of \(P\) to
\(0\le r<n+h+1\). Every omitted summand
is divisible by \(T^{h+1}\), and products and extraction
of the \(Z\)-coefficient preserve congruences modulo
\(T^{h+1}\). Only the opposite-digit entries use this
factorization. All same-digit entries have already been
formed by polynomial reversal or set to zero.

For each binary digit \(\sigma\) replace the part going to the
other binary digit in each covector by \(\sum_r L_{dr}U_{\sigma r}\),
leaving its same-digit part unchanged. Expand the product
of the covectors of binary digit \(\sigma\) in these new variables.
Denote the coefficient of \(U_\sigma^{I'}\) by
\(C_{\sigma,I'}(Z_\sigma)\), a polynomial also depending
on \(T\) and on the covector multiplicities of this binary digit.
Substitute
\[
 U_{\sigma r}=T^{2r+1}\sum_e K_{re}Z_{1-\sigma,e}.
\]
This recovers \(\Phi\) after extracting the column
coefficient. For intermediate exponents \(I',J'\)
on binary digits zero and one, the contribution is
\(T^{w(I')+w(J')}\) times the product
\[
 \left([Z_0^{J_0}]C_{0,I'}(Z_0)
       \prod_r\left(\sum_e K_{re}Z_{0e}\right)^{J'_r}\right)
 \left([Z_1^{J_1}]C_{1,J'}(Z_1)
       \prod_r\left(\sum_e K_{re}Z_{1e}\right)^{I'_r}\right).
\]
Write \(A_{I',J'}\) and \(B_{I',J'}\) for the two factors
and put \(s=w(I')+w(J')\). For each pair with \(s\le j\)
its contribution to \(\Psi_j\) is
\[
 \sum_{a=0}^{j-s}
 \big([T^a]A_{I',J'}(x,y)\big)
 \big([T^{j-s-a}]B_{I',J'}(z,w)\big).
\]
Each product has rank at most one, since its two factors
depend on disjoint arguments. Consequently
\[
 \operatorname{rank}\Psi_j
 \le\sum_{I',J':\,s\le j}(j-s+1)\le(j+1)R(j).
\]
For the permuted multiplicities above the same factors still
depend separately on \((x,y)\) and \((z,w)\). Replacing \(j\)
by \(D-j\) gives the second bound of \eqref{rank99}, including
the endpoint \(j=D\).

\subsection{The eight-point inequality and the parallelogram law}\label{para100}
We apply the two rank bounds of Section~\ref{poly99} to eight points and
specialize to a seminorm.

In this subsection
\(ab\) in a distance formula denotes \(d(a,b)\).

\paragraph*{\normalfont\itshape The common growth constant.}
Use the sets of Section \ref{poly99} and natural logarithms.
Let
\[
 c=\sup_{m\ge1,\ n,l,\ \mathcal P(n,m,l)\ne\varnothing}
       \frac{\log|\mathcal P(n,m,l)|}{\sqrt m}.
\]
It is positive by the vectors \((1,0,1),(0,2,0)\).
For \(t>0\) the number of vectors of weight \(m\) is
bounded by \(e^{tm}\prod_{j\ge1}(1-e^{-tj})^{-1}\).
Indeed the product counts partitions into all positive
parts and we only use odd parts. Its logarithm before the
factor \(e^{tm}\) is
\[
 \sum_{k\ge1}\frac1{k(e^{tk}-1)}
 \le\frac1t\sum_{k\ge1}k^{-2}\le2/t
\]
by nonnegative summation and integral comparison. Take
\(t=1/\sqrt m\) to see \(c\le3\). At weight zero there
is just the zero vector. Since length is at most weight,
grouping by the two weights and two lengths gives
\[
 R(j)\le(j+1)^4\exp(c\sqrt{2j})
\]
by \(\sqrt{j_1}+\sqrt{j_2}\le\sqrt{2j}\) for \(j_1+j_2\le j\).
Here one may truncate all indices at \(j+1\).

For \(0<c'<c\) take \(n,m,l\) giving ratio at least \(c'\).
Interleave \(k\) such vectors by putting the \(i\)-th
entry of vector \(r\) at \(ki+r,\ 0\le r<k\).
The total length is \(kl\), and the weight equals
\[
 \sum_{r=0}^{k-1}\big(km+(2r+1-k)l\big)=k^2m.
\]
The map is injective. Hence for all \(k\ge1\)
\begin{equation}\label{grow100}
 c'k\sqrt m\le\log|\mathcal P(kn,k^2m,kl)|\le ck\sqrt m .
\end{equation}
At \(k=0\) use one empty vector.

\paragraph*{\normalfont\itshape Two groupings of one summand.}
We apply both factorizations of Section~\ref{poly99} to the same nonzero
coefficient.

For eight points \(a,b,c_*,e,p,p',q,q'\), abbreviate
\[
 A=ap+c_*p'+aq+c_*q',\quad B=bp+ep'+eq+bq',
 \quad D_0=(pp')^2+(qq')^2 .
\]
For all \(x,y\ge0\) we prove
\begin{equation}\label{eight100}
 2(x\,ac_*+y\,eb)\le xA+yB+x^2+y^2+D_0/2 .
\end{equation}
Set \(k=\lfloor tx\rfloor,\ k'=\lfloor ty\rfloor\)
for \(t\to\infty\). Use \eqref{grow100} with these two
multipliers for the two sets of Section \ref{poly99}, so
\(D=4m(k^2+(k')^2)\). Write \(X=\log|\mathcal A|\),
\(Y=\log|\mathcal B|\). Place the first pair at \(a,e\)
and the column pair at \(c_*,b\). The identity has value
\(X\,ac_*+Y\,eb\) by the two diagonals. Thus by
\eqref{sum79} some nonzero \(\Psi_j\) has at least this
value less \(g(\{a,e,c_*,b\})\log(D+1)\).

For the grouping \((x,y)\mid(z,w)\), send the letters \((x,y)\) to
\(q\), the column letters to \(q'\), and use a diagonal
on \(q,q'\) of size the matrix rank. Indeed a rank
factorization \(\sum_i L_i(x,y)R_i(z,w)\) is obtained by
contracting the four incoming edge letters and rank index
at these two points with \(L_i,R_i\). The other ends of
the four edges are the output legs. This gives
\[
 F(\Psi_j)\le X(aq+c_*q')+Y(eq+bq')+
           qq'\big(5\log(D+1)+c\sqrt{2j}\big).
\]
Using the other grouping at \(p,p'\) gives
\[
 F(\Psi_j)\le X(ap+c_*p')+Y(bp+ep')+
           pp'\big(5\log(D+1)+c\sqrt{2(D-j)}\big).
\]
Add and use Cauchy--Schwarz on the two square roots.
By the lower bounds in \eqref{grow100} on the left and
the upper bounds on the right,
\begin{align*}
 4c'\sqrt m(k\,ac_*+k'\,eb)
 &\le 2c\sqrt m(kA+k'B)+c\sqrt{2DD_0}
         +O(\log(D+1)).
\end{align*}
Divide by \(2c\sqrt m\,t\), let \(t\to\infty\) for the
fixed \(m\), then let \(c'\uparrow c\). The remaining
term \(\sqrt{2(x^2+y^2)D_0}\) is at most
\(x^2+y^2+D_0/2\). This proves \eqref{eight100}.

\paragraph*{\normalfont\itshape Specialization to a seminorm.}
We choose the eight points of Section~\ref{para100} in a seminormed plane
and pass to the limit.

\begin{lemma}[A small second difference of the seminorm]\label{res:smooth100}
Let the distance be \(N(u-v)\). For any \(s,v\) and
integer \(k\ge1\) there exists \(z\) with
\begin{equation}\label{smooth100}
 N(z+v)+N(z-v)+2N(s)\le2N(z+s)+6N(v)/k .
\end{equation}
\end{lemma}
\begin{proof}
Put \(z_j=k^2s+jv\). For \(a_j=N(z_j)\) the reverse triangle inequality gives
\[
 \sum_{j=1}^k(a_{j+1}-2a_j+a_{j-1})
 =(a_{k+1}-a_k)-(a_1-a_0)\le2N(v).
\] Choose \(j\)
with second difference at most \(2N(v)/k\). For \(z=z_j\),
\[
 N(z+s)= (1+k^{-2})N(z-jv/(k^2+1))
 \ge N(z)+N(s)-2jN(v)/k^2 ,
\]
using \(N(z)\ge k^2N(s)-jN(v)\). This gives
\eqref{smooth100}.
\end{proof}

Apply Lemma~\ref{res:smooth100} to \((s,v)\) and \((v,s)\) to obtain \(z,w\), respectively.
In \eqref{eight100} use
\[
 a=z+s,\quad c_*=-a,\quad b=w+v,\quad e=-b,\quad
 p=s+v,\quad q=s-v,\quad p'=-p,\quad q'=-q.
\]
Then \(A=2(N(z-v)+N(z+v))\) and
\(B=2(N(w-s)+N(w+s))\). Hence
\[
 2ac_*-A\ge4N(s)-12N(v)/k,\qquad
 2eb-B\ge4N(v)-12N(s)/k .
\]
Set \(x=2N(s),y=2N(v)\) and let \(k\to\infty\).
As \(D_0=4(N(s+v)^2+N(s-v)^2)\), we obtain
\[
 2N(s)^2+2N(v)^2\le N(s+v)^2+N(s-v)^2 .
\]
Apply this inequality to \(s+v,s-v\) and divide by two
for the reverse inequality. This proves \eqref{para97}
and therefore \eqref{cat97}, \eqref{flat93} and
\eqref{cert91}.

\section{The four-cycle obstruction and square grids}\label{topic34}
We relate existence of the flat in Section~\ref{approx98} to a finite
assertion about the four-cycle. The geometric step is a rigidity estimate
uniform in the mesh of a square grid.

\subsection{A finite obstruction giving an admissible flat}\label{four101}
In this subsection we deduce existence of the flat in Section~\ref{min92} from
a finite obstruction on four vertices.

This identifies the existence
question in Section \ref{min92} with a specific obstruction
sufficient for that construction.

\subsubsection{The four-vertex obstruction}\label{sub101part1}
We state the four-vertex approximation whose failure suffices for the
construction of Section~\ref{min92}.

At names \(0,1,2,3\) let \(D_{ij}(d)\) denote the diagonal
of size \(d\) on the indicated pair. Set
\[
 S_N=D_{02}(2^N)\otimes D_{13}(2^N),\qquad
 T_{N,p}=D_{01}(2^p)\otimes D_{23}(2^p)
       \otimes D_{03}(2^{N-p})\otimes D_{12}(2^{N-p}).
\]
Use only incident letters at a name. Write
\(\mathcal M(N,J,\theta,\epsilon)\) for the existence of
\[
 \left\|\theta S_N-\sum_{j=1}^J
 2^{-h_j}\left(\bigotimes_{i=0}^3 A_{ji}\right)T_{N,p_j}
 \right\|_{\mathbb R/\mathbb Z,\infty}\le\epsilon
\]
with \(0\le p_j\le N,\ h_j\ge0\) integral and all matrices
sign matrices as in Section \ref{liou91}. Indeed the input
columns at each vertex are the two incident letters and
the output indices have \(2^N\) choices. Summing over the
four edge letters gives, at \(x=(x_0,x_1,x_2,x_3)\), the entry
\[
 \sum_{a,b=1}^{2^{p_j}}\sum_{c,d=1}^{2^{N-p_j}}
 A_{j0}(x_0;a,c)A_{j1}(x_1;a,d)
 A_{j2}(x_2;b,d)A_{j3}(x_3;b,c),
\]
with \(a,b,c,d\) on \(01,23,03,12\), respectively.
The finite obstruction is
\begin{equation}\label{ob101}
 \exists\,\delta>0,\ C\in\mathbb N,\quad
 \text{for arbitrarily large }N,\quad
 \forall J\le2^{\delta N},\quad
 \neg\mathcal M(N,J,2^{-CN},2^{-2CN}).
\end{equation}

\subsubsection{How the four-point condition enters}\label{sub101part2}
We apply separation from Section~\ref{separ95} to a direct sum of two edge
configurations.

\begin{inputclaim}[Failure of the four-point inequality]\label{res:tree101}
Assume \eqref{ob101}. There exists an admissible functional on
four names for which the following inequality fails.
\begin{equation}\label{tree101}
 d(0,2)+d(1,3)\le
 \max\{d(0,1)+d(2,3),d(0,3)+d(1,2)\}.
\end{equation}
\end{inputclaim}
\begin{proof}
Suppose every admissible functional on four names satisfies \eqref{tree101}.
For each \(L\ge1\), projection to either block and the
diagonal formula give
\(f(S_L)\le f(T_{L,L}\oplus T_{L,0})\). Section
\ref{separ95} gives
\[
 S_L\preceq T_{L,L}\oplus T_{L,0}.
\]
Given \(\eta>0,\ C'\ge1\), fix \(L\) with
\(3\log2\le\eta L\). Write \(N=Lm+r,\ 0\le r<L\).
Use \eqref{sign91} at power \(m\) with count rate
\(\eta/3\) and accuracy exponent \(2LC'\). At each
term expand the \(2^m\) common block words. A word with
\(i\) first blocks gives \(T_{Lm,Li}\) after reordering
the edge letters.

Restricting columns to that word preserves
the sign condition. To include \(S_r\), expand it into
\(4^r\) elementary nonzero entries. For each entry use
the same approximation tensored with this elementary
tensor. The latter is obtained from \(T_{r,0}\) by selecting
one consistent edge tuple and mapping it to the output
entry.

Hence these terms have \(p=Li\) at size \(N\).
Since the output supports of the elementary entries are
disjoint the accuracy is unchanged. Eventually
\[
 2LC'm\ge C'N,\qquad e^{\eta m/3}2^m4^r\le e^{\eta N}.
\]
This proves \(\mathcal M(N,J,\theta,e^{-C'N})\) for some
\(J\le e^{\eta N}\), uniformly in \(\theta\), for all large
\(N\). Taking \(\eta=\delta\log2,\ C'=2C+1\) contradicts
\eqref{ob101}. Thus \eqref{ob101} gives an admissible
functional violating \eqref{tree101}.
\end{proof}

\subsubsection{A nondegenerate half-plane}\label{sub101part3}
Extend the functional of Proposition~\ref{res:tree101} to include segments as in Section
\ref{tan97}.

If there were no nonconstant unit speed
segment and point \(q\) with positive distance function
\(L\) at an interior differentiability point where
\(|L'|<1\), then along every such segment from \(a\) to
\(b\) of length \(l>0\) we would have
\[
 d(q,\gamma(s))=\max\{d(q,a)-s,d(q,b)-(l-s)\}.
\]
The lower bound is the triangle inequality. By \eqref{conv97}
for the binary diagonal and the constant segment at \(q\),
\(s\mapsto d(q,\gamma(s))\) is convex. Where the
derivative is \(-1\), the supporting line evaluated at
zero gives the first upper bound. Where it is \(1\),
evaluation at \(l\) gives the second. At a zero the equality
holds directly. Density and continuity prove the formula
on the closed interval.

For a fourth point \(p\) choose
\(s=(l+d(p,a)-d(p,b))/2\in[0,l]\), so the two expressions
for \(p\) agree. Adding the formula for \(q\) gives
\[
 l+d(p,q)\le
 l+d(p,\gamma(s))+d(q,\gamma(s))
 =\max\{d(p,b)+d(q,a),d(p,a)+d(q,b)\}.
\]
For \(l=0\) the inequality follows by the triangle
inequality. This contradicts the chosen violation at
\(a=0,p=1,b=2,q=3\). Thus a differentiability point
with \(h>0,\ |\beta|<1\) exists. Sections \ref{tan97}
and \ref{para100} realize the Euclidean upper half-plane
by an admissible functional, via the linear change of
coordinates in Section \ref{approx98}. Centering at
\((0,1)\) and applying Section \ref{min92} supplies a
homogeneous admissible flat and hence the minimal member
of \(\mathcal K\). The remaining hypothesis \eqref{ob101} is proved in
Theorem~\ref{res:ob101}.

\subsection{The half-diagonal estimate as a square-grid comparison}\label{half102}
We reduce the half-diagonal estimate of Section~\ref{liou91} to a
comparison on a square grid.

We now turn to \eqref{half91}. Use the four unit positions \(\pm e_i\) in the plane, and
let \(R\) be the tensor recording equality on opposite
pairs with alphabet of cardinality \(w\ge2\). Put
\(u=\log w\). We will show, uniformly for admissible
Euclidean flats \(F\), that
\begin{equation}\label{half102eq}
 \|R/2-D\|_{\mathbb R/\mathbb Z,\infty}\le w^{-6},
 \quad \|D\|_\infty\le w^K
 \quad\Longrightarrow\quad F(D)\ge(4-\delta)u
\end{equation}
for fixed \(K\in\mathbb N,\delta>0\) and all sufficiently
large \(w\). This implies \eqref{half91} by applying it to
the admissible flat \(F(T;(0,-3)+8y)/8\), with
\(K\ge K'\) and \(\delta=\alpha/8\).

\paragraph*{\normalfont\itshape The three summands.}
We split the tensor of Section~\ref{liou91} into a rational part, a small
remainder and an even integral part.

Choose an integral \(Z\) with
\(\|R/2-D-Z\|_\infty\le w^{-6}\). Put
\[
 L_0=2D,\qquad L_2=2Z,\qquad L_1=R-L_0-L_2,\qquad
 b=w^{K+7}.
\]
In particular \(D\ne0\) by an entry with \(R=1\).
We have
\[
 \|L_1\|_1\le2w^4w^{-6}\le w^{-1},\qquad
 \|L_0\|_1,\|L_2\|_1\le b ,
\]
where the norm sums absolute entries. Indeed each entry
of \(L_2\) is bounded by \(1+2w^K+2w^{-6}\le8w^K\).
Both \(L_2\) and \(L_0+L_1\) are integral and \(L_2\)
is entrywise even. With
\[
 \rho=2(K+7)+1,\quad r=\rho+2,\quad
 \epsilon=\delta/(10r)
\]
we have \(3^r w^{-\rho} b^2=3^r/w\le1/2\) and
\(\log2\le\epsilon u\) for large \(w\).

\paragraph*{\normalfont\itshape The fixed grid and two resources.}
We specify the two direct sums that will dominate the opposite diagonals in
Section~\ref{half102}.

For a positive integer \(m\) take the names
\[
 \Lambda_m=\{-2+j/m:0\le j\le4m\}^2,\qquad
 P_m=\{-1+j/m:0\le j<2m\}^2 .
\]
Put \(D'\) equal to an integral nonzero scalar multiple
of \(D\) obtained by clearing denominators. Form \(T_1\)
as the direct sum over \(z\in P_m\) of copies of \(D'\)
at \(z\pm e_i\), using trivial factors elsewhere.
Let \(\mathcal E_m\) be all distinct unordered pairs of
grid points except opposite corners of the large square.
Put
\[
 T_2=\bigoplus_{\{p,q\}\in\mathcal E_m}
             D_{\{p,q\}}\big(\lceil \exp(u/|p-q|)\rceil\big).
\]
Here the exponential uses the natural base. For an arbitrary
tensor functional \(f\) on the names,
\begin{align}
 f(T_1)&\ge \max_{z\in P_m} f(L_0;z\pm e_i),&
 f(T_2)&\ge u\max_{\{p,q\}\in\mathcal E_m}
                  d_f(p,q)/|p-q| .\label{resources102}
\end{align}
These follow by block projection. On the Euclidean grid
translation invariance and \eqref{sum79} give
\[
 F(T_1)\le F(D)+c_m,\qquad F(T_2)\le u+c_m
\]
for a constant depending only on \(m\), since the rounding
of an alphabet contributes at most \(4\sqrt2\log2\) on any edge.

Let \(S\) be the product of one diagonal of size \(w^r\)
on each of the \(2m\) horizontal pairs
\((-1,t),(1,t)\) and \(2m\) vertical pairs
\((t,-1),(t,1)\), where \(t=-1+j/m,\ 0\le j<2m\).
Include also one diagonal of size \(w^{rq}\) on each
opposite corner pair of the large square, where \(q\)
is a nonnegative integer. Define
\[
 H=8m(r-1)+10\epsilon mr+8\sqrt2\,rq,\qquad
 \beta=\lceil H+1\rceil .
\]
The comparison to be proved for all sufficiently large
\(m\), with \(q\) depending only on \(m,\epsilon\), is
\begin{equation}\label{cross102}
 S\preceq T_1^{\otimes(2m+1)}\otimes T_2^{\otimes\beta}.
\end{equation}
Once it holds, admissibility gives
\[
 (8m+8\sqrt2\,q)ru=F(S)
 \le(2m+1)(F(D)+c_m)+\beta(u+c_m).
\]
Since \(\beta\le(8m+8\sqrt2\,q)r-8m+\delta m+2\),
\[
 (2m+1)F(D)\ge(8m-\delta m-2)u-(2m+1+\beta)c_m .
\]
Fix \(m\) with \(\delta m\ge7\) in the asserted range,
then \(q,\beta\), then take \(w\) so large that the final
constant is at most \(u\). This implies \eqref{half102eq}.

\subsection{Rigidity of the large square}\label{square103}
We prove a quantitative rigidity estimate for the large square of
Section~\ref{half102}. Its constants are independent of the mesh.

For the geometric part of \eqref{cross102} we extend an arbitrary tensor
functional on the grid by segments as in Section
\ref{tan97}. Suppose the distances of all pairs in
\(\mathcal E_m\) are bounded by their Euclidean distances.
Denote the corners in cyclic order by \(A,B,C,D\),
starting at the lower left and moving first to the right.
Write \(L=4\) for the side length, and
\(\Delta=d(A,C)+d(B,D)\). We have
\[
 \Delta^2\le2(d(A,C)^2+d(B,D)^2)\le8L^2
\]
by Section \ref{approx98}. Use coordinates rescaled to
\([0,1]^2\) and the interpolation
\[
 P(x,y)=[[A,B]_x,[D,C]_x]_y .
\]
Its distance between two arguments is at most \(L\) times
their coordinate \(\ell^1\) distance by \eqref{conv97}.
In the original coordinates write this map as \(\Phi\).
For any fixed \(m\) and \(\zeta>0\) there exists
\(\gamma>0\) such that
\begin{equation}\label{sq103}
 \Delta\ge8\sqrt2-\gamma
 \ \Longrightarrow\
 \big|d(\Phi(v),p)-|v-p|\big|\le\zeta
 \quad(v\in[-2,2]^2,\ p\in\Lambda_m).
\end{equation}

We give a quantitative proof uniform even in \(m\).
Take
\[
 t=\min\{1/4,(\zeta/108)^2\},\qquad \gamma=t^2 .
\]
Until the last step divide all distances by \(L=4\) and
use coordinates in \([0,1]^2\). Write \(a=d(A,C)\),
\(b=d(B,D)\). Since \(a+b\ge2\sqrt2-t^2/4\),
\[
 0\le4-a^2-b^2\le4-(a+b)^2/2\le t^2,\qquad
 (a-\sqrt2)^2+(b-\sqrt2)^2\le8-2\sqrt2(a+b)\le t^2.
\]
Thus \(|a^2-2|,|b^2-2|\le4t\), as \(a,b\le2\).
The four squared side lengths belong to \([1-t^2,1]\)
by the quadrilateral inequality.

\paragraph*{\normalfont\itshape Distances from a side to a corner.}
We estimate the deficit along a diagonal by the squared distance inequality
of Section~\ref{tan97}.

For \(X_s=[A,C]_s\) and \(V=B,D\) put
\[
 f_V(s)=(1-s)d(V,A)^2+s d(V,C)^2
            -s(1-s)a^2-d(V,X_s)^2 .
\]
By \eqref{cat97} on subsegments \(f_V\) is concave
and nonnegative, with zero endpoint values. Since
\(d(B,X_{1/2})^2+d(D,X_{1/2})^2\ge b^2/2\),
\[
 f_B(1/2)+f_D(1/2)\le 2-(a^2+b^2)/2\le t^2/2 .
\]
Writing \(1/2\) between \(s\) and the farther endpoint
gives \(f_V(s)\le2 f_V(1/2)\le t^2\).
In particular
\[
 d(B,X_t)^2\ge 1-2t^2-t(1-t)(2+4t)
             \ge(1-t)^2-6t^2 .
\]
Subtract squares and use \(1-t\ge3/4\) to obtain
\(d(B,X_t)\ge1-t-8t^2\). For \(E=[A,B]_x\) this gives
\(d(E,X_t)\ge x-t-8t^2\). Hence
\[
 (x-t)^2-16t^2\le d(E,X_t)^2
 \le(1-t)x^2+t d(E,C)^2-t(1-t)(2-4t).
\]
For the lower bound, when \(x<t\) the left side is
negative. Otherwise use
\((r-s)_+^2\ge r^2-2rs\) with \(r=x-t\le1,\ s=8t^2\).
The upper bound is \eqref{cat97}. Cancelling and dividing by
\(t>0\) gives
\[
 d(E,C)^2\ge 1+(1-x)^2-21t+4t^2 .
\]
By reindexing the corners the same lower estimate holds
from any side to either opposite corner. Put \(H=[D,C]_x\).
Applying the quadrilateral inequality to \(A,E,H,D\) gives
\[
 2(1+x^2)-42t\le d(A,H)^2+d(E,D)^2
            \le 2x^2+d(E,H)^2+1 .
\]
Thus \(1-42t\le d(E,H)^2\le1\), using convexity for
the upper bound. This holds also for corresponding points
on the other pair of sides.

\paragraph*{\normalfont\itshape Interior distances.}
Suppose a point \(p\) has squared distances to the corners bounded by those
from \(w=(\xi,\eta)\) plus \(e\ge0\). For \(v=(x,y)\) apply \eqref{cat97}
(Section~\ref{sub97part4}) on the horizontal sides and then on \(EH\). Using
\((1-s)r^2+s(1-r)^2-s(1-s)=(s-r)^2\) yields
\begin{equation}\label{upper103}
 d(P(v),p)^2\le |v-w|^2+e+
         x(1-x)t^2+y(1-y)42t\le |v-w|^2+e+12t .
\end{equation}
Here \(P(v)=P(x,y)\). For any grid point at \(w\) we
can take \(e=4t\), covering also the opposite corner pairs.
In particular \(d(P(w),p)\le4\sqrt t\). Applying
\eqref{upper103} with each corner as \(p\) shows that
\(P(w)\) itself satisfies the corner bounds with \(e=16t\).
Consequently
\[
 D(v,w):=d(P(v),P(w))^2-|v-w|^2\le28t .
\]

On the middle horizontal line the endpoints have distance
at least \(1-42t\), since their distance is at most one
and its square is at least \(1-42t\). By \eqref{conv97}
the parametrization along the line is \(1\)-Lipschitz.
Subtracting the lengths of the two outer intervals shows
that every subinterval of length \(r\) has endpoint
distance at least \((r-42t)_+\). Hence \(D\ge-84t\)
for any two points on the middle line.

For fixed \(x,w\), put \(c_x=1-d(E,H)^2\in[0,42t]\).
The function
\[
 y\longmapsto D((x,y),w)+c_x(y-1/2)^2
\]
is convex by \eqref{cat97} on the column of speed
\(d(E,H)\). It is at most \(39t\). Whenever its midpoint
value is at least \(-Kt\), writing the midpoint between
\(y\) and the farther endpoint with weight at least \(1/2\)
on \(y\) bounds the function below by \(-(2K+39)t\).

Removing the correction therefore gives
\(D((x,y),w)\ge-(2K+50)t\). First take \(w\) on the
middle line and \(K=84\), obtaining \(D\ge-218t\).
By symmetry this controls the midpoint value for arbitrary
\(w\). Applying the same argument with \(K=218\) gives
\(D\ge-486t\).
Since \(|r-s|^2\le|r^2-s^2|\) for nonnegative \(r,s\),
the squared distance estimate gives an error at most
\(23\sqrt t\) in distance.

Adding the grid point error
and restoring \(L\) gives \(108\sqrt t\le\zeta\), proving
\eqref{sq103}. In particular equality of the diagonal sum
with \(8\sqrt2\) gives exact distances by letting \(t\)
decrease to zero.

\subsection{Uniform control on a refined grid}\label{ref104}
We sum the local distance errors in the square of Section~\ref{square103}
along parallel lines.

We prove the estimate. Put
\(g=2mh,\ h\ge1\), and divide \([-1,1]^2\) into \(g^2\)
cells. Index cells by \(s=(s_1,s_2)\), \(0\le s_i<g\),
and put
\[
 z_{s,i}=-1+(2s_i+1)/g,\qquad
 a_{s,i}=-1+\lfloor s_i/h\rfloor/m,\qquad t=1/g .
\]
For each direction \(v\in\{\pm e_1,\pm e_2\}\) the side
midpoint is \(z_s+tv\). Its target is the grid point
\(c_{s,v}=a_s+v\). Set
\[
 Z_s=\Phi(z_s),\quad P_{s,v}=\Phi(z_s+tv),\quad
 E_{s,v}=d([Z_s,c_{s,v}]_t,P_{s,v}).
\]
Boundary midpoints are assigned to the grid point obtained
by keeping the boundary coordinate and replacing the other
coordinate by the corresponding coordinate of \(a_s\).
Write \(y_e\) for this assigned point at a boundary edge
\(e\), and \(P_e\) for the image of its midpoint.

Given \(\eta>0\), for all sufficiently large \(m\) take
\(\zeta=m^{-2}\) and \(\gamma\) from \eqref{sq103}.
If the hypotheses there hold, then, simultaneously for
every \(h\),
\begin{equation}\label{ref104eq}
 \sum_{s,v} E_{s,v}\le\eta g,\qquad d(P_e,y_e)\le\eta
                     \quad\text{on the boundary}.
\end{equation}
The second assertion follows from \(m^{-1}+\zeta\le\eta\).
For the first fix \(s,v\) and abbreviate \(Z,P,c\) in
the evident order. Put \(a=d(Z,c),\ b=d(P,c)\),
\(l=t-(a-b)\). We have \(d(Z,P)\le t,\ |a-b|\le t\),
so \(l\ge0\). Since \(|z_s-a_s|\le\sqrt2/m\),
\(|a-1|\le3/m\) and \(a\le3\) for \(m\ge2\). By
\eqref{cat97},
\begin{align*}
 E_{s,v}^2&\le(1-t)t^2+tb^2-t(1-t)a^2\\
 &\le t^2(a-1)^2+2ta\,l\le9t^2/m^2+6t\,l .
\end{align*}
The middle inequality uses \(b^2=a^2-2a(a-b)+(a-b)^2\).

Fix a direction and a line parallel to it, traversed in
that direction. Divide it into \(2m\) consecutive intervals
of \(h\) cells. On each interval \(c\) is constant.
The quantity \(l\) for a step of length \(t\) from center
to forward midpoint is the length of the step minus the
decrease of distance to \(c\).

Include also every step
from a backward midpoint to its center. All these extra
losses are nonnegative by the coordinate Lipschitz bound.
Hence on the interval the original losses sum to at most
\[
 1/m-d(\Phi(v_0),c)+d(\Phi(v_1),c),
\]
where \(v_0,v_1\) are its initial and final midpoints.
For clarity these are points on the two end faces of the
interval, on the line of centers. In Euclidean coordinates
the component of \(c-v_j\) along the direction is positive,
at least \(1-1/m\), and decreases by \(1/m\) from \(j=0\)
to \(j=1\).

Its transverse component has absolute value
at most \(1/m\). For \(x\ge1/2\),
\(0\le\sqrt{x^2+y^2}-x\le y^2\). Thus \eqref{sq103}
bounds this sum by \(m^{-2}+2\zeta=3m^{-2}\).
There are \(4g(2m)\) intervals counting directions, so
\[
 \sum l\le24g/m,\qquad
 \sum_{s,v} E_{s,v}
 \le12g/m+\sqrt{4g^2\cdot6t\cdot24g/m}
 =g(12/m+24/\sqrt m).
\]
This proves \eqref{ref104eq} with no dependence on \(h\)
in the choice of \(m\) or \(\gamma\).

\section{The half-diagonal estimate}\label{topic35}
To complete the grid comparison of Section~\ref{half102}, we prescribe
multiplicities in each cell and pass from inequalities for tensor values to
bounded integral matrices.

\subsection{The value of a prescribed set of cell counts}\label{cell105}
By applying the uniform estimate of Section~\ref{ref104} to its individual
cells, we bound a contraction with prescribed multiplicities.

Use \(m,h,g\) from Section \ref{ref104} and the tensors
of Section \ref{half102}. Let \(k\ge1\). At each cell
prescribe three nonnegative counts \(\tau_{s,i}\) summing
to \(k\). Its four-leg tensor is
\[
 B_s=\sum_{\substack{\omega\in\{0,1,2\}^k\\
               \#\omega^{-1}(i)=\tau_{s,i}\ (0\le i\le2)}}
           \bigotimes_{\nu=1}^k L_{\omega_\nu}.
\]
Thus each side carries a word of length \(k\). Contract
adjacent sides by equality of their words and sum all
interior letters. Retain the exterior legs at \(y_e\).
Tensor the result with the two large corner diagonals of
size \(w^{hkq}\). Call this tensor \(B(\tau)\).

An all-\(R\)
grid, with \(R^{\otimes k}\) at each cell, propagates
each letter along its horizontal or vertical line unchanged. Every consistent
boundary tuple has exactly one internal assignment, and
inconsistent tuples have none. With the corner factors its
value as a tensor is \(S^{\otimes hk/r}\) when \(r\mid hk\),
since each coarse boundary position receives \(h\) fine
words.

This is the contraction with a common
ordering of the lines on opposite sides.

For each cell choose \(0\le\mu_s\le\tau_{s,0}\) integral
and put \(M=\sum_s\mu_s\). We prove the bound, for every tensor functional \(f\) on
the grid, including those for which the integral comparison
has not been assumed.
\begin{align}
 f(B(\tau))&\le \frac{M}{g} f(T_1)+
 \left(\frac{4(kg^2-M)}g+5\epsilon kg+8\sqrt2\,hkq\right)f(T_2).
 \label{cell105eq}
\end{align}

\paragraph*{\normalfont\itshape Normalized distances.}
First assume \(d_f(p,p')\le |p-p'|\) on \(\mathcal E_m\).
In this case we prove the bound with \(u\) in place of
\(f(T_2)\). Choose \(m\) sufficiently large for
\(\eta=\epsilon/5\) in Section \ref{ref104} and take a
positive integer \(q\) with \(q\gamma\ge32m\).

If \(\Delta<8\sqrt2-\gamma\), move the \(4g\) boundary
legs to the origin. Their total value is at most \(8gku\)
since the distances are at most \(2\). The corner factors
contribute \(hkq\Delta u\), and \(8g\le hq\gamma\). Thus the
term \(8\sqrt2\,hkq u\) suffices in this case.

In the other case use the extension and the placement
in Section \ref{ref104}. At a cell split the word sum by
the set of positions of its first \(\mu_s\) occurrences
of zero, in increasing order. Each part factors as
\(L_0^{\otimes\mu_s}\) on those positions times a tensor
on the remaining \(k-\mu_s\) positions.

Indeed the latter
sum is over all complementary words with the remaining
counts whose other zeros follow the selected ones. This
also covers \(\mu_s=0\). At the four points \(P_{s,v}\)
the latter tensor has value at most \(4t(k-\mu_s)u\)
by movement to \(Z_s\). The value of \(L_0\) on these
four points is at most
\[
 t f(T_1)+u\sum_v E_{s,v}
\]
by \eqref{resources102}, convexity \eqref{conv97} starting
at the common \(Z_s\), and movement. The normalized
diagonal on the four points is at most \(4t\) by the same
movement to \(Z_s\). By \eqref{sum79},
\[
 f(B_s)\le t\mu_s f(T_1)+4t(k-\mu_s)u
            +ku\sum_v E_{s,v}+4t\log\binom{k}{\mu_s}.
\]
When a tensor vanishes the bound remains valid by
nonnegativity. The adjacent midpoint positions coincide,
so interior contraction is local. Summing the cell values
and moving the boundary letters loses at most
\((\eta+4\eta)gku\) from the movement terms by
\eqref{ref104eq}. The binomial terms sum to at most
\(4kg\log2\le4\epsilon kgu\). Adding the corner value
\(hkq\Delta u\le8\sqrt2\,hkqu\) proves the normalized
estimate.

Finally put \(s=\max_{\mathcal E_m}d_f(p,p')/|p-p'|\).
Apply the normalized estimate to \(f/s'\) for every
\(s'>s\), multiply by \(s'\), and take \(s'\downarrow s\).
Since \(su\le f(T_2)\) and the coefficient of this
quantity is nonnegative, \eqref{cell105eq} follows.

\subsection{From value inequalities to bounded integer matrices}\label{exact106}
We pass from inequalities of tensor values to rational linear maps for use
in Section~\ref{close107}.

The distinction between this comparison
and \eqref{sign91} is important for the order of taking
powers. For tensors on a fixed finite nonempty list let
\(U\le_{\rm lin}V\) mean that \(U\) is obtained by a
tensor product of rational linear maps on the legs of
\(V\).

Let \(\nu_B^{\rm lin}(U)\) be the least number of
such images of \(B\ne0\) summing to \(U\). Equivalently
\(U\le_{\rm lin}D_J\otimes B\) with least \(J\), by
taking each image on a separate block of input columns.

\paragraph*{\normalfont\itshape An exact separation consequence.}
We repeat the separation in Section~\ref{separ95} with rational linear
images in place of congruences.

\begin{lemma}[Exact separation for linear images]\label{res:lin106}
If \(f(U)\le f(V)\) for all tensor functionals on the
list, \(V\ne0\), then for every \(\xi>0\) some \(l\ge1\)
satisfies
\begin{equation}\label{lin106}
 \nu^{\rm lin}_{V^{\otimes l}}(U^{\otimes l})\le e^{\xi l}.
\end{equation}
\end{lemma}
\begin{proof}
For \(U=0\) this holds directly. Otherwise if it fails,
repeat the normalized sum construction of Section
\ref{separ95} with
\[
 p_j(W)=e^{-\xi j}\nu^{\rm lin}_{V^{\otimes j}}
                           (U^{\otimes j}\otimes W).
\]
Here subadditivity is concatenation of two lists of images,
monotonicity follows by composition and the inequality
\(e^\xi p_{j+1}(V\otimes W)\le p_j(U\otimes W)\)
follows by tensoring every image with the identity on
\(V\). For the normalized entry bound take a shortest list of
images giving \(U^{\otimes j}\).

For a single elementary
tensor \(W_0\), tensor each output map with the prescribed
basis vector of its leg, multiplying one map by the
coefficient of \(W_0\). This gives \(p_j(W_0)\le p_j(1)\).
Expansion of \(W\) and subadditivity now give
\[
 p_j(W)\le\#\operatorname{supp}W\,p_j(1).
\]
As \(p_j(1)\ge1\), the same compactness argument gives a
normalized subadditive function satisfying the translated
inequality for every \(W\). Use only local monotonicity
in the fixed point argument. Its multiplicative solution
has \(\phi(U)\ge e^\xi\phi(V)\), so the construction of
the logarithmic functional there contradicts the assumed
inequality. This proves \eqref{lin106}.
\end{proof}

\paragraph*{\normalfont\itshape Uniform control for words in a fixed finite list.}
We fix a finite collection of maps before taking arbitrary products in
Section~\ref{close107}.

Suppose \(B_i\) are finitely many rational tensors and
\(T_1,T_2\) nonzero integral tensors on the list with
\[
 f(B_i)\le a_i f(T_1)+b_i f(T_2),\qquad a_i,b_i\ge0,
\]
for every tensor functional \(f\). Given a word
\(i_1,\ldots,i_j\) and nonnegative integers
\(\alpha\ge j+\sum_\nu a_{i_\nu}\),
\(\beta'\ge j+\sum_\nu b_{i_\nu}\), the product of its
tensors is a sum of at most \(e^j\) images of
\(T_1^{\otimes\alpha}\otimes T_2^{\otimes\beta'}\)
for all sufficiently large \(j\). We may use integer
matrices and one rational scalar per image, and all
matrix entries have absolute value at most
\(\exp(C_1(j+\alpha+\beta'))\) for fixed \(C_1\).

Indeed a zero factor gives the empty sum. For every other
\(i\) round \(a_i,b_i\) up to integers \(A_i,B_i'\).
Apply \eqref{lin106} of Lemma~\ref{res:lin106} with \(\xi=1/2\) to \(B_i\) and
\(V_i=T_1^{\otimes A_i}\otimes T_2^{\otimes B_i'}\).
This is permitted by nonnegativity and additivity.
Fix one block length \(l_i\) and the corresponding maps.

For each smaller remainder length also fix exact
representations by elementary expansion. If \(i\) occurs
\(n_i\) times, write \(n_i=l_i k_i+r_i,\ 0\le r_i<l_i\).
Use \(k_i\) full blocks and one remainder. Multiplying
out gives a count at most
\[
 C_2\prod_i e^{k_i l_i/2}\le C_2 e^{j/2}\le e^j
\]
eventually, where \(C_2\) is a product of the largest
remainder counts. We use at most \(\alpha,\beta'\) copies
respectively by rounding. Select fixed nonzero entries
of unused copies, correcting their product by a scalar.
Clear denominators in each of the finitely many chosen
local matrices, absorbing the factors into the scalar.

All subsequent matrices are tensor products of these
fixed matrices and coordinate selections up to permutations.
Their entries are products of at most \(O(j+\alpha+\beta')\)
bounded integers. This proves the claimed uniformity.

\subsection{Completing the half-diagonal estimate}\label{close107}
To prove \eqref{cross102} of Section~\ref{half102}, we first discard
the divisible terms by the truncation, then
estimate the remainder.

Fix all data in Section \ref{half102}, with
\(m,q\) chosen as in Section \ref{cell105}. For the
comparison \eqref{sign91} let the required count rate be
\(\nu>0\) and the accuracy exponent \(C\ge1\). Choose an
integer \(h\ge2C\), put \(g=2mh\), then choose an integer
\(k\ge2\) so large that
\[
 3g^2\log(kr+1)+1\le\nu hk/4 .
\]
This is possible since \(\log k/k\to0\). For the \(n\)-th
power set
\[
 j=\lceil n/(hk)\rceil,\qquad M=jkg^2,\qquad
 N=jkrg^2=rM .
\]
Use \(j\) grids with word length \(kr\) in place of \(k\)
in Section \ref{cell105}. With all entries \(R\) before
contraction this gives \(S^{\otimes hkj}\) including the
corner factors. From this tensor one can select
\(S^{\otimes n}\) by fixing the extra copies at consistent
entries equal to one.

\paragraph*{\normalfont\itshape Truncation before estimating values.}
We use the even summand of Section~\ref{half102} before splitting the
remaining integral tensor.

For arbitrary \(\theta\) take
\(\theta_1=2^{-M}\lfloor2^M(\theta-\lfloor\theta\rfloor)\rfloor\).
The replacement in the all-\(R\) tensor contributes at most
\(2^{-M}\) modulo one, since every entry is zero or one.
There are \(N\) individual four-leg factors before
contraction. First expand \(R=(L_0+L_1)+L_2\).
All terms containing at least \(M\) copies of \(L_2\)
are integral multiples of \(2^M\), even after contraction,
since \(L_0+L_1=R-2Z\) is integral.

After multiplication
by \(\theta_1\) they disappear modulo one. Only now split
\(L_0+L_1\). Discard the terms with at least \(\rho M\)
copies of \(L_1\). For each output entry a contraction of
a product of factors is bounded by the product of their
entrywise \(\ell^1\) norms.

Indeed the compatible assignments
are a subset of all independent local assignments, and
the corner factors have entries zero or one and are kept
external. If \(a\ge\rho M\) factors are of type one,
the norm bound for that product is
\(w^{-a}b^{N-a}\le w^{-\rho M}b^{N-\rho M}\).

There are at most \(3^N\) words and \(0\le\theta_1<1\),
so the new error is at most
\[
 3^N w^{-\rho M} b^{N-\rho M}
      =(3^r w^{-\rho} b^2)^M\le2^{-M}.
\]
The combined error \(2^{1-M}\le\exp(-(C+1)n)\)
for large \(n\), since \(M\ge4m^2hn\).

Group the remaining terms by the three counts in every
cell of every grid. There are at most \((kr+1)^{3g^2j}\)
arrays of counts, and each contributes a product of \(j\)
tensors \(B(\tau)\) exactly, by distributivity of the
independent cell sums and interior contractions. The total
number of zero-type factors is greater than
\(N-M-\rho M=M\). Hence choose integers
\(0\le\mu_{i,s}\le\tau_{i,s,0}\) with sum \(M\) by filling
the cells in any order until reaching \(M\). Put
\(M_i=\sum_s\mu_{i,s}\).

\paragraph*{\normalfont\itshape The exponents after summation.}
We sum the exponents of Section~\ref{cell105} over the grids and then round
the number of copies.

For the \(i\)-th tensor the two coefficients of
\eqref{cell105eq} are
\[
 a_i=M_i/g,\qquad
 b_i=4(krg^2-M_i)/g+5\epsilon krg+8\sqrt2\,hkrq .
\]
They satisfy
\[
 \sum_i a_i=jkg=2mhkj,\qquad
 \sum_i b_i=4jk(r-1)g+5\epsilon jkrg+8\sqrt2\,jhkrq
           =Hhkj .
\]
Since \(0\le hkj-n<hk,\ j\le n/2+1\), for large \(n\)
we have
\[
 (2m+1)n\ge2mhkj+j,\qquad
 \beta n\ge Hhkj+j .
\]
The set of possible single-grid data \((\tau,\mu)\) is
finite once \(h,k\) are fixed. Section \ref{exact106}
therefore expresses each product as at most \(\exp(j)\) images
of \((T_1^{\otimes(2m+1)}\otimes T_2^{\otimes\beta})^{\otimes n}\).
The integer matrix entries are bounded in absolute value by
\[
 \exp\!\big(C_1(j+(2m+1)n+\beta n)\big)
 \le \exp\!\big(C_1(2m+2+\beta)n\big),
\]
with a rational scalar per term.
Here \(C_1\ge0\) is uniform over the arrays for the fixed
\(h,k\) and is independent of \(n,\theta\). The final selection
of \(n\) output copies only restricts covectors. The term count
is at most
\[
 \exp\big(j(3g^2\log(kr+1)+1)\big)
 \le \exp(\nu hkj/4)\le\exp(\nu n/2).
\]
Absorb \(\theta_1\) into the scalar of each image. Apply
the binary expansion of Section \ref{ord94} with error
bound \(\exp(-(C+1)n)\). This proves \eqref{cross102}
for every \(\nu,C\), and therefore \eqref{half102eq}
and \eqref{half91}. Together with \eqref{cert91} it
establishes \eqref{liou84} for the family of Section
\ref{min92} whenever that family is nonempty.

\section{The cubic threshold and the rank contradiction}\label{topic36}
We examine the consequences of failure of the obstruction in
Section~\ref{four101}. Two decompositions on binary vector spaces lead to a
rank estimate incompatible with approximation of the diagonal.

\subsection{The comparison with a cubic threshold}\label{cubic108}
We repeat the separation argument of Section~\ref{separ95} with a threshold
cubic in the accuracy exponent.

We strengthen the threshold in Section~\ref{liou91}.
For integral tensors write \(S\preceq_3 T\) if for every
\(\eta>0\) there exists \(A_\eta\ge1\) such that \eqref{sign91}
holds for every real \(C\ge1\), every integer \(n\ge A_\eta C^3\)
and every scalar \(\theta\). A cubic-admissible functional
is monotone for this relation on nonzero integral tensors.

\paragraph*{\normalfont\itshape Dependence of the preceding arguments on accuracy.}
We verify the uniformity of Section~\ref{ord94}. Fix \(\eta>0\).
For a finite family of comparisons with exponents \(a_i C+b_i\ge1\),
\(a_i,b_i\ge0\), power \(l_i\ge c_i n\), \(c_i>0\), and
threshold constants \(A_i\) at the chosen rates, it suffices to take
\[
 A_\eta\ge\max\{1,\max_i A_i(a_i+b_i)^3/c_i\}.
\]
We may enlarge this number by any constant independent of \(C,\theta\).
In particular \(C\le n^{1/3}\), so for fixed \(d,K,\epsilon>0\)
we may require \(K(1+C+n)^d\le e^{\epsilon n}\).

First allow real coefficients and integer matrices bounded by
\(\exp(Kn^d)\). For each count rate the constants \(K,d\ge1\)
must be uniform in \(C,n,\theta\). To recover the sign form,
use rate \(\eta/2\) and exponent \(C+1\). With \(v\) names signed binary expansion
multiplies the count by at most
\((1+\lceil Kn^d/\log2\rceil)^v\).
For \(H\) as in Section~\ref{ord94}, keep
\(b=\lceil(C+H+\eta+2)n/\log2\rceil\) digits modulo one.
The resulting count is at most \(e^{\eta n}\), and the error is at most
\[
 e^{-(C+1)n}+e^{(\eta+H)n}2^{-b}\le e^{-Cn}.
\]
This proves equivalence, since the reverse inclusion is immediate.
It also proves invariance under nonzero rational rescaling and
monotonicity under fixed rational local maps by clearing denominators
before taking powers.

For transitivity \(S\preceq_3 T\preceq_3 U\) with \(T\ne0\),
set \(L_Y=\sum_v\log|Y_v|\) for its alphabets.
To obtain a relaxed comparison at rate \(\rho\) and exponent
\(D\), use the two \emph{sign} comparisons at rate \(\rho/4\)
and exponents \(D+1,D+2+\rho+L_Y\), respectively.
For every outer term \(a_j A_j T^{\otimes n}\), with
\(A_j=\bigotimes_v A_{j,v}\), approximate
\(a_jT^{\otimes n}\) before applying \(A_j\).
If the inner remainder is \(Z_j+E_j\) with \(Z_j\) integral, then
\[
 A_j Z_j\ \text{is integral},\qquad
 \|A_jE_j\|_\infty\le e^{L_Yn}\|E_j\|_\infty .
\]
Thus we have at most \(e^{\rho n/2}\) terms,
matrix entries bounded by \(e^{L_Y n}\), and error at most
\[
 e^{-(D+1)n}+e^{(\rho/4+L_Y)n}e^{-(D+2+\rho+L_Y)n}
 \le e^{-Dn}.
\]
Take \(\rho=\eta/2,\ D=C+1\) and convert as above.
The zero case follows by testing a nonzero entry at scalar
half its reciprocal. Tensoring with \(U\) multiplies errors by
at most \(\max(1,\|U\|_\infty)^n\), so add its logarithmic rate
to \(C\). Grouping merely tensors sign matrices.

For \eqref{ds94} fix the number \(k\) of summands and the bounds
\(H,H'\ge1\) of Section~\ref{ord94}. Choose
\(0<\beta<\min(1,\eta/(8kH'))\) and put
\[
 D=C+\log k+1,\qquad E=D+H+\eta+2.
\]
At multiplicity \(n_i\ge\beta n\) use exponent \(E/\beta\)
and rate \(\eta/4\). Otherwise select one nonzero entry of
\(T_i^{\otimes n_i}\) as in Section~\ref{ord94} and use
\(b=\lceil(E+H+1)n/\log2\rceil\) digits for each output coordinate.
Both errors are at most \(e^{-En}\), including for \(n_i=0\).
The count per multiplicity vector and the accumulated error per word
are bounded respectively by
\[
 b^k e^{(\eta/4+k\beta H')n}\le e^{\eta n/2},
 \qquad k e^{(\eta/2+H)n}e^{-En}\le e^{-Dn}.
\]
Indeed, at step \(i\) approximate the scalar of each existing
term times \(S_i^{\otimes n_i}\). The preceding sign images
and the subsequent exact powers are integral. Together they
multiply the error by at most
\(\prod_{j\ne i}e^{Hn_j}\le e^{Hn}\).
Each partial product of the count bounds is at most the full
bound above, since all the bounds are at least one.
The constants are uniform over the multiplicities because
for each large block it suffices that
\[
 n\ge\beta^{-4}\max_i A_{i,\eta/4}
       (4+\log k+H+\eta)^3 C^3 ,
\]
where \(A_{i,\eta/4}\) belongs to the comparison for block \(i\).
Indeed \(n_i\ge\beta n\ge A_{i,\eta/4}(E/\beta)^3\).
Using disjoint input columns for the words with equal counts
multiplies the count by at most \((n+1)^k\) and the error by
at most \(k^n\). This gives \eqref{ds94} for \(\preceq_3\).

For diagonal removal fix \(\xi=\eta/4\) and then \(m,J\) as
in Section~\ref{ord94}, before choosing \(C\). Write \(n=lm+r\),
\(0\le r<m\). For \(n\ge2m\), \(l\ge n/(2m)\), so
\(A_\eta\ge2m A_\xi(4m)^3\) suffices for exponent \(2m(C+1)\)
at power \(l\). Expanding the diagonal and selecting the remaining
entry multiplies the count by at most \(K_m J^l\) and the error by
at most \(K_m\), with \(K_m\) independent of \(C,\theta\). Thus
\[
 K_m J^l e^{\xi l}\le K_m e^{\eta n/2},\qquad
 K_m e^{-2m(C+1)l}\le K_m e^{-(C+1)n}.
\]
Increasing \(A_\eta\) absorbs both constants.

Suppose now \(S\not\preceq_3 T\) with both tensors nonzero.
Define \(\nu_B\) as in Section~\ref{separ95} using \(\preceq_3\).
The local maps, direct sum and tensor rules just proved give
\[
 \nu_B(U)\le\#\operatorname{supp}U,\quad
 \nu_B(U+V)\le\nu_B(U)+\nu_B(V),\quad
 \nu_{B\otimes T}(U\otimes T)\le\nu_B(U).
\]
By diagonal removal there is \(\xi>0\) such that
\(\nu_{T^{\otimes m}}(S^{\otimes m})>e^{\xi m}\) for every \(m\ge1\).
For \(l=e^\xi\) the functions \(p_m,f_M\) of Section~\ref{separ95}
therefore satisfy
\[
 l f_M(T\otimes W)-f_M(S\otimes W)
 \le l p_0(T\otimes W)/(M+1).
\]
Every fixed comparison gives a closed linear inequality on the
product of coordinate intervals. A cluster point satisfies all of
them and \eqref{sep95}. The fixed point argument there gives a
multiplicative separator, and the direct sum calculation uses only
local maps and subadditivity. Hence \eqref{sep93} holds for the
cubic comparison.

Finally in \eqref{many96} fix \(L\) first. At power \(nL\) use
rate \(\eta/(4L)\) and exponent \(C+1\), for which
\(A_\eta\ge 8A_{\eta/(4L)}/L\) suffices, with the constant
on the right taken from the input comparison. Regrouping gives
at most \((nL+1)^k e^{\eta n/4}\) terms with unchanged error
before rounding. The digit estimate above with \(H_L\) applies.
This proves the comparison used for each \(L\) separately.
Only the resulting functional inequality is passed to the limit
in \(L\). The extension in Section~\ref{adm96} thus preserves
cubic admissibility. In Section~\ref{tan97} restriction, positive
rescaling and pointwise limits preserve each fixed inequality
\(F(S)\le F(T)\), so the tangent construction does also.

In particular if a cubic-admissible functional violates
\eqref{tree101}, Section~\ref{sub101part3} gives a cubic-admissible Euclidean flat.
Here the starting hypothesis of the segment argument is the
violation itself. To see the dependence explicitly, take the
tangent seminorm of Section~\ref{tan97} with \(h>0\) and
\(|\beta|<1\). The parallelogram identity of Section~\ref{para100}
and \eqref{N97} give
\[
 N(s,t)^2=(s-\beta ht)^2+(1-\beta^2)h^2t^2 .
\]
The two linear coordinates on the right identify the half-plane
with a Euclidean half-plane. For a finite list of planar points
translate them all upwards by the same sufficiently large integer
and pull the functional back to that list. The movement bound
is uniform under these translations, since the distances to
a common translated point are fixed. A common cluster limit as
the integer tends to infinity preserves all finite tests and all
cubic comparisons. Dilation as in Section~\ref{min92} also
preserves each such comparison. This argument requires neither
\eqref{ob101} nor minimality for the unrestricted comparison.

We next show
\begin{equation}\label{cubic108eq}
 \neg\eqref{ob101}\quad\Longrightarrow\quad
 \text{every cubic-admissible functional satisfies \eqref{tree101}} .
\end{equation}
Here and below a four-point inequality on a larger list
is tested by restricting to the four names. This restriction
preserves admissibility by grouping.

\paragraph*{\normalfont\itshape A consequence of failure of the finite obstruction.}
Suppose \eqref{ob101} (Section~\ref{sub101part1}) fails.

Fix \(\delta>0\) and an integer
\(A\ge1\). For every sufficiently large \(u\) we have
\[
 \mathcal M(u,J,1/2,2^{-Au}),\qquad J\le2^{\delta u}.
\]
Indeed for these fixed \(\delta\) and \(C=A+1\), negating
\eqref{ob101} gives
\[
 \exists u_0\ \forall u\ge u_0\ \exists\,1\le J\le 2^{\delta u}
 \quad\mathcal M(u,J,2^{-Cu},2^{-2Cu}).
\]
Multiply this approximation by \(2^{Cu-1}\). The target scalar is now
\(1/2\), the integer part stays integral and the error is
at most \(2^{-Cu-1}\). Whenever a power of two multiplying
a sign image is integral its whole contribution can be
discarded modulo one. This uses integrality of the edge
diagonals and all sign matrices.

Take \(\delta=1/100,\ A=1105\). Identify the four names
in cyclic order with the left, bottom, right and top
sides of a cell. Put \(w=2^u\). Let \(L_0\) be twice
the approximating sum, \(L_2\) twice the integral correction
and \(L_1=R-L_0-L_2\). We can suppose \(1\le J\le2^{u/100}\)
by inserting a zero term. For all large \(u\),
\[
 \|L_1\|_1\le2^{1+4u-1105u}\le2^{-1100u},\qquad
 \max(\|L_0\|_1,\|L_2\|_1)\le2^{8u}.
\]
Indeed each sign image of \(T_{u,p}\) has absolute entries
at most \(2^{2u}\), the number of independent edge tuples.
Thus \(\|L_0\|_1\le2^{1+6u}J\), and the bound for \(L_2\)
follows by the triangle inequality. As before \(L_2\) is
even and \(L_0+L_1\) integral. In addition \(L_0\) is now
a sum of \(J\) local rational images of tensors \(T_{u,p}\),
where \(p\) may depend on the summand.

\subsection{Routing the four side letters of a cell}\label{round109}
We represent the four factors at a cell of Section~\ref{cubic108} by
diagonals on the adjacent pairs.

Here we prove the local estimates and the
placement assertion. Fix \(u\ge300\) sufficiently
large for Section \ref{cubic108}. Use logarithms to base
two when measuring alphabet sizes in this subsection.

\subsubsection{Four edges with controlled sizes}\label{sub109part1}
Use the cell tensor of Section \ref{cell105} with word
length \(k\) and counts \((l_0,l_1,l_2)\).

Write \(d=k-l_0\). This tensor is a sum of at most
\(uk+1\) rational local images of products of four edge
diagonals, one on each adjacent pair of sides. For each
product with edge sizes \(n_i\) we may take
\begin{equation}\label{load109}
 \sum_i\log_2 n_i\le 2uk+2ud+3k+3k\log_2 J.
\end{equation}
There is a constant \(H\), depending only on the fixed
three tensors and the decomposition of \(L_0\), such that
the local matrices have a common denominator dividing
\(H^k\) and, after multiplication by \(H^k\), have integer
entries bounded by \(H^{2k}\). We take \(H\) a positive
integer.

To see this, for each zero occurrence select a summand
of \(L_0\). For a nonzero type use one edge of a fixed
spanning path of the four-cycle for each of three cuts.
More explicitly, in path order \(1,2,3,4\), give the
successive edges indices \(x_1,(x_1,x_2),x_4\) with
sizes \(w,w^2,w\).

At the first and fourth sites output
the corresponding letters. At the second enforce the
match of \(x_1\) and output \(x_2\). At the third use
the coefficient \(L_i(x_1,x_2,x_3,x_4)\) to output \(x_3\).
The unused edge has size one. This realizes \(L_i\)
for \(i=1,2\) at total value \(4u\).

For each expanded word group the zero occurrences by
the single number \(P\) equal to the sum of their parameters
\(p\). On the four edges they have combined logarithmic
sizes \(P,P,ul_0-P,ul_0-P\), in the edge order of
\(T_{u,p}\). The remaining \(d\) occurrences have the
same edge sizes for every word.

Thus at fixed \(P\)
the input sizes are independent of the word, up to local
reorderings. Pad to \(J\ge2\) by a zero summand if necessary, which
is allowed for large \(u\). There are at most
\(\binom{k}{l_0}\binom{d}{l_1}J^{l_0}\le(J+2)^k\le(2J)^k\)
choices. Transmit the common
choice on the three edges of the spanning path, requiring
equality of the indices at every intermediate site.

This
sums over the choices exactly, adding at most
\(3k(1+\log_2 J)\). The total is \eqref{load109}.
Only \(uk+1\) possible \(P\)'s occur. Every matrix entry
is zero or a product of \(k\) entries from a fixed finite
collection, since the extra choice is fixed on its input
columns.

Choosing \(H\) divisible by all denominators and
at least the largest absolute value and one proves the
height assertion.

\paragraph*{\normalfont\itshape A finite list independent of the accuracy.}
Fix \(\kappa=100\). Divide the square \([0,\kappa]^2\) into \(g^2\) cells
with \(g=\kappa h\), of side \(1/h\). Use the midpoints of the sides as
positions of the four legs. The four edges in \eqref{load109}
(Section~\ref{sub109part1}) all have length \(1/(\sqrt2 h)\), parallel to
one of \((1,1),(1,-1)\).

Let the coarse boundary points be the
midpoints of unit intervals along the four sides.
There exists a fixed finite list \(\Lambda\) containing
these boundary points with the following property.
For any assignment of nonnegative weights to all cell
edges one can move all fine midpoints into \(\Lambda\),
using the same image for a shared midpoint, so that
\begin{enumerate}
\item the weighted sum of edge lengths does not increase,
\item every exterior midpoint is within distance three
after movement of its prescribed coarse boundary point.
\end{enumerate}

Indeed use the orthonormal coordinates in directions
\((1,1)/\sqrt2,(1,-1)/\sqrt2\). In each coordinate map
\(x\) to \(\lfloor x+t\rfloor\) with a common shift
\(t\) uniform in \([0,1)\) for all points in that coordinate.
Each coordinate changes by at most one, and for \(x\le y\)
the expected absolute difference is \(y-x\) by monotonicity
and \(\int_0^1\lfloor x+t\rfloor\,dt=x\).

On each cell edge only one coordinate differs, giving
exactly its old length in expectation. Choose shifts
with weighted sum at most the expectation. The movement
is at most \(\sqrt2\), and the fine midpoint was within
\(1/2\) of its coarse point. Take all rotated lattice
points within distance two of the square and all the
coarse boundary points, removing repetitions. This finite
list is independent of \(h\) and has diameter at most
\(4\kappa+8\).

\subsection{Excluding a Euclidean flat with cubic threshold}\label{no110}
We use the construction of Section~\ref{round109} to contradict the
Euclidean normalization under the negation of the finite obstruction.

We prove \eqref{cubic108eq} by the grid construction. Suppose \eqref{ob101} fails. Keep the list
\(\Lambda\) and \(\kappa=100\) of Section \ref{round109}.
For each sufficiently large integer \(u\) take the three
tensors of Section \ref{cubic108}. On this list put
\[
 V=\bigoplus_{\{p,q\}\subset\Lambda,\ p\ne q}
          D_{\{p,q\}}\big(\lceil\exp(u/|p-q|)\rceil\big).
\]
Let \(U\) be the product of \(2\kappa\) diagonals of
size \(2^u\) joining the corresponding unit midpoints
on opposite sides, horizontally and vertically. We prove
\begin{equation}\label{no110eq}
 U\preceq_3 V^{\otimes12000}.
\end{equation}

\paragraph*{\normalfont\itshape Accuracy and count.}
We choose a refinement of Section~\ref{round109} compatible with the cubic
threshold of Section~\ref{cubic108}.

Fix \(\eta>0,\ C\ge1,\ n\ge A_\eta C^3\). We may
increase \(A_\eta\) throughout independently of \(C\).
Choose
\[
 h=\lceil C\rceil,\qquad k=\lceil n/h\rceil,\qquad
 g=\kappa h,\qquad N=kg^2,\qquad M=\lfloor N/100\rfloor .
\]
In particular \(C\le h\le2C,\ n\le hk\le1.01 n\)
for sufficiently large \(A_\eta\). Take one grid of
Section \ref{round109}, with words of length \(k\) at
each midpoint, omitting the corner factors of Section~\ref{cell105}.
With all factors \(R\), each of the \(g\) horizontal and \(g\)
vertical lines carries an independent word. Opposite exterior
letters must agree and then the interior assignment is unique.
Number the \(h\) fine lines in each unit interval in the same
order on opposite sides. Grouping the \(h\) words at each coarse
point gives \(U^{\otimes hk}\). Select the extra \(hk-n\) copies
at consistent entries equal to one to obtain \(U^{\otimes n}\).

Use the dyadic scalar of Section \ref{close107} with this
\(M\). Discard terms with at least \(M\) factors of type
two before separating types zero and one, and then discard
those with at least \(M\) factors of type one. Exactly
as there the error is at most
\[
 2^{-M}+3^N 2^{-1100uM}2^{8u(N-M)}
 \le 2^{1-M}\le e^{-(C+1)n}.
\]
Indeed for \(N\ge10100\) we have \(M\ge N/101\) and
\(N\ge10^4 Cn\). Since \(u\ge300\),
\[
 N\log_2 3+8uN-1108uM
 \le N(\log_2 3-300u/101)\le-M,\qquad
 (M-1)\log2\ge(C+1)n .
\]
In each retained count array the total of the \(d\)'s
in Section \ref{round109} is at most \(2M\). The number
of count arrays times the number of choices of \(P\)
at all cells is bounded by
\[
 \left((k+1)^3(uk+1)\right)^{g^2}.
\]
Its logarithm is \(O_u(C^2\log(n+1))=O_u(n^{2/3}\log(n+1))\),
so this count is at most \(e^{\eta n/2}\) by a uniform
increase of \(A_\eta\).

\paragraph*{\normalfont\itshape The value of a fixed choice.}
Apply the placement of Section \ref{round109} with
weights the natural logarithms of the four edge sizes.
By \eqref{load109} their sum over the grid is at most
\[
 (2uN+4uM+3N+3N\log_2 J)\log2
       \le 2.08uN\log2 .
\]
The images of the local letters at a shared side are
contracted at a common name. Move each exterior word to
its coarse boundary position by an additional diagonal
of size \(2^{uk}\), contributing at most \(3uk\log2\)
per word. Thus the total sum of the lengths times the
logarithms of all diagonal sizes is at most
\begin{align*}
 \left(\frac{2.08N}{\sqrt2 h}+12gk\right)u\log2
 &\le 1.01\left(\frac{2.08\kappa^2}{\sqrt2}
                   +12\kappa\right)(\log2)un\\
 &<11500un ,
\end{align*}
using \(\sqrt2>1.41,\ \log2<0.7\).

A diagonal whose ends coincide can be generated locally.
For each distinct pair \(p,q\) combine all its required
diagonals into one of size \(d_{pq}\), the product of their
sizes. Projecting
\(\lceil |p-q|\log d_{pq}/u\rceil\) copies of \(V\)
to that pair supplies enough letters by restriction.
The total number used is at most \(11500n+\binom{|\Lambda|}2\),
hence at most \(12000n\) for all large \(n\). Unused
copies can be evaluated at a fixed entry equal to one.

These operations give one rational local image per choice.
For the height bound, multiply every local cell matrix
by \(H^k\) as in Section \ref{round109}, compensating
by a scalar outside the image. The product of the bounds
on all \(4g^2\) matrices is \(H^{8N}\).

In forming the
map at any one name, the number of summed assignments
is at most the product of the alphabet sizes on all
internal indices. Its logarithm is \(O_u(N+n)\) by
\eqref{load109}, the \(4g^2\) words of length \(k\)
and the fixed alphabets of \(V^{\otimes12000n}\).

Selections and equality tests have entries zero or one.
Thus the integer matrices have entries bounded by
\(\exp(O_{u,H}(N+n))\), with \(N\le 2.02\kappa^2 n^{4/3}\).
More explicitly, let \(v=|\Lambda|\), and bound these entries
by \(\exp(K_u n^2)\) with \(K_u\) fixed. Let \(H_V\) be the
constant \(H\) of Section~\ref{ord94} for \(V^{\otimes12000}\).
The number of sign terms after conversion is at most
\[
 e^{\eta n/2}(1+\lceil K_u n^2/\log2\rceil)^v
 \left\lceil(C+H_V+\eta+2)n/\log2\right\rceil\le e^{\eta n}.
\]
Here \(u\) is fixed before \(\eta\), and \(C\le n^{1/3}\).
The rounding error is at most \(e^{-(C+2)n}\), so together
with the truncation error it is at most \(e^{-Cn}\).
Section~\ref{cubic108} therefore gives \eqref{no110eq}.

\paragraph*{\normalfont\itshape The contradiction.}
We compare the value of opposite diagonals with the bound obtained from the
placement of Section~\ref{round109}.

On any cubic-admissible Euclidean flat \(F\),
\[
 2\kappa^2 u\log2=F(U)\le12000 F(V)
 \le12000\left(u+(4\kappa+8)\log2+
              G(\Lambda)\log\binom{|\Lambda|}2\right).
\]
The last step uses \eqref{sum79}. The list was fixed
before \(u\). Divide by \(u\) and let \(u\to\infty\).
This contradicts \(20000\log2>12000\).
Consequently no such flat exists under the negation of
\eqref{ob101}. Section \ref{cubic108} now gives
\eqref{cubic108eq}.

\subsection{Two consequences of the four-point condition}\label{dyad111}
We convert the approximations of Section~\ref{cubic108} into integer
identities with prescribed dyadic exponents.

We derive both assertions from the failure
of \eqref{ob101}.
The comparison threshold must be uniform in two integer
precision parameters \(C,C'\ge1\).

\paragraph*{\normalfont\itshape The integer form of an approximation.}
We convert the error modulo one in Section~\ref{cubic108} to a dyadic
remainder and an integral correction.

Let \(V\) be a finite nonempty set of vertices, \(P\)
a list of edges with endpoints in \(V\), and \(l_p\)
nonnegative integers. A sign contraction of lengths \(l_p\)
is an integer array
\[
 t(x)=\sum_{y\in\prod_{p\in P}[2^{l_p}]}
           \prod_{v\in V} A_v(x_v,(y_p)_{p\ni v}),
 \qquad A_v\in\{-1,0,1\}.
\]
Repeated edges have distinct indices. A loop has just one
letter. This is an image by sign matrices of the product
of the edge diagonals, using only incident inputs.
In particular \(|t(x)|\le2^{\sum_p l_p}\).

For a zero-one array \(a\), a family of allowed contractions
containing the zero array, and nonnegative integer parameters
\(J,L,H,A,Z_0,b\), the integer identity used
below is
\begin{equation}\label{int111}
 a(x)=\sum_{j=1}^J2^{h_j}t_j(x)+2^{-L}E(x)+2^H Z(x),
 \qquad h_j\in[-L,H)\cap\mathbb Z ,
\end{equation}
where \(E,Z\) are integral, \(|2^{-L}E|\le2^{-A}\)
and \(|Z|\le2^{Z_0}\) entrywise. Suppose we have an
approximation to \(2^{-H}a\) modulo one with error at most
\(2^{-(H+A+1)}\) by at most \(J\) terms \(2^{-d_j}t_j\),
\(d_j\in\mathbb Z_{\ge0}\), and \(\sum_j |t_j(x)|\le2^b\).
When \(H\ge1,\ L\ge A+b+1,\ Z_0\ge b+2\), it gives
\eqref{int111}. Indeed, write the given approximation
entrywise as
\[
 2^{-H}a=\sum_j2^{-d_j}t_j+Z'+\varepsilon,
 \qquad Z'\in\mathbb Z,\quad
 |\varepsilon|\le2^{-H-A-1}.
\]
Set \(Z=Z'+\sum_{d_j=0}t_j\). Before multiplying by
\(2^H\), the triangle inequality gives
\[
 |Z|\le2^{-H}+2^{-1}\sum_{d_j>0}|t_j|+2^{-H-A-1}
       \le 1+2^{b-1}\le 2^{Z_0}.
\]
Keep exactly the indices \(0<d_j\le H+L\) and use
\(h_j=H-d_j\). Thus \(d_j=H+L\) gives the allowed
endpoint \(-L\), and every discarded positive \(d_j\)
satisfies \(H-d_j\le-L-1\). The remaining error is
\[
 2^{-L}E=2^H\varepsilon+
       \sum_{d_j>H+L}2^{H-d_j}t_j,\qquad
 |2^{-L}E|\le 2^{-A-1}+2^{b-L-1}\le2^{-A}.
\]
It lies in \(2^{-L}\mathbb Z\) by subtracting the kept
terms and \(2^H Z\) from \(a\). Inject the retained indices into
\(\{1,\ldots,J\}\) and use the zero contraction with
exponent zero on the complement.
This exponent lies in \([-L,H)\).
In both applications below one zero local sign table
realizes this contraction, since the vertex set is nonempty.

\paragraph*{\normalfont\itshape The four-cycle assertion.}
Assume that \eqref{ob101} of Section~\ref{sub101part1} fails. We derive a uniform decomposition for the four-cycle.

For every positive integer
\(\rho\) there exists \(n_0\) such that if
\(n\ge n_0(C+C')^3\), the array \(S_n\) of Section
\ref{four101} has \eqref{int111} with
\begin{equation}\label{cycle111}
 J=2^{\lfloor n/\rho\rfloor},\quad L=(C+5)n,\quad
 H=C'n,\quad A=Cn,\quad Z_0=5n .
\end{equation}
The allowed lengths in edge order \(01,23,03,12\)
are \(p,p,n-p,n-p\) for some \(0\le p\le n\)
depending on the term. Indeed \eqref{cubic108eq} and
the proof in Section \ref{four101} give \(\mathcal M\)
with count rate \((\log2)/(2\rho)\) and exponent
\(C+C'+1\). The threshold is at most \(n_0(C+C')^3\)
by Section \ref{cubic108}, since the block length is
fixed after choosing \(\rho\).

Take \(n_0\ge\rho\).
The count bound follows from
\(n/(2\rho)\le\lfloor n/\rho\rfloor\).
The accuracy is at most \(2^{-(C+C')n-1}\).
For clarity put \(s=C+C'\), \(\eta=(\log2)/(2\rho)\)
and choose an integer \(l\ge6\rho\), independently of \(s\).
For any cubic-admissible \(f\), the diagonal formula and
\eqref{cubic108eq} give
\[
 f(S_l)\le\max\{f(T_{l,l}),f(T_{l,0})\}
 \le f(T_{l,l}\oplus T_{l,0}).
\]
The last inequality uses projection onto each block.
Applying the argument of Section~\ref{four101} with cubic
separation from Section~\ref{cubic108} gives
\(S_l\preceq_3 T_{l,l}\oplus T_{l,0}\).
Write \(n=lm+r,\ 0\le r<l\), and let \(A_*\) be the threshold
constant of this comparison at rate \(\eta/3\). Take
\[
 n_0\ge\max\{2l,\,2l A_*(3l)^3,\,6l\log2/\eta\}.
\]
Then \(m\ge n/(2l)\ge A_*(2l(s+1))^3\).
Use scalar \(2^{-C'n}\) and exponent \(2l(s+1)\).
Expanding the block words and adjoining the \(4^r\) disjoint
entries of \(S_r\) as in Proposition~\ref{res:tree101} gives
\[
 \log J_{\rm used}\le\eta m/3+m\log2+2r\log2\le\eta n,
 \qquad e^{-2l(s+1)m}\le e^{-(s+1)n}\le 2^{-sn-1}.
\]
Here \(m\log2\le\eta n/3\) and \(2r\log2\le\eta n/3\).
Each word with \(i\) first blocks gives \(p=li\).

Each term is bounded by \(2^{2n}\), so \(b=3n\)
suffices in the preceding calculation. The constant five is independent of
\(\rho\).

\paragraph*{\normalfont\itshape The permutation assertion.}
We state the second consequence in the form needed for the permutation
table of Section~\ref{perm126}.

The second assertion has the following
quantifiers. For any integers \(\nu,k_0\ge0\) one can
choose \(k\ge k_0,\ D>0\) and generators
\(g_1,\ldots,g_D\) spanning \(V=\mathbb F_2^k\), with
\(D^\nu\le2^k\). Use all \(P=V\times[D]\) edges
\((v,v+g_i)\), keeping the two orientations as separate
edges. One can take \(\beta=D,\ l=5\), so
\(D\le\beta,\ lD\le5\beta\). There are \(n_0,b_0\)
such that for all \(C,C'\ge1,\ n\ge n_0(C+C')^3\)
and all permutations \(\pi\) of \(V\), put
\[
 x_v\in[2^{\beta n}]^2,\qquad
 a_\pi(x)={\bf1}_{\{\forall v,\ x_{v,2}=x_{\pi(v),1}\}} .
\]
Then \eqref{int111} holds for \(a_\pi\) with every edge
length \(ln\) and
\begin{equation}\label{perm111}
 J=(C+C'+b_0)n,\quad L=(C+b_0)n,\quad
 H=C'n,\quad A=Cn,\quad Z_0=b_0 n .
\end{equation}
Section~\ref{cut112} proves this assertion.

\subsection{Permutation tensors on a binary vector space}\label{cut112}
By decomposing the distance into cut metrics, we prove the permutation
assertion of Section~\ref{dyad111}.

We supply the cut argument and
the sign contraction argument. We give a
probabilistic choice of the generators required.

\paragraph*{\normalfont\itshape Decomposing the pseudometric into cuts.}
For a cubic-admissible functional on any finite \(V\) we have
\eqref{tree101} (Section~\ref{sub101part2}) in every order under the
standing negation of \eqref{ob101}. Fix \(o\in V\) and put
\[
 b(x,y)=\tfrac12(d(o,x)+d(o,y)-d(x,y)).
\]
Then \(0\le b(x,y)\le\min(d(o,x),d(o,y))\) and
\(b(x,z)\ge\min(b(x,y),b(y,z))\), by substituting the
four points \(x,y,z,o\) in \eqref{tree101}.
For \(t>0\), on \(\{x:d(o,x)\ge t\}\) use the equivalence
relation \(b(x,y)\ge t\), and write \(\mathcal C_t\)
for its classes. Then
\[
 d(x,y)=\int_0^\infty\sum_{S\in\mathcal C_t}
               |{\bf1}_S(x)-{\bf1}_S(y)|\,dt .
\]
Indeed the integrand equals
\({\bf1}_{t\le d(o,x)}+{\bf1}_{t\le d(o,y)}
 -2{\bf1}_{t\le b(x,y)}\).
The integral is a finite sum after partition at the
finitely many values of \(b\).

\subsubsection{Choosing the edges}\label{sub112part2}
We choose the generators so that every cut of Section~\ref{cut112}
satisfies the required comparison.

\begin{lemma}[A uniform cut inequality for permutations]\label{res:route112}
Take \(k=a^2,\ D=4^a\) with integer \(a\) sufficiently
large that \(k\ge k_0,\ a\ge2\nu\) and
\(2^k\exp(-D/8)<1\). Then \(D^\nu\le2^k\).
There exist generators \(g_1,\ldots,g_D\) of \(V\) such that
for every permutation \(\pi\) of \(V\) and every pseudometric
\(d\) with the cut decomposition above,
\begin{equation}\label{route112}
 D\sum_v d(v,\pi(v))\le4\sum_{v,i}d(v,v+g_i).
\end{equation}
\end{lemma}
\begin{proof}
Choose the \(g_i\) independently and uniformly in \(V\).
For each nontrivial character \(\chi\) of \(V\) the
\(\chi(g_i)\) are independent uniform signs. For \(t>0\)
\[
 \Pr\left(\sum_i\chi(g_i)>D/2\right)
 \le e^{-tD/2}(\cosh t)^D\le e^{D(t^2-t)/2},
\]
since \((2j)!\ge2^j j!\) in the power series. Take \(t=1/2\)
and sum over the \(2^k-1\) characters. Some choice has
\(\sum_i\chi(g_i)\le D/2\) for all nontrivial \(\chi\).
These generators span, since otherwise a nonzero linear
form vanishing on them would give a character of sum \(D\).

Let \(f={\bf1}_S,\ p=|S|/|V|\) and let \(B\) average
translation by the \(g_i\). In normalized counting measure
the characters form an orthonormal basis by cancellation
of a nontrivial character under translation. Each has
eigenvalue \(D^{-1}\sum_i\chi(g_i)\). Thus
\[
 \langle f,(1-B)f\rangle\ge\tfrac12\|f-p\|_2^2
                     =\tfrac12 p(1-p).
\]
The number of crossing edges, counted with multiplicity,
is
\[
 \sum_{v,i}|f(v)-f(v+g_i)|^2
 =2D|V|\langle f,(1-B)f\rangle
 \ge\tfrac D2\min(|S|,|V\setminus S|).
\]
For a permutation \(\pi\) at most twice the smaller
cardinality of the two sides contributes to
\(\sum_v|f(v)-f(\pi(v))|\), since \(\pi\) preserves
cardinality. Integrating the resulting cut inequality gives \eqref{route112}.
\end{proof}

\paragraph*{\normalfont\itshape Compression by the common index.}
Let \(U_\pi\) be the tensor \(a_\pi\) at \(n=1\). It is a product of edge
diagonals of size \(2^D\) from \(v\) to \(\pi(v)\), with legs ordered
according to input and output. For a fixed point of the permutation the two
legs simply occur at the same name. Let \(W\) be the product of the
\(P\)-edge diagonals of size \(2^4\). By additivity, \eqref{route112}
of Lemma~\ref{res:route112} multiplied by \(\log2\) is the value inequality
for \(U_\pi,W\).

Sections
\ref{separ95} and \ref{cubic108} give \(U_\pi\preceq_3 W\).
For a loop one can replace a pair of identical input
letters by the single letter with both output positions
locally duplicated. Equivalently restrict the matrix columns
to equal values there.

Apply the comparison with count rate \(\log2\), exponent
\(2(C+C')\) and scalar \(2^{-C'n}\). Take the maximum
of the threshold constants over the finite permutation
group, absorbing the factor eight from the exponent.
The power \(U_\pi^{\otimes n}\) is \(a_\pi\) by identifying
words with letters.

The at most \(2^n\) sign images are
contractions with edge lengths \(4n\). Thus their sum
of absolute values is at most \(2^{(4|P|+1)n}\). The
accuracy is at most \(2^{-(C+C')n-1}\). Apply the integer
conversion in Section \ref{dyad111} with
\(b=(4|P|+1)n,\ b_0=4|P|+3\).
Indeed \(L-A=Z_0=b+2n\), and the comparison error
\(e^{-2(C+C')n}\) is at most \(2^{-(C+C')n-1}\)
since \((C+C')n\ge2\).

For each exponent in \([-L,H)\) combine all its terms
into a single contraction. Give every edge an extra \(n\)
binary digits for an index in \([2^n]\). At each vertex require
all incident extra indices equal. Inject the original term
indices into \([2^n]\) once, before separating the exponents.
For a fixed exponent reject every index outside its group
and use the indicated local sign table otherwise. Equal
contractions at different indices are counted separately.

Connectivity follows from spanning, so exactly one common
index is summed over and the result is the desired sum.
An empty group gives the zero table. This gives length
\(5n\) and precisely \(H+L=(C+C'+b_0)n\) terms, proving
\eqref{perm111}. Hence failure of \eqref{ob101} implies
both finite assertions.
Section \ref{end149} proves their incompatibility.

\subsection{The final rank contradiction in the finite obstruction}\label{rank113}
In this subsection we reduce the contradiction required in
Section~\ref{cut112} to the rank of a rational approximation to half the
identity.

The target is now to show that \eqref{cycle111} and
\eqref{perm111}, with their stated quantifiers, cannot
both hold. We first isolate the matrix argument. This
part does not require any assumption on tensor functionals.

\paragraph*{\normalfont\itshape Packing subset sums.}
To distinguish binary subset sums, we use the distance from the
half-diagonal of Section~\ref{rank113}.

Use \(\|x\|_{\mathbb R/\mathbb Z}=\min_{z\in\mathbb Z}|x-z|\)
and the entrywise maximum for matrices.

\begin{inputclaim}[Rank bound by volume]\label{res:pack113}
Let \(n,h,r\) be nonnegative integers. Suppose
\(N=2^n\) and \(A\) is a rational \(N\)-by-\(N\) matrix
with
\[
 \|A\|_\infty\le2^{h+1+r},\qquad
 \|A-\tfrac12 I_N\|_{\mathbb R/\mathbb Z,\infty}\le1/(32N).
\]
Then
\begin{equation}\label{pack113}
 N\le\operatorname{rank}(A)(h+r+n+9).
\end{equation}
\end{inputclaim}
\begin{proof}
For distinct vectors \(v,w\in\{0,1\}^N\) choose
a coordinate \(i\) with \(v_i-w_i=\pm1\). The \(i\)-th
coordinate of \(A(v-w)\) differs from a half-integer by
at most \(N/(32N)=1/32\), so its absolute value is at
least \(15/32\). Thus the \(2^N\) points \(Av\) in the
real column space are separated in the sup norm.

They
lie in the ball of radius \(N2^{h+1+r}\). Balls of radius
\(1/8\) centered at them are disjoint. In the column space
of dimension \(d\) their volumes scale as radius to power
\(d\), by change of variables in a fixed basis. Hence
\[
 2^N\le(1+8N2^{h+1+r})^d\le2^{d(h+r+n+9)} .
\]
The real and rational ranks agree by the minor criterion.
This proves \eqref{pack113}.
\end{proof}

\paragraph*{\normalfont\itshape The determinant proof.}
To improve the rank estimate of Section~\ref{rank113}, we use parity of a
determinant.

\begin{inputclaim}[Rank bound from an odd determinant]\label{res:odd113}
Let \(N=2^n\), \(n,h,r\in\mathbb Z_{\ge0}\), and \(A\in M_N(\mathbb Q)\).
Then
\[
 \|A\|_\infty\le 2^{h+1+r},\quad
 \|A-\tfrac12 I_N\|_{\mathbb R/\mathbb Z,\infty}\le\frac1{16N}
 \quad\Longrightarrow\quad
 2N\le(h+r+n+5)\operatorname{rank}A .
\]
\end{inputclaim}
\begin{proof}
Set \(\eta=1/(16N)\). Write
\[
 H=h+1+r,\qquad a=2^H,\qquad d=\operatorname{rank}A.
\]

Choose \(Z\in M_N(\mathbb Z)\) entry by entry so that
\[
 E=\tfrac12 I_N-Z-A,\qquad \|E\|_\infty\le\eta.
\]
Reduction modulo two gives \(\det(I_N-2Z)\equiv1\pmod2\).
In particular
\[
 1\le|\det(I_N-2Z)|=2^N|\det(A+E)|.
\]
For \(S\subseteq\{1,\ldots,N\}\) set
\[
 (B_S)_{ij}=
 \begin{cases} A_{ij}&i\in S,\\ E_{ij}&i\notin S.\end{cases}
\]
Dependence of the selected covectors for \(|S|>d\) and the permutation
expansion for \(|S|\le d\) give
\[
 |\det B_S|\le
 \begin{cases}
 0 & |S|>d,\\
 N!\,a^{|S|}\eta^{N-|S|}\le N!\,\eta^N(a/\eta)^d & |S|\le d.
 \end{cases}
\]
Multilinearity in the covectors now gives
\begin{align*}
 1&\le 2^N\left|\sum_S\det B_S\right|
 \le 4^N N!\,\eta^N(a/\eta)^d\\
 &\le (4N\eta)^N(a/\eta)^d
 =4^{-N}(16Na)^d .
\end{align*}
Thus \(4^N\le(16Na)^d\). For \(N=2^n\) this gives
\(2N\le d(h+r+n+5)\).
\end{proof}

At tolerance \(1/(32N)\), Proposition~\ref{res:odd113} strengthens
\eqref{pack113} by replacing \(h+r+n+9\) with \((h+r+n+5)/2\).

\paragraph*{\normalfont\itshape Accumulating errors of small rank.}
We add the low-rank corrections from the two chains of
Section~\ref{chain115} before applying the packing bound.

For two matrices \(A,B\) write \(A\leadsto_{k,\rho} B\)
at parameters \(s,h\) if some rational matrix \(P\)
satisfies
\[
 \operatorname{rank}P\le\rho,\quad
 \|P\|_\infty\le k2^{h+1},\qquad
 \|A-B-P\|_{\mathbb R/\mathbb Z,\infty}\le2k\,2^{-s}.
\]
These comparisons compose by adding both parameters,
since the image of a sum lies in the sum of the images.

\begin{inputclaim}[Incompatibility of two low-rank corrections]\label{res:end113}
Let \(n,r\) and the heights be nonnegative integers, \(k_i,\rho_i,R\ge0\).
Suppose for \(N=2^n\) that
\begin{align*}
 \|\tfrac12 I_N+A_4-A_1\|_{\mathbb R/\mathbb Z,\infty}
    &\le2k_0\,2^{-s},&
 A_1&\leadsto_{k_1,\rho_1} A_2,\\
 \|A_2-A_3\|_{\mathbb R/\mathbb Z,\infty}
    &\le2^{-s},&
 A_3&\leadsto_{k_2,\rho_2} A_4 .
\end{align*}
Let \(k_0+k_1+1+k_2\le r\) and
\(\rho_1+\rho_2\le RN/2^\Delta\).
Allow the two corrections to have different height bounds.
Write \(h_{\max}\) for the maximum of \(h\) and the heights
used by either chain. Then the following conditions cannot hold simultaneously.
\begin{equation}\label{end113}
 64r\,2^n\le2^s,\qquad R(h_{\max}+r+n+9)<2^\Delta
\end{equation}
\end{inputclaim}
\begin{proof}
Write \(P=P_1+P_2\) for the sum of the corrections. Since
\begin{align*}
 \tfrac12 I_N-P
 &= (\tfrac12 I_N+A_4-A_1)+(A_1-A_2-P_1)\\
 &\quad +(A_2-A_3)+(A_3-A_4-P_2),
\end{align*}
rank subadditivity and the triangle inequality give
\[
 \operatorname{rank}P\le RN/2^\Delta,\quad
 \|P\|_\infty\le r2^{h_{\max}+1}\le2^{h_{\max}+1+r},\quad
 \|\tfrac12 I_N-P\|_{\mathbb R/\mathbb Z,\infty}
 \le 2r\,2^{-s}.
\]
Under \eqref{end113}, \(2r\,2^{-s}\le1/(32N)\), so \eqref{pack113} of Proposition~\ref{res:pack113} gives
\[
 N\le\operatorname{rank}P\,(h_{\max}+r+n+9)
 \le 2^{-\Delta}RN(h_{\max}+r+n+9)<N .
\]
\end{proof}

\part{Laurent polynomials and the finite obstruction}\label{partobstruction}

\section{Laurent polynomials and matrix chains}\label{topic37}
The rank argument in Section~\ref{rank113} requires control of the errors
along a chain of matrices. We truncate Laurent polynomials and factor the
indexing arrays by assigning colors to pairs of positions.

\subsection{Laurent polynomials and successive truncations}\label{laur114}
We encode successive dyadic truncations in a Laurent ring. The discarded
coefficients must satisfy the error bound of Section~\ref{rank113}.

Use the ring
\(\mathcal R=\mathbb Z[X_0^{\pm1},X_1^{\pm1},\ldots]\)
of finite Laurent polynomials. For a finitely supported
integer exponent \(\alpha\) put
\[
 |\alpha|_1=\sum_i|\alpha_i|,\quad
 S_j(\alpha)=\sum_{i=0}^j\alpha_i,\quad
 S(\alpha)=\sum_i\alpha_i .
\]
For \(D\ge1\), \(W=\sum w_\alpha X^\alpha\), set
\[
 |W|_D=\sum_\alpha|w_\alpha|2^{|\alpha|_1/D},\qquad
 [W]_P=\sum_{\alpha:P(\alpha)}w_\alpha2^{-S(\alpha)}.
\]
Write \(\operatorname{ev}W=[W]_{\rm true}\), substitution
of \(1/2\) at all variables. For ceilings \(H_j\ge0\)
use the linear maps
\[
 \mathcal T_iW=[W]_{\{0<S_j(\alpha)\le H_j\ (0\le j<i)\}} .
\]
The other two parameters of the truncation data are \(s,\Delta\)
of \eqref{end113}. Write \(\mathcal R_{[i,j)}\) for the
polynomials supported on variables with \(i\le t<j\),
and \(\mathcal R_{<j}=\mathcal R_{[0,j)}\).
The norm is subadditive and submultiplicative by the
triangle inequality for coefficients and
\(|\alpha+\beta|_1\le|\alpha|_1+|\beta|_1\).

For \(|W|_D\le2^h\) each nonzero coefficient has
\(|\alpha|_1\le Dh\), since it is a nonzero integer.
In particular the number of possible exponents for such
a \(W\in\mathcal R_{<i}\) is bounded by \((2Dh+1)^i\).
We put \(\rho(h,i)=2(2Dh+1)^i\).

\begin{lemma}[Change of truncation level]\label{res:trunc114}
For \(W\in\mathcal R_{<i+1}\),
\begin{equation}\label{trunc114}
 \|\mathcal T_iW-\mathcal T_{i+1}W\|_{\mathbb R/\mathbb Z}
             \le2^{-H_i}|W|_D.
\end{equation}
\end{lemma}
\begin{proof}
On the support of \(W\), \(S_i=S\).
The additional condition \(0<S_i\le H_i\) discards integers for
\(S_i\le0\). For \(S_i>H_i\) the discarded sum has absolute value
at most \(2^{-H_i}\sum_\alpha |w_\alpha|\le2^{-H_i}|W|_D\),
where \(w_\alpha\) denotes the coefficient of exponent \(\alpha\).
\end{proof}
For later use let \(E_i\) evaluate just \(X_i\) at
\(1/2\), leaving every other variable formal. This is a
homomorphism into the Laurent ring over \(\mathbb Z[1/2]\).
For any \(L\in\mathcal R\),
\[
 E_i W'=E_i W\quad\Longrightarrow\quad
 E_i(LW')=E_i(LW)\quad\Longrightarrow\quad
 \mathcal T_i(LW')=\mathcal T_i(LW).
\]
Indeed the tests \(0<S_j\le H_j\), \(j<i\), are constant
on each fiber of the projection deleting exponent \(i\).
Summation on each such fiber first gives exactly its
coefficient under \(E_i\). This allows replacing individual
powers of \(X_i\) by Laurent polynomials in \(X_i\) of
the same value at \(1/2\), even for negative powers.

\paragraph*{\normalfont\itshape A local comparison with two rank constraints.}
We formulate the comparison needed to replace one factor of the chain in
Section~\ref{chain115}.

Let \(Z,T\) be finite sets and \(\Phi,\Phi'\) arrays
on \(Z\times T\times T\) over \(\mathcal R\).
A factorization of length \(a\) across a specified partition
\(u\mid v\) of the indices means an expression
\[
 K(u,v)=\sum_{\lambda=1}^d A_\lambda(u)B_\lambda(v),
 \qquad d\le a,\quad A_\lambda(u),B_\lambda(v)\in\mathcal R .
\]
For fixed truncation data and \(h\) write
\(\Phi\Longrightarrow_{i,k,c}\Phi'\) if the following
holds for all finite outer index sets \(X,Y\), all \(a\ge0\)
and arrays \(L(x,y,z,t,t')\in\mathcal R_{<i}\) satisfying
\begin{enumerate}
\item \(\sum_{z,t,t'}|L(x,y,z,t,t')|_D\le2^c\)
for every \(x,y\),
\item both groupings \((x,t)\mid(y,z,t')\) and
\((x,z,t)\mid(y,t')\) have factorizations of length \(a\).
\end{enumerate}
Set \((L\Phi)(x,y)=\sum_{z,t,t'}L(x,y,z,t,t')\Phi(z,t,t')\).
The required conclusion, with truncation entrywise, is
\begin{equation}\label{cell114}
 \mathcal T_i(L\Phi)\leadsto_{k,\ k\rho(h,i+k)a|T|/2^\Delta}
                  \mathcal T_{i+k}(L\Phi').
\end{equation}
Pullback of the
\(Z\)-variable by any map \(Z'\to Z\) preserves it. Sum \(L\) over each fiber. This only decreases the norm
sum, and in either grouping the variable being summed
belongs entirely to one factor. Consecutive comparisons
compose for the same \(c\) since \(L\in\mathcal R_{<i}\)
also belongs to \(\mathcal R_{<i+k}\) and
\(\rho(h,i+k)\le\rho(h,i+k+k')\).

\subsection{Comparison along a chain of matrices}\label{chain115}
We propagate the two local factorizations of Section~\ref{laur114} along a
product of matrices.

We give the composition calculation.
Let \(\Gamma,S,O,T\) be finite nonempty sets, \(B\ge1\)
and for \(0\le j<B\) take bijections
\(e_j:S\to O\times T\). For matrices of cells
\(C_j(\gamma,o,o',t,t')\) write
\[
 C_j^\gamma(u,v)=C_j(\gamma,o,o',t,t'),\qquad
 (o,t)=e_j(u),\quad(o',t')=e_j(v).
\]
For fixed end matrices \(P_\gamma(x,u),Q_\gamma(y,v)\)
and outer indices \(x,y\in S\) put
\begin{equation}\label{chain115eq}
 \mathcal M(C)(x,y)=X_0^h\sum_{\gamma\in\Gamma}
     (P_\gamma C_0^\gamma\cdots C_{B-1}^\gamma
                            Q_\gamma^{\mathsf t})(x,y).
\end{equation}

\begin{inputclaim}[Propagation along a matrix chain]\label{res:prop115}
Assume \(P_\gamma,Q_\gamma\) are zero-one matrices.
Use \(|S|,|\Gamma|\le2^g\),
\(\lfloor h/D\rfloor+1\le m,\ i\ge1\).
Suppose the old cells are in \(\mathcal R_{<i}\), the new
cells \(C'_j\) in \(\mathcal R_{<i+(j+1)k}\), with every
old and new entry of norm at most \(2^m\). If
\[
 C_j\Longrightarrow_{i+jk,k,c} C'_j,\qquad
 (B+2)(g+m)\le c,\qquad i+Bk\le r ,
\]
where \(Z=\Gamma\times O\times O\), then
\begin{equation}\label{prop115}
 \mathcal T_i\mathcal M(C)
 \leadsto_{Bk,\ Bk\rho(h,r)|\Gamma||S|/2^\Delta}
 \mathcal T_{i+Bk}\mathcal M(C').
\end{equation}
\end{inputclaim}
\begin{proof}
Replace cells in increasing order. At step \(j\) set
\[
 A_\gamma=X_0^h P_\gamma C_0'{}^\gamma\cdots C_{j-1}'{}^\gamma,
 \qquad
 B_\gamma=C_{j+1}^\gamma\cdots C_{B-1}^\gamma Q_\gamma^{\mathsf t}.
\]
The test for \eqref{cell114} is
\[
 L(x,y,(\gamma,o,o'),t,t')
   =A_\gamma(x,e_j^{-1}(o,t))B_\gamma(e_j^{-1}(o',t'),y).
\]
It uses only variables below \(i+jk\).
For \(\lambda=(\gamma_0,o_0)\in\Gamma\times O\), abbreviate
\(u(o,t)=e_j^{-1}(o,t)\). The two expansions of \(L\) are
\[
 \begin{aligned}
 &\sum_{\lambda} A_{\gamma_0}(x,u(o_0,t))
       [\lambda=(\gamma,o)] B_\gamma(u(o',t'),y),\\
 &\sum_{\lambda} A_\gamma(x,u(o,t))
       [\lambda=(\gamma,o')] B_{\gamma_0}(u(o_0,t'),y).
 \end{aligned}
\]
Place the indicator in the second factor of the first sum
and the first factor of the second sum. In both cases
\[
 a=|\Gamma||O|,\qquad a|T|=|\Gamma||S| .
\]

For each \(x,y\) the norm sum of \(L\) is bounded by
\[
 |\Gamma||S|^{B+1}2^{h/D+(B-1)m}
 \le 2^{(B+2)(g+m)}.
\]
Indeed there are \(B+1\) intermediate states, including
the two states adjacent to the omitted matrix. All products
involve \(B-1\) cell entries and the single monomial
\(X_0^h\). Thus \eqref{cell114} applies and the correction
rank at this step is at most
\(k\rho(h,r)|\Gamma||S|/2^\Delta\).
Summation proves \eqref{prop115}.
\end{proof}

For a whole chain with entries in \(\mathcal R_{<i}\)
the analogous bound is
\[
 |\mathcal M(C)(x,y)|_D\le
 |\Gamma||S|^{B+1}2^{h/D+Bm}\le2^{(B+2)(g+m)}.
\]
Consequently if \(H_i\ge(B+2)(g+m)+s\),
\eqref{trunc114} of Lemma~\ref{res:trunc114} bounds the difference between truncations
\(i\) and \(i+1\) modulo one by \(2^{-s}\).

\paragraph*{\normalfont\itshape An explicit sufficient contradiction.}
We combine the two passages along the chain with the rank obstruction of
Section~\ref{rank113}.

\begin{inputclaim}[Incompatibility of the two replacements]\label{res:loop115}
Let \(i=1+k_0,\ j=i+Bk,\ r=j+1+Bk'\).
Assume the hypotheses of Proposition~\ref{res:prop115} for both
\(C\to C'\) at \((i,k)\) and \(C'\to C''\) at \((j+1,k')\),
with common \(h,D,s,\Delta\). Allow different entry bounds
and let \(h_{\max}\) be the maximum of \(h\) and the two correction
heights. Assume the whole-chain bound at
\(j\) for \(C'\) with \(H_j\ge(B+2)(g+m')+s\), where
\(m'\) bounds the middle chain in the same convention.
Suppose also
\begin{equation}\label{loop115}
 \|\tfrac12 I_{|S|}+\mathcal T_r\mathcal M(C'')
          -\mathcal T_i\mathcal M(C)\|_{\mathbb R/\mathbb Z,\infty}
       \le2k_0\,2^{-s}.
\end{equation}
Set \(N=|S|=2^n,\ R=4r(2Dh+1)^r|\Gamma|\).
Then the inequalities \eqref{end113} cannot all hold.
\end{inputclaim}
\begin{proof}
Use Section \ref{rank113} with the four matrices
\[
 \mathcal T_i\mathcal M(C),\quad
 \mathcal T_j\mathcal M(C'),\quad
 \mathcal T_{j+1}\mathcal M(C'),\quad
 \mathcal T_r\mathcal M(C'').
\]
The middle comparison has error at most \(2^{-s}\) by
\eqref{trunc114}. For the two corrections \(P_1,P_2\),
Proposition~\ref{res:prop115} gives
\[
 \begin{aligned}
 k_0+Bk+1+Bk'&=r-1,\\
 \operatorname{rank}P_1+\operatorname{rank}P_2
 &\le B(k+k')\rho(h,r)|\Gamma|N\,2^{-\Delta}
 \le RN\,2^{-\Delta}.
 \end{aligned}
\]
Together with \eqref{loop115} these are the hypotheses of the
packing argument in Section~\ref{rank113}, contradicting \eqref{end113} of Proposition~\ref{res:end113}.
\end{proof}

\subsection{Binary arrays and the indexing of the chain}\label{arrays116}
We specify the binary coordinates in the matrix chain of
Section~\ref{chain115} and the functions allowed on each set of
coordinates.

In this part
\(F=\mathbb F_2,\ G_d=F^d\), with coordinates numbered
from zero. Write \([a]=\{0,\ldots,a-1\}\). A word means
a binary digit array indexed by \(G_{\ell+1}\), with halves
indexed by \(G_\ell\) according to the first binary digit.

\paragraph*{\normalfont\itshape The class of functions.}
We specify the factors whose products form the matrix entries of
Section~\ref{chain115}.

A table family consists of an arity \(a\), a finite set
\(\mathcal V\), a variable index \(i(v)\) and functions
\[
 \phi_v:F^a\longrightarrow\{-1,0,1\}\times\mathbb Z .
\]
A family bounded by \(D\) on \([i,j)\) uses indices in
that interval and exponents of absolute value at most \(D\).
A factor may be any function of three binary digits with values
\(0,1,-1\), or a table factor. In the latter, apply
fixed unary binary digit functions to a control binary digit and the \(a\)
arguments separately.

For control zero return \(1\).
For control one return \(\sigma X_{i(v)}^d\) where
\((\sigma,d)\) is the table value on the transformed binary digits.
The arguments may be repeated. In the empty family only
the three-digit factors occur.

A function of input binary digits has size at most \(s\) if it
can be written as the sum over assignments to at most
\(s\) auxiliary binary digits of a product of at most \(s\) such
factors, each reading specified input or auxiliary binary digits.

In the translated version there are input binary digits \(x(g,j)\)
at \(g\in G_T\). There are at most \(s\) auxiliary binary digits
per site and at most \(s\) factor templates. Each template
reads fixed indices at fixed offsets from \(g\). The
formula is
\[
 \Theta(x)=\sum_{u:G_T\times A\to F}
       \prod_{g\in G_T}\prod_{c\in C}
       f_c\big((x\sqcup u)(g+d_{ct},j_{ct})\,:\,t\big),
 \qquad |A|,|C|\le s .
\]
A family \(\Theta_\lambda\) has translated size \(s\)
with \(\alpha\) extra input binary digits per site if a single
such formula produces it upon fixing the extra array
to \(d_\lambda(g)\in F^\alpha\), allowing fewer than
\(\alpha\) indices. The extra array is fixed before the
sum over \(u\).

A binary-valued map has graph size \(s\)
when the indicator of equality to its proposed output
has ordinary size \(s\) with the empty family. Thus
summing a graph indicator over proposed outputs performs
substitution with multiplicity one.

\paragraph*{\normalfont\itshape The indices.}
We identify the indices of Section~\ref{chain115} with binary arrays of
prescribed lengths.

Write \(B=H+1\) for the number of cells, distinct from
the sequence of ceilings \(H_j\), and put
\[
 G=G_T,\quad T=T'+\ell+1,\quad
 Q=[B]\times[\pi],\qquad I=G\times Q.
\]
Fix a linear bijection \(\varepsilon:G_{T'}\times
G_{\ell+1}\to G\). Let \(R,P,A\) be finite sets of
additional positions per site of sizes \(n_R,n_P,n_A\),
respectively.
The state sets of Section \ref{chain115} are
\[
 S=F^{I\times G_\ell},\qquad
 O=F^{G\times[\pi]\times G_\ell},\qquad
 T_{\rm rest}=F^{G\times[H]\times[\pi]\times G_\ell}.
\]
The \(j\)-th bijection takes out coordinate \(j\) in
\([B]\), listing the other coordinates in increasing
order. For \(d_0\) selector binary digits per site set
\[
 \Gamma=F^{G\times([d_0]\sqcup
                ((R\sqcup P\sqcup A)\times G_{\ell+1}))}.
\]
Thus \(\gamma\in\Gamma\) consists of a selector \(\kappa\)
and words \(\gamma_R,\gamma_P,\gamma_A\). In particular
\begin{align}
 \log_2|S|&=B\pi\,2^\ell 2^T,\notag\\
 \log_2|\Gamma|&=(d_0+(n_R+n_P+n_A)2^{\ell+1})2^T .
 \label{sizes116}
\end{align}

The external input \(z\) has indices
\(G\times G_{\ell+1}\times(Q\sqcup A)\).
Rearrange it into words by interchanging the two
\(G_{\ell+1}\) indices:
\[
 \widehat z(\varepsilon(g',v),q)(j)
       =z(\varepsilon(g',j),v,q).
\]
Write \(x,y\in S\) for the two halves on \(Q\), and \(w\)
for the words on \(A\). Given arbitrary \(x,y\) and an
array \(\delta\) in the original coordinates on \(A\),
there is exactly one \(z=z_\delta(x,y)\) with these
data. Explicitly its \(A\)-part is \(\delta\) and
\[
 z_\delta(x,y)(\varepsilon(g',(s,t)),v,q)
 =\begin{cases}
 x(\varepsilon(g',v),q,t)&s=0,\\
 y(\varepsilon(g',v),q,t)&s=1
 \end{cases}\qquad(q\in Q).
\]
In particular \(w=\widehat\delta\) is independent of \(x,y\).
The equality \(x=y\) is equivalent to invariance of the
\(Q\)-part of \(z\) under translation in \(G\) by
\(\varepsilon(0,(1,0))\), by the displayed indexing.

\subsection{The factorization by colors}\label{route117}
We factor the arrays of Section~\ref{arrays116} by fixing the colors at
both ends of each pair.

Fix finite sets \(J,U,W\) for the factors at one site of one
color, the controls of a factor and its word positions. Set
\[
 \mathcal N=G\times(Q\sqcup(P\times\{0,1\})\sqcup A),
 \qquad E:F^{U\sqcup(W\times G_{\ell+1})}\to\mathcal R .
\]
Name each node by its site and a fixed injective \(T\)-digit
representation of its second coordinate. A plan specifies controls
\(u_f\in F^U\) at \(f=(g,j,a)\in G\times[B]\times J\),
and a partial injection \(\nu:(f,d)\mapsto n\in\mathcal N\)
for \(d\in W\). Color a used node by the \(j\) of its unique
preimage. Require that
\begin{enumerate}
\item every ordinary node in \(I\) and every node in \(G\times A\)
is used,
\item at \((g,p)\in G\times P\) both nodes are used or both
are unused,
\item each color occurs at most \((\pi+1)2^T\) times on \(I\).
\end{enumerate}
For words \(Y(g,p)\), assign both nodes of a pair the word
\(Y(g,p)\), and assign the remaining nodes \(\widehat z\).
Write \(v_{fd}\) for the word read through \(\nu\), zero
at an undefined position. The value of the plan is
\[
 V_\nu(z)=\sum_{Y:\ Y=0\ {\rm on\ unused\ pairs}}
       \prod_{f}E(u_f,(v_{fd})_{d\in W}).
\]
A family \(\mathfrak p\) specifies a set of good selectors and
a plan for each good selector. The size parameter
\(x_*\) requires graph size at most \(x_*2^T\) for the following
joint output on \(\kappa\). At each site output the good binary digit,
the controls, position presence binary digits and node names, and for each
node its presence binary digit and color in \(b_0\) binary digits, \(B\le2^{b_0}\).
Missing fields and the outputs on bad selectors are zero.

\paragraph*{\normalfont\itshape Routing and endpoint conditions.}
We describe which endpoints in Section~\ref{arrays116} must agree for a
given coloring.

Given the ordinary colors let
\(\psi:I\hookrightarrow G\times(Q\sqcup R)\)
be an injection such that a destination \((g,(j,q))\)
has the color of its source. For an array \(v\) on \(I\)
write \(\psi_*v\) for its transfer, extended by zero.
For this set-theoretic assertion one may fill the
\(\pi2^T\) places of each color first.

There are at most
\(B2^T\) excess nodes, so \(n_R\ge B\) suffices for existence.
The size of the formula for transfer is a separate issue.

For good \(\kappa\) define the endpoint indicators by
\begin{align*}
 P_\gamma(x,s)&=[\gamma_A=w]\,
 [\gamma_P=0\ {\rm on\ unused\ pairs}]\,
 [(s,\gamma_R^{(0)})=\psi_*x],\\
 Q_\gamma(y,s')&=[(s',\gamma_R^{(1)})=\psi_*y].
\end{align*}
Superscripts denote halves. Take \(P_\gamma=0\) for bad
selectors, with \(Q_\gamma\) arbitrary zero-one there.

\paragraph*{\normalfont\itshape One function for all the colors.}
We combine the separate factorizations of Section~\ref{route117} without
making the function depend on a choice of color.

A record has an active binary digit, a side binary digit, a \(2T\)-digit name
and a word. There are records at each site indexed by
\[
 (J\times W)\sqcup[\pi]\sqcup R\sqcup(P\times\{0,1\})\sqcup A .
\]
Let \(d\) consist of all controls for one color, all record
binary digits except words, and the word data \(\gamma_R,\gamma_P,
\gamma_A,o,o'\). For the first group of records sum over
words \(v\), requiring zero at inactive positions. For the second
use the concatenation of \(o,o'\), and for the last three
use the indicated arrays of \(\gamma\), repeating the same word
on the two nodes of each pair. Define
\[
 B_E(d)=\sum_v [\text{matching}]\prod_{g,a} E(u_{ga},v_{ga}).
\]
Matching means each name among active records occurs exactly
twice, once on each side, with identical words. Indeed the
condition requires for each active record a second
active record of the same name and opposite side, every active
record of that name being one of these two. The second condition
equates every binary digit of their words. Thus for arbitrary data, if
\(\sup |E|_D\le2^{m_E}\), submultiplicativity gives
\begin{equation}\label{size117}
 |B_E(d)|_D\le 2^{|J|(|W|2^{\ell+1}+m_E)2^T}.
\end{equation}

At color \(j\) specialize to \(d_j(\gamma,o,o')\) as follows.
On the first side use the defined positions of color \(j\),
named by \(\nu\). On the other side use
\begin{itemize}
\item occupied destinations \((g,(j,q))\), named by their
ordinary sources,
\item occupied destinations in \(G\times R\) whose sources
have color \(j\), named by those sources,
\item the used pair nodes and auxiliary nodes of color \(j\),
each with its own name.
\end{itemize}
All other records are inactive with zero name and side binary digit.

\begin{lemma}[Factorization at the endpoints]\label{res:split117}
Put \(C_j=[t=t']B_E(d_j(\gamma,o,o'))\).
Then for the endpoints above with \(w=\widehat\delta\),
\begin{equation}\label{split117}
 \mathcal M(C)(x,y)=X_0^h\sum_{\kappa\ {\rm good}}
                         V_{\nu_\kappa}(z_\delta(x,y)).
\end{equation}
\end{lemma}
\begin{proof}
Fix a good selector and an allowed \(Y=\gamma_P\).
The endpoints determine \(\gamma_A,\gamma_R,s,s'\)
uniquely, since the two conditions on \(\gamma_R\) specify
disjoint halves. Only coordinate \(j\) can change at step \(j\). Thus the
intermediate state \(s^{(j)}\) after \(j\) steps satisfies
\[
 s^{(j)}_k=\begin{cases}s'_k&k<j,\\s_k&k\ge j.\end{cases}
\]

This path satisfies all the identity factors.
Consequently each occupied ordinary destination carries the
two halves of its source. Each node used at color \(j\)
occurs exactly once on each side by injectivity of \(\nu\)
and \(\psi\). Matching now determines exactly one assignment
of position words, namely the words \(v_{fd}\) above. Multiplying
over \(j\) and summing over \(Y,\kappa\) proves \eqref{split117}.
\end{proof}

\section{The diagonal identity and the two local comparisons}\label{topic38}
We force a diagonal term in the chain of Section~\ref{chain115} by an
integer identity. Removing the Laurent coefficients leaves two local
comparisons and an injection with prescribed colors.

\subsection{An integer formula forcing the diagonal}\label{loop118}
We impose the diagonal identity in Section~\ref{chain115} by an integer
formula on the colored arrays of Section~\ref{route117}.

We give the argument. Fix terminal cells
\(C''_j\) given by functions of \(d_j,t,t'\) in
\(\mathcal R_{<r}\), the same functions for every plan family.
For each \(\mathfrak p\) of the prescribed size form
\[
 A_{\mathfrak p}(z)=X_0^{-h}\mathcal M(C'')(x,y),
 \qquad h=H_0=H_{r-1}=h_0 2^T+1,
\]
using \(x,y,w\) read from \(z\) as in Section \ref{arrays116}.
The negative power cancels the initial monomial. Then
\begin{equation}\label{integer118}
 \Psi_{\mathfrak p}(z)=2^h\mathcal T_r(X_0^h A_{\mathfrak p}(z))
 \in\mathbb Z,
\end{equation}
since every retained monomial has total exponent between
\(1\) and \(h\). Suppose this family has translated size
\(s_*\) with empty tables and \(\alpha\) auxiliary binary parameters per site,
and put \(n_z=2^{\ell+1}(|Q|+n_A)\). Assume
\[
 \alpha\le 2^{\ell+1}n_A,\qquad
 10(h_0+n_z+s_*)+T+1\le y_* .
\]
There exists one empty-table function \(U_*\) of translated
size \(y_*\) such that for each \(\mathfrak p\) some \(\delta\)
works for all \(x,y\) in
\begin{equation}\label{diagonal118}
 U_*(z_\delta(x,y))=2^{h-1}[x=y]+\Psi_{\mathfrak p}(z_\delta(x,y)).
\end{equation}
Indeed inject the indices of the auxiliary parameters into the \(A\)-part of the
input, making every reference to an auxiliary binary parameter read that
input index at the same offset. Choose \(\delta\) equal to
the auxiliary parameters on the image and zero elsewhere. The first summand
uses \(h_0\) free binary digits per site and at most \(n_z\) equality
tests by Section \ref{arrays116}.

For completeness, to add the formulas introduce a binary digit at
each site and impose equality across each of the \(T\)
basis translations. There are exactly two constant choices.
Force auxiliary binary digits of the unselected formula to zero by
one implication per binary digit.

Let \(a=1\) indicate that the summand containing \(f\) is selected. For a ternary factor \(f\equiv0\)
insert \([a=0]\). Otherwise choose \(c\) with \(f(c)=\pm1\) and set
\[
 b_i=ax_i+(1-a)c_i\quad(1\le i\le3),\qquad
 f(b)\big(a+(1-a)f(c)\big)=
 \begin{cases}f(x)&a=1,\\1&a=0.\end{cases}
\]
Each relation on \((a,x_i,b_i)\) determines \(b_i\) uniquely. Counting
these three relations, \(f\) and the unary factor gives
\[
 \#\text{factors}\le5(n_z+s_*)+h_0+s_*+T,\qquad
 \#\text{digits}\le3(n_z+s_*)+h_0+s_*+1.
\]

The conversion required here
is the following assertion. For each such \(U_*\) there is
a family \(\mathfrak p\) such that for every
\(L(z)\in\mathcal R_{<1}\) with \(\sum_z|L(z)|_D\le2^{c_1}\),
\begin{equation}\label{conv118}
 \left\|\mathcal T_1\sum_z L(z)U_*(z)
 -\mathcal T_{1+k_0}\sum_z L(z)
     \sum_{\kappa\ {\rm good}}V_{\nu_\kappa}(z)\right\|_{\mathbb R/\mathbb Z}
 \le 2k_0\,2^{-s}.
\end{equation}
In particular the family is chosen before testing. Choose
\(\delta\) for this family and take
\(L(z)=[z=z_\delta(x,y)]X_0^h\) for each pair \(x,y\).
The norm is \(2^{h/D}\le2^{c_1}\) if
\(\lfloor h/D\rfloor+1\le c_1\). As \(0<h\le H_0\),
the first term in \eqref{conv118} equals
\[
 2^{-h}U_*(z_\delta(x,y))
 =\tfrac12[x=y]+\mathcal T_r\mathcal M(C'')(x,y).
\]
The second is \(\mathcal T_{1+k_0}\mathcal M(C)(x,y)\)
by \eqref{split117} of Lemma~\ref{res:split117}. This proves \eqref{loop115} under
\eqref{conv118} and the size hypothesis on \eqref{integer118}.

\subsection{Elimination of the Laurent tables}\label{code119}
We eliminate the Laurent coefficients from the formula of
Section~\ref{loop118} by evaluating a selected integer.

We supply the two size estimates. The construction
below uses binary sorting for simultaneous table lookup and
a binary expansion for the final power of two. For any
\(f:\{0,1\}^2\to\{0,1\}\) one auxiliary digit \(z\) and
one ternary factor \([z=f(x,y)]\) suffice. In particular,
for indicators \(a,b\) the intersection and union have
indicators \(ab\) and \(\max(a,b)\), respectively.

Wires may be reused, and constants may be supplied
by binary digits fixed by unary factors. Every internal elementary operation has a
unique output, so summing over all internal binary digits introduces
no multiplicity.

\begin{lemma}[Reduction to one table per variable]\label{res:tables119}
Let the family \(A_{\mathfrak p}\) have translated size \(s_0\)
with \(\alpha_0\) auxiliary binary parameters and tables as in Section
\ref{arrays116}, bounded by \(D\) on \([0,r)\). Suppose
\[
 |\mathcal V|2^a\le2^b,\quad 2D<2^b,\qquad
 s_1=10^5(s_0+2^b)(b+1)^3 .
\]
We can replace these tables by one table per variable with
inputs \((u,v,d)\in F^2\times F^b\) and value
\[
 (u(-1)^v,\ \operatorname{num}(d)-D),\qquad
 \operatorname{num}(d)=\sum_{i<b}2^i d_i .
\]
The control still switches the entire factor to \(1\).
Size \(s_1\) and the original auxiliary parameters suffice.
\end{lemma}
\begin{proof}
If the table set is empty keep the formula. Otherwise
encode every pair (table, argument) by \(b\) binary digits by
concatenating the padded table index and the argument.
Its answer is the two sign binary digits (take \(v=0\) for zero)
and the \(b\)-digit expansion of the exponent plus \(D\).

At each site divide the evaluations into batches of size
at most \(2^b\) in template order. For each batch list
\((a,f(a))\) once at each address \(a\) and append the
arguments to be evaluated, filling the remaining positions
with address zero. Distinguish the two lists by one digit.
Sort by address, putting \((a,f(a))\) first at address \(a\).
Copy \(f(a)\) to the remaining positions with that address.
Inverting the sorting permutation returns each value to its
original position, also for repeated arguments.

Keep the original variable and control of each table.
The arguments may be taken at their prescribed offsets.

We count the layers of Batcher's bitonic sorting
network~\cite{Batcher}. To merge a cyclically
bitonic list of length \(2^u\) (nondecreasing then
nonincreasing after rotation), compare opposite positions,
placing minima in the first half, and recurse within halves.
For each threshold, the entries above it form a cyclic
interval.

For an interval of length at most half, none
survive among the minima and its projection to the half
is a cyclic interval among the maxima. For a longer interval
all maxima survive and the missing interval projects to the
missing minima.

Thus both halves are cyclically bitonic
and the lower half precedes the upper. Indeed nested cyclic
superlevel intervals imply bitonicity by cutting at a
minimum and taking the two sides of a maximum. Sorting the halves in opposite directions in parallel and merging
gives the layer count
\[
 \mathcal N(0)=0,\qquad \mathcal N(u)=\mathcal N(u-1)+u=\frac{u(u+1)}2 .
\]

Each comparator can
compute the greater-than binary digit by scanning from low to high,
retaining the previous result at a tie. Each switch output
uses at most four elementary operations by
\((c\wedge x)\vee(\neg c\wedge y)\).
With \(b+1\) key binary digits and \(b+2\) answer binary digits, comparison,
forward switching and inverse result switching require at
most \(100(b+1)\) elementary operations per comparator.

The running answer,
initialization and argument transformations require at most
\(50(b+1)\) per record. There are at most
\(2(s_0+2^b)\) records in total and \(u=b+1\).
These sizes together with the original binary digits and factors
are bounded by \(s_1\) for each of the two size counts.
\end{proof}

\paragraph*{\normalfont\itshape Computing the selected integer.}
We compute the integer of Section~\ref{loop118} by binary addition, keeping
the length of each partial sum explicit.

\begin{lemma}[Formula for the selected integer]\label{res:prog119}
Assume \(h=H_0=H_{r-1}=h_0 2^T+1,\ r\ge1\), and
\[
 H_j<2^w\quad(0\le j<r),\qquad
 (s_1+1)2^{b+T}+D<2^w .
\]
Then \eqref{integer118} has an empty-table formula with
\begin{align}
 \alpha&=\alpha_0+T,\notag\\
 s_*&=10^5\{s_1(b+1)+r(T+r+1)(w+r+1)+h_0\}.
 \label{prog119}
\end{align}
\end{lemma}
\begin{proof}
Fix an assignment to the old auxiliary binary digits. For each
template \(c\) let \(j_c\) be its variable and let
\(n_{gc}\) be the unsigned table field at site \(g\),
substituting \(D\) if disabled. A ternary sign factor is
treated as \(j_c=0,\ n_{gc}=D\). Retain all signs in the
product, using the ternary function of control and sign
binary digits returning \(1\) when disabled. Write
\[
 N_j=\sum_{g,c:j_c\le j}n_{gc},\qquad
 L_j=2^T D\,\#\{c:j_c\le j\},\qquad
 p_j=h+N_j-L_j .
\]
Since \(0\le N_j,L_j<2^w\), the two additions need only \(w+1\)
digits. At each site the shifted monomial satisfies the same test
\[
 0<p_j\le H_j\quad\Longleftrightarrow\quad
 L_j<h+N_j\le H_j+L_j\qquad(0\le j<r).
\]
The product of identical indicators equals that indicator.

Group the \(n_{gc}\) first by \(j_c\).
To sum \(k\) numbers of \(b\) binary digits, pad to the next power
of two and use pairwise addition in levels. For \(k>0\)
the total number of binary digit positions processed is at most
\(\sum_{d\ge1}2k\,2^{-d}(b+d)=2k(b+2)\).

An empty group gives zero. Take successive partial sums of
the groups in \(w\) binary digits. To sum over \(G\), replace each
site value by the sum of its previous value and that at
offset \(e_i\), for \(i=0,\ldots,T-1\) in order. After
\(i\) stages the value is the sum on the coset of the
span of the first \(i\) basis vectors, by disjoint union.

Every intermediate unsigned sum is bounded by the final
one. This computes \(N_j\) everywhere.

On passage of the tests put
\[
 d=h-p_{r-1}=L_{r-1}-N_{r-1}=q2^T+u,\qquad
 0\le u<2^T,\quad 0\le d\le h_0 2^T .
\]
Use subtraction modulo \(2^w\) on all inputs, since failed
tests already give zero. Add the \(T\) coordinate binary digits of
\(g\) as auxiliary parameters. At \(g\) allow the first
\(q+[\operatorname{num}(g)<u]\) of \(h_0\) new binary digits to
be free, forcing the others to zero. The total number of
free binary digits is exactly \(d\), as required for \(2^h2^{-p_{r-1}}\).

For \(h_0>0\) put \(d_0=\lceil\log_2(h_0+1)\rceil\).
On accepted inputs \(0\le q\le h_0\), so its low \(d_0\) digits
determine \(q\). At each internal vertex of the binary tree
form \(a\wedge b'\) and \(a\wedge\neg b'\) from the current
indicator \(a\) and the next digit \(b'\). The number of graph
factors for these two outputs is
\[
 2\sum_{j=0}^{d_0-1}2^j=2(2^{d_0}-1)<4(h_0+1).
\]
With \(E_j=[q=j]\), form \(S_{h_0}=E_{h_0}\) and
\(S_j=E_j\vee S_{j+1}\) for \(j=h_0-1,\ldots,1\).
Then \([q>i]=S_{i+1}\) for \(0\le i<h_0\).

For binary digit \(i\) also allow \(q=i\) when the
site comparison succeeds. If \(h_0=0\) omit this calculation.
This requires at most \(40(h_0+1)+10(T+1)\) elementary operations and tests.
One binary digit of addition uses two additions modulo two and the carry
\((a\wedge b')\vee((a\mathbin{\rm XOR} b')\wedge c)\)
for incoming carry \(c\).

Complementing a summand and
starting with carry one gives subtraction and comparison.
Allowing twenty elementary operations per binary digit, the group sums require at most
\(40s_1(b+2)\), and partial accumulation, translations,
tests and final subtraction together require at most
\(200r(T+2)(w+1)\). The old binary digits, signs, constants and
selection of unsigned fields require at most
\(20(s_1+1)(b+1)\) more.

These bounds fit \eqref{prog119}.
Every computation except the designated free binary digits has
unique extension. Summing over the old assignments proves
the assertion by linearity of \(\mathcal T_r\).
\end{proof}

\subsection{A translated formula for the terminal chain}\label{translate120}
We express the terminal matrix product of Section~\ref{chain115} by a
formula invariant under translations of the site index.

We derive the bound. For the transfer in
Section \ref{route117} suppose that for every vector of
\(v\) binary digits per ordinary node, the relation
\(y=\psi_*x\) on colors, inputs and proposed outputs has
an empty-table translated formula without auxiliary parameters of size
\begin{equation}\label{route120}
 c_\psi |Q|(v+(T+1)^4)
\end{equation}
on valid colors. The same \(\psi\) must work at all widths.
Write
\begin{align*}
 n_L&=|J||W|+\pi+n_R+2n_P+n_A,\qquad n_U=n_R+n_P+n_A,\\
 n_d&=|J||U|+(2T+2)n_L,\qquad
 K=d_0+B(n_d+1)+(c_\psi+1)(|Q|+1).
\end{align*}
Here \(n_d\) counts just the controls and record auxiliary indices,
excluding words, at one color and site. Assume
\[
 T\ge10^8,\quad b_0\le T,\quad KT^5\le x_*\le 2^T .
\]
If each terminal function of \(d,t,t'\) has translated
size \(s_B\) with \(\alpha_B\) auxiliary parameters per site, then
\(A_{\mathfrak p}\) has the bounds
\begin{align}
 s_0={}&20x_*T^4+B s_B\notag\\
 &+10^4 2^\ell\{(c_\psi+\ell+H+2)|Q|+
                       (\ell+2)n_U\},\notag\\
 \alpha_0={}&3x_*T^2+B\alpha_B .\label{total120}
\end{align}

\paragraph*{\normalfont\itshape Representing a nontranslated graph.}
We realize the equalities of Section~\ref{route117} by fixed translations
of the site index.

We use the binary permutation network of Bene\v{s}~\cite{Benes}.
We recall the construction to count the layers. Any permutation of \(2^d\)
positions can be realized in \(2d-1\) layers for \(d\ge1\),
each layer interchanging selected pairs differing in a
single prescribed binary digit. For \(d=1\) this is immediate.

Pair sources and targets by the first binary digit. Draw one edge
for each routed position between the pair containing its
source and that containing its target. Every vertex has
degree two. Alternating colors on the even cycles of this
bipartite multigraph give one edge of each color at each
vertex.

The initial and final switches put each edge into
and out of the half of its color. Within the halves apply
induction with the same coordinate sequence. On positions
\(G\times[2^a]\), switching a site binary digit reads one fixed
offset and switching an index binary digit reads another local index.

A switch output uses one auxiliary binary parameter and at most four elementary operations.

The ordinary graph formula of the plan family has at most
\(x_*2^T\) ternary factors and as many auxiliary binary digits.
Its exposed inputs and outputs number at most \(x_*\) per
site. Indeed, omitting the selector, the count is
\[
 1+B|J|(|U|+(2T+1)|W|)
       +(1+b_0)(|Q|+2n_P+n_A)\le 4(T+1)K .
\]
Including the selector gives at most
\(d_0+4(T+1)K\le(4T+5)K\le x_*\) positions.
Arrange \(x_*\) factor positions per site and \(x_*\)
auxiliary positions per site, fixing surplus binary digits to zero
and using factors \(1\) for padding. Introduce three binary digits
for each factor. Form a list with these occurrences and
one representative of each input, output and auxiliary
variable.

Pad the list per site to the least power of two
\(m\ge 5x_*\). Apply a fixed permutation, depending on
the graph, grouping all occurrences of each variable with
its representative, with padding separate. Impose equality
on adjacent positions of each group, using auxiliary indicators for
group boundaries.

In binary order on the list, with index
binary digits least significant, the successor of a last index
has site offset one of the \(T\) indicators consisting of a
nonempty initial string of ones in low positions. Thus
one may impose the final-index test by \(T\) implications
with auxiliary indicators, all zero at the end of the list.

Every actual occurrence is now uniquely specified.
For a padded factor use any representative as its three
arguments. The table of factor values needs sixteen auxiliary binary parameters at its original position, two per sign. Select the
entry by two trees of seven binary switches and apply
the resulting sign.

Fix the exposed data and an assignment \(a\) of the original
auxiliary digits. Each group contains exactly one representative.
Equality along the group fixes every occurrence, and each switch
is invertible for its prescribed setting. Thus the new digits \(b\)
have exactly one completion satisfying the routing and padding
conditions \(E\). For the original factors \(f_j\) and their
routed versions \(\widehat f_j\),
\[
 \sum_b [E(a,b)]\prod_j\widehat f_j(b)=\prod_j f_j(a).
\]
Summation over \(a\) therefore preserves cancellations.

Since \(m<10x_*\) and \(T+\log_2m\le2T+4\), the layers
require at most \(10x_*(4T+8)\) auxiliary parameters and four times that
many elementary operations. The remaining flags and tables require at most
\(m+T+17x_*\) auxiliary parameters, and the equality tests, sign selection,
padding and auxiliary binary digits at most \(200x_*+2T\) factors or
binary digits. Thus \(x_*T^2\) auxiliary parameters and \(x_*T^3\) size suffice.

\paragraph*{\normalfont\itshape Constructing the auxiliary indices.}
Sum over the proposed graph outputs and impose goodness. Transfer at each
ordinary node the vector consisting of a one, its \(2T\)-digit name and its
\(b_0\)-digit color. The site part of the name is supplied by \(T\)
auxiliary binary parameters. By \eqref{route120}
(Section~\ref{translate120}) the resulting destination data are unique.

The leading binary digit tests occupancy. For ordinary
destinations the color equals the destination color, and
for \(R\) compare the transferred color with the cell index.
For pair and auxiliary nodes compare the graph color with
that index and require presence. Use the resulting flags
to restrict the names.

Position auxiliary indices and controls are direct
graph outputs. Thus the auxiliary indices of all \(d_j\), the
ordinary colors and the presence of each pair are obtained
together. These operations, including storage of the graph
outputs, require at most
\[
 x_*+ c_\psi |Q|(1+3T+(T+1)^4)
             +100(T+1)^2 K
\]
additional binary digits or factors. Indeed transferred outputs
use at most \((|Q|+n_R)(1+3T)\) binary digits, and each of
\(Bn_L\) records requires at most \(10(T+1)\) elementary operations for
comparison and multiplication by indicators. Invalid colors may be assigned
arbitrary values by the transfer formula, since summing
the graph auxiliaries first kills all these terms. The
bounds so far are below \(10x_*T^4\) and \(2x_*T^2\)
for size and auxiliary parameters respectively.

\paragraph*{\normalfont\itshape Words and matrix multiplication.}
We identify summation over the intermediate words with the matrix
multiplication of Section~\ref{chain115}.

Transpose the input to \(\widehat z\) by interchanging
one binary digit of the site and the corresponding binary digit of the
index at each of \(\ell+1\) stages. If the binary digits disagree,
read from the toggled index at offset
\(\varepsilon(0,e_i)\), otherwise keep the current binary digit.

The site binary digits in this basis require at most \(T\) auxiliary parameters.
The stages use at most
\(5(\ell+1)2^{\ell+1}(|Q|+n_A)\) elementary operations. Apply
\eqref{route120} with \(v=2^{\ell+1}\) to the ordinary
words. Its outputs give the initial and final states and
\(\gamma_R\). Identify \(\gamma_A\) with the transposed
auxiliary input. Sum over \(\gamma_P\) and force each binary digit to
zero on an absent pair.

Sum over the selector and the \(B-1\) interior states.
At each step feed the two states, split at its own color,
and the designated arrays to the terminal formula. These
are references to existing indices. The extra storage and
tests, beyond transposition, transfer and the \(B\) formulas,
are bounded by
\[
 d_0+ (B-1)2^\ell |Q|+
       2^{\ell+1}(|Q|+n_R+2n_P+n_A).
\]
The transfer size is \(c_\psi |Q|(2^{\ell+1}+(T+1)^4)\).
Adding these bounds gives \eqref{total120}, using
\(c_\psi |Q|(T+1)^4\le16x_*/T\).
All formula auxiliaries are disjoint except for specified
input identifications. Summing first over the internal
auxiliaries of each formula therefore multiplies the
desired values, and the remaining sum is exactly the
matrix product with endpoints, without \(X_0^h\).

\subsection{The two local comparisons and the contradiction}\label{box121}
We insert an intermediate function between the two chains of
Section~\ref{chain115} and identify the two local comparisons still
required.

Put
\[
 p=(k_p,m_p,s_p,\alpha_p,a_p).
\]
The condition \(\operatorname{Box}_{i,h}(p,f)\) means that for some
index set \(I\), \(|I|\le a_p\), there exists a function \(D_p(z,u,v)\)
of translated size \(s_p\) with \(\alpha_p\) auxiliary parameters.
For binary arrays \(u,v\) on \(G\times I\) we require
\begin{align*}
 D_p&\in\mathcal R_{<i+k_p},\qquad
 |D_p|_D\le 2^{m_p2^T},\\
 f(z)[u=v]&\Longrightarrow_{i,k_p,c}D_p(z,u,v)
 \qquad(c+m_p2^T+s\le h).
\end{align*}
Here \(s\) is the truncation precision. Membership and norm
bounds on functions are pointwise.

\paragraph*{\normalfont\itshape Two operations on tests.}
We record two changes of variables that preserve the comparison of
Section~\ref{laur114}.

First extend the state by an arbitrary finite factor \(V\),
multiplying both sides of a comparison by \([v=v']\)
on the new indices. For any admissible test on the larger
state use
\[
 L_0(x,y,z,t,t')=\sum_{v\in V}L(x,y,z,(t,v),(t',v)).
\]
The norm sum does not increase. In either factorization
of length \(a\), attach \(v\) to the summation index to
get length \(a|V|\). Thus \eqref{cell114} has precisely
the allowed bound for the larger state. In particular a
box can be extended to any larger index set with one
additional equality factor per extra index and no extra
auxiliary parameters. The same argument extends scalar comparisons
from the singleton state.

Second, if \(\Phi\Longrightarrow_{i,k,c+d}\Phi'\),
\(W(z,b)\in\mathcal R_{<i}\) and
\(\sum_b|W(z,b)|_D\le 2^d\), then
\begin{equation}\label{pull121}
 \sum_b W(z,b)\Phi(\lambda(z,b),t,t')
 \Longrightarrow_{i,k,c}
 \sum_b W(z,b)\Phi'(\lambda(z,b),t,t').
\end{equation}
Use at \(\zeta\) the test
\(\sum_{z,b:\lambda(z,b)=\zeta}W(z,b)L(x,y,z,t,t')\).
The norm bound follows by summing first in \(b\). In
either grouping apply this linear operation to the factor
containing \(z\), leaving the length unchanged.

\paragraph*{\normalfont\itshape Construction of a middle function.}
We insert a function between the initial and terminal expressions of
Section~\ref{chain115}.

Write \(f\to_{i,c,p}g\) if there are at most \(a_p\)
extra binary digit indices per site with array \(b\), a function
\(W(z,b)\) of translated size \(s_p\) with \(\alpha_p\)
auxiliary parameters in \(\mathcal R_{<i+k_p}\) of norm at most
\(2^{m_p2^T}\), and a map \(\lambda\) reading each output
binary digit by a unary function of one local binary digit, such that for
every \(h\) the scalar comparison holds
\[
 f\Longrightarrow_{i,k_p,c}M,\qquad
 M(z)=\sum_b W(z,b)g(\lambda(z,b)).
\]
An exact expression of this
form with integer weights of absolute value at most one
from empty tables has \(k_p=m_p=0\).
The composition rule, with componentwise addition, is
\[
 f\to_{i,c,p}g,\qquad
 g\to_{i+k_p,c+(a_p+m_p)2^T,q}l
 \quad\Longrightarrow\quad f\to_{i,c,p+q}l .
\]
Indeed \(\sum_b|W(z,b)|_D\le2^{(a_p+m_p)2^T}\), so
apply \eqref{pull121} to the second comparison and compose.
The new weight is \(W(z,b)W'(\lambda(z,b),b')\).
The two sets of auxiliary indices and auxiliary parameters concatenate.
Unary transformations can be absorbed into the ternary
functions and table argument maps. The new reading map is
the composite.

Multiplying both \(f,g\) by the same
integer function of separate inputs of absolute value at
most one also preserves the rule, by \eqref{pull121} with
one summand, passing the extra inputs through unchanged.

If \(g\) is integer of absolute value at most one, then
\(M\in\mathcal R_{<i+k_p},\ |M|_D\le 2^{m2^T},\ m=a_p+m_p\). Whenever \(i'\ge i+k_p\) and
\(\operatorname{Box}_{i',h}(q,g)\), we get
\begin{equation}\label{mid121}
 \operatorname{Box}_{i',h}
 \big(q+(0,m,s_p+a_p,\alpha_p,0),M\big).
\end{equation}
Use \(\sum_b W(z,b)D_q(\lambda(z,b),u,v)\).
The outer summation requires at most \(a_p\) additional
binary digits per site. Its norm is bounded by \(2^{(m+m_q)2^T}\),
and \eqref{pull121} applies at \(i'\) since
\(c'+(m+m_q)2^T+s\le h\) gives the test allowance
\(c'+m2^T\) for the box of \(g\).

\paragraph*{\normalfont\itshape Assembly at the parameters.}
We check the two comparisons against the simultaneous inequalities in
Section~\ref{rank113}.

Use \(i=1+k_0,\ j=i+Bk,\ r=j+1+Bk'\) and
\(H_0=H_j=H_{r-1}=h\). Assume \(E\in\mathcal R_{<i}\)
with norm at most \(2^{m_E}\). Suppose for each
\(0\le a<B\) there is \(M_a\) such that
\begin{align}
 B_E&\Longrightarrow_{i+ak,k,c}M_a,\qquad
 M_a\in\mathcal R_{<i+(a+1)k},\qquad |M_a|_D\le2^{m2^T},
 \notag\\
 &\operatorname{Box}_{j+1+ak',h}(p,M_a),\qquad
 k_p=k',\quad a_p\le n_t:=H\pi2^\ell .
 \label{local121}
\end{align}
The two lines follow, for example, from the preceding
construction with \(f=B_E\) and \eqref{mid121}, taking
\(p\) in \eqref{local121} to be the enlarged tuple.
Extend each box to the \(n_t\) indices of \(T_{\rm rest}\).
This gives terminal functions with
\(s_B=s_p+n_t,\ \alpha_B=\alpha_p\). Choose them before
the plan family. Assume the hypotheses of Sections
\ref{translate120}, \ref{code119}, \ref{loop118} in that
order, including \eqref{route120} and \eqref{conv118}.
These give \eqref{loop115} for one family and fixed
endpoint data.

Take \(g\ge\log_2(|\Gamma||S|)\) as in \eqref{sizes116}.
The remaining inequalities needed are \eqref{end113} with
\(n=\log_2|S|\), \(R=4r(2Dh+1)^r|\Gamma|\), and
\begin{align*}
 m_3&\ge (m+m_p)2^T+\lfloor h/D\rfloor+1,\\
 m_1&\ge |J|(|W|2^{\ell+1}+m_E)2^T+m_3,\\
 c&\ge(B+2)(g+m_1),\qquad
 h\ge(B+3)(g+m_3)+s .
\end{align*}
Indeed use \(M_a(d_a)[t=t']\) as middle cells. By
\eqref{size117} and the first operation on tests,
the first pass of Section \ref{chain115} applies with
bound \(m_1\), pulling back by \(d_a\). For the second
pass use \(m_3\) and \(c'=(B+2)(g+m_3)\). We have
\(c'+m_p2^T+s\le h\), so each box applies. Also
\(H_j\ge c'+s\) for the intervening truncation.
Section \ref{chain115} now gives a contradiction.
Thus the displayed size and comparison conditions cannot
all hold.

\subsection{A translated injection with prescribed colors}\label{route122}
We construct the injection assumed in Section~\ref{translate120}. Its
choice must be independent of the dimension of the vector transported.

We prove \eqref{route120} in the range. We use the matching, compression and
two shifts. We give a
direct probabilistic construction of the finite graphs,
so the absolute constant may change. Write
\(N=B\pi,\ L=1+\lfloor\log_2 q\rfloor\).
There is an absolute \(C\) such that for integers
\(q,B\ge1\) satisfying
\begin{equation}\label{routenum122}
 \begin{gathered}
 B\le2^{b_0},\quad b_0\le T,\qquad
 qB2^{\lfloor T/2\rfloor+3}\le N\le 2^T,\\
 CLBN\le q n_R,\qquad n_R\le N ,
 \end{gathered}
\end{equation}
the estimate holds with \(c_\psi=Cq^2\).

\paragraph*{\normalfont\itshape Approximate matching at one site.}
We begin by bounding the unmatched part at a single site of
Section~\ref{translate120}.

\begin{lemma}[Approximate matching by fixed permutations]\label{res:partial122}
For integers \(N,q\ge1\) there is a sequence of at most \(4q^2\) permutations
of the \(N\) positions, independent of the two lists, their activity
indicators and their keys in \(\{0,1\}^{b_0}\).
For each permutation in order, match simultaneously every still free
active source to its still free active partner of identical
key. For each key the smaller of the two remaining counts
is at most \(N/q\).
\end{lemma}
\begin{proof}
Set \(u=\lfloor N/q\rfloor+1\). If \(u>N\), no matching is needed.
Otherwise take \(4q^2\) independent uniform permutations.
For two sets of size \(u\),
one permutation misses the rectangle with probability
\[
 \frac{\binom{N-u}{u}}{\binom Nu}
 \le(1-u/N)^u\le \exp(-u^2/N)
\]
by sampling without replacement. The probability of
missing any such rectangle throughout is bounded by
\(4^N\exp(-4q^2u^2/N)<1\). Fix permutations meeting every \(u\times u\) rectangle.
If \(A,B\) are the unmatched active sets for one key, then
\[
 \pi(A)\cap B=\varnothing\quad\text{for every chosen }\pi,
 \qquad \min(|A|,|B|)<u .
\]
Indeed all positions in \(A,B\) were free at every stage.
\end{proof}

For \(v\)-digit vectors the size is
\(O(q^2N(b_0+v+1))\) elementary operations. At each stage compute equality
by multiplying digit equality indicators, intersect with both
free binary digits, clear both matched positions and update each
target by a digitwise switch from its previous value, initially
zero. The matching depends only on keys and active binary digits.

\paragraph*{\normalfont\itshape Compression of a sparse list.}
We represent the occupied positions in Section~\ref{translate120} by a
shorter list.

For \(1\le a\le N\le2^T\) we construct a fixed bipartite
graph which permits deterministic routing of any active
set of size at most \(a\) into
\(O(a(1+\log_2(N/a)))\) places. Put
\[
 D_*=8(1+\lceil\log_2(N/a)\rceil),\qquad
 M=2^{12}D_*a.
\]
Choose \(D_*\) independent uniform neighbors per position
among \(M\) places, allowing repetition. For a given size
\(u\le a\) write \(l=D_*u,\ t=3l/4\).
The probability that some such set has at most \(t\)
distinct neighbors is at most
\begin{align*}
 \binom Nu\binom Mt(t/M)^l
 &\le(eN/u)^u e^{3l/4}(t/M)^{l/4}\\
 &\le\left\{(eN/a)(e^3/2^{12})^{D_*/4}
                     (u/a)^{D_*/4-1}\right\}^{u}
 \le 4^{-u}.
\end{align*}
Here \(\binom nk\le(en/k)^k\) follows by bounding the
\(k\)-th term of \((1+k/n)^n\) by \(e^k\), and
\(N/a\le 2^{D_*/8-1}\). The sum is less than one.
Fix a graph for which every nonempty set in this range
has more than \(3l/4\) neighbors.

If \(s_1\) right vertices receive exactly one edge from
the current active set, then
\(l\ge s_1+2(|\mathrm{neighbors}|-s_1)\), whence
\(s_1>l/2\). More than half the left vertices therefore
have such an edge. Each of them selects its first such
edge in a fixed order and is removed.

No remaining vertex
is adjacent to any selected destination. After \(T+1\)
rounds all active vertices are assigned injectively.
To count elementary operations, at each right vertex maxima over initial and final segments of incident activity indicators test uniqueness
for all edges in linear time in the degree.

At a left
vertex maxima over initial segments select the first available
edge. Accumulate selected flags by maximum over rounds.
Only at the end move the vector by multiplying by the indicator of each selected edge
and taking maxima at destinations. Empty destinations
thus have zero vector. The size including activity tests
is \(O(D_*N(T+1+v))\), since \(M=O(D_*N)\).

\paragraph*{\normalfont\itshape A local step with overflow.}
We keep the unmatched part of the list for the next step of the
construction in Section~\ref{route122}.

Suppose the active source and target counts \(a_j,b_j\)
for each color obey \(a_j\le b_j+N/q\). Writing \(a'_j,b'_j\)
for the unmatched counts in Lemma~\ref{res:partial122}, we have
\[
 a'_j=\min(a'_j,b'_j)+(a_j-b_j)_+\le 2N/q .
\]
Compress the unmatched active sources with
\[
 a=\min(N,\lceil 2BN/q\rceil)\le3BN/q.
\]
Since \(q\le N\) and \(N/a\le q\), this uses at most
\(C_0 LBN/q\) overflow indices for an absolute \(C_0\).
The step routes all active sources. Include activity and
color in the vector, with zero at vacant destinations.
The size is
\(O(q^2N(v+(T+1)^4))\) since \(L\le 1+T\).
This procedure is deterministic and independent of the
vector width.

\paragraph*{\normalfont\itshape Redistribution in two coordinate groups.}
Write \(G=G_1'\times G_2'\) of orders
\(m_1=2^{\lfloor T/2\rfloor}\),
\(m_2=2^{T-\lfloor T/2\rfloor}\). In the first two
steps the target list at each site is the sorted list
of its current active binary digits and colors, including vacancies.
Sorting these short keys alone requires \(O(N(T+1)^3)\)
by Section \ref{code119}, padding with larger sentinels.

Use the local step with equal color counts to send the
long vectors to targets of their own color, storing
overflow permanently in a separate block. Thus occupied
positions of a color are contained in an interval of
length its original count, even if there are holes.

After step \(i\), shift ordinary position \(p\in[N]\)
by the element of \(G_i'\) numbered \(p\bmod m_i\)
in a fixed enumeration. This is a permutation and uses
a single fixed offset for each index. In any interval
of length \(a'\) at most \(a'/m_i+1\) positions have
a specified residue. Write \(n_i(g_1,g_2)\) for the
count of a fixed color after shift \(i\) and \(n_0\)
for its original count. Therefore
\begin{align*}
 n_1(g_1,g_2)&\le m_1^{-1}\sum_u n_0(u,g_2)+m_1,\\
 n_2(g_1,g_2)&\le m_2^{-1}\sum_v n_1(g_1,v)+m_2\\
 &\le (m_1m_2)^{-1}\sum_{u,v}n_0(u,v)+m_1+m_2\\
 &\le \pi+1+m_1+m_2\le\pi+N/q .
\end{align*}
Indeed the color bound in Section~\ref{route117} gives
\(\sum_{u,v}n_0(u,v)\le(\pi+1)m_1m_2\). Also \(m_2\le2m_1\), so
\[
 1+m_1+m_2\le4m_1\le8Bm_1\le N/q
\]
by \eqref{routenum122}. In the third step prescribe precisely
\(\pi\) targets per color,
in their ordinary positions. The local step now applies
once more. Here is an explicit simultaneous bound on the three
overflow blocks and the formula. With \(a\) the common
size bound chosen above, we have
\[
 D_*\le 8(2+\lfloor\log_2 q\rfloor)\le16L,\qquad
 3M\le 9\cdot 2^{16}LBN/q .
\]
Thus \(C=2^{28}\) in \eqref{routenum122} allows
three fixed disjoint intervals of length \(M\) in \(R\).
They are indexed by the local step, even if an earlier
one is empty. The first two intervals stay at the sites
where the respective overflows occur. No shift reads
an overflow position.

Put \(w=v+b_0+1\) for the transmitted word including
color and activity. Counting an elementary operation of fan-in at most
two as in Section \ref{code119}, the following upper
bounds count both internal binary digits and graph factors per site.
\[
\begin{array}{ll}
 \text{sorting the two lists of short keys}
      & 2^{12}N(T+1)^3\\
 \text{three matchings}
      & 3\cdot4q^2 N\, 32(w+1)\\
 \text{three compressions}
      & 3\cdot 64 D_* N(T+1+w)\\
 \text{output equalities, padding and constants}
      & 32 N(w+1).
\end{array}
\]
For each list pad to \(2^u\) records, \(u=\lceil\log_2 N\rceil\le T\),
using a sentinel digit ordered after the other keys.
By Section~\ref{code119} the depth is \(\sum_{i=1}^u i=u(u+1)/2\).
Even allowing one more level, there are at most \(N\) comparisons
per layer on at most \(2N\) records. For both lists the bound is
\[
 2N\frac{(T+1)(T+2)}2\,100(T+2)
 \le400N(T+1)^3<2^{12}N(T+1)^3 .
\]
In one matching round per source, at most \(2b_0+1\)
elementary operations compare keys (use true for an empty key),
four test or update availability, and \(4w\) switch
the word.

In compression, for each edge in a round
two running maxima at the right vertex and one
at the left suffice. Testing uniqueness, selecting,
accumulating and clearing activity together use at most
\(16D_*N\) elementary operations per round, counting one final
maximum per left vertex by summing its degrees.

The final indicators and unions require at most \(2wD_*N\).
All empty unions can use one common zero wire.
The last line includes comparison with the proposed
vector at all \(N+n_R\le2N\) indices, requiring zero
at each unused one. Shifts use only the offsets of
the references. Since \(L\le q\), \(w\le v+T+1\),
the sum is at most \(2^{28}q^2N(v+(T+1)^4)\).

Each source exits once, at overflow or at a final ordinary
target of its own color. Disjointness at every step and
bijectivity of both shifts prove injectivity. The free positions,
keys and singleton tests depend only on the original colors.
Thus a fixed coloring gives a single injection \(\psi\), with
\[
 (\psi_*x)_{\psi(i),a}=x_{i,a}\quad(i\in I,\ 1\le a\le v),
 \qquad (\psi_*x)_{j,a}=0\quad(j\notin\psi(I)).
\]
For \(v=0\) the same choices determine \(\psi\) before any
entries are copied. Each local operation is the same at every
site and uses no site auxiliary parameters.

Constrain its output by a ternary graph factor, and equate
the final outputs to the proposed transfer binary digit by binary digit.
Unique evaluation proves \eqref{route120} with the
same \(C\).
The bound covers \(v=0\) as well. In particular the
routing assumption of Section \ref{translate120} follows
from \eqref{routenum122}.

\section{Dyadic identities and the two cuts of a four-cycle}\label{topic39}
The conversion required in Section~\ref{loop118} uses two ways to separate
the four factors. A dyadic identity provides Laurent polynomials for both
cuts with a common choice of bounds.

\subsection{From paired positions to balanced plans}\label{plan123}
We balance the pairs in the local comparisons of Section~\ref{box121} while
preserving the terminal expression.

We derive the conversion from the representation. We give the latter explicitly because it is
also used with more than one copy of the input.

\subsubsection{The comparison with selectors}\label{sub123part1}
We express the choice among the terms of Section~\ref{box121} by a finite
auxiliary index.

Let \(P_*=(\text{truncation data},h,i,Q_*,c,\sigma)\).
A representation with \(k\) steps of \(f:X\to\mathcal R\)
has a finite set \(D_0\) of selector positions, a partial
tag map \(\tau:D_0\rightharpoonup[i,i+k)\times\{0,1\}\),
and functions \(V_\xi:X\to\mathcal R\) for \(\xi\in F^{D_0}\).
Write
\[
 n_\lambda(\xi)=\#\{d:\tau(d)=\lambda,\ \xi_d=1\}.
\]
The comparison requires for \(|J_*|\le Q_*,\ L:X^{J_*}\to\mathcal R_{<i},\ \sum_x|L(x)|_D\le2^c\),
\begin{equation}\label{tensor123}
 \begin{aligned}
 A&=\mathcal T_i\sum_x L(x)\prod_{t\in J_*}f(x_t),\\
 A'&=\mathcal T_{i+k}\sum_x L(x)
  \sum_{\substack{(\xi_t)_{t\in J_*}\\
       \forall\lambda:\ \sum_t n_\lambda(\xi_t)\le\sigma}}
                  \prod_{t\in J_*}V_{\xi_t}(x_t),\\
 \|A-A'\|_{\mathbb R/\mathbb Z}&\le 2k\,2^{-s}.
 \end{aligned}
\end{equation}
The cutoff on selectors is shared across the copies.

Let \(X\) be words of length
\(2^l\) indexed by a finite set \(I_0\).
In addition to \eqref{tensor123} require a finite set \(P_0\)
of pair indices with \(|D_0|,|P_0|\le n_*\).
There are two minimum numbers \(F_0,F_1\) of factors.
For mode \(e\in\{0,1\}\), any set of \(F_*\ge F_e\)
factors, and injective encodings of optional input and
pair indices of widths \(d_1,d_2\), with absence encoded
by zero, require the following. For
\[
 F_*u\le N_*,\quad q_0+d_1+d_2+\sigma'\le q_*,
 \qquad 2N_*,q_0\le2^{\sigma'},
\]
there are controls and position addresses depending on \(\xi\)
with joint graph size at most \(N_*q_*^{1020}\).
Each address consists of the two optional codes and one
binary digit distinguishing the second end of a pair. A position is
empty, reads an input, or reads one end of a pair.

For
admissible \(\xi\), meaning all \(n_\lambda(\xi)\le\sigma_1\),
the number of pair positions times \(G_*\) is at most \(M_*\).
For admissible \(\xi\) in mode zero and all \(\xi\)
in mode one, every input occurs once, each pair occurs
once at each end or is absent, and \(V_\xi\) equals the
product of copies of \(E\) summed over the pair words,
unused pair words and empty positions fixed to zero.

The controls, addresses and hence the representation may
depend on the choice of encodings and factor set.

\paragraph*{\normalfont\itshape Specialization to the chain.}
We apply this comparison at each position in the product of
Section~\ref{chain115}.

Take \(i=1,\ c=c_1,\ Q_*\ge1,\ k=k_0,\ \sigma_1=\sigma\)
and \(l=\ell+1\). Set
\[
 I_0=(G_{\ell+1}\times(Q\sqcup A))\times G_{T'},
 \qquad ((v,q),g')\longmapsto(\varepsilon(g',v),q).
\]
This identifies the word inputs with \(\widehat z\). Use
the representation of \(f(\widehat z)=U_*(z)\).
Assume
\begin{align*}
 F_0&\le B|J|2^T,\qquad n_*\le d_0 2^T,\qquad
 M_*\le G_* n_P2^T,\quad G_*\ge1,\\
 A_*&=d_0+k+n_P+n_A+B\{\pi+|J|(u+|U|+|W|)+1\},\\
 q_*&=q_0+10T,\qquad A_*q_*^{1030}\le x_*\le 2^T,\\
 |W|&\le2^T,\quad B\le2^{b_0},\quad b_0\le T,\quad T\ge10^8.
\end{align*}
Choose mode zero, the factor set \(G\times[B]\times J\),
\(N_*=A_*2^T,\ \sigma'=2T+1\).
The input code consists of two flags for ordinary and
auxiliary, followed by the \(2T\)-digit node name. For pairs
use a presence binary digit and a \(2T\)-digit index, possible since
\(n_*\le2^{2T}\). Thus
\(d_1+d_2+\sigma'=6T+4\le10T\).

Also \(F_*u\le N_*,\ 2N_*\le2^{2T+1}\), and
\(q_0\le q_*\le2^T\). Embed \(D_0\) in the selector
positions of \(\Gamma\). Goodness means zero off this
image and admissibility on it. Restriction then gives a
bijection onto the admissible selectors.

\paragraph*{\normalfont\itshape Balancing and reindexing.}
We reorder the pairs of Section~\ref{route117} so that their multiplicities
satisfy the prescribed bounds.

For each factor let its weight be the number of ordinary
positions. Sort factors by nonincreasing weight with ties
broken by original index. Assign them to the colors
cyclically, so each color receives exactly \(|J|2^T\)
factors. If \(a_0\ge\cdots\ge a_{F_*-1}\) are the weights,
the difference between the largest and smallest totals is
\[
 \sum_{j<F_*/B}(a_{jB}-a_{jB+B-1})
 \le a_0\le |W|
\]
for a nonempty list, by telescoping. For an empty list
all totals vanish. On good selectors the mean is
\(\pi2^T\), so all totals are at most \((\pi+1)2^T\).
This permutation preserves the product defining \(V_\xi\).

Sort the pair occurrences by index and end. On good
selectors they occur in consecutive pairs and their total
number is at most \(n_P2^T\). Give the \(j\)-th pair the
\(j\)-th available position in \(G\times P\), keeping the
end binary digit. Invert the sorting switches to attach the new
names to the original positions.

Ordinary and auxiliary
addresses are already node names. This yields a partial
injection with exactly the prescribed usage. The assignment
of old used pair words to new used pair words, extended
by zeros elsewhere, is bijective in both directions. Thus
the value in Section \ref{route117} is \(V_\xi(\widehat z)\).

For the graph bound use the sorting procedure of Section
\ref{code119}. We detail the sizes to account for possibly
long strips of positions. There are at most \(N_*\) positions,
\(N_*\) control binary digits and \(N_*\) external and pair
positions counted as \((|Q|+n_A+n_P)2^T\).

If
\(|U|+|W|=0\) all factor strips have identical empty data,
so the factor permutation can be omitted. Otherwise
\(F_*\le N_*\). Counting weights takes at most \(10(T+1)\)
elementary operations per position by successive additions. In the factor
sort the strip width including weight and index is at most
\(10(T+1)(1+|U|+|W|)\), and
\(F_*(1+|U|+|W|)\le2N_*\).

For the pair sort place all nonpair positions last, so the
new pair index is the sorted position divided by two,
rounded down. For the node outputs sort the used position
names with a list of all nodes, ordering each node before
the position with the same name.

Read presence and color from the
next record if the name agrees, and undo the switches.
Unused records are distinguished by flags. Arbitrary
values on bad selectors can be set to zero at the end.
Each of these last sorts uses at most \(3N_*\) records
of width at most \(20(T+1)\).

A sort padded to a power
of two has at most \((2T+4)^2\) layers. At most twenty
elementary operations per binary digit per layer suffice for comparison and both
directions of switching. Goodness uses counts grouped by
the fixed tags, comparing with \(\min(\sigma,|D_0|)\),
and one zero test per unused selector position.

Altogether \(10^7N_*(T+1)^4\) additional elementary operations and binary digits
suffice, including storage of the proposed original graph
outputs and multiplication by the final indicator. The graph formula for the
controls and positions may be signed. Sum over its internal
binary digits first, leaving only the unique correct output.
Consequently the graph size is at most
\[
 N_*q_*^{1020}+10^7N_*(T+1)^4\le x_*2^T .
\]
Finally use \eqref{tensor123} on a singleton, transporting
the test by \(z\leftrightarrow\widehat z\). This preserves
its norm sum and variable range. The bijection on selectors
and equality of values give exactly \eqref{conv118}.

\subsection{Three Laurent polynomials from a dyadic identity}\label{dy124}
We turn each dyadic identity of Section~\ref{dyad111} into three Laurent
polynomials, separating the two error terms.

We now use \eqref{cycle111} and \eqref{perm111}.
Write \(p=(e,b,\zeta,m)\) with nonnegative entries and
\(b,\zeta\in\mathbb Z\). The precisions \(C,C'\) and block
lengths \(n,w\) are positive integers.
A representation of a condition
\(I\) at index \(i\) consists of \(U,S,Z\) in
\(\mathcal R_{[i,i+1)}\) satisfying
\begin{equation}\label{triple124}
 \begin{gathered}
 \operatorname{ev}(U+S+Z)=[I],\qquad
 |\operatorname{ev} S|\le 2^{-e},\qquad
 \operatorname{ev} S\in2^{-b}\mathbb Z,\quad
 \operatorname{ev} Z\in2^\zeta\mathbb Z,\\
 \max(|U|_D,|S|_D,|Z|_D)\le2^m .
 \end{gathered}
\end{equation}
The smallness requirement
concerns evaluation and the norm requirement concerns
the polynomial before evaluation.

Use \eqref{int111} with
\(L=(C+\beta_0)n,\ H=C'n,\ A=Cn,\ z_0=\beta_0 n\),
\(Z_0=z_0\). Here \(\beta_0=5\) for \eqref{cycle111}
and \(\beta_0=b_0\) of Section \ref{cut112} for
\eqref{perm111}. Both integers \(E,Z\) there have
absolute value at most \(2^{z_0}\), the first by
\(L-A=z_0\). Write them in binary with the overall
sign on every digit, denoting the digits by \(e_j,z_j\)
for \(0\le j\le z_0\). At a single input use the letters
\[
 \begin{array}{c|ccccc}
  \text{type}&M_a&I&P_j&Q_j&N_j\\ \hline
  \text{value}&t_a X_i^{-h_a}&[I]&
       e_j X_i^{L-j}& z_j X_i^{-H-j}&-e_j X_i^{L-j}.
 \end{array}
\]
Each exponent has absolute value at most
\(D_0=(C+C'+\beta_0)n\). At evaluation, writing \(P,Q,N,M\)
for sums over the corresponding letters, we have
\[
 I=M+P+Q,\qquad I-P=M+Q=I+N,\qquad |P|\le2^{-Cn}.
\]

\paragraph*{\normalfont\itshape Selection on a list of blocks.}
We apply the integer identity of Section~\ref{dyad111} separately to the
selected blocks.

For \(d\) independent inputs and integer \(\kappa\ge0\)
sum products of one letter per input under the following
restrictions. Counts refer to types irrespective of digit.
\[
 \begin{array}{c|c|l}
 &\text{allowed letters}&\text{counts}\\ \hline
 U&M,P,Q&\#P\le\kappa,\ \#Q\le\kappa\\
 S&I,P,N&\#P>\kappa\\
 Z&M,P,Q&\#P\le\kappa,\ \#Q>\kappa
 \end{array}
\]
The evaluation of their sum is the product of the \(d\)
indicators. Indeed expand \(\prod_b(P_b+(I_b-P_b))\)
by the subset choosing \(P\). For subsets of size at most
\(\kappa\) expand the complement by \(M+Q\), and for
larger subsets by \(I+N\). These are identities after
evaluation. The latter expansion gives
\[
 |\operatorname{ev} S|\le 2^d 2^d 2^{-Cn\kappa}
\]
by counting subsets and using \(|I-P|\le2\).
Every letter evaluates in \(2^{-L}\mathbb Z\) and every
\(Q\) letter in \(2^H\mathbb Z\). Hence
\[
 \operatorname{ev} S\in2^{-Ld}\mathbb Z,\qquad
 \operatorname{ev} Z\in2^{H\kappa-Ld}\mathbb Z .
\]
These statements include \(d=0\). For \(D\ge D_0\),
each letter has norm at most \(2^{1+\lambda n}\) if
\(\lambda n\) bounds the total edge length of a contraction.
When the alphabet has size \(\le2^a\), each of the three
norms is bounded by \(2^{d(a+1+\lambda n)}\) by the
triangle inequality. In particular we may use any
nonnegative parameters satisfying
\begin{equation}\label{params124}
 e+2d\le Cn\kappa,\quad b\ge Ld,\quad
 \zeta+Ld\le H\kappa,\quad m\ge d(a+1+\lambda n).
\end{equation}
The restriction on \(U\) leaves at most \(2\kappa\)
blocks with a digit in place of a contraction. This is
the reason for retaining both signs of the small digits.

\subsection{The four-cycle table and the two cuts}\label{cross125}
We specialize Section~\ref{dy124} to the four-cycle and compute the two
relevant factorizations.

\begin{inputclaim}[A common table for the four-cycle]\label{res:cycle125}
Fix \(x\ge1\). Take \(\rho=6(x+1)\) in
\eqref{cycle111} and set \(\beta_0=5\).
There are constants \(n_0,K\) depending only on \(x\)
such that for
\[
 C\ge1,\quad C'\ge32(x+1)(C+\beta_0),\qquad
 n\ge n_0(C+C')^3
\]
one table of arity \(8n+8\) with exponent bound
\(D_0=(C+C'+\beta_0)n\) works for every
\(n\mid w,\ w\ge48n,\ 0\le x'\le x\).
Use the table at the variable \(i\), and \(D\ge D_0\).
Put \(s_w=Kw(1+\lfloor\log_2 w\rfloor)^3\).
For \(X_v\in F^{[x']\times[w]}\), \(v=0,1,2,3\), we
obtain \eqref{triple124} for \(X_0=X_2,\ X_1=X_3\) with
\begin{equation}\label{cycle125}
 p=\big(\lfloor Cw/32\rfloor,(C+\beta_0)xw,
               \lfloor C'w/32\rfloor,s_w\big).
\end{equation}
The variables \(X_v\) here denote inputs, distinct from
the Laurent indeterminates. The two errors have ordinary
formula size at most \(s_w\). The main term has the form
\begin{equation}\label{main125}
 U=\sum_{c=0}^{x'}\sum_{\theta\in F^w}
    \sum_{u_{01},u_{23},u_{03},u_{12}}
    \prod_{v=0}^3 A_{cv}(\theta,X_v,u_{e(v)},u_{f(v)}).
\end{equation}
Here \(e(v)\) is the incident edge among \(01,23\),
and \(f(v)\) the one among \(03,12\). Each \(u\)
consists of \(x'+1\) words of \(w\) binary digits. The first
two edges use only positions \(<c\), the other two only
positions \(\ge c\), all remaining binary digits being forced to
zero at each incident vertex. Each \(A_{cv}\) has size
at most \(s_w\) and norm at most \(2^{2s_w}\).
A nonzero factor determines \(c\) from \(\theta\) alone.
\end{inputclaim}
\begin{proof}
Put \(m_0=w/n,\ d=x'm_0,\ b_*=\lfloor n/\rho\rfloor\).
By exponential growth we may increase \(n_0\) so that
\[
 b_*\ge11,\qquad 1+3(\beta_0 n+1)\le3\cdot2^{b_*}.
\]
Use \(a=b_*+2\) digits per letter in Section~\ref{dy124} and set
\(\kappa=\lfloor m_0/12\rfloor\). Then
\[
 64d\le w,\quad da\le w/3,\quad
 w/16\le n\kappa\le w/12,\qquad da+8n\kappa\le w .
\]
Indeed
\[
 n\ge 6(x+1)b_*,\qquad a\le2b_*,\qquad m_0/12-1\ge m_0/16.
\]
With \(L=(C+\beta_0)n,\ H=C'n\) we obtain
\[
 \begin{aligned}
 Cn\kappa-2d&\ge Cw/16-w/32\ge Cw/32,\\
 Ld&\le(C+\beta_0)xw\le C'w/32,\\
 H\kappa-Ld&\ge C'w/16-C'w/32=C'w/32 .
 \end{aligned}
\]
These are the first three bounds of \eqref{params124} for \eqref{cycle125}.
The fourth holds with \(\lambda=2\) on increasing \(K\).
Divide each \(X_v\) into \(d\) consecutive \(n\)-digit
blocks and use Section \ref{dy124}.

\paragraph{Table entries.}
We describe a single signed monomial table by disjoint
modes. In each contraction letter \(M_j\), choose the
edge lengths \(p_j,p_j,n-p_j,n-p_j\) and the vertex
signs from \eqref{cycle111}. At a vertex the arguments are the
letter code, vertex index, local \(n\)-digit block and two incident
strings of \(n\) binary digits, extended by zeros beyond their lengths.
The value is the vertex sign, with exponent \(-h_j\) at vertex
zero and zero elsewhere. For a digit use the code and all four
\(n\)-digit blocks to obtain the sign and exponent of
Section \ref{dy124}. For the indicator use the product of the
two equality indicators with exponent zero.

Further entries specify the type of each code and, for \(t<n\),
whether \(t<p_j\). For a proposed digit \(b\) and prescribed
value \(b_0\) the entry is \([b=b_0]\) with exponent zero.
For a contraction code \(M_j\) put \(q_j(t)=[t<p_j]\).
The marks for the two kinds of edges are
\[
 q_j(t),\qquad 1-q_j(n-1-t)=[t<n-p_j]\qquad(0\le t<n).
\]
For every other valid code set both marks to zero by the type
test. The formulas apply also for \(p_j=0,n\).
Reject unused codes.

These modes
fit by using four mode binary digits, two vertex binary digits, \(a\) code
binary digits, at most \(4n\) data binary digits and an \(n\)-digit position
field with one answer binary digit. All ignored arguments may be
fixed at zero. Thus the table has the asserted arity
and depends on neither \(w\) nor \(x'\). These conditions
determine the auxiliary digits uniquely even when a vertex
sign vanishes.

\paragraph{The two errors.}
Sum over the codes, using the type checks and counters
to enforce the corresponding case of Section \ref{dy124}.
For \(I,P,Q,N\) use the full input table. For each
\(M_j\) sum over four \(n\)-digit strings, forcing the
unused binary digits to zero and multiplying the four vertex
answers.

At other types force these strings to zero.
Use the control of each table factor to enable just
the required evaluations. Thus each error is computed with
its specified multiplicity.

\paragraph{The main term.}
Place all \(d\) codes in \(\theta\), then the four input
blocks for each digit position in increasing order,
padding the unused portion by zeros. There is space by
\(da+8n\kappa\le w\). Each vertex checks its own block
against the stored component at every digit position.

At vertex zero apply the digit table on the stored data,
using \(1\) at the other vertices. Hence a fixed allowed
code sequence at the given input permits only one
\(\theta\). At all vertices check the counts and let
\(P_*\) be the sum of \(p_j\) over contraction positions.

Set \(c=\lceil P_*/w\rceil\). The total lengths needed
on an edge of each kind are
\[
 P_*\le cw,\qquad
 n\#\{M\}-P_*\le x'w-P_*\le (x'+1-c)w .
\]
Concatenate the edge strings in block order, starting
at binary digit zero on the first two edges and binary digit \(cw\) on
the other two. Require zero elsewhere. Both endpoints
use the same extraction because the codes are common.
Summation over these padded arrays is bijective with
summation over the individual contraction strings.
This proves \eqref{main125}, including the asserted
support and uniqueness in \(c\).

\paragraph{Size.}
For explicit implementation of each variable-length
extraction, mark the needed positions in the padded
block list by the length indicators. Stably move marked
positions to the front by sorting on the mark and
original index. Route the successive binary digits of the supplied
packed string to those positions by undoing the switches,
filling the rest with zero.

Test the unused tail of the
supplied string for zero by the sorted marks, padding
both lists to the same length. The same operation
unpacks the digit data. At fixed \(c\) the start offset
is constant. The number \(P_*\) and type counts are sums
of at most \(O_x(w)\) binary digits, so comparison with the two
endpoints for \(c\) requires \(O_x(w\log(2w))\) elementary operations or
less, with the separate test \(P_*=0\) for \(c=0\).

There are \(O_x(w)\) table evaluations and at most a fixed
number of sorts of \(O_x(w)\) records of \(O_x(\log(2w))\)
binary digits. Section \ref{code119} bounds both binary digits and factors
by \(s_w\) for some \(K\) depending only on \(x\).
For any such formula at most \(2^{s_w}\) assignments
each contribute norm at most \(2^{s_w}\), since a
single factor has norm at most two. This proves the
individual norm estimates.
\end{proof}

\paragraph*{\normalfont\itshape Specialization to four words at each vertex.}
We identify the words that must be shared across each cut in the four-cycle
of Section~\ref{dyad111}.

Use \(x'=4\) with \(x\ge4\). Group \(c=0,1\) into \(U_0\)
and \(c=2,3,4\) into \(U_1\). For the cuts
\[
 03\mid21,\qquad 01\mid23
\]
respectively, the number of shared \(w\)-digit words in
a factorization of each polynomial is bounded by
\[
 \begin{array}{c|rrrr}
 &U_0&U_1&S&Z\\\hline
 03\mid21&3&8&8&8\\
 01\mid23&8&7&8&8 .
 \end{array}
\]
Indeed in the first entry share \(\theta\) and the
first word of each of \(u_{01},u_{23}\). In the second
case for \(U_1\) share \(\theta\) and the last three
words of each of \(u_{03},u_{12}\). The unused words
are forced to zero. Edges internal to a side are summed
on that side.

Each side may sum over \(c\) in its group,
since distinct choices cannot contribute together by
the uniqueness property of \(\theta\). In every entry
marked eight, use the eight input words of the first
side as shared variables, with equality on that side
and the full computation on the other.

To compute a
group use one selector for \(c\), reject unused codes
and condition the formulas as in Section \ref{loop118},
multiplying the old table control by the selector.
Force unused auxiliaries
to zero. The size is \(O(s_w+w)\) for every side, hence
can be absorbed by enlarging \(K\), and the corresponding
norm is at most two to twice the enlarged size.
This gives the required formula with main term \(U_0+U_1\).

\subsection{The permutation table and a common choice of bounds}\label{perm126}
We treat the permutation identity of Section~\ref{dyad111} with the same
bounds as the four-cycle identity of Section~\ref{cross125}.

Fix \(V=F^k\), \(d\) generators, \(\beta\) and edge
multiplicity parameter \(l_0\) as in \eqref{perm111}.
In particular \((l_0+1)d\le6\beta\) for the choice
there. Constants in this subsection may depend
on this fixed graph, but are uniform in translations
\(\pi(v)=v+q\) and the two precisions.

\begin{inputclaim}[A common table for a permutation]\label{res:permutation126}
There are integers \(K_2,n_2\ge1\) such that if
\[
 C\ge1,\quad C'\ge K_2(C+b_0),\quad n\ge n_2(C+C')^3,
 \quad n\mid w,\quad w\ge K_2 n ,
\]
one table on \(K_2 n\) binary digits of exponent bound
\((C+C'+b_0)n\) gives \eqref{triple124} for
\[
 I=\{\forall v,\ X_{v,1}=X_{v+q,0}\},
 \qquad X_{v,j}\in F^{[\beta]\times[w]},
\]
with parameters
\begin{equation}\label{perm126eq}
 (\lfloor Cw/K_2\rfloor,(C+b_0)w,\lfloor C'w/K_2\rfloor,
       s_w),\qquad s_w=K_2w(1+\lfloor\log_2 w\rfloor)^3 .
\end{equation}
Each polynomial is a sum over strings on the directed
edges of a product of local factors, each reading its
two input arrays and all incident strings. Each edge
carries \(l_0+1\) words of \(w\) binary digits for \(U\) and
\(2\beta|V|\) words for each of \(S,Z\). The local
factors have ordinary size at most \(s_w\), involve
only \(X_i\) as Laurent variable, and have norm at
most \(2^{2s_w}\) for \(D\ge(C+C'+b_0)n\).
\end{inputclaim}
\begin{proof}
Write \(m_0=w/n,\ c_0=2\beta|V|\).
Use \(m_0\) blocks in Section \ref{dy124}, one
\(n\)-digit segment of every input word per block.
As \(C+C'\le n^{1/3}\), for \(n\ge n_2\) sufficiently large,
\[
 (C+C'+b_0)n+1+3(b_0n+1)
 \le n^{4/3}+4b_0n+4\le2^{\lfloor n/4\rfloor}.
\]
Take
\(a=\lfloor n/4\rfloor,\ \kappa=\lfloor m_0/(4c_0)\rfloor\).
For \(K_2\ge16c_0,\ n\ge 2K_2\), we have
\[
 \kappa\ge m_0/(8c_0)\ge2m_0/K_2,\qquad
 m_0a+2\kappa c_0 n\le3w/4 .
\]
Thus \(Cw/K_2+2m_0\le Cn\kappa\), and
\(C'w/K_2+(C+b_0)w\le C'n\kappa\).
The norm estimate of Section \ref{dy124} uses
\(\lambda=l_0d|V|\) and fits in \eqref{perm126eq}
on increasing \(K_2\).

For \(U\) copy onto one word on every edge the same
sequence of codes followed by the full input of the
exceptional blocks (types \(P,Q\)), in order, padded
with zeros. There is space by the last inequality.
Impose equality of all incident copies at every vertex.

Since the generators span \(V\), they define a connected
undirected graph. Hence these conditions leave one common
word. Every vertex checks its own input components of the
exceptional blocks. Each of the other \(l_0\) words per
edge supplies successive \(n\)-digit segments for the
contractions.

Require the segments at exceptional blocks
to vanish. For ordinary blocks use the incident segments
in the sign tables of \eqref{perm111}. Put the monomial
\(X_i^{-h_j}\) of a contraction letter at vertex zero.
For exceptional blocks use the full digit table there,
and \(1\) elsewhere.

Local type checks enforce the
counts of Section \ref{dy124} at every vertex. As in
Section \ref{cross125}, for fixed letters the common
word has exactly one allowed value. The remaining
summation is precisely the product of the contractions.

For \(S,Z\) use the \(c_0\) words on each edge to
copy the entire input, with the same equality and local
input checks. At vertex zero compute the required error
sum on this full input. In detail, sum over codes with
the indicated counts, and over all edge segments for
contraction blocks, setting unused segments to zero.

A contraction uses the product of all vertex factors,
with the exponent inserted only once. Every other letter
uses its full input table. All other vertices contribute
just their checks. Equality on a loop means that the
incoming and outgoing arguments read the very same
summation variable.

At the beginning of each argument list put
its mode, the translation and, when needed, the vertex.
It reads at most \(a\) code binary digits and either \(c_0n\)
full input binary digits or \((2\beta+2dl_0)n\) binary digits of local
input and edge data.

Include the validity and type
conditions on proposed digits as in Section \ref{cross125}.
The table arity is at most a constant times \(n\), and
the exponent bound follows from Section \ref{dy124}.
Fixed coordinates can be ignored to pad the arity.
Extracting packed data by the sorting procedure in
Section \ref{cross125}, checking counts, comparing
arrays and evaluating the tables require at most a graph
dependent constant times \(w(1+\lfloor\log_2 w\rfloor)^3\).

Indeed each block uses \(O_{V,d,\beta,l_0}(n)\) binary digits
and evaluations before extraction, and the extracted list
has \(O_{V,d,\beta,l_0}(w)\) entries. These constants
are independent of \(K_2\) since padded arguments need
no new binary digits. Choose \(K_2\) to cover all the bounds,
then \(n_2\ge2K_2\). The individual norm estimate follows
from the assignment count as in Section \ref{cross125}.
\end{proof}

\subsubsection{Simultaneous extension of a table family}\label{sub126part1}
Use \(x=4\) in Section \ref{cross125}, with size constant
\(K_1\) enlarged to cover the cut factorizations.
Choose \(K\) at least
\[
 \max\{160(1+\beta_0),K_1,32,K_2(1+b_0),16+K_2\},
 \qquad \beta_0=5 .
\]
Take \(n_0\) at least both thresholds. If
\[
 C\ge1,\quad C'\ge KC,\quad n\ge n_0(C+C')^3,
 \quad n\mid w,\quad Kn\le w,\quad K(C+C')n\le D_1,
\]
both constructions apply, with exponent bounds \(\le D_1\)
and combined arity at most \(8n+8+K_2n\le Kn\).
Indeed \(C+b\le(1+b)C\) for any \(b\ge0\).
For both we can use
\begin{equation}\label{common126}
 p=(\lfloor Cw/K\rfloor,KCw,\lfloor C'w/K\rfloor,
       Kw(1+\lfloor\log_2 w\rfloor)^3).
\end{equation}
The first and third entries have only decreased, the
second and fourth only increased.

Given tables of arity \(a_0\) bounded by \(D_1\) on
\([0,i_0)\), and an interval \([i_0,i_0+t)\), extend the
arity to \(a_0+Kn\). Keep each old table on its original
coordinates and add the two new tables at every index
of the interval, on disjoint segments of the new arguments.

Each ignores all other coordinates. This adds \(2t\)
tables and preserves every old factor by projection.
For a family of arity \(a_0\) with \(v\) tables the count
of syntactic factor types in Section \ref{arrays116} is
\[
 3^8+v\,4^{a_0+1},
\]
since there are four unary binary digit maps, one on each argument
and one on the control. In particular the empty family
has \(6561\) types.

\subsection{Selection at a new variable}\label{select127}
We apply the Laurent decomposition of Section~\ref{dy124} at a new variable
while retaining both rank bounds of Section~\ref{laur114}.

Here we prove the steps passing
from \eqref{triple124} to \eqref{tensor123} and
\eqref{cell114}. Say that the truncation data are flat on \([i,j)\)
at height \(h\) when
\[
 i\ge1,\qquad H_{i-1}\le h,\qquad H_t=h\quad (i\le t<j).
\]
For \(A\in\mathcal R_{<i}\) flatness implies
\(\mathcal T_i A=\mathcal T_j A\), because every new
partial sum equals the previous final sum. Also
\[
 2^{\lfloor h\rfloor}\mathcal T_i A\in\mathbb Z,\qquad
 |\mathcal T_i A|\le |A|_D
\]
by the lower and upper conditions on that final sum.

\paragraph*{\normalfont\itshape A single replacement.}
We track the exponents that enter the truncation of Section~\ref{laur114}
when one factor is changed.

\begin{lemma}[A single replacement under truncation]\label{res:step127}
Suppose \(i\ge1,\ H_{i-1}\le h\le H_i\), and let
\(L_y\in\mathcal R_{<i},\ \sum_y|L_y|_D\le2^c\).
At each \(y\) take at most \(u\) conditions with
representations \(g_{yt}=(U_{yt},S_{yt},Z_{yt})\)
of parameters \(p=(e,b,\zeta,m)\) at \(i\).
Use the conditions
\begin{equation}\label{ineq127}
 c+u(m+2)+s\le h,\qquad h+2u\le e\sigma,\qquad
 h+bu\le\zeta\sigma .
\end{equation}
For a choice \(\omega\) of one component per condition
write \(\omega\in\mathcal A_\sigma\) when each of \(S,Z\)
is chosen at most \(\sigma\) times. Then
\begin{equation}\label{step127}
 \left\|\mathcal T_i\sum_y L_y\prod_t[I_{yt}]
 -\mathcal T_{i+1}\sum_y L_y
       \sum_{\omega\in\mathcal A_\sigma}
              \prod_t g_{yt,\omega_t}\right\|_{\mathbb R/\mathbb Z}
 \le 2\,2^{-s}.
\end{equation}
\end{lemma}
\begin{proof}
At level \(i\) evaluation of the new variable gives the multipliers
\[
 l_y=\mathcal T_i L_y\in2^{-\lfloor h\rfloor}\mathbb Z,\qquad \sum_y|l_y|\le2^c .
\]
First remove \emph{all} choices with more than \(\sigma\)
small factors. For a fixed set of small positions sum
over the other choices before taking absolute values.
The factor there is \([I_{yt}]-\operatorname{ev}S_{yt}\),
of magnitude at most two. Hence the size is bounded by
\[
 2^c 2^u 2^u 2^{-e\sigma}\le2^{c-h}\le2^{-s}.
\]
Among the remaining choices discard those with more
than \(\sigma\) divisible factors. Since
\(\operatorname{ev}U=[I]-\operatorname{ev}S-\operatorname{ev}Z
\in2^{-b}\mathbb Z\), a term with \(r>\sigma\) divisible
factors, including its multiplier \(l_y\), belongs to
\[
 2^{\zeta r-b(n_y-r)-\lfloor h\rfloor}\mathbb Z
 \subseteq\mathbb Z,\qquad n_y=\#\{t\text{ at }y\}.
\]
Indeed the exponent is an integer at least
\(\zeta\sigma-bu-h\ge0\). The polynomial now retained has
norm at most \(2^c 3^u2^{um}\le2^{c+u(m+2)}\). By
\eqref{trunc114} the last change of level contributes at most
\(2^{-s}\) modulo one. This proves \eqref{step127}.
\end{proof}

For an array of weighted products of conditions, take
\(y\) to include the indices \(z,t,t'\) of a test in
Section \ref{laur114} and all internal summation indices.
Multiply the test by the corresponding old weight.
If the sum of weight norms over internal indices is
at most \(2^{m_0}\) pointwise and the weights belong to
\(\mathcal R_{<i}\), use \(c+m_0\) in \eqref{ineq127}.

This gives \eqref{cell114} with \(k=1\) and correction
zero. In particular it gives that comparison for \emph{every}
choice of the height parameter in \eqref{cell114}. Indeed,
denote that parameter by \(h_0\), retaining \(h\) for the
ceiling in \eqref{ineq127}. For the zero correction the
required two bounds reduce to
\[
 0\le\rho(h_0,i+1)a|T|/2^\Delta,\qquad 0\le2^{h_0+1}.
\]
Neither the retained polynomial nor the estimate of its
error uses \(h_0\). Thus one may use \(h_0=h\) of Section~\ref{box121} for the rank estimate even when the truncation ceiling is larger.
Likewise an exact substitution preserving evaluation
in \(X_i\) as in Section \ref{laur114}, producing entries
in \(\mathcal R_{<i+1}\) of norm at most \(2^m\),
gives this comparison for \(c+m+s\le H_i\) directly
by \eqref{trunc114}.

\paragraph*{\normalfont\itshape Appending selector binary digits.}
Start \eqref{tensor123} (Section~\ref{sub123part1}) with \(k=0\), no
selectors and \(V=f\).

Suppose it holds after \(k\) steps and write
\(j=i+k\). Assume flatness on \([i,j+1)\) at height \(h\).
Suppose the current functions are
\[
 V_\xi(x)=\sum_a M(\xi,x,a)\prod_{t\in J}[I(\xi,x,a,t)],
 \quad
 M\in\mathcal R_{<j},\quad
 \sum_{\xi,a}|M(\xi,x,a)|_D\le 2^{m_0}.
\]
Use representations at \(j\) for the conditions, each
component itself expressed as a sum over extra binary digits.
Specifically let \(g'(\xi,x,a,t,b)\) have two distinguished
binary digits of \(b\) coding \(U,S,Z\) by \(00,10,01\) respectively,
with \(11\) giving zero. Summation over the other binary digits
at each fixed code must give that component.

Append one
set of these binary digits per \(t\), with the two distinguished
binary digits tagged \((j,0),(j,1)\), the others untagged.
The new functions are
\[
 V'_{(\xi,(b_t))}(x)=
        \sum_a M(\xi,x,a)\prod_{t\in J}g'(\xi,x,a,t,b_t).
\]
Use \eqref{ineq127} with \(c\) replaced by \(c+Q_*m_0\)
and \(u=Q_*|J|\), or a larger upper bound.
Indeed expand the second expression in \eqref{tensor123}
over all old selectors and \(a\)'s for the copies.
The old cutoff indicator times \(L\prod M\) has norm
sum at most \(2^{c+Q_*m_0}\) by separate summation in
each copy.

The tests at the new tags are precisely the
two bounds on the numbers of \(S,Z\) in \eqref{step127} of Lemma~\ref{res:step127}
over \emph{all} copies. Older tags have first index
strictly below \(j\). Distributing the component sums
thus gives exactly the new right side of \eqref{tensor123}.

The error increases by at most \(2\,2^{-s}\). An unused
step may also be appended if all the current entries
belong to \(\mathcal R_{<j}\), by flatness.

\subsubsection{Replacement of a fixed product inside a cell}\label{fixedproduct127}
We collect the changes of all factors belonging to one cell of
Section~\ref{chain115}.

Conversely fix a single finite index set \(J_*\) with
\(|J_*|\le Q_*\). For \(d=(z,t,t')\) and an internal
index \(y\in Y\), take \(r(d,y)\in X^{J_*}\) and
\(M(d,y)\in\mathcal R_{<i}\), with
\(\sum_y|M(d,y)|_D\le 2^{m_0}\) for each \(d\).
Write
\[
 \Phi(x)=\prod_{a\in J_*}f(x_a),\qquad
 \Phi'(x)=\sum_{\substack{\xi\in(F^{D_0})^{J_*}\\
     \forall\lambda:\ \sum_a n_\lambda(\xi_a)\le\sigma}}
                  \prod_{a\in J_*}V_{\xi_a}(x_a).
\]
Then for \(c'+m_0\le c\) we have
\[
 \sum_y M(d,y)\Phi(r(d,y))
 \Longrightarrow_{i,k,c'}
 \sum_y M(d,y)\Phi'(r(d,y)).
\]
Indeed fix the two outer indices of a test \(L\) and suppress
them. The polynomial
\[
 L_*(x)=\sum_{d,y:\ r(d,y)=x} L(d)M(d,y)
\]
belongs to \(\mathcal R_{<i}\) and satisfies
\[
 \sum_x|L_*(x)|_D
 \le\sum_d |L(d)|_D\sum_y|M(d,y)|_D
 \le 2^{c'+m_0}\le 2^c.
\]
Apply \eqref{tensor123} once to \(L_*\). Expanding both
sides yields exactly the two tested entries in \eqref{cell114}.
Thus the correction matrix can be taken to be zero.
In particular no error factor depending on \(|Y|\) occurs.
This is the replacement rule.

\paragraph*{\normalfont\itshape Deletion using the two factorizations.}
We bound the discarded terms separately in the two arrangements of
Section~\ref{laur114}.

\begin{lemma}[Deletion by two factorizations]\label{res:deletion127}
Suppose \(\Phi=\Phi'+E_1+E_2\), all three terms on the
right in \(\mathcal R_{<i}\), the truncation data flat at \(h\)
on \([i,i+1)\), and \(|E_j|_D\le2^{m_0}\),
\(c+m_0\le h\). Assume factorizations of length at most
\(|T|/2^\Delta\) for
\[
 E_1:\ t\mid(z,t'),\qquad E_2:\ (z,t)\mid t' .
\]
Then \(\Phi\Longrightarrow_{i,1,c}\Phi'\).
\end{lemma}
\begin{proof}
The matrix \(LE_1\) has a factorization of length
at most \(a|T|/2^\Delta\) by multiplying the first
factorizations of \(L,E_1\) and summing separately over
\(t\) and \((z,t')\). For \(LE_2\) use the second
factorizations and sum separately over \((z,t)\)
and \(t'\). Either resulting matrix \(A\) has entry
norms at most \(2^h\), so its exponents lie in
\([-Dh,Dh]^i\). Put \(b=\lfloor Dh\rfloor\),
\(E=\{1,\ldots,2b+1\}\). Integrality of the exponents gives
\(|\alpha_t|\le b\), and \(|E|^i\le(2Dh+1)^i\).
For each \(u\in E^i\) put
\[
 B_u(X)=\prod_{t<i}
 \left(\frac{u_t}{X_t}\right)^b
 \prod_{t<i}\prod_{\substack{v\in E\\v\ne u_t}}
              \frac{X_t-v}{u_t-v}.
\]
Multiplying the proposed identity \(A=\sum_u B_u(X)A(u)\)
by \(\prod_{t<i} X_t^b\) gives ordinary interpolation in
each variable of degree at most \(2b\), entry by entry.
Extend \(\mathcal T_i\) to rational coefficients by the same
finite sum. Thus
\[
 \mathcal T_i A=\sum_{u\in E^i}(\mathcal T_i B_u)\,A(u).
\]
The scalar coefficients are common to the entire matrix.
To evaluate a factorization of \(A\), set variables outside
the first \(i\) equal to one and those inside equal to \(u_t\).
All values are nonzero on the variables, so this defines a
ring map even for negative exponents. Each \(A(u)\) therefore
has rank at most \(a|T|/2^\Delta\), irrespective of the
exponents in its individual factors. Subadditivity of rank
and the original entry norm estimate give
\[
 \operatorname{rank}_{\mathbb Q}\mathcal T_i A
 \le (2Dh+1)^i a|T|/2^\Delta,\qquad
 \|\mathcal T_i A\|_\infty\le2^h .
\]
Take as correction \(\mathcal T_i(LE_1)+\mathcal T_i(LE_2)\).
The rank and entry bounds add. Flatness gives
\(\mathcal T_i(L\Phi')=\mathcal T_{i+1}(L\Phi')\), as required.
\end{proof}

\subsection{A common factor for local sums over words}\label{pack128}
We collect local summands with a common factor so that the operation of
Section~\ref{select127} can be applied simultaneously.

We give the construction.
Here \(l\) is the word dimension and \(w=2^l\).
Fix a finite list \(\mathcal B\) of functions of at most
\(r_0-1\) words, \(r_0\ge1\), with distinct nonzero
\(b_*\)-binary digit names. Embed the argument set of each
function into \([r_0]\).

Assume each has ordinary size
\(s_0\ge w\) over tables bounded by \(D_1\) on \([0,i')\).
In particular each value has norm \(\le2^{2s_0}\) at
\(D\ge D_1\) and belongs to \(\mathcal R_{<i'}\).

\paragraph*{\normalfont\itshape The factor.}
We define the common multiplier used in the replacement of
Section~\ref{select127}.

Choose \(J\le M,\ \gamma\ge1\). Give \(E\) one group
for each \((j,p)\), \(0\le j\le J,\ 0\le p<2^{M-j}\).
A group has \(2^j\) external word positions and \(2^j\gamma\)
operation positions. Each position has a \(J\)-digit index.
Each operation has a function name and, for each of the
\(r_0\) positions, a \(J\)-digit index and an \(l\)-digit
shift. To use exactly the rectangular controls,
allow two lists each of length \(2^J\gamma+1\) of records
of width
\[
 d_*=b_*+r_0(l+J).
\]
Use the initial \(2^j\gamma\) records of the first list
for operations and just the first argument index in each
of the initial \(2^j\) records of the second for positions.
Ignore all other fields. Hence
\begin{align}
 |W|&=(J+1)2^M,\notag\\
 |U|&\le (J+1)2^M\,2(2^J\gamma+1)d_* .
 \label{layout128}
\end{align}

Sum over a word for each argument position of each
operation. In a group impose equality of the words at
all occurrences of any one index, including external
positions, and impose the zero word at index zero. For a
recognized name multiply by the indicated base function
on its argument words, reading binary digit \(v\) at \(v+\delta\)
for the indicated shift \(\delta\).

Other names contribute
\(1\). Multiply the independent group sums to obtain \(E\).
The coefficient at all-zero data is \(E(0)=1\), since
every word is then forced to zero.

\begin{lemma}[Norm of the common factor]\label{res:norm128}
For \(D\ge D_1\) and \(L=(J+1)2^M\gamma\) operations,
\begin{equation}\label{norm128}
 E\in\mathcal R_{<i'},\qquad |E|_D\le2^{L(r_0w+2s_0)} .
\end{equation}
\end{lemma}
\begin{proof}
There are at most \(2^{Lr_0w}\) assignments and
at most one recognized name per operation. Each assignment contributes
a product in \(\mathcal R_{<i'}\) of norm at most \((2^{2s_0})^L\).
Summing gives \eqref{norm128}.
\end{proof}

Suppose \(2^J\gamma\le w,\ |\mathcal B|+b_*\le q,\
r_0-1+1000\le q,\ l\le q\).
Then \(E\) has ordinary size at most \(Ls_0q^{50}\).
To verify this, in a group of \(m=2^j\gamma\) operations
sort at most \(m(r_0+1)\) records of an index and a word
by index. Compare adjacent equal indices for equality of
the whole word and impose zeros at zero indices.

Padding
can have zero index and zero word. Since \(m\le2^l\),
the padded length is \(\le2m(q+1)\), with at most
\((2q+2)^2\) layers by Section \ref{code119}. At most
\(100(w+q+1)\) elementary operations per comparator and final record
suffice. Each variable shift is a sequence of \(l\)
switch layers, one per coordinate, contributing at most
\(4lw\) elementary operations per argument.

For each base function
compare its name and elementary operation its entire formula as in
Section \ref{cross125}, fixing disabled auxiliaries
to zero. The name test and conditioned formula require
at most \(20(q+s_0+1)\) per name and position. These
counts plus \(mr_0w\) binary digits are at most \(ms_0q^{50}\)
since \(q\ge1000\).

Summation over groups gives the
assertion. The consistency checks are imposed before
reading shifted words, so shifts need not agree between
occurrences of the same index.

\subsubsection{The local expression to be packed}\label{sub128part2}
We specify the local sum to which the replacement of
Section~\ref{select127} will be applied.

In \eqref{tensor123} suppose each \(V_\xi(x)\) is
obtained by summing over words \(y_t\) for pairs
\(t\in P_0\), with unused pairs fixed to zero, the
product over a set \(X\) of vertices of
\begin{equation}\label{vertex128}
 \sum_{w_v:\Lambda\to F^{G_l}}
       [w_v\text{ satisfies its prescriptions}]
       \prod_{c\in C_*} f_{vc,\xi}(w_v).
\end{equation}
The prescriptions at an index are zero, free, an input
\(x_o\), or an end of a pair \(y_t\). Each input occurs
exactly once, and both ends of a pair occur once or
neither occurs. Each \(f_{vc,\xi}\) is identically one
or a base function with arguments given by shifted
indices or zero words. Assume for integers \(a,I,n_1\ge1\),
with \(A=2^{aI},\ J=aI+1,\ 1\le\gamma\le2^I\),
\begin{align*}
 |D_0|,|P_0|&\le An_1,\quad
 2^I|X|\le an_1,\quad |\Lambda|,|C_*|\le A .
\end{align*}
For every admissible selector suppose
\begin{align}
 \#\{\text{nonzero prescriptions}\}
 +\#\{f_{vc,\xi}\ne 1\}&\le aI n_1,\notag\\
 2^I\#\{\text{pair ends prescribed}\}&\le an_1 .
 \label{sparse128}
\end{align}
Here nonzero means a prescription other than the fixed
zero type, so it includes free indices. Finally each
prescription and each function as an object is a fixed
function of at most \(aI\) binary digits whose joint graph for
that object has size at most \(A\). These are exactly
the local requirements.

\paragraph*{\normalfont\itshape Packing the vertices.}
We assign the factors of Section~\ref{select127} to vertices with a uniform
bound on the number of occurrences.

The conclusion of Section \ref{plan123} holds with this \(E\) and
\begin{align*}
 n_*&=An_1,\quad M_*=an_1,\quad G_*=2^I,\quad
 u=2^M,\quad q_0=10^5+4\cdot2^J\gamma+d_*,\\
 2(a(I+2)n_1+\gamma|I_0|)&\le F_0\,2^M\gamma,\qquad
 16aAn_1\le F_1\,2^M .
\end{align*}
The last line specifies sufficient lower bounds on the
two factor counts.

To prove this, give indices of \(\Lambda\) distinct
nonzero \(J\)-digit names. At vertex \(v\) let \(b_v\)
count input and pair prescriptions. Let \(d_v\) count
nonzero prescriptions plus operations different from
one. Choose the least \(j\ge0\) with
\(b_v\le2^j,\ d_v\le2^j\gamma\), possible since
\(d_v\le2A=2^J\). Then
\[
 2^j\gamma\le 2(\gamma(1+b_v)+d_v).
\]
In mode zero on admissible selectors we have
\[
 \sum_v\{\gamma(1+b_v)+d_v\}
 \le an_1+\gamma |I_0|+an_1+aI n_1 .
\]
In mode one each summand is at most
\(\gamma(1+A)+2A\le4\gamma A\) for all selectors.
Thus in each required case the sum of the rounded sizes
is at most \(F_*2^M\gamma\). For each \(j\) separately
there are \(F_*2^{M-j}\) groups of that size, enough
by the bound on the sum. Use the first groups in vertex
order within each size. Outside the required cases one
may omit vertices exceeding size bound.

Assign a position to each input or pair prescription with
the prescribed index. For every nonzero prescription
insert an auxiliary operation of name zero carrying that index
in all arguments. In particular every free index occurs
even if no function reads it.

For every nonidentity
operation insert one chosen description, replacing
arguments prescribed zero by index zero. Fill unused
fields with zero. On consistent data each nonzero
prescription now has one word, and every zero prescription
extends uniquely by zero. Conversely every assignment
in \eqref{vertex128} gives a unique consistent set of
argument words.

This proves equality of the group sum
and \eqref{vertex128}. Unoccupied groups contribute one.
The count of pair positions is exactly that of prescribed
ends, so \eqref{sparse128} supplies the required bound.

\paragraph*{\normalfont\itshape Size of the graph of the packing.}
Use \(N_*,q_*,\sigma'\) of Section \ref{plan123}.

In both
modes \(|X|\le F_*2^M\le N_*\), by the size bound inequalities
and \(\gamma |X|\le an_1\). Also \(A,\gamma,J,d_*\le q_*\)
and the two address widths are at most \(q_*\).
For each of at most \(2A\) objects per vertex expose
its code via the given graph.

Decode at most \(A\)
possibilities by equality indicators and maxima.
For functions choose one description in advance for
each decoded value. To test whether an argument is
prescribed zero compare its name with all index names
and use the corresponding prescription flags.

This
requires at most \(100q_*^5\) elementary operations and binary digits per vertex
including the graph formulas. Count the two lists and
pack them in order by partial counts and comparison with
each destination index. Rounding and filling a record
for one group, with padding to the largest group, require
at most \(100q_*^6\) per vertex by pairwise comparisons
of at most \(2^J\gamma+1\) indices of width at most
\(3q_*+1\).

For each size make a list of \(|X|\) vertices, moving
those of that size to the front by a stable binary sort
(mark and original index). Copy their records in order
to the available groups, testing the mark and zeroing
missing entries.

Each list uses indices of width at
most \(\sigma'+1\) since \(2N_*\le2^{\sigma'}\).
The padded records have width at most \(100q_*^3\).
By the sorting bound of Section \ref{code119}, the
\(J+1\) lists together require at most
\(10^6N_*q_*^8\) binary digits and factors including output
equalities, since the total group count is at most
\((J+1)F_*2^M\).

The total is below \(N_*q_*^{1020}\).
No term of this count is proportional to the number
of word assignments. The graph only produces controls
and addresses. The case \(F_*=0\) forces \(X\) empty
and uses the empty output. This proves the assertion.

\section{Graphs of word equalities}\label{topic40}
To iterate the operation of Section~\ref{cross125} we represent equalities
by edges of a graph. We track the distribution of endpoints when vertices
are grouped and when the directions are restricted.

\subsection{A graph of word equalities}\label{word129}
We represent the equalities of Section~\ref{pack128} by edges of a graph,
with a word at each end.

We give the beginning and end of the construction. This identifies the intermediate
graph estimate needed to apply Section \ref{pack128}.
In this part \(w=2^l\), and a word belongs to \(F^{G_l}\).

\subsubsection{The data on the graph}\label{sub129part1}
Use a nonempty vertex set \(X\), a set of \(d\) directions and one
permutation \(\pi_j\) of \(X\) per direction. In addition to the local
prescriptions and functions of \eqref{vertex128}
(Section~\ref{sub128part2}), initially without pairs, impose
\begin{equation}\label{eq129}
 w_v(\lambda_{j,0,t})=
 w_{\pi_jv}(\lambda_{j,1,t})\qquad
 (0\le t<n_{jv}(\xi)).
\end{equation}
Here \(n_{jv}\le K_*\le z\), for a fixed \(z\ge2\).
The two lists of indices of length \(z\) per direction
are independent of the selector and the vertex.
The local products are summed jointly over the vertex
words with these equalities. The resulting functions
\(V_\xi\) must satisfy \eqref{tensor123}. On admissible
selectors require at most \(N\) nonzero prescriptions
and nonidentity operations combined, and
\[
 \sum_{j,v} n_{jv}(\xi)^2\le\Psi,\qquad
 |X|\le D_X,\quad |X|d\Psi\le\Phi .
\]
The latter two bounds imply
\(\sum_{j,v}n_{jv}\le\sqrt{\Phi}\) by Cauchy--Schwarz.

For parameters \(S,z,c\) put \(L_c=2^c(S+z^c)\).
There are at most \(L_c\) word indices and as many
operations per vertex. Each prescription or operation
is decoded from a binary digit string with at most \(L_c\)
possible binary strings (counting all strings of its
length), with graph size at most \(L_c\).

For each
length \(n_{jv}\) the corresponding bounds are \(z^{c+2}\)
and \(L_c\). In particular a constant object requires no
binary digits. A further parameter pair \((b,t)\) requires
\(X=Y\times G_t,\ |Y|\le b\), up to a bijection, with
\begin{equation}\label{shear129}
 \pi_j(y,g)=(\sigma_j y,g+\delta_j(y)).
\end{equation}
This is the centralizer condition, since
commutation with all translations determines the value
at \((y,g)\) from the value at \((y,0)\).

\paragraph*{\normalfont\itshape Initialization from a translated formula.}
We read the equalities of Section~\ref{pack128} as the edges of a
translated graph.

Let the old tables have arity \(a_0\), and put
\(\alpha=a_0+3\). Take input indices \(P\), auxiliary
indices \(U\) and factor templates \(C_*\), each set
of size at most \(y\), \(y\ge1\). Regard a factor as
reading \(\alpha\) binary digits, the first three for a sign or
the first for a control and the remaining \(a_0\)
after the first three for table arguments.

Unused
arguments can be repeated. Split
\(G_T=G_{T'}\times G_l\) via \(\varepsilon\).
For factor \(c\) and argument \(t\) write
\((d_{ct},e_{ct})\) for its offset and \(p_{ct}\in P\sqcup U\)
for its index. Use
\[
 X=Y\times G_{T'},\qquad
 Y=(C_*\times[\alpha])\sqcup P\sqcup U\sqcup\{*\}.
\]
Associate to each occurrence \((c,t)\) the index
\(p_{ct}\) and displacement \(d_{ct}\), and to each
index itself that same index and displacement zero.
Make \(*\) its own index with zero displacement.
Use the following two permutations.
\begin{enumerate}
\item Choose a cyclic order on the positions of each
index with successor \(\sigma\). Join
\((p,g)\) to \((\sigma p,g+d_p-d_{\sigma p})\) by
one equality on a distinguished word.
\item Cycle through the argument positions of each
factor at fixed \(g\), fixing all other positions.
Join successive positions by \(\alpha\) equalities on
the \(\alpha\) additional words, one per argument.
\end{enumerate}
Both are of form \eqref{shear129}. Use any \(d\ge4\)
directions by repetition, including both types.

At the position of an input index prescribe the input
word on the distinguished word. Use a free word for an
auxiliary index and at all occurrences, and zero at the
position \(*\). The \(\alpha\) additional words are free only
at occurrences and zero elsewhere. At occurrence \((c,t)\)
equate the distinguished word with additional word \(t\).
At the first occurrence of each \(c\) apply the function
\[
 (u_r)_{r<\alpha}\longmapsto
       \prod_{v\in G_l}\phi_c((u_r(v+e_{cr}))_{r<\alpha})
\]
where \(\phi_c\) is the original factor. This is a
shifted copy of a single base function per syntactic
factor type, of size \(w\). The first permutation makes
the distinguished value at \((p,g)\) exactly the
index word at \(g+d_p\). The second makes all additional
words of a factor identical across its occurrences
coordinate by coordinate.

The local equalities now fix
each of these coordinates uniquely. Thus, given the
old auxiliary words, every other word is forced and
the product is the translated product in Section
\ref{arrays116}. Conversely every valid assignment
restricts to those auxiliary words. This proves the
initial representation with no selectors.

Put \(n_1=\alpha^2 y2^{T'},\ B=2dn_1\).
Since \(|Y|\le2\alpha y\), we have
\(d|X|\alpha\le B\). Taking \(S=z\ge\alpha,\ c=0\),
all local descriptions are constant. We have
\[
 K_*=\alpha,\quad N\le(\alpha+3)|X|\le B,\quad
 \Psi=d|X|\alpha^2,\quad D_X=B,\quad \Phi=B^2 .
\]
Here \((b,t)=(2\alpha y,T')\). At each subsequent
variable add to the base list the side functions of
Section \ref{cross125} and the vertex functions of
Section \ref{perm126}, for all translations \(v\mapsto v+q\)
of the fixed space \(V\). The shifts \(e_{cr}\in G_l\)
within a word are argument data of Section \ref{pack128},
so do not multiply the number of types by \(2^l\).

Add also equality of words and the zero and unit
functions. For fixed auxiliary graph the resulting
number of types over \(eI\) steps is bounded by
\(3^8+v4^{a_0+1}+aI\) with \(v\) old tables and a
sufficiently large fixed \(a\). Indeed at most
\(16+3|V|^2\) new types occur per index.

The argument
counts are at most \(a_0+a\) on taking \(a\) also
larger than \(16+2\beta+2d_V(l_0+1+2\beta|V|)\),
where \(d_V\) is the number of generators of \(V\).
At level \(j\) use only functions whose variables are
below \(j\). Projections, repeated arguments, shifts
and insertion of zero words preserve the norm and
variable bounds.

\paragraph*{\normalfont\itshape Conversion of final edges to pairs.}
We identify the two endpoint variables corresponding to each equality of
Section~\ref{pack128}.

Suppose after the graph operations that
\[
 |X|\le B/2^I,\quad \Phi\le (B'/2^I)^2,\qquad
 K_*<z,\quad c=0.
\]
Use a potential pair \((j,v,t)\) for every \(t<z\).
Add to every vertex a fresh index and an equality
position for each \((j,\epsilon,t)\), \(\epsilon=0,1\).
If \(t<n_{jv}\), prescribe the two ends of the pair
at \(v,\pi_jv\) respectively and impose equality with
the old indices in \eqref{eq129}.

Otherwise prescribe
zero and use the identity operation. The incoming test
at a vertex uses \(n_{j,\pi_j^{-1}v}\). Even a loop
uses two different indices. Summing the common word of
each used pair gives precisely \eqref{eq129} since the
two prescribed values agree in exactly that case.

Old inputs retain their unique occurrences.
There are at most \(dBz\) potential pairs and at most
\(2B'/2^I\) used ends. The additional number of nonzero
prescriptions and nonidentity factors is at most
\(4B'/2^I\). Each new descriptor is decoded from one
length, so if
\begin{align}
 S+1+2dz+z^2&\le2^{aI},\quad dBz\le2^{aI}n_1,\notag\\
 B,\ 2B'&\le an_1,\qquad N+4B'\le aI n_1,
 \label{last129}
\end{align}
the final data meet Section \ref{pack128}, provided
the selector count is at most \(2^{aI}n_1\).
The size bound follows since the old and new code
spaces have sizes at most \(S+1\) and \(z^2\)
respectively. All unused levels up to the prescribed
end can be appended by Section \ref{select127}.

\subsection{Iteration of the graph estimates}\label{iter130}
In this subsection we iterate the changes of graph from Section~\ref{word129}.
The number of directions must return to its initial value.

We give the bookkeeping.
The constants in a graph operation are fixed before
choosing \(I\). This order matters for the bound
\(2^{aI}\) in Section \ref{pack128}.

\paragraph*{\normalfont\itshape Estimates needed for a graph operation.}
Use the parameters of Section \ref{word129}.

Let
\(n_R\) bound the selector count, \(B_*\) a temporary
upper bound for \(D_X,\sqrt\Phi\), and \(n_*\) the
maximum count allowed in the norm estimates. At each
new index we have the functions in Sections
\ref{cross125} and \ref{perm126} at the common parameters
\(p=(e_p,b_p,\zeta_p,m_p)\) of \eqref{common126}.
Require flatness at height \(h\) for the whole interval
and
\begin{align}
 c_P+Q_* n_*(w+2s_0+m_p+3)+s&\le h,\notag\\
 h+2Q_*n_*&\le e_p\sigma,\qquad
 h+b_pQ_*n_*\le\zeta_p\sigma .
 \label{budget130}
\end{align}
Here \(c_P\) is the test exponent of \eqref{tensor123}
and \(s_0\) bounds the size of the base functions.
For example if a step has at most \(n_*\) old selector
binary digits, \(n_*\) words to sum over and \(n_*\) factors
of norm \(\le2^{2s_0}\), its weight norm sum is
at most \(2^{n_*(1+w+2s_0)}\). With at most \(n_*\)
conditions, Section \ref{select127} then applies.

Say an operation has estimates \((E,\lambda,\mu)\)
from \(d\) to \(d'\) directions if it uses \(E\) new
indices and for each input description parameter \(c\)
there are fixed \(C\ge1,f\ge0\) for which
\begin{align*}
 D_X'&=\mu D_X,&\Phi'&=\lambda\Phi+C D_X^2,\\
 n_R'&=n_R+CB_*z,&N'&=N+CB_*,\\
 K_*'&=C(K_*+1),&b'&=Cb,\qquad t'=t-f
\end{align*}
are valid upper bounds and symmetry parameters, with
description parameter \(C\) and unchanged \(S,z\).
The hypotheses, besides availability of the indices and
\eqref{budget130}, are
\begin{equation}\label{side130}
 \begin{gathered}
 C(K_*+1)<z,\quad t\ge f,\quad Cb<2^{t-f},
 \quad D_X\le B_*,\quad\Phi\le B_*^2,\\
 n_R+CB_*z\le n_*,\quad CB_*L_C\le n_*,
 \qquad Cz\sigma_1\le D_X .
 \end{gathered}
\end{equation}
We use \(\lambda\ge0,\ 0<\mu\le1\).
Such estimates compose, adding \(E,f\) and multiplying
\(\lambda,\mu\). In fact, for constants \(C_1,C_2\)
of the two operations, use
\(B_{**}=\lceil1+\sqrt{\lambda_1+C_1}\rceil B_*\)
in the second. Its squared bound follows from the first.
The new additive coefficient in \(\Phi\) is
\(\lambda_2C_1+C_2\mu_1^2\). With
\(r=B_{**}/B_*\) (the integer multiplier above), choose
\(C\) at least this coefficient and
\[
 C_1+C_2r,\quad C_2(C_1+1),\quad C_1C_2,\quad
 C_2/\mu_1,\quad C_1,\ C_2 .
\]
Then \eqref{side130} implies both sets of conditions by
monotonicity of \(L_C\), and the output bounds follow.
The second operation uses the first output description
parameter \(C_1\).

\paragraph*{\normalfont\itshape Choosing the directions.}
We choose the multiplicities so that the graph of Section~\ref{word129}
returns to the same number of directions.

The three estimates to be supplied are the following,
where \(A_0=40960,\ \delta=A_0^{-1}\).
\begin{enumerate}
\item For \(d>0\), one four-cycle operation has
\((1,1-\delta,1/2)\) with \(d'>0\) and
\(A_0d'\le(A_0d)^5\).
\item Replacing each direction by \(r\ge1\) copies
has \((0,2,1)\).
\item For \(V=F^k\) from Section \ref{perm126}, with
\(d_V\) generators and \(a_*=\lfloor\sqrt k\rfloor+1\),
there is an operation with \((1,192\Lambda+24,1)\)
from \(d\) directions to \(6\cdot4^{a_*}d_V\) directions
when \(2d\le2^k\le4d\). Here \(\Lambda\) depends only
on the upper bound for \((l_0+1)d_V/\beta\).
\end{enumerate}
In particular \(\Lambda\) is chosen before \(k\).
Choose \(j\ge1\) with
\(16(192\Lambda+24)(1-\delta)^j<1\).
Apply Section \ref{cut112} with \(\nu=2\cdot5^j\)
and \(k\) sufficiently large that
\[
 (6A_0\,4^{a_*})^{2\cdot5^j}\le2^k .
\]
This is possible since the logarithm on the left is
\(O_j(1+\sqrt k)\). Starting at \(d=6\cdot4^{a_*}d_V\),
after \(j\) operations of the first kind the number \(d'\)
satisfies
\[
 2d'\le A_0d'\le(A_0d)^{5^j}\le2^k
\]
since \((6A_0\,4^{a_*})^{5^j}\le2^{k/2}\) and
\(d_V^{5^j}\le2^{k/2}\). Take
\(r=\lfloor2^k/(2d')\rfloor\ge1\), so
\(2rd'\le2^k\le4rd'\). Apply operations two and three.
The composite returns to the starting directions with
\[
 E=j+1,\qquad \lambda\le1/8,\qquad \mu\le1/2 .
\]

\paragraph*{\normalfont\itshape Iteration without growth of the description parameter.}
We recode the lengths after each application of the operations in
Section~\ref{iter130}.

Use the composite at input parameter zero, obtaining fixed
\(C,f\). After each round reset the description parameter
to zero. Indeed each length \(<z\) can be recoded by
\(\lceil\log_2 z\rceil\) binary digits with at most \(z^2\)
binary strings. Its old code has at most \(z^{C+2}\)
strings.

Decode by testing equality with each possible
string, and taking maxima for each desired binary digit.
The extra size is bounded by \(C'(1+z^{C+4})\) for a
fixed \(C'\), since the old and new lengths are
\(O_C(1+\log z)\). The old graph outputs can be summed
out, with their graph indicator forcing the right code.

All other descriptions already have both bounds \(L_C\).
Thus for a fixed \(C_0\ge2\) sufficiently large we may use
\[
 S_{\rm new}=C_0(S+z^{C_0}),\quad
 S_r\le(2C_0)^r(z+z^{C_0})
\]
starting at \(S=z\). In particular the size is additive
in the old graph size before multiplication by a fixed
constant.

Initialize as in Section \ref{word129}. Put \(B=2dn_1\),
choose an integer \(M_0\ge1\) with \(M_0^2\ge8C\) and
use \(B_*=M_0 B\) in every round. At the beginning of
round \(r\), \(0\le r<I\), we may take
\[
 D_X=B/2^r,\qquad \Phi=(M_0B/2^r)^2 .
\]
Indeed \(\Phi/8+C D_X^2\le\Phi/4\), and the vertex
bound halves. We may enlarge the bounds after each
round. The other parameters satisfy
\begin{align*}
 n_R&\le rCM_0Bz,&N&\le B+rCM_0B,\\
 K_*+2&\le(C+2)^r(\alpha+2),&
 b&\le C^r 2\alpha y,\qquad t=T'-rf .
\end{align*}
Choose \(z=(2(C+2))^{I+1}(2^I+2)\). This gives
\(C(K_*+1)<z\) and ensures that the output lengths
are \(<z\) even in the last round.

For clarity, all the bounds involving \(z,S_r\) can be
met by choosing a single fixed \(a\). Indeed \(z\le Z^I\)
for \(Z=6(2(C+2))^2\), \(I\ge1\), so
\(S_r\le(4C_0 Z^{C_0})^I\) for \(r\le I\).
Take \(a\) sufficiently large that the following hold
for every \(I\ge1\):
\begin{align*}
 2^{aI}&\ge \max\{2dICM_0 z,\ 2dCM_0 L_C,\
        C2^I z,\ 2d^2z,\ S_r+1+2dz+z^2,\
        2^{fI+1}C^I\},\\
 a&\ge 2d(1+CM_0+4M_0).
\end{align*}
Each entry in the maximum is bounded by a fixed constant
to the power \(I\), using \(I\le2^I\). Enlarge \(a\)
also for the base list in Section \ref{word129}.
With
\[
 \alpha\le2^I,\qquad
 \alpha^2 y\,2^{aI}\le2^{T'},\qquad
 2^{aI}\sigma_1\le n_1,\qquad n_*=2^{aI}n_1,
\]
the index and size constraints in \eqref{side130} follow
by \(B=2dn_1\), and \(Cz\sigma_1\le n_1/2^I\).
Moreover \(2^{T'-fI}\ge2 C^I\alpha^2y>
C^I 2\alpha y\) since \(\alpha\ge3\).
Thus all \(I\) rounds are available. At the end take
\(B'=M_0 B\) in \eqref{last129}. The bounds just chosen
give each inequality there.

With \(e=E+1\), pad by
\(I\) flat levels. We have proved \eqref{vertex128}
and \eqref{sparse128} from the three graph estimates
under \eqref{budget130} on \(eI\) levels. In particular
\(a,e\) are fixed before the table precisions are
chosen in Section \ref{perm126}.

\subsection{Combining lists of equalities and grouping vertices}\label{merge131}
We put the equality lists of Section~\ref{word129} in a form suitable for
the four-cycle operation.

We give the preliminary operations. The constants implicit in this subsection may
depend on the direction sets, a fixed number of lists,
the input description parameter \(c\), and the prescribed
positive margin \(\epsilon\). They are independent of
\(z,S,B_*\) and the number of vertices.

\paragraph*{\normalfont\itshape Rules for local descriptions.}
We use the following consequences of Section \ref{word129}.

A fixed number of length codes, together with a fixed
number of indices in lists of length polynomial in \(z\),
can be encoded with \(O(1+\log z)\) binary digits. Any fixed
function of those binary digits is allowed. If the binary digits themselves
are to be computed, one can use the old graphs separately
and a system of ternary factors of size polynomial in \(z\).
The result has graph size
\[
 O(L_c)+O(z^{O(1)})\le L_{c'}
\]
for a sufficiently large fixed \(c'\), and the code
space has size at most \(z^{c'+2}\). Indeed expose the old
outputs, impose their graph formulas on disjoint auxiliary
binary digits and sum out the old outputs. For a function of
\(O(1+\log z)\) binary digits one can list all arguments,
test equality with each and sum the corresponding values.
For \(b\le C(1+\log_2 z)\) input digits and \(a\) output digits,
the equality tests use at most \(2^b(2b+1)\) binary operations,
and taking unions of the tests uses at most \(a2^b\) more.
Since \(2^b\le2^C z^C\), this is polynomial for polynomial \(a\).

Counts among \(O(z)\)
new selector binary digits, and partial counts, also have polynomial
size by ordinary binary addition. A prescription or
operation specified by \emph{one} old object and a fixed
number of extra flags has code space \(O(L_c)\) and graph
size \(O(L_c)+O(z^{O(1)})\).

This observation allows
conditional relocation of a vertex. Use separately named
copies at each of a bounded number of possible destinations,
with zero prescriptions and identity operations at inactive
copies. If every old vertex is sent to one destination,
and each new vertex has only a bounded number of candidates,
this preserves the sum with multiplicity one.

The number
of active prescriptions and operations does not increase.
One must keep separate copies here to avoid multiplying
two unrestricted code space sizes.

\paragraph*{\normalfont\itshape Normalizing equality lists.}
We reorder the equalities of Section~\ref{word129} without changing their
product.

Suppose a direction has endpoints \(p_0(o),p_1(o)\)
for two fixed permutations of the vertices. Reindexing
by \(p_0(o)\) makes its permutation \(p_1p_0^{-1}\).
There can be a fixed number of lists of length at most
\(O(K_*+1)\) at each \(o\), with indices, lengths and
endpoint choices specified by short codes as above.

When a list uses just one endpoint, impose its equalities
locally. Reverse lists going the other way, and concatenate
the remaining lists in a fixed order. Let \(m_o\) be
their total length. Split this concatenation cyclically
among \(r\) parallel copies of the direction. The resulting
lengths satisfy
\[
 \sum_{a<r} m_{oa}^2\le m_o^2/r+r .
\]
Indeed for \(m_o=qr+b,\ 0\le b<r\) the excess is
\(b-b^2/r\). Give the two ends of each new list fixed
fresh indices in order, prescribed free up to its length
and zero beyond it. Equate each active index locally to
the required old argument.

The new edge equalities then
give the original ones, with a unique extension.
The two permutations ensure a unique origin \(o\) for
each end. A local index and the relevant list codes
determine every new prescription and equality, including
its argument indices.

Thus this requires \(O(z)\) indices
and operations per vertex for a fixed set of directions,
and at most four active objects per original equality.
The bounds \(C(K_*+1)<z\) with \(C\) large ensure
sufficient room. This argument also handles two endpoints
which coincide, by keeping their indices distinct.

In particular the second operation of Section \ref{iter130}
uses \(r\) copies of each direction, with
\[
 \Psi'\le\Psi/r+dr|X|,\qquad
 |X|dr\Psi'\le\Phi+d^2r^2 D_X^2 .
\]
The size in active objects is \(O(B_*)\) by
Cauchy--Schwarz. This implies the stated factor two,
with no new indices and no loss of symmetry.

\paragraph*{\normalfont\itshape Separating a binary factor.}
Write \(X=Y\times G_{t+f}\) as in \eqref{shear129}
(Section~\ref{sub129part1}) and fix any \(f\)-dimensional binary space
\(F_0\). If \(d|Y|<2^t\), one can identify \(X=X'\times F_0,\ X'=Y\times
G_t\), so that
\begin{equation}\label{lift131}
 \pi_j(o,u)=(\pi'_j o,u+v_j(o)),\qquad
 \pi'_j o=o\ \Longrightarrow\ v_j(o)=0
\end{equation}
with \(\pi'_j\) of form \eqref{shear129}. Indeed split
each displacement into \((b_{jy},b'_{jy})\in G_t\times F_0\).
For a uniform linear map \(L:F_0\to G_t\), at nonzero
\(b'_{jy}\) the probability of \(Lb'_{jy}=b_{jy}\)
is \(2^{-t}\), by extending that vector to a basis.
The union bound allows avoidance of all these equalities.
Use the identification \(((y,g),u)\mapsto
(y,g+Lu,u)\). The first displacement becomes
\(b_{jy}-Lb'_{jy}\), proving \eqref{lift131}.

\paragraph*{\normalfont\itshape A graph with several positions per vertex.}
By adjoining a local coordinate, we allow several occurrences at one vertex
of Section~\ref{word129}.

Choose a binary space of order \(m\), identified as a
set with \(\mathcal L\), and take \(F_0\) to be \(2d+1\)
copies of this space. Put \(r_0=|F_0|=m^{2d+1}\).
Color \(X'\) with \(2d+1\) colors \(\chi\) so that
\(o\) and \(\pi'_j o\) have different colors when distinct.

The undirected degree ignoring loops is at most \(2d\),
so greedy coloring suffices. Send \((o,u)\) to position
\(u_{\chi(o)}\) of vertex \(o\), retaining the whole
old index list separately for each \(u\). For an edge
at \((o,u)\) its endpoint positions are
\[
 (p,q)=(u_{\chi(o)},(u+v_j(o))_{\chi(\pi'_jo)}).
\]
When \(\pi'_jo=o\) both endpoints are at the same
position by \eqref{lift131}, and we impose the equalities
locally. Otherwise each pair \((p,q)\) arises exactly
\(r_0/m^2\) times, by independence of the two coordinates.
At each \(o,j,p,q\) concatenate the corresponding lists,
using fresh indices as above. We have produced lengths
\(n_{jpq}(o)\) from \((o,p)\) to \((\pi'_j o,q)\)
with
\begin{equation}\label{merge131eq}
 \sum_{o,j,p,q} n_{jpq}(o)^2\le(r_0/m^2)\Psi,\quad
 \sum_{o,j,p,q}n_{jpq}(o)\le B_*,
 \qquad |X'|=|X|/r_0 .
\end{equation}
The first inequality is Cauchy--Schwarz within each
group. Descriptions and loads obey the bounds above
because \(r_0\) is fixed independently of \(z,S\).
In particular the endpoint indices for the concatenated
lists are fixed by \(j,p,q\) and the position in the
list, as required for the next operation.

\subsection{The four-cycle operation on the graph}\label{star132}
We use the two factorizations of Section~\ref{cross125} to decrease the
quadratic quantity of Section~\ref{iter130}.

We prove the first estimate in Section \ref{iter130}.
Choose a power of two \(4d^2\le m\le8d^2\), and in
Section \ref{merge131} take the positions to be
\[
 \mathcal L=(\{0,1\}\times[d]\times[d])\sqcup R,
 \qquad |R|=m-2d^2\ge m/2 .
\]
Denote the first kind by \((s,a,b)\) and the second
by \(u\). In this subsection write \(\pi_j\) for the
permutations on \(X'\). There are \(dm^2\) kinds
\((j,p,q)\) of lists.

\paragraph*{\normalfont\itshape Pairs of lists.}
We first pair the normalized lists of Section~\ref{merge131}.

At each \(o\in X'\), pair all lists from the first kind
of position to the second as follows. For \(g=(a,b,c,u)\)
use
\[
 (b,(0,a,c),u),\qquad (a,(1,b,c),u).
\]
Every such list occurs exactly once. Call their lengths
\(4t+w_1,4t+w_2\), with \(t\) the integer part of one
quarter of the smaller length. Thus
\(w_1,w_2\ge0,\ \min(w_1,w_2)<4\).
Keep the initial \(w_1,w_2\) equalities and group each
tail in fours. In order \(0,1,2,3\) the four inputs
of a group lie at
\[
 (o,(0,a,c)),\quad(o,(1,b,c)),\quad
 (\pi_b o,u),\quad(\pi_a o,u).
\]
Their required condition is equality \(0=2,\ 1=3\)
of the four-word inputs.

Apply Section \ref{select127} simultaneously to these
conditions at one new variable. Use \(z\) possible
groups per pair, with inactive conditions identically
true and main value one there. For each active group
use two tagged binary digits for \(S,Z\), and a third untagged
binary digit for \(U_0,U_1\) when both tags are zero.

On an error require the third binary digit zero, and at inactive
groups require all binary digits zero. Forbidden codes give
zero via a local constant factor. Thus each component
is the sum over the prescribed auxiliary binary digit, as required
in Section \ref{select127}.

The remaining equalities
are old zero-one weights. The number of condition
positions and new binary digits is \(O(|X'|z)\). Including
all old indices, the word and factor counts are at most
\(O(B_*L_{c'})\) for fixed \(c'\). Thus enlarging the
constant in \eqref{side130} permits the use of
\eqref{budget130}, with the old selector count also
bounded by \(n_*\).

\paragraph*{\normalfont\itshape Two placements.}
We apply the two cuts of Section~\ref{cross125} to the same pair of lists.

After selection, move all data of a position as one
unit. Data at \((o,u)\) stay at \(o\). For each \(o\)
choose a binary digit \(\eta(o)\). Data at \((o,(s,a,c))\)
move to \(\pi_a o\) if \(\eta=0\), to \(\pi_c o\)
if \(\eta=1\). Unpaired lists retain their lengths
up to permutation of the kinds at fixed \(o\).

Indeed let \(T_0\) be the identity on positions and
\(T_1\) interchange the two direction indices, fixing
\(R\). Set \(P_{(s,a,c)}=\pi_a,\ P_u=1\).
For fixed new kind \((j,p,q)\) take the old list
\((j,T_{\eta(o)}p,T_{\eta(\pi_j o)}q)\).
Its endpoints now lie at \(P_p o,P_q\pi_j o\).
The reindexing is involutive and preserves the unpaired
set.

Thus the new endpoints are fixed permutations
even though the placements depend on the selector.

At a paired kind let \(J\) be the number of \(U_1\)
groups and \(f\) the number of error groups among the
\(t\) active groups. For invalid codes use any consistent
default classification, retaining the zero factor.
For \(\eta=0\) the inputs lie at
\(\pi_a o,\pi_b o,\pi_b o,\pi_a o\).

For the first order,
we use the following orientation of the construction
in Section \ref{cross125} for this operation. Interchange
vertices \(1,3\) in that construction, which preserves
the condition and merely interchanges the two kinds of
edges. The resulting table of sizes is
\[
 \begin{array}{c|ccc}
 &U_0&U_1&\text{error}\\\hline
 03\mid21&8&7&8\\
 01\mid23&3&8&8 .
 \end{array}
\]
Thus for placement zero the shared length on the component
\((\pi_a o,\pi_b o)\), including the two initial lists,
is \(8t-J+w_1+w_2\).

For \(\eta=1\) the inputs lie at
\(\pi_c o,\pi_c o,\pi_b o,\pi_a o\).
Copy the fourth input of each group to \(\pi_b o\)
by four equalities. Use the cut \(01\mid23\)
between \(\pi_c o\) and \(\pi_b o\). The four lists
required have endpoints and lengths
\[
 \begin{array}{c|c}
 (a,b)&4t\\
 (c,b)&3t+5J+5f\\
 (c,b)&w_1\\
 (c,a)&w_2
 \end{array}
\]
where \((a,b)\) means \((\pi_a o,\pi_b o)\).
To give each \(g\) just one component with these endpoints,
assign the second and third lists to \((c,b,a,u)\)
and the last to \((c,a,b,u)\). Each assignment is
bijective on the set of kinds. Thus at \((a,b,c,u)\)
the last list comes from \((b,c,a,u)\).

Equivalently
one may choose any bijection of the third indices for
each specified endpoint pair. The only facts needed
below are the endpoint identities and preservation of
the separate sums of squares.

For either placement the shared words are summed as
free words at the two ends, with equality between them.
For a copied input one end reads the original word
and the other is a fresh free word. This exactly realizes
the factorization, since equalities identify the two
copies without multiplicity.

All list positions beyond
the active lengths are set to zero. Assign a separate
local function position per possible group and side.
Selection of its argument indices needs only the two
lengths, the group index, the placement, its code and
partial counts of the four types.

Counts and the two
candidate sums of squares can be computed with polynomial
size in \(z\) at fixed \(d,m\). Only the resulting binary digit
of the placement decision is attached to relocated old
objects. The rules of Section \ref{merge131} therefore
apply. Each active group creates a bounded number of
nonzero prescriptions and nonidentity factors.

For incorrect codes on inactive groups use one zero
factor per affected pair and vertex, obtained by a
maximum over the invalid positions. This requires
\(O(|X'|)\) additional active objects.

\paragraph*{\normalfont\itshape The quadratic estimate.}
We quantify the decrease required for iteration in Section~\ref{iter130}.

At each \(o\) choose the placement giving the smaller
sum of squared paired component lengths, denoted \(W\).
First suppose \(f=0\) everywhere. Denote by \(W_0,W_1\)
the two candidate sums. By weighted Cauchy--Schwarz,
\[
 4(A+B+C+D)^2\le\tfrac{17}{2}
           (A^2+B^2+16C^2+16D^2).
\]
After summing in \(g\) the permutations of the lists
drop out on the right. Thus \(316W_0+4W_1\) is bounded
by the sum of
\begin{align*}
 &316(8t-J+w_1+w_2)^2\\
 &\quad+\tfrac{17}{2}\{16t^2+(3t+5J)^2+16(w_1^2+w_2^2)\}\\
 &\le \tfrac{1279}{2}\{(4t+w_1)^2+(4t+w_2)^2\}+10240 .
\end{align*}
Indeed the first square is at most
\((8t+w_1+w_2)^2-12tJ\) by \(0\le J\le t\).
Use \((3t+5J)^2\le12t^2+64tJ\) and
\(2w_1w_2\le(w_1^2+w_2^2)/2+32\), the last by
completing the square against the smaller remainder.
The resulting coefficients of \(t^2,t(w_1+w_2)\)
and \(w_1^2+w_2^2\) are respectively \(20462,5056,610\),
bounded by \(20464,5116,1279/2\), and the \(tJ\)
coefficient is nonpositive. Since \(320W\le316W_0+4W_1\),
division by \(320\cdot1279\) bounds \(W/1279\) by
the original paired sum of squares divided by \(640\)
plus the number of pairs.

When errors occur, test the placement minimizing the
expression with \(f\) formally zero and the same \(J\).
Only the second placement incurs increases \(5f\).
Using \((x+y)^2\le(1+\epsilon)x^2+(1+1/\epsilon)y^2\)
and then minimizing the actual size gives the same
bound multiplied by \(1+\epsilon\), plus
\(O_\epsilon(\sum_g f^2)\). On admissible selectors
\(\sum_{o,g} f\le2\sigma_1\), since each error uses
one of the two tags at this index, and \(f\le z\).
Consequently \(\sum_{o,g}f^2\le2z\sigma_1\).

\paragraph*{\normalfont\itshape Counting directions.}
Split each unpaired component into \(640\) copies and
each paired component into \(1279\) copies as in Section
\ref{merge131}. This gives
\[
 d'=640dm^2-d^3|R|,\qquad
 \Psi'\le(1+\delta)\frac{r_0\Psi}{640m^2}
                     +O_d(|X'|+z\sigma_1)
\]
Indeed the \(d^3|R|\) pairs each replace \(2\cdot640\) directions
by \(1279\). Before the integral rounding of the lengths, the
paired contribution at \(o\) is \(W/1279\), and each unpaired
length \(n\) contributes \(n^2/640\). Cyclic division adds at most
the number of copies per list by Section~\ref{merge131}, hence
\(O_d(|X'|)\) in all. Taking \(\epsilon=\delta\) in the error
estimate and applying \eqref{merge131eq} gives the displayed
bound with the original \(\Psi\).
The first term uses the original \(\Psi\) before grouping.
Since \(m\le8d^2\) and \(|R|\ge m/2\),
\(d^3|R|\ge dm^2/16\), so
\[
 d'\le(1-4\delta)640dm^2,\qquad
 0<40960d'\le(40960d)^5 .
\]
Since \(|X'|=|X|/r_0\) and \(z\sigma_1\le D_X\),
\begin{align*}
 |X'|d'\Psi'
 &\le(1-4\delta)(1+\delta)|X|d\Psi+O_d(D_X^2)\\
 &\le(1-\delta)\Phi+O_d(D_X^2).
\end{align*}
The vertices number
\(|X|/r_0\le D_X/2\). All endpoint permutations are
compositions and inverses of the \(\pi_j\), preserving
\eqref{shear129}. The total length before splitting
is at most a fixed multiple of the old total by
\(J+f\le t\). Hence the increase in active objects
is \(O_d(B_*)\) and the maximum load is \(O_d(K_*+1)\).

Taking \(C\) large enough in \eqref{side130} absorbs
all these constants and \(d|Y|<2^{t_{\rm new}}\)
for \eqref{lift131}. This proves the first estimate.

\subsection{Distribution of endpoints on a binary space}\label{spread133}
We distribute the endpoints of Section~\ref{word129} over a binary vector
space before applying the permutation identity.

We prove the routing assertion. We use
the character estimate and redistribution,
with a direct choice of shifts for sufficiently large \(k\).
This restriction is harmless since Section \ref{iter130}
chooses an arbitrarily large lower bound for \(k\).

\begin{inputclaim}[Distribution of endpoints by translations]\label{res:spread133eq}
For sufficiently large \(k\), let \(V=F^k,\ h_V=2^k,\ d_1=2\cdot4^{\lfloor\sqrt k\rfloor+1}\).
There are \(d_1\) translations on \(V\) with the
following property. Given a finite set of endpoints,
with \(n_v\) initially at \(v\), write
\(A^2=\sum_v n_v^2\). One can move the endpoints in a fixed
number of stages depending only on \(k\), using these
translations or staying in place.

Let \(b_{vi}\) count
uses of translation \(i\) from \(v\) across all stages,
and \(M\) be the maximum final occupancy. Then
\begin{equation}\label{spread133eq}
 d_1\sum_{v,i}b_{vi}^2\le 1000 A^2+O_k(1),
 \qquad h_VM^2\le1000 A^2+O_k(1).
\end{equation}
\end{inputclaim}
\begin{proof}
For independent uniform \(g_i\in V\) and a nontrivial
character \(\chi\), the signs \(\chi(g_i)\) are uniform.
For \(S_\chi=\sum_i\chi(g_i)\), independence and the power series for
\(\cosh\) give
\[
 \mathbb E e^{tS_\chi}=(\cosh t)^{d_1}\le e^{d_1t^2/2},\qquad
 \Pr(|S_\chi|>d_1/4)\le2e^{-d_1/16+d_1/32}=2e^{-d_1/32}
\]
by taking \(t=\pm1/4\). Since \(2(2^k-1)e^{-d_1/32}<1\) for large \(k\),
choose a list with \(|S_\chi|\le d_1/4\) for all \(\chi\ne1\).
Then
\[
 Pf(v)=d_1^{-1}\sum_i f(v+g_i),\qquad
 P\chi=d_1^{-1}S_\chi\chi,\qquad
 \|P|_{\mathbf1^\perp}\|\le1/4.
\]
Indeed distinct characters are orthogonal by translation.

For \(A>0\) set \(L=\lceil4A/\sqrt{h_V}\rceil\).
At each stage keep up to \(L\) endpoints at each vertex
and distribute the excess \(e_v\) as equally as possible
among the \(d_1\) shifts. The total number of endpoints
is at most \(A\sqrt{h_V}\), so the excess is supported
on at most \(h_V/4\) vertices. Its constant projection
has norm at most \(\|e\|_2/2\). Consequently
\[
 \|Pe\|_2\le(1/2+1/4)\|e\|_2,\qquad
 \|e_{\rm next}\|_2\le\tfrac34\|e\|_2+d_1\sqrt{h_V}.
\]
The last inequality holds because old retained endpoints
do not exceed \(L\) at any vertex, and the discrepancy
of each incoming edge from the equal split is at most
one. Take a fixed \(m\) with \((3/4)^m\le h_V^{-1/2}\).
Iteration gives
\[
 \|e^{(j)}\|_2\le(3/4)^j A+4d_1\sqrt{h_V},\qquad
 M\le L+A/\sqrt{h_V}+4d_1\sqrt{h_V}.
\]
For the vector of edge counts in one stage, its norm
times \(\sqrt{d_1}\) is bounded by
\(\|e\|_2+d_1\sqrt{h_V}\).

Thus \(\sqrt{d_1}\|b\|_2\le4A+5m d_1\sqrt{h_V}\) by summing
over the \(m\) stages. Since \(L\le4A/\sqrt{h_V}+1\),
\[
 \sqrt{d_1}\|b\|_2\le4A+O_k(1),\qquad
 \sqrt{h_V}M\le5A+O_k(1).
\]
In particular \((x+y)^2\le2x^2+2y^2\) gives
\[
 d_1\|b\|_2^2\le32A^2+50m^2d_1^2h_V,\qquad
 h_VM^2\le50A^2+2(\sqrt{h_V}+4d_1h_V)^2 ,
\]
which proves \eqref{spread133eq}.
For \(A=0\) make no moves.
\end{proof}

\paragraph*{\normalfont\itshape Joining the two ends of each equality.}
We identify the two copies of each word by the permutation test of
Section~\ref{perm126}.

Let the endpoints belong to pairs indexed by \(J\).
Write \(a_j,b_j\) for their initial positions. Put
\[
 Z=\sum_v\#\{j:a_j=v\}^2+\sum_v\#\{j:b_j=v\}^2 .
\]
Thus \(A^2\le2Z\). Apply the preceding procedure to
both ends together. Within each class of identical
ordered final positions assign a common destination
\(c_j\in V\) cyclically in a fixed order. At a final
position \(u\), the number of ends assigned a particular
destination \(v\) is at most
\[
 M/h_V+2h_V .
\]
Indeed for each of the two end types there are at most
\(h_V\) possible other positions, and rounding adds at
most one per class. Take
\(r=\lceil(M+2h_V^2)/(h_V\beta)\rceil\).
For each \((u,v)\) give these ends distinct indices
in \([r]\times[\beta]\). Use \(r\) copies of every
translation condition
\[
 \prod_{u\in V}\prod_{t<\beta}
       [Y_{u,1,t}=Y_{u+q,0,t}],\quad q\in V ,
\]
on separate arrays. An end going from \(u\) to \(v\)
uses the assigned index and \(q=v-u\). At the source
identify the corresponding input of the condition
with the transported word, and at \(v=c_j\) equate
the two arriving words of pair \(j\). Force all unused
translation inputs and outputs to zero.

Likewise a move
on an auxiliary shift uses one equality and a fresh
word at its destination. Keeping a word in place uses
no edge. For any prescribed starting words all these
assignments are unique if the original equalities hold,
and impossible otherwise.

Thus summing the internal
words and multiplying the local checks and translation
indicators gives the product of the original indicators. This
argument also covers pairs with both ends at one vertex.

\begin{lemma}[Quadratic bound for the local translations]\label{res:local133}
Let \(d_2=d_V,\ L_0=l_0+1,\ d_2L_0\le C_0\beta\).
With \(\Lambda=4000(1+C_0^2)\) we obtain
\begin{equation}\label{local133}
 d_1\sum_{v,i}b_{vi}^2+
 d_2^2 h_V(rh_VL_0)^2\le\Lambda Z+O_{V,d_2,\beta,L_0}(1).
\end{equation}
\end{lemma}
\begin{proof}
Put \(c=d_2 L_0/\beta\le C_0\), \(B=2h_V^2+h_V\beta\).
Since \(rh_V\beta\le M+B\),
\[
 d_2^2h_V(rh_V L_0)^2\le2c^2 h_V M^2+2c^2h_V B^2 .
\]
By \eqref{spread133eq} of Proposition~\ref{res:spread133eq}, the sum in
\eqref{local133} is at most \(1000(1+2c^2)A^2+O_{V,d_2,\beta,L_0}(1)\).
Now \(A^2\le2Z\) and \(2000(1+2c^2)\le\Lambda\). The number
of local words and operations and all list lengths
are \(O_{V,d_2,\beta,L_0}(|J|+1)\) by the fixed number
of stages and the bound for \(r\). The constant
\(\Lambda\) is independent of these fixed dimensions.
\end{proof}

\subsection{Returning to a fixed set of directions}\label{port134}
We apply Section~\ref{perm126} to the endpoints distributed in
Section~\ref{spread133} and bound the number of directions in the resulting
graph.

We prove the third operation in Section \ref{iter130}. Separate the factor
\(V=F^k\) by \eqref{lift131}, so \(X=X'\times V\).
Write \(h_V=|V|\), \(2d\le h_V\le4d\). Fix an injection
\[
 p:[d]\times\{0,1\}\hookrightarrow V .
\]
For each old direction \(j\), at each \(o\in X'\) combine
the lists from \((o,u)\) to
\((\pi'_j o,u+v_j(o))\), in order of \(u\), into one
list from \((o,p(j,0))\) to \((\pi'_j o,p(j,1))\).
At both ends impose equality of the new words and
their original counterparts within the corresponding
fiber.

This replaces each equality by a chain of three
with two new words. It preserves the sum since the
extension is unique. The combined lengths
\(N_{jo}=\sum_u n_{j,(o,u)}\) obey
\[
 \sum_{j,o}N_{jo}^2\le h_V\Psi .
\]
All combined lists use one permutation of \(X\) by
mapping \(p(j,0)\) to \(p(j,1)\) with base map \(\pi'_j\),
mapping \(p(j,1)\) back to \(p(j,0)\) with identity
base map, and fixing all other positions. Unused
edges have length zero.

\paragraph*{\normalfont\itshape Routing inside each fiber.}
Apply Section \ref{spread133} in each fiber to the
equalities between original and new words.

Group these
by \((j,\epsilon,u)\), where \(u\) is the actual local
position and \(\epsilon\) indicates outgoing or incoming.
Their lengths \(a_{o,j,\epsilon,u}\) are the old
lengths at \((o,u)\) for outgoing lists and at
\[
 ((\pi'_j)^{-1}o,u-v_j((\pi'_j)^{-1}o))
\]
for incoming lists. Every old length occurs twice.
For either end type of the local equality, at most
\(h_V\) groups share its position. This follows from
\(2d\le h_V\) at an original position and injectivity
of \(p\) at a combined position. Thus the quantities
\(Z_o\) of Section \ref{spread133} satisfy
\[
 \sum_o Z_o\le 2h_V\sum_{o,j,\epsilon,u}a_{o,j,\epsilon,u}^2
                  \le4h_V\Psi .
\]
Let \(b_{ovi},r_o\) be the routing counts of
\eqref{local133} of Lemma~\ref{res:local133}, and put \(A_o=r_oh_VL_0\).
Then
\begin{equation}\label{before134}
 d_1\sum_{o,v,i} b_{ovi}^2+
 d_2^2 h_V\sum_o A_o^2\le4\Lambda h_V\Psi+O(|X'|).
\end{equation}
Here and below the implicit constants may depend on
the fixed graph and \(V\).

The choices of the finite routes can be made separately
for each tuple of local lengths. There are \(2dh_V\)
entries in the tuple, each with a short code as in
Section \ref{merge131}. A fixed ordering of the
occurrences in each group therefore suffices to specify
all the intermediate indices and functions by decoding.

The original index attached to a particular occurrence
is known from the direction and its index. The number
of candidate local objects per fiber is \(O(K_*+1)\),
while the total active count added is
\(O(\sum_{j,v}n_{jv}+|X|)=O(B_*)\).

\paragraph*{\normalfont\itshape One application of the permutation table.}
For each of the \(r_o h_V\) translation conditions
in a fiber apply Proposition~\ref{res:permutation126}.

The old local
checks and all old equalities outside these conditions
are weights in the old variables. Pad to \(O(z)\)
conditions per fiber by inserting constant factors \(1\).
Select simultaneously at one index as in Section
\ref{select127}, adding the two tagged binary digits per
position.

For unused positions allow only the main
choice and for every forbidden code insert a zero
factor. The counts of old words, operations and
conditions are bounded by \(O(B_*L_{c'})\),
and the number of additional selector binary digits is
\(O(|X|z)\). Thus \eqref{side130} with sufficiently
large constant and \eqref{budget130} justify the step.

Use the vertex factors of Section \ref{perm126}
and equality of their common edge words to express
each resulting term. Orient each edge by its generator,
so the list at both ends has length \(L_0\) for a
main term or \(2\beta h_V\) for an error term.

If \(f_o\) errors occur in fiber \(o\), the combined
length on each of its \(h_Vd_2\) directed edges is at
most \(A_o+2\beta h_V f_o\). On admissible selectors
\(\sum_o f_o\le2\sigma_1,\ \max_o f_o=O(z)\).
Thus for these lengths \(M_o\) we have
\[
 \sum_o M_o^2\le2\sum_o A_o^2+O(z\sigma_1).
\]
The placement of an argument in a combined list depends
only on the local length tuple and partial counts of the
new binary digits. In particular the graph for the code computing
a single such description has the size asserted in
Section \ref{merge131}. The total number of new active
objects is \(O(B_*+|X|+\sigma_1)=O(B_*)\), since the
sum of the \(r_o\)'s is \(O(B_*+|X|)\).
Inactive candidate words are fixed to zero.

\paragraph*{\normalfont\itshape The final estimate.}
Split the combined external permutation into \(d_1d_2\)
copies, each of the \(d_1\) auxiliary shifts into \(d_2\)
copies, and each of the \(d_2\) generator translations
into \(d_1\) copies. The estimate of Section
\ref{merge131} gives
\begin{align*}
 d_1d_2\Psi'
 &\le \sum_{j,o}N_{jo}^2+
   d_1\sum_{o,v,i} b_{ovi}^2+d_2^2h_V\sum_o M_o^2+O(|X|)\\
 &\le(8\Lambda+1)h_V\Psi+O(|X|+z\sigma_1)
\end{align*}
by \eqref{before134}. With \(d'=3d_1d_2\), this implies
\[
 |X|d'\Psi'\le(192\Lambda+24)\Phi+O(D_X^2),
\]
since \(h_V\le4d,\ z\sigma_1\le D_X\).
In fact the coefficient \(12(8\Lambda+1)\) suffices.
There are \(6\cdot4^{\lfloor\sqrt k\rfloor+1}d_V\)
directions. The vertex count is unchanged. The group
\(V\) becomes part of the first coordinate \(Y\)
in \eqref{shear129}, multiplying its size by \(h_V\).
Each direction uses either a base permutation \(\pi'_j\)
or the identity on each such piece, preserving the
remaining translation symmetry. Taking \(f=k\) and
enlarging the constant in \eqref{side130} proves the
third estimate.

This completes the three operations used in Section
\ref{iter130}. Combining Sections \ref{word129}--\ref{port134}
with Section \ref{pack128} gives the representation in
Section \ref{plan123} on taking \(s_0=m_p\) from
\eqref{common126}, \(r_0=a_0+a+1\) and
\(3^8+v4^{a_0+1}+aI<2^{b_*}\). In \eqref{budget130}
one can replace \(w+2s_0+m_p+3\) by \(4s_0+3\)
as a sufficient condition since \(s_0\ge w\).

\section{Coefficient recovery and the local comparisons}\label{topic41}
The bounds of Section~\ref{port134} permit us to separate exceptional
choices of indices. Consistency of the remaining indices recovers the
coefficients and reduces the local comparisons to three indicators.

\subsection{Two sizes of representation and the exceptional selectors}\label{bad135}
We distinguish two sizes of representation in Section~\ref{pack128} and
bound the number of exceptional choices.

We prove the first two conversions. For record
data over \(G_T\) write \(\mathsf{Match}(J,b,v)\)
for the matching indicator of Section \ref{route117},
with \(J\) records per site, \(b\) name binary digits and \(v\)
word binary digits. The two flags are additional. Write
\(\Pi_Q f\) for the product of \(Q\) copies of \(f\)
at each site, on separate arguments. Products of functions
on disjoint inputs below mean ordinary multiplication.

\paragraph*{\normalfont\itshape Forcing the positions by an integer test.}
Use the data of Section \ref{plan123}, now for an input
of \(n_x\) binary digits already identified with a list of
\(2^l\)-digit words.

Write \(n_E\) for the number of binary digit
arguments of the common factor \(E\). For both modes
\(e=0,1\) assume
\[
 2(F_e(u+n_E)+n_x+1)\le2^\Lambda,\qquad
 n_*<2^\Lambda,\qquad q_0\le2^\Lambda .
\]
There is an empty-table indicator \(H_e\) such that
\begin{equation}\label{slots135}
 V_\xi(x)=\sum_{z\in F^{[F_e]\times[n_E]}}
              H_e(\xi,x,z)\prod_{j<F_e}E(z_j)
\end{equation}
on admissible selectors for \(e=0\), and on all selectors
for \(e=1\). A size bound for \(H_e\) is
\begin{align}
 s_e={}&2F_eu(q_0+3\Lambda)^{1020}+n_*\notag\\
 &+10^6(F_en_E+n_x+1)(\Lambda+l+1)^3 .
 \label{slotsize135}
\end{align}

Use \(\Lambda\)-digit codes with absence zero for both
inputs and pairs. Take \(N_*=F_eu,\ q_*=q_0+3\Lambda,\
\sigma'=\Lambda\). Sum over the graph outputs for the
controls and addresses. Test equality of the specified
controls to the control part of \(z\). For each word
binary digit make a record with key consisting of the input and
pair codes and the binary digit index, and with value that binary digit.

Include the input word binary digits with their input code and
zero pair code. Both ends of a pair use the same key.
For an empty address require value zero. Require equal
values at equal keys, by sorting on the keys and comparing
neighbors.

For \(M_*=F_en_E+n_x+1\) there are at most
\(M_*\) records of width \(2\Lambda+l+1\); padding with
zero address and zero value is harmless. The sort has
at most \((\Lambda+1)^2\) layers and fewer than
\(2M_*\) padded records. At most \(100(2\Lambda+l+2)\)
elementary operations per comparator and per record cover comparison,
switching and adjacency checks.

The stored control and
address graph outputs require at most
\((2\Lambda+2)M_*\) binary digits. These estimates give
\eqref{slotsize135}. Summing graph auxiliaries first
leaves a zero-one function even on selectors where the
representation is not required. On the required selectors
each consistent \(z\) corresponds uniquely to a choice
of used pair words. This proves \eqref{slots135}.

\paragraph*{\normalfont\itshape Using the small mode except on a bounded set.}

\begin{inputclaim}[Separating the exceptional factors]\label{res:first135}
Suppose \(E(0)=1\), and \eqref{tensor123} (Section~\ref{sub123part1}) holds
for \(Q2^T\le Q_*\). Assume
\begin{equation}\label{bad135eq}
 \begin{gathered}
 2k\sigma\le \sigma_1 R2^T,\quad
 (Q+R+1)T^5\le x_*\le2^T,\quad
 Qn_*\le2^T,\quad T\ge10^8 .
 \end{gathered}
\end{equation}
Then in the notation of Section \ref{box121},
\begin{equation}\label{first135}
 \Pi_Q f\to_{i,c,p_2}
 \mathsf{Match}(Q+R,2T,n_*+n_x)\cdot
                 \Pi_{QF_0+RF_1}E ,
\end{equation}
where \(p_2=(k,0,s_2,x_*T^2,a_2)\) with
\begin{align*}
 a_2={}&Q(n_*+F_0n_E+3T)+R(n_*+n_x+F_1n_E+3T),\\
 s_2={}&10^6\{Q(s_0+F_0n_E+n_*+(k+1)T)\\
       &\qquad+R(s_1+F_1n_E+n_*+n_x)+(k+1)T^2\}
               +2x_*T^4 .
\end{align*}
Here \(s_0,s_1\) refer to \eqref{slotsize135} and
\(c\) is the test exponent in \eqref{tensor123}.
\end{inputclaim}
\begin{proof}
In the selector sum of \eqref{tensor123} call an occurrence
exceptional if any one of its tag counts exceeds \(\sigma_1\).
Let \(N_{\rm exc}\) count these occurrences. Summing over the \(2k\)
tags, each with at most \(\sigma\) ones, gives
\[
 (\lfloor\sigma_1\rfloor+1)N_{\rm exc}\le2k\sigma
 \le\sigma_1 R2^T,\qquad N_{\rm exc}\le R2^T .
\]
This includes \(\sigma_1=0\).

Order the \(Q2^T\) occurrences and assign exceptional
ones in order to the first available positions among
\(R2^T\) extra occurrences. At each original occurrence
form a record active exactly on an exception, on side
zero, with name its \(2T\)-digit index and word its
selector padded to \(n_*\) binary digits followed by the input.

At an occupied extra position put an active record on
side one with the corresponding name and auxiliary word.
Inactive names are set to zero. Require unused extra
words zero. Matching fixes each active extra word uniquely.
At nonexceptional original positions impose \(H_0\);
at the others require the \(F_0n_E\) argument binary digits
to be zero.

At occupied extra positions impose \(H_1\);
at the others similarly set the argument binary digits to zero.
The product of unused factors is one. For each accepted
selector array summing all remaining argument binary digits gives
exactly the product of its \(V_\xi\)'s by \eqref{slots135}.

Here are implementation details for the size counts.
At each original position sum over the selector, its active
binary digit and name, and the \(F_0n_E\) argument binary digits. At each
extra position sum over the word, active binary digit and name and
the \(F_1n_E\) argument binary digits.

This fits \(a_2\), since
\(2T+1\le3T\). The side binary digits are constants. All reads
for the target in \eqref{first135} are local unary
functions. The other computations belong to the weight.
For each original position sum the selector binary digits by
tag, using pairwise addition in levels as in Section
\ref{code119}.

The total size for these sums is
at most \(100n_*\) elementary operations per position, plus
\(O((k+1)T)\) for comparisons and flags. \(Q>0\ \Longrightarrow\ n_*\le2^T\); if \(Q=0\) omit the local tests.
Accumulate by tag first across the \(Q\) positions at
one site and then by successive translations along the
\(T\) coordinate vectors as in Section \ref{code119}.

After \(j\) translations the sites summed over form a
coset of the span of the first \(j\) vectors. The next
translation adds the disjoint complementary coset in
the enlarged span. Thus every partial count is at most
\(2^jQn_*\le 2^{T+j}\). Use \(2T+1\) unsigned binary digits,
clipping the local threshold \(\sigma_1\) at \(2^T\)
and the global threshold \(\sigma\) at \(2^{2T}\).

For \(2k\) tags the site additions, translations and
final comparisons require at most
\(40k(Q+T+1)(2T+1)\le240(k+1)(QT+T^2)\)
elementary operations. Enforce all global cutoffs. The two conditional formulas \(H_e\)
require at most ten times their size plus the digitwise
zero checks by Section \ref{loop118}. The total for
these tasks is bounded by the first term of \(s_2\)
using twenty elementary operations per binary digit of addition or comparison.

For the ordered assignment it suffices to check an
ordinary graph on the flags and names. Give original
positions their fixed indices when active. Sort the
list of flags and indices with active ones first,
breaking ties by index, and copy the first \(R2^T\)
results to the extra positions, padding or truncating
as needed and zeroing inactive names.

Truncation cannot
occur on accepted selectors among the active entries.
This uses at most
\(10^4(Q+R+1)2^T(T+1)^3\le x_*2^T\)
elementary operations and binary digits by Section \ref{code119}, since indices
have at most \(2T\) binary digits and at most \(2T+1\) sorting
levels are needed in the recursion.

The number of
exposed binary digits per site is at most \(x_*\).
The permutation construction of Section \ref{translate120}
therefore represents this graph with \(x_*T^2\) auxiliary parameters
and size at most \(2x_*T^4\). Summing over verified
internal binary digits gives the integer indicator of all the
conditions, hence the weight has norm at most one.

Finally apply Section \ref{fixedproduct127} with
\(J_*=G_T\times[Q]\), \(Y\) a singleton, \(M=1\),
\(m_0=0\) and \(c'=c\). The argument tuple is the input
array itself. The cutoff is imposed once on all \(Q2^T\)
copies, exactly as in the acceptance test above. This proves \eqref{first135}.
\end{proof}

\subsection{Reading coefficients by consistency tests}\label{digit136}
We recover Laurent coefficients by testing consistency of the indices in
Section~\ref{bad135}.

Write \(\mathsf{Cons}(W,N,b,v)\) for the product, over
sites and over \(W\) groups at each site, of the indicator
that among \(N\) records in the group equal \(b\)-digit names
have equal \(v\)-digit values. There is no comparison between
groups.

\begin{lemma}[Coefficient recovery by consistency]\label{res:digit136eq}
Let \(E:F^n\to\mathcal R_{<i}\), \(|E(x)|_{D_1}\le2^m\)
for every \(x\). Assume
\[
 1\le D_1,\quad D_1m+m<2^d\le D,\quad
 n+(i+1)(d+1)+3\le k,\qquad 2J\le W2^{2k}.
\]
At each variable \(X_t,\ 0\le t\le i\), make available
the table on \(d+1\) binary digits returning
\((1,\operatorname{num}(b)-2^d)\), where
\(\operatorname{num}(b)=\sum_{j=0}^d2^jb_j\).
Suppose \(H_i=h\) and \(c+2(Jk+1)2^T+s\le h\).
Then
\begin{align}
 \Pi_J E&\to_{i,c,p_3}\mathsf{Cons}(W,2^{2k},k-2,2),
 \notag\\
 p_3&=(1,Jk,10(Jk+1),0,Jk+1).
 \label{digit136eq}
\end{align}
\end{lemma}
\begin{proof}
Write \(E(x)=\sum_\alpha e_\alpha(x)X^\alpha\).
Then
\[
 e_\alpha(x)\ne0\quad\Longrightarrow\quad
 |\alpha|_1\le D_1m,\qquad |e_\alpha(x)|\le2^m.
\]
For \(0\le j\le m\) define
\[
 b_x(\alpha,-j)=\operatorname{sgn}(e_\alpha(x))
 \left(\left\lfloor\frac{|e_\alpha(x)|}{2^j}\right\rfloor
 -2\left\lfloor\frac{|e_\alpha(x)|}{2^{j+1}}\right\rfloor\right).
\]
Set \(b_x\) zero elsewhere. On \(I=[-2^d,2^d-1]\cap\mathbb Z\)
put
\[
 E^*(x)=\sum_{\lambda\in I^{i+1}} b_x(\lambda)
                        \prod_{t=0}^iX_t^{\lambda_t}.
\]
The support bounds place all the nonzero digits in this sum.
At \(X_i=1/2\), the digit sum telescopes to \(e_\alpha(x)\)
for every \(\alpha\), so \(E^*(x)|_{X_i=1/2}=E(x)\).

Encode \(0,1,-1\) by \(00,01,10\), respectively, and decode
\(11\) as zero. The key is \(x\) followed by the \(i+1\)
encodings of \(\lambda_t+2^d\), padded by zeros to \(k-2\)
binary digits. Make a fixed table of the encoded \(b_x(\lambda)\)
on these keys, extended by \(00\).

In every group place a
constant record for each possible key with its prescribed
value. This uses \(2^{k-2}\le2^{2k-1}\) positions. The
remaining size bound across the groups at each site is at
least \(J\). Give one position to each evaluation, filling the
rest with copies of a fixed constant record from the table.

For each evaluation sum over the exponent digits and the two
value digits. The key consists of the input and the exponent digits.
Consistency now forces exactly one value code for each
choice of exponents. Constant binary digits can be read by constant
unary functions of an additional binary digit per site forced to zero.

The weight at each evaluation is the decoded sign times the
\(i+1\) table factors with control constantly one. Include
the zero test on the additional binary digit. These use at most
\(J(i+2)+1\) factors and \(J((i+1)(d+1)+2)+1\) auxiliary
binary digits per site. Each monomial factor has norm at most
\(2^{2^d/D}\le2\).

Thus the full weight has norm at most
\(2^{Jk2^T}\). Distributing the sums gives precisely
\(\Pi_J E^*\) for the weighted consistency sum, of norm
at most \(2^{(2Jk+1)2^T}\) by counting assignments.
For every test \(L\) of Section \ref{laur114},
\[
 \mathcal T_i(L\Pi_J E)=\mathcal T_i(L\Pi_J E^*),\qquad
 2^{-h}|L\Pi_J E^*|_D\le2^{-h+c+(2Jk+1)2^T}\le2^{-s}.
\]
Apply \eqref{trunc114} with zero rank correction.
\end{proof}

\paragraph*{\normalfont\itshape Multiplication of boxes.}
We check that multiplication preserves the bounds used in
Section~\ref{bad135}.

For two
integer functions \(f,g\) bounded in absolute value by
one on separate arguments,
\begin{equation}\label{both136}
 \operatorname{Box}_{i,h}(p,f),\quad
 \operatorname{Box}_{i+k_p,h}(q,g)
 \quad\Longrightarrow\quad
 \operatorname{Box}_{i,h}(p+q,fg)
\end{equation}
on a flat interval of height \(h\) covering both steps.
Use the product state \(U\times V\) and the product
\(D_p(z,u,u')D_q(w,v,v')\). Norms multiply and translated
formulas concatenate. Take \(c+(m_p+m_q)2^T+s\le h\).
For the first comparison contract the test in \(w,v,v'\)
against \(g(w)[v=v']\) as in Section \ref{box121}, at
length \(a|V|\). This replaces \(f(z)[u=u']\) by \(D_p\).
For the second comparison the test is
\[
 \sum_{z,u,u'}D_p(z,u,u')
 L(x,y,(z,w),(u,v),(u',v')) .
\]
It belongs to \(\mathcal R_{<i+k_p}\) and its norm sum
is at most \(2^{c+m_p2^T}\). In the first grouping fix
\(u\) and sum in \(z,u'\) in the column factor with
\(D_p\). In the second fix \(u'\) and sum in \(z,u\)
in the first factor with \(D_p\). Both lengths are at most
\(a|U|\). The rank allowances in \eqref{cell114} thus
use \(a|U||V|\) in both steps. Composition proves
\eqref{both136}.

\subsection{Reduction of the local comparisons to three indicators}\label{assembly137}
We express the local comparisons of Section~\ref{box121} in terms of three
indicator functions.

All binary digit counts in this subsection are per site unless multiplied
by \(2^T\). Put
\[
 i=1+k_0,\quad k=eI_2+1,\quad i_a=i+ak,\quad j=i+Bk
 \qquad(0\le a<B).
\]
Require flatness at height \(h_2\) on \([i,j)\) and at
height \(h\) on \([j+1,r)\) in the notation of Section
\ref{box121}. Write \(n_E=|U|+|W|2^{\ell+1}\).
Factor the index set \(J\) of Section \ref{route117} as
\([Q]\times G_{T_2+l_2}\). Define
\begin{align*}
 A_1&=|J||W|2^{\ell+1},&
 N_1&=|J||W|+\pi+n_R+2n_P+n_A,\\
 f(x)&=\prod_{g\in G_{T_2+l_2}} E(x_g),&
 n_x&=2^{T_2+l_2}n_E .
\end{align*}
With \(M_1=\mathsf{Match}(N_1,2T,2^{\ell+1})\) we have
\begin{equation}\label{first137}
 B_E\to_{i_a,c,p_1} M_1\cdot\Pi_Q f,\qquad
 p_1=(0,0,A_1,0,A_1).
\end{equation}
Indeed sum over the position binary digits of Section \ref{route117}.
For each use the factor \([b=1\text{ or }v=0]\), with
\(b\) the active flag and \(v\) that binary digit. Read that same
binary digit at the corresponding place of the matching test and
of the \(E\)-argument.

The ordinary records read the two
halves in order and the two records for a pair read one
and the same word. All other binary digits come directly from the
input. This is the exact sum.

\paragraph*{\normalfont\itshape A second application of the graph construction.}
Take \(y_2\ge\max(1,n_E)\) bounding the ordinary size
of \(E\) from Section \ref{pack128} over the first table
family on \([0,i)\).

The translated size of \(f\) on
\(G_{T_2+l_2}\) is at most \(y_2\). In fact, with an
ordinary formula \(E(u)=\sum_v\prod_b F_b(u,v)\), one has
\[
 f(x)=\sum_{v:G_{T_2+l_2}\to F^{A_*}}
       \prod_g\prod_b F_b(x_g,v_g)
\]
where \(A_*\) is the set of ordinary auxiliary binary digits.
All offsets are zero. The bijection
\((g,t,p)\mapsto((p,g),t)\) for \(g\in G_{T_2}\),
\(t\in G_{l_2},\ p\in[n_E]\) puts this input in word
form.

Use Sections \ref{pack128}--\ref{port134} with the old
tables retained, starting at \(i_a\), with
\[
 (T',l,I,y)=(T_2,l_2,I_2,y_2),\qquad
 P_*=(\text{truncation data},h_2,i_a,Q2^T,c+A_1 2^T,\sigma_2),
 \qquad \sigma_1=\sigma_3 .
\]
Assume the hypotheses of that construction, in particular
\eqref{budget130} and the bounds in Section \ref{iter130}
with \(\alpha\) equal to the old arity plus three.
They provide a representation of \(f\) with \(eI_2\)
steps and common factor \(E_2\) at each \(a\). Its
parameters may be bounded uniformly in \(a\).

Denote
the bounds for its binary digit count and norm exponent by
\(n_{E_2},m_2\), using \eqref{layout128}, \eqref{norm128} of Lemma~\ref{res:norm128}
at a denominator \(D_1\) bounding both families of tables.
Then \(E_2(0)=1\) and \(E_2\in\mathcal R_{<i_a+k-1}\).
The new selector bound is \(n_*=2^{a_*I_2}n_2\), writing
\(a_*\) for the constant \(a\) and \(n_2\) for \(n_1\)
of that construction.

Now impose the hypotheses of Section \ref{bad135} on
this representation with \(R\) extra positions per site.
Put
\[
 M_2=\mathsf{Match}(Q+R,2T,n_*+n_x),\qquad
 J_3=QF_0+RF_1 .
\]
Equation \eqref{first135} of Proposition~\ref{res:first135} gives the second arrow with
tuple \(p_2\), test exponent \(c+A_1 2^T\), and target
\(M_2\cdot\Pi_{J_3} E_2\). For the third use
\eqref{digit136eq} of Lemma~\ref{res:digit136eq} with \(i_a+k-1,J_3,n_{E_2},m_2\)
in place of \(i,J,n,m\), with key and group parameters
\(k_3,W_3\) in place of \(k,W\). Require its table and
size bounds and
\[
 c+(A_1+a_2+2(J_3k_3+1))2^T+s\le h_2 .
\]
The test exponent here is \(c+(A_1+a_2)2^T\).
This gives tuple \(p_3\) and target
\(M_3=\mathsf{Cons}(W_3,2^{2k_3},k_3-2,2)\).
The earlier indicators have absolute value at most one,
so the product and composition rules in Section
\ref{box121} give
\begin{align*}
 B_E&\to_{i_a,c,p_*} M_1 M_2 M_3,\qquad p_*=p_1+p_2+p_3,\\
 p_*&=(k,J_3k_3,A_1+s_2+10(J_3k_3+1),
                           x_*T^2,A_1+a_2+J_3k_3+1).
\end{align*}
Here \(x_*\) is the graph allowance of \eqref{bad135eq}.

\subsubsection{The remaining estimates for the indicators}\label{sub137part2}
For clarity we state precisely the two uniform assertions
needed. Write
\(b(t)=1+\lfloor\log_2 t\rfloor\) for \(t\ge1\).
Fix \(x,C\), a flat interval \([i_0,i_1)\) at height \(h\)
and use the table of Section \ref{cross125} with \(x+1\)
in place of \(x\) and parameters \(K,C_0,C'_0,\beta,n\)
at every index of the interval. Require
\begin{align*}
 T&\ge10^8,\quad 1\le n\le T,\quad K\ge1,\quad
 \Delta\le v_0 2^T,\quad 256Ch\le C_0v_0 2^T,\\
 512C^2&\le C_0,\quad 256C^2(x+2)(C_0+\beta)\le C'_0,\quad
 (C_0+C'_0+\beta)n\le D .
\end{align*}
Each box starts at any \(i'\) for which all its steps
lie in the interval.
\begin{enumerate}
\item For \(L=b(T)\), suppose
\[
 (\tau+T)^{C_2}\le u,\quad Nu\le v,\quad
 2^{\lfloor3T/4\rfloor+C_2}u\le v,\quad
 C_2v_0\le v,\quad C_2v\le2^T .
\]
The required box for \(\mathsf{Match}(N,\tau,u)\) has tuple
\begin{equation}\label{match137}
 (3L,B_u,B_u,\lfloor v/u\rfloor(\tau+T)^{11},C_2Lv),
 \qquad B_u=C_2KLv\,b(u)^3 .
\end{equation}
The same bounds apply to fewer records or shorter fields.
\item For \(e'\ge1\), assume
\begin{align*}
 k_3&\le T,\quad k_3^2\le z^{e'},\quad C_3\le z,\quad
 (L+1)^{C_3}\le\lambda,\quad C_3(n+(L+1)^2)\le k_t,\\
 W_3 2^{2k_3}(k_3+1)&\le v,\quad
 2^{\lfloor T/2\rfloor+2k_3+k_t}T^{C_3}\le v,\quad
 C_3v_0\le v,\quad z^2\lambda v\le2^T .
\end{align*}
The required box for \(M_3\) has tuple
\begin{equation}\label{cons137}
 (\lambda,KZ,KZ(k_t+1)^2,0,Z),\qquad Z=z^2\lambda v .
\end{equation}
Here one can also decrease the group and record counts
and allow any split of at most \(k_3\) binary digits into name and
value.
\end{enumerate}
Take \(i_0=j+1,\ i_1=r\). Apply \eqref{match137} with
\((N,\tau,u)=(N_1,2T,2^{\ell+1})\) and
\((Q+R,2T,n_*+n_x)\), then \eqref{cons137}. Denote
the three tuples by \(q_1,q_2,q_3\). At each starting
point \(j+1+ak'\), \(k'=6L+\lambda\), advance the index
by \(3L\) after each matching box. Two applications of
\eqref{both136} give a box with tuple \(q_1+q_2+q_3\).
Consequently \eqref{mid121} proves \eqref{local121} with
\[
 m=m_{p_*}+a_{p_*},\qquad
 p=q_1+q_2+q_3+(0,m,s_{p_*}+a_{p_*},\alpha_{p_*},0)
\]
provided \(a_p\le n_t\). In particular the middle function
is the weighted sum from the three arrows and is fixed
before the terminal boxes are used.

\section{Matching and balanced colorings}\label{topic42}
The matching problem of Section~\ref{assembly137} is treated by balanced
colorings. After permuting the intermediate words we estimate each group
separately and remove the dense terms.

\subsection{Balanced coloring and two reductions of matching}\label{color138}
We divide the matching problem of Section~\ref{assembly137} into groups by
a coloring that bounds both multiplicities.

Denote by \(\mathsf{Loc}(W,N,\tau,u)\) the product of
matching indicators over sites and over \(W\) disjoint
groups per site, with \(N\) records per group, \(\tau\)
name binary digits and \(u\) word binary digits.
An estimate for this function will apply to all smaller
cardinalities. One may also pad with inactive records and
zero binary digits. We give the reductions, including the dependence on the word length.

\paragraph*{\normalfont\itshape A deterministic coloring.}
We bound the number of records of each color on either side of the matching
in Section~\ref{assembly137}.

First check the active flags, sides and names without
testing the words. Sort active records by name and require
each run to have length two with opposite sides. Store the
index of the mate and restore the original order. Given
an additional class index at every record, we can give
mates the same \(\eta\)-digit color so that in any class and
on either side containing \(d\) active records, each color
is used at most \(\lceil d/2^\eta\rceil\) times.

Indeed, for one binary digit, pair consecutive active records
within each class and side in index order, leaving the last
one free for odd cardinality. On the records themselves
draw the mate edges and these new edges. Require equal
binary digits across a mate edge and opposite binary digits across a new
edge.

Each component is a path or an alternating cycle.
On a cycle the number of mate edges is even because only
these edges change side. There are equally many new edges,
so the parity around the cycle is zero. Give the least
index of each component binary digit zero and propagate, with zero
also on inactive records.

This fixes the answer uniquely.
Each binary digit class has size at most \(\lceil d/2\rceil\).
Repeat with the old color appended to the class index, using
\(\lceil\lceil d/2^a\rceil/2\rceil=\lceil d/2^{a+1}\rceil\).

Here are formula bounds for this procedure. For \(M\le2^\sigma\)
records, \(r\) class binary digits and \(\eta\le\sigma\), set
\(b=\tau+r+\sigma+\eta+1\). The graph of the valid
auxiliary indices and the color uses at most \(10^{11}Mb^5\)
binary digits and factors. To see this, after sorting, compute
rank within a run by comparing the key with its predecessor
and carrying the last start index along the list.

Subtract
that index to obtain the parity deciding the new edges.
For propagation use two directions at each record, specifying
the first edge type. A move changes the type for the next
move. At a missing edge stay there permanently, with parity
increment zero.

For a segment of \(2^t\) moves store its
endpoint and parity, and the smallest index visited with
its parity from the start. To double the length read the
corresponding data at the endpoint, add the first parity to
both parities in this second segment modulo two, and take
the lesser minimum.

After \(\sigma\) doublings the lesser
of the two directional minima is the component minimum.
The parity to it gives the desired binary digit. Ties give the same
parity by the cycle calculation.

Sort the table entries and arguments by address, placing
the entry first. Copy its value along the corresponding interval
and restore the original order. Including the first sort, pairing
and recovery of order, at most \(20(\sigma+2)\) sorts
or linear scans per binary digit suffice, each on at most \(4M\)
records of width at most \(20b\).

A sort after padding
has at most \(8M\) positions and \((\sigma+3)^2\) layers,
with at most \(100\cdot20b\) elementary operations per position per layer
by Section \ref{code119}. The linear scans meet the same
bound. Including the initial check, multiplication by
\(\eta+1\) gives the asserted estimate.

This implements
the successive bisections. No word is read
during the coloring.

\paragraph*{\normalfont\itshape Splitting a group.}
We divide the records of Section~\ref{color138} into groups with bounded
multiplicities.

Let \(D'=2^\eta,\ N\le (D')^2\). The exact reduction
is
\begin{equation}\label{split138}
 \mathsf{Loc}(W,N,\tau,u)\ \longrightarrow\
 \mathsf{Loc}(2WD',3D',\eta,u).
\end{equation}
Here an arrow means an exact weighted sum as in
Section \ref{box121} with empty tables and integer
indicator weights. For one group pad to a square
\((a,b)\in[D']^2\). Color with class \(a\). Each active
record on side \(\rho\) now has a distinct position
\((a,\rho,m)\) where \(m\) is its color.

At these
positions sum over a word, a presence binary digit, the old column
\(b\) and the class of the side-zero member of the pair.
The auxiliary indices are determined by sorting on the positions,
including a list of all positions to fill blanks with
zero. Force blank words zero.
\begin{enumerate}
\item For a class \(a\) write \(i=(a,b)\), and let
\(\rho_i,m_i,x_i\) denote the original side, color
and word of each active \(i\). Write \(y_{a,\rho,m}\)
for the word at a new position. Use the following two
records (side, name, word) for \emph{every} active \(i\)
of the class, including those with \(\rho_i=1\):
\[
 (0,b,x_i),\qquad (1,b,y_{a,\rho_i,m_i}).
\]
The second record reads \(b\) from the stored column.
Since each column occurs once in the class, this test
forces \(y_{a,\rho_i,m_i}=x_i\) at every occupied position.
\item For a color \(m\), let \(i_0=(a_0,b_0)\) and
\(i_1=(a_1,b_1)\) be the members of any mate pair
of this color, indexed by original side. The two
occupied positions give the records
\[
 (0,a_0,y_{a_0,0,m}),\qquad (1,a_0,y_{a_1,1,m}).
\]
Distinct pairs of this color have distinct \(a_0\)
by the class bound on side zero. Hence this second test
is exactly \(x_{i_0}=x_{i_1}\) for every pair.
These are the two branches.
\end{enumerate}
The first lists have \(3D'\) records and the second at
most \(2D'\).

All the new record binary digits are local unary
reads. Summation gives one precisely on a successful
match and zero otherwise. For \(W=0\) use the empty
product. For \(W>0\) include one forced zero binary digit for
constants if necessary. The auxiliary binary digits per site are
at most \(20W(D')^2(u+\tau+\eta+1)\).
The weight has size at most
\[
 10^{15}W(D')^2\big(u+(\tau+\eta+1)^5\big).
\]
Indeed for \(\sigma=2\eta,\ r=\eta\) the preceding \(b\)
is at most \(4(\tau+\eta+1)\). The two extra sorts of
position data and the zero tests fit the remaining
allowance. The cases \(\eta=0\) and empty lists use
only the auxiliary indices check and zero tests.

\paragraph*{\normalfont\itshape Moving a global pairing to individual sites.}
We express the matching in Section~\ref{assembly137} by equalities on
individual sites.

\begin{inputclaim}[Reduction to three local matching tests]\label{res:move138}
Let \(Y=\tau+T\). If
\[
 T\ge10^8,\qquad 2^{\lfloor T/2\rfloor+1}\le N',\qquad
 N\le N',\qquad N'Y^8\le2^T,
\]
then
\begin{equation}\label{move138}
 \mathsf{Match}(N,\tau,u)\ \longrightarrow\
 \mathsf{Loc}(3,16N',T,u).
\end{equation}
\end{inputclaim}
\begin{proof}
Take \(\eta=b(N')\), \(N'<D'=2^\eta\le2N'\).
Then \(\lfloor T/2\rfloor+1\le\eta<T\).
Pad to \(D'\) records at each site. Split the site
coordinates into two blocks of lengths \(\lfloor T/2\rfloor\)
and \(\lceil T/2\rceil\). Let \(P_s\) read block \(s\)
with zero padding to length \(\eta\), and let \(R_s\)
insert the corresponding initial binary digits into block \(s\)
with zeros elsewhere. Thus
\(R_0P_0+R_1P_1=1\) as endomorphisms.

For each active record \(i\) at site \(g_i\) use two
successive colorings. The first has classes \(g_i\) and
colors \(m_i\). Set
\[
 d_i=m_i+P_0g_i,\qquad h_i=g_i+R_0d_i.
\]
At fixed \((g_i,\rho_i)\), the coloring assigns distinct
\(m_i\) to the at most \(D'\) records. Translation by \(P_0g_i\)
is bijective, so \((g_i,\rho_i,d_i)\) is injective.
The address \((h_i,\rho_i,d_i)\) is also injective
since one recovers \(g_i=h_i+R_0d_i\). Thus the second
coloring with classes \(h_i\) still has at most \(D'\)
records per side per class. Write its color as \(m'_i\)
and put
\[
 d'_i=m'_i+P_1g_i,\qquad
 q_i=h_i+R_1d'_i=R_0m_i+R_1m'_i .
\]
Here \(P_1g_i=P_1h_i\), so both \((h_i,\rho_i,d'_i)\)
and \((q_i,\rho_i,d'_i)\) are injective. Mates arrive
at the same \(q_i\).

Use two arrays of outgoing records, at the first and
third of these four addresses, with incoming copies
at the second and fourth. Each has a flag, two
\(\eta\)-digit fields and a word. In the first array
store the original local index and zero.

In the second
store \(d_i\) and the \(d'\) of the side-zero member.
Set absent entries zero. For each address index
\((\rho,d)\) the incoming copy reads the outgoing entry
at fixed offset \(R_s d\), enforced by digitwise equalities.
The three local matching tests at a site are as follows.
\begin{enumerate}
\item Match the active original records to first outgoing
records by original local index, with opposite list sides.
\item Match the first incoming records to second outgoing
records by \((\rho_i,d_i)\), again with opposite list sides.
\item Match the second incoming records by the stored
\(d'\) of the side-zero member, using the actual sides.
\end{enumerate}
Injectivity of the four addresses proves that the first
two tests propagate each word uniquely and the last
compares precisely the two mates. Each list has at most
\(4D'\le16N'\) entries, with name length at most
\(\eta+1\le T\). This proves \eqref{move138}.

To check sizes, the two colorings use
\(M=D'2^T,\ \sigma=2T,\ r=T,\ b\le5Y\). The auxiliary indices
graph including the lookups of mate fields and the
two scatters by sorting against all addresses has
size at most \(10^{16}D'2^T Y^5\). Indeed each extra
lookup or scatter uses two sorts on at most \(4M\)
records of width at most \(20b\) and a linear scan,
as above.

This bound is at most \(N'Y^8 2^T\) since
\(2\cdot10^{16}\le Y^3\). The exposed auxiliary indices fit
\(N'Y^8\) binary digits per site. Section \ref{translate120}
with \(x_*=N'Y^8\) requires at most \(N'Y^{10}\) auxiliary parameters
and \(2N'Y^{12}\) in size. Introducing the four arrays,
including the two sides, requires \(8D'(1+2\eta+u)\)
binary digits per site.

Copying and zero tests require at most
twice that many factors. Thus the weight size and
number of extra binary digits are bounded respectively by
\(100N'(u+Y^{12})\) and \(100N'(u+Y)\).
Only the auxiliary indices enter the permutation construction,
which accounts for the absence of a factor \(u\) in
the bound on auxiliary parameters.
\end{proof}

\subsection{Iteration for matching}\label{recur139}
We iterate the division in Section~\ref{color138} until a bounded number of
records remain.

We give the argument.
Write \(\mathcal L_i(p;W,N,\tau,u)\) for the box with
tuple \(p\) for \(\mathsf{Loc}(W,N,\tau,u)\) and all
smaller cardinalities. Use the interval and parameters of
Section \ref{assembly137}. We may increase tuple entries,
including the step count if the interval permits.

Indeed
at each extra step the tested output has norm at most
\(2^{c_{\rm test}+m_p2^T}\le2^{h-s}\). Apply
\eqref{trunc114} with zero rank correction.
For an exact arrow with weight size \(s'\), auxiliary parameters
\(\alpha'\) and \(a'\) auxiliary binary digits, a box of the target
gives one of the source at size \((0,a',s'+a',\alpha',0)\)
by \eqref{mid121}.

In particular when
\((\tau+\eta+1)^5\le u,\ W2^{2\eta}u\le m\),
the size of \eqref{split138} is at most
\begin{equation}\label{split139}
 (0,40m,(2\cdot10^{15}+40)m,0,0).
\end{equation}

\paragraph*{\normalfont\itshape The three-step assertion to be proved.}
We isolate the three changes needed to iterate the reduction of
Section~\ref{color138}.

Fix \(c,c_2\ge2,\ c^8\le x\le C,\ c_2^2\le2^C\).
For
\begin{align*}
 N&\le2^k,\quad 2k\le\tau,\quad C(\tau+1)\le w,\quad
 n\mid w,\quad 48n\le w,\\
 2^{\lfloor T/2\rfloor+C}&\le W,\quad CWN\le2^T,\quad
 T\le Nw,\quad v_0\le WNw,\quad cW\le c_2W'
\end{align*}
and \(V=WNw\), require the implication
\begin{equation}\label{step139}
 \begin{aligned}
 &\mathcal L_{i+3}(p;W',c_2 N,\tau+C,w)\\
 &\quad\Longrightarrow
 \mathcal L_i\big((3,CKVb(w)^3,CKVb(w)^3,0,xV)+p;
                         W,N,\tau,xw\big).
 \end{aligned}
\end{equation}
As always, all steps must lie in the given interval.
We first prove the consequences of this assertion.

\paragraph*{\normalfont\itshape Shortening until the number of records is bounded.}
We repeat the division of Section~\ref{color138} until direct comparison
suffices.

There exists \(C_1\) depending only on \(C\) such that for
\(k\ge1,\ l=b(k),\ u=x^lw\) and
\begin{align*}
 N&\le2^k,\quad C_1(\tau+k+T)^5\le w,\quad n\mid w,\\
 W2^ku&\le v,\qquad 2^{\lfloor T/2\rfloor+C_1}2^ku\le v,
 \quad C_1v_0\le v,\quad C_1v\le2^T
\end{align*}
one has
\begin{equation}\label{loc139}
 \mathcal L_i((3l,C_1Klvb(u)^3,C_1Klvb(u)^3,0,C_1lv);
                         W,N,\tau,u).
\end{equation}
For \(k=0\) one can take \(l=1\), with the same conclusion.
Set
\[
 B=k+2C+5,\quad R=\tau+2B,\quad G=2^{\lfloor T/2\rfloor+C},
 \quad M=A K v b(u)^3 ,
\]
where \(A=C+5\cdot10^{15}+10^5(2C+7)^2\).
Take \(C_1\ge 2A+12+3C+48+(8C+28)^5+C(2C+12)\).
Then
\[
 (R+2B+4)^5\le w,\quad C(B+6)\le w,\quad
 48T\le w,\quad G2^B u\le v .
\]
These follow by factoring out \(\tau+k+T\) in the first
two bounds and using \(C+B\le C_1+k\) in the last.

With \(t\) steps of the recursion left, denote the current
data by \(W_*,k_*,\tau_*,u_*=x^tw\) with at most \(2^{k_*}\)
records. Maintain
\[
 k_*\le\min(B,2^t+2C+5),\quad \tau_*\le R,\quad
 W_*2^{k_*}u_*\le v .
\]
The induction bound is \((3t,(t+1)M,(t+1)M,0,12tv)\).
At \(t=0\), pad to \(2^{k_*}\) and sort the records by
activity and name. Test each active run for length two,
opposite sides and word equality. Sorting full records
of width at most \(2w\) and testing adjacent pairs requires
at most \(10^4W_*2^{k_*}w(k_*+1)^2\le M\) by Section
\ref{code119}. The translated product of these indicators
is already the required function.

For \(t>0\) set \(w'=x^{t-1}w,\ \eta=\lceil k_*/2\rceil\),
\(d=2^\eta xw'\). Split by \eqref{split138} and pad to
\[
 W_1=\lfloor4v/d\rfloor,\quad N_1=3\cdot2^\eta,\quad
 k_1=\eta+2,\quad \tau_1=2(\eta+2).
\]
Indeed \(2W_*2^\eta d\le4v\), and \(Gd\le v\) gives
\(W_1\ge G\). Writing \(V=W_1N_1w'\), we have
\[
 v\le xV=3W_1d\le12v,\quad V\le v,\quad
 v_0\le V,\quad CW_1N_1\le Cv\le2^T .
\]
Here \(W_1d>4v-d,\ x\ge64c,\ xv_0\le v\).
Also \(N_1w'\ge T,\ w'\ge48n,\ n\mid w'\) and
\(C(\tau_1+1)\le C(B+6)\le w'\). Apply \eqref{step139}
using
\[
 W'=\lfloor cW_1/c_2\rfloor+1,\qquad
 k'=\eta+2+\lceil\log_2 c_2\rceil .
\]
Then \(c_2N_1\le2^{k'}\), \(cW_1\le c_2W'\le2cW_1\)
since \(c_2\le G\), and
\[
 xW'2^{k'}w'\le8W'c_2 d\le16cW_1d\le64cv\le xv .
\]
Moreover \(k'\le\eta+2+C\le\min(B,2^{t-1}+2C+5)\)
by the two bounds on \(k_*\), and \(\tau_1+C\le R\).
Thus the premise follows from induction at \(i+3\).
The size \eqref{split139} uses \(m=2v\) since
\(2\eta\le k_*+1\) and \((\tau_*+\eta+1)^5\le w\).
Adding \(CKVb(w')^3\) still sizes at most \(M\) in
either exponent or size, and the state size is at most
\(12v\). This proves the induction. Finally \(k<2^l\)
and \((l+1)A\le C_1l\), proving \eqref{loc139}.

\paragraph*{\normalfont\itshape From local to global.}
Take \(C_2=10^6C_1+10^{19}+2x\) in \eqref{match137}
(Section~\ref{sub137part2}).

Let \(N'=\lfloor v/u\rfloor\). Then \(N'\ge N\),
\(N'\ge2^{\lfloor3T/4\rfloor+C_2}\) and
\(N'(\tau+T)^{12}\le v\le2^T\). Apply \eqref{move138} of Proposition~\ref{res:move138}.
To the resulting three groups apply \eqref{split138}
twice, first with \(\eta=\lceil m/2\rceil\),
\(m=\lceil\log_2(16N')\rceil\), then with
\(\theta=\lfloor(\eta+3)/2\rfloor\).
Indeed \(m\le T,\ 2^{2\eta}\le64N'\) and
\(3\cdot2^\eta\le2^{2\theta}\). The new counts satisfy
\begin{align*}
 W&=3(2\cdot2^\eta)(2\cdot2^\theta),\qquad k=\theta+2
                  \le\lfloor T/4\rfloor+4,\\
 W2^k&\le24576N',\qquad
 3(2\cdot2^\eta)2^{2\theta}\le3072N' .
\end{align*}
Pad to \(2^k\) records and \(k\) name binary digits. In
\eqref{split139} we can take \(192v,3072v\), respectively,
since the fifth powers of the name bounds are at most
\((3T)^5\le u\). Including \eqref{move138} the size is at
most \((0,10^{19}v,10^{19}v,N'(\tau+T)^{11},0)\).

Put \(l=b(k)\le L=b(T)\) and
\(w=n(\lfloor u/(x^ln)\rfloor+1)\). Since
\(x^l\le(2^L)^x\le T^{2x}\) and
\(u\ge T^{2x+C_1+10}\), we have
\(x^ln\le u,\ u\le x^lw\le2u\) and
\(w\ge C_1(2T)^5\ge C_1(2k+T)^5\).
Use \eqref{loc139} with volume \(49152v\).
The first volume inequality follows from \(W2^k\le24576N'\),
the second from
\(\lfloor T/2\rfloor+C_1+k+1\le\lfloor3T/4\rfloor+C_2\).
The remaining volume inequalities follow from
\(49152C_1\le C_2\). Finally
\(b(x^lw)^3\le8b(u)^3\) and
\(393216C_1+10^{19}\le C_2\).
Adding the exact requires and padding to \(3L\) steps yields
\eqref{match137} under \eqref{step139}.

\subsection{Two ways to divide the four-cycle}\label{two140}
We compute the lengths of two factorizations of the four-cycle in
Section~\ref{cross125} with the erroneous positions fixed.

We establish the two local identities used. Fix the table of Section \ref{assembly137}
and write \(X=x+1,\ s_w=Kwb(w)^3\),
\[
 p=\big(\lfloor C_0w/32\rfloor,(C_0+\beta)Xw,
              \lfloor C'_0w/32\rfloor,s_w\big).
\]
Use \eqref{cycle125} of Proposition~\ref{res:cycle125} at width \(w\), \(n\mid w,\ w\ge48n\).
In this subsection a word has \(w\) binary digits. A bound \(B\)
on the logarithm of the length across a cut means a
factorization over \(\mathcal R\) of length at most
\(2^B\). If a word is summed over on both sides, its
contribution to this bound is \(w\).

A variable summed
over on only one side requires nothing. These facts follow
by expanding the shared sum and leaving the separate
sums in the factors. Bounds add under products, also
when arguments on one side are identified.
Indeed, for shared indices \(u\in U\), \(v\in V\),
\[
 \Big(\sum_u A_u B_u\Big)\Big(\sum_v C_v D_v\Big)
 =\sum_{(u,v)\in U\times V}(A_u C_v)(B_u D_v).
\]
Identifying arguments within either factor leaves the indexing
set unchanged, and \(\log_2(|U||V|)=\log_2|U|+\log_2|V|\).

\paragraph*{\normalfont\itshape Separating the two states.}
We compute the shared indices of Section~\ref{cross125} separately for the
two states.

In cyclic order give the vertices the \(x\)-word arguments
\[
 t_0,\quad y_1,\quad t_1,\quad y_0 .
\]
The condition is \(t_0=t_1,\ y_0=y_1\).
We want two functions, one at the owner of \(y_0\),
which has both states \(t_0,t_1\), the other at the
owner of \(y_1\). Use the following common data.
\begin{enumerate}
\item An indicator \(a\) of two error binary digits and \(x+1\)
ordinary binary digits, with one word \(\theta_j\) for each binary digit.
A zero binary digit forces its word zero. Write \(f\) for the
sum of the error binary digits.
\item For each \(h=0,1\) a list \(m_{hd}\), \(0\le d\le x+1\),
with at most one binary digit set, and a \(d\)-word array
\(\sigma_{hd}\) for each binary digit. A zero binary digit forces its
array zero. Write \(d_h=\sum_d d m_{hd}\).
\end{enumerate}
The product of the functions, summed over these data
with error binary digits \(00,10,01\), respectively, equals the
three polynomials \(U,S,Z\) of \eqref{triple124}.

We require \(f\le1,\ |a|\le1+(x+1)f\), where vertical
bars on a binary digit indicator denote Hamming weight.

For \(U\) mark only the first ordinary binary digit, carrying
\(\theta\) in \eqref{main125}. Mark \(m_{0c}\) and
\(m_{1,x+1-c}\). Store the used parts of \(u_{01},u_{12}\)
in the corresponding two arrays, in order, restoring
the fixed zeros when evaluating the vertex functions.
The owner of \(y_1\) computes vertex 1.

The other
computes vertices \(0,2,3\), summing over \(u_{03},u_{23}\).
Both check the prescribed format. For either error,
mark its error binary digit with word zero and the first \(x\)
ordinary binary digits carrying \(y_1\). The owner of \(y_1\)
checks that copy, and the other owner evaluates the
error function on the resulting four arguments. Take
all \(m,\sigma\) zero in this case. Thus each original
assignment occurs once.

\begin{lemma}[Length across the first cut]\label{res:first140}
Fix \(a,m\). Keep two separate copies of the \(\sigma\)
arrays, one at each owner, and sum the product only over
the common \(\theta_j\)'s. Across the cut isolating
\(t_h\) and the first owner's \(\sigma_{hd}\) for this
\(h\) from all other arguments the bound is
\begin{equation}\label{first140}
 xw-d_hw+2w .
\end{equation}
\end{lemma}
\begin{proof}
In the main term one shares only \(\theta\)
and the \(x+1-d_h\) words of the edge from \(t_h\)
to \(y_0\). The array joining \(t_h\) to \(y_1\) has
been separated into copies. In the error case \(m=0\), hence \(d_h=0\), and
enumerating \(t_h\) requires \(xw\le(x-d_h+2)w\).
The zero tests on array copies are made on their own
sides. Invalid indicators give zero.
\end{proof}

\paragraph*{\normalfont\itshape Exchanging two inputs.}
We calculate the effect of exchanging two arguments on the factorizations
of Section~\ref{cross125}.

Now take \(0\le d\le X\) words at each vertex with
cyclic arguments
\[
 z_{00},\ z_{01},\ z_{11},\ z_{10}.
\]
The first subscript is the owner, the second indicates
input or output. The condition is the simultaneous
exchange \(z_{00}=z_{11},\ z_{10}=z_{01}\).
Use an indicator \(a\) with two error binary digits and \(2X+1\)
ordinary binary digits, and one common word per marked position,
again forcing unused words zero.

For the main term
share \(\theta\) and the used parts of \(u_{03},u_{12}\)
between owners, marking exactly the initial
\(1+2(d+1-c)\) ordinary positions. This fits when
\(c\ge1\). For \(c=0\) the two vertical edges each
nominally have \(d+1\) available words. We give below
a convention avoiding the need to store those extra
positions.

For \(c=0\) use instead the \(2d\) arguments of owner
one, copied to owner zero, with that owner computing
the entire \(c=0\) summand, including the sum over
\(\theta\). Use the first \(2d\) ordinary positions.
This even number distinguishes the case from all
positive \(c\).

For either error do the same with
the corresponding error binary digit marked and its word zero.
For \(c>0\) sum \(u_{01}\) and \(u_{23}\) separately
at their respective owners. This gives the three
polynomials after summation as before.

\begin{lemma}[Length across the input and output cut]\label{res:second140}
At fixed indicator, across the cut between inputs and outputs, the
logarithmic length is bounded by
\begin{equation}\label{second140}
 2dw+4w-|a|w+(2X+2)wf .
\end{equation}
\end{lemma}
\begin{proof}
For \(c>0\) share \(\theta,u_{01},u_{23}\) using
\(1+2c=2d+4-|a|\) words. For \(c=0\) first sum out
the copies, recovering the original summand, and
share only \(\theta\). For the errors the trivial
bound is \(2dw\), and \(|a|=2d+1\le2X+1\).
This convention also covers \(d=0\).
\end{proof}

In both constructions the local formulas use
\(O_x(s_w+w)\) binary digits and factors. The number of indicator
patterns depends only on \(x\). Test each by binary digit
equalities, elementary operation the corresponding vertex and error
formulas, and set unused auxiliaries zero as in Section
\ref{loop118}.

Each internal edge contributes at most
\((x+2)w\) binary digits. The sum of absolute norms is bounded
by \(2^{O_x(s_w+w)}\) by counting the binary assignments
and using the table bound in Section \ref{cross125}.
The constants can be fixed before \(C_0,C'_0,n,w\).

\subsection{Permutation of the intermediate words}\label{host141}
We permute the intermediate words of Section~\ref{two140} by composing two
involutions.

We prove the transfer used at the second variable.
Let \(|J|\le N\le2^k,\ 2k\le\tau\), and suppose
\(w\ge C_*(\tau+1)\) for a sufficiently large constant
depending only on \(X,q\), where \(q\ge1\).
Fix valid matching auxiliary indices on \(J\) with \(A\) active
records. Each carries \(d\le X\) words. We replace
the equality tests for the \(A/2\) pairs by a sum
involving a new matching test of single words.

\paragraph*{\normalfont\itshape Grouping the endpoints.}
We order the endpoints of Section~\ref{two140} by the positions that have
to be identified.

Put \(Q_*=q(X+3)\). There are \(2Q_*^2\) fixed
permutations of \(J\) such that for all \(B,D\subset J\)
of sizes \(>|J|/Q_*\) some permutation sends an element
of \(B\) into \(D\). For nonempty \(J\), the chance
that a uniform permutation misses is at most
\((1-|D|/|J|)^{|B|}\le\exp(-|B||D|/|J|)\),
by sampling without replacement. The union bound over
the at most \(4^{|J|}\) pairs for independent permutations
gives \(4^{|J|}e^{-2|J|}<1\). For empty \(J\) the
condition is vacuous.

In succession group every still free active side-zero
position with its still free active side-one image.
Within a round these choices are disjoint. Afterwards
the two free sets have the same size \(f\le N/Q_*\),
since a surviving edge would have been taken. At each
grouped side-one position place both records. At each
free position place its own record and a zero record of the
other side carrying zero words. Thus there are
\[
 U=A/2+f
\]
occupied positions, each with an input (side zero)
and an output (side one). Give the two lists of zero records
names by rank in index order, using a separate flag.
The original names together with the auxiliary names define
a permutation \(\pi\) taking inputs to corresponding
outputs.

Extend by the identity at empty positions.
Comparisons of zero records are \(0=0\). The pairing rounds
use only the fixed permutation wires and binary comparisons.
Moving the actual data by these wires uses at most
\(O_{X,q}(Nw)\) elementary operations, since each of the
\(2Q_*^2\) rounds switches at most \(2Xw\) digits per position.
For the indicator \(e_i\) of a free set, use \(s_0=0\),
\(s_i=s_{i-1}+e_i\). The incoming carry at digit zero is \(e_i\).
At every digit the new digit is the exclusive or with the carry,
and the next carry is their conjunction. Since \(s_i\le N\le2^k\),
\(2N(k+1)\) such binary operations suffice per set.

\paragraph*{\normalfont\itshape Two involutions with verifiable addresses.}
We factor the permutation of Section~\ref{host141} so that each address can
be checked locally.

On a cycle of length \(l\), start at the least index
\(r\) and give \(\pi^a r\) position \(a\) for \(0\le a<l\).
Then
\[
 \sigma_0(a)=-a\bmod l,\qquad
 \sigma_1(a)=1-a\bmod l,\qquad
 \sigma_1\sigma_0=\pi .
\]
Sum over the triple \((r,a,l)\) at each occupied position.
Use two records per occupied position in the new matching
test, with the original or auxiliary names and opposite sides.
Send the local triple on the input record and receive
the predecessor triple on the output record.

These fit
one word by zero padding, using \(k+1\) binary digits per field.
Test that \(r,l\) agree, \(1\le l\le |J|\),
\(0\le a<l\), the position increases by one modulo
\(l\), \(r\) is at most the local index, and \(a=0\)
exactly at index \(r\).

Indeed every cycle must contain
a wrap to zero. The constant \(r\) occurs there, is
minimal, and cannot occur twice, so \(l\) is the actual
cycle length. Thus the indices and received copies are
unique. All comparisons and modular additions take
\(O(k+1)\) elementary operations per position by binary subtraction.
At unused positions prescribe all fields zero.

\begin{lemma}[A permutation as a product of two involutions]\label{res:inv141}
For the involutions above, \(\pi=\sigma_1\sigma_0\).
The indicator \(\prod_y[z_y=z'_{\pi y}]\) equals
\begin{equation}\label{inv141}
 \sum_{v}\prod_y[z_y=v_{\sigma_0 y}]
                    [v_y=z'_{\sigma_1 y}],
\end{equation}
with \(v_y\) a \(d\)-word array at occupied positions
and zero elsewhere. At most \(2^{Ndw}\) arrays occur in this sum.
\end{lemma}
\begin{proof}
Since \(\sigma_0^2=1\), the first constraints force \(v_y=z_{\sigma_0 y}\).
The second become \(z_{\sigma_0 y}=z'_{\sigma_1 y}\), as required
after reindexing. Each of at most \(N\) positions contributes \(dw\) binary digits.
\end{proof}

For each involution keep the equality at a fixed point
as a local factor. For every transposition use the
exchange in Section \ref{two140} at \(i+1\), making
the lower cycle position the first owner. The two
owners are at different positions. Give each an active
record for the indicator padded to one word, then a record
for each of its \(2X+3\) entries active exactly when
that entry is marked, with the corresponding word.

Use opposite sides at the owners, with side one at
the lower position. Use as name the cycle minimum and
the smaller cycle position, each in \(k\) binary digits, with
an initial segment specifying involution and field. These numbers
are computed locally from the verified triples.

At a fixed point or empty position leave these records
inactive. A distinct initial segment separates the two records
used for the cycle calculation. Thus at most
\(2+2(2X+4)=4X+10\) records are used per position,
with at most \(\tau+O_X(1)\) name binary digits. A common indicator
and the marked words now have exactly one pair of copies
satisfying the new tests.

All unused words are forced
zero. This also verifies equality of the two indicators when
a marked field on one side would be absent on the other.

The construction means the following precise polynomial
identity. In \eqref{inv141} replace the two equality
tests on each transposition by one condition and choose
one of \(U,S,Z\) for each such condition. Sum the products
over \(v\) and over choices with given counts of \(S,Z\).

The result equals the sum of the local weights times
the new matching indicator with those same counts of
active side-one error fields of the two types. This
follows by the unique indices and copies just proved
and the three sums of Section \ref{two140}.

There
are at most \(2N\) conditions. The weights before
replacement in \eqref{inv141} of Lemma~\ref{res:inv141} have norm sum at most
\(2^{NXw}\). The new fields, including the two binary digits
counting an error on its chosen side, may be summed over
and checked against the computed binary digits.

Hence the new
matching input is given by unary reads. All auxiliary
binary digits and weight factors are bounded by \(O_{X,q}(N(s_w+w))\),
with only \(O_{X,q}(Nw)\) auxiliary binary digits outside the
weight formulas. The weight belongs to
\(\mathcal R_{[i+1,i+2)}\) with norm at most
\(2^{O_{X,q}(N(s_w+w))}\). No sort of the \(d\)-word
arrays is used.

\paragraph*{\normalfont\itshape The size across the original sides.}
We bound the number of digits shared across the cuts of
Section~\ref{two140} after the permutation.

Fix all new active flags \(\alpha\), and sum over the
other new data. Write \(P_s\) for the number of active
indicator and marked-word records of involution \(s\),
\(F_s\) for the number of its active error-word records
on both sides. For a nonzero contribution
\[
 |\alpha|=2U+P_0+P_1,\qquad
 F_0+F_1=2\,(\text{number of error choices}).
\]
In fact the sides at all error fields of transpositions
are determined by the original auxiliary indices. For a cut
between inputs and outputs, place the intermediate \(v\)
entirely on the output side when estimating the first
involution, or entirely on the input side for the second.

Summing \(v\) then requires no shared index. A transposition
uses \(2(1+|a|)\) records and \(2f_a\) error fields,
\(f_a\) the number of error binary digits in its indicator.
By \eqref{second140} of Lemma~\ref{res:second140} its bound is
\[
 2(dw+5w/2)-2(1+|a|)w/2+(X+1)w\cdot 2f_a .
\]
A fixed occupied position requires only \(dw\) by enumerating
the input. Empty positions require zero. The two bounds are
therefore \(U(dw+5w/2)-P_sw/2+(X+1)wF_s\).
The smaller is bounded by their average. Since the
original active variables are merely rearranged within
each side and the auxiliary values are constants, the
logarithmic length across the original sides is at most
\begin{align}
 U(dw+3w)-|\alpha|w/4+(X+1)w(F_0+F_1)/2
 &\notag\\[-6pt]
 \le A(dw/2+2w)+Nw/q-|\alpha|w/4
                 +(X+1)w(F_0+F_1)/2 .\label{cost141}
\end{align}
Indeed the mean of the two bounds contains
\[
 U(dw+5w/2)-(P_0+P_1)w/4
 =U(dw+3w)-|\alpha|w/4 .
\]
Use \(U=A/2+f\) and
\(f(d+3)\le N(d+3)/(q(X+3))\le N/q\).
Impossible flag patterns yield
the zero function and require no summands.

\subsection{Packing groups with few active records}\label{sparse142}
We use the injection of Section~\ref{route122} to represent groups with few
nonzero entries.

We give the routing assertion.
Only a polynomial bound in \(j+1\) for the number of
groups and records is essential here. In the size of
the weight a constant depending on \(j\) is harmless.

Let \(a=64N,\ N\le2^k,\ k+6\le w,\ \tau+1\le w\),
\(T\le Nw\) and
\[
 2^{\lfloor T/2\rfloor+1+j}\le W\le2^T .
\]
Suppose there are at most \(W\) groups at each site,
with at most \(2^ja\) records per group and fields
\(\tau,w\). There is a condition \(P\) of the active
flags alone, true whenever there are at most \(aW2^T\)
active records in all, and an exact reduction
\begin{equation}\label{sparse142eq}
 [P]\mathsf{Loc}(W,2^ja,\tau,w)\longrightarrow
 \mathsf{Loc}(W',l(j+1)2^ja,\tau+j,w)
\end{equation}
whenever \(2^jW'\ge l(j+1)^4 W\), with an absolute
integer \(l\). The weight has no auxiliary parameters and its size
and extra binary digits are \(O_j(WNw)\). Pad smaller input
sets by zeros.

\paragraph*{\normalfont\itshape Compressing active groups.}
We apply the sparse representation of Section~\ref{route122} at successive
group sizes.

We first route any marked subset of the \(W\) groups
per site whose total size is at most \(2W2^T/2^\kappa\),
\(0\le\kappa\le j\). The output has at most
\(C_1(j+1)^3 W/2^\kappa\) positions per site with
absolute \(C_1\). The procedure may accept other sets,
but is injective on the marked positions whenever it
accepts. Its graph with \(v\)-digit vectors requires
\(O_j(W(T+v+1))\) per site.

Here are details of the two shifts.
For a list of length \(L_*\) and a positive integer \(b\)
with \(L_*\le2^j b\), compute the least \(r\in[0,j]\)
such that the marked count \(d\le2^r b\), where here
\([0,j]\) includes \(j\). Use the compression of Section
\ref{route122} at size bound \(\min(2^r b,L_*)\) into
an initial segment of length at most \(D(j+1)2^r b\)
for an absolute integer \(D\).

All \(j+1\) compressions
can be run with empty input when their class is not
selected. Pad their outputs on the right and take the
coordinatewise maximum. Binary counting requires
\(O(L_*(1+\log_2(2L_*)))\) and the compressions use
\(O_j(L_*(1+\log_2(2L_*)+v)+b(v+1))\) elementary operations, by
the removal in rounds of Section \ref{route122}.

The length of the occupied initial segment is bounded by
\(D(j+1)(2d+b)\), including for \(d=0\).
Indeed \(r=0\) gives length at most \(D(j+1)b\), whereas
\(r>0\) implies \(2^{r-1}b<d\). For the simultaneous computation,
\(\sum_{r=0}^j 2^r b=(2^{j+1}-1)b\), and even after padding,
the maxima require at most \(jD(j+1)2^j b(v+1)\) binary comparisons
of digits.

Write \(B=D(j+1)\), \(b=\lceil W/2^j\rceil\) and let
\(m_1,m_2\) be the orders of the two site blocks of
Section \ref{route122}. Both are at most \(b\).
Compress as above, retaining a fixed array of length
\(B2^jb\), then translate position \(t\) by the first
block element numbered \(t\bmod m_1\).

On the resulting
array apply the same operation with base \(Bb\) and
the second block, retaining length \(B^22^jb\).
The shifts are permutations. Denote the counts at site
\((g,h)\) after each operation by \(d_1,d_2\). Each
residue class in an initial segment has size at most
the length divided by the modulus plus one. Thus
\begin{align*}
 d_1(g,h)&\le 2B m_1^{-1}\sum_u d(u,h)+Bb+m_1,\\
 d_2(g,h)&\le 2B m_2^{-1}\sum_v d_1(g,v)+B^2b+m_2\\
 &\le4B^2\,2^{-T}\sum_{u,v}d(u,v)+6B^2b
 \le20B^2 W/2^\kappa .
\end{align*}
Test this last bound at every site. Compress once more
with size bound the smaller of the array length and
\(\lceil20B^2W/2^\kappa\rceil\). The ratio of array
length to size bound is at most \(2^j\), giving the
claimed \(C_1\). The intermediate lengths are \(O_j(W)\)
and their binary lengths \(O_j(T+1)\). Including a
presence binary digit in the vector and using fixed translations
therefore gives the asserted size. All acceptance tests
are independent of the vector.

\paragraph*{\normalfont\itshape Separating by the number of active records.}
Classify each group by the least \(0\le\kappa\le j\)
with at most \(2^\kappa a\) active records. Compact
these active records within the group by Section
\ref{route122}, keeping \(C_2(j+1)2^\kappa a\)
places for an absolute \(C_2\).

The size per input
group is \(O_j(a(k+1+\tau+w))\) since its binary length
is at most \(j+k+7\). The order of the retained records
does not affect matching.

For each class mark the groups belonging to it. At
total activity at most \(aW2^T\), the marked count
is at most \(2W2^T/2^\kappa\), using the strict lower
bound \(2^{\kappa-1}a\) for positive \(\kappa\).
Route the compacted lists as whole vectors by the
preceding construction.

Let \(P\) hold when all the acceptance tests hold.
Concatenate \(2^{j-\kappa}\)
routed lists of the same class into one group, adding
the within-group list number in \(j\) binary digits to each
name. Pad the last group and the vacant records with
zeros.

Now no two distinct lists interact and the
number of groups per site is bounded by
\[
 \sum_{\kappa=0}^j
 \left\lceil C_1(j+1)^3W/2^j\right\rceil
 \le(C_1+1)(j+1)^4W/2^j.
\]
Each has at most \(C_2(j+1)2^j a\) records.
Take \(l\ge\max(C_1+1,C_2,1)\). Since \(T\le Nw\)
and \(k+1+\tau+w\le3w\), all sizes fit \(O_j(WNw)\).
Sum over the routed fields and impose the graph and the
acceptance tests by the weight. There is exactly one
accepted output on \(P\), and none otherwise. This
proves \eqref{sparse142eq}.

\subsection{The length estimate for one group}\label{local143}
We apply Sections~\ref{two140} and~\ref{host141} in succession and estimate
the resulting length for one group.

We assemble the identities in Sections \ref{two140}
and \ref{host141}. This proves the estimate. As in Section \ref{recur139}
take \(|J|\le N\le2^k,\ 2k\le\tau\), with \(w\)
at least a sufficiently large constant depending only
on \(x\) times \(\tau+1\). Write \(z\) for the original
records, \(y_j\) for their \(x\)-word fields. Adjoin two
state arrays \(t_0,t_1\) with \(x\) words each per
record. We begin with the function
\[
 [\text{matching on }z]\,[t_0=t_1].
\]
For bookkeeping of polynomial sums give each of the
three choices \(U,S,Z\) a formal monomial \(1,P,Q\),
respectively. The coefficient of \(P^aQ^b\) then selects
exactly \(a\) small and \(b\) divisible terms. Use fresh
markers for the second replacement. The markers do
not enter the Laurent evaluations.

\paragraph*{\normalfont\itshape First replacement.}
Check the original auxiliary indices. For each pair let the
side-one record own \(y_0\) and the side-zero record
own \(y_1\) in Section \ref{two140}.

Use both states
of the side-one record in that identity at \(i\).
For all other records keep the exact state equality.
There are at most \(N\) conditions. Their product,
with the retained indicators and with the three
choices expanded, can be computed by giving each
record its own copy of \(a,m,\theta,\sigma\) from
Section \ref{two140} and requiring equality of the
copies at mates.

For inactive records set all these
data to zero. The marker exponents are read only on
side one. The earlier coefficient in \eqref{step127}
is a zero-one indicator. If the auxiliary indices fail it is
zero throughout.

Keep in the new matching input one record per original
record with the original flags and name, carrying
\(a,m\) padded to one word. For each binary digit of \(a\) add
a record with that activity, original side and name,
and the corresponding word of \(\theta\).

Distinguish
all lists by separate initial segments. On nonzero local weights
these tests impose exactly the original auxiliary indices check
and equality of \(a,m,\theta\) at mates. In fact the
first list forces the indicators equal, and unmarked words
are already zero. The remaining comparisons are those
of the \(\sigma_{hd}\) arrays.

\paragraph*{\normalfont\itshape Second replacement.}
For each \((h,d)\in\{0,1\}\times\{0,\ldots,x+1\}\),
form a list with the old names and sides, activity
\(m_{hd}\) and word arrays \(\sigma_{hd}\). When the
retained tests pass, these are valid auxiliary indices because
\(m\) agrees at mates and vanishes at inactive records.
Unmarked arrays are zero. Apply Section \ref{host141}
at \(i+1\) with \(X=x+1,\ q=2(x+2)\) and begin the
new names by \((h,d)\) in a separate range.

The
previous data are now fixed. The old Laurent weights
belong to \(\mathcal R_{<i+1}\), as required. Equality
at each marker coefficient in \eqref{inv141} and the
distributive law give equality at every combined choice
of the two counts for this step. There are at most
\(4(x+2)N\) new conditions. These two applications of
coefficient extraction are the two instances.

Let \(a_1,a_2\) denote all external summation variables in the two
replacements, including explicit binary digits for each counted
error, obtained by intersecting its flag with the
chosen side. The final summand, without markers, is
\[
 G(z,t_0,t_1,a_1,a_2)=L(z,t_0,t_1,a_1,a_2)
                       [\text{matching on }r(z,t_0,t_1,a_1,a_2)] .
\]
Here \(r\) reads the new records by local unary maps.
The number of records is at most
\[
 (x+4+2(x+2)(4(x+1)+10))N\le100(x+2)^2N.
\]
Write \(s_w=Kwb(w)^3\). There is a constant \(E\)
depending only on \(x\) such that
\begin{enumerate}
\item The new name width is at most \(\tau+E\) and
the total number of auxiliary binary digits at most \(ENw\).
The length of each of the four lists of error flags
is at most \(EN\).
\item \(L\in\mathcal R_{[i,i+2)}\) has ordinary size
at most \(EN(s_w+w)\) and norm at most \(2^{EN(s_w+w)}\).
\item For fixed original arguments and first choices,
the sum of norms of earlier coefficients at the second
step is at most \(2^{EN(s_w+w)}\).
\end{enumerate}
Indeed the binary digits of \(a,m\) have bounded length depending
on \(x\), and there are \(O_x(1)\) words per record at
each step.

The retained matching tests are all included
in \(r\). In particular the original auxiliary indices need no
sorting in the weight. The formulas of Sections
\ref{two140} and \ref{host141} apply independently at
the specified records. For the third bound include the
norm of the first weight and at most \(2^{NXw}\) terms
per list in \eqref{inv141}.

These estimates also hold
on invalid data by using the retained indicator zero
in the earlier coefficient. Enlarge \(E\) to cover the
lower bounds on \(w/(\tau+1)\).

\paragraph*{\normalfont\itshape Factoring at fixed auxiliary indices.}
We separate the two sides of Section~\ref{two140} after fixing the
intermediate indices.

Fix a string \(\nu\) consisting of the original auxiliary indices,
all first indicators \(a,m\), all second active flags, and
the four lists of counted error binary digits. Its length is
at most \(EN(\tau+1)\) after enlarging \(E\). It determines
the new active flags. Let \(A'\) be their total weight
and \(F_1,F_2\) the total counts of errors at the two
steps. Define
\[
 G_\nu(z,t_0,t_1)=
    \sum_{a_1,a_2}[\text{string}=\nu]G(z,t_0,t_1,a_1,a_2).
\]

\begin{inputclaim}[Combined length of the two factorizations]\label{res:length143}
For \(h=0,1\) there are logarithmic length bounds \(B_h\)
for \(t_h\mid(z,t_{1-h})\) satisfying, on strings with
a nonzero summand,
\begin{equation}\label{length143}
 B_0+B_1\le 2|J|xw+9Nw-A'w/4+2(x+2)w(F_1+F_2).
\end{equation}
\end{inputclaim}
\begin{proof}
To prove this let \(p_0\) count the original pairs,
\(p_{hd}\) those marked for \((h,d)\), and
\(\alpha_{hd}\) the second flags of that list.
In the cut for \(t_h\) place on its side precisely
the copies of \(\sigma_{hd}\) at owners of \(y_0\)
for all \(d\), leaving all other intermediate arrays
on the other side.

After fixing the string, the first
matching of \(\theta\)'s gives the shared sums of
\eqref{first140} of Lemma~\ref{res:first140}. The size of that step is at most
\[
 (|J|-p_0)xw+p_0(x+2)w-\sum_d p_{hd}dw .
\]
Here each untouched state equality requires \(xw\).
The original auxiliary indices test belongs on the side of
\(z\). The second lists for \(1-h\) are entirely on
that side. For the others use \eqref{cost141} with
\(A=2p_{hd}\). The total contribution for this cut
is at most
\[
 \sum_d\left(p_{hd}dw+4p_{hd}w+Nw/q
       -|\alpha_{hd}|w/4+(x+2)w F_{hd}\right)
\]
where \(F_{hd}\) counts second errors on one side only.
Indeed for fixed valid auxiliary indices both the cycle indices
and the chosen sides are forced, so conditioning on
the counted binary digits either kills the term or leaves the
fixed-flag formula unchanged. Summation over array
copies on their assigned sides preserves the length.
The \(d\)-terms cancel. Since \(\sum_d p_{hd}\le p_0\)
and \(2(x+2)/q=1\), adding the two bounds gives
\[
 2|J|xw+(12p_0+N)w
       -\tfrac14w\sum_{h,d}|\alpha_{hd}|+(x+2)w F_2 .
\]
The first lists have at most \(4p_0+2(x+1)F_1\)
active records by the bound on \(|a|\) in Section
\ref{two140}. Consequently replacing the sum of the
second counts by \(A'\) requires at most
\(p_0w+(x+1)wF_1/2\). As \(2p_0\le N\), this proves
\eqref{length143}.
\end{proof}

\subsection{Deleting the dense terms and proving the matching estimate}\label{global144}
We discard the dense terms in Section~\ref{local143} and sum the bounds
over the remaining groups.

We now prove \eqref{step139} and hence \eqref{match137}.
For any prescribed integer \(e'\ge1\) we may require
\(c^{e'}\le x\) as well. Let \(l\) be the absolute
constant of Section \ref{sparse142}. Choose \(j\) large,
\(x=2^{\lfloor j/3\rfloor}\), and
\[
 c=64l^2(j+1)^5,\qquad c_2=64l(j+1)2^j .
\]
Then \(100(x+2)^2\le64\cdot2^j\) and
\(c^{\max(8,e')}\le x\), because \(2^{j/3}\) eventually
exceeds every fixed power of \(j+1\). Take \(C\) large
depending only on these constants and \(E\) of Section
\ref{local143}, in particular
\[
 C\ge\max(8(x+2),E+j+10),\qquad c_2^2\le2^C .
\]
We specify below the other sizes to be dominated by \(C\).
They are independent of the table precision. Use the
hypotheses of \eqref{step139} and the interval data of
Section \ref{assembly137}. Put
\[
 M=2^T WN,\qquad \sigma=\left\lfloor M/(8(x+2))\right\rfloor,
 \qquad s_w=Kwb(w)^3 .
\]
In particular \(N\ge1,\ M\ge C,\ W\le2^T\) and
\(\Delta\le Mw\). We may take exactly \(W\) groups per
site by padding, and pad shorter words to \(xw\) binary digits.
Write \(J\) for the actual record set in each group.

\paragraph*{\normalfont\itshape Two selection steps.}
We bound the discarded terms for the first two changes of
Section~\ref{local143}.

\begin{lemma}[Precision of the two replacements]\label{res:prec144}
The triple parameters of Section \ref{two140} obey
\begin{equation}\label{prec144}
 h+2CM\le\lfloor C_0w/32\rfloor\sigma,\qquad
 h+(C_0+\beta)(x+1)wCM\le\lfloor C'_0w/32\rfloor\sigma .
\end{equation}
\end{lemma}
\begin{proof}
Since \(M\ge C\ge8(x+2)\), we have \(\sigma\ge M/(16(x+2))\).
For \(B=C_0,C'_0\), the interval hypotheses give \(Bw\ge32\), hence
\[
 \lfloor Bw/32\rfloor\sigma\ge\frac{BMw}{1024(x+2)} .
\]
Use \(256Ch\le C_0Mw\), \(512C^2\le C_0\) and
\(256C^2(x+2)(C_0+\beta)\le C'_0\). Then
\begin{align*}
 h+2CM&\le\frac{C_0Mw}{128C}\le\frac{C_0Mw}{1024(x+2)},\\
 h+(C_0+\beta)(x+1)wCM
 &\le (1+C(x+1))(C_0+\beta)Mw\\
 &\le \tfrac14 C^2(C_0+\beta)Mw
 \le\frac{C'_0Mw}{1024(x+2)} .
\end{align*}
\end{proof}

Let \(U\) denote the total state set with
\(\log_2|U|=2^TW|J|xw=:S_*\).
For an outer test of exponent \(c_*\) it will suffice
that
\begin{equation}\label{room144}
 c_*+M\big(Ew+E(s_w+w)+E(s_w+2)\big)+s\le h ,
\end{equation}
enlarging \(E\) for the number of conditions. Apply
\eqref{step127} to the product over the \(2^TW\)
groups of Section \ref{local143}, incorporating the
outer test into the old weights for each fixed pair
of outer indices. In the first step the count is at
most \(M\), with old norm sum at most \(2^{c_*}\).

By the marker identities this gives the sum over first
choices subject to each of the two global counts being
at most \(\sigma\). For the second step absorb this
restriction in the old weights. Their norm sum is at most
\[
 2^{c_*+MEw+ME(s_w+w)}
\]
by counting first choices and using the earlier coefficient
bound of Section \ref{local143}. The number of conditions
is at most \(EM\). Hence \eqref{prec144} of Lemma~\ref{res:prec144} and
\eqref{room144} imply \eqref{ineq127} twice. Write \(D_*\)
for the intersection of the four count restrictions.
We have proved
\[
 \mathsf{Loc}(W,|J|,\tau,xw)[t_0=t_1]
 \Longrightarrow_{i,2,c_*}
 \Phi=\sum_{\mathbf a}[D_*]\prod_b G_b ,
\]
where \(b\) ranges over site and group, and \(\mathbf a\)
over both arrays of choices. Each step has zero rank
correction. If the actual fields are shorter, the
indicators on the left are evaluated with their padded
arguments.

\paragraph*{\normalfont\itshape The third step.}
Apply Section \ref{sparse142} to the resulting records
with name width \(\tau+E\).

Indeed \(k+6\le w,\ \tau+E+1\le w,\ W\ge2^{\lfloor T/2\rfloor+1+j}\).
Use its condition \(P\). Let \(\Phi'\) insert \([P]\)
in \(\Phi\). Partition the discarded terms by their
tuple of strings \(\boldsymbol\nu\) of Section
\ref{local143}. Both \(D_*\) and \(P\) are constant
on each part. Thus a discarded part is exactly
\(\prod_b G_{\nu_b}\). Ignore parts with no nonzero
summand. For the others
\[
 \sum_b A'_b>64M,\qquad
 \sum_b(F_{1b}+F_{2b})\le4\sigma .
\]
By \eqref{length143} of Proposition~\ref{res:length143} the two logarithmic length bounds
satisfy
\begin{align*}
 \sum_b(B_{0b}+B_{1b})
 &\le2S_*+9Mw-16Mw+8(x+2)w\sigma\\
 &\le2S_*-6Mw .
\end{align*}
Assign each part to the cut with smaller total bound,
breaking ties in favor of zero. This choice depends only on
\(\boldsymbol\nu\), since the counts in the bounds are fixed
on the part. For that cut \(h'\in\{0,1\}\),
\[
 \prod_b 2^{B_{h'b}}
 \le 2^{\frac12\sum_b(B_{0b}+B_{1b})}
 \le 2^{S_*-3Mw}.
\]
Multiplication of the local factorizations gives this length
for the entire part, with the same cut at every site.
There are at most \(2^{EM(\tau+1)}\le2^{Mw}\)
strings. Consequently either sum has length at most
\(2^{S_*-2Mw}\le |U|/2^\Delta\) on its cut.
Its norm is at most \(2^{MEw+ME(s_w+w)}\), by counting
the original assignments only once. Lemma
\ref{res:deletion127} at \(i+2\) now gives
\(\Phi\Longrightarrow_{i+2,1,c_*}\Phi'\).

\paragraph*{\normalfont\itshape Including the succeeding box.}
Let \(g=[P]\mathsf{Loc}\) on the new records. By \eqref{sparse142eq}
(Section~\ref{sparse142}) it reduces exactly to the function in the premise
of \eqref{step139}, since
\[
 2^j W'\ge l(j+1)^4 W,\qquad
 \tau+E+j\le\tau+C,\qquad 64l(j+1)2^jN=c_2N .
\]
The first inequality is \(cW\le c_2 W'\). Thus \(g\)
has a box at \(i+3\) with tuple
\(p'=p+(0,O_j(V),O_j(V),0,0)\), \(V=WNw\), by
\eqref{mid121}. We have
\[
 \Phi'=\sum_{\mathbf a} L_*(z,t_0,t_1,\mathbf a)
          g(r_*(z,t_0,t_1,\mathbf a)),\qquad
 L_*=[D_*]\prod_b L_b .
\]
The translated size of \(L_*\) is
\(O_x(WN(s_w+w)+(T+1)^2)\), without auxiliary parameters.
For each of four totals sum the \(O_x(WN)\) binary digits at
a site in a binary tree. At level \(j'\) there are
at most \(\lceil O_x(WN)/2^{j'}\rceil\) additions on
\(j'+1\) binary digits, contributing \(O_x(WN)\) altogether by
\(\sum_{j'\ge1}(j'+1)2^{-j'}=3\) and padding to
a power of two.

Add across successive coordinate
translations, requiring \(O(T+1)\) binary digits per sum since
\(EWN\le2^T\). Compare with \(\sigma\) at every site.
This enforces \(D_*\). Also \((T+1)^2\le W\) for
\(T\ge10^8,\ W\ge2^{\lfloor T/2\rfloor}\), by induction
in steps of two.

For precision, let \(V'\) be the state set of the box
of \(g\). First multiply both sides of the three-step
comparison by the identity on \(V'\). Then in the test
for that box sum over \(z,t_0,t_1,\mathbf a\) at each
fixed value of \(r_*\), with weight \(L_*\).

The new norm exponent is at most \(c_*+MEw+ME(s_w+w)\).
For the first factorization fix \(t_0\) and perform the
sum over \(z,t_1,\mathbf a\) in the column factor.
For the second fix \(t_1\) and sum over \(z,t_0,\mathbf a\)
in the first factor. Both lengths increase by at most
\(|U|\), so the rank allowance in both comparisons is
the one for \(U\times V'\).

The resulting formula
sums over \(\mathbf a\) with weight \(L_*\) and uses the
box output of \(g\) at \(r_*\). Its norm exponent is
at most \(m_{p'}2^T+MEw+ME(s_w+w)\). The extra state
uses \(W|J|xw\le xV\) binary digits per site.

All increments in size and norm exponent per site,
including \eqref{room144} divided by \(2^T\) for the
terms involving \(M\), are bounded by
\(C_* K V b(w)^3\) with \(C_*\) depending only on
\(x,j,l,E\). This follows from \(w\ge1,\ s_w\ge w\)
and the preceding counts.

Choose \(C\ge C_*\) as well
as satisfying the initial lower bounds. Thus
\(c_*+(m_p+CKVb(w)^3)2^T+s\le h\) supplies both
\eqref{room144} and the test allowance for \(p'\).
This proves \eqref{step139} with three steps and
establishes \eqref{match137} by Section \ref{recur139}.

\section{Consistency and completion of the finite obstruction}\label{topic43}
Two orderings of the same data give the consistency estimate in
Section~\ref{assembly137}. We choose both word lengths simultaneously and
check all bounds needed for the contradiction in Section~\ref{rank113}.

\subsection{Consistency by two types of sorting}\label{radix145}
We express consistency of the records in Section~\ref{digit136} by two
sorting operations.

We give the two exact reductions. One is a
signed sum, the other has unique extensions. In this subsection the fields of a consistency record are its
name and value, without any other flags.

\paragraph*{\normalfont\itshape The signed reduction.}
We separate the two signs before testing consistency as in
Section~\ref{digit136}.

For \(N\le2^k\) we have
\begin{equation}\label{signed145}
 \mathsf{Loc}(W,N,\tau,u)\longrightarrow
 \mathsf{Cons}(W,N,\tau+1,u+2(k+1)).
\end{equation}
Assign distinct codes \(e_j\in\{0\}\times\{0,1\}^k\) to the positions
\(j\) of each group. The new name is the pair consisting of the activity
indicator and the old name.
Introduce as the value a word
and two codes \(b_0,b_1\). When inactive, force the
entire value zero.

When active, require the word to
be the original one and \(b_\rho=e_j\) at a position
of side \(\rho\). Include at each record the sign
\((-1)^{b_0(0)+b_1(0)}\). These constraints use one
ternary factor per value binary digit and one for the sign, so
the binary digit count and size are at most
\(WN(u+2k+2)\) and \(WN(u+2k+3)\), respectively.

Among active positions of a given name consistency
forces the same word and both codes. Repetition on a
side is impossible by injectivity. If both sides occur,
the codes are uniquely determined and the sign is one.
If only one occurs, toggling the first binary digit of the free
code pairs the assignments with opposite signs. Inactive
names make a unique contribution one. Taking the product
of these sums proves \eqref{signed145}.

\paragraph*{\normalfont\itshape A stable sort by a single matching test.}
We impose the order of equal keys by the matching condition of
Section~\ref{global144}.

For a list of \(m\le2^\tau\) words of \(b\) binary digits,
and an ordering key read from some of those binary digits, sum over
the sorted list and an original index for each output.
Match the \(m\) inputs with their fixed indices on one
side to the \(m\) outputs with their proposed
indices on the other.

All are active. Require the
output keys to be nondecreasing, with indices strictly
increasing within ties. This uses
\(O(m(b+\tau+1))\) binary digits and factors by adjacent binary
comparisons. The matching enforces a bijection and the
tie rule forces exactly one order even on repeated
words.

The same proof permits a list of blocks, ordered
by a key computed from a block by a linear size formula.

\paragraph*{\normalfont\itshape Sorting by digits in blocks.}
We apply the matching test of Section~\ref{global144} successively to
blocks of binary digits.

\begin{inputclaim}[Consistency by successive digit blocks]\label{res:radix145eq}
Let \(G,B,\beta,L,d\ge1\). Assume
\[
 N\le GB\beta,\quad \tau+1\le Ld,\quad
 Ld+u+1\le b,\qquad B+L2^d\le n_*,
 \qquad n_*\beta\le2^{t_1},\quad Gn_*\le2^{t_2}.
\]
Then
\begin{equation}\label{radix145eq}
 \begin{aligned}
 &\mathsf{Cons}(W,N,\tau,u)\\
 &\longrightarrow\mathsf{Loc}(WLG,2n_*\beta,t_1,b)
                \cdot\mathsf{Loc}(WL,2Gn_*,t_2,\beta b).
 \end{aligned}
\end{equation}
The extra binary digits and size are at most an absolute constant
times
\[
 (L+1)WGn_*\beta(b+t_1+t_2).
\]
\end{inputclaim}
\begin{proof}
Pad groups of records together to keep the stated size bound.
Within each group encode the name in \(Ld\) binary digits including
a flag distinguishing real records from padding. Store
the value and a presence binary digit, padding to \(b\) binary digits.
Lay out the real records in order among \(G\) consecutive
strips of \(B\) blocks of \(\beta\) positions each.

Vacancies are zero with presence zero and are ignored
in the order. Sort stably in \(L\) passes on successive blocks
of \(d\) binary digits, least significant first. At the start
of pass \(a\), numbered from zero, each strip has
\(B+a2^d\) blocks. After each pass the previous order
among records with the same new digit must be preserved.

In each strip use the single matching sort on individual
words, with \(n_*\beta\) available positions including
new blank words. Give each original position its index.
Require the real output to be ordered by digit and
then by original index. Start the first nonempty digit
at a block boundary at the beginning of the strip.

Pack
each digit consecutively starting at the next free
block, with blanks at the end of each partial block.
Fill all remaining blocks with blanks in increasing
order of their original indices, using this same order
also for the blanks inside partial blocks. For \(m_j\)
real occurrences of digit \(j\), the number of blocks
used is
\[
 \sum_{j<2^d}\lceil m_j/\beta\rceil
 \le \beta^{-1}\sum_j m_j+2^d\le B+(a+1)2^d .
\]
Thus the specified arrangement exists uniquely. To
verify it, scan each block for an initial real segment,
a single digit there, and zero data in the rest. Require
all empty blocks last. Between consecutive nonempty
blocks require increasing digit, allowing equality
only after a full block.

Within equal digits check
increasing indices including across boundaries. Carry
the last blank index through the scan to check their
increasing order. A digitwise switch stores the previous
index whenever the current position is real, and a
second one does the same for blanks.

Each test and
update requires \(O(b+t_1)\) per position. The word
matching uses the input indices and these proposed
indices as above. Thus this is a stable rearrangement
of the real subsequence with a uniquely prescribed
placement of padding.

Next sort all \(Gn_*\) blocks as whole words of length
\(\beta b\), by digit with empty blocks last, breaking
ties by old block index in strip order. Use the second
matching test. The output, read without blanks, is
the stable sort of the original real list on this digit,
since at equal digits the order within strips was
preserved and the old strips are taken in order.

At least \(G(n_*-B-(a+1)2^d)\) trailing blocks are
empty. Discard just that many and reshape the initial segment
into \(G\) strips of \(B+(a+1)2^d\) blocks. These are
fixed reads of wires. Induction on the passes proves
that the final real subsequence is sorted on the
full names.

A last scan retaining the preceding real
record checks equality of values at equal names,
giving exactly consistency.

All intermediate data can be summed over, imposing each
scan with ternary elementary operations and each permutation with its
matching test. There is a unique extension of an
accepted input. In particular there is no factorial
multiplicity for the blank words. The two scans and
the two sets of matching arguments per pass use
\(O(Gn_*\beta(b+t_1+t_2))\) binary digits and factors per
group.

The flags and all tested indices are either
individual wires or constants. Thus the arrows have
the prescribed unary reading maps, and repeating the
construction at each site uses no auxiliary parameters.
\end{proof}

\subsection{The consistency estimate}\label{rec146}
We iterate the sorting operations of Section~\ref{radix145} and bound the
volume of all intermediate arrays.

We prove \eqref{cons137} by the recursion. Fix \(e'\ge1\) and the
constants of Sections \ref{recur139} and \ref{global144}
with \(c^{e'}\le x\). The integer \(C_3\) will depend
only on these constants and \(e'\). Write
\[
 H=b(T)+1,\qquad B_0=5C+60,\qquad
 V(W,k)=W2^{2k}(k+1).
\]
Call the consistency problem of size \((W,k)\) the
family with at most \(W\) groups, at most \(2^{2k}\)
records and total field width at most \(B_0 k\).

\paragraph*{\normalfont\itshape Choosing a fixed decrease in the number of digits.}
We choose a decrease independent of the list length in
Section~\ref{radix145}.

Choose fixed \(r\ge1,\ \mu\ge2\) with
\[
 (4B_0+2)\mu\le x^r,\qquad
 A^{e'}\le\mu^2,\qquad A=32(2B_0+1)c^r .
\]
Indeed with \(\mu=\lfloor x^r/(4B_0+2)\rfloor\) the
ratio \(\mu^2/A^{e'}\) is bounded below for large \(r\)
by a positive constant times \(x^r\). Put
\[
 L_*=2\mu B_0+1,\quad l=b(T)+2,\quad
 w_0=n(C_1+1)(7T)^5,\quad \beta=x^l w_0 .
\]
Thus \(\beta\ge T\), and \(\log_2\beta=O(H)\) by
\(n\le T\). Take \(k_t\ge C_3(n+H^2)\) so large that
for \(k_t<k\le T,\ d=\lfloor k/\mu\rfloor\),
\begin{equation}\label{d146}
 d\ge\max(n,rC+1),\qquad
 4L_*\beta c_2^r\le2^d .
\end{equation}
This is possible since the binary logarithm of the
left side of the last inequality is \(O(H)\) with
fixed constants. We also require \(k_t\ge C+C_1+1\).

\paragraph*{\normalfont\itshape One recursive step.}
We estimate the change of volume under one application of
Section~\ref{radix145}.

Suppose \(W\ge2^{\lfloor T/2\rfloor+k_t}\) and
\(V=V(W,k)\ge(C_1+1)v_0\). We will bound the size by
a constant times \(H^4 V\), subject to that bound fitting
in \(2^T\). Choose
\[
 w=n\left(\left\lfloor(5C+48)d/n\right\rfloor+1\right),
 \qquad b_*=x^r w .
\]

\begin{lemma}[Widths of the digit blocks]\label{res:width146}
With the preceding choices, \(48n\le w\le(5C+49)d\),
\(C(4d+rC+1)\le w\), and
\begin{equation}\label{width146}
 4d+rC+w+4d+3\le B_0d,\qquad
 B_0k+1\le L_*d,\qquad L_*d+B_0k+1\le b_* .
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{d146}, \(n\le d\) and \(rC+1\le d\). Thus
\[
 (5C+48)d<w\le(5C+48)d+n,\qquad
 8d+rC+w+3\le(5C+60)d .
\]
Since \(\mu d\le k\le2\mu d\),
\[
 B_0k+1\le(2\mu B_0+1)d=L_*d,\qquad
 2L_*d\le(4B_0+2)\mu d\le x^r d\le b_* .
\]
\end{proof}

Set
\[
 \gamma=4\beta c_2^r,\quad B=\lfloor2^{2d}/\gamma\rfloor,
 \quad G=2^{2(k-d)+3},\quad G_*=c_2^rG .
\]
By \eqref{d146}, \(B\ge L_*2^d\), and rounding down
loses at most a factor two. Hence
\[
 4\cdot2^{2k}\le G\gamma B\le8\cdot2^{2k},
 \qquad G2^{2d}=8\cdot2^{2k}.
\]
In \eqref{radix145eq} of Proposition~\ref{res:radix145eq} use \(G_*,B,\beta,L_*,d\),
\(n_*=2B,\ b=b_*,\ t_1=4d,\ t_2=2k+3\).
The size bound \(G_*B\beta\ge2^{2k}\) and width requirements
follow from these inequalities. In particular
\(2B\beta\le2^{2d}\) and \(2G_*B\le2^{2k+3}\).
This leaves exactly the following two local matching
problems, with columns giving groups, records, name
binary digits and word binary digits:
\[
 \begin{array}{c|rrrr}
 &\#\text{groups}&\#\text{records}&\text{name}&\text{word}\\\hline
 1& WL_*G_*&4B\beta&4d& b_*\\
 2& WL_*&4G_*B&2k+3&\beta b_*
 \end{array}
\]
The graph size and extra binary digits of the arrow are \(O(V)\),
because \(G_*B\beta\le2\cdot2^{2k}\) and
\(b_*+4d+2k+3=O(k+1)\).

For the first case apply \eqref{step139} successively
\(r\) times. At stage \(a=0,\ldots,r\) the data are
\[
 U_a=WL_*G c^a c_2^{r-a},\quad N_a=c_2^a4B\beta,\quad
 \tau_a=4d+aC,\quad u_a=x^{r-a}w .
\]
In particular \(cU_a=c_2U_{a+1}\), \(N_a\le2^{2d}\)
and \(U_a\ge W\). For \(a<r\) use record exponent
\(2d\) in \eqref{step139}, with shorter width \(u_{a+1}\)
divisible by \(n\) and at least \(48n,C(\tau_a+1)\).
Also \(N_a\ge T\) and
\[
 U_a N_a w=c^a W L_* G\gamma B w\ge V,\qquad
 U_aN_a u_a=(c/x)^a W L_* G\gamma B b_*=O(V).
\]
Here \(L_*w\ge k+1\). Thus \(v_0\le U_aN_a u_{a+1}\)
and \(CU_aN_a\le2^T\) once a fixed multiple of \(V\)
fits. The increments require \(O(KH^3 V)\) in size and
norm exponent per site, \(O(V)\) in state, and no
auxiliary parameters, since \(b(u_a)=O(H)\). The final signed
reduction \eqref{signed145} at exponent \(2d\) requires
\(O(U_r N_r B_0d)=O(V)\) by the same estimates.
Its total field width fits by \eqref{width146} of Lemma~\ref{res:width146}.
It requires only the consistency problem at \(i+3r\)
with
\[
 W'=c^r WL_*G,\qquad k'=d .
\]
The essential volume bounds are
\begin{equation}\label{vol146}
 W'\ge W,\qquad V\le V(W',d)\le AV/2 .
\end{equation}
In fact the volume ratio is \(8c^r L_*(d+1)/(k+1)\).
Use \(L_*d\ge k+1\) for the lower bound and
\(L_*(d+1)\le2(2B_0+1)(k+1)\) for the upper bound.

For the second case let \(k_b=\lceil\log_2(4G_*B)\rceil\).
Then \(1\le k_b\le2k+3\le3T,\ b(k_b)\le l\). In
\eqref{loc139} use \(u=\beta b_*\) and bottom width
\(x^{l-b(k_b)}w_0 b_*\), divisible by \(n\) and at
least \(C_1(7T)^5\). This covers the fifth power since
\(2k+3+k_b+T\le7T\). The required volume can be taken
as
\[
 v_b=WL_*2^{k_b}\beta b_*=O(V).
\]
Indeed \(2^{k_b}\le8G_*B\), and
\(v_b\ge WL_*G\gamma B w\ge V\).
The lower bound with \(2^{\lfloor T/2\rfloor+C_1}\)
holds since \(WL_*\) is larger. The remaining bounds
are \(C_1v_0\le V,\ C_1v_b\le2^T\), the latter again
by allowing a fixed multiple of \(V\).
This case takes at most \(3l\) steps and requires
\(O(KH^4 V)\) in size and norm exponent and \(O(HV)\)
in state, since \(b(\beta b_*)=O(H)\).

Place the second case after all steps for the first
case, including its recursive box. Use \eqref{both136}
and \eqref{mid121}. We have proved the following with
fixed \(D_0\) sufficiently large, \(D_*=D_0H^4\) and
\(E_*=3r+3l\). If \(D_*V\le2^T\), a box with tuple
\(p\) for the smaller problem starting at \(i+3r\)
gives one for the original problem at \(i\) with tuple
\begin{equation}\label{step146}
 p+(E_*,KD_*V,KD_*V,0,D_*V).
\end{equation}
Require room for the full interval and pad unused steps
at the end. The bounds defining \(D_0\) are uniform
in \(T,n,k,W,K\). In particular \(K\) is factored out
of the size and norm, and the bounds on \(2^T\)
are independent of \(K\).

\paragraph*{\normalfont\itshape Termination and the final volume.}
We sum the volumes of the successive lists and verify the length bound of
Section~\ref{radix145}.

If \(k<\mu^j\), \(k\le T\), the same lower bounds on
\(W,V\) hold, and \(A^j D_*V\le2^T\), the tuple
\[
 (jE_*,KY,KY(k_t+1)^2,0,Y),\qquad Y=A^jD_*V ,
\]
suffices whenever the interval fits. Indeed for
\(k\le k_t\) sort on name and compare adjacent values.
The size is \(O(W2^{2k}(B_0k+1)(2k+1)^2)\) by Section
\ref{code119}, covered by enlarging \(D_0\). This
includes \(j=0\). Otherwise \(d<\mu^{j-1}\) and by
\eqref{vol146} the recursive volume with its multiplier
is at most \(Y/2\). The increment \(D_*V\le Y/2\)
proves the induction by \eqref{step146}.

Finally set \(k=k_3\) and
\(W=\lfloor v/(2^{2k}(k+1))\rfloor\). The bounds in
Section \ref{assembly137} give \(W\ge W_3\) and
\(W\ge2^{\lfloor T/2\rfloor+k_t}\) since
\(T^{C_3}\ge k+1\). Thus \(v/2\le V\le v\) and
\(V\ge(C_1+1)v_0\) for \(C_3\ge2(C_1+1)\).
For \(k>0\) take \(j=1+\lfloor\log_\mu k\rfloor\).
Then
\[
 (A^{j-1})^{e'}\le \mu^{2(j-1)}\le k^2\le z^{e'},
 \qquad A^j\le Az\le z^2
\]
by \(C_3\ge A\). For \(k=0\) use \(j=0\).
Since \(j\le H\) and \(H\ge2\), a fixed increase
of \(C_3\) ensures \(jE_*,D_*\le H^{C_3}\le\lambda\).
Consequently \(Y\le z^2\lambda v\le2^T\).
Enlarging the tuple to \eqref{cons137} completes the
proof. Together with Section \ref{global144} this
establishes both assertions used in Section
\ref{assembly137} under their stated size hypotheses.

\subsection{Simultaneous choice of the two word scales}\label{scale147}
We choose the two word lengths for Section~\ref{assembly137} so that the
matching and consistency estimates apply simultaneously.

We give the parameter verification
in powers of a common base. We absorb fixed constants
and powers of its logarithm by strict inequalities of
exponents. The order of choice is important because
the constants for the final table depend on \(e'\).

\paragraph*{\normalfont\itshape Parameters independent of the base.}
Fix the graph constants \(a,e\ge1\) of Section
\ref{iter130} and the constants \(K,n_0\) of Section
\ref{perm126}, increasing them first as required by
Sections \ref{pack128}--\ref{port134}.

Use the
notation \(K_f,n_f\) for the constants in Section
\ref{cross125} at the final value \(x+1\).
Define the following integers, used only as exponents:
\begin{align*}
 g_*&=464,\quad A=466a,\quad \alpha=12A+11,\quad
 I=g_*+2\alpha,\quad A'=aI,\\
 L&=1021(A'+I),\qquad t=A'+L+1,\qquad e'=2t+8 .
\end{align*}
Now choose \(x,C,C_1,C_2,C_3\) as in Sections
\ref{global144}, \ref{recur139} and \ref{rec146},
and \(K_f,n_f,\beta_f\) for this \(x+1\). Put
\[
 u=(1040+2C_2)t,\qquad
 P_2=A+I+A'+u+1,\qquad
 q_*=2A+2u+I+A'+L .
\]
These exponents are fixed henceforth. The letter \(A\)
here is numerical, distinct from the set of auxiliary
positions. Similarly \(q_*\) here is an exponent and
does not denote a graph width.

Let \(Z=2^\zeta\) with \(\zeta\) an integer tending
to infinity. Write \(F\preceq G\) if
\(F\le C_* (1+\zeta)^{C_*}G\) for some fixed constant
\(C_*\), and \(F\asymp_*G\) if both comparisons hold.
Products and fixed positive powers preserve these
comparisons. For every fixed \(\epsilon>0\),
\(F\preceq G\ \Longrightarrow\ F=o(Z^\epsilon G)\), by
taking logarithms. Define
\[
 k_3=Z^t,\qquad \Omega=10k_3,\qquad M=2^\Omega,
 \quad \ell+1=u\zeta,\quad T'=\Omega+(g_*+A+1)\zeta,
 \quad T=T'+\ell+1 .
\]
Thus \(T\asymp_* Z^t,\ b(T)=O(\zeta)\) and exactly
\begin{equation}\label{scale147eq}
 2^T=M Z^{g_*+A+1+u}.
\end{equation}
All displayed powers \(MZ^{-v}\) for fixed integer \(v\)
are integers for sufficiently large \(\zeta\). Writing
\(\ell+1\) as a multiple of \(\zeta\) changes the
rounding convention by one binary digit. We check
the bounds with this convention.

\paragraph*{\normalfont\itshape The two table extensions.}
Use \(I_1=466\zeta,\ I_2=I\zeta,\ T_2=P_2\zeta,\ l_2=L\zeta\). The two word
lengths are \(w_1=Z^u\) and \(w_2=Z^L\). Use denominators
\(D_1=Z^{25(A'+I)},\ D=Z^{2L}\). For the parameters \(C,C',n\) of
\eqref{common126} (Section~\ref{sub126part1}) use \(Z\) raised to the
entries in the following table.
\[
 \begin{array}{c|ccc}
 &C&C'&n\\\hline
 1&2A+2&4A+3&12A+10\\
 2&3A'+2I+3&6A'+4I+5&18A'+12I+16
 \end{array}
\]
In each case the second exponent exceeds the first and
the third exceeds three times the second by one.
Indeed \(C'/C\ge Z\) and
\[
 \frac{n}{(C+C')^3}\ge\frac{n}{8(C')^3}=\frac Z8 .
\]
Thus for \(Z\ge\max(K,8n_0)\) we have
\(C'\ge KC,\ n\ge n_0(C+C')^3\). The third
exponent is strictly below the corresponding word
exponent, so \(n\mid w_i,\ Kn\le w_i\). The largest
sum of second and third exponents is \(24A'+16I+21
<25(A'+I)\), giving \(K(C+C')n\le D_1\).

In each case use \(s_{0i}=K w_i b(w_i)^3\), enlarging
\(K\) before fixing the exponents to cover the base
functions. Write \(e_i,b_i,\xi_i,m_i^{\rm tab}\)
for the entries of \eqref{common126}, in order.
Then \(m_i^{\rm tab}=s_{0i}\asymp_* w_i\), and
\(e_i,b_i\asymp_* Cw_i,\ \xi_i\asymp_* C'w_i\)
with that case's \(C,C'\). The floors lose at most
a factor two for large \(Z\).

Use \(k_0=eI_1,\ k=eI_2+1,\ B=Z^{10}\),
\(i=1+k_0,\ j=i+Bk,\ k'=6b(T)+Z,\ r=j+1+Bk'\).
The ceilings of the truncation data are
\[
 \begin{array}{c|cccc}
 \text{index}&0&[1,i)&[i,j)&[j,r)\\\hline
 H&h&h_1&h_2&h
 \end{array}
\]
where, putting \(U=M2^T\),
\begin{align*}
 h_0&=MZ^{22},& h&=h_0 2^T+1,&
 h_1&=UZ^{A+g_*+1},& h_2&=UZ^{A'+I+2},\\
 \Delta&=U,&s&=UZ^{11},&
 c_1&=UZ^{23},& c&=UZ^{g_*+13}.
\end{align*}
Here \(c\) is the test exponent of Section \ref{box121}.
Since \(h<h_1<h_2\), both extensions are flat at
their respective starting points, as are their
subintervals. The intervening index \(j\) has height
\(h\), giving flatness from \(j+1\) onward.

\paragraph*{\normalfont\itshape The two factor layouts.}
In Section \ref{pack128} take \(J=M_{\rm lay}=aI_i+1\)
for the group depth and the exponent there denoted \(M\).

Take \(\gamma_1=Z^{g_*},\ \gamma_2=Z^I\).
These are at most \(2^{I_i}\), and
\(2^{aI_i+1}\gamma_i\le w_i\). For the first extension
the old family is empty. For the second it has arity
\(a_0=K Z^{12A+10}\) and at most \(2eI_1\) tables,
by Section \ref{perm126}. The exponent bound is \(D_1\)
and the old indices precede each \(i_a=i+ak\) of
Section \ref{assembly137}, where the subscript \(a\)
now ranges over the colors. Use name lengths
\(\zeta,\ 4a_0+\zeta\), respectively. Indeed
\[
 6561+aI_1<2^\zeta,\qquad
 6561+2eI_1\,4^{a_0+1}+aI_2<2^{4a_0+\zeta} .
\]
These accommodate the base lists of Section \ref{word129}.
Their argument bounds \(r_0\) are \(a+1,\ a_0+a+1\).
For the ordinary size estimate of the first factor,
\(q\) in Section \ref{pack128} may be a sufficiently
large fixed multiple of \(1+\zeta\), since the first
list has \(O(1+\zeta)\) entries. Only the norm and
layout of the second factor are needed.

Write \(W_i,U_i\) for the positions and controls of these
layouts, \(n_{E_i}=|U_i|+w_i|W_i|\), and \(m_{E_i}\)
for the exponent in \eqref{norm128}. Equations
\eqref{layout128} and \eqref{norm128} give
\[
\begin{array}{c|ccccc}
 &|W_i|& |U_i| & n_{E_i}& m_{E_i}&q_{0i}\\\hline
 1&Z^A&Z^{2A+g_*}&Z^{A+u}&Z^{A+g_*+u}&Z^{A+g_*}\\
 2&Z^{A'}&Z^{2A'+I+\alpha}&Z^{A'+L}
       &Z^{A'+I+L+\alpha}&Z^{A'+I}
\end{array}
\]
where entries are upper bounds in the sense of
\(\preceq\). Indeed the widths \(d_*\) of Section
\ref{pack128} are respectively \(O((1+\zeta)^2)\)
and \(\preceq Z^\alpha\), with \(\alpha<A'+I\).
The binary digit counts \(n_{E_i}\) are also bounded below by
the displayed powers, using just the positions.
Take \(y_2\) to be the maximum of 1, \(n_{E_1}\)
and the stated ordinary size bound \(L_{\rm op}s_{01}q^{50}\),
where \(L_{\rm op}=(aI_1+2)2^{aI_1+1}\gamma_1\).
Thus \(y_2\asymp_*Z^{A+g_*+u}\). The original factor
of Section \ref{assembly137} is \(E=E_1\).

\subsection{Checking the graph and selector bounds}\label{params148}
We verify the inequalities of Section~\ref{iter130} at the scales fixed in
Section~\ref{scale147}.

Use Section \ref{scale147} and write \(U=M2^T\)
as there. Specify
\begin{align*}
 \pi&=MZ^{-u},& n_R=n_P=n_A&=\pi/Z,&
 d_0&=\pi Z^{A+g_*+1},\\
 Q&=MZ^{-q_*},& R&=QZ^{-A'-I},&
 |J|&=Q2^{T_2+l_2}=MZ^{1-A-u}.
\end{align*}
Here the integers \(Q,R\) are those of Section
\ref{assembly137}. For the ordinary position set of
Section \ref{arrays116} write \(Q_{\rm ord}\), so
\(|Q_{\rm ord}|=B\pi\). All positions can be named
in \(T\) binary digits since \(B\pi+2n_P+n_A<2^T\).
For \eqref{routenum122} take \(q=Z^{22}\),
\(b_0=10\zeta\) and \(N=B\pi\). Indeed
\[
 qB2^{\lfloor T/2\rfloor+3}=o(N),\qquad
 \frac{q n_R}{BN}=Z,\qquad b_0\le T .
\]
For the first comparison use
\(2^{T/2}=M^{1/2}Z^{(g_*+A+1+u)/2}\) and
\(M^{1/2}/Z^d\to\infty\) for every fixed \(d\).
Since \(1+\lfloor\log_2q\rfloor=O(\zeta)\),
Section \ref{route122} applies with \(c_\psi\preceq Z^{44}\).

\paragraph*{\normalfont\itshape The two tensor comparisons.}
We check that both tensor substitutions of Section~\ref{assembly137} use
the same precision.

Use \(y=MZ^{g_*}\) and
\[
 n_1=9y2^{T'},\qquad n_2=(a_0+3)^2 y_2 2^{T_2},\qquad
 N_1^*=Z^A n_1,\quad N_2^*=Z^{A'} n_2 .
\]
These last two numbers are the bounds denoted by \(n_*\)
in the two uses of Section \ref{pack128}. We have
\begin{align*}
 n_1&=9UZ^{g_*-u},&
 n_2&\asymp_*Z^{2A+2u+A'+2I-1},\\
 n_x&=2^{T_2+l_2}n_{E_1}\asymp_*Z^{q_*+1}.
\end{align*}
For \(n_2\) use \(2(12A+10)+g_*=I-2\).
The hypotheses of Section \ref{iter130} on arity and
initial size follow from
\[
 3\le Z^{466},\quad a_0+3\le Z^I,\quad
 9y Z^A/2^{T'}=9/Z,\qquad
 (a_0+3)^2 y_2 Z^{A'}/2^{T_2}\preceq Z^{-3}.
\]
Choose cutoffs
\[
 \sigma_1=M^2 Z^{2g_*+1},\quad
 \sigma_2=R2^T Z^{2A+I+2u+g_*},\quad
 \sigma_3=Z^{2A+2u+I+g_*+1}.
\]
For the first tensor take global and individual
cutoffs \(\sigma_1\), and for the second take global
\(\sigma_2\) and individual \(\sigma_3\).
Indeed \(Z^A\sigma_1=n_1/9\) and
\(Z^{A'}\sigma_3/n_2\preceq Z^{g_*+2-I}\).
The two copy counts are \(Q_1^*=1,\ Q_2^*=Q2^T\).
Consequently, writing \(D_i^*=Q_i^*N_i^*\), one has
\[
 D_1^*/U=9 Z^{A+g_*-u},\qquad
 D_2^*/U\asymp_*Z^{A'+I-1-L}.
\]
The following table lists exponents of \(Z\) after
division by \(U\), up to \(\asymp_*\):
\[
\begin{array}{c|cc}
 &1&2\\\hline
 h_i&A+g_*+1&A'+I+2\\
 D_i^*w_i&A+g_*&A'+I-1\\
 e_i\sigma_i&A+g_*+2&A'+I+3+g_*\\
 b_i D_i^*&3A+g_*+2&4A'+3I+2\\
 \xi_i\sigma_i&3A+g_*+3&4A'+3I+5+g_*
\end{array}
\]
For example \(\sigma_1/U=Z^{g_*-A-u}\) and
\(\sigma_2/U=Z^{g_*-2A'-I-L}\), by
\eqref{scale147eq}. For the test exponents use
\(c_1=UZ^{23}\) and \(c_2^{\rm test}=UZ^{g_*+14}\),
respectively. Both are \(o(h_i)\), as is \(s\).
For clarity put \(R_i=D_i^*(w_i+2s_{0i}+m_i^{\rm tab}+3)\).
Since \(s_{0i},m_i^{\rm tab}\asymp_*w_i\), the table gives
\[
\begin{array}{c|cc}
 & i=1&i=2\\\hline
 R_i/h_i & Z^{-1}& Z^{-3}\\
 (h_i+2D_i^*)/(e_i\sigma_i)&Z^{-1}&Z^{-1-g_*}\\
 (h_i+b_iD_i^*)/(\xi_i\sigma_i)&Z^{-1}&Z^{-3-g_*}
\end{array}
\]
with each entry an upper bound in the sense of \(\preceq\).
Every ratio tends to zero. This proves \eqref{budget130}
for both choices. In the second use the required
\(c+A_1 2^T\) is smaller than \(c_2^{\rm test}\),
since \(A_1=|J||W_1|w_1\preceq MZ\).

\paragraph*{\normalfont\itshape The first plan.}
The input count in words is
\((B\pi+n_A)2^T\), and the binary digit count per site
\(w_1(B\pi+n_A)\le y\).
For mode zero take \(F_0=B|J|2^T\).
Dividing the size inequality of Section \ref{pack128}
by \(2^T\), its two terms on the left are bounded by
\[
 2a(I_1+2)n_1/2^T\preceq \pi Z^{g_*},\qquad
 2\gamma_1(B\pi+n_A)\preceq\pi Z^{g_*+10}
\]
whereas \(F_0\,2^{A\zeta+1}\gamma_1/2^T
=2\pi Z^{g_*+11}\). Mode one may have any sufficiently
large size bound since it is unused. The selector and
pair bounds follow from
\[
 N_1^*/(d_0 2^T)=9/Z,\qquad
 an_1/(2^{I_1} n_P 2^T)=9a/Z .
\]
In Section \ref{plan123} the expression \(A_*\) is
\(\preceq\pi Z^{A+g_*+11}\) using the controls of
Section \ref{scale147}. The graph width \(q_{01}+10T\)
is \(\preceq Z^t\), and the quantity called \(K\)
in Section \ref{translate120} is
\(\preceq\pi Z^{t+12}\), since \(n_L\preceq\pi Z\)
and \(c_\psi\preceq Z^{44}\). Take
\(x_*=\pi Z^{1032t}\). Then
\[
 A_*(q_{01}+10T)^{1030}=o(x_*),\qquad
 KT^5=o(x_*),\qquad x_*<2^T .
\]
Here \(A+g_*+11<2t\) and \(u>1032t\).
This proves the size hypotheses for \eqref{conv118}.

\paragraph*{\normalfont\itshape The second plan.}
We apply the second choice of scale from Section~\ref{scale147} to the
remaining comparison.

For the two modes of Section \ref{bad135} choose
\[
 F_0=Z^{2A+2u+I+2},\qquad
 F_1=Z^{2A+2u+2I+A'+2}.
\]
The input count in words is \(n_x/Z^L\). Thus
\[
 \frac{n_2+\gamma_2 n_x/Z^L}{F_0 Z^{A'}\gamma_2}
       \preceq Z^{-1},\qquad
 \frac{Z^{A'}n_2}{F_1 Z^{A'}}\preceq Z^{-3}.
\]
These margins absorb the fixed factors and the factor
\(I_2+2\) of Section \ref{pack128}. Take
\[
 \Lambda=(P_2+L+A+u+A'+I+2)\zeta,\qquad
 x_2=Q Z^{5t+1}.
\]
Indeed \(F_1 n_{E_2}\preceq Z^{q_*+A'+I+2},\ n_x\preceq Z^{q_*+1},\ 2^\Lambda
=Z^{q_*+A'+I+3}\). The bounds on \(N_2^*\),
\(q_{02}\) and \(F_e2^{A'\zeta+1}\) follow as well.
Finally
\[
 \frac{2eI_2\sigma_2}{\sigma_3R2^T}=\frac{2eI_2}{Z},
 \qquad (Q+R+1)T^5=o(x_2),\qquad
 Q N_2^*\preceq M Z^{A'+I-1-L}<2^T
\]
for large \(Z\), and \(x_2<2^T\).
This checks \eqref{bad135eq} with \(x_2\) in place
of the first graph allowance.

\paragraph*{\normalfont\itshape Uniformity of the first factor.}
We make explicit the order of the choices in
Sections \ref{loop118}, \ref{box121} and \ref{plan123}.

At the first scale take the entire list of the \(3^8\)
ternary sign functions applied coordinatewise and multiplied
over the word, together with the additional types of
Section \ref{word129} for \([1,i)\). Fix their names and
argument embeddings once. Equations \eqref{layout128}
and \eqref{norm128} then describe one function \(E_1\)
for \emph{every} translated formula of size at most \(y\)
on the specified input.

Indeed the choice of a formula
affects the permutations and local data on \(X\), but the
factor of Section \ref{pack128} reads those data only
through its controls and position arguments. Unused operations
have name zero with all argument indices zero. Each contributes
one and has just one assignment. An unused group with
zero positions therefore also contributes one.

Fix the routes of Section \ref{route122} and the resulting
input convention of Section \ref{route117}. For each color
\(a\), the second formula to which the graph construction
is applied is now fixed, namely
\[
 (x_g)_g\longmapsto\prod_{g\in G_{T_2+l_2}} E_1(x_g).
\]
It uses the old tables on \([1,i)\) even when its new
indices start at \(i_a>i\). The independent summations
in Section \ref{assembly137} give at most \(y_2\) auxiliary
binary digits and \(y_2\) factors per site. Regrouping its binary digits
uses \(2^{T_2}n_{E_1}\) words, hence \(n_x\) binary digits.
In particular no size estimate for an ordinary formula
for \(E_2\) enters this step.

Once the estimates below give \eqref{local121}, fix all
\(M_a\) and all terminal functions. The family indexed by
\(\mathfrak p\) in \eqref{integer118} thus has fixed
terminal functions. The construction with auxiliary parameters gives one
\(U_*\) for that whole family. Apply the first construction
to this \(U_*\) using the already fixed \(E_1\).

Section \ref{plan123} gives one \(\mathfrak p\) valid
for all tests in \eqref{conv118}. Only then specialize
the auxiliary parameters to \(\delta\) for that \(\mathfrak p\) and
use the tests indexed by \(x,y\). The terminal functions
are unchanged by both specializations.

\subsection{Closing the finite obstruction}\label{end149}
We substitute the estimates of Section~\ref{params148} into the matrix
comparison of Section~\ref{chain115} and obtain the contradiction of
Section~\ref{rank113}.

\begin{theorem}[The finite four-cycle obstruction]\label{res:ob101}
In the notation of Section~\ref{sub101part1}, there exist
\(\delta>0\) and \(C\in\mathbb N\) such that for arbitrarily large \(N\)
and every positive integer \(J\),
\[
  J\le 2^{\delta N}\quad\Longrightarrow\quad
  \neg\mathcal M(N,J,2^{-CN},2^{-2CN}).
\]
\end{theorem}
\begin{proof}
Suppose \eqref{ob101} fails. Retain the choices of
Section~\ref{scale147} and Section~\ref{params148}. In particular
\(U=M2^T\) and the large parameter is \(Z=2^\zeta\).

\paragraph*{\normalfont\itshape The third arrow and the terminal indicators.}
For the digit table use \(d=2L\zeta\), so \(2^d=D\).
By Section \ref{scale147},
\[
 (D_1+1)m_{E_2}\preceq
 Z^{25(A'+I)+A'+I+L+\alpha}=o(Z^{2L}).
\]
Since \(j\preceq Z^{10}\), \(n_{E_2}\preceq Z^{t-1}\),
we have \(n_{E_2}+(j+1)(d+1)+3\le k_3=Z^t\).
The counts of Section \ref{assembly137} satisfy
\[
 QF_0=RF_1=MZ^{2-A'-L},\qquad
 J_3 k_3=2MZ^3 .
\]
Take \(W_3=2^{\Omega-2k_3}Z^{4-t}\), an integer
for large \(Z\). Thus \(2J_3\le W_3 2^{2k_3}\).

For the second arrow of Section \ref{bad135} we claim
\begin{equation}\label{arrow149}
 a_2,\ s_2\preceq M Z^2,\qquad
 \alpha_{p_2}\preceq Q Z^{7t+1}.
\end{equation}
Indeed \((Q+R)N_2^*\preceq MZ^{A'+I-1-L},\ Qn_x\preceq MZ,\ J_3 n_{E_2}\preceq MZ^2\). In \eqref{slotsize135}
the graph sizes summed with multiplicities \(Q,R\)
are bounded by
\[
 J_3\,2^{A'\zeta+2}(q_{02}+3\Lambda)^{1020}
 \preceq M Z^{2-L+1020(A'+I)} .
\]
The sorting multiplier \((\Lambda+l_2+1)^3\)
is polynomial in \(\zeta\). All terms involving
\(Q(k+1)T,\ (k+1)T^2,\ x_2T^4\) are \(o(M)\)
since \(q_*>9t+1\). This proves \eqref{arrow149}.
Consequently the precision needed at the last index
of each second extension follows from
\[
 c+(A_1+a_2+2(J_3k_3+1))2^T+s=o(h_2).
\]
In particular the tuple of the three arrows satisfies
\(m=m_{p_*}+a_{p_*}\preceq MZ^3\),
\(s_{p_*}\preceq MZ^3\).

Use the following parameters for the final interval:
\[
 v_0=M,\quad v=MZ^5,\quad \lambda=z=Z,\quad k_t=Z^{74},
 \quad C_0=Z^{23},\quad C'_0=Z^{24},\quad n=Z^{73}.
\]
Indeed \(n_f(C_0+C'_0)^3=o(n)\),
\(32(x+2)(C_0+\beta_f)=o(C'_0)\). Thus the table
of Section \ref{cross125} exists. Also \(n\le T\),
\(\Delta=v_0 2^T\), and
\[
 256Ch=o(C_0v_0 2^T),\quad 512C^2=o(C_0),\quad
 256C^2(x+2)(C_0+\beta_f)=o(C'_0),\quad
 (C_0+C'_0+\beta_f)n=o(D).
\]
For the first matching test the group count of records is
\(|J||W_1|+\pi+n_R+2n_P+n_A\preceq\pi Z\).
For the second the count is \(Q+R\) and the width
\(N_2^*+n_x\asymp_* Z^{q_*+1}\), since
\(A'+I-1<L\). Thus record count times width in either
test is \(\preceq MZ=o(v)\). Each width is at least
\(Z^u\), hence exceeds \((3T)^{C_2}\) eventually.
Each is at most a fixed power of \(Z\), so multiplying
by \(2^{\lfloor3T/4\rfloor+C_2}\) gives \(o(M)\)
by \eqref{scale147eq}. Finally \(C_2v_0\le v\),
\(C_2v\le2^T\), proving applicability of \eqref{match137}.

For \eqref{cons137} we have \(k_3\le T,\ k_3^2\le Z^{e'},\ (b(T)+1)^{C_3}=o(Z),\ C_3(n+(b(T)+1)^2)=o(k_t)\). Moreover
\[
 W_3 2^{2k_3}(k_3+1)\le2MZ^4,\qquad
 \lfloor T/2\rfloor+2k_3+k_t+C_3\log_2 T
 \le7k_3+o(k_3)<\Omega .
\]
Here \(k_t=o(k_3)\) because \(t>74\). The last two
conditions follow from \(C_3v_0\le v\) and
\(z^2\lambda v=MZ^8\le2^T\).

Adding the three boxes and the size of the arrows
as in Section \ref{assembly137} gives
\begin{align*}
 a_p,\ m_p&\preceq MZ^8,&
 s_p&\preceq MZ^{156},&
 \alpha_p&\preceq \pi Z^{5+11t}+QZ^{7t+1}.
\end{align*}
Indeed the two logarithms of the word widths are
\(O(\zeta)\), and \((k_t+1)^2\preceq Z^{148}\).
In fact the two matching steps use \(3b(T)\) indices each
and the consistency step uses \(Z\). Thus \(k_p=6b(T)+Z=k'\)
and the last box ends at \(j+1+Bk'=r\).
The number of state indices available per site is
\[
 n_t=(B-1)\pi2^\ell=(Z^{10}-1)M/2,\qquad
 a_p/n_t\preceq Z^{-2}.
\]
Hence \eqref{local121} holds for every color.

\paragraph*{\normalfont\itshape Returning to the empty table family.}
Only the digit tables at indices \(0,\ldots,j\) and the final four-cycle
tables at \(j+1,\ldots,r-1\) are used in the terminal formulas. Indeed the
first and second families supplied the functions being replaced, while
\eqref{digit136eq} (Section~\ref{digit136}) reads the coefficients of the
second factor by fixed binary data.

The retained
weights of the first two arrows use empty tables.
Pad the terminal tables to a common arity
\(a_f\le d+1+8n+8\). Their number is at most
\(r\preceq Z^{11}\). Take \(b_f=Z^{74}\) in Section
\ref{code119}. Then \(r2^{a_f}\le2^{b_f}\) and
\(2D<2^{b_f}\).

Use \eqref{total120} with \(s_B=s_p+n_t,\ \alpha_B=\alpha_p\).
The graph term \(x_*T^4\preceq\pi Z^{1036t}=o(M)\).
The terminal term is \(\preceq MZ^{166}\), and the
transfer and transposition terms are \(\preceq MZ^{54}\)
by \(c_\psi\preceq Z^{44}\) and \(\ell=O(\zeta)\).
Thus
\[
 s_0\preceq MZ^{166},\qquad
 \alpha_0\preceq\pi Z^{1034t}+\pi Z^{15+11t}+QZ^{7t+11}.
\]
In particular \(\alpha_0+T=o(M/Z)\), whereas the
available set of auxiliary positions has size \(2^{\ell+1}n_A=M/Z\).
Since \(b_f=o(k_3)\), we have \(2^{b_f}=o(M)\).
Lemma~\ref{res:tables119} gives
\(s_1\preceq MZ^{166+222}=MZ^{388}\).
Use accumulator width \(3T\). In fact
\[
 \log_2\big((s_1+1)2^{b_f+T}\big)
 \le\Omega+T+b_f+O(\zeta)=2T+o(T).
\]
Also \(\log_2 D=O(\zeta)\) and all the heights
have logarithm \(\le2T+O(\zeta)\), verifying the
two strict accumulator bounds. Formula \eqref{prog119} of Lemma~\ref{res:prog119}
now gives
\[
 s_*\preceq MZ^{388+74}+Z^{11+2t}+MZ^{22}
             \preceq MZ^{462}.
\]
Since \(n_z=2^{\ell+1}(B\pi+n_A)\le2MZ^{10}\),
\(10(h_0+n_z+s_*)+T+1\le y=MZ^{464}\).
Also \(\lfloor h/D\rfloor+1\le c_1\).
Thus Section \ref{loop118} gives \eqref{loop115}.

\paragraph*{\normalfont\itshape The two rank inequalities.}
Take \(g=UZ^{11},\ m_3=UZ^9,\ m_1=UZ^{g_*+2}\)
in Section \ref{box121}. Indeed \eqref{sizes116} gives
\[
 n_S=\log_2|S|=UZ^{10}/2,\qquad
 \log_2|\Gamma|=U(Z^{A+g_*+1-u}+3/Z)=o(U).
\]
Hence \(g\ge\log_2(|S||\Gamma|)\).
We have \(h/D=o(U)\), \((m+m_p)2^T\preceq UZ^8\)
and
\[
 |J|(|W_1|w_1+m_{E_1})2^T\preceq UZ^{g_*+1}.
\]
This proves the required bounds on \(m_3,m_1\). More explicitly,
\begin{align*}
 \frac{(B+2)(g+m_1)}{c}
 &=\frac{(Z^{10}+2)(Z^{11}+Z^{g_*+2})}{Z^{g_*+13}},
 \\
 \frac{(B+3)(g+m_3)+s}{h}
 &\le\frac{(Z^{10}+3)(Z^{11}+Z^9)+Z^{11}}{Z^{22}} .
\end{align*}
Both are \(O(Z^{-1})\). For the first of
\eqref{end113}, \(n_S+\log_2(64r)<s\).
For the second, distinguish the two uses of the heights.
The first comparison is a scalar substitution extended by
the state identity, with zero correction as in
Section~\ref{fixedproduct127}. The nonzero corrections arise
from Lemma~\ref{res:deletion127} in the final interval
\([j+1,r)\), where the ceiling is \(h\). Thus interpolation
uses \(2Dh+1\) as in Section~\ref{laur114}. For the entry
bound we may use \(h_{\max}=\max(h,h_1,h_2)=h_2\).
Here \(\log_2 h_{\max}=\log_2 U+(A'+I+2)\log_2 Z=O(T)\).
Thus
\[
 \log_2(4r)+r\log_2(2Dh+1)+\log_2|\Gamma|
       +\log_2(h_{\max}+r+n_S+9)
 \preceq Z^{11+t}+\log_2|\Gamma| .
\]
Indeed \(r\preceq Z^{11}\), \(T\asymp_* Z^t\) and
\(\Delta=U=2^{\Omega+T}\). With \(R\) as in
Proposition~\ref{res:loop115},
\[
 \frac{\log_2(R(h_{\max}+r+n_S+9))}{\Delta}
 = Z^{A+g_*+1-u}+\frac3Z+
 O\left(\frac{(r+1)T}{2^{\Omega+T}}\right)\longrightarrow0 .
\]
In particular the second inequality of \eqref{end113} is strict.
For all sufficiently large \(\zeta\), put \(N=|S|\) and let
\(P_1,P_2\) be the two corrections. The argument of
Proposition~\ref{res:loop115} gives
\[
 \left\|\tfrac12 I_N-(P_1+P_2)\right\|_{\mathbb R/\mathbb Z,\infty}
 \le 2r\,2^{-s}\le(32N)^{-1},
 \qquad
 \operatorname{rank}(P_1+P_2)\le RN\,2^{-\Delta}
 <\frac{N}{h_{\max}+r+n_S+9}.
\]
Since \(\|P_1+P_2\|_\infty\le r2^{h_{\max}+1}\),
this contradicts \eqref{pack113} of Proposition~\ref{res:pack113}.
We have proved the incompatibility
of \eqref{cycle111} and \eqref{perm111}. Sections
\ref{cubic108}--\ref{cut112} deduced both from failure
of \eqref{ob101}. This proves \eqref{ob101} and supplies
the finite obstruction used in Section \ref{four101}.
\end{proof}

\part{Matrix ranks and rational limits}\label{partranks}

\section{Regularized tensor values and rational limits}\label{topic44}
We return to the limit used in Section~\ref{type77}. Changes of matrix and
direct sums reduce the comparison to two successive limits, one involving
ranks and the other dimensions of filtered spaces.

\subsection{Regularized values and weighted types}\label{weight150}
In this subsection we return to the tensors of Section~\ref{type77} and define
their regularized values by taking powers of fixed type.

Theorem~\ref{res:ob101} supplies \eqref{ob101}. The flat
construction of Section \ref{four101}, followed by the
minimality argument of Section \ref{min92}, gives the
flat used in Section \ref{liou91}. With the separation,
half-plane and boundary estimates proved above this is
the input for \eqref{joint83}.

We now prove the tensor
laws used in passing to the preliminary functions, in
the notation of Sections \ref{type77} and \ref{cong83}.
Fix the positions and write \(G=G(y)>0\). We work with
nonzero tensors, omitting zero terms from decompositions.

\subsubsection{Local laws}\label{sub150part1}
We record the operations on local tensors that are compatible with the
limit in Section~\ref{type77}.

Integer maps on the legs do not increase \(A_l\):
apply the maps to each summand of a decomposition,
keeping its valuation allowance. The rational value
does not increase and the new entries are integral
linear combinations of the old ones. The same holds
for \(B_l\) by tensor powers, and for \(F_l\) by
extending the maps by the identity on auxiliary factors.
In particular bijective changes of letters preserve all
three values. For \(\lambda\in\mathbb Q^\times\),
\[
 A_l(\lambda T)=A_l(T)-v_l(\lambda),\qquad
 B_l(\lambda T)=B_l(T)-v_l(\lambda),\qquad
 F_l(\lambda T)=F_l(T)-v_l(\lambda).
\]
Indeed multiply all summands by \(\lambda\), adding
\(v_l(\lambda)\) to each allowance, and use the
inverse for the reverse inequality. On powers the
valuation shift is multiplied by the power.

For any nonzero entry \(\lambda\) of \(T\) and any
auxiliary product \(Z\) of Section \ref{type77},
projection to that entry gives
\[
 B_l(T\otimes Z)\ge B_l(\lambda Z)=F(Z)-v_l(\lambda)
\]
by the last conclusion of Section \ref{cong83}. Hence
\(-v_l(T)\le F_l(T)\le F(T)-v_l(T)\), and in particular
all defining infima are finite. For another auxiliary
product \(Y\) we have
\begin{equation}\label{unit150}
 F_l(T\otimes Y)=F_l(T)+F(Y).
\end{equation}
The lower bound restricts the infimum to \(Y\otimes Z\),
using \(F(Y\otimes Z)=F(Y)+F(Z)\). For the upper bound
apply subadditivity of \(B_l\) and \(B_l(Y)=F(Y)\).
Similarly independent choices of the two auxiliary
products give \(F_l(T\otimes T')\le F_l(T)+F_l(T')\).
For \(a\ge1\), the power limit gives
\(B_l(T^{\otimes a})=a B_l(T)\). Applying the defining
inequality of \(F_l(T)\) with \(Z\), and subadditivity,
gives
\[
 aF_l(T)\le B_l(T^{\otimes a}\otimes Z^{\otimes a})-aF(Z)
 \le B_l(T^{\otimes a}\otimes Z)-F(Z).
\]
Take the infimum and use the product upper bound to
obtain equality \(F_l(T^{\otimes a})=aF_l(T)\).

\begin{lemma}[Subadditivity after regularization]\label{res:sum150}
For \(G>0\) and a finite family of nonzero tensors \(T_i\) with \(\sum_iT_i\ne0\),
\begin{equation}\label{sum150}
 \Phi\left(\sum_i T_i\right)\le
 G\log\sum_i e^{\Phi(T_i)/G}\qquad(\Phi=F_l,F).
\end{equation}
\end{lemma}
\begin{proof}
Concatenating decompositions gives
\(e^{A_l(\sum T_i)/G}\le\sum_i e^{A_l(T_i)/G}\).
For every \(\epsilon>0\) there are constants \(C_i\)
such that
\(A_l(T_i^{\otimes m})\le m(B_l(T_i)+\epsilon)+C_i\)
for every \(m\ge0\), by the limit and the finitely many
initial terms. Expand the \(n\)-th power of the sum,
permuting tensor factors to group equal \(T_i\)'s.
The multinomial theorem gives
\[
 e^{A_l((\sum_i T_i)^{\otimes n})/G}
 \le e^{(\sum_i C_i+n\epsilon)/G}
           \left(\sum_i e^{B_l(T_i)/G}\right)^n.
\]
Take logarithms, divide by \(n\), and let \(n\to\infty\),
then \(\epsilon\downarrow0\). For \(F_l\) choose an
auxiliary \(Z_i\) within \(\epsilon\) for each \(T_i\).
With \(Z=\bigotimes_i Z_i\), use \(B_l(Z_j)=F(Z_j)\) to obtain
\begin{align*}
 B_l(T_i\otimes Z)-F(Z)
 &\le B_l(T_i\otimes Z_i)+\sum_{j\ne i}F(Z_j)-F(Z)\\
 &\le F_l(T_i)+\epsilon .
\end{align*}
Thus
\[
 F_l\Big(\sum_iT_i\Big)
 \le B_l\Big(\sum_i T_i\otimes Z\Big)-F(Z)
 \le G\log\sum_i e^{F_l(T_i)/G}+\epsilon .
\]
Let \(\epsilon\downarrow0\) to obtain \eqref{sum150}.
For \(F\) use \eqref{directexact79} of Proposition~\ref{res:directexact79}
and Section~\ref{cong83}.
\end{proof}

The same laws imply monotonicity under the polynomial
degenerations. Suppose integral polynomial
matrices \(A_v(t)\) on the legs give
\[
 (\bigotimes_v A_v(t))T=t^e S+O(t^{e+1})
\]
as a polynomial identity through degree \(e\).
In the \(n\)-th power take the coefficient of \(t^{ne}\).
It is \(S^{\otimes n}\) and is a sum of at most
\((ne+1)^{|V|}\) images of \(T^{\otimes n}\) by
integral maps, obtained by fixing the degree taken
at each leg of \(A_v(t)^{\otimes n}\). Equation
\eqref{sum150} gives
\(n\Phi(S)\le n\Phi(T)+G|V|\log(ne+1)\).
Division and passage to the limit prove the claim.
For \(F\) the same proof permits rational coefficients.

\paragraph*{\normalfont\itshape The type supremum.}
We express the supremum of Section~\ref{type77} in terms of the
multiplicities of the factors.

Let \(T\) have finite alphabets \(X_v\) and real weights
\(b_v(x)\). For maps \(c_v:X_v\to D_v\) through which
the weights factor, write \(b_v(x)=\beta_v(c_v(x))\).
Let \(T_{n,\tau}\) restrict \(T^{\otimes n}\) on each
leg to words with the prescribed counts \(\tau_{vd}\)
of \(c_v\)-values. Write
\[
 P_n(c)=\max_{\tau:T_{n,\tau}\ne0}
 \frac{\Phi(T_{n,\tau})+\sum_{v,d}\beta_v(d)\tau_{vd}}{n}.
\]
The maximum exists for \(T\ne0\), since repetition of
any nonzero entry supplies an admissible type. It is
bounded above by \(\Phi(T)+\sum_v\max b_v\) by coordinate
projection. Define \(\mathcal W_\Phi(T,b)=\sup_n P_n({\rm id})\).

Refining a type to exact letter counts gives projections
with the same weight, and the coarse type is their sum.
Thus
\[
 P_n({\rm id})\le P_n(c)\le P_n({\rm id})
       +G\sum_v |X_v|\log(n+1)/n .
\]
For any fixed type of length \(m\), its \(q\)-th power
is a projection of the corresponding type of length
\(qm\) with counts multiplied by \(q\). Hence
\(P_m(c)\le P_{qm}(c)\), proving equality of the two
suprema. To obtain the estimate at every \(n\), begin
with a maximizing coarse type of length \(mn\) and
split the positions into \(m\) successive blocks of
length \(n\).

Decompose by the counts in each block.
There are at most \((n+1)^{m\sum_v |D_v|}\) terms,
each a product of block types whose weights add to
the given weight. By \eqref{sum150} of Lemma~\ref{res:sum150} and the product
upper bound,
\[
 P_m(c)\le P_{mn}(c)\le P_n(c)+
         G\sum_v |D_v|\log(n+1)/n .
\]
Taking the supremum over \(m\) proves both bounds
needed in Section \ref{type77}, with \(D_v\) the
disjoint union of the second and first indices. On a
nonzero type all counts on the first leg outside the
columns vanish, and the weight is
\(\sum_i a_i(\beta_i-c_i)\). In particular the
quantity there is exactly
\begin{equation}\label{weighted150}
 V_\Phi(\beta)=m\{\mathcal W_\Phi(T,b)-L(\log m+b_j)\}.
\end{equation}
The local and rational suprema use the same types.

\subsection{Changes of tests and block sums}\label{mat151}
The local functions of Section~\ref{add76} must respect changes of
matrix and direct sums. We prove both laws for \(q_l\)
under the rational comparison of Section~\ref{type77}.

Write \(W=\mathcal W_{F_l}\), \(Y=\max(E_0\cup\{0\})\).
By the triangle perimeter formula
\[
  G=\tfrac12(L+\alpha_jY+\sqrt{L^2+\alpha_j^2Y^2}),
  \qquad 0\le G-L\le\alpha_jY .
\]
Write \(D_S(d)\) for the diagonal of size \(d\) on legs
\(S\), with singleton letters elsewhere. On tensoring
by it and keeping the weights on the original letters,
\begin{equation}\label{extra151}
 W(T\otimes D_S(d))=W(T)+g(S)\log d ,
\end{equation}
where \(g(S)\) is half the perimeter for those legs.
Indeed choose types ignoring the new letters. At length
\(n\) each restricted tensor has acquired exactly
\(D_S(d^n)\), so \eqref{unit150} applies.

If integral maps on the legs carry \(T\) to \(T'\) and
each nonzero matrix entry goes from a letter of weight
\(b\) to one of weight \(b'\le b\), then \(W(T')\le W(T)\).
To see this, project the image in degree \(n\) to one
target type.

Insert the decomposition by all source types
before applying the maps. For a nonzero contribution there
is a tuple of words giving a nonzero product of matrix
entries, so the source weight dominates the target weight.
Apply \eqref{sum150}, charging at most
\(G\sum_v |X_v|\log(n+1)\) for the sum.

Divide by \(n\)
and pass to the limit by Section \ref{weight150}.
The argument also allows a uniform excess \(h\) in the
sum of the output weights per copy, at error \(h\).

\paragraph*{\normalfont\itshape Matrix operations.}
Take \(M'=PMQ\) as in
Section \ref{add76}.

Let \(k'\) be the number of new
columns. If the number of covectors is positive then \(k'>0\).
Use \eqref{extra151} with \(S=\{u\}\cup E_0\) and \(d=k'\).
With \(a\) the copied index, use the maps
\[
 (i,\omega,a)\mapsto Q_{ia}\delta_{(a,\omega)},\qquad
 (r,\omega)\mapsto\sum_b P_{br}\delta_{(b,\omega)},\qquad
 (i,z,a)\mapsto\delta_{(a,z)}
\]
on \(u,v,e\), respectively, on basis vectors. At \(e\)
send unused incompatible letters to zero. Whenever
\(Q_{ia}\ne0\), the flags agree, so do their centering
constants, and \(\beta'_a-c'_a\le\beta_i-c_i\).
The resulting coefficient is \(\sum_{r,i}P_{br}M_{ri}Q_{ia}\).
Thus \(W'\le W+\alpha_jY\log k'\). The inverse of \(P\) forces equality of numbers of covectors. Equation
\eqref{weighted150} and the inner limit give \(q_l'\le q_l\).

For the upper triangular test multiply the second block
of columns on \(u\) and the first block of covectors on \(v\)
by \(t\). Each diagonal block has degree one and the
upper right block degree two. These actions commute
with every type projection.

At length \(n\), on a type
nonzero for the diagonal test, the coefficient of the
lowest degree \(n\) is its restricted diagonal tensor.
The degeneration estimate of Section \ref{weight150}
therefore gives the required comparison on every such
type and hence on \(q_l\).

Multiplying column \(i\)
by \(l\) multiplies each restricted tensor by \(l^{a_i}\).
The loss \(a_i\) in \(F_l\) cancels the increment \(a_i\)
from raising \(\beta_i\) by one. This gives equality
whenever both tests are allowed.

A permutation of the atoms of the finite coordinate
space acts letter by letter on balanced words. It
preserves the sizes of the partition classes and induces
bijections of their word alphabets. Reindexing the
first block of a direct sum at \(u,v\) by this permutation
of words and at \(e\) by the induced bijections gives
the renaming identity.

The block indices make these maps
independent of the identity maps used on the other block.

\paragraph*{\normalfont\itshape Subadditivity, doubling and translation.}
We derive the three identities used for the preliminary functions in
Section~\ref{add76}.

For two blocks of positive numbers of covectors \(m_i\), let
\(m=m_1+m_2\), and write \(W_i,V_i\) for their values.
In a type of the sum, let \(a\) be the number of positions
in the first block. Split according to the set of these
positions.

All legs have the same set in any nonzero
entry. Each of the \(\binom na\) pieces is, up to order
and zero padding, a product of two restricted tensors.
Its value plus weight is at most \(aW_1+(n-a)W_2\),
with empty factors contributing zero. Thus
\[
 W_{12}\le G\log(e^{W_1/G}+e^{W_2/G})
\]
by \eqref{sum150} and the binomial theorem. Put
\(d_i=\log m_i+V_i/(m_i L)\). Subtracting \(Lb_j\)
inside the comparison before taking limits gives
\[
 V_{12}\le m\{G\log(\exp(Ld_1/G)+\exp(Ld_2/G))-L\log m\}.
\]
For \(a_i=Ld_i\), put \(p_i=e^{a_i/G}/\sum_j e^{a_j/G}\).
Then
\[
 \frac{d}{dG}\left(G\log\sum_i e^{a_i/G}\right)
 =-\sum_i p_i\log p_i\in[0,\log2].
\]
Thus replacing \(G\) by \(L\) introduces an error at most
\(m(G-L)\log2\le m\alpha_jY\log2\), tending to zero
at fixed \(L\) as \(j\to\infty\). For bounded \(V_i\),
\[
 \sum_i m_i e^{V_i/(m_iL)}=m+(V_1+V_2)/L+O(L^{-2}).
\]
The \(V_i\) are bounded on a set of the ultrafilter by
Section \ref{type77}. Taking limits proves subadditivity.
For two identical blocks the tensor is exactly the old
tensor times the full diagonal of size two. Hence
\(V_{12}=2V_1+2m_1(G-L)\log2\) by \eqref{extra151},
giving doubling. A block with no covectors contributes no
nonzero entries and may be deleted.

The integrality of \(Q\) in the column comparison
is essential. For instance,
fix one prime \(l\), use two identical trivial indices
and denote the one-covector value by \(q_l(M;\beta)\).
For \(M=(1,1)\) one may delete the column of smaller
shift, and recover it by copying the other column
with coefficient one. By the diagonal law,
\[
 q_l((1,1);(0,b))=b\qquad(b\ge0).
\]
The prime column operation above gives
\[
 q_l((1,l);(0,1))=q_l((1,1);(0,0))=0.
\]
Allowing \(Q=\operatorname{diag}(1,1/l)\) at unchanged
shifts would imply \(1\le0\), even though both test
matrices are integral and contain the coordinate
column. The rational column invariance used later
for \(J\) has no such valuation term.

Raise all shifts in block one by \(c\), writing \(s(c)\)
for that test. On this block alone every type acquires
\(nc\), so \(q_l(s(c))=q_l(s)+m_1c\). With an arbitrary
second block \(s'\), the function
\[
 c\longmapsto q_l(s(c)\oplus s')-m_1c
\]
is convex by the type supremum and passage to limits.
It is bounded above by \(q_l(s)+q_l(s')\) on the whole
line. Any nonzero secant slope would contradict this
bound by extending the secant in the direction of
increase. Thus it is constant, as required.

\subsection{An independent flag in one block}\label{ctx152}
We adjoin a flag on an independent coordinate to one summand of
Section~\ref{mat151} and compute its contribution.

Split \(I=I_1\sqcup I_2\),
enlarging the first support by unused coordinates. Let
all first-block flags \(x_i\) live on \(I_1\) and the
common flag \(z\) on \(I_2\). The second block can use
all of \(I\). We must replace \(x_i\) by \(x_i+z\)
simultaneously without changing the limiting value.
At positive levels addition means recording both classes.

\paragraph*{\normalfont\itshape Changing the word set.}
We compare the supremum in Section~\ref{weight150} for two different sets
of words.

Write \(W_R(b)\) for the value with an arbitrary fixed
second block and a first block using a finite nonempty
word set \(R\), full word at \(u,v\), and prescribed
class maps \(R\to R_{i,e}\) at the other legs. The
entries \(b_i\) are the first-block weights including
any centering.

A scalar added to \(b\) changes only
that block. We may suppose both the full tensor and
the first block nonzero, the other cases being immediate.
The function is increasing and \(1\)-Lipschitz for
the maximum norm on these weights by its type formula.

Attaching \(D_S(d)\) to the first block alone, \(u\in S\),
has the effect of adding \(g(S)\log d\) to \(b\).
Indeed use types distinguishing the blocks but ignoring
the new letters. For \(a\) occurrences of block one
each leg knows their positions from its own indices.

Extract the new letters there in increasing order.
This reindexing at each leg identifies the restricted
tensor with the former one times \(D_S(d^a)\), since
the positions coincide throughout each nonzero entry.
Equation \eqref{unit150} proves the assertion.

Suppose \(D\) injections \(\tau_c:R\to R'\) preserve
and reflect equality of each class index, and every
\(x\in R'\) occurs in between \(h_-\) and \(h_+\)
images, \(h_->0\). Then
\begin{align}
 W_{R'}(b+L\log h_-)&\le W_R(b+G\log D),\label{lo152}\\
 W_R(b+L\log D)&\le
 W_{R'}(b+L\log h_++\alpha_jY\log D).\label{hi152}
\end{align}
For \eqref{lo152} attach the full \(D\)-diagonal to
\(R\). For each \(x\) choose \(h_-\) distinct preimages
\((c,r)\) with \(\tau_c r=x\), numbered \(1,\ldots,h_-\).
Keep precisely those pairs at \(u,v\) and replace them
by \((x,\text{number})\). At \(e\) replace the class
of \(r\) and \(c\) by the class of \(\tau_c r\), well
defined by preservation. This produces the \(h_-\)-diagonal
on \(u,v\) over \(R'\).

For \eqref{hi152} start over \(R'\) with the \(h_+\)-diagonal
on \(u,v\) and the \(D\)-diagonal on \(u,E_0\). For
each \(x\) number all its preimages injectively in
\([h_+]\). At \(u\) keep \((x,a,c)\) only if \(a\)
numbers a preimage \((c,r)\), and output \((r,c)\).
At \(v\) the pair \((x,a)\) suffices to recover \((r,c)\).

At \(e\) use \(c\) to invert the induced class injection
on its image and discard other letters. This gives the
\(D\)-diagonal on \(u,v\) over \(R\). Both constructions
use integral maps with the same weights and leave the
second block unchanged, proving the inequalities.

\paragraph*{\normalfont\itshape Balanced coverings.}
We estimate the multiplicity of each word after the change of alphabet in
Section~\ref{weight150}.

Use \(R=\Omega_j(I)\), \(R'=\Omega_j(I_1)\times
\Omega_j(I_2)\), with class indices the pair of the
\(x_i(e)\)- and \(z(e)\)-words. Restriction embeds
\(R\) in \(R'\). Independently permuting the \(N\)
positions in the two components preserves and reflects
all required equalities. Write
\[
 B=\log|R|,\qquad B_a=\log|\Omega_j(I_a)|,\qquad p=\exp(B-B_1-B_2).
\]

A uniform random pair of permutations covers each fixed
point with probability \(p\), by transitivity.
For integer \(d\ge1\),
\[
 \int_1^d\log t\,dt\le \log d!\le
 \int_1^d\log t\,dt+\log d .
\]
Consequently a class word with fixed proportions \(P\)
has log count \(NH(P)+O(\log(N+1))\), with constant
depending only on the alphabet. Since the joint
proportions are products, \(0\le-\log p=O(j+1)\).
The same calculation for each pair of class words gives
\[
 |c_i(x_i+z)-c_i(x_i)-c(z)|\ll\alpha_j(j+1)
\]
with each centering on its own coordinate set.

Take \(D=\lceil 6N^2p^{-1}\log(4|R'|)\rceil\)
independent trials. For a fixed point its count \(X\)
has mean \(\mu=Dp\) and
\(\mathbb E e^{tX}\le\exp(\mu(e^t-1))\).
Using \(t=\log(1\pm\delta)\) in the two tail bounds
gives
\[
 \Pr(|X-\mu|\ge\delta\mu)\le2e^{-\mu\delta^2/3}
 \qquad(0<\delta\le 1/2).
\]
Indeed the two exponents divided by \(-\mu\) are
\((1\pm\delta)\log(1\pm\delta)\mp\delta\), with
zero value and derivative at zero and second derivative
at least \(2/3\). Take \(\delta=1/N\), \(N\ge2\).
The union bound is less than one. Fix such a covering,
taking minimum and maximum multiplicities for \(h_\pm\).
Then
\[
 \log D=O(j+1),\qquad
 |\log h_\pm-\log D-\log p|\le 2/N .
\]
In \eqref{lo152} replace \(b\) by \(b-G\log D\),
and in \eqref{hi152} by \(b-L\log D\). Lipschitz
continuity gives
\[
 |W_R(b)-W_{R'}(b+L\log p)|
 \le 2L/N+\alpha_jY\log D .
\]

\paragraph*{\normalfont\itshape Removing the independent component.}
We separate the contribution of the independent flag in the value of
Section~\ref{mat151}.

The successive projections of the second word to its
\(z(e_\nu)\)-class words have constant fiber sizes.
In fact permutations of positions act transitively on
the target and commute with each projection. Include
the full word at \(e_0=0\) and a singleton after the
last level.

Write \(d_\nu\) for the fiber size from
stage \(\nu\) to stage \(\nu+1\). Numbering every fiber
identifies the word with independent indices in
\(\prod_{\nu=0}^s[d_\nu]\), of which those indexed by
\(\nu\ge a\) determine and are determined by stage \(a\).
Hence
\[
 \sum_\nu\log d_\nu=B_2,\qquad
 \sum_\nu \tfrac12\alpha_j e_\nu\log d_\nu=c(z).
\]
The second identity follows by summing
\(\sum_{\nu\ge a}\log d_\nu\) against the level increments.
Thus \(W_{R'}(b)=W_{\Omega_j(I_1)}(b+\gamma)\) for
\(\gamma=\sum_\nu g(\{u,v\}\cup\{e\in E_0:e\le e_\nu\})
\log d_\nu\). The triangle formula and
\(\sqrt{L^2+h^2}-L\le h^2/(2L)\) give
\[
 0\le\gamma-LB_2-c(z)\le
 \alpha_j^2Y^2 B_2/(4L)\le Y^2\log(2^{|I_2|})/(2L).
\]
Putting \(b_i=\beta_i-c_i(x_i+z)\), we obtain
\[
 \left|W_R(b)-W_{\Omega_j(I_1)}
 \big((\beta_i-c_i(x_i))_i+L(B-B_1)\big)\right|
 \ll L/N+\alpha_j(j+1)+1/L .
\]
The comparison term is independent of \(z\), including
when \(z\) is the trivial flag. Subtract the two
estimates, multiply by the total number of covectors and
use \eqref{weighted150}. The inner limit removes the
first two errors and the outer limit removes the last.

This proves the independent addition identity even in
the presence of the fixed block. Together with Sections
\ref{type77} and \ref{mat151} it supplies the preliminary
laws used in Section \ref{add76} once the rational limit
of Sections~\ref{lap153} and~\ref{finish172} is inserted.

\subsection{The two limits in the rational comparison}\label{lap153}
We separate the two limiting operations in the comparison of
Section~\ref{ctx152}.

We first separate out precisely the rank
identities used by the integral argument. Write \(0\)
for the trivial flag and \(yx\) for dilation of all its
levels by \(y>0\), with \(0x=0\). A tag consists of a
flag and a real height.

Write \(N(b,a;P)\) for the
nonnegative rank of a rational matrix with covector tags
\(b\) and column tags \(a\). Heights on the column
side increase the allowed subspace, and on the covector side
increase the kernel. Denote them by \(U(x,c),K(x,c)\).
The rank is the dimension of the image of the direct
sum of the column spaces modulo the product of the
covector kernels.

We use dimensions relative to these kernels,
so ambient dimensions need not be finite.

Put \(K=K(0,0)\), and work first modulo \(K\), in
each coordinate, writing
\[
 A_x(y,c)=(U(yx,c)+K)/K,\qquad H(c)=A_0(0,c),
 \qquad C_x(c,b)=\bigcap_{y\ge0} A_x(y,c-yb).
\]
All lattice operations here have their relative
dimension meaning. We use modularity, additivity on
successive quotients, and strictness of dimension on
finite intervals. The probability space of subspaces
will be the interval up to \(H(0)\). Here are the
specific hypotheses used in this subsection.
\begin{enumerate}
\item For a centered real Gaussian \(Z_x\) of variance
\(\sigma_x^2\), allowing zero variance, assume
\begin{align}
 d A_x(y,c)&=\exp(c+y^2\sigma_x^2/2),&
 d C_x(c,b)&=e^c\Pr(Z_x\ge b).\label{scalar153}
\end{align}
The cuts in \(H(0)\) are the steps of the flag denoted
by \(F(x)\) in the rational model.
\item On a fixed finite support we may extend the tags
without changing ranks on old tags or dimensions of
expressions in their cuts. For \(\sigma_x>0\) a source
tag \(u(x,b)\) represents \(C_x(c,b)\) for every \(c\),
i.e. its column space of height \(c\) modulo \(K\)
equals that cut.

Raising all column heights by \(h\)
multiplies the rank by \(e^h\). For any list \(u\) of
these sources and trivial tags, any rational matrix
\(P\) with \(m\) covectors and any \(h\ge0\), assume
\begin{equation}\label{slice153}
 N(0,((u,h),(0,0));[P\ I_m])
 =m+(e^h-1)N(0,(u,0);P).
\end{equation}
Here the covector tags are trivial of height zero. For
\(\sigma_x=0\) the cut is \(H(c)\) if \(b\le0\),
and zero otherwise, by inclusion at \(y=0\),
\eqref{scalar153} and strictness. Thus trivial tags
and zero columns handle this case.
\end{enumerate}

\subsubsection{Dimensions on a staircase}\label{sub153part1}
We compute successive dimensions in the comparison of Section~\ref{ctx152}
on a finite partition.

For the matrix \(M\) and shifts of Section \ref{type77},
write \(M_i\) for a column and put
\[
 D(t,c)=\sum_i M_i C_{x_i}(c,t-\beta_i),\quad
 f(t)=dD(t,0),\quad B(c)=H(c)^m .
\]
The sum is a join of column images. Then \(D(t,c)\)
decreases in \(t\), increases in \(c\), and lies in
\(B(c)\). At fixed \(t\) use the source tags above,
zeroing the columns of zero cuts, independently of \(c\).
The scaling law gives \(dD(t,c)=e^c f(t)\). For
\(c'\le c\), shift all heights by \(-c'\) and apply
\eqref{slice153} with \(h=c-c'\). Thus
\[
 d(D(t,c)+B(c'))=m e^{c'}+(e^c-e^{c'})f(t).
\]
Modularity gives
\(d(D(t,c)\cap B(c'))=e^{c'}f(t)\). This intersection
contains \(D(t,c')\), so equality holds as subspaces.

\begin{lemma}[Dimension of a nested staircase]\label{res:stair153}
Fix \(a>0\). For \(t_1<\cdots<t_s\) put \(r_j=e^{a t_j}\)
and \(r_0=0\). Then
\begin{equation}\label{stair153}
 d\left(\sum_{j=1}^s D(t_j,a t_j)\right)
 =\sum_{j=1}^s(r_j-r_{j-1}) f(t_j).
\end{equation}
\end{lemma}
\begin{proof}
The preceding sum at step \(j>1\) lies in
\(B(a t_{j-1})\), and contains
\(D(t_j,a t_{j-1})\) by the preceding term alone.
Its intersection with the new term is therefore exactly
that subspace. Subtract its dimension at each step.
\end{proof}

The supremum of the right sides is
\(\int_0^\infty f(a^{-1}\log r)\,dr\), since these
are lower sums for a decreasing nonnegative function.

On any compact interval away from zero the difference
between upper and lower sums is bounded by the mesh
times \(m\). The initial interval contributes at most \(mr_1\)
and the upper endpoint may tend to infinity.

\paragraph*{\normalfont\itshape Recovery of the entire image.}
We show that the sums in \eqref{stair153} of Lemma~\ref{res:stair153} in Section~\ref{sub153part1}
exhaust the image in dimension. Taking \(y=a\) in the intersection gives
\[
 \sum_{j=1}^s D(t_j,a t_j)\subseteq V_a
 :=\sum_i M_i A_{x_i}(a,a\beta_i).
\]

To prove exhaustion, first use
only one column of coefficient one. The same staircase
formula gives the supremum of its dimensions as
\[
 \int_{\mathbb R} a e^{at}\Pr(Z_{x_i}+\beta_i\ge t)\,dt
 =\mathbb E e^{a(Z_{x_i}+\beta_i)}
 =e^{a\beta_i+a^2\sigma_{x_i}^2/2}.
\]
Here Tonelli's theorem~\cite[Theorem~2.37]{Folland} gives
the first equality by integration up
to the random endpoint, and completing the Gaussian
square gives the second, also valid for a constant.
This is the entire dimension by \eqref{scalar153}.
Approximate each column within \(\epsilon/k\) in
dimension by a finite staircase and take the union of
the \(k\) finite level sets.

Images do not increase
codimension within an inclusion, and the codimension
of a sum is at most the sum of the separate losses,
by mapping the direct sum of the quotients onto the
quotient of sums. Thus the joint staircase misses at
most \(\epsilon\) in \(V_a\). This also proves finiteness
of the integral. We have obtained
\begin{equation}\label{laplace153}
 R(a):=N(0,((a x_i,a\beta_i))_i;M)
 =\int_{\mathbb R}a e^{at} f(t)\,dt .
\end{equation}

\paragraph*{\normalfont\itshape Passing to the degree.}
We express the limit in Section~\ref{lap153} by the arithmetic degree.

For \(m>0\) choose identity columns \(i(r)\). Then
\[
 0\le m-f(t)\le\sum_{r=1}^m
   \Pr(Z_{x_{i(r)}}+\beta_{i(r)}<t).
\]
The right side is integrable on \(t<0\), with integral
the sum of the expected negative parts. On \(t>0\)
the function \(e^t f(t)\) is integrable by
\eqref{laplace153} at \(a=1\). Subtract the integral
of \(a e^{at}m{\bf1}_{t<0}\), which equals \(m\). For
\(0<a\le1\) the absolute value of the resulting integrand
after division by \(a\) is bounded by
\[
 (m-f(t)){\bf1}_{t<0}+e^tf(t){\bf1}_{t\ge0}.
\]
The two preceding estimates give an integrable majorant,
so dominated convergence yields
\[
 (R(a)-m)/a\longrightarrow
 \int_{\mathbb R}(f(t)-m{\bf1}_{t<0})\,dt=J(M,x,\beta).
\]
Since \(R(a)\to m>0\), differentiability of the logarithm
gives \(mL(\log R(1/L)-\log m)\to J(M,x,\beta)\).
Consequently the remaining analytic comparison needed
in Section \ref{type77} is, for each fixed positive
integer \(L\),
\begin{equation}\label{inner153}
 \lim_{j\to\mathcal U}\big(\mathcal W_F(T,b)-Lb_j\big)
 =L\log R(1/L)
\end{equation}
along the same inner ultrafilter for every test.
Indeed \eqref{weighted150} now gives the desired iterated
limit. More explicitly, choose \(L\) sufficiently large
for the outer error to be less than \(\epsilon/2\), then
a set of \(j\)'s in \(\mathcal U\) for the inner error
after normalization to be less than \(\epsilon/2\).
Zero covectors give identically zero normalized degree and
require no logarithm.

\section{Tensor ranks and products}\label{topic45}
The inner limit of Section~\ref{lap153} defines a rank for tensors with
prescribed parameters. We establish its behavior under products and identify
the Euclidean parameters for comparable flags.

\subsection{Tagged tensors and the inner limit}\label{tag154}
We express the inner limit of Section~\ref{lap153} by tensors with an
auxiliary parameter at each index.

We use the index
rule to compare the two sets of tensor legs directly.
Put \(A=\Omega_j(I)\), \(b_j=\log|A|\). For a partition
flag \(x\) let \(E(x)\) consist of its positive jump
levels, using the value on the interval ending at the
jump.

Thus between consecutive levels the partition
is constant up to and including the right endpoint,
and it is trivial beyond the last. At the origin
record \(\omega\in A\), and at \((\alpha_j e,0)\) for
\(e\in E(x)\) record \(x(e)\omega\). Give this list
the constant weight \(-c_j(x)\) of Section \ref{type77},
where \(c_j(x)\) denotes the positive-sign integral there.

For a matrix \(P\) with column tags \((x_i,h_i)\) and
covector tags \((z_r,k_r)\), make a separate list for each
column and covector. Translate the covector lists by \((0,s)\),
\(s>0\). At the two origins record the second and first indices. The summand indexed by \(r,i,\omega\) has
coefficient \(P_{ri}\), uses the corresponding lists
with that same \(\omega\), and puts a blank on every
other list.

At the origins put weights
\(h_i-c_j(x_i)\) and \(-k_r-c_j(z_r)\), respectively.
Write \(W_s\) for the rational weighted value of this
tensor and put
\[
 {\cal N}_{s,j}(P)=\exp(W_s/s-b_j)
\]
with value zero for the zero tensor. The tags and \(I\)
are implicit. The candidate rank \(N\) is the limit
of \({\cal N}_{1,j}\) along a fixed free ultrafilter.
We next prove \eqref{inner153} whenever this limit
exists and \(R(1/L)>0\).

\paragraph*{\normalfont\itshape Elementary rules with weights.}
Legs at a common position may be grouped, adding their weights. In fact
projecting to exact counts of the grouped letters refines the individual
counts and fixes the same weight. The reverse comparison contributes at most
the logarithm of the polynomial number of refinements times the common
perimeter factor, by \eqref{sum150} (Section~\ref{sub150part1}), before
division by the length.

A tag at an origin may therefore be read together with the entire
active word there. For each type the rational value is convex in
the positions, so its supremum is convex. Under simultaneous dilation
of the positions and weights by \(\lambda>0\), each numerator in
Section~\ref{weight150} becomes
\[
 \lambda F(T_{n,\tau})+\sum_{v,d}\lambda\beta_v(d)\tau_{vd}
 =\lambda\left(F(T_{n,\tau})+\sum_{v,d}\beta_v(d)\tau_{vd}\right)
\]
by homogeneity of the flat. Taking the supremum multiplies \(W_s\)
by \(\lambda\).

For separate tensor factors with weights added the
weighted values add. Indeed before grouping the legs
the type projections factor and \(F\) adds. Choose
a common multiple of any two lengths to approach
both suprema, by repetition as in Section \ref{weight150}.

If a leg determines an unweighted index taking \(d\)
values, we can copy it to any number of points within
distance \(R\) of this leg at error at most
\(\pi R\log d\). Supply a diagonal on the old position
and the desired positions, and contract at the old leg
against the prescribed index.

The perimeter factor
is at most \(\pi R\) by integrating the support function
of the enclosing disk. The weighted version follows
from \eqref{extra151} with \(F\) in place of \(F_l\)
and the integral map argument of Section \ref{mat151}.
Moreover, if the same index is already determined
at two positions, it can be copied anywhere on their
segment for free.

At either endpoint grouping makes
the copy redundant. Convexity gives the upper bound
at intermediate points and forgetting the copy gives
the lower bound. Several copies can be added successively.

\paragraph*{\normalfont\itshape Comparison at fixed height.}
Use \(s=L\), trivial covector tags and column tags
\((x_i,\beta_i)\). Put \(R_j=\alpha_j\max(E_0\cup\{0\})\).
From the common-level tensor of Section \ref{type77}
one obtains the separate lists by local maps at each
position.

Read \(i\) there, keep the appropriate class
letter if that level belongs to \(E(x_i)\), and put
blanks on all inactive lists. Thus \(W_L\le\mathcal W_F\).
Conversely on the separate list for \(i\) insert any
missing level \(t\in E_0\) with \(t\le\max E(x_i)\).
Take the first \(e\in E(x_i)\) with \(e\ge t\).

Its
letter, including the inactive blank, is precisely the
required one at \(t\). It is determined also at the
origin by \(i\) and \(\omega\), so this insertion is free.
Higher levels when active have trivial class index.
Now copy the column index to every level.

It determines
which list is active, including when that list has
no jumps. Grouping gives all the required common
indices. Consequently
\begin{equation}\label{tagcmp154}
 0\le\mathcal W_F-W_L\le\pi R_j\log k.
\end{equation}
This uses separate inactive letters throughout the
insertion step and accounts for distinguishing the active
index only once.

Dilation by \(1/L\) changes \(E(x_i)\) to
\(E(x_i)/L\), preserves the word classes at corresponding
levels and changes \(c_j(x_i)\) to \(c_j(x_i)/L\) by
substitution in the integral. Thus
\[
 W_L/L-b_j=\log {\cal N}_{1,j}
 \big(0,((x_i/L,\beta_i/L))_i;M\big).
\]
By \eqref{tagcmp154} and continuity of the logarithm
at the positive limit this proves \eqref{inner153}.
In particular this comparison contributes \(o(1)\) at each
fixed \(L\), with no uniformity in the number of
letters of the word space required.

\subsection{Existence and elementary laws of the tagged rank}\label{rank155}
We define the rank of the tensors of Section~\ref{tag154} and prove its
elementary comparison laws.

We prove the rank assertions.
Throughout this subsection the vertical separation is one.
For a fixed finite family of tags put
\(R=\max\{\alpha_j e:e\text{ a level used}\}\), including
zero in the maximum. Thus \(R\to0\), and all the positions
belong to the \(R\)-neighborhood of the unit segment.
The perimeter factor \(G\) is between \(1\) and \(1+\pi R\).

\paragraph*{\normalfont\itshape Boundedness.}
For a single column flag \(x\) and trivial covector, with
zero heights, the full word at both origins and the
nested class words on one side give precisely the
product of diagonals described in Section \ref{ctx152}.
With vertical separation \(s>0\), its unweighted value is
\[
 \sum_\nu\frac{s+\alpha_j e_\nu+
        \sqrt{s^2+\alpha_j^2e_\nu^2}}{2}\log d_\nu
 \le sb_j+c_j(x)+\frac{R^2 b_j}{4s}.
\]
The same formula holds with the two sides interchanged.
To estimate a single entry with two flags, use two such
tensors with \(s=1/2\), placing their trivial sides at
the common midpoint. Contract there by equality of the
two full words. The result is the desired tensor since
each endpoint word has exactly one matching middle
word. Product additivity and monotonicity give the bound
\[
 W_1-b_j\le h_i-k_r+R^2 b_j .
\]
A nonzero rational coefficient makes no difference by
invertible scalar multiplication. As \(b_j\le N\log|\,\{0,1\}^I|\)
and \(\alpha_j^2 N=2\), this is bounded for fixed tags.
Decompose the matrix into its nonzero entries. If there
are \(p\) such entries, the full value is at most the
largest of the single-entry values plus \(G\log p\).

Indeed expand at length \(n\) by the \(p^n\) possible
entry sequences, project to a type and use \eqref{sum79}.
Every contributing sequence has the prescribed total
weight since both indices are recorded. Its unweighted
value is bounded by the sum of its single-entry values
before weighting, by projection and product additivity.
This proves boundedness and hence existence of every
ultralimit along the chosen ultrafilter.

The limit is unchanged on adding unused coordinates.
Restriction of balanced words to the smaller coordinate
set is onto, since every letter count can be subdivided
equally among its refinements. All fibers have one size
\(d\) by the position permutation action. Choose an
enumeration in each fiber.

All class letters factor
through restriction, and their log counts and centering
constants are unchanged. At the origins the fiber number
is an extra common index. Thus the tensor acquires a
two-point diagonal of size \(d\), contributing \(\log d\)
which cancels the increase in \(b_j\).

This proves the
claim at every sufficiently large \(j\). Simultaneous
finite renaming of all tags preserves ranks by reindexing
the balanced words and the corresponding classes on
a common support.

\paragraph*{\normalfont\itshape Matrix comparisons.}
We check the matrix operations of Section~\ref{mat151} for the extended
rank.

Write the resulting rank as \(N(b,a;P)\). For the
order on tags use equality of the flag and the usual
order on the height. The zero matrix has rank zero.
Adding \(c\) to all column heights multiplies the rank
by \(e^c\), and the same change on the covectors multiplies
it by \(e^{-c}\), directly from the weights.
We claim
\begin{align*}
 N(b,a';PQ)&\le N(b,a;P)
 &&(Q_{ii'}\ne0\Rightarrow a'_{i'}\le a_i),\\
 N(b',a;DP)&\le N(b,a;P)
 &&(D_{r'r}\ne0\Rightarrow b_r\le b'_{r'}).
\end{align*}
We give the local maps for right multiplication. Assume the target tensor is nonzero. Put
\[
 \mathcal P=\{(i,i'):Q_{ii'}\ne0\},\quad
 f(i,i')=i,\quad g(i,i')=i',\quad c(i,i')=Q_{ii'}.
\]
Group the letters at each common position on the column side,
retaining inactive blanks and padding absent positions by singletons.
For the source and target together all these positions are within
\(R\) of the column origin. Supply a diagonal with alphabet
\(\mathcal P\) at the column origin and all these positions, of
error at most \(\pi R\log|\mathcal P|\). The map at the origin is
\[
 (i,\omega,p)\longmapsto
 \mathbf1_{\{i=f(p)\}}\,c(p)\,(g(p),\omega),
\]
where the tuples denote basis vectors. At each other column position
use the supplied \(p\) to move the letter in the position of \(f(p)\)
to the position of \(g(p)\) and fill all other positions with blanks.
If the two lists have no jump there, output the inactive pattern.

This rule is defined on all contributing letters since
\(x_{f(p)}=x'_{g(p)}\), including equality of their jump sets.
Unused basis vectors may be sent to zero. No covector letter changes.
The output coefficient of \(r,i',\omega\) is exactly
\[
 \sum_{p:g(p)=i'}c(p)P_{r,f(p)}=\sum_i P_{ri}Q_{ii'}.
\]
The index \(p\) has disappeared at every position. Thus terms
with the same output add with their signs, even when the sum
vanishes. The change of weight on each contributing term is
\[
 h'_{g(p)}-c_j(x'_{g(p)})-h_{f(p)}+c_j(x_{f(p)})
 =h'_{g(p)}-h_{f(p)}\le0 .
\]
The weighted map inequality of Section \ref{mat151} therefore gives
\[
 {\cal N}_{1,j}(PQ)\le
 |\mathcal P|^{\pi R}{\cal N}_{1,j}(P)
\]
with the respective tags. For left multiplication supply
\((r',r)\) with \(D_{r'r}\ne0\) on the covector side, test the old
index \(r\) at the covector origin, and multiply there by \(D_{r'r}\).
The output coefficient is \(\sum_r D_{r'r}P_{ri}\) and the weight
change is \(k_r-k'_{r'}\le0\). The error is at most
\(\pi R\log|\operatorname{supp}D|\). Since both matrices of
multipliers are fixed as \(R\to0\), the two factors tend to one.
Zero outputs, including the empty cases, already satisfy the claims.

\paragraph*{\normalfont\itshape Blocks.}
Suppose two nonzero diagonal blocks have values
\(W_1',W_2'\) at separation one, with all unused
positions padded by trivial letters. At length \(n\)
fix the number \(a\) of occurrences of block one
at the column origin. Decomposing according to their
positions as in Section \ref{mat151} gives
\[
 W_{\oplus}\le G\log(\exp(W_1'/G)+\exp(W_2'/G)).
\]
For the reverse comparison first copy the block index
from each origin to all positions on its side at total
error at most \(2\pi R\log2\). The two origins already
carry the same block index on the support. Thus every
leg can distinguish the two blocks.

For a rational
proportion \(p=a/n\) choose lengths \(a,n-a\) large
in that proportion and maximizing restricted types
on the respective blocks. Take their disjoint union
over all \(\binom na\) choices of positions. It is a
projection of a single combined type, since each leg
can read the entire sequence of block indices and check
the two prescribed types separately.

Permuting positions
conditionally on that sequence gives the product of
the two restricted tensors times the full diagonal
of size \(\binom na\). Hence, writing
\(H(p)=-p\log p-(1-p)\log(1-p)\), we have
\[
 W_{\oplus}+2\pi R\log2\ge pW_1'+(1-p)W_2'+GH(p).
\]
Here we let the lengths tend to infinity and used
Section \ref{weight150} and the factorial estimate of
Section \ref{ctx152}. The maximum over \(p\) is the
upper bound displayed above, by differentiation or
continuity at the optimizing proportion. Replacing
\(G\) by one contributes at most \(\pi R\log2\), as in
Section \ref{mat151}. Subtract \(b_j\), exponentiate
and take limits. A zero block may simply be discarded.
For the triangular inequality, fix any exact type occurring
on the block diagonal. Let \(a\) be the number of first-block
columns, also the number of first-block covectors. In a word
of the upper triangular tensor write \(n_{ij}\) for the count
of entries in block \((i,j)\). Then
\[
 n_{21}=0,\qquad n_{11}+n_{21}=a=n_{11}+n_{12},
 \qquad n_{12}=0 .
\]
Thus the restricted tensors coincide, with identical weights.
Taking the supremum over diagonal types gives the comparison
of Section \ref{mat151} before passing to the limit. Hence
\[
 N(P\oplus P')=N(P)+N(P')\le
 N\left(\begin{pmatrix}P&D\\0&P'\end{pmatrix}\right)
\]
with the corresponding concatenated tags. These are
the block axioms. Finally \(N(0,0;[1])=1\)
by the full word diagonal. For a nonzero single entry
with trivial covector tag the first formula of this subsection
gives rank at least \(e^{h_i}\), since the square root
is at least \(s\). Selecting an identity entry proves
the strict positivity required in Section \ref{tag154}.

\subsection{Euclidean parameters for comparable flags}\label{eu156}
We express the parameters of Section~\ref{rank155} in Euclidean coordinates
for comparable flags.

Let \(n_{j,r}\ge1\), \(1\le r\le q\),
satisfy \(\log n_{j,r}/2^j\to e_r>0\). Take
\(A=\prod_r[n_{j,r}]\), \(b_j=\log|A|\), and write
\(\delta=\sqrt{\alpha_j}\). For \(\xi\in\mathbb R^q\)
use the list recording the full tuple at horizontal
coordinate \(-\delta\), and component \(r\) at
\[
 d_r(\xi)=\alpha_j\xi_r/\sqrt{e_r}.
\]
As before the covector list is at vertical height one and
the column list at height zero. Use separate legs for
each index with blanks, and record the index itself at
horizontal coordinate zero. Subtract from the weight
on either side
\[
 c(\xi)=\tfrac12\sum_r(d_r(\xi)+\delta)\log n_{j,r}.
\]
Only the tag height has opposite signs on the two sides.

\paragraph*{\normalfont\itshape The scalar value and convexity.}
We compute the scalar case of Section~\ref{rank155} and vary the parameters
along a segment.

\begin{lemma}[Scalar Euclidean rank]\label{res:pair156}
For column and covector parameters \((\xi,h)\) and \((\zeta,k)\),
\begin{equation}\label{pair156}
 N_E((\zeta,k),(\xi,h);[1])=
       \exp(h-k+\|\xi-\zeta\|^2/2).
\end{equation}
\end{lemma}
\begin{proof}
For a single nonzero entry with zero heights the tensor
factors over \(r\) into diagonals. For fixed \(\xi,\zeta\)
eventually \(d_r(\xi),d_r(\zeta)\ge-\delta\). The four
points for \(r\) form a trapezoid, possibly degenerate,
of half-perimeter
\[
 \tfrac12\big(d_r(\xi)+d_r(\zeta)+2\delta+1+
       \sqrt{1+(d_r(\xi)-d_r(\zeta))^2}\big).
\]
Subtracting the two centerings and \(b_j\) leaves
\[
 \sum_r\frac{(d_r(\xi)-d_r(\zeta))^2\log n_{j,r}}
 {2(1+\sqrt{1+(d_r(\xi)-d_r(\zeta))^2})}
 \longrightarrow\tfrac12\sum_r(\xi_r-\zeta_r)^2 .
\]
Exponentiating and restoring the factor \(e^{h-k}\) from the
two heights gives \eqref{pair156}.
\end{proof}

The entry bound of Section \ref{rank155} now applies
to every fixed matrix. Its rank proof works with
\(R=\max(\delta,\max |d_r|)\) over its lists, tending
to zero. In the matrix maps one copies indices also
to \(-\delta\), within the same disk. Consequently
these limits define a tagged rank on all of \(\mathbb R^q\).

For a fixed nonzero matrix the tensor entries on these
separate legs do not depend on the vectors or heights.
The positions and weights are affine functions of
those parameters. Every type gives a convex function
before exponentiation, by convexity of the flat.

Thus
\(\log N_E\) is convex jointly in all vectors and heights,
by taking the supremum and then the limit. More explicitly,
write \(f_j\) for the supremum of the centered values at stage \(j\).
For two fixed parameter lists \(u,v\) and \(0\le t\le1\),
\[
 f_j((1-t)u+tv)\le(1-t)f_j(u)+tf_j(v).
\]
Only these three lists occur, so one may take their common limit
along the defining ultrafilter without any uniformity in \(t\).
Positivity
follows by selecting a nonzero entry and using
\eqref{pair156}. In particular the single covector and
single column convexity assertions hold.

\paragraph*{\normalfont\itshape Comparison with nonnegative parameters.}
We reduce the comparison of Section~\ref{rank155} to the nonnegative range
by translation.

Suppose all \(d_r\ge0\). We show that using the full
tuple at zero and deleting \(\delta b_j/2\) from
each centering gives the same limit. In the representation
with full tuple at zero, append this tuple also at
\((-\delta,0),(-\delta,1)\), once on each side without
the index.

Work on a type of length \(n\) fixing only
the two index counts. The tuple sequence has \(|A|^n\)
possible values since the index counts alone constrain
the coefficients. The product over the \(n\) positions
and the \(q\) components of the symmetric groups on
the component alphabets acts transitively on these
values, respects every recorded partition and preserves
all coefficients.

The old indices separate the summands.
Both origins determine the tuple sequence, and the
old convex hull lies in the right half-plane with
vertical extent one and contains the unit vertical
segment. Adjoining the two new points increases its
half-perimeter by exactly \(\delta\), replacing the
left edge by a path of length \(1+2\delta\).

This
also holds for a segment by the doubled perimeter
convention. The same increment holds for the two
origins alone. The upper and lower rules of Section
\ref{geom78} therefore give the exact increase
\(n\delta b_j\). This cancels the change of centering.

It remains to compare the augmented representation with
the lists based at \(-\delta\). From the latter
retain the full tuple there without index and copy
it to zero as follows. In each separate list the
component at \(d_r\) and the full tuple at
\(-\delta\) both determine component \(r\) with
its inactive blank.

Copy these components to zero
for free by the segment rule of Section \ref{tag154},
then group with the index. In the other direction
copy the two indices from zero to \(-\delta\) at
error at most \(\delta(\log k+\log m)\) for \(k\)
columns and \(m\) covectors.

Use them to put the full
tuple into its proper separate list and forget the
full tuple at zero. This proves equality of limits.

\paragraph*{\normalfont\itshape A common chain.}
We place the comparable flags of Section~\ref{eu156} in one chain before
computing the pairing.

For two flags whose partitions are totally ordered
together by refinement, list the distinct partitions
on their support in order from coarsest to finest,
including trivial and discrete partitions. Write
\(0=H_0<H_1<\cdots<H_q\) for their entropies. Strict
increase follows since splitting a positive class
increases entropy by its mass times the positive
conditional entropy.

The class word at stage \(r\)
determines that at stage \(r-1\). Number the equal
fibers of this map by \([n_{j,r}]\) as in Section
\ref{ctx152}. Then
\[
 \log n_{j,r}=2^j(H_r-H_{r-1})+O(j+1),\qquad
 e_r=H_r-H_{r-1}.
\]
The first \(r\) numbers determine and are determined
by the stage \(r\) word. For \(x\) in the chain let
\(t_r(x)\) be the largest positive level where the
partition still refines stage \(r\), or zero when
absent. If \(x^*(h)=\sup\{t:H(x(t))\ge h\}\) using
the discrete partition at nonpositive levels, then
\(x^*(h)=t_r(x)\) on \((H_{r-1},H_r]\). Hence
\begin{equation}\label{gram156}
 \xi(x)_r=\sqrt{e_r}\,t_r(x),\qquad
 \langle\xi(x),\xi(y)\rangle
 =\int_0^{H_q}x^*(h)y^*(h)\,dh .
\end{equation}
The empty chain of increments gives the zero vector.
The centering equals
\(\alpha_j\sum_r t_r(x)\log n_{j,r}/2\) by summation
of the successive level lengths. Retain component
\(r\) at level \(t_r(x)\) and in the full tuple at
zero. This is a projection of the class word lists.

Conversely insert the component, with its inactive
blank, at all intervening required levels by the
segment rule. At an active level the resulting
components reconstruct the class word, and the index
can be copied to all these points at error \(o(1)\)
as in Section \ref{rank155}.

This works simultaneously
for any finite list of nonnegative dilations, since
\(t_r(ax)=a t_r(x)\). Thus every tagged matrix on
these rays has the same rank as its Euclidean version
with parameters \(a\xi(x)\). In particular the first
identity in \eqref{scalar153} follows from \eqref{pair156} of Lemma~\ref{res:pair156}
with \(\sigma_x^2=\|\xi(x)\|^2\) once the rank is realized.

\subsection{Products of the ordinary tags}\label{prod157}
We compute the product of two ordinary parameters in the rank construction
of Section~\ref{rank155}.

Let \(I_1,I_2\) be disjoint. On the product of the two
balanced word sets take a pair of flags for each tag.
Record the two lists separately, with one common index
on the given side. Use the sum of their centerings,
one height per tag, and subtract \(B_1+B_2\) in the
logarithm of the rank, with the notation of Section
\ref{ctx152}.

We compare this rank with that on the
joint word set, replacing each pair by its sum.

\paragraph*{\normalfont\itshape Two-sided covering.}
Use the covering of Section \ref{ctx152}, writing \(D\)
for its size and \(h_\pm\) for the multiplicity bounds.

On the joint set the pair of class indices is exactly
the index of the summed flag up to a bijection on used
letters. We can use the union of all levels in every
list at error \(O(R)\), where \(R\) is the radius in
Section \ref{rank155}.

Indeed the segment argument
of Section \ref{tag154} fills in intermediate levels,
and the active index suffices to insert trivial levels.
This applies to both sides separately. The difference
of the centerings is \(O(\alpha_j(j+1))\) by the
factorial calculation of Section \ref{ctx152}. Thus
we can use identical weights in the comparison,
at this additional error.

Write \(W,W'\) for the resulting weighted values on
the joint and product sets, respectively, before
subtracting the log word counts. At both origins the
full word is recorded. Each injection \(\tau_c\)
preserves and reflects equality of every class index
on either side. Then
\[
 W'+\log h_-\le W+G\log D,\qquad
 W+\log D\le W'+\log h_++2\pi R\log D .
\]
For the first comparison attach the full diagonal on
\([D]\) to the joint tensor. Choose \(h_-\) distinct
preimages of each product word, retaining these
at the two origins and replacing them by the product
word and the number of its preimage. Each other leg
can pass to the corresponding image class using \(c\),
and blanks stay blank.

For the second comparison
attach the \(h_+\)-diagonal at the two origins of
the product tensor. At either origin the full word
and preimage number specify the same pair \((c,r)\)
after unused numbers are deleted. Copy \(c\) out
from each origin to every position on its own side,
using two auxiliary diagonals contributing together at most
\(2\pi R\log D\).

The class maps can now be inverted
leg by leg on their images. Retain \(c\) at the origins,
giving the claimed \(D\)-diagonal. No side has to
recover the other side's matrix index.

Since \(G-1\le\pi R\), the covering estimates imply
\[
 |(W-B)-(W'-B_1-B_2)|
 \ll 2^{-j}+R(j+1)+\alpha_j(j+1)=o(1),
\]
including the errors of changing lists and centerings.
For a zero matrix both ranks are zero. This proves
agreement for arbitrary matrices on these pairs.

Apply Section \ref{eu156} separately to the chains
of \(x\) and \(x'\) on the two supports. On the product
set the component numbers of both chains together
give independent coordinates of the tuple. Thus all
matrices on the nonnegative rays of \(x,x',x+x'\)
have Euclidean parameters respectively
\[
 (\xi(x),0),\quad(0,\xi(x')),\quad(\xi(x),\xi(x')) .
\]
In particular their Gram matrix is
\[
 \begin{pmatrix}
 u&0&u\\0&v&v\\u&v&u+v
 \end{pmatrix},\qquad u=\sigma_x^2,\quad v=\sigma_{x'}^2 .
\]
This is a statement about tagged ranks. Identifying
the flag of the sum requires the passage to cuts.

\paragraph*{\normalfont\itshape Kronecker products.}
We compare the rank of a tensor product with the product of the values in
Section~\ref{rank155}.

\begin{inputclaim}[Multiplicativity for paired matrices]\label{res:kron157}
For two tagged matrices \(P,Q\) use the paired flags
on \(P\otimes Q\), adding the corresponding heights.
Then
\begin{equation}\label{kron157}
 N_{12}(P\otimes Q)=N_1(P)N_2(Q).
\end{equation}
\end{inputclaim}
\begin{proof}
On the product word set take the tensor product
of the two matrix tensors, with their positions in
the same plane. Group the two origin indices on each
side into a pair. To place each active letter into
the position for that pair it suffices to supply the
paired index at each position on its side.

The error
is at most
\(\pi R(\log(k_1 k_2)+\log(m_1 m_2))\) by Section
\ref{tag154}. Conversely, knowing the paired index
one can undo the placement, at the same error bound.
The weights agree entry by entry. The weighted product
law of Section \ref{tag154} therefore gives, for nonzero matrices
and centered logarithms \(a_i=W_i-B_i\), \(a_{12}=W_{12}-B_1-B_2\),
\[
 |a_{12}-a_1-a_2|\le\pi R\log(k_1k_2m_1m_2).
\]
The matrix sizes are fixed and \(R\to0\). Exponentiating
and taking limits gives \eqref{kron157}.

Empty or zero matrices give zero
on both sides. This argument also works for lists
whose letters are general tensor indices instead of
class indices, provided the paired list uses the tensor
product of the two arrays, weights add, all radii
tend to zero and the individual limits are finite.
Indeed the reindexings only use the choice of active
positions and act linearly on the entire array.
\end{proof}

\section{Realization of ranks and interpolation of subspaces}\label{topic46}
To interpret the ranks of Section~\ref{rank155} as dimensions, we realize
finite systems by subspaces. Strict relative dimension then allows
interpolation and splitting in opposite directions.

\subsection{Realizing finite systems of tags}\label{real158}
In this subsection we realize the finite rank conditions of
Section~\ref{prod157} by a common family of subspaces.

We give a direct presentation of the finite construction. It keeps the constraints
as covectors of the rank matrix. Fix finite preorders \(C,B\)
of column and covector tags, and a rank \(\rho\) satisfying
the zero, matrix and block laws of Section \ref{rank155}.

Finiteness here concerns the tag sets and each matrix. The
ambient rational space may be infinite-dimensional, and the rank
takes finite real values. No scaling hypothesis is needed.
In each displayed matrix covectors and columns retain their tags. A change
of covectors can use a covector of tag \(b\) in one of tag
\(b'\ge b\), and a change of columns can use a column
of tag \(c\) in one of tag \(c'\le c\).

If both the
change and its inverse are allowed they preserve rank.
Repeating identical covectors with identical tags or deleting
such repetitions preserves rank, by the two projections
and duplications. These conventions apply also to
columns and to adjoining zero covectors or columns.

\paragraph*{\normalfont\itshape Presentations and testing inclusion.}
We translate inclusion of the spaces in Section~\ref{real158} into
solvability of a system of linear equations.

Consider rational vector spaces \(W\) with increasing
families \(U_c,K_b\) of subspaces, satisfying
\[
 W=\sum_c U_c,\qquad \bigcap_b K_b=0 .
\]
For a finite list of variables \(v_i\in U_{c_i}\),
a matrix \(P\) imposing \((Pv)_r\in K_{b_r}\), and
a rational matrix \(X\) of \(d\) output covectors write
\[
 [X:P]=\{Xv:v_i\in U_{c_i},\ (Pv)_r\in K_{b_r}\}
 \subset W^d .
\]
Denote by \(\widehat X\) the array repeating each
covector of \(X\) once at every tag in \(B\). Thus the
condition \(\widehat Xv\in\prod K_b\) means \(Xv=0\).
Include the presentation of \(W^d\) by writing each
coordinate as a sum of one variable per tag \(c\),
with no constraints.

The zero space uses no variables.
Sums concatenate the two outputs horizontally and use
the block diagonal constraints. Intersections add the
constraints \(\widehat{[X\ {-Y}]}\) identifying the
outputs, then retain the first output. Images under
matrices multiply the outputs, and inverse images
are obtained by equating the transformed free output
to the specified output. These operations use only
finite presentations.

There is one concrete system in which inclusion of two
presentations is equivalent to inclusion in all systems.
For each possible input list and constraint array \(P\)
form a test space as follows. In the free space \(V\)
on vectors \(e_i\) let
\[
 L_b=\operatorname{span}\left\{\sum_i P_{ri}e_i:
                                      b_r\le b\right\},
 \quad L=\bigcap_b L_b,\quad W_P=V/L .
\]
Take \(K_b=L_b/L\), and \(U_c\) the span of the images
of \(e_i\) with \(c_i\le c\). These meet the two
requirements. Take the direct sum of all such finite
systems, using finite numbered lists. Every presentation
commutes with this direct sum, since solutions of finite
support may be combined and projected, with zero solutions
in the other components.

Suppose \([X:P]\subset[Y:Q]\) in this sum. Apply it
in the \(P\)-component to \(v_i=e_i\bmod L\). The
solutions for \(Y\) have the form \(Fv\) with
\(F_{ji}\ne0\) only if \(c_i\le c'_j\), where \(c'_j\)
is the tag of variable \(j\) for \(Q\). The constraints
on \(Fv\) mean that every covector of \(QF\) belongs to
the corresponding \(L_b\), because \(L\subset L_b\).
The output equality means each covector of \(X-YF\)
belongs to \(L\). Consequently
\begin{equation}\label{wit158}
 QF=DP,\qquad \widehat X=\widehat YF+EP
\end{equation}
with \(D,E\) allowed covector combinations. Conversely let
\(v\) be a solution in any system and put \(w=Fv\).
For each \(j\) and each constraint \(r\) of tag \(b'_r\),
\[
 w_j\in\sum_{i:F_{ji}\ne0}U_{c_i}\subseteq U_{c'_j},
 \qquad
 (Qw)_r\in\sum_{s:D_{rs}\ne0}K_{b_s}\subseteq K_{b'_r}.
\]
The second identity of \eqref{wit158} gives
\(Xv-Yw\in(\bigcap_bK_b)^d=0\).
Thus the inclusion holds in every system. Empty sums are zero
and an empty intersection is the ambient space. In particular
an empty tag set on either side forces \(W=0\).

\paragraph*{\normalfont\itshape The dimension formula.}
We compute the dimension of the presented space by eliminating auxiliary
coordinates as in Section~\ref{real158}.

Define
\begin{equation}\label{dim158}
 d[X:P]=\rho\binom{P}{\widehat X}-\rho(P).
\end{equation}
It is nonnegative by covector deletion. To prove monotonicity
under \eqref{wit158}, start with
\[
 \begin{pmatrix}P&0\\0&Q\\0&\widehat Y\end{pmatrix}.
\]
Use the following two changes, with identity matrices of the
appropriate sizes.
\[
 \begin{pmatrix}1&0&0\\-D&1&0\\E&0&1\end{pmatrix}
 \begin{pmatrix}P&0\\0&Q\\0&\widehat Y\end{pmatrix}
 \begin{pmatrix}1&0\\F&1\end{pmatrix}
 =
 \begin{pmatrix}P&0\\QF-DP&Q\\\widehat YF+EP&\widehat Y\end{pmatrix}.
\]
The column change uses \(c_i\le c'_j\) whenever \(F_{ji}\ne0\).
The covector changes use only weakly smaller source tags by
\eqref{wit158}. Negating the off-diagonal blocks gives the
inverses with the same restrictions. The
result, with covectors reordered, is
\[
 \begin{pmatrix}P&0\\\widehat X&\widehat Y\\0&Q\end{pmatrix}.
\]
The triangular lower bound gives
\(
 \rho(P)+\rho\binom Q{\widehat Y}
 \ge \rho\binom P{\widehat X}+\rho(Q)
\).
This proves monotonicity and independence of presentation.

Dimensions add on products by block additivity. For
a matrix \(T\) and \(A=[X:P]\), the presentation of
\(A\cap\ker T\) adds \(\widehat{TX}\) to the constraints.
The covectors of \(\widehat{TX}\) are obtainable from
\(\widehat X\) separately at each tag. Thus
\[
 d(A\cap\ker T)=\rho\binom P{\widehat X}
             -\rho\binom P{\widehat{TX}}=dA-d(TA).
\]
Apply this to addition on \(A\times B'\) for two
presented spaces. The kernel is isomorphic by projection
to \(A\cap B'\), with inverse \(v\mapsto(v,-v)\).
An injective matrix on a space preserves dimension by
the same formula since zero has dimension zero. Hence
\[
 d(A+B')+d(A\cap B')=dA+dB'.
\]
For \(\partial(A,B')=d(A+B')-dB'\) we obtain
\[
 \partial(TA,B')=\partial(A,T^{-1}B')
\]
as follows. Set \(A_0=A\cap T^{-1}B'\). Then
\(TA_0=TA\cap B'\) and \(A_0\cap\ker T=A\cap\ker T\), so
\[
 \partial(TA,B')=d(TA)-d(TA_0)
 =dA-dA_0=\partial(A,T^{-1}B').
\]
All dimensions in this calculation are finite.

\paragraph*{\normalfont\itshape Recovery of the original ranks.}
We check that the resulting realization has the original matrix ranks of
Section~\ref{rank155}.

For an input list \(a\) and a covector list \(b\), the
product \(U_a=\prod U_{a_i}\) has presentation
\([1:0]\) with those variables, while \(K_b=\prod K_{b_r}\)
is presented by imposing the constraints \(b\) on a
free output. For a matrix \(T\) the space
\(U_a\cap T^{-1}K_b\) has presentation \([1:T]\).
Since the covectors of \(T\) are obtained from the copies
of the identity at their respective tags,
\[
 dU_a-d(U_a\cap T^{-1}K_b)
 =\rho(\widehat 1)-\big(\rho(\widehat 1)-\rho_b^a(T)\big)
 =\rho_b^a(T).
\]
Thus \(\partial(TU_a,K_b)=\rho_b^a(T)\), by the preceding
identity and the intersection formula. For arbitrary composable
\(p,q\), applying the same identity with \(A=qU_a\) gives
\begin{equation}\label{real158eq}
 \partial(qU_a,p^{-1}K_b)=\rho_b^a(pq).
\end{equation}
The test systems above are used solely to realize
inclusions. The dimension comes from \eqref{dim158}
and can have a nontrivial zero class. We next pass
to strict dimensions and complete the intervals.

\subsection{Strict relative dimension and concrete subspaces}\label{strict159}
Strict relative dimension permits passage from the finite systems in
Section~\ref{real158} to concrete subspaces.

We spell out the limit and quotient. This will also justify the use of ordinary
linear equations in a completed lattice. Index the finite
constructions of Section \ref{real158} by finite subsets
of both tag sets and a positive integer.

Use an
ultrafilter containing all tails for inclusion and for
the integer. A missing tag may be assigned any space
until it occurs. In each arity take families of presented
spaces \(A=(A_i)\), applying operations componentwise,
and define
\[
 \partial(A,B)=\lim_{\mathcal V}\partial_i(A_i,B_i)
       \in[0,\infty],\qquad
 d_*(A,B)=\partial(A,B)+\partial(B,A).
\]
The limit uses the compact extended half-line. In
particular \eqref{real158eq} persists for every fixed
finite matrix, as do all required tag inclusions.
Indeed, for fixed \(p,q,a,b\) the indices containing every
tag in \(a,b\) form a tail. On this tail the directed distance
equals the same number \(\rho_b^a(pq)\) at every index.
No maps between the ambient spaces of different finite systems
are required.

\paragraph*{\normalfont\itshape The quotient.}
We pass from the realization of Section~\ref{real158} to the quotient by
subspaces of relative dimension zero.

For finite spaces with the dimensions of Section
\ref{real158}, the directed distance satisfies
\[
 \partial(A,C)\le\partial(A,B)+\partial(B,C).
\]
Indeed enlarge \(A+C\) to \(A+B+C\) and split the
increment over \(C\) at \(B+C\). The increment of
adding \(A\) to \(B+C\) is at most that over \(B\)
by the intersection formula. The same observation
proves contraction under adding a fixed space to
both arguments.

Intersecting with a fixed space also
contracts, since the loss in passing from \(A\cap D\)
to \(A\cap D\cap B\) is at most the loss from \(A\)
to \(A\cap B\). For images use
\(\partial(TA,TB)=\partial(A,T^{-1}TB)\le\partial(A,B)\).
For inverse images use
\(\partial(T^{-1}A,T^{-1}B)=\partial(TT^{-1}A,B)
\le\partial(A,B)\).
For products the directed distances add, since
\[
 (A\times C)+(B\times D)=(A+B)\times(C+D)
\]
and the dimensions add on products. These formulas and
inequalities persist in the ultralimit, since addition
on the nonnegative extended half-line is continuous.

Identify families with \(d_*=0\) and set \(A\le B\)
when \(\partial(A,B)=0\). All operations and distances
descend by the preceding bounds. Indeed,
\[
 \partial(A,B)\le d_*(A,A')+\partial(A',B')+d_*(B',B).
\]
If both outer terms vanish, interchange primed and unprimed
objects to obtain equality even at infinity. Applying the
contraction inequalities in each argument gives independence
of representatives for the operations. This order coincides
with \(A\cap B=A\), since
\(\partial(A,A\cap B)=\partial(A,B)\) and the opposite
distance vanishes. In particular it is antisymmetric.
For a chain \(C\le B\le A\) choose nested representatives
by replacing \(B,C\) by \(A\cap B,A\cap B\cap C\).

Then
\(\partial(A,C)=\partial(A,B)+\partial(B,C)\)
holds even for infinite values. The matrix identity
\(\partial(TA,B)=\partial(A,T^{-1}B)\) passes to the
quotient as well. Thus \(TA\le B\) if and only if
\(A\le T^{-1}B\).

This extended metric is complete. For a Cauchy sequence
choose a subsequence \(A^n\) with consecutive distances
less than \(2^{-n-1}\). On a decreasing sequence of
sets \(S_n\in\mathcal V\) require the integer index to
be at least \(n\) and the first \(n\) consecutive
distances in the components to be less than \(2^{-k}\)
at step \(k\).

The intersection of the \(S_n\) is
empty. On \(S_n\setminus S_{n+1}\) use \(A_i^n\),
choosing any representative elsewhere. Its distance
to \(A^k\) is at most \(\sum_{n\ge k}2^{-n}\) in
the limit. This gives convergence of the original
sequence. A monotone sequence with bounded total
increment is Cauchy by successive additivity.

The
limit is the corresponding supremum or infimum
because order is closed. In a finite interval this
also gives arbitrary joins. Choose finite subjoins
approaching the supremum of their relative dimensions,
accumulate them in increasing order and take their
limit \(J\). Write \(L\) for the lower endpoint and \(r\)
for the supremum. For each member \(B\), adding \(B\) to
each finite join still gives a finite join, so continuity yields
\[
 r=\partial(J,L)\le\partial(J+B,L)\le r<\infty .
\]
Additivity gives \(\partial(J+B,J)=0\), hence \(B\le J\).
Every upper bound dominates \(J\) by closedness of the order.
The infimum follows by the reversed argument.

\paragraph*{\normalfont\itshape Representing the quotient by actual subspaces.}
We choose simultaneous representatives for the subspaces of the quotient in
Section~\ref{strict159}.

Here is a construction with formal vectors implementing
the solution argument. In each arity let
\(\mathcal L_d\) denote the quotient just formed.
Identities with sums, intersections, products and
matrix images or inverse images which hold in all
components continue to hold as identities of these
operations.

In particular the following projection
rule is available. For a space \(A\) and a space
\(D\) on coordinates \((x,y)\), with projection
\(D_x\), require \((Tx,y)\in D\) with \(x\in A\).
The projection onto \(x\) is
\(A\cap T^{-1}D_x\). This is an identity of finite
operations, since the requirement is the intersection
of \(A\times\top\) with the inverse image of \(D\)
by \((T,1)\). The same argument allows additional
untouched coordinates.

Introduce symbols \(v_\lambda\), assigning to each
finite set \(S\) of them a space \(A_S\) in its
coordinate arity, with exact projection to \(A_{S'}\)
for \(S'\subset S\). Begin with a separate tuple for
each space of each finite arity, assigned that space.
For finitely many tuples take the product of their
spaces and project to the specified coordinates.

For a rational matrix \(T\) on a finite set \(S\)
of current symbols and \(B\in\mathcal L_d\), suppose
\(TA_S\le PB\) for a rational matrix \(P\). Add a
fresh tuple \(y\) with
\[
 y\in B,\qquad Py=Tv_S .
\]
Specifically, on any finite old set \(S'\supset S\)
and the new tuple use the intersection of
\(A_{S'}\times B\) with the kernel of this equation.
Its old projection is exactly \(A_{S'}\) by the
projection rule. Projection to any smaller old set
containing \(S\), keeping \(y\), gives the same
construction there, since the equation only involves
\(S,y\).

For all other subsets define the assignment
by projection after adjoining the missing coordinates
of \(S,y\). The preceding identities imply consistency
by passing to the union of two choices. Well order
the set of all requests on the current symbols, perform
these extensions successively, and at limit ordinals
retain all finite assignments.

Repeat this procedure
for countably many rounds. Every request on finitely
many final symbols occurs by the round after they
have all appeared.

More precisely, for an infinite cardinal \(\kappa\) bounding the
field and the disjoint union of the sets \(\mathcal L_d\), one
starts with at most \(\kappa\) symbols. A round on at most
\(\kappa\) symbols has at most \(\kappa\) requests, since the
matrices and tuples are finite. It adds at most \(\kappa\)
symbols. At a limit stage each finite set has appeared at a
single earlier stage and its assignment has never changed.
In particular the condition \(TA_S\le PB\) of a request
remains true until the request is treated.

In the free rational vector space on the symbols
declare a formal tuple \(Tv_S\) to belong to \(A\)
when \(TA_S\le A\). This is independent of enlarging
\(S\). It is a linear condition on tuples, since two
tuples on a common set satisfying it have joint image
in \(A\times A\), and addition and scalar multiplication
carry this product or space into \(A\).

Divide the
free space by the vectors declared to belong to zero.
By the product rule a tuple belongs to zero precisely
when each coordinate belongs to zero,
so membership descends. Call the resulting subspace
\(\widetilde A\). The original tuple for \(A\) belongs
to \(\widetilde B\) precisely when \(A\le B\).

Indeed if two representatives differ coordinatewise by vectors
of zero image, use a common finite set of symbols. The joint
image of the first tuple and the difference then lies in
\(A\times0\) whenever the first tuple belongs to \(A\).
Addition gives membership of the second tuple, and subtraction
gives the converse. For the original tuple the assigned space
remains exactly \(A\) by the old projection identity.

Thus
the correspondence reflects order. It preserves
intersections and inverse images by their definitions,
and preserves images because every membership in
\(PB\) has the solution \(y\) adjoined above. Products
are intersections of coordinate inverse images and
sums are images of products under addition.

Finally
top and zero become the full and zero spaces in
each arity. This realizes the complete strict relative
dimension system with all its indicated operations.
The vector space may be large. Only the specified
family of subspaces carries the dimension. In particular,
for a nonempty family with an infimum in this system,
\[
 Tv_S\in\bigcap_\lambda\widetilde A_\lambda
 \quad\Longleftrightarrow\quad
 TA_S\le A_\lambda\ \text{for every }\lambda
 \quad\Longleftrightarrow\quad
 TA_S\le\bigwedge_\lambda A_\lambda .
\]
Thus these meets really are intersections of subspaces.
For an infinite join in a finite interval we use the
least upper bound within the specified family, computed
as the dimension limit of finite sums above. No assertion
that every vector of that limit is a finite sum is needed.

For \(K\le H\) with \(\partial(H,K)<\infty\), take
in arity \(d\) all \(K^d\le A\le H^d\) and read them
as \(A/K^d\) in \((H/K)^d\). Matrix images are read
by adjoining the target \(K\)-power, and inverse
images by intersecting with the domain \(H\)-power.
The image identity for \(\partial\) gives the same
dimension law after reading, and completeness follows
from closedness of the interval.

With
\(H=U(0,0)+K(0,0)\), \(K=K(0,0)\), the dimension
of the one-coordinate space is one by \eqref{real158eq}
and Section \ref{rank155}. This constructs the
probability interval used in Section \ref{lap153}.

\subsection{What is determined by the matrix ranks}\label{agree160}
We characterize the intersections and images determined by the ranks of
Section~\ref{strict159}.

We prove the comparison for cut expressions. This is necessary because
a realization need not use the same ambient space
after extending the tag set.

\paragraph*{\normalfont\itshape Finite expressions.}
We express each finite combination of the spaces of Section~\ref{strict159}
by ranks of block matrices.

In any realization of \eqref{real158eq} take finite
tag lists \(C_*,B_*\) and set
\[
 H=\sum_{c\in C_*}U_c,\qquad L=\bigcap_{b\in B_*}K_b .
\]
Then \(\partial(H,L)\) is the rank of the all-ones
matrix on those lists, hence finite. Read the interval
\([L,H+L]\) as in Section \ref{strict159}. Its generators
are \(\overline U_c=(U_c+L)/L\) and
\(\overline K_b=((H+L)\cap K_b)/L\). They span and
have zero common kernel, respectively. The same matrix
ranks hold for them.

Indeed \(T\prod(U_{a_i}+L)\)
differs from \(T\prod U_{a_i}\) only by adding a subspace
of \(L^m\), which all selected covector kernels contain.
Intersecting those kernels with \((H+L)^m\) does not
change the relative dimension on an image therein.

In this finite interval the dimension of any presentation
of Section \ref{real158} must equal \eqref{dim158}.
In fact the relative dimension of the input product
over the kernel of the constraints is \(\rho(P)\).
Imposing the output to be zero in addition replaces
this by \(\rho\binom P{\widehat X}\).

The increment
is the dimension of the image of the constrained
space under \(X\), by the matrix identity. Thus
dimensions of all finite expressions in the indicated
generators, with rational images and inverse images,
are determined, since the presentation operations
of Section \ref{real158} produce such a presentation
recursively.

In particular a change multiplying all
input ranks by a positive constant multiplies every
such dimension by that constant.

For example, if one fixes \(K=K_{b_0}\) and uses
only images of the \(U_c\) modulo \(K\), it suffices
to take \(B_*=\{b_0\}\). One may enlarge the list
of \(c\)'s as needed, taking all of them before the
finite calculation. If inverse images in a smaller
interval are needed, impose the domain constraint
as well.

Dually, tests on \(U_{c_0}\) by finitely
many covector kernels use \(C_*=\{c_0\}\). The spaces
\(U_{c_0}\cap K_b\) then all contain \(U_{c_0}\cap L\),
which disappears on reading.

\paragraph*{\normalfont\itshape Closed operations.}
We pass from finite combinations to the closed subspaces of
Section~\ref{strict159}.

Suppose two systems have matching matrix ranks on
the indicated tags. In each fixed finite interval
their finite expressions have matching \(d_*\)-distances,
since these use only dimensions of sums and intersections.
An isometry on those expressions therefore extends
uniquely to their closures by completeness.

Matrix
operations, finite sums and intersections commute with
this extension by the contractions in Section
\ref{strict159}. For an arbitrary intersection of
images \(A_\lambda\) modulo \(K\), include a fixed
member of finite dimension in every finite intersection.
Its dimension decreases to the infimum of the finite
dimensions.

Write \(d\) for dimension modulo \(K\). Fix the index \(\lambda_0\)
of the chosen member and put
\[
 A_F=\bigcap_{\lambda\in F}A_\lambda,\qquad
 \alpha=\inf_{\lambda_0\in F,\ F\ {\rm finite}}d(A_F).
\]
Choose finite \(F_n\ni\lambda_0\) with \(d(A_{F_n})<\alpha+2^{-n}\).
Set \(B_n=A_{F_1\cup\cdots\cup F_n}\). For \(j\ge n\),
\[
 d_*(B_n,B_j)=d(B_n)-d(B_j)<2^{-n}.
\]
Thus \(B_n\to B\) and \(d(B)=\alpha\). For every \(\lambda\),
\[
 \alpha\le d(B_n\cap A_\lambda)\le d(B_n)
 \quad\Longrightarrow\quad d(B\cap A_\lambda)=d(B).
\]
Strictness gives \(B\le A_\lambda\). Every lower bound lies in
each \(B_n\), hence in \(B\) by closedness of the order.
The same finite sets work in both systems, regardless of the
cardinality of the index set.

The bounded join statement follows dually. In particular
the cuts of Section \ref{lap153} are determined in this
sense by the ordinary matrix ranks, taking the \(y=0\)
member as the fixed upper bound. Their finite intersections
and column images may be compared by approximating
each cut first.

All approximants for a given cut,
viewed modulo \(K\), lie in that fixed upper bound,
although the auxiliary spaces used to calculate them
need not. This proves the agreement assertion required
there for extensions preserving old ranks.

\paragraph*{\normalfont\itshape Consequences of one-tag domination.}
We compare kernels in Section~\ref{strict159} when a single parameter is
increased.

Suppose replacing a column tag \(u\) by \(u_0\) never
decreases the rank, at each fixed height with all
other entries and tags unchanged. For every finite
covector list with common kernel \(L\),
\[
 U(u,c)\subset U(u_0,c)+L .
\]
Indeed apply the comparison to two columns of ones
tagged by \(u,u_0\) at height \(c\). The replacement
gives duplicate columns, so modulo \(L\) the sum
has the dimension of the second space alone.
Similarly if replacing a covector tag \(\tau\) by \(\tau_0\)
never decreases rank, use two identical covectors of ones
on any column list with sum \(H\). This gives
\[
 H\cap K(\tau_0,c)\subset K(\tau,c),
\]
since imposing both kernels contributes exactly as much
as imposing the second alone. In particular these
conclusions permit other covector or column tags to be
included in the finite comparison before taking
limits. This is the meaning of the two domination
conditions.

\subsection{Interpolation of a common subspace}\label{sort161}
We interpolate a single subspace common to the rank conditions of
Section~\ref{agree160}.

We prove the estimate needed
to split the Euclidean cuts. Write \(U_a,K_b\) for a
realization of the Euclidean rank of Section \ref{eu156},
where a tag is now a vector and a height, and
\(a+r\) adds \(r\) to the height only.

\begin{lemma}[Interpolation of columns and kernels]\label{res:conv161}
Write \(S\)
for a finite sum of column spaces and \(B\) for a
finite intersection of covector kernels. For \(s,t>0\),
\(s+t=1\), we have
\begin{equation}\label{conv161}
 U_{sa_0+ta_1}\subset U_{a_0}+U_{a_1}+B,\qquad
 S\cap K_{b_0}\cap K_{b_1}\subset K_{sb_0+tb_1}.
\end{equation}
\end{lemma}
\begin{proof}
For the first assertion append the interpolated
column to two columns of ones over the covector list of
\(B\). At either endpoint the appended column is
redundant. Logarithmic convexity in this column
bounds the rank by the original rank, so the increase
is zero. For the second assertion append a covector in
the same way, testing on the column list of \(S\).
\end{proof}

\paragraph*{\normalfont\itshape Merging two increasing lists.}
We refine the two ordered lists of Section~\ref{agree160} to a common list
of levels.

On pairs of spaces use componentwise order, join
and meet, and set \(f(A,B)=\partial(A,B)\). Then
\[
 f(X\vee Y)+f(X\wedge Y)\le f(X)+f(Y).
\]
Indeed for \(X=(A,B),Y=(C,D)\) with finite right side,
one may read the interval between
\((A\cap B)+(C\cap D)\) and \(A+C\) for the join
loss. More explicitly the join loss is bounded by
the dimension of
\((A+C)/((A\cap B)+(C\cap D))\). The addition
map from \(A/(A\cap B)\oplus C/(C\cap D)\) onto
that quotient has kernel the image of \(v\mapsto(v,-v)\)
on \(A\cap C\), with dimension
\(\partial(A\cap C,B\cap D)\). This proves the
inequality by relative additivity. Infinite right
side is immediate.

For increasing lists \(x_0,\ldots,x_{p-1}\) and
\(y_0,\ldots,y_{q-1}\) in this lattice, use the
sentinels \(x_{-1}=y_{-1}=\bot\), \(x_p=y_q=\top\).
There exists an increasing list \(z\) of length \(p+q\)
with
\begin{align}
 \sum_m f(z_m)&\le\sum_i f(x_i)+\sum_j f(y_j),\label{merge161}\\
 x_i\wedge y_j&\le z_m &&(i+j=m,\ 0\le i\le p,\ 0\le j\le q),\notag\\
 z_m&\le x_i\vee y_j &&(i+j=m-1,\ -1\le i<p,\ -1\le j<q).\notag
\end{align}
We record also the stronger bounds used below,
\begin{equation}\label{sand161}
 \bigwedge_{i+j=m-1}(x_i\vee y_j)\ \le z_m\le\
 \bigvee_{i+j=m}(x_i\wedge y_j),
\end{equation}
with the same respective ranges. To verify them,
start with \(q=0\), when both extremes are \(x_m\)
by the two sentinels. At the next insertion replace the
old upper sentinel by the new entry \(y_q\) and set
\(y_{q+1}=\top\). Insertion into a list of length \(p+q\)
gives \(z'_m=(z_{m-1}\vee y_q)\wedge z_m\) using
the two sentinels for \(z\). This list increases.
Successively compare the carried element, initially
\(y_q\), with \(z_m\), outputting the meet and carrying
the join. The carry after step \(m\) is \(z_m\vee y_q\).
This proves the sum inequality.

For the lower bound in \eqref{sand161}, a common
lower bound of the new joins is below \(z_m\) by
induction when \(m<p+q\). It is below \(z_{m-1}\vee y_q\)
as well. For \(m\le q\) use \(y_m\le y_q\), and for
\(m>q\) use the join with \(i=m-1-q,j=q\), since
\(x_i\le z_{i+q}\) by the old bounds.

For the upper
bound, a common upper bound of the new meets dominates
all the old meets for \(m-1\) after increasing \(j\)
by one, except for the old sentinel \(j=q\), which
is replaced by the new sentinel \(q+1\) with the same
effect.

Thus it dominates \(z_{m-1}\) when \(m>0\).
Write \(w\) for this upper bound.
If \(m<q\) all old meets at \(m\) already lie below
\(w\). If \(q\le m<p+q\), all except the old sentinel
term \(x_{m-q}\) are below \(w\wedge y_q\), so
\[
 z_m\wedge y_q\le((w\wedge y_q)\vee x_{m-q})\wedge y_q
 =(w\wedge y_q)\vee(x_{m-q}\wedge y_q)\le w.
\]
At \(m=p+q\) the new sentinel meet gives \(y_q\le w\).
Modularity now gives
\(z'_m=z_{m-1}\vee(z_m\wedge y_q)\le w\).
The two individual bounds in \eqref{merge161} follow
from \eqref{sand161}, since any indicated meet is
below each indicated join by comparing the indices.
This proves the merging assertion without assuming
distributivity.

\paragraph*{\normalfont\itshape The finite average.}
We average the dimensions of Section~\ref{agree160} before taking a limit.

Put \(a=sa_0+ta_1\). For a target covector tag \(b\)
write \(b^*=b-1,\ b_i=b^*+a_i-a\), with the latter
operations on vectors and heights simultaneously. Set
\[
 P_i(u)=U_{a_i+u},\quad Q_i(u)=K_{b_i+u},\quad
 P(u)=U_{a+u},\quad Q(u)=K_{b^*+u},\quad
 B=Q_0(0)\cap Q_1(0)\cap Q(0).
\]
The matched scalar ranks, including the middle pair,
are \(v e^{u-w}\) at column shift \(u\) and covector
shift \(w\), where \(v=\partial(P(0),Q(0))\).
The two crossed ranks are bounded by \(C e^{u-w}\)
for a fixed \(C\), by \eqref{pair156}.

Fix \(0<\eta\le1\), integers \(k\ge1,D\ge1\),
and put \(n=D+2k+1,\ p=\lceil sn\rceil,\ q=\lceil tn\rceil\),
\(Y=k\eta\). Choose \(\Lambda\ge\max(p\eta/s,q\eta/t)\),
\(T=P_0(\Lambda)+P_1(\Lambda)+B\). Merge the increasing
lists of pairs
\[
 x_i=(P_0(u)+P_1(u-Y)+B,\ Q_0(u)\cap Q_1(u+Y)\cap T),
 \qquad u=i\eta/s,\quad 0\le i<p,
\]
and \(y_j\) given by interchanging \(0,1\) and using
\(w=j\eta/t,\ 0\le j<q\). Each first component lies
in \(T\) and \(B\) lies in both relevant kernels.
By summing the four scalar bounds the error of each
pair is at most
\[
 w_* = v+2Ce^{-Y}+ve^{-2Y}.
\]
For \(k\le l<k+D\) put \(m=l+1,\ h=l\eta\).
We claim that the merged pair \(z_m=(A_m,B_m)\)
satisfies
\begin{align*}
 A_m&\supset P(h)+((P_0(h)+B)\cap(P_1(h)+B)),\\
 B_m&\subset Q(h+\eta).
\end{align*}
For the lower bound in \eqref{sand161} an ordinary
join has \(i+j=l\), hence \(su+tw=h\).
Its first component contains \(P(h)\) by \eqref{conv161}
and the indicated intersection since \(\max(u,w)\ge h\).
For a single term \(x_m\) use \(u=m\eta/s\),
\(u-tY\ge h\), and interpolate \(P_0(u),P_1(u-Y)\).
The inequality follows from \(m\ge k\) and
\(m/s-m=mt/s\).

The other single term is symmetric.
For the upper bound an ordinary meet has \(i+j=m\).
Its second component lies in \(Q_0(u)\cap Q_1(w)\cap T\),
hence in \(Q(su+tw)\) by \eqref{conv161} of Lemma~\ref{res:conv161}. Indeed
\(B\) is contained in both kernels and in \(Q(su+tw)\),
so one can first intersect their common kernel with
\(P_0(\Lambda)+P_1(\Lambda)\) and then add \(B\).

For a single term \(x_i\) with \(i+q=m\) we have
\(u+tY\le m\eta\), since
\[
 s(m-tk)-(m-q)=q-t(m+sk)\ge t(n-m-sk)\ge0 .
\]
Thus use \(Q_0(u),Q_1(u+Y)\).
The other boundary is symmetric. This proves both claims.

Writing \(J(h)=(P_0(h)+B)\cap(P_1(h)+B)\), we obtain
by relative additivity
\[
 f(z_m)\ge ve^{-\eta}+
 \partial(J(h),P(h)+Q(h+\eta)).
\]
Sum over the \(D\) indicated indices and use
\eqref{merge161}. For at least one such \(h\),
\[
 \partial(J(h),P(h)+Q(h+1))
 \le \frac{D+2k+3}{D}w_*-ve^{-\eta}.
\]
Given \(\epsilon>0\), first choose \(\eta\) small,
then \(k\) large and finally \(D\) large to make this
less than \(\epsilon\). Simultaneously shifting all
column and covector heights by \(-h\) leaves all ranks
unchanged, hence also the displayed relative dimension
by Section \ref{agree160}, using the common bottom
\(B\) before shifting. We conclude that for some
finite intersection \(B'\) of covector kernels,
\begin{equation}\label{meet161}
 \partial((U_{a_0}+B')\cap(U_{a_1}+B'),U_a+K_b)
 <\epsilon .
\end{equation}
One can always decrease \(B'\) by imposing more covector
kernels. For \(s=0\) or \(t=0\) take \(B'=K_b\).

\subsection{Splitting in opposite directions}\label{split162}
We split the interpolation of Section~\ref{sort161} in two opposite
directions and compare the end terms.

We complete the argument.
First replace \(K_b\) in \eqref{meet161} by any finite
intersection \(B\) of covector kernels, and require \(B'\subset B\).
To see this, for \(S=\sum_i U_{(\xi_i,c_i)}\) put
\(K_R=K_{(0,-R)}\). For a covector tag \(b=(\zeta,d)\),
covector interpolation in \eqref{conv161} gives
\[
 S\cap K_R\cap K_{(2\zeta,2d+R)}\subset K_b,\qquad
 \partial(S\cap K_R,K_b)
 \le \sum_i e^{c_i-2d-R+\|\xi_i-2\zeta\|^2/2}.
\]
Summing over the covector list shows
\(\partial(S\cap K_R,B)\to0\).
Take \(S=U_{a_0}+U_{a_1}+U_a\), choose \(R\) making
this loss less than \(\epsilon/2\), then use
\eqref{meet161} with target \(K_R\) and error
\(\epsilon/2\). Intersect the resulting \(B'\) also
with \(B,K_R\). The left space lies in \(S+B'\).
Inside this space the intermediate target is
\[
 (U_a+K_R)\cap(S+B')=U_a+(K_R\cap S)+B'
\]
by modularity. Passing from it to \(U_a+B\) contributes
at most \(\partial(K_R\cap S,B)\), as asserted.

\paragraph*{\normalfont\itshape A finite sweep through the heights.}
We vary the two cutoffs of Section~\ref{sort161} in opposite directions
over a finite interval.

For a column tag \(a=(\xi,c)\), a displacement
\(v=(e,-\beta)\) and \(B\) as above put
\[
 W=((U_a+B)\cap(U_{a+v}+B))+
   ((U_a+B)\cap(U_{a-v}+B)).
\]
We prove \(U_a+B=W\). Fix \(\eta>0\), \(k\ge1\),
and for \(0\le i\le 2k+1\) set
\[
 A_i=U_{a+v+(i-k)\eta}+B',\qquad
 D_i=U_{a-v+(k-i)\eta}+B' .
\]
Use one \(B'\subset B\) for all \(0\le i\le2k\),
so that
\(\partial(A_i\cap D_i,U_a+B)<\epsilon/(2k+1)\).
This is possible by the preceding paragraph at the
midpoint, taking the intersection of the finitely
many choices. For \(i\le k\) the intersection lies
in \(U_{a+v}+B\), and for \(i\ge k\) it lies in
\(U_{a-v}+B\). Thus the same bound holds with
target \(W\), by intersecting \(U_a+B\) with the
corresponding space.

By \eqref{conv161}, \(U_{a-\eta}\subset A_i+D_{i+1}\)
for all these \(i\), since the midpoint has height
\(c-\eta/2\). Consequently
\[
 U_{a-\eta}\subset A_0+\sum_{i=1}^{2k}(A_i\cap D_i)
                         +D_{2k+1}.
\]
Indeed write a vector in all the indicated decompositions.
Consecutive \(A\)-parts differ by a vector of \(A_i\)
because \(A_{i-1}\subset A_i\), and of \(D_i\)
because \(D_{i+1}\subset D_i\). Equivalently this
follows by successive modular identities. The two
end terms contribute \(O(e^{-k\eta})\) modulo \(B\) by
\eqref{pair156}. Therefore
\(\partial(U_{a-\eta},W)\le\epsilon+O(e^{-k\eta})\).
For fixed \(\eta\) send \(k\) to infinity and
\(\epsilon\) to zero. Finally
\[
 \partial(U_a,U_{a-\eta}+B)
 =(1-e^{-\eta})\partial(U_a,B)
\]
by height scaling. Letting \(\eta\downarrow0\)
and using strictness proves
\begin{equation}\label{split162eq}
 U_a+B=((U_a+B)\cap(U_{a+v}+B))+
          ((U_a+B)\cap(U_{a-v}+B)).
\end{equation}

The proof applies in the opposite lattice with
\[
 U^*_{(\xi,c)}=K_{(\xi,-c)},\quad
 K^*_{(\xi,c)}=U_{(\xi,-c)},\quad
 \partial^*(A,B)=\partial(B,A).
\]
Indeed the pair law becomes \eqref{pair156}, the
two interpolations interchange, and the height
scalings interchange signs as required. Common height
translation preserves the dimensions in a finite
interval by Section \ref{agree160}. The finite sweep
uses only modularity. Put \(X=U_{a-\eta}\) and
\(W_i=A_0+\sum_{1\le j<i}(A_j\cap D_j)\).
Initially \(X\subset W_1+D_1\). Since \(W_i\subset A_i\)
and \(D_{i+1}\subset D_i\), the induction step is
\begin{align*}
 X&\subset (W_i+D_i)\cap(A_i+D_{i+1})\\
  &=W_i+(D_i\cap(A_i+D_{i+1}))\\
  &=W_i+(D_i\cap A_i)+D_{i+1}=W_{i+1}+D_{i+1}.
\end{align*}

This proves the sweep in either order.
In the original lattice the dual statement implies,
for any finite sum \(S\),
\begin{equation}\label{dual162eq}
 ((S\cap K_{b+v})+K_b)\cap((S\cap K_{b-v})+K_b)=K_b .
\end{equation}
In fact the dual equality has factors
\((S\cap K_b)+K_{b\pm v}\) with the height direction
reversed, and intersection \(S\cap K_b\).
Intersecting each factor with \(S\) replaces it
by \((S\cap K_b)+(S\cap K_{b\pm v})\).
Reading modulo \(S\cap K_b\) in \(S\), or equivalently
modulo \(K_b\) in \(S+K_b\), gives \eqref{dual162eq}.

\paragraph*{\normalfont\itshape Half rays.}
We let the endpoints of the interval in Section~\ref{split162} tend to
infinity.

Fix \(K=K_{(0,0)}\), and write \(\bar U_a=(U_a+K)/K\).
For \(e\in\mathbb R^q,b\in\mathbb R\) define
\[
 C_e^a(b)=\bigcap_{y\ge0}\bar U_{a+y(e,-b)} .
\]

\begin{inputclaim}[Sum of two opposite cuts]\label{res:op162}
For every tag \(a\), direction \(e\) and \(b\in\mathbb R\),
\begin{equation}\label{op162}
 C_e^a(b)+C_{-e}^a(-b)=\bar U_a.
\end{equation}
\end{inputclaim}
\begin{proof}
It suffices to prove this for two finite intersections
including \(y=0\), since they approximate the respective
cuts in distance. Choose \(x>0\) beyond all their
parameters. For each intermediate point on the positive
segment apply \eqref{meet161} to the endpoints
\(a,a+x(e,-b)\) with target kernel \(K\), and likewise
on the negative segment. Decrease the common bottom
\(B'\) to lie in \(K\) and in all the finitely many
bottoms so obtained. Write \(v=(e,-b)\) and put
\[
 I_\pm=(U_a+B')\cap(U_{a\pm xv}+B'),\qquad
 J_\pm=(I_\pm+K)/K.
\]
In particular we intersect before projecting. Indeed for
\(0<y_i<x\) and \(V_i=\bar U_{a+y_i v}\), the bound
\eqref{meet161} at \(s=1-y_i/x,\ t=y_i/x\) gives
\[
 \partial(J_+,V_i)
 =\partial(I_++K,U_{a+y_i v}+K)
 =\partial(I_+,U_{a+y_i v}+K)<\epsilon_i .
\]
The second equality holds because the target contains \(K\).
The estimate at \(y_i=0\) holds with loss zero. Hence
\[
 \partial(J_+,\bigcap_i V_i)
 =dJ_+-d\bigcap_i(J_+\cap V_i)
 \le\sum_i\big(dJ_+-d(J_+\cap V_i)\big)
 <\sum_i\epsilon_i
\]
for a nonempty list, by successive modularity. The negative endpoint has the same
bound for its list. Equation \eqref{split162eq} at
\(B'\) gives \(I_++I_-=U_a+B'\), whence
\(J_++J_-=\bar U_a\) since \(B'\subset K\).
Writing \(V_+,V_-\) for the two finite intersections,
we obtain by the triangle inequality and contraction under sums
\[
 \partial(\bar U_a,V_++V_-)
 \le \partial(J_+,V_+)+\partial(J_-,V_-).
\]
The left side is independent of \(B'\) and the right
side can be made arbitrarily small. Strictness proves equality and passage
to the limit gives \eqref{op162}.
\end{proof}

\section{Gaussian cuts and independence}\label{topic47}
We separate the cuts arising in Section~\ref{split162} and compute their
joint law. Representation by a single linear form or column makes
independence accessible on the generated subspaces.

\subsection{Separation and restriction of cuts}\label{cuts163}
We restrict the cuts associated with the splitting of
Section~\ref{split162} and estimate the resulting change in dimension.

Continue in the Euclidean system, modulo \(K=K_{(0,0)}\).
We prove the remaining geometric statements.
Write \(D_e^a(b)=C_{-e}^a(-b)\). Then \(C_e^a\)
decreases and \(D_e^a\) increases. The former is
left continuous in dimension distance. Indeed if
\(b_n\uparrow b\), the intersection over \(n\) and
\(y\ge0\) may be taken in either order, by the
greatest lower bound property. At fixed \(y\) the
heights decrease to the desired one, and
\[
 d\bar U_{(\xi,c)}=\exp(c+\|\xi\|^2/2)
\]
is continuous in \(c\). Hence the intersection at
fixed \(y\) equals the desired member by strictness.
Likewise \(D_e^a\) is right continuous. Taking \(y=1\)
shows \(d C_e^a(b)\to0\) as \(b\to+\infty\) and
\(d D_e^a(b)\to0\) as \(b\to-\infty\). By \eqref{op162} of Proposition~\ref{res:op162}
the other two limits are \(d\bar U_a\).

\paragraph*{\normalfont\itshape Strictly separated thresholds.}
We begin by comparing the cuts of Section~\ref{split162} when the two
thresholds differ strictly.

For \(u<m<v\) and any finite lists of tags \(a_i,a'_j\),
put \(P=\sum_i C_e^{a_i}(v)\), \(Q=\sum_j D_e^{a'_j}(u)\).
For an additional tag \(a_0\) define
\[
 T_y=\big((U_{a_0}\cap K_{(ye,-ym)})+K\big)/K .
\]
We claim
\begin{equation}\label{sep163}
 d((T_y+P)\cap Q)\longrightarrow0\quad(y\to+\infty),
 \qquad P\cap Q=0.
\end{equation}
Use for \(S_y\) the sum of \(U_{a_0}\), all
\(U_{a_i+y(e,-v)}\) and all \(U_{a'_j-y(e,-u)}\).
By \eqref{dual162eq} the images modulo \(K\) of
\(S_y\cap K_{(ye,-ym)}\) and \(S_y\cap K_{(-ye,ym)}\)
have zero intersection. The former contains \(T_y\).
Writing \(a_i=(\xi_i,c_i)\), the error of restricting
its \(i\)-th positive summand to the first kernel is
\[
 \partial(U_{a_i+y(e,-v)},K_{(ye,-ym)})
 =\exp(c_i+\|\xi_i\|^2/2-y(v-m)).
\]
The error on the negative side is
\(\exp(c'_j+\|\xi'_j\|^2/2-y(m-u))\).
The respective cuts lie in the images of the
unrestricted summands. Contracting under quotient,
sum and intersection thus bounds the dimension in
\eqref{sep163} by the sum of the two finite lists
of errors. This proves both assertions.

\paragraph*{\normalfont\itshape Restriction to a new base.}
We compute the change of dimension on restricting the cuts of
Section~\ref{split162} to a subspace.

\begin{lemma}[Change of the base tag]\label{res:change163}
For any two tags \(a,a'\),
\begin{equation}\label{change163}
 C_e^a(b)\cap\bar U_{a'}\subset C_e^{a'}(b).
\end{equation}
\end{lemma}
\begin{proof}
Write \(X\) for the left side. For \(u<v<b\)
put \(A_r=C_e^{a'}(r)\), \(D_r=D_e^{a'}(r)\).
Then \((X+A_v)\cap D_u=0\) by \eqref{sep163},
since \(C_e^a(b)\subset C_e^a(v)\).
Consequently
\[
 d(X+A_v)\le d\bar U_{a'}-dD_u\le dA_u
\]
by \eqref{op162}. As \(u,v\uparrow b\), left
continuity gives \(\partial(X,A_b)=0\). This proves \eqref{change163}.
\end{proof}

\begin{lemma}[Approximation by moving kernels]\label{res:kernel163}
For the varying \(T_y\) above and \(b<b^\prime\),
\begin{equation}\label{kernel163}
 \partial\big(((U_a\cap K_{(ye,-yb')})+K)/K,\,
                      C_e^a(b)\big)\longrightarrow0 .
\end{equation}
\end{lemma}
\begin{proof}
Write \(A_t=C_e^a(t)\), \(D_t=D_e^a(t)\), and \(L_y\) for
the first argument in \eqref{kernel163}. Fix \(b<u<m<v<b'\).
By monotonicity in the kernel height \(L_y\le T_y\) for \(a_0=a\)
and \(y>0\). Since \(A_v\le A_b\), modularity gives
\begin{align*}
 \partial(L_y,A_b)&\le d(T_y+A_v)-dA_v\\
 &\le d\bar U_a-dD_u-dA_v+d((T_y+A_v)\cap D_u)\\
 &\le dA_u-dA_v+d((T_y+A_v)\cap D_u),
\end{align*}
using \eqref{op162} in the last line. For fixed parameters the last
intersection has dimension tending to zero by \eqref{sep163}.
Now fix \(v\), take \(m=(u+v)/2\) for each \(u\), and let
\(u\uparrow v\) in the resulting upper bound for the limit superior.
Left continuity gives \(dA_u-dA_v\to0\).
\end{proof}

\begin{lemma}[Addition of directions]\label{res:sum163}
For directions \(e,f\) and real \(a,b,c\),
\begin{equation}\label{sum163}
 C_e^{(0,c)}(a)\cap C_f^{(0,c)}(b)
       \subset C_{e+f}^{(0,c)}(a+b).
\end{equation}
\end{lemma}
\begin{proof}
For each \(y\ge0\) the left side lies in
\(\bar U_{(ye,c-ya)}\). Apply \eqref{change163} of Lemma~\ref{res:change163}
to the second cut with this new base, then evaluate
the resulting intersection at the same \(y\).
The resulting bound is
\(\bar U_{(y(e+f),c-y(a+b))}\), proving the assertion.
\end{proof}

\paragraph*{\normalfont\itshape Reconstructing one column.}
We recover a column of the matrix in Section~\ref{agree160} from its
successive cuts.

For brevity put \(C_e(c,b)=C_e^{(0,c)}(b)\).
For every \(e,c\) we claim
\begin{equation}\label{recover163}
 \bar U_{(e,c)}=\bigvee_{b\in\mathbb R} C_e(c+b,b).
\end{equation}
The inclusion from right to left follows by taking
\(y=1\). For the reverse fix \(\delta>0\) and use
base \(a=(e,c-\delta)\). Splitting at \(b+\delta\)
and modularity give
\[
 C_e^a(b)= C_e^a(b+\delta)+
               (C_e^a(b)\cap D_e^a(b+\delta)).
\]
The intersection lies in \(\bar U_{(0,c+b)}\)
by \(y=1\) on the negative ray. By \eqref{change163}
it is contained in \(C_e(c+b,b)\). Iteration from
\(b=-n\delta\) to \(n\delta\) leaves losses at most
\(dD_e^a(-n\delta)+dC_e^a(n\delta)\) within \(\bar U_a\).
They vanish as \(n\to\infty\). Finally let
\(\delta\downarrow0\), using the continuous dimension
of \(\bar U_{(e,c-\delta)}\). This proves
\eqref{recover163} without any distribution assumption.

\subsection{The Gaussian law of the cuts}\label{gauss164}
By computing their Gaussian integrals, we identify the joint distribution of
the cuts of Section~\ref{cuts163}.

We derive the laws used from
Sections \ref{split162}--\ref{cuts163}. We use uniqueness
of the Laplace transform on an open interval of positive
parameters, so that only positive dilations are needed
in the transform argument.

\paragraph*{\normalfont\itshape One variable.}
Let \(\mu_e\) be the probability measure with
\(\mu_e([b,\infty))=d C_e(0,b)\), which exists by
left continuity, monotonicity and the two endpoint
limits in Section \ref{cuts163}.

Section \ref{agree160}
applied to a common increase of all column heights
by \(c\) gives
\[
 d C_e(c,b)=e^c\mu_e([b,\infty)).
\]
Set \(H(c)=\bar U_{(0,c)}\). For \(c'\le c\) we have
\(C_e(c,b)\cap H(c')=C_e(c',b)\) by
\eqref{change163} and monotonicity. For any increasing
function \(\phi\) and \(b_1<\cdots<b_n\), the same
intersection computation as in \eqref{stair153} gives
\begin{equation}\label{stair164}
 d\left(\sum_i C_e(\phi(b_i),b_i)\right)
 =\int\max_i\{e^{\phi(b_i)}{\bf1}_{x\ge b_i}\}\,d\mu_e(x).
\end{equation}
Indeed the overlap at the \(i\)-th step for \(i>1\)
is \(C_e(\phi(b_{i-1}),b_i)\). For \(s>0\),
\(C_{se}(c,b)=C_e(c,b/s)\) by changing the ray
parameter. Use \eqref{recover163} for \(se\) and
\(\phi(b)=sb\) in \eqref{stair164}. The supremum
of the integrals over finite sets equals the integral
of \(e^{sx}\), by taking increasing finite sets
exhausting the rationals and using monotone convergence.
Consequently
\[
 \int e^{sx}\,d\mu_e(x)=d\bar U_{(se,0)}
                  =\exp(s^2\|e\|^2/2),\qquad s>0 .
\]
For clarity, equality of transforms for \(s>0\) implies
equality of the finite measures here. The integral
is holomorphic for \(\Re s>0\), since on any compact
substrip the powers of \(|x|\) arising on differentiation
are absorbed by exponentials with slightly smaller
and larger positive exponents.

The identity theorem~\cite[Theorem~10.18]{Rudin}
then gives equality on \(s=1+it\). These are Fourier
transforms of the finite measures \(e^x\,d\mu(x)\).
Their common mass is the value at \(t=0\). If it is positive,
divide by it and apply uniqueness of characteristic
functions~\cite[Corollary~3.3.15]{Dembo}. For zero mass both
measures vanish.

Removing
the positive weight gives the assertion. Completing
the square for a standard normal \(Z\) now yields
\(\mu_e=\operatorname{law}(\|e\|Z)\). For \(e=0\)
the law is the atom at zero, so its upper tail equals
one at \(b=0\). This proves the second identity of
\eqref{scalar153}, including its endpoint convention.

We will also need the rank of two columns of ones.
Adjoin \(H(c')\) to the sum in \eqref{stair164}
with \(\phi(b)=c+b\). Terms of height at most \(c'\)
can be dropped. The overlap at the first remaining
term is \(C_e(c',b_i)\), so the integral becomes the
integral of the maximum with \(e^{c'}\). Take finite
suprema as above, using \eqref{recover163}, to get
\begin{equation}\label{max164}
 d(\bar U_{(e,c)}+H(c'))=
 \mathbb E\exp\big(\max\{c+\|e\|Z,c'\}\big).
\end{equation}
For the covector version put \(\iota(\xi,h)=(\xi,-h)\)
and apply the same argument to the rank
\[
 N^\vee(b,a;P)=N(\iota a,\iota b;P^{\mathsf T})
\]. Indeed \(\iota\) reverses
the height order. The identity \((PQ)^{\mathsf T}
=Q^{\mathsf T}P^{\mathsf T}\) therefore exchanges
the two matrix comparisons of Section \ref{rank155}.
Block sums are preserved, and a transposed triangular
block matrix is upper triangular after reversing both
block orders. A column shift \(h\) becomes a covector shift
\(-h\), with multiplier \(e^h\), and conversely.
The two convexities interchange since \(\iota\) is
linear, and the scalar exponent in \eqref{pair156} becomes
\[
 (-k)-(-h)+\|\zeta-\xi\|^2/2
 =h-k+\|\xi-\zeta\|^2/2 .
\]
Thus \eqref{max164} applied to \(N^\vee\) gives
\[
 N\left(((e,-c),(0,-c')),(0,0);\binom{1}{1}\right)
 =\mathbb E\exp\big(\max\{c+\|e\|Z,c'\}\big).
\]

\paragraph*{\normalfont\itshape Two variables.}
We determine the mixed distribution from the two opposite filtrations of
Section~\ref{split162}.

Let \(X_e\) denote the flag with steps \(C_e(0,b)\).
For flags \(X,Y\) write \(\nu_{X,Y}\) for the joint
law with upper corner probabilities
\(d(X(a)\cap Y(b))\). To recall the measure calculation,
take finite grids with decreasing chains \(A_i,B_j\)
of steps from top to zero. The mass at cell \((i,j)\)
is the dimension of
\[
 \frac{A_i\cap B_j}
 {(A_{i+1}\cap B_j)+(A_i\cap B_{j+1})}.
\]
By modularity this is the mixed difference of the
four corner dimensions. Thus all rectangle masses
are nonnegative and telescope under subdivision.
The upper corner function has one-sided continuity
by contraction of intersections and has the requisite
marginal limits. Reflecting both coordinates, we obtain
a distribution function continuous from above. The resulting
measure~\cite[Theorem~12.5]{Billingsley}, reflected back, is
the stated probability measure.

For an upper set of grid cells the sum of the masses
is the dimension of the join of the corresponding
intersections. Add cells in order, including both
strict successors before a cell. In the lexicographic
order of decreasing indices, all prior terms lie
in \(A_{i+1}+B_{j+1}\).

Its intersection with
\(A_i\cap B_j\) equals the denominator above by
modularity, and both summands already occur. Here
indices increase toward smaller spaces, so successors
mean the adjacent cells of larger index. This proves
the assertion by adding the dimension increments.

It follows that the flag sum \(X\boxplus Y\), whose
step at \(c\) is
\[
 \bigcap_{r<c}\ \bigvee_{a+b\ge r}(X(a)\cap Y(b)),
\]
has law the image of \(\nu_{X,Y}\) under addition.
Indeed for each \(r\) every finite subjoin corresponds
to a union of upper rectangles in \(\{x+y\ge r\}\),
and rational corners already cover \(\{x+y>r\}\).
The two bounds coincide on taking \(r\uparrow c\)
with the indicated closed threshold.

By \eqref{sum163} of Lemma~\ref{res:sum163} the sum \(X_e\boxplus X_f\) lies
stepwise below \(X_{e+f}\). Both have mean zero
by the marginal laws. For two flags ordered stepwise
the difference of means is the integral of the
nonnegative difference of their upper tails, by
integration of the positive and negative parts.

Vanishing of this integral implies equality everywhere
by left continuity and then equality of steps by
strictness. We obtain
\[
 X_e\boxplus X_f=X_{e+f}.
\]
Applying the same result to \(se,tf\) and changing
the two cut parameters gives for \(s,t>0\)
\[
 \int e^{sx+ty}\,d\nu_{X_e,X_f}(x,y)
      =\exp(\|se+tf\|^2/2).
\]
The preceding uniqueness proof applies successively
in the two complex variables, followed by Fourier
uniqueness with weight \(e^{x+y}\)
as above~\cite[Theorem~3.5.7]{Dembo}. Thus the joint
law is centered Gaussian of covariance
\(\langle e,f\rangle\). Explicitly it is the law of
\((pZ,qZ+rZ')\) for independent standard normals
and \(p^2=\|e\|^2,\ pq=\langle e,f\rangle,\
q^2+r^2=\|f\|^2\). This formula includes singular
Gram matrices.

\paragraph*{\normalfont\itshape Return to ordinary tags.}
Define \(F(x)(b)=C_x(0,b)\) in Section \ref{lap153}.

Here \(F(x)\) denotes the flag, distinguished by its
argument from the tensor functional. By Section
\ref{agree160} the Euclidean rank identifications
of Sections \ref{eu156} and \ref{prod157} transfer
all the finite cut calculations and their limits.
In particular these are square-integrable flags,
the joint law for comparable flags has covariance
\eqref{gram156}, and
\(F(x+x')=F(x)\boxplus F(x')\) on disjoint supports.

For the last assertion the two vectors are orthogonal
and the third is their sum. The inclusion of steps
\eqref{sum163} transfers because zero directed distance
is preserved. Simultaneous finite renaming preserves
the dimensions of all column images of steps by
Sections \ref{rank155} and \ref{agree160}.

These
give the mass, renaming, normality and addition
conditions. The general product condition
there concerns further expressions in the steps
and requires a separate argument.

\subsection{Representing a cut by one covector or column}\label{source165}
We show how one linear form or one column represents a cut of
Section~\ref{gauss164}.

The remaining arguments use extensions of the
ordinary ranks. We state the exact requirements before proving their consequences. Work on a fixed finite support,
and write \(o\) for the trivial flag, \(U_0=U(o,0)\),
\(K=K(o,0)\). Use \(N(b,a)\) for the scalar rank
with covector tag \(b\) and column tag \(a\), suppressing
height zero.

For \(x\) with \(\sigma_x>0\) put
\(p_x(b)=\Pr(\sigma_x Z\ge b)\).
Suppose we have a column parameter \(u=u(x,b)\) and
covector parameter \(\tau=\tau(x,b)\) satisfying
\begin{align}
 N(yx,u)&\le e^{-yb}, & N(o,u)&\ge p_x(b),\notag\\
 N(\tau,yx)&\le e^{yb}, & N(\tau,o)&\ge 1-p_x(b)
                                \qquad(y\ge0).\label{test165}
\end{align}
Require also that replacing \(u\) or \(\tau\) by
\(o\) on its side at fixed height never decreases
any matrix rank. Assume the rank laws and height
scaling of Section \ref{rank155} and agreement on
ordinary ranks. We claim
\begin{equation}\label{both165}
 C_x(c,b)=\frac{U(u,c)+K}{K}
   =\frac{(U(o,c)\cap K(\tau,0))+K}{K}.
\end{equation}

\paragraph*{\normalfont\itshape The column.}
For \(b_0<b'<b\) put \(L_y=K(yx,-yb')\).
Column domination in Section \ref{agree160} gives
\[
 U(u,c)\subset U(o,c)+(K\cap L_y),\qquad
 \partial(U(u,c),L_y)\le e^{c-y(b-b')}.
\]
The second assertion uses the first inequality of
\eqref{test165} and the two height scalings.
Intersecting the first inclusion with \(L_y\)
shows that the image of \(U(u,c)\) modulo \(K\)
lies within this directed error of
\(((U(o,c)\cap L_y)+K)/K\). Its directed distance
to \(C_x(c,b_0)\) therefore vanishes by
\eqref{kernel163} of Lemma~\ref{res:kernel163}, transferred by Section \ref{agree160}
on the ordinary ray.

Let \(b_0\uparrow b\) to obtain
inclusion in \(C_x(c,b)\). The source dimension is
\(e^c N(o,u)\ge e^c p_x(b)\), the dimension of the
cut by Section \ref{gauss164}. Strictness proves equality.

\paragraph*{\normalfont\itshape The covector.}
We give the dual presentation of the cut by a linear form, using the rank
comparison of Section~\ref{agree160}.

Let \(V_y=U(yx,c-yb')\) for \(b'>b\), and
\(L=K(\tau,0)\). Then
\[
 \partial(V_y,L)\le e^{c-y(b'-b)},\qquad
 (U(o,c)+V_y)\cap K\subset L
\]
by \eqref{test165} and covector domination. The cut at
\(b'\) lies in both \((V_y+K)/K\) and \(H(c)\).
Replacing \(V_y\) by \(V_y\cap L\) contributes at most
the first error, and
\[
 ((V_y\cap L)+K)\cap(U(o,c)+K)
    \subset (U(o,c)\cap L)+K .
\]
Indeed two lifts to \(V_y\cap L\) and \(U(o,c)\)
differ by a vector in the displayed intersection
with \(K\), hence in \(L\). Send \(y\to\infty\).
This proves inclusion of every cut at \(b'>b\)
in the last space of \eqref{both165}. On \(U(o,c)\)
the kernel \(L\) contains \(K\cap U(o,c)\), so the
dimension of this space is
\(e^c(1-N(\tau,o))\le e^c p_x(b)\).

As \(b'\downarrow b\), the cut dimensions approach
this upper bound by continuity of the nondegenerate
Gaussian law. This proves the second equality.
For zero variance each cut is full or zero. In a
column image use a trivial tag or a zero coefficient,
respectively.

In a system of covector conditions use no
condition or a zero-output condition, respectively.

\paragraph*{\normalfont\itshape Further requirements on the extension.}
Sections~\ref{slice168} and~\ref{finish172} extend
\eqref{slice153} to the new column parameters and \(o\), and its
transpose to the new covector parameters and \(o\). More explicitly, writing \(E=e^h,\ h\ge0\), these are
\begin{align}
 N(0,((u,h),(o,0));[P\ I_m])&=m+(E-1)N(0,u;P),\notag\\
 N(((\tau,-h),(o,0)),0;\binom Q{I_m})
      &=m+(E-1)N(\tau,0;Q).\label{bothslice165}
\end{align}
The notation \(u,\tau\) now allows arbitrary lists
of the indicated parameters. For two disjoint supports
require a rank on pairs of the extended parameters, with
heights added on forming Kronecker products and
\eqref{kron157} of Proposition~\ref{res:kron157} for every such product. On ordinary
pairs it must agree with the rank for the summed
flags.

Require domination also on replacing either
one of the two new components by \(o\), with the
other component fixed. Kronecker multiplication with
a scalar trivial tag of rank one recovers each
individual extension as a restriction to pairs.
Thus \eqref{both165} holds there on either support.

These are precisely the further properties used
below. In particular \eqref{bothslice165} on the
individual supports does not assume a slice formula
for arbitrary paired parameters.

\subsection{Independence for generated subspaces}\label{ind166}
We extend the comparison of Section~\ref{source165} from individual cuts to
the spaces they generate.

Work in the
probability interval of the paired realization. The
ordinary ranks there agree with the original ones,
so Section \ref{agree160} permits all calculations of
dimensions of expressions in the original cuts here.

\begin{inputclaim}[Dimensions on disjoint supports]\label{res:ind166eq}
Assume the extension properties of Section~\ref{source165}.
For \(S,T\) of arities \(m,n\) generated on disjoint supports,
let \(S\boxtimes T\) consist of arrays whose columns
belong to \(S\) and covectors to \(T\). Then
\begin{equation}\label{ind166eq}
 d(S\boxtimes T)=dS\,dT .
\end{equation}
\end{inputclaim}
\begin{proof}
We first treat images on both sides.
Let \(S=P\prod_i C_i,\ T=Q\prod_j D_j\), where the factors are individual
cuts or the full space. Use column parameters \(u_i,v_j\) as in
\eqref{both165} (Section~\ref{source165}), discarding zero factors.

Put \(a=dS,\ b=dT\).
Modulo the trivial paired kernel write \(A_h,B_h,D_h\)
for the respective images of
\[
 P\otimes I_n,\qquad I_m\otimes Q,\qquad P\otimes Q
\]
on columns tagged by \((u_i,o),(o,v_j),(u_i,v_j)\)
respectively, all of height \(h\). Then
\[
 dA_h=e^h an,\qquad dB_h=e^h mb,\qquad dD_h=e^h ab
\]
by \eqref{kron157} and scaling. Domination gives
\(D_h\subset A_h\cap B_h\). Indeed a column with
paired parameter \((u_i,v_j)\) belongs modulo the kernel
to the space for \((u_i,o)\) and also to the one
for \((o,v_j)\). Expand its coefficient column
\(P_i\otimes Q_j\) along the free coordinate of
each of the two images. Scaling the concatenated matrix gives
\[
 d(A_h+B_h)=e^h d(A_0+B_0)=e^h J,\qquad
 J:=d(A_0+B_0)\le an+mb-ab .
\]

For the opposite inequality form
\([P\ I_m]\otimes[Q\ I_n]\), putting height \(h\ge0\)
on the nonidentity columns of each factor, and height
zero on the identity columns. By \eqref{bothslice165}
and multiplicativity its rank is
\((m+(E-1)a)(n+(E-1)b)\), \(E=e^h\). Its image is
the sum of \(D_{2h},A_h+B_h\) and the trivial image
of dimension \(mn\). The first two have common
subspace \(D_h\) by monotonicity in height. Hence
\[
 (m+(E-1)a)(n+(E-1)b)
 \le E^2 ab+EJ-Eab+mn .
\]
Cancel \(E^2ab\), divide by \(E\) and let \(E\to\infty\).
This gives \(J\ge an+mb-ab\). Since \(A_0\cap B_0\)
is precisely \(S\boxtimes T\), modularity proves
\eqref{ind166eq}.

\paragraph*{\normalfont\itshape Covector conditions and mixed conditions.}
A space of covector conditions is one of the form \(S=\{x:(Px)_i\in C_i\}\).
Use covector parameters \(\tau_i\) for its proper cut constraints, with
trivial tag for the zero condition. By covector domination the indicated
kernel contains the trivial kernel on the trivial column space. Thus
\(m-dS=N(\tau,0;P)\), by \eqref{both165} (Section~\ref{source165}).

This formula applies also to the
concatenation of two lists of conditions, using the
same paired interval. If both \(S,T\) are spaces
of conditions, apply the preceding image calculation
to the transposed ranks with negated heights. It
uses the second identity of \eqref{bothslice165}.
The rank of the stacked conditions \(P\otimes I_n\)
and \(I_m\otimes Q\) is consequently
\[
 (m-dS)n+m(n-dT)-(m-dS)(n-dT).
\]
Subtracting from \(mn\) proves the desired product.

Finally let \(S=P\prod C_i\) be an image and \(T\)
given by \(Q\)-conditions. The column condition alone
has dimension \(an\). Imposing \(I_m\otimes Q\)
contributes the rank of \(P\otimes Q\) with column parameters
\((u_i,o)\) and covector parameters \((o,\tau_j)\). To justify
the error, take the common bottom of the trivial
kernel and all the indicated covector kernels.

Column
domination replaces every input vector by a lift
in the trivial column space modulo this bottom,
without changing any test. On that space each covector
kernel contains the trivial kernel by covector domination.
Thus the error on the image in the probability interval
is exactly the relative dimension of this matrix,
as in \eqref{real158eq}.

By the Kronecker law it is
\(a(n-dT)\), giving \eqref{ind166eq}. Array transposition
gives the other mixed case.

\paragraph*{\normalfont\itshape Eliminating auxiliary variables.}
We project the joint system of Section~\ref{source165} onto the original
coordinates.

Each generated finite expression has a presentation
\[
 S=P(D\cap\ker L),\qquad D=\prod C_i ,
\]
where the \(C_i\) are steps or the full space. Indeed
introduce one variable for each step input and impose
the equations by stacking their covectors. Sums use two
independent groups of variables, intersections equate
the outputs, and an inverse image adds a free tuple
whose transformed value is the former output.

Zero
and full spaces are immediate. Both \(PD\) and
\(D\cap\ker L\) fall under the preceding cases, the
latter by stacking coordinate and zero conditions.

Fix \(T\), and assume the product formula with \(T\)
for all \(RD\) and all \(D\cap\ker R\). For any \(R\),
applying \(R\) to the columns gives
\[
 (R\otimes I)(D\boxtimes T)\subset(RD)\boxtimes T
\]
with kernel \((D\cap\ker R)\boxtimes T\). Rank-nullity
and the assumed formulas show equality of dimensions,
hence equality of spaces. Apply this to
\(R=\binom L P\). Intersect both sides with the
condition that the first output block vanish. On
the left this restricts the input columns to
\(D\cap\ker L\), while on the right the second outputs
are exactly \(S\boxtimes T\). Thus its dimension is
\[
 \big(d(D\cap\ker L)-d(D\cap\ker L\cap\ker P)\big)dT
 =dS\,dT ,
\]
using the assumed kernel formulas for \(L\) and the
stacked matrix. This first extends the first argument
for every basic second argument. Transpose the arrays
and repeat to extend the second. If metric closures
are taken as well, the result persists since intersection
contracts and repeating a space in \(n\) coordinates
multiplies distance by \(n\). This finishes the
conditional product argument.
\end{proof}

\section{Extended ranks and finite alphabets}\label{topic48}
The remaining limit in Section~\ref{lap153} depends on the contribution of
one omitted word. We estimate it by translation and extend the resulting
identities from binary digits to finite alphabets.

\subsection{Comparison at two separations}\label{move167}
We compare the dimensions of Section~\ref{ind166} for two choices of
separation.

Use the logarithmic
weighted value \(W=\mathcal W_F\) of Section \ref{weight150},
and write \(E_G=\exp(W/G)\), with \(E_G(0)=0\).
Take \(0<h<s\). There are three distinguished legs
\(O,Z,K\) at heights \(0,h,s\) on the vertical axis.

The further legs \(H\) are in a disk of radius \(R\)
about the origin, with blank letters of weight zero.
The weights at \(Z,K\) vanish. A sum \(A\oplus B\)
uses disjoint alphabets at \(O,Z\) and the same
alphabets at \(K,H\). Put \(G=s+\pi R\).

For \(P\) write \(P_h\) for the tensor with \(K\)
moved down to \(h\), and \(P^\sharp\) for that tensor
times the diagonal on \(Z,K\) of size \(d=|K|>0\).
More precisely its entries are
\[
 P^\sharp(o,(z,k',i),k,x)=P(o,z,k',x){\bf1}_{i=k}.
\]
Consequently \(W(P^\sharp)=W(P_h)+(s-h)\log d\).

\paragraph*{\normalfont\itshape Two rules for sums.}
The sum inequality is \(E_G(A\oplus B)\le E_G(A)+E_G(B)\).
Indeed the perimeter factor is at most \(G\), and
the expansion by first-block positions in Section
\ref{mat151} only needs the index at \(O,Z\) for the
upper bound.

For a prescribed type, positions in
\(K,H\) can be further split by their counts in
the two parts at polynomial error. This argument
also proves the weighted sum bound for tensors on
identical alphabets by expanding the power and
splitting each projected term into its two types.
For \(n\) identical copies the sum is exactly a
diagonal on \(O,Z\) times the original, contributing
\(h\log n\).

At separation \(h\) the reverse bound holds with
denominator \(h\),
\[
 E_h(A_h\oplus B_h)\ge E_h(A_h)+E_h(B_h).
\]
To see it, in length \(n\) prescribe \(a\) positions
of the first kind in number only. Their set is a
common parameter at \(O,Z\) of size \(\binom na\).
Copy it to all the remaining positions of the plane
using the upper rule of Section \ref{geom78}.

This
contributes at most \((G_h-h)\log\binom na\), with \(G_h\)
the full perimeter factor at separation \(h\).
The rule applies to the restricted tensor, keeping
all its legs including padded ones. Choose on each
part maximizing types of lengths \(a,n-a\), fixing
their combined counts before copying.

After copying
one can project to the two desired types and reorder
the positions conditionally, obtaining a full diagonal
of value \(G_h\log\binom na\). Thus the net increment is
at least \(h\log\binom na\). For \(a=np\) integral, the binary
case of Cover and Thomas~\cite[Theorem~11.1.3]{CT} gives
\[
 0\le -p\log p-(1-p)\log(1-p)-n^{-1}\log\binom na
 \le 2n^{-1}\log(n+1).
\]
Let \(n\to\infty\) through multiples of the denominator of \(p\)
and maximize as in Section~\ref{rank155}.

\paragraph*{\normalfont\itshape Replacement in the presence of a summand.}
We compare the two separations in Section~\ref{ind166} after adjoining a
fixed summand.

\begin{inputclaim}[Comparison in the presence of a common summand]\label{res:sub167}
If \(W(P_h)\le W(Q_h)\) and \(P_h\ne0\), then for
every additional summand \(Z_0\),
\begin{equation}\label{sub167}
 W(P^\sharp\oplus Z_0)\le W(Q^\sharp\oplus Z_0)+2\pi R\log2 .
\end{equation}
\end{inputclaim}
\begin{proof}
For precision, replace \(P^\sharp\) temporarily by
the bare \(Z,K\) diagonal with singleton origin,
blank \(H\), and origin weight \(W(P_h)\). Its sum
with \(Z_0\) differs in value from the original sum
by at most \(\pi R\log2\). Indeed copy the binary
summand index from \(O\) to all \(H\) legs at that
error in either tensor.

It is already visible at
\(Z\). At length \(n\), prescribe \(a\) occurrences
of the first summand. The legs at \(O,Z,H\) now
know their positions. Extract in order the \(a\)
copies of \(P_h\), keeping the \(K\)-diagonal
index in place at \(Z\). This is a bijection of
active letters at each leg, and no permutation at
\(K\) is needed.

The result factors into \(P_h^{\otimes a}\)
and the bare sum restricted to these counts, with
the first origin weight reset to zero. For weighted
types, fix the counts on the two summands separately
at \(O,Z,H\), and at \(Z\) ignore correlations between
the extracted and retained letters.

These are
projections by marginal counts. Refining to joint
counts or summing back changes the bound by only
\(O(\log(n+1))\) for fixed alphabets by \eqref{sum150}.
The extracted factor thus contributes at most
\(aW(P_h)\). Conversely choose a type for that factor
within \(O(\log(a+1))\) of \(aW(P_h)\) by Section
\ref{weight150}, using zero loss for \(a=0\).

This proves equality for the two copied sums after
division by \(n\) and passage to the limit. Forgetting
the binary copies cannot increase the value. The
bare sum is increasing in its first weight, proving
\eqref{sub167} by two comparisons.
\end{proof}

\paragraph*{\normalfont\itshape Exchanging the two outputs.}
We interchange the two image spaces in the comparison of
Section~\ref{ind166}.

\begin{lemma}[Exchange of the two output spaces]\label{res:exchange167}
Let \(X\) be a restriction of \(Y\) on the origin
leg, with inherited weights. Then
\begin{equation}\label{exchange167}
 W(Y\oplus X^\sharp\oplus Z_0)
 \le W(Y^\sharp\oplus X\oplus Z_0).
\end{equation}
\end{lemma}
\begin{proof}
Let \(J\) be the origin restriction and let \(D\)
contract \(k'=i\) at the middle leg of \(Y^\sharp\),
summing over \(i\). Thus \(Y^\sharp D=Y\) and
\(JY^\sharp=X^\sharp\), viewing the tensors as
matrices in the first two legs with all other
letters fixed. The block operations
\[
 \begin{pmatrix}1&0\\J&-1\end{pmatrix}
 \begin{pmatrix}Y^\sharp&0\\0&X\end{pmatrix}
 \begin{pmatrix}D&1\\1&0\end{pmatrix}
 =\begin{pmatrix}Y&Y^\sharp\\0&X^\sharp\end{pmatrix}
\]
respect weights. Remove the upper right block by
the degeneration of Section \ref{mat151}, placing
the untouched summand in the first diagonal block.
This proves \eqref{exchange167}.
\end{proof}

Let \(I\) be the \(O,K\) diagonal of size \(d\)
with blank auxiliary letters, obtainable from \(Y\)
by weight-respecting maps on \(O,Z\). Suppose
\(E_h(Y_h)\le E_h(X_h)+e^{g/h}\). Take \(B\)
to be one entry of weight \(g\) at a fixed \(K\)
letter, with all auxiliary letters blank.

The
reverse bound gives \(W(Y_h)\le W(X_h\oplus B_h)\).
By \eqref{exchange167} of Lemma~\ref{res:exchange167} then \eqref{sub167} of Proposition~\ref{res:sub167} we may
replace \(I\oplus X^\sharp\) by
\(X\oplus B^\sharp\oplus X^\sharp\) at logarithmic
error \(2\pi R\log2\), even in an arbitrary sum.
Here \((X\oplus B)^\sharp=X^\sharp\oplus B^\sharp\)
up to reindexing. Start with \(n\) copies of \(I\),
adjoin one \(X^\sharp\) by embedding into the larger
alphabets, and repeat \(n\) times, retaining this
same extra summand. The upper sum bound gives
\begin{equation}\label{finite167}
 n^{h/G}d^{s/G}\le
 2^{2n\pi R/G}\left[
 n^{h/G}\{E_G(X)+e^{g/G}d^{(s-h)/G}\}
 +E_G(X_h)d^{(s-h)/G}\right].
\end{equation}
We used the exact contribution of identical copies
after grouping the \(n\) resulting pairs. This form
keeps just one final copy of \(X^\sharp\).

\subsection{The height identity for shrinking lists}\label{slice168}
We compute the height contribution when the lists of Section~\ref{move167}
shrink.

We give the argument.
Generalize the lists of Section \ref{tag154} by allowing
a rational array \(L(\omega;x)\) on the auxiliary
letters \(x\) for each \(\omega\in A\). At fixed
indices \(i,r\) use the coefficient
\(P_{ri}\sum_\omega L_i(\omega;x)L'_r(\omega;x')\)
on the active lists, with blanks elsewhere.

Weights are sums of letter weights on active legs
and a constant per list, placed on its index leg.
The trivial list records \(\omega\) at its origin.
Zero padding and grouping there allow this convention
also for ordinary flags. Write \(\delta L\) for
scaling all internal positions and weights, including
the constant, by \(\delta\), leaving the array unchanged.

\paragraph*{\normalfont\itshape Limits at arbitrary separation.}
We pass from the two scales of Section~\ref{move167} to an arbitrary
separation.

For now take trivial covector lists and column lists from
a family on finite nonempty sets \(A\) varying along
an inner ultrafilter. Assume the internal radii of
each fixed list are eventually bounded, and the
scalar ranks at separation one satisfy the following
uniform bound.

Write \(\mathcal V\) for the inner
ultrafilter, \(\omega\) for its index and \(o\) for
the trivial list. Include \(o\) in the family. For
each \(L\) assume,
\[
 \exists B_L>0\quad\forall\,0<\delta\le1\quad
 \left\{\omega:
 \frac{\exp W_1(o,\delta L)}{|A|}\le B_L
 \right\}\in\mathcal V ,
\]
with \(A,L,o\) evaluated at \(\omega\) and no added
heights. Only the constant must work simultaneously
for all scales. At separation \(s>0\) use the
column weights \(s a_i\) in addition to the weights
of \(\delta L_i\). Take the inner limit first and
then \(\delta\downarrow0\). The normalized exponential
value is
\[
 |A|^{-1}\exp(W_s/s).
\]
It gives the same rank at every \(s>0\). Indeed
by dilation this is the expression at separation
one with internal scale \(\delta/s\) and heights
\(a_i\). At separation one the inner limit as a
function of the scale in \((0,1]\) is bounded by
the single-entry expansion in Section \ref{rank155}.

Indeed fix the test, with \(p>0\) nonzero entries,
and a common eventual radius bound \(R_0\ge0\)
before scaling. For each \(\delta\) intersect the
radius event with the finitely many scalar events
at that scale. On this intersection,
\[
 0\le |A|^{-1}\exp W_1
 \le p^{1+\pi R_0}\max_i(e^{a_i} B_{L_i}).
\]
The support lies in the \(R_0\)-neighborhood of
the unit segment. For a given entry sequence in
the power expansion one may split the types by
the active lists at polynomial error in the power,
with \(\omega\) fixed. The bound therefore passes
to the inner limit with the same right side at
every scale.

For the convexity inequality at any
three prescribed scales it suffices to intersect
the three corresponding events. Convexity holds
before the limit since both positions and weights
are affine and exponentiation is convex increasing,
so it persists in the limit. Zero arrays
are zero at all scales.

A bounded convex function on
\((0,1]\) has a right limit at zero, as follows by
monotonicity of the secant slopes to the endpoint
one near zero. This proves independence of \(s\).

The rank laws of Section \ref{rank155} still apply.
In the matrix comparisons the active positions are
reindexed, including all their letters, so that sums
over \(\omega\) and over the matrix index commute.
The block argument only copies the block parameter,
and all radii now tend to zero in the iterated limit.

For any fixed tensor power of the lists, taken on
independent copies of \(A\), the assumptions persist.
The radius is unchanged and scalar values multiply
by the weighted product law. Section \ref{prod157}
therefore gives multiplicativity of the ranks of
Kronecker products in these systems, with heights
added.

\paragraph*{\normalfont\itshape Intersection with the trivial image.}
We compute the part of the image in Section~\ref{move167} that lies in the
trivial summand.

Use \(m\) trivial covectors and write \(r(a)\) for the
rank of \(P\) at heights \(a_i\), \(r^+(a)\) for
that of \([P\ I_m]\) with the extra columns trivial
of height zero. Put
\[
 D(a)=r^+(a)-r(a),\qquad J(a)=m-D(a).
\]
In a realization, modulo the trivial kernel, these
are the increase in dimension upon adding the trivial
image and the dimension of its intersection with
the original image, respectively. For \(0<l<1\)
we claim
\begin{equation}\label{fro168}
 m\le r(la)+m^{1-l}D(a)^l .
\end{equation}
Assume \(m>0\). Use Section \ref{move167} with
\(h=l,\ s=1,\ K=[m]\times A\). The tensor \(X\)
has origin index the column, its own auxiliary
lists, singleton middle leg, and output \((r,\omega)\)
at the top. Its added weights are \(la_i\).
Let \(Y\) append the identity on \(K\) as additional
origin letters with blank auxiliary lists. This is
the tensor for \([P\ I_m]\) after grouping at the
origin. Fix \(p>D(a)\). On a set of the iterated
ultrafilter,
\[
 E_l(Y_l)-E_l(X_l)\le |A|p
\]
by the separation-\(l\) limit. Apply \eqref{finite167}
with \(g=l\log(|A|p)\) and divide by \(|A|^{1/G}\).
Writing \(b_1=E_1(X)/|A|,\ b_l=E_l(X_l)/|A|\),
we get
\[
 n^{l/G}m^{1/G}\le
 2^{2n\pi R/G}\left[
 n^{l/G}(b_1^{1/G}+p^{l/G}m^{(1-l)/G})
 +b_l^{l/G}m^{(1-l)/G}\right].
\]
For fixed \(n\) take the iterated limit, so that
\(R\to0,\ G\to1,\ b_1\to r(la),\ b_l\to r(a)\).
Divide by \(n^l\), send \(n\to\infty\) and then
\(p\downarrow D(a)\). This proves \eqref{fro168},
also when \(D(a)=0\). Weighted arithmetic-geometric
mean now gives \(lJ(a)\le r(la)\).

\paragraph*{\normalfont\itshape Removing the factor.}
We cancel the common factor in the height comparison of
Section~\ref{slice168}.

For two tests let \(A_{ij}\) be the four images in
their paired realization, with \(i,j=1\) for the
respective original matrices and \(i,j=0\) for
the trivial identity matrices. All are read modulo
the common trivial kernel. Kronecker multiplication
and modularity give
\[
 d(A_{11}\cap A_{01})=J(a)r'(a'),\qquad
 d(A_{10}\cap A_{00})=J(a)m' .
\]
For example their first sum is the image from
\([P\ I_m]\otimes P'\), of dimension \(r^+(a)r'(a')\).
Both intersections lie in
\((A_{11}+A_{10})\cap(A_{01}+A_{00})\), of dimension
\(J(a)(r')^+(a')\) by the same computation using
\([P'\ I_{m'}]\). Their common intersection lies in
\(A_{11}\cap A_{00}\). Hence the intersection
dimension for the product is at least \(J(a)J'(a')\).

Apply the preceding bound to the \(n\)-fold product,
using \(l\sum a_i=\sum la_i\) on its indices. This
gives \(lJ(a)^n\le r(la)^n\). Taking roots and
letting \(n\to\infty\) yields \(J(a)\le r(la)\).

Suppose now that every chosen parameter is dominated
by the trivial one as in Section \ref{source165}.
At uniform height \(h\ge0\), the image contains
its height-zero image, which lies in the trivial
image by domination. Therefore
\[
 r(0)\le J(h{\bf1})\le e^{lh}r(0)\qquad(0<l<1).
\]
Letting \(l\downarrow0\) proves
\(r^+(h{\bf1})=m+(e^h-1)r(0)\).
This is the first formula of \eqref{bothslice165}.
The transposed calculation with reflected lists
and reversed height signs gives the second under
the corresponding hypotheses.

\subsection{Domination by a word at the origin}\label{dom169}
By counting its translates, we bound the contribution of the word at the
origin in Section~\ref{slice168}.

We give the extension argument. In the notation of Section \ref{slice168}
all lists needed below have only a constant weight.
Write \(o\) for the word itself, \(\Lambda=\log|A|\) and
\[
 B_s(t,u)=W\left(\sum_{\omega\in A}
      t(\omega)_{+(0,s)}\otimes u(\omega)\right)-s\Lambda
       \qquad(s\ge0),
\]
including both constants in \(W\). The subscript translates
all positions of the indicated list. Use \(-\infty\) for
the log value of zero. For a nonzero list \(t\) the value
\(B_0(t,o)\) is finite since the extra word separates
all summands. Supplied independently and contracted
at the word leg, this tensor changes \(o\) to \(t\).
The equality pairing of the two word legs is rational,
so
\begin{align*}
 B_s(t,u)&\le B_0(t,o)+B_s(o,u),\\
 B_s(t,u)&\le B_s(t,o)+B_0(o,u).
\end{align*}
In particular \(B_s(t,o)\le B_0(t,o)\), since
\(B_s(o,o)=0\). For \(d>0\) we have
\(B_{ds}(dt,du)=d B_s(t,u)\), identifying \(do=o\).

\paragraph*{\normalfont\itshape Replacement in a matrix.}
We extend the single-word comparison of Section~\ref{slice168} to a matrix
with other entries fixed.

Suppose \(B_0(t,o)=0\) and all legs of \(t\) are within
\(R\) of their origin. Consider two tests with the same
matrix and heights, differing only by the replacement
of \(o\) by \(t\) at one covector. Then
\[
 W_s(\text{new})\le W_s(\text{old})+\pi R\log 2 .
\]
Indeed at tensor length \(q\) fix the covector and column
counts. This suffices in the type formula because the
total weight is determined by these counts, and refining
by all other letter counts contributes \(O(\log(q+1))\)
by the sum inequality and repetition, with the alphabets
fixed. With \(d\) additional letters there are at most
\((q+1)^d\) count vectors. Thus the logarithm of the number
of summands divided by \(q\) is bounded by
\(d\log(q+1)/q\to0\).

Let \(a\) be the count of the designated covector.
At its origin read the binary string of length \(q\)
indicating these occurrences. Give the string to
every leg of \(t\) at error at most \(\pi Rq\log 2\)
by Section \ref{tag154}. Supply \(a\) independent
copies of the zero-separation tensor for \(t,o\).

Match their word legs with the \(a\) old active
words in order, summing over equal words. At each
other position insert the corresponding letters in
the marked positions, padding the rest by blanks. These
local maps produce exactly the new tensor with the
fixed counts, including any cancellations in the
word sums.

The change in weight is \(a\) times the
constant of \(t\), already accounted for in
\(a B_0(t,o)=0\). Divide by \(q\) and take the
supremum. This also works for a column, and for
one component of a product parameter since the other
component is left untouched.

\paragraph*{\normalfont\itshape The enlarged family.}
Take limits at separation one with radii tending to
zero, adjoining any such normalized lists to the
ordinary flags. The scalar inequalities above bound
all entries by the ordinary estimates of Section
\ref{rank155}, replacing each new list by \(o\).

The sum estimate there gives boundedness for every
fixed matrix. In the matrix comparisons for equal
parameters one moves the entire active array to the
new positions, using the copied index. Its coefficients
are unchanged, and its constant cancels. The block
argument uses only the recorded indices and
independent products.

Thus the same rank laws hold,
and the replacement inequality gives the required
domination in the limit. On independent word sets
the same reasoning applies to paired arrays, whose
coefficients multiply and whose constants add.
The copying of the two indices in Section \ref{prod157}
still identifies the Kronecker test with the product
test up to an error tending to zero.

The full word
sets multiply, so their logarithmic normalizations
add. All these arguments apply to any fixed finite
number of factors.

Finally \(F^\vee\) obtained by reflecting all points
by \((z_1,z_2)\mapsto(z_1,-z_2)\) has the same flat
laws, by invariance of the distances and by conjugating
translations and dilations. Reflection
followed by translation by \((0,s)\) interchanges
the two origins. Thus transposition interchanges
the two families for the reflected flat with internal
positions reflected and heights negated. Ordinary
lists are horizontal and require no internal change.

\subsection{A covector with one missing word}\label{missing170}
We remove one word from the covector used in Section~\ref{dom169} and
compare the resulting ranks.

We prove the finite estimates. Fix a flag \(x\) with \(\sigma=\sigma_x>0\),
a threshold \(b\in\mathbb R\), \(0<\varepsilon\le1\)
and a positive integer \(X\). Set
\[
 L=1+\varepsilon,\quad \lambda=\varepsilon/L,\quad
 K=X^2\sigma^2/2,\quad Q=e^{K-Xb},\quad
 n=\lfloor Q/X\rfloor,\quad m=n+1,\quad \nu=\log m .
\]
On \(A=\Omega_j(I)\) take the ordinary list
\(c=LXx\), scaling also its centering constant.
Write \(R\) for its radius and \(P=B_L(o,c)\).
The list \(0c\) records the word with additional
deterministic letters all at the origin, hence
\(B_L(o,0c)=0\).

Form a covector list \(v\) with an index \(i\in\{1,\dots,m\}\)
at its origin, a tuple \(w\in A^m\) at height
\(\varepsilon\), and \(n\) ordered copies of the
legs of \(c\) translated down by one. With
\(r_i(1)<\cdots<r_i(n)\) enumerating the complement
of \(i\), put
\[
 v(\omega;i,w,z_1,\ldots,z_n)
  ={\bf1}_{w_i=\omega}\prod_{a=1}^n c(w_{r_i(a)};z_a).
\]
Give \(v\) the constant of \(n\) copies of \(c\).
Write \(D=B_0(v,o)\), and \(t\) for the same list
with constant decreased by \(D\). Then \(B_0(t,o)=0\).

On the alphabet \(A^m\) take the matrix consisting of one covector
of \(m\) ones with trivial covector, and column \(i\)
carrying \(c\) on all components except \(i\),
where it carries \(o\). Denote its weighted value
at separation \(L\) minus \(mL\Lambda\) by \(H\).
We claim
\begin{align}
 B_1(t,o)&\ge H-(L+\pi R)\nu-nP,\label{missfirst170}\\
 B_1(t,\lambda c)&\le(n+\lambda)P-H+
          (1+(1+\lambda)\pi R)\nu .\label{misslast170}
\end{align}

\paragraph*{\normalfont\itshape The normalization and the column index.}
We normalize the omitted word in Section~\ref{dom169} and identify the
corresponding column coordinate.

Translating the diagram for \(D\) up by one puts
\(i\) and the missing word at height one, the tuple
at \(L\) and the other lists at zero. Thus
\[
 D\le \varepsilon\nu+\varepsilon\Lambda+n(P+L\Lambda).
\]
Indeed supply \(n\) independent word pairings for
\(P\), a diagonal for the missing word between
heights one and \(L\), and an index diagonal on
the same segment. At the top use \(i\) to insert
the missing word in its specified place and erase
the upper index. The lower lists remain in order.

For \(B_1(v,o)\) the missing word is at zero.
Copy the index from height one to zero and to
all the positions of \(c\). The convex hull lies
in the sum of the unit segment and the disk of
radius \(R\), of half-perimeter \(1+\pi R\).
Read the index below to put all active letters
in the positions of column \(i\), with blanks on the
other columns, retaining \(i\) only at zero.
This proves
\[
 H+mL\Lambda\le B_1(v,o)+\Lambda+(1+\pi R)\nu .
\]
Subtracting the upper bound for \(D\) gives
\eqref{missfirst170}. In the other direction
Section \ref{dom169} gives \(D\ge B_1(v,o)\).

\paragraph*{\normalfont\itshape Moving the index.}
We transport the omitted word of Section~\ref{dom169} to the chosen
position by permutation.

Keep the tuple at \(L\) and the \(n\) lower lists
fixed. Interpolate the position of \(i\) and the
positions and weights of the missing list. At the
first endpoint put \(i\) at zero and use \(c\)
for the missing list. From \(m\) independent
pairings supply \(i\) at zero and all lower positions,
contributing at most \(\pi R\nu\).

At each lower position
permute the \(m\) copies to put the specified one
last, leaving the others in order. At the second
endpoint put \(i\) at \(L\) and use \(0c\) below.
Use \(n\) pairings and one ordinary word diagonal
of length \(L\).

The index is now a free vector
at the top, where the tuple is permuted according
to \(i\). The redundant letters of \(0c\) are made
locally from the word. These two outputs have the
same coefficient array. Taking proportions
\(\lambda,1-\lambda\) puts the index at
\((1-\lambda)L=1\). Convexity gives
\begin{align*}
 B_1(v,\lambda c)+\Lambda
 &\le\lambda\{m(P+L\Lambda)+\pi R\nu\}\\
 &\quad +(1-\lambda)\{n(P+L\Lambda)+L\Lambda\}\\
 &=(n+\lambda)P+mL\Lambda+\lambda\pi R\nu .
\end{align*}
Subtract the lower bound
\(D\ge H+mL\Lambda-\Lambda-(1+\pi R)\nu\)
to get \eqref{misslast170}.

\subsection{The contribution of exactly one omission}\label{one171}
We determine the contribution of the single omission in
Section~\ref{missing170} before taking the limit.

Continue with the parameters of Section \ref{missing170}.
For fixed \(X,\varepsilon\)
pass first to the word ultralimit in \(j\). In this limit
\(R\to0\), \(P\to LK\) by \eqref{pair156} and dilation.
Put \(H_*=\lim_j\exp(H/L)\). This limit exists by
the ordinary product construction on \(m\) independent
word sets after dividing positions and weights by \(L\).

Let \(G=\sigma Z\) with \(Z\) standard normal. At
separation \(L\) take two columns \(o,c\) with respective
additional weights \(0,-LXb\), on a trivial covector with
both coefficients one. Their separate limiting ranks
and their joint rank, in the normalization of Section
\ref{tag154}, are
\[
 1,\qquad Q,\qquad T=\mathbb E\max(1,e^{X(G-b)})
\]
by \eqref{max164}. Form the \(m\)-fold Kronecker
product with independent words. Its rank is \(T^m\).
A pattern with \(a\) occurrences of \(c\) has rank
\(Q^a\). All the patterns having just one \(o\),
taken together, have rank \(e^{-nXb}H_*\), since
the height shift is the same for every such column.

The rank of a concatenation is at most the sum of
the ranks, by factoring through the block diagonal
matrix and adding the copies of the trivial covector.
Consequently
\[
 T^m\le e^{-nXb}H_*+(1+Q)^m-mQ^n .
\]
For \(u=m/Q\le1\), convexity and the exponential
series give
\[
 T^m\ge Q^m+mQ^n(T-Q),\qquad
 (1+Q)^m\le Q^m e^u\le Q^m(1+u+u^2),
\]
where \(\sum_{k\ge2}1/k!=e-2<1\). Substitution yields
\[
 H_*\ge m e^{nK}(T-Q-m/Q).
\]
Since \(\sigma>0\), \(m/Q\le X^{-1}+Q^{-1}\to0\).
Moreover \(\mathbb E e^{X(G-b)}=Q\), so bounded
convergence gives
\[
 T-Q=\mathbb E(1-e^{X(G-b)})_+
           \longrightarrow \Pr(G<b).
\]
Fix \(0<\theta<\Pr(G<b)\). For all sufficiently
large \(X\) the preceding lower bound is strictly
larger than \(m e^{nK}\theta\). Hence eventually
in the word ultrafilter \(H\ge L(\nu+nK+\log\theta)\).
Applying \eqref{missfirst170} and \eqref{misslast170}
at each such fixed \(X\) gives
\begin{align}
 \liminf_j B_1(t,o)&\ge L\log\theta,\label{lo171}\\
 \limsup_j B_1(t,\varepsilon Xx)
   &\le\varepsilon(K-\nu)-L\log\theta\notag\\
   &\le\varepsilon(Xb+\log X)-L\log\theta .\label{hi171}
\end{align}
Here the inferior and superior limits are along
the word filter, \(\lambda L=\varepsilon\), and
\(m\ge Q/X\). In particular the terms \(n(P-LK)\)
and \(R\nu\) disappear before \(X\) grows.

\subsection{The extended ranks and the rational limit}\label{finish172}
We identify the extended ranks of Section~\ref{rank155} with the rational
limit in Section~\ref{lap153}.

We now complete the extension.
For each \((x,b)\) use the list \(\delta t\) of
Section \ref{missing170}, \(0<\delta\le1\).
Take successive ultralimits in the order
\[
 j\longrightarrow\infty,\quad X\longrightarrow\infty,\quad
 \varepsilon\downarrow0,\quad \delta\downarrow0 ,
\]
using reciprocals of positive integers for the last
two parameters. The same four indices serve all
tags of each test. At fixed \(X,\varepsilon\) we
eventually have \(R\le1\), so the radius before
the last dilation is at most \(2+\varepsilon\).
The normalized zero-separation value remains zero.
Section \ref{dom169} therefore gives the enlarged
ranks, with unchanged ordinary restrictions. Write
\(\tau(x,b)\) for this covector tag.

\paragraph*{\normalfont\itshape Bounds on the covector.}
We bound the contribution of a single linear form using
Section~\ref{one171}.

Convexity in the separation and the normalization
at zero give
\[
 \delta B_1(t,o)=B_\delta(\delta t,o)
       \le\delta B_1(\delta t,o)\le0 .
\]
Thus \eqref{lo171} gives \(N(\tau,o)\ge\theta\)
after \(L\to1\), and then \(N(\tau,o)\ge\Pr(G<b)\).

For fixed \(y\ge0\) keep \(\delta,\varepsilon\)
positive and choose \(X\) so large that
\(a=y/(\delta\varepsilon X)\le1\). All ordinary
letters at scale zero can be retained as redundant
copies. Convexity in their scale, including the
centering, gives
\begin{align*}
 B_\delta(\delta t,yx)
 &\le(1-a)B_\delta(\delta t,o)
     +a\delta B_1(t,\varepsilon Xx)\\
 &\le \frac{y}{\varepsilon X}B_1(t,\varepsilon Xx).
\end{align*}
By \eqref{hi171} the upper limit in \(j\) is at most
\[
 yb+\frac{y\log X}{X}
       -\frac{yL\log\theta}{\varepsilon X}.
\]
At any fixed \(S>1\), on the other hand,
\[
 B_S(\delta t,yx)\le B_S(o,yx)
       \longrightarrow \frac{y^2\sigma^2}{2S}
\]
in the word limit, by dilation and \eqref{pair156}.
Interpolate in separation between \(\delta\) and
\(S\) at one. The upper limit after \(j,X\) is
bounded by
\[
 \frac{S-1}{S-\delta}yb+
 \frac{1-\delta}{S-\delta}\frac{y^2\sigma^2}{2S}.
\]
Sending \(S\to\infty\) gives \(yb\) for either
sign of \(b\). Exponentiation and the two remaining
limits prove \(N(\tau,yx)\le e^{yb}\).

\paragraph*{\normalfont\itshape The column and the height identity.}
We combine the column estimate with the identity of Section~\ref{slice168}.

Construct the covector at \((x,-b)\) for \(F^\vee\)
and reflect its internal positions back to get
the column \(u(x,b)\). Transposition gives
\[
 N(yx,u)\le e^{-yb},\qquad
 N(o,u)\ge\Pr(G<-b)=\Pr(G\ge b),
\]
by symmetry and absence of atoms. This completes
\eqref{test165}. For either family alone opposite
trivial parameters the first three filters form the inner
filter of Section \ref{slice168}. The bound by one
for each scalar follows from normalization and
Section \ref{dom169} at every dilation, and the
undilated radii are eventually at most three.

Thus Section \ref{slice168} gives \eqref{bothslice165}.
On pairs, Section \ref{dom169} gives componentwise
domination and multiplication, and Section \ref{prod157}
identifies the ordinary restriction. This proves all
the hypotheses used in Sections \ref{source165}
and \ref{ind166}.

\paragraph*{\normalfont\itshape Returning to the rational weight.}
We have the cut representation \eqref{both165},
the product law \eqref{ind166eq} and the slice
calculation of Section \ref{source165}.

Together
with Sections \ref{gauss164} and \ref{tag154}
these supply the inputs to Section \ref{lap153}.
For clarity, for a test with \(d>0\) covectors the
inner normalized quantity there tends for each
positive integer \(L\) to
\[
 dL\big(\log R(1/L)-\log d\big).
\]
The identity columns ensure positivity. The outer
limit is the flag integral of Section \ref{lap153}.
For any neighborhood of that integral first take
an open subneighborhood. For all sufficiently large
\(L\) the displayed expression belongs to it, so
for each such \(L\) the word test belongs to it
on a set in the word ultrafilter.

Empty covector sets
give zero throughout. This proves the iterated
limit needed in Section \ref{type77} with its
specified order of choices.

\paragraph*{\normalfont\itshape One family for all binary tests.}
We now combine the two limits with the separation in
Section \ref{add76}.

In particular, the rational space used
for one prime must also serve for every other prime.
Fix once and for all the minimal homogeneous flat \(F\)
of Section \ref{min92} obtained using Sections
\ref{four101} and \ref{end149}. Its family satisfies
\eqref{liou84} by Sections \ref{liou91} and \ref{close107}.

The boundary estimate of Section \ref{end90} applies to
every member of the neighborhood chosen in Section
\ref{grid84}. Thus \eqref{finite83}, and consequently
\eqref{arith77}, hold for this same \(F\). At the
positions of Section \ref{type77} take \(G=G(y)\ge L\)
in the local regularization. In applying \eqref{orient83}
order the legs with \(v\) first and restrict its alphabet to
\(A_v(X)\) by projection and inclusion. For a fixed letter at
\(v\), write \(m_j\) for the sum of \(e^{-h}|X|\) over all
completions of the next \(j\) prescribed letters. Put
\(p_1=m_1\) and \(p_j=m_j/m_{j-1}\) for \(j>1\), with zero
on a zero denominator. By the fibre bound \(m_0\le1\).
The first sum of probabilities is \(m_0\), and each subsequent
sum is zero or one. Their product telescopes to
\(e^{-h}|X|\), including at zero entries, as in
Section~\ref{cong83}. With the remaining free alphabets trivial,
\[
 H=\log |A_v(X)|,\quad \delta=1,\quad
 c=H-K(D+n)/L,\quad j_0=H-c .
\]
Indeed \eqref{copy77} applies to every \(F'\) within this
one-sided tolerance. Equation~\eqref{joint83} and the independent
infima over auxiliary diagonals give exactly \(h+j_0\)
on the right of \eqref{arith77}.

Use the fixed word ultrafilter \(\mathcal U\) above and
a free ultrafilter \(\mathcal V\) on the positive integers.
For sets of pairs use the ultrafilter
\[
 A\in\mathcal W\quad\Longleftrightarrow\quad
 \{L:\{j:(L,j)\in A\}\in\mathcal U\}\in\mathcal V .
\]
The map \(A\mapsto\{L:A_L\in\mathcal U\}\), with
\(A_L=\{j:(L,j)\in A\}\), preserves complements and finite
intersections. Thus \(\mathcal W\) is an ultrafilter. For a bounded
array \(a_{L,j}\), put \(b_L=\lim_{\mathcal U,j}a_{L,j}\) and
\(b=\lim_{\mathcal V,L}b_L\). For \(\mathcal V\)-almost all \(L\)
one has \(|b_L-b|<\eta/2\), and for each such \(L\) one has
\(|a_{L,j}-b_L|<\eta/2\) for \(\mathcal U\)-almost all \(j\).
Thus \(\lim_{\mathcal W}a_{L,j}=b\). The same argument applies
after restriction to a member of \(\mathcal W\), as in
Section~\ref{equal66}. No interchange of the limits is used.
Changing values where \(j<|I|\) or \(L<2\) has no effect.
With a finite coordinate set \(I\) and finite level set
\(E_0\) fixed, write \(s\) for any test on these data.
We have proved
\[
 \lim_{\mathcal W}V_F(s)=J(s),\qquad
 q_l^{I,E_0}(s)=\lim_{\mathcal W}V_{F_l}(s)\in\mathbb R .
\]
For the second limit the singleton estimate of Section
\ref{type77} gives boundedness on a member of \(\mathcal W\).
The rational value is independent of \(I,E_0\) once these
contain the data of \(s\). Indeed the comparison of
Section \ref{tag154} removes redundant levels, and the
constant fiber calculation of Section \ref{rank155}
identifies the ordinary ranks on enlarging \(I\).

Section \ref{agree160} passes this identification to
intersections of cuts and their images, hence to the
integrand of \eqref{J74}. Equivalently one can take the
ordinary tags on all finite supports at once, calculating
each finite rank on the union of its supports.

For any nonempty finite prime set \(E\), Sections
\ref{mat151} and \ref{ctx152} give \eqref{pre76} and the
comparisons with an arbitrary extra test on \(I,E_0\).
Section \ref{type77} supplies the joint estimate for \(E\).
Apply Section \ref{add76} before enlarging the data and
denote the resulting values by \(\Delta_l^{I,E_0,E}\).
For a fixed test \(s\) and a fixed finite set \(E'\subset E\),
\[
 0\le\sum_{l\in E'}(\log l)
   \big(J(s)-\Delta_l^{I,E_0,E}(s)\big)\le h(s),
\]
where \(h(s)\) is the maximum in Section \ref{add76}.
Its feasible set uses only the support of the fixed
matrix and the rational values at all shifts, so it is
independent of the enlargement. Each comparison used
below involves finitely many tests, coordinates, levels
and primes.

It therefore holds on a tail of the directed
set of triples \((I,E_0,E)\). Taking the single limit
over these triples described in Section \ref{add76} gives
all the local functions on the same tests. A maximizer
for \(h(s)\) works even for all finite \(E'\) at once.

This proves \eqref{sg74} and \eqref{star74} on binary
tests without any compatibility assumption on the choices
of the finite additive functions.

\subsection{From binary digits to arbitrary finite variables}\label{pull173}
We extend the binary construction of Section~\ref{finish172} to arbitrary
finite variables.

We turn to the first change of model.
Use coordinates \(i\in\mathbb N^2\) of sizes
\(d_i=i_1+2\), with independent uniform laws.
Every finite alphabet of size at least two is
available in infinitely many copies. Singletons
require no coordinate. We construct the new flags
in the same rational dimension space as the binary
ones.

\paragraph*{\normalfont\itshape A continuity bound.}
For a finite partition \(Y\) denote by \([Y]\) the
flag with value \(Y\) on \(0<t\le1\) and trivial
above one. Write \(D\) for the quadratic filtration
distance. If \(Z\) refines \(Y\), Section \ref{gauss164}
and \eqref{gram156} give
\[
 D(F[Z],F[Y])^2=H(Z)+H(Y)-2H(Y)=H(Z)-H(Y).
\]
Using the joint partition \((Y,Y')\) as intermediate
point gives the upper bound
\(\sqrt{H(Y\mid Y')}+\sqrt{H(Y'\mid Y)}\) for
\(D(F[Y],F[Y'])\).

\begin{lemma}[Continuity for binary partition flags]\label{res:mod173}
For binary partition flags \(x,x^\prime\) on a common finite block,
\begin{equation}\label{mod173}
 D(F(x),F(x'))\le
 \int_0^\infty\left(\sqrt{H(x(t)\mid x'(t))}
              +\sqrt{H(x'(t)\mid x(t))}\right)\,dt .
\end{equation}
\end{lemma}
\begin{proof}
Subdivide at all the jumps of both flags.
For each flag separately its entropy weight function in
\eqref{gram156} is the sum of the interval lengths
times the weight functions of the corresponding unit flags.
They all lie in the same refinement chain for that
flag.

The sum law of Section \ref{gauss164} in the
Euclidean realization therefore writes \(F(x)\) as
the successive \(\boxplus\)-sum of those scaled flags
in the given order. The identity transfers by
Section \ref{agree160}, using the cut formulas for
the sums. The same holds for \(x'\) with the same
subdivision.

Contraction of addition in each variable
as proved after \eqref{interplip11}, and homogeneity
of the distance, give \eqref{mod173} by induction.
\end{proof}

Suppose \(x\) on a block \(I\) of size
\(d=\prod_{i\in I}d_i\) is trivial above \(T>0\).
For two maps \(A,A'\) from a common binary block to
this alphabet, pull back all positive steps and use
the full discrete partition at nonpositive levels.
If \(\Pr(A\ne A')\le p\le1/2\), then
\begin{equation}\label{err173}
 D(F(A^*x),F((A')^*x))
 \le 2T\sqrt{h(p)+p\log d},\quad
 h(p)=-p\log p-(1-p)\log(1-p).
\end{equation}
Apply Lemma~\ref{res:mod173}. In either conditional entropy reveal first the error
indicator, contributing at most \(h(p)\) by monotonicity
on this interval. Off the error event the class is
known, and on it there are at most \(d\) possibilities.
We use \(0\log0=0\).

\paragraph*{\normalfont\itshape The coupled approximations.}
We approximate two variables on the same probability space before applying
Section~\ref{finish172}.

Assign disjoint infinite sequences of binary digits to all
coordinates by an injection \(\mathbb N^2\times
\mathbb N\to\mathbb N\). With \(B_{ir}\) the assigned
binary digits put
\[
 U_{ik}=\sum_{r=1}^k 2^{-r} B_{ir},\qquad
 A_k(i)=\lfloor d_i U_{ik}\rfloor .
\]
For \(k'\ge k\) the two approximations lie in the
same half-open dyadic interval of length \(2^{-k}\)
before multiplying by \(d_i\). Their rounded values
can disagree only in intervals containing an internal
boundary \(a/d_i\), \(1\le a<d_i\). Consequently
\[
 \Pr(A_k|_I\ne A_{k'}|_I)\le 2^{-k}\sum_{i\in I}d_i .
\]
By \eqref{err173} the flags \(F(A_k^*x)\) are Cauchy.
Write \(F_\infty(x)\) for their limit. To see directly
that the limit is a filtration, the integral of
step distances is at most \(D\) by Cauchy--Schwarz
in the joint law. Choose a subsequence with summable
successive distances.

Its steps converge in the
complete dimension interval for almost every level.
They decrease on that full-measure set since inclusion
is closed. Extend by left limits, taking the meet
over lower levels. This changes the steps on that
set only at jumps of their dimensions, a countable
set by monotonicity and strictness.

The marginal laws
are centered normal with uniformly bounded variances
by \(T^2\log d\), hence the extreme steps have limits
of dimensions zero and one, and the limit has finite
second moment. For a fixed original flag in the sequence,
the joint laws with the subsequence converge weakly to
the joint law with the limit, by convergence of the
intersection dimensions at a dense set of continuity
levels. Indeed, inclusion--exclusion gives convergence of the
masses of rectangles cut out by these levels. The common
second moment bound makes the mass outside a sufficiently
large such rectangle uniformly small. On that rectangle,
approximate any bounded continuous test function uniformly
by a step function on a sufficiently fine grid of these levels.

The squared difference is uniformly integrable
by the bounded fourth moments. Thus the distances to
the limit are limits of the corresponding distances
to the subsequence, proving convergence of the full
sequence by the Cauchy bound.

\paragraph*{\normalfont\itshape Lifting a permutation.}
We transport permutations of the approximating sets through the
construction of Section~\ref{finish172}.

Let \(g\) permute the configurations on \(I\). The
distribution \(p_k\) of \(A_k|_I\) tends to uniform,
since each one-coordinate fiber has size either
\(\lfloor2^k/d_i\rfloor\) or \(\lceil2^k/d_i\rceil\)
and the blocks are independent. For each configuration
\(a\) match as many binary strings above \(a\) as
possible bijectively to strings above \(g^{-1}a\).
Complete the partial matching arbitrarily to a
permutation \(h_k^{-1}\) of the binary block, acting
trivially elsewhere. Then
\[
 \Pr(A_k h_k^{-1}\ne g^{-1} A_k\text{ on }I)
 =1-\sum_a\min(p_k(a),p_k(g^{-1}a))
 =\tfrac12\sum_a|p_k(a)-p_k(g^{-1}a)|\to0 .
\]
Thus a single binary permutation works simultaneously
for any finite number of flags supported there, by
\eqref{err173}. For flags using additional coordinates
first enlarge \(I\), extending \(g\) by the identity.

\subsection{Passing the tests to finite alphabets}\label{finite174}
We pass to finite alphabets while preserving the inequalities needed in
Section~\ref{add76}.

We prove the assertions.
Use \(F_k(x)=F(A_k^*x)\) and \(F_\infty(x)\) of
Section \ref{pull173}. The joint metric of subspaces
will be written
\[
 d_\triangle(S,T)=dS+dT-2d(S\cap T).
\]

\paragraph*{\normalfont\itshape Steps at fixed thresholds.}
For a fixed finite chain of partitions, the probabilities
of all the pulled-back classes converge to their original
probabilities by the fiber count in Section \ref{pull173}.

Thus the entropies converge by continuity of \(-u\log u\)
at zero as well. The Gram formula \eqref{gram156} is
a finite sum of entropy increments times fixed products
of levels. Pullback preserves the refinement order,
and collapsed stages contribute zero. Hence the covariance
matrices for any comparable pair converge. Their centered
Gaussian laws converge weakly by L\'evy's continuity
theorem~\cite[Theorem~3.5.9]{Dembo}, since
\(\exp(-z^\top\Sigma_k z/2)\to\exp(-z^\top\Sigma z/2)\)
for every \(z\in\mathbb R^2\) when the covariance matrices
\(\Sigma_k\) tend to \(\Sigma\). This includes singular limits.

For any flag with positive limiting variance its limiting
marginal is therefore continuous. For clarity, convergence
in \(D\) implies convergence of the marginal laws by the
coupling given by the joint dimensions. It also implies
\[
 \int d_\triangle(F_k(x)(t),F_\infty(x)(t))\,dt
 \le D(F_k(x),F_\infty(x))\to0.
\]
For any \(b\) and \(h>0\), average the triangle inequality
through the steps at \(t\in[b-h,b+h]\). The two errors
from changing \(b\) to \(t\) are bounded by the drops
of the respective dimension functions across the whole
interval, by nesting. The middle error tends to zero
for fixed \(h\), and the two drops tend to zero as
\(h\downarrow0\) after \(k\to\infty\).

If the limiting
variance vanishes, every positive interval of constancy
has trivial partition, since any nontrivial partition
on the finite uniform block has positive entropy.
All pullbacks are then trivial and their flags are
the weight-zero flag, including the full step at zero.

This proves step convergence at every \(b\). Intersection
dimensions now identify the limiting joint law with
the Gaussian law computed above, first on rectangles with
boundary of limiting measure zero~\cite[Theorem~29.1(iv)]{Billingsley}
and then on all upper rectangles by left continuity.

\paragraph*{\normalfont\itshape Expressions and products.}
We verify that the finite approximations of Section~\ref{pull173} respect
both lattice operations and products.

Joining or intersecting with a fixed subspace contracts
\(d_\triangle\), by modularity applied first to nested
arguments and then through the intersection. Images
and inverse images under a fixed matrix contract the
same distance, by quotienting by its kernel or first
intersecting with its range.

Products on separate
coordinates add the distances. Hence every fixed finite
expression in the steps converges, with error at most
the sum of the errors of its atoms counted with
multiplicity. In particular the permutation comparison
of Section \ref{pull173} gives exact equality of the
limiting image dimensions, since the approximating
binary permutations preserve them and the same
step argument applies to the permuted approximants.

Disjoint blocks use disjoint binary digits. Pullback of the
independent sum is the independent sum of the pullbacks,
so contraction of \(\boxplus\) passes the addition law
to the limit. Apply \eqref{ind166eq} of Proposition~\ref{res:ind166eq} at each \(k\)
and pass to the limit, expressing the covector and column
conditions defining \(\boxtimes\) by inverse images
and intersections. The same equality holds on the
closures of the generated families by continuity.

\paragraph*{\normalfont\itshape The local numbers.}
For a test \(s=(M,x,\beta)\) of Section \ref{add76}
write \(s_k=(M,A_k^*x,\beta)\), with componentwise
pullback.

The rational value of \(s_k\) converges to
\eqref{J74} for the limiting flags. Indeed changing
the flags in that integral contributes at most the sum of
the integrated step distances, independently of
the shifts.

Here is the corresponding bound for \(f=\Delta_l\)
on binary tests. For a column
\(v=M_i\) with parameter \(x_i\) and shift \(\beta_i\),
adjoin a second copy with parameter \(y\) at the same
shift, obtaining \(a\). Denote by \(u\) the one-covector
test \((1,1)\) with parameters \(x_i,y\) at this shift.
Then
\[
 f(s\text{ with }x_i\text{ replaced by }y)
 \le f(a)\le f(s)+f(u)-\beta_i .
\]
The first inequality deletes a column. We prove the
second also when the new copy in \(a\) and the second
column of \(u\) have an arbitrary common shift \(\gamma\).
Let \(r\) be the number of covectors of \(M\), \(e_i\)
the \(i\)-th coordinate column in the column index space,
and \(k\) the number of columns. Use the single comparison
\[
 \begin{pmatrix}1&0\\v&I_r\end{pmatrix}
 \begin{pmatrix}1&1&0\\0&0&M\end{pmatrix}
 \begin{pmatrix}1&0&0\\0&1&0\\-e_i&0&I_k\end{pmatrix}
 =\begin{pmatrix}1&1&0\\0&v&M\end{pmatrix}.
\]
The covector matrix is unimodular. The only off-diagonal
column combination uses the old column \(i\) of \(s\)
in the first column of \(u\), both indexed by \(x_i\) at
shift \(\beta_i\). The second column keeps parameter \(y\)
at shift \(\gamma\). The input and output contain all
coordinate columns.

We need no test value for the product
of the first two matrices alone. By the triangular lower
bound and the matrix upper bound the value of the output
is between \(\beta_i+f(a)\) and \(f(u)+f(s)\).
Thus
\[
 0\le f(a)-f(s)\le f(u)-\beta_i
 \le {\mathbb E}(V-U+\gamma-\beta_i)_+ ,
\]
where \((U,V)\) has the joint law of \(F(x_i),F(y)\).
Indeed \(f(u)\le J(u)={\mathbb E}\max(U+\beta_i,V+\gamma)\)
by modularity of the two steps and the tail integral,
and \({\mathbb E}U=0\). In the case \(y=0\) the last
bound is \({\mathbb E}(\sigma_{x_i} Z+\gamma-\beta_i)_+\)
by symmetry, for \(Z\) standard normal. This is the
unequal-shift estimate used in Section \ref{int176}.

\begin{lemma}[Continuity in the column flags]\label{res:lip174}
Fix \(M\) and the shifts \(\beta\). For any two lists \(x,y\) of column parameters,
\begin{equation}\label{lip174}
 |f(M,x,\beta)-f(M,y,\beta)|
       \le\sum_i D(F(x_i),F(y_i)).
\end{equation}
\end{lemma}
\begin{proof}
First change one column, writing \(y\) temporarily for its new
parameter \(y_i\). For the test \(u=(1,1)\) above with both shifts
equal to \(\beta_i\), common translation and \(f\le J\) give
\[
 f(u)-\beta_i
 \le\int_{\mathbb R}
  \big(d(F(x_i)(t)+F(y)(t))-dF(x_i)(t)\big)\,dt
 \le D(F(x_i),F(y)).
\]
For the joint weights \(U,V\) of \(F(x_i),F(y)\), the integral is \(\mathbb E(V-U)_+\le(\mathbb E(V-U)^2)^{1/2}\).
For \(x^{(i)}=(y_1,\ldots,y_i,x_{i+1},\ldots,x_m)\), with \(m\)
the number of columns, append a duplicate of column \(i\)
with parameter \(y_i\) and shift \(\beta_i\). Deleting either copy
leaves all required coordinate columns. Thus the enlarged value
exceeds each of the two values by a number in
\([0,f(u)-\beta_i]\), whence
\[
 |f(M,x^{(i)},\beta)-f(M,x^{(i-1)},\beta)|\le D(F(x_i),F(y_i)).
\]
Sum over \(1\le i\le m\) to obtain \eqref{lip174}.
\end{proof}

Define \(\Delta_l^\infty(s)=\lim_k\Delta_l(s_k)\),
which exists by \eqref{lip174} of Lemma~\ref{res:lip174}. All finite comparisons
of Section \ref{add76} used for the binary functions
pass to these limits. Indeed pullback preserves parameter
equality, diagonal and triangular tests, direct sums,
and the prime column operation. Independent contexts
remain independent. For renaming use \eqref{lip174}
with the permutations of Section \ref{pull173}.
The rational upper bound passes by convergence of
the integral.

Finally fix the test, its shifts and the finite prime
set in \eqref{star74}. Use errors \(1/k\) for \(k\ge1\).
The weights lie in a fixed product of closed simplices of probability vectors, one per first index, with prescribed zeros. Pass to a convergent
subsequence. Its column sums converge, and the same
subsequence works in \eqref{sg74} for every other
shift vector because the rational convergence holds
for every vector.

The entropy term is continuous on
the allowed simplices. Passing to the limit proves
\eqref{star74} even with zero error for this finite
set. The functions themselves were defined before
choosing that set. We henceforth suppress \(\infty\).

In particular the estimate for one prime is uniform in the shifts.
For each first index \(j\), concavity of the logarithm gives
\[
 \sum_{k:w_{jk}>0}w_{jk}\log\frac{|M_{jk}|}{w_{jk}}
 \le \log\sum_{k:w_{jk}>0}|M_{jk}|
 \le \log\sum_k|M_{jk}|.
\]
Thus the upper bound for \((\log l)(J-\Delta_l)\) may be taken
to be \(\sum_j\log\sum_k|M_{jk}|\) for every admissible shift.
For the two columns of ones this gives \(\log2\).

\part{Signed filtrations and integral realizations}\label{partintegral}

\section{Signed levels and rational realization}\label{topic49}
A common translation extends the tests of Section~\ref{finite174} to signed
levels. We form their lattice, separate its elements by finite truncations
and construct a rational realization.

\subsection{Signed levels by a common translation}\label{signed175}
In this subsection we translate the levels in Section~\ref{finite174} by a
common constant to allow signed parameters.

This is the passage. On a finite block \(I\) allow a nested family
\(Y(t)\) of partitions, discrete sufficiently far to
the left and trivial sufficiently far to the right,
with finitely many values and left-continuous steps.

As \(t\) increases the partition coarsens. On an
enlarged block \(I\amalg B\) use \(Y(t)\) together
with the discrete partition on \(B\) for \(t\le0\)
and with the trivial partition on \(B\) for \(t>0\).
This is the convention for a signed flag \(x\)
supported on \(I\).

On disjoint blocks the sum uses
the pair of partitions at every level. Write
\(x^{[u,I]}\) for the flag on \(I\) given by \(Y(t-u)\),
extending outside \(I\) by the same convention.
It is an ordinary flag for all sufficiently large
\(u\). If \(D_I\) is the discrete partition put
\(Z_I=F([D_I])\).

\begin{lemma}[Translation by the discrete partition]\label{res:translate175}
For ordinary \(x\) on \(I\),
\begin{equation}\label{translate175}
 F(x^{[u,I]})=uZ_I\boxplus F(x)\qquad(u\ge0).
\end{equation}
\end{lemma}
\begin{proof}
The weight function in \eqref{gram156} increases by
\(u\) throughout \(0<h\le\log|A_I|\), where \(A_I\)
is the alphabet on \(I\). The discrete partition
refines every stage. More explicitly, on the binary
approximants the joint chain consists of the pullbacks
of the stages, including the pullback of \(D_I\).
This last partition distinguishes the values of
\(A_k|_I\), and can be coarser than the discrete
partition of the binary strings. The additional band
of width \(u\) in the translated flag has precisely
this pulled-back partition. On the entropy interval
of the binary block the change of weight function is therefore
\(u{\bf1}_{(0,H(A_k|_I)]}\).

The chain sum law of
Section \ref{gauss164} identifies the translated
binary flag with the sum using \(uF(A_k^*[D_I])\).
Pass to the limit by Section \ref{finite174} and
contraction of addition.
\end{proof}

\paragraph*{\normalfont\itshape Rational test laws.}
We record the rational laws needed in this passage. For \(s=(M,x,\beta)\)
write \(J_0(s)\) for \eqref{J74} (Section~\ref{sub74part1}) on ordinary
flags.

A common increase \(c\) of the
shifts adds \(rc\) by change of variable. Dilation
of flags and shifts by \(\xi>0\) multiplies the value
by \(\xi\), by the Gaussian ray law and the same
change of variable. Nonzero rational column multiples
preserve each image.

Unimodular covector changes preserve
dimension, and forming columns by linear combinations
of columns of the same parameter and at least the required
shift gives inclusion of images. A triangular block
test dominates the direct sum of its diagonal blocks
by projecting to the lower covectors and retaining the
first block in the kernel.

Block sums add, and the
identity matrix gives the sum of the shifts by
centering. These statements apply whenever the
tests in question contain the required coordinate
columns. Convexity in the shifts follows already
from \eqref{sg74}, since at each point there is a
supporting affine function with equality there.

For two flags \(X,Y\) the law of their weights
\((U,V)\) is defined by the intersection dimensions.
Thus the one-covector test with shifts \(\theta,0\)
has value
\[
 \mathbb E\max(U+\theta,V)
   =\theta+\mathbb E(V-U-\theta)_+
\]
for centered flags, by modularity of the two steps.
For comparable partition flags the difference is
normal with standard deviation
\(\|x^*-y^*\|_2\) by Section \ref{finite174}.
For signed flags use \(x^*(h)=\sup\{t:H(Y(t))\ge h\}\)
on the indicated entropy interval. Translating on
the same block preserves the difference of weight functions,
so this two-column formula is constant for all
sufficiently large common translations of a comparable
pair.

\paragraph*{\normalfont\itshape Adding a common filtration.}
Let \(Z\) be centered, and \(Z^r\) its coordinate product. Replacing every
column flag \(X_i\) by \(Z\boxplus X_i\) gives an output filtration bounded
above by \(Z^r\boxplus H_\beta\) in \eqref{J74} (Section~\ref{sub74part1}).

Indeed a column image of
\(Z(a)\cap X_i(b-\beta_i)\) lies in
\(Z(a)^r\cap H_\beta(b)\). Sum over \(i,a+b=t\)
and take left limits. The mean on the right is
unchanged by mean additivity. This proves
\begin{equation}\label{dec175}
 J_0(M,(Z\boxplus X_i)_i,\beta)\le J_0(M,(X_i)_i,\beta)
\end{equation}
where the arguments here denote the actual filtrations.
If \(Z\) is generated on a disjoint support, equality
holds. To check this first use finite steps. For
\(S_i=M_iX_i(b-\beta_i)\) put \(S=\sum_i S_i\) and
\(T=Z(a)\). We have
\[
 \sum_i(S_i\cap T^r)=S\cap T^r .
\]
Indeed for any intermediate sum \(B\) and next
summand \(C\), the dimensions of \(B\cap T^r\),
\(C\cap T^r\) and \((B\cap C)\cap T^r\) are
\(dT\) times the respective dimensions by
\eqref{ind166eq}. Modularity gives equality with
\((B+C)\cap T^r\) by strictness. Each nonzero column
has a rational left inverse on its image, so
\(S_i\cap T^r=M_i(X_i(b-\beta_i)\cap T)\).

This proves equality of the output filtrations.
Truncation and rounding of weights converge in
quadratic distance by the second moment bound.
Contraction of addition and the integrated step
estimate of Section \ref{finite174} pass equality
of means to the original flags.

\paragraph*{\normalfont\itshape One limit for all signed tests.}
For signed \(s\) let \(s_u\) translate all its flags by \(u\) on the same
supporting block \(I\), keeping the shifts fixed. For \(v\ge u\)
sufficiently large, \eqref{translate175} of Lemma~\ref{res:translate175} (Section~\ref{signed175}) and
\eqref{dec175} give \(J_0(s_v)\le J_0(s_u)\). Selecting one coordinate
column \(i(j)\) for each covector gives
\[
 \sum_j\beta_{i(j)}\le\Delta_l(s_u)\le J_0(s_u).
\]
Consequently we may put
\[
 J(s)=\lim_{u\to\infty}J_0(s_u),\qquad
 \Delta_l^{\rm s}(s)=\lim_{u\to\mathcal U}\Delta_l(s_u)
\]
with one free ultrafilter on the positive integers.
Enlarging \(I\) by \(B\) adds the same independent
flag \(u[D_B]\) to every translated parameter, which
preserves both values by the context laws. Taking
a union proves independence of the support.

The direct sum, triangular, diagonal, column,
translation of shifts and prime comparisons pass
to the limit on a common block. For renaming enlarge
to include the permutation support. For an independent
context translate on the union, since the translated
pair on disjoint blocks is the pair of the translated
partitions.

The subgradient and entropy inequalities
pass by the compactness argument of Section
\ref{finite174}, using the same ultrafilter for the
weights. Convexity, rational column invariance and
the comparable two-column formula follow as above.
Positive homogeneity of \(J\) uses the ordinary
limit, since translating the dilated flag by
\(\xi u\) gives the dilation of the flag translated
by \(u\).

No dilation invariance of the local
ultrafilter is needed. We drop the superscript
on the signed local values.

\subsection{Integral presentations for a test function}\label{int176}
We present the signed functions of Section~\ref{signed175} by integral
matrices and identify the subgroups associated with linear forms.

We now treat the realization. We use the presentation proof of
Sections \ref{real158}--\ref{strict159} with separate
cutoffs for the covectors. This permits all finite cutoffs
to be compared in a single modular lattice. Take
\(f=J\) or \(f=\Delta_l\) with the laws of Section
\ref{signed175}.

The same argument applies to any
such family with the stated test laws and two-column
formula for \(J\). Until the rational case is specified
all matrices are integral.

\paragraph*{\normalfont\itshape Ranks with cutoffs.}
We begin by bounding the signed parameters of Section~\ref{signed175} by
fixed cutoffs.

Use column parameters \(c=(x,\beta)\) ordered by increasing
\(\beta\) at fixed \(x\), and covector parameters \(b\in\mathbb R\)
with the usual order. For an arbitrary matrix \(P\)
with \(r\) covectors put
\begin{equation}\label{rk176}
 \rho_b^c(P)=f([P\ I_r],(c,(0,b)))-\sum_j b_j .
\end{equation}
Here \(0\) denotes the trivial flag, and the arguments
after the matrix specify all column parameters. Deleting
\(P\) gives nonnegativity. For \(P=0\) the zero columns
can be supplied by zero combinations, giving equality.
Block sums add and column comparisons follow by extending
the comparison matrix by the identity.

For a triangular
block matrix adjoin the coordinate columns in their own
blocks, then use the triangular inequality for \(f\).
It gives the lower bound by the sum of the diagonal
ranks, since the subtracted shifts add.

For an operation on the left \(D\) with
\(D_{ij}\ne0\Rightarrow b_j\le b'_i\), start with
the direct sum of \([P\ I_r]\) and \(I_{r'}\)
at shifts \(b'\). Apply the unimodular operation on the left
which adds \(D\) times the first group to the second.
The resulting array and the array obtained by clearing
the middle lower block are
\[
 \begin{pmatrix}P&I_r&0\\ DP&D&I_{r'}\end{pmatrix},
 \qquad
 \begin{pmatrix}P&I_r&0\\ DP&0&I_{r'}\end{pmatrix}.
\]
The latter is obtained directly from the original
test by the operation on the left and allowed column
combinations, since the last group can supply the
corrections at shifts \(b_j\). It contains the coordinate
columns even if the intermediate array does not.
After placing the middle group first, its value is
at least \(\sum_j b_j+f([DP\ I_{r'}],(c,(0,b')))\)
by triangular comparison. Subtracting the shifts
proves \(\rho_{b'}^c(DP)\le\rho_b^c(P)\).

\paragraph*{\normalfont\itshape Identification of the covector subgroups.}
Use Sections \ref{real158}--\ref{strict159} with
abelian groups and integer matrices.

In the universal
test take the free abelian group on the variables and
the subgroups generated by the indicated covectors. A
solution in the quotient lifts to an integral combination
of the indicated generators, and membership of an
error in their subgroup gives integral coefficients
in \eqref{wit158}.

All subsequent eliminations in
\eqref{dim158} use only additions and subtractions.
The dimension proof, the quotient by distance zero
and the completion therefore apply unchanged. We use
the modular calculus in that quotient, where
\(\partial(A,B)\) measures the increment of \(A+B\)
over \(B\). Formal vector solutions, when needed,
use integer linear combinations.

At each finite stage take a nonempty set of covector
parameters and include \((0,b)\) for every covector parameter
\(b\) among the columns. Let \(a\) be the least
covector parameter and \(C\) the list of all column parameters.
The ambient group \(W\) is the sum of their subgroups.
Since the constraint at \(a\) implies all the others,
the formula for its dimension and the rank with
one covector of ones give
\[
 dW=\rho_a^C({\bf1}),\qquad
 dW-dK_b=\rho_b^C({\bf1}).
\]
The extra column \((0,b)\) in \eqref{rk176} duplicates
a column already in \(C\), and likewise at \(a\).
Thus \(dK_b=b-a\). The column \(U_{(0,b)}\) has
dimension \(b-a\) by the one-column calculation at
\(a\), and its rank modulo \(K_b\) vanishes. Hence
these subgroups agree at distance zero. In the
completed system write
\[
 O(b)=K_b=U_{(0,b)},\qquad O=O(0),\qquad
 O_r(b)=O(b)^r .
\]
For \(a\le b\) the length over \(O_r(a)\) of
\(O_r(b)\) is \(r(b-a)\) by \eqref{rk176}.

\paragraph*{\normalfont\itshape Recovering untruncated values.}
We enlarge the cutoffs until the original ranks of Section~\ref{signed175}
are recovered.

Write \(U_c=U_{(x,\beta)}\) for one parameter.
On a common block the translated zero flag has only the
discrete and trivial partitions. Every stage of the translated
\(x\) lies between them in the refinement order. Thus the
two flags lie on one chain, and their weight functions differ
by \(x^*\) almost everywhere. Put \(\sigma_x=\|x^*\|_2\)
and let \(Z\) be standard normal.

For \(b\ge\beta\), the directed length
\(\partial(U_c,O(b))\) is bounded by
\(\mathbb E(\sigma_x Z-(b-\beta))_+\), using \(f\le J\)
and the comparable pair \(x,0\). For \(a\le\beta\)
the reverse length \(\partial(O(a),U_c)\) is bounded
by \(\mathbb E(\sigma_x Z-(\beta-a))_+\).
Indeed, at finite stage with least covector \(q\le a,\beta\),
the dimension of \(U_c+O(a)\) is the value of
\((1,1)\) on the two parameters minus \(q\), since
the cutoff column is redundant.

That of \(U_c\)
alone is the value on \(c,(0,q)\) minus \(q\),
at least \(\beta-q\). Subtract and use the rational
upper bound. Both tails vanish in their respective
directions. The same calculation as \(q\to-\infty\)
gives
\[
 v(U_c)=\partial(U_c,O)-\partial(O,U_c)=\beta ,
\]
since the excess above \(\beta-q\) is at most
\(\mathbb E(\sigma_x Z-(\beta-q))_+\).
Here and below take finite systems with least covector
tending to \(-\infty\).

For a valid test let \(A=M\prod_i U_{c_i}\).
Its upper tail against \(O_r(b)\) is bounded by
the sum of the upper tails of its parameters, by the
matrix comparison and integrality. Its lower tail
is bounded by the sum for a choice of coordinate
columns. In particular \(A\) has finite distance to
\(O_r(0)\). For \(a\le0\), \eqref{rk176} gives
\[
 v(A+O_r(a))=f([M\ I_r],(c,(0,a{\bf1}))).
\]
This tends to \(f(M,c)\). In fact deleting the added
columns gives the lower bound, and the adjoining
argument of Section \ref{finite174} at each selected
coordinate column gives the upper error
\(\sum_j\mathbb E(\sigma_{x_{i(j)}}Z-
(\beta_{i(j)}-a))_+\) for sufficiently negative \(a\).
The proof there before deletion allows unequal shifts,
using the singleton at the old shift. The lower
tail proves \(v(A)=f(M,c)\).

\subsection{The lattice generated by translated parameters}\label{terms177}
We describe the lattice generated by the translates of the parameters in
Section~\ref{int176}.

We continue the construction of Section \ref{int176}.
In arity \(r\) call a subgroup a lattice here if it
belongs to the metric closure specified below. Use
the notation \(O_r(a)\) of that section. In formulas
with unequal coordinate cutoffs, \(O(b)\) denotes
\(\prod_j O(b_j)\).

\subsubsection{Finite expressions}\label{sub177part1}
We present a finite lattice expression by the integral systems of
Section~\ref{int176}.

First use expressions of the form
\begin{equation}\label{term177}
 A=\{Xv:v\in U_c,\ Pv\in O(b)\}+O_r(a),
 \qquad U_c=\prod_i U_{c_i}.
\end{equation}
The upper tail against \(O_r(h)\) vanishes as
\(h\to\infty\), by integrality and the scalar tails
of Section \ref{int176}. The lower tail against
\(O_r(-h)\) is eventually zero. Thus all such
expressions have finite mutual distance. Define
\(\mathcal L_r\) to be their metric closure, using
\(d_*=\partial+\partial^{\rm op}\). Both tail
assertions, now with limits zero, persist by the
triangle inequality. In particular \(U_{(x,\beta)}\in \mathcal L_1\) by adjoining \(O(-n)\)
and letting \(n\to\infty\).

For two expressions \(A,B\) use the data in
\eqref{term177} and respectively \(Y,w,d,Q,e,h\)
in place of \(X,v,c,P,b,a\). Absorb the final
summand of \(A\) into its variables as \(r\)
additional parameters \((0,a)\) with identity output,
writing the enlarged arrays again as \(X,P,c\).
Then
\begin{align}
 \partial(A,B)
 &=\rho_{b,e,h{\bf1}}^{c,d}
     \begin{pmatrix}P&0\\0&Q\\X&-Y\end{pmatrix}
  -\rho_{e,h{\bf1}}^d\binom Q{-Y}-\rho_b^c(P).
 \label{distance177}
\end{align}
Indeed first project the combined image modulo the
three cutoff groups to the first two covectors of blocks.
Their rank is \(\rho_b^c(P)+\rho_e^d(Q)\), and the
kernel is the sum of the two constrained outputs
modulo \(O_r(h)\). With \(v\) omitted the kernel is
the constrained output for \(B\) alone modulo
\(O_r(h)\). Subtract and use rank-nullity, or perform
the calculation at each finite stage of Section
\ref{int176}. All ranks in the subtraction are finite.

The expressions are closed under products and sums
by concatenating variables. For unequal final cutoffs
keep both as variables and add the lesser cutoff.
For \(A\cap D^{-1}B\), absorb both final summands
among the variables, and impose
\(DXv-Yw\in O_s(h)\), where \(s\) is the output
arity of \(B\).

Retain \(Xv\) and adjoin a cutoff
at \(\min(a,h)\), already contained in the answer
by integrality. This includes intersections. For
\(DA+B\) retain \(DXv+Yw\) and the final cutoff
of \(B\). If \(D\) has an integral right inverse,
\(DA\) contains the output cutoff at \(a\), so this
image alone is also allowed. For inverse image by
a split injection \(E\) with \(DE=1\), the formula
\[
 E^{-1}A=D\big(A\cap\ker(1-ED)\big)
\]
can be approximated by requiring \((1-ED)v\in O_r(-n)\)
on \(v\in A\). In fact for \(-n\le a\) the correction
\(v\mapsto EDv\) stays in \(A\) and preserves \(Dv\),
so the approximation is exact. All these operations
extend to the closures by the contractions of Section
\ref{strict159}. Conversely \eqref{term177} is built
from the parameters by products, constrained inverse
images and sums with matrix images. Thus the specified
closure is generated by the parameters.

\paragraph*{\normalfont\itshape Translations and comparisons.}
Decrease every shift and cutoff in \eqref{term177}
(Section~\ref{sub177part1}) by \(t\), writing the answer as \(T_t A\).

Every rank in \eqref{distance177} is unchanged
under simultaneous translation of both expressions,
by the common shift rule in \eqref{rk176}. This
proves well-definedness and isometry, also on the
closure. The inverse is \(T_{-t}\), compositions
add parameters, and the formulas just given commute
with \(T_t\). For \(t\ge0\) the allowed variables
and constraint groups shrink, so \(T_t A\le A\).
Since \(T_t O_r(0)=O_r(-t)\), successive additivity
gives
\[
 v(T_t A)=v(A)-rt,\qquad
 d_*(A,T_t A)=r|t|.
\]
For example the volume formula follows by taking
the signed difference with \(T_t O_r(0)\) first.
The same computation \eqref{distance177} shows
that any simultaneous renaming preserving \(f\)
acts by isometries preserving the displayed operations.

We will use also the following scalar calculation.
For \(f=J\) take \(q\ne0\) integral and \(e=0\).
For \(f=\Delta_l\) take \(q=l\) and \(e=1\).
At every cutoff \(a\),
\[
 qU_{(x,\beta)}+O(a)=U_{(x,\beta-e)}+O(a).
\]
Indeed compute the volumes of the two sides and
their sum by \eqref{rk176}. Replacing the column
of coefficient one at \(\beta-e\) by the column
of coefficient \(q\) at \(\beta\) preserves the
value since the cutoff column remains. In the sum
this gives two identical columns, one redundant.

Equality follows by strictness. The same proof
works for the trivial parameter at every cutoff.
The extension of this calculation to constrained
expressions will use the separated subgroups
constructed next.

\subsection{Separation by finite cutoffs}\label{sep178}
Finite cutoffs separate elements of the lattice in
Section~\ref{terms177}.

We give the completion argument. Put \(E_n^r=O_r(-n)\) for \(n\ge0\), usually
omitting \(r\). A subgroup in the new system is
represented by a decreasing sequence \(A_n\in
\mathcal L_r\), \(A_n\ge E_n\). Its directed length
against \(B\) is
\begin{equation}\label{sep178eq}
 \lambda(A,B)=\sup_k\lim_{n\to\infty}\partial(A_n,B_k).
\end{equation}
The inner limit decreases and the outer limit increases.
This is a directed pseudometric. Indeed for fixed \(k,j\)
insert \(B_j\) between \(A_n,C_k\), let \(n\to\infty\),
bound the first term by \(\lambda(A,B)\), and then
let \(j\to\infty\) before taking the supremum over
\(k\). Use zero directed length for inclusion and
identify by mutual inclusion.

\subsubsection{Canonical representatives}\label{sub178part1}
We choose compatible representatives of the expressions in
Section~\ref{terms177} on nested finite intervals.

For each fixed \(k\) put
\[
 A[k]=\lim_{n\to\infty}(A_n+E_k)
\]
in the metric of Section \ref{terms177}. This exists
since the groups decrease between \(E_k\) and
\(A_0+E_k\), at finite distance. Contraction gives
\(A[j]+E_k=A[k]\) for \(j\ge k\). For fixed \(k\),
\(A[k]\le A_k\), and the excess of \(A_n\) over
\(A[k]\) tends to zero. Thus the sequence of these
cutoffs is equivalent to the original.

\begin{lemma}[Comparison by canonical cutoffs]\label{res:same178}
For canonical representatives of \(A,B\),
\begin{equation}\label{same178}
 \lambda(A,B)=\lim_k\partial(A[k],B[k]),
 \qquad A\le B\ \Longleftrightarrow\
 A[k]\le B[k]\quad\text{for all }k.
\end{equation}
\end{lemma}
\begin{proof}
Apply \eqref{sep178eq} to the equivalent sequences of canonical
representatives. Since \(E_k\le B[k]\), for \(n\ge k\)
\[
 \partial(A[n],B[k])=\partial(A[n]+E_k,B[k])
 =\partial(A[k],B[k]).
\]
Thus the inner limit is constant from \(n=k\) on. These values
increase in \(k\), since \(B[k]\) decreases. Their supremum is
zero precisely when every cutoff excess is zero. This proves
\eqref{same178}. Length adds along chains by the finite cutoff
identity and passage to the limit. For a lattice \(D\), the
representatives \(D+E_n\) converge to \(D\) in the original metric
by its lower tail, so the embedding is isometric.
\end{proof}

The zero subgroup is represented by \(E_n\).
Any compatible family of cutoffs represents a group
with precisely those cutoffs. More generally any
decreasing sequence of lattices may be used by
adjoining \(E_n\) to its \(n\)-th term. The added
group disappears at every fixed cutoff.

In particular the directed length itself can be
recovered by truncating only its second argument. Indeed the cutoffs of
\(B[k]\) at indices \(j\ge k\) are \(B[k]\) itself.
For those indices we have
\[
 \partial(A[j],B[k])
 =\partial(A[j]+E_k,B[k])
 =\partial(A[k],B[k]),
\]
since \(E_k\le B[k]\). Thus
\begin{equation}\label{indexlimit178}
 \lambda(A,B[k])=\partial(A[k],B[k])
       \uparrow\lambda(A,B).
\end{equation}
This is an identity in \([0,\infty]\), with no
finite-volume hypothesis on \(A\) or \(B\). For
\(B\le A\), the left side also equals
\([A:A\wedge(B+E_k)]_l\) in the local model, by
the intersection identity below. Taking
\(A=P_i,\ B=P_{i-1}\vee V_i\) and squeezing a real
cutoff between consecutive integer cutoffs justifies
the limit at the end of Section \ref{shift74}.
There are only finitely many columns at that step.

\paragraph*{\normalfont\itshape Operations.}
We check that these representatives respect the lattice operations of
Section~\ref{terms177}.

Use termwise sums, products,
\(DA_n+E_n\) for images and \(A_n\cap D^{-1}B_n\)
for constrained inverse images. Integrality ensures
\(DE_n\le E_n\) in the corresponding arities.
All operations preserve inclusion of the represented
groups. For instance the excess of
\(A_n\cap D^{-1}B_n\) over \(A'_k\cap D^{-1}B'_k\)
is at most
\(\partial(A_n,A'_k)+\partial(B_n,B'_k)\).

This follows by imposing the two constraints successively
and using the image formula of Section \ref{strict159}.
For sums and products use the sum of the two errors,
and for images use contraction for \(n\ge k\).
Taking the limits proves the assertion and independence
of representatives.

The same bounds prove continuity
in the symmetric length distance. Intersections are
obtained with \(D=1\), and termwise comparisons give
the least upper and greatest lower bound properties.
Here \(A+E_k\) as a group is precisely the embedded
lattice \(A[k]\).

\begin{lemma}[Image and inverse image for relative length]\label{res:map178}
For an integral matrix \(D\) and groups \(A,B\) in its source and target,
\begin{equation}\label{map178}
 \lambda(DA,B)=\lambda(A,A\cap D^{-1}B).
\end{equation}
\end{lemma}
\begin{proof}
For \(n\ge k\), \(A_n\le A_k\) and \(E_n\le E_k\le B_k\).
The image formula of Section~\ref{strict159} therefore gives
\[
 \partial(A_n,A_k\cap D^{-1}B_k)
   =\partial(DA_n,B_k)
   =\partial(DA_n+E_n,B_k).
\]
Take the limit first in \(n\), then in \(k\), using the
representatives of \(DA\) and \(A\cap D^{-1}B\) above.
\end{proof}

In particular taking \(D=1\) gives
\(\lambda(A,B)=\lambda(A,A\cap B)\).
Also \(\lambda(A+B,B)=\lambda(A,B)\) by
\eqref{same178} of Lemma~\ref{res:same178}. The modular identity for nested
groups follows by using canonical representatives
for the nested pair, so they are nested at each
index, and applying the ordinary modular identity
there. An image of a product under a coordinate
projection is computed exactly at each index.

For an equation \(Dx=Py\) with \(x\in A,y\in B\)
the representing condition is
\(Dx-Py\in E_n\) on \(A_n\times B_n\).
Its projection to \(x\) is
\(A_n\cap D^{-1}(PB_n+E_n)\). Extra untouched
coordinates may be retained. These are just the
projection rules needed for the formal vector
construction of Section \ref{strict159}.

In the
construction take the group of integer combinations
of the symbols modulo combinations of zero image.
Membership in a specified subgroup is tested by
inclusion of the image of the assigned finite tuple.
The projection rule supplies the solutions for
images, sums and constrained inverse images, and
the initial tuples detect inclusions.

To see explicitly
why this works without a largest lattice, let \(A\)
be the assignment on an old finite tuple, \(D\) a
matrix on this tuple and \(B\) the bound for the
requested new tuple. Suppose \(DA\le PB\). Assign
to the enlarged tuple
\[
 (A\times B)\cap [\,D\ {-P}\,]^{-1}0 .
\]
Its projection onto the old tuple is \(A\cap D^{-1}(PB)=A\)
by the cutoff calculation just given and \eqref{map178}.
If \(A'\) is an assignment on more old symbols with
projection \(A\), the same construction with \(D\)
extended by zero projects to this one. Indeed at each
cutoff one may use the projections of the representatives
of \(A'\) as representatives of \(A\).

The condition
\(Dx-Py\in E_n\) ignores the extra coordinates, so
projection commutes with it at that index. Independence
of representatives gives the assertion in the limit.
Thus all the requests in Section \ref{strict159} can
be filled. For a formal tuple \(z\) on a finite set
of symbols, membership in \(A\cap D^{-1}B\) means
exactly \(z\in A,\ Dz\in B\), by \eqref{map178}
on the assigned image of the symbols. This supplies
the constrained equations in the concrete realization.

In particular a lift of \(Tv_S\in\widetilde{PB}\) satisfies
\(Py=Tv_S\) in the quotient group. The difference has image
in the subgroup represented by \((E_n)_n\), which is zero.
No representative has to solve all the untruncated equations
in the original lattices. For any existing meet the test
\(TA_S\le B_i\) for every \(i\) is equivalent to
\(TA_S\le\bigwedge_i B_i\), so the realized meet is the
intersection.

\paragraph*{\normalfont\itshape Limits and translations.}
For a decreasing sequence \(A^i\) the limits \(\lim_i A^i[k]\) exist between
\(E_k\) and \(A^1[k]\), and are compatible. By \eqref{same178}
(Section~\ref{sub178part1}) they define its meet.

Thus adjoining a fixed cutoff
commutes with decreasing limits. For images, first take
a single group \(A\). For \(n\ge k\),
\[
 (DA[n]+E_n)+E_k=D(A[n]+E_k)+E_k=DA[k]+E_k
\]
since \(DE_k\le E_k\). Thus \((DA)[k]=DA[k]+E_k\).
The map on the right is contractive at a fixed cutoff, so
\[
 \bigl(D(\bigwedge_i A^i)\bigr)[k]
 =\lim_i(DA^i)[k]=\bigl(\bigwedge_i DA^i\bigr)[k].
\]
Now use separation. For an upper bound \(B\), finite joins of
the cutoffs lie in \([E_k,B[k]]\). Approximate their supremal
dimension by an increasing sequence of finite joins as in
Section~\ref{strict159}. The joins at different cutoffs are
compatible since adding \(E_k\) preserves finite sums and is
continuous. They therefore give the least upper bound by
\eqref{same178}. For a monotone sequence of lattices
with bounded change of volume, successive additivity
already gives convergence in \(\mathcal L_r\).

If a subgroup has finite distance from \(O_r(0)\),
its cutoffs decrease with volumes bounded below
by \(-\lambda(O_r(0),A)\), hence converge to a
lattice with the prescribed cutoffs. This identifies
exactly the finite-distance class.

For translation use the decreasing sequence \(T_t A_n\)
with the extra cutoff as above. To compare against
another translated sequence at fixed cutoff \(E_k\),
undo \(T_t\), replacing \(E_k\) by \(O_r(t-k)\).
These cutoffs are cofinal with the original ones.
More explicitly, for any two decreasing sequences
of lattices \(P_n,Q_n\) the directed length after
adjoining \(E_n\) equals
\[
 \sup_{j,k}\lim_n\partial(P_n,Q_j+E_k).
\]
Indeed the diagonal \(j=k\) is cofinal and \(E_n\)
is redundant in the first argument eventually.
This proves invariance of length. The same cofinality
shows that successive translations add and that the
displayed operations commute with translation. For
the latter assertion one can use the unpadded
translated sequences throughout, since at any fixed
target cutoff the extra error group is eventually
contained in that cutoff.

For constrained inverse
images one must also control the cutoff on the
constraint itself. Write \(E_s=O(-s)\) for real \(s\),
with the arity understood. The identity
\[
 T_t A+E_s=T_t(A+E_{s-t})
\]
follows from the termwise sum with a constant
lattice and \(T_t E_{s-t}=E_s\). To compare the two constructions
directly, put
\[
 X_n=T_t A_n,\quad Y_n=T_t B_n,\quad
 H_n=X_n\cap D^{-1}Y_n,\qquad
 H'_n=(X_n+E_n)\cap D^{-1}(Y_n+E_n).
\]
The lattice translation rule of Section \ref{terms177}
identifies \(H_n\) with the translate of the original
constraint. We have \(H_n+E_n\le H'_n\) since
\(DE_n\le E_n\). Conversely, for fixed \(j\) and
\(n\ge j+\lceil |t|\rceil\),
\[
 E_n\le E_{j+t}\le X_j,\qquad
 E_n\le E_{j+t}\le Y_j
\]
in the two arities. Since \(X_n\le X_j,\ Y_n\le Y_j\),
it follows that \(H'_n\le H_j\le H_j+E_j\).
The two directed excesses in \eqref{sep178eq}
therefore vanish. This proves commutation for
constrained inverse images without exchanging an
intersection with an arbitrary decreasing limit.
Thus \(T_t\) is an order automorphism, contracting
each subgroup for \(t\ge0\). This proves the
completion and separation assertions used in
Section \ref{local75}.

\subsection{Scalars, purity and dilation}\label{pure179}
We study scalar changes and dilation for the separated lattice of
Section~\ref{sep178}.

We prove the scalar consequences and the purity assertion.

\paragraph*{\normalfont\itshape Scalars on the separated groups.}
Use \(q,e\) of Section \ref{terms177}.

By separation
the scalar calculation there gives \(qU_c=T_e U_c\)
and in particular \(qO_r(b)=O_r(b-e)\) at every
common shift \(b\). This last equality is for the
image in the separated system. Indeed at each fixed
cutoff its truncation is computed by applying \(q\)
to a sufficiently deep truncation and adjoining the
fixed cutoff.

Multiplication by \(q\) has zero kernel on every
group. First, on \(O_r(b)\), for \(a<b\),
\[
 \lambda(qO_r(b),qO_r(a))=r(b-a)
                       =\lambda(O_r(b),O_r(a)).
\]
By \eqref{map178} of Lemma~\ref{res:map178} and strictness,
\(O_r(b)\cap q^{-1}(qO_r(a))=O_r(a)\).
The kernel is therefore in every \(O_r(a)\) and
vanishes by separation. On arbitrary \(A\) its
kernel has zero intersection with \(O_r(b)\), so
its length above zero is bounded by
\(\lambda(A,O_r(b))\to0\) from the upper tail
of \(A[0]\).

This proves the claim. In the group
on formal symbols every finite tuple belongs to
an assigned group, so multiplication is injective
there too. It is surjective since for a tuple in
\(A\) it suffices to find a preimage in some lattice
containing \(A\). To justify this last point we
first extend the scalar identity.

On the expressions of \eqref{term177} multiplication
commutes with sums, products and images. For a
constrained inverse image it gives exactly
\[
 q(A\cap D^{-1}B)=qA\cap D^{-1}(qB)
\]
by injectivity. Thus \(qA=T_e A\) for all finite
expressions. By continuity it holds on every lattice.
For a general group use \(A=\bigcap_n A[n]\) and
continuity of images for decreasing limits in
Section \ref{sep178}. This proves the identity
everywhere, and \(A\subset A[0]=qT_{-e}A[0]\)
gives the asserted surjectivity.

For \(f=J\) the
ambient group is consequently a rational vector
space, and all specified subgroups are rational
subspaces. For \(f=\Delta_l\), if \(d\) is prime
to \(l\), Bézout gives \(A=dA+l^n A\) for all
\(n\). Since \(l^n A=T_n A\), for fixed \(k\)
\[
 \lambda(A,dA+E_k)\le\lambda(T_n A,E_k)
                    =\lambda(A,O_r(n-k))\to0 .
\]
Thus \(dA=A\). Also \(d\) acts injectively on
\(A/l^n A\) by Bézout, and its kernel on \(A\)
is in every \(T_n A\). The same upper-tail bound
at every cutoff shows that this intersection is zero.

\paragraph*{\normalfont\itshape A length criterion.}
We characterize purity by the lengths of the truncated quotients in
Section~\ref{sep178}.

For \(S\le O_r(0)\) put
\(g_S(h)=\lambda(S,O_r(-h))\) for \(h\ge0\).
Then
\begin{equation}\label{purity179}
 S\cap T_h O_r(0)=T_h S\quad(h\ge0)
 \quad\Longleftrightarrow\quad
 g_S(h)=h g_S(1)\quad(h\ge0).
\end{equation}
In fact the increment \(g_S(h+k)-g_S(h)\) equals
\(\lambda(S\cap T_h O_r(0),T_{h+k} O_r(0))\)
by successive additivity and \eqref{map178}.
Under purity it equals \(g_S(k)\), and monotone
additivity gives linearity. Conversely linearity
makes this length equal to that of \(T_h S\)
against the same cutoff. The latter group is
contained in the former. Equality of their truncations
for every \(k\) proves equality. In particular
\([S:T_hS]=h g_S(1)\) in the pure case.

\paragraph*{\normalfont\itshape Homogeneity of the rational system.}
For \(f=J\), multiply every cutoff and shift in \eqref{term177}
(Section~\ref{sub177part1}) by \(c>0\) and replace each \(x\) by \(cx\).

All ranks in \eqref{distance177} are
multiplied by \(c\) by homogeneity, so this defines
a similarity \(D_c\) on the lattices with inverse
\(D_{1/c}\). On the groups of Section \ref{sep178}
use the transformed decreasing sequences with
cutoffs \(O_r(-cn)\). Cofinality as in that section
gives the same similarity on directed lengths and
preservation of all the indicated operations.
In particular
\[
 D_cT_h=T_{ch}D_c,\qquad D_cO_r(0)=O_r(0).
\]
For any integral subgroup fixed by every \(D_c\)
we obtain \(g_S(c)=c g_S(1)\), hence purity.

For \(L_s=U_{(sx,0)}\) the comparable pair formula
of Section \ref{signed175} gives \eqref{ray75},
since the entropy weight functions of the two dilates
differ by \((s-u)x^*\) almost everywhere. Use
\(\sigma=\|x^*\|_2\). The groups \(P_x(a)\)
of Section \ref{local75} are fixed by every \(D_c\)
by changing \(s\) to \(cs\) in the meet.

Thus
every finite expression in these groups and
\(O_r(0)\) using rational matrices inside the
integral interval is pure. Rational matrices are
allowed by clearing denominators, since nonzero
integers act bijectively on these groups. This
argument uses homogeneity of \(J\) only.

\subsection{A generated rational realization of the signed tests}\label{rat180}
We realize the signed functions of Section~\ref{signed175} in the rational
system generated by the preceding subspaces.

We finish the rational realization. For \(f=J\) use the interval inside
\(O_r=O_r(0)\) fixed by every similarity \(D_c\).
For \(S\) in this interval set
\[
 dS=g_S(1)=[S+T_1O_r:T_1O_r].
\]
The full object has dimension \(r\). The fixed groups
are closed under sums, meets, products, rational
images and inverse images restricted to the interval,
by Section \ref{pure179}. Reduction modulo \(T_1O_r\)
takes sums to sums. We give details that justify
using dimensions after this reduction also for
intersections and equations.

\paragraph*{\normalfont\itshape Exactness inside the fixed interval.}
We begin by comparing the spaces in Section~\ref{pure179} on an interval
containing all prescribed levels.

For fixed \(A,B\le O_r\), the subspace identity
\[
 (A+T_1O_r)\cap(B+T_1O_r)=(A\cap B)+T_1O_r
\]
follows from purity of \(A+B\). Indeed if \(a-b\in T_1O_r\) for \(a\in A,b\in B\), it lies
in \(T_1(A+B)=T_1A+T_1B\). Subtract the two
corresponding corrections to get a common lift.
This notation uses elements only for the subgroup
operations realized in Section \ref{sep178}.

Similarly if \(a\in A\) and \(Ma\in T_1O_s\)
then \(Ma\in T_1(MA)=M(T_1 A)\), so \(a\) can
be corrected within \(T_1A\) to a kernel element.
Applying this to \((a,b)\mapsto Ma-b\) gives the
constrained inverse image assertion. Consequently
length on the reduced groups gives modular dimension,
additivity on products and rank-nullity.

It is strict,
since \(S\le S'\) with \(dS=dS'\) gives equal
truncations at every \(h>0\) by \eqref{purity179}.
The reduction therefore identifies the fixed
interval with a system of actual rational subspaces
of \((O/T_1O)^r\).

The metric \(d_\triangle\) on these intervals is
complete. Indeed at cutoff \(k\) the symmetric
distance of two truncations is \(k d_\triangle\),
by the sum formula and purity. A Cauchy sequence
therefore converges at every integer cutoff, and
the limits are compatible. Its resulting group
is fixed under each \(D_c\), since convergence at
integer cutoffs implies convergence at any fixed
positive cutoff by adjoining the shallower group.

The same calculation at cutoff one gives metric
convergence. Take now the closure of just the
expressions generated by the steps \(P_x(a)\)
and the full objects, allowing the finite operations
above. This is again a complete system in every
arity, since each operation is continuous by the
dimension contractions.

The full and zero steps
are already available from the trivial generator.
Monotone limits exist by bounded dimension and
successive additivity, and arbitrary joins and
meets within this system follow by the finite
subjoin argument of Section \ref{strict159}.

For clarity we can arrange that arbitrary meets in the
generated system are literal intersections. Reduction
has so far been used only for finite operations. Apply
the formal vector construction of Section \ref{strict159}
again, now to the completed generated family. Its
projection rule holds because for a rational matrix
\(T\), a reduced space \(A\) and a reduced relation \(D\),
\[
 \pi_x\{(x,y):x\in A,\ (Tx,y)\in D\}
       =A\cap T^{-1}(\pi_1D).
\]
Both sides use only the finite operations already
verified, so the identity holds within the family.
In the new realization the assigned space \(A_S\)
of each finite tuple of symbols belongs to this family.
For any tuple \(Rv_S\) and any family \((B_i)\),
\[
 Rv_S\in\bigcap_i\widetilde B_i
 \iff (\forall i)\ RA_S\le B_i
 \iff RA_S\le\bigwedge_i B_i .
\]
Transporting \(d\) along the order isomorphism preserves
the metric, its limits and all dimensions of finite
expressions. We use this realization for the rational
filtrations below, retaining the original fixed groups
when translating in the lattice system.

\paragraph*{\normalfont\itshape Evaluation of every test.}
Put \(F(x)(a)=P_x(a)\) in this rational system.
Section \ref{local75} gives
\(dP_x(a)=\Pr(\|x^*\|_2 Z\ge a)\).

Thus the
decreasing family is left continuous in dimension,
since for \(a_n\uparrow a\) the dimension of its
meet equals that of \(P_x(a)\). Its limiting
dimensions are one and zero, and it has mean zero
and finite second moment. In particular \(F(0)\)
is the weight-zero filtration. For a valid test put
\[
 H(a)=\sum_i M_i P_{x_i}(a-\beta_i),\qquad
 W=\sum_i M_iT_{-\beta_i}U_{(x_i,0)} .
\]
The first sum is fixed under \(D_c\) and is pure.
The second is a lattice of volume \(J(s)\) by
Section \ref{int176}.

\begin{lemma}[Reconstruction from the shifted steps]\label{res:join180}
For the lattice \(W\) and the steps \(H(a)\) of a valid test,
\begin{equation}\label{join180}
 W=\bigvee_a T_{-a}H(a).
\end{equation}
\end{lemma}
\begin{proof}
Indeed \(P_{x_i}(a-\beta_i)\le
T_{a-\beta_i}U_{(x_i,0)}\) proves one inclusion.
Conversely if \(B\) bounds all the translated sums,
then \(U_{(x_i,0)}\cap M_i^{-1}(T_{\beta_i}B)\)
contains \(T_{-b}P_{x_i}(b)\) for every \(b\),
using \(a=b+\beta_i\). By \eqref{recover75} it
contains \(U_{(x_i,0)}\). Thus \(W\le B\).
This proves the join identity without an interchange
of infinite meets with column images.
\end{proof}

The positive tail of \(dH\) is bounded by the sum
of the shifted marginal tails, and on the negative
side use the selected coordinate columns as in
Section \ref{shift74}. Applying \eqref{vol75}
to \eqref{join180} of Lemma~\ref{res:join180} gives
\[
 J(s)=\int_{\mathbb R}
       \big(dH(a)-r{\bf1}_{a<0}\big)\,da .
\]
This realizes the entire function on the generated
system, including tests with coincident parameters and
arbitrary shifts. The direct use of the fixed groups
here supplies the purity of every \(H(a)\) needed
for this identity.

\section{Dimensions, distances and independence}\label{topic50}
The integrals of Section~\ref{rat180} determine dimensions of individual
filtration steps. Successive quotients allow the same calculation for
independent families and their translates.

\subsection{Recovering dimensions and distances from integrals}\label{detect181}
We recover dimensions and pairwise distances in Section~\ref{rat180} by
integration.

We record the continuity arguments. Suppose systems of filtrations
\(X_i^{(n)}\) of mass one have a distinguished weight-zero
flag, and their test integrals converge for every
valid matrix and shifts to the corresponding integrals
for \(X_i\). All filtrations here have finite second
moment. Use the ordinary dimension notation in each
system without identifying the ambient spaces.

\paragraph*{\normalfont\itshape Detecting a step.}
We recover a filtration step in Section~\ref{rat180} by varying its
threshold in the integral.

Let \(P\) be any rational matrix with \(r\) covectors.
Clear denominators, and put
\[
 H(t)=\sum_i P_iX_i(t+a_i).
\]
For \(h\in\mathbb R\) append the identity matrix
with weight-zero flags at shift \(h\), and use shifts
\(-a_i\) on the original columns. Denote the resulting
integral by \(B(h)\). Then
\[
 B(h)=rh+\int_h^\infty dH(t)\,dt .
\]
For \(u>0\) this gives
\[
 r-\frac{B(u)-B(0)}u\le dH(0)
        \le r-\frac{B(0)-B(-u)}u .
\]
The same bounds hold before passage to the limit.
At common continuity levels of the marginal tails
the two bounds converge to the same number as
\(u\downarrow0\), since the image change is bounded
by the sum of the marginal drops. This proves
convergence there. The distinguished flag can
also be used at zero by replacing the threshold
by a negative one, which gives the same full step
in every system.

For general thresholds one needs control at atoms.
In the applications here the limiting flags are
Gaussian, and a degenerate parameter is either the
distinguished flag itself or is first replaced by
a full or zero step using an exact identity. Thus
the continuity argument suffices in these applications.

More generally if the marginal dimensions at the
specified thresholds converge, take common continuity
thresholds immediately to their left. The error in
image dimension is bounded by the sum of the
marginal drops to the specified thresholds, which
tends to zero after taking limits by left continuity.

Finite expressions are handled by writing them as
\[
 \{Xv:v_i\in S_i,\ Pv=0\}
\]
with \(S_i\) individual steps or full objects.
Products concatenate variables, sums add outputs,
intersections equate outputs, and inverse images
equate an output to a matrix times a free variable.
The dimension is the dimension of the image of
\(\binom P X\) on \(\prod S_i\) minus the dimension
of the image of \(P\), by projection.

Consequently
the asserted convergence holds for every such
expression. In particular a symmetry preserving
all test values and the distinguished flag preserves
all expression dimensions, by the same computation
using the left derivative alone for exact values.
It acts on the generated closure by an isometry,
since distances are given by expression dimensions.

\paragraph*{\normalfont\itshape The quadratic distance.}
We express the metric of Section~\ref{rat180} by the second moment of the
two weights.

\begin{lemma}[Recovering distance from the two-column integral]\label{res:dist181}
For centered \(X,Y\) put \(B_{X,Y}(t)\) equal to
the integral of the covector of ones with shifts \(0,t\). Then
\begin{equation}\label{dist181}
 D(X,Y)^2=2\int_0^\infty
       (B_{X,Y}(t)+B_{Y,X}(t)-2t)\,dt .
\end{equation}
\end{lemma}
\begin{proof}
For joint weights \(U,V\), modularity gives
\[
 d(X(a)+Y(a-t))=\Pr(U\ge a)+\Pr(V+t\ge a)
 -\Pr(U\ge a,V+t\ge a).
\]
This is the upper tail of \(\max(U,V+t)\).
Integrating with the full step subtracted and using centering gives
\[
 B_{X,Y}(t)=\mathbb E\max(U,V+t)
 =t+\mathbb E(U-V-t)_+ .
\]
By Tonelli's theorem and \(2\int_0^\infty(a-t)_+\,dt=(a_+)^2\),
\[
 2\int_0^\infty\mathbb E\big[(U-V-t)_++(V-U-t)_+\big]\,dt
 =\mathbb E(U-V)^2.
\]
This is \eqref{dist181}.
\end{proof}
Denote the
ordinary finite-alphabet realization by \(F_0\)
and the signed one by \(F\).

\begin{lemma}[Distance as a limit of ordinary distances]\label{res:limit181}
For signed \(x,y\) on \(I\),
\begin{equation}\label{limit181}
 D(F(x),F(y))=\lim_{u\to\infty}
 D(F_0(x^{[u,I]}),F_0(y^{[u,I]})).
\end{equation}
\end{lemma}
\begin{proof}
Each nonnegative summand after subtracting
\(t\) in \eqref{dist181} decreases for large \(u\)
by Section \ref{signed175}. The integrable majorant
is obtained at any fixed sufficiently large initial
translation. Use dominated convergence. Replacing
\(u\) by \(u+v\) shows that simultaneous translation
on \(I\) preserves the signed distance.
\end{proof}

For comparable signed flags \eqref{dist181} gives
\(D(F(x),F(y))=\|x^*-y^*\|_2\). The polarization
identity therefore identifies the pairing with the
weight function inner product. In particular with
\(W=F(x^{[v,I]}),\ X=F(x),\ Y=vF([D_I]),\ v\ge0\), all three partition chains are mutually
comparable and \(W^*=x^*+v\) in the weight function notation
for their parameters. Thus
\[
 \|W\|^2=\langle W,X\rangle+\langle W,Y\rangle
         =\|X\boxplus Y\|^2 .
\]
By \eqref{superflag11}, extended by clipping and
quadratic convergence, \(D(W,X\boxplus Y)^2\le0\).
This proves \eqref{translate175} for signed parameters
in the new realization. Positive dilation of parameters
acts by dilation of the filtrations, also directly
from the definition of \(P_x\).

\subsection{Independent families and successive quotients}\label{layers182}
We compute successive quotients for independent families in the realization
of Section~\ref{rat180}.

Let \(\mathcal A,\mathcal B\) be complete
families of subspaces in all finite arities, closed
under the rational operations of Section \ref{rat180},
in a dimension system of mass one. Suppose
\eqref{ind166eq} holds for \(S\in\mathcal A_m\),
\(T\in\mathcal B_n\).

For a finite increasing chain
\(0=C_0\le\cdots\le C_p=1\) in \(\mathcal A_1\)
take the direct sum of the intervals \(C_i/C_{i-1}\),
with dimensions added. Here a subspace on one interval
in arity \(m\) is an intermediate subspace between
\(C_{i-1}^m\) and \(C_i^m\), read modulo the lower
one. Use componentwise operations in the direct sum.
Write
\[
 G_i S=((S\cap C_i^m)+C_{i-1}^m)/C_{i-1}^m,\qquad
 GS=(G_i S)_i .
\]
Then \(G\) preserves dimensions by telescoping,
preserves inclusions and contracts \(d_\triangle\)
since \(G(S\cap T)\le GS\cap GT\). Applied to
filtration steps it preserves the marginal law.
The step family is left continuous by contraction.

\paragraph*{\normalfont\itshape Independence on the layers.}
We pass the independence identity of Section~\ref{detect181} to successive
quotients.

Use as first family all tuples of intermediate
\(\mathcal A\)-spaces and as second family the
synchronized tuples \(GT\) for \(T\in\mathcal B\).
For \(V=C_{i-1},U=C_i,\ w=dU-dV\),
\[
 dG_iT=d(T\cap U^n)-d(T\cap V^n)=w\,dT .
\]
Moreover for \(V^m\le S\le U^m\) in \(\mathcal A\)
one has
\[
 d((S/V^m)\boxtimes G_iT)=(dS-m\,dV)dT.
\]
Indeed in an array modulo \(V\), lift the covectors
independently to \(T\cap U^n\). The column condition
persists because it contains all corrections from
\(V^m\). The lifting space is \(S\boxtimes T\),
and the kernel is \(V^m\boxtimes T\). Subtraction
gives the formula. Summing proves independence of
the two new families.

The synchronized family is closed under the same
operations. For sums use
\(G_iT+G_iT'\le G_i(T+T')\), and for intersections
the opposite inclusion of the corresponding spaces.
To verify equality directly, intersection with \(U^n\)
distributes over \(T+T'\) by independence and
modularity as in Section \ref{signed175}. This gives
equality for sums. The dimension formula then gives
equality for intersections. For an image under \(M\),
\[
 M(T\cap U^n)=MT\cap U^s
\]
for \(s\) output covectors, by rank-nullity on the left
and independence for \(T,T\cap\ker M,MT\). This gives
the image formula after quotienting. A constrained
inverse image is computed by taking a product,
intersecting with a matrix kernel and projecting.
For the full kernel use rational elimination to
write it as a matrix image of a full space.

Completeness follows because \(G\) is isometric
on this family, by the intersection formula.
For the first family all operations are allowed
independently on the layers, by lifting the constraints
to intermediate spaces. Zero layers may be discarded.

\paragraph*{\normalfont\itshape Mixing filtrations.}
We compare the mixed steps of the filtrations from Section~\ref{detect181}
on a common refinement.

For \(S\in\mathcal A_1,T\in\mathcal B_1\),
\(G(S\cap T)=GS\cap GT\) by inclusion and equality
of dimensions, using independence before and after.

\begin{lemma}[Grading on independent families]\label{res:mix182}
For filtrations \(X,Y\) with steps in \(\mathcal A_1,\mathcal B_1\), respectively,
\begin{equation}\label{mix182}
 G(X\boxplus Y)=GX\boxplus GY .
\end{equation}
\end{lemma}
\begin{proof}
For finite weights the right side is contained
stepwise in the left by the preceding intersection
identity. Both sides have the same marginal law
by independence, namely the convolution of the
two marginal laws. For general weights truncate
and round. The integrated step distance contracts
under \(G\), and rounding and truncating the flags
also rounds and truncates their graded flags.

The
quadratic errors tend to zero by the marginal laws,
so contraction of addition proves the identity.
\end{proof}

We need two further facts. For \(X,X'\) from the
first family and \(Y,Y'\) from the second,
\begin{align}
 (X\boxplus X')\boxplus Y
     &=X\boxplus(X'\boxplus Y),\label{assoc182}\\
 \nu_{X\boxplus Y,X'\boxplus Y'}
     &=\nu_{X,X'}*\nu_{Y,Y'} .\label{joint182}
\end{align}
Here \(\nu\) is the two-variable joint law, and
the convolution is on \(\mathbb R^2\). For finite
weights, two nested chains on one side admit a
simultaneous decomposition for dimension calculations.
We detail how to use it without choosing complements
in the specified family. For each pair of steps
\(A_i,A'_j\), indexed in order of increasing spaces,
take the rectangle \(R_{ij}=A_i\cap A'_j\), with
increment
\[
 p_{ij}=dR_{ij}-dR_{i-1,j}-dR_{i,j-1}+dR_{i-1,j-1}.
\]
Include zero and full endpoints. Use \(R'_{kl},q_{kl}\)
for the two chains on the other side. The intersections
\(R_{ij}\cap R'_{kl}\) have dimensions \(dR_{ij}dR'_{kl}\).
Their sums over downward closed sets of indices
have dimension the sum of \(p_{ij}q_{kl}\) there.
Indeed on adding a cell in an order respecting
predecessors the overlap contains the sum of the
immediate predecessors. Inside that cell this sum is
\[
 (B\cap R'_{kl})+(R_{ij}\cap B'),
\quad B=R_{i-1,j}+R_{i,j-1},\quad
 B'=R'_{k-1,l}+R'_{k,l-1},
\]
Indeed for \(U,V\) in the first family and \(W\) in the second,
\[
 d((U\cap W)+(V\cap W))
 =(dU+dV-d(U\cap V))dW=d((U+V)\cap W).
\]
Inclusion gives equality of the spaces by strictness. Interchange
the families for the other two predecessors.
The codimension of their combined sum in the cell is
\((dR_{ij}-dB)(dR'_{kl}-dB')\)
by modularity. Thus each increment is at most the stated
product. The products sum to one and the final cell
is full, so each bound is attained. Any downward
closed set can be placed first.

Intersections of two
such sums therefore correspond to intersections of
their index sets by modularity, since joins correspond
to unions. The same holds for finite unions and
intersections in any order. Attach the two weights
on each side to the cells. The condition for each
sum step is addition of the corresponding weights
followed by a lower threshold.

These are downward
closed conditions. Associativity of real addition
and the product masses now prove both formulas.
Pass to general weights by approximation in quadratic
distance and weak convergence of joint laws, as
in Section \ref{pull173}. In particular for centered
flags
\[
 D(X\boxplus Y,X'\boxplus Y')^2
       =D(X,X')^2+D(Y,Y')^2
\]
since the two independent differences have mean zero.

\subsection{Test integrals on a finite grading}\label{grade183}
We evaluate the integrals of Section~\ref{detect181} on a finite grading.

We prove the comparison.
In a mass-one system let \(Z\) be a centered
filtration with finite second moment and law \(\mu\).
We allow atoms, using the convention
\(dZ(a)=\mu([a,\infty))\).

Choose a finite chain \(C\) from its
steps together with zero and the full object.
Write \(G\) for the successive quotients as in
Section \ref{layers182}. We use \(B(Y)\) for
the integral of a fixed test on a family of column
filtrations \(Y_i\).

Incorporate all shifts into
\(Y_i\) and assume the matrix has \(r\) covectors and
contains the coordinate columns. We claim
\begin{equation}\label{sand183}
 \limsup_{\tau\to\infty} B((\tau Z\boxplus Y_i)_i)
       \le B((GY_i)_i)\le B((Y_i)_i).
\end{equation}
For the upper bound on the graded integral the
sum of the graded images is contained in the grading
of the sum at each step. Indeed a vector of a
column space in a chain member maps into the same
member in every output coordinate, and the same
holds one layer lower. Grading preserves total
dimension. Integration gives the inequality.

\paragraph*{\normalfont\itshape The effect of a large added flag.}
We separate the graded pieces of Section~\ref{layers182} by translating
them by a large multiple of a fixed flag.

For every \(Y\) we have
\[
 G(\tau Z\boxplus Y)=\tau GZ\boxplus GY .
\]
For a step \(S\) of \(Z\), \(G(S\cap T)=GS\cap GT\)
for any \(T\). On a layer \(U/V\) the cases
\(S\le V\) and \(U\le S\) are immediate. For
\(V\le S\le U\) use
\(S\cap((T\cap U)+V)=(S\cap T)+V\).
Thus the joint law with \(Z\) is unchanged, and
the inclusion and equality-of-dimensions proof
of \eqref{mix182} of Lemma~\ref{res:mix182} applies. One may approximate
\(Z\) using steps in its own chain throughout.
By \eqref{dec175}, applied in the graded system,
\[
 B((G(\tau Z\boxplus Y_i))_i)\le B((GY_i)_i).
\]
It remains to show that the loss in grading the
large-parameter test tends to zero.

First suppose all \(Y_i\) have weights in \([-b,b]\)
with \(b>0\). At level \(t\) all input steps lie
between
\[
 V=Z((t+b)/\tau),\qquad U=Z((t-b)/\tau)
\]
for \(\tau>0\), by monotonicity. The output lies
between \(V^r,U^r\) by the coordinate columns,
and similarly after grading. Let \(a_1,\dots,a_p\)
be the levels defining the proper chain members.
If all inputs lie in one chain interval \([C_{j-1},C_j]\),
the dimension loss is zero. Indeed all column spaces contain
\(C_{j-1}\), so the original output contains \(C_{j-1}^r\).

Its image modulo that subspace is the sum of the images of the
quotient columns. The layers below are full and those above
vanish. Adding the layer dimensions gives the original dimension.

For \(V=1\) the inputs are full. Otherwise let \(S\) be the
smallest chain member strictly above \(V\)
and replace each input \(L_i\) by \(L'_i=L_i\cap S\).
The new inputs lie in one chain interval, since the chain members
are comparable with \(V\), and \(V\le L'_i\le S\). Write \(q\) for the number of columns,
and \(D(L),D_G(L)\) for the original and graded output dimensions.
Monotonicity of the graded output and rank-nullity give
\begin{align*}
 0\le D(L)-D_G(L)
 &\le D(L)-D(L')\le\sum_i(dL_i-dL'_i)\\
 &=\sum_i\big(d(L_i+S)-dS\big)
 \le q\big(d(U+S)-dS\big).
\end{align*}
Indeed the same column matrix acts on the two nested direct sums,
so the decrease of its image dimension is bounded by the decrease
of the source dimension. Explicitly, if \(P=\bigoplus_iL_i,\ P'=\bigoplus_iL'_i\)
and \(A\) is the column map, the two kernels are
\(P\cap A^{-1}(0)\) and \(P'\cap A^{-1}(0)\). Subtraction
of their rank formulas gives
\[
 d(AP)-d(AP')=d(P)-d(P')-
 \bigl(d(P\cap\ker A)-d(P'\cap\ker A)\bigr)\le d(P)-d(P').
\]

The bound vanishes if \(U\le S\). Otherwise \(V<S<U\),
so \(S=Z(a_j)\) for a proper chain member. Monotonicity gives
\[
 (t-b)/\tau<a_j<(t+b)/\tau,\qquad
 dU-dS=\mu([(t-b)/\tau,a_j))
       \le\mu([a_j-2b/\tau,a_j)).
\]
Consequently the integral of the loss is at most
\[
 2bq\sum_{j=1}^p\mu([a_j-2b/\tau,a_j))\longrightarrow0 .
\]
Each half-open interval decreases to the empty set, even at an
atom. The chain is fixed in this limit.
For unbounded \(Y_i\) clip to \([-b,b]\).
The change in the ungraded integral is at most
the sum of the quadratic clipping errors by
contraction of addition and the integrated
step bound.

The change in its graded version
has the same bound by contraction of step distance
under \(G\). These errors tend to zero uniformly
in \(\tau\), proving \eqref{sand183}.

\paragraph*{\normalfont\itshape Recentering the layers.}
We subtract the translation on each quotient of Section~\ref{layers182}
before integrating.

For a prescribed \(u>0\) and \(\eta>0\) choose
the chain and constants \(l_j\) on its layers
so that the step approximation to \(uZ\) has
quadratic error at most \(\eta\). Explicitly clip
the weights so the quadratic tail error is below
\(\eta/2\) and round the remainder with mesh
below \(\eta/2\). The layers are the bands of
\(Z\) between the resulting thresholds. With
\(w_j=dC_j-dC_{j-1}\) we have
\[
 \left|\sum_j w_j l_j\right|\le\eta,\qquad
 \|G_l(uZ)\|\le\eta ,
\]
where \(G_lY\) shifts the \(j\)-th component of
\(GY\) down by \(l_j\). Indeed the marginal on
that layer for \(GZ\) is the restriction of \(\mu\)
to the corresponding band, by nesting. The first
bound follows by centering and Cauchy--Schwarz.
Shifting all the columns in a layer shifts the
output there by the same amount. Thus
\begin{equation}\label{center183}
 B((G_lY_i)_i)=B((GY_i)_i)-r\sum_j w_j l_j .
\end{equation}
In particular both inequalities in \eqref{sand183}
hold for the recentered grading with an error
at most \(r\eta\) on each side.

\subsection{Independence after common translation}\label{signedprod184}
We show that common translation preserves the independence used in
Section~\ref{layers182}.

We complete the passage to the signed system. Let \(I,I'\) be
disjoint nonempty finite blocks. In the ordinary
realization use the two independent families of
Section \ref{finite174} and write
\(Z=F_0([D_I]), Z'=F_0([D_{I'}])\). For a block \(J=I,I'\), the discrete partition
has singleton classes of probability \(1/|A_J|\).
Hence by \eqref{gram156} and Section \ref{pull173},
\[
 \|F_0([D_J])\|^2=H(D_J)=\log |A_J|
   =\sum_{i\in J}\log(i_1+2)\ge |J|\log 2>0.
\]
Thus both Gaussian laws are atomless even for
one-coordinate blocks.
Both flags are centered with finite second moment in
the same mass-one system. Hence \eqref{sand183} applies to
each block with the other translation fixed, using the coordinate
columns of the test. The two independent block gradings commute
by \eqref{joint182}.

\paragraph*{\normalfont\itshape Two translation parameters.}
We vary the two translations in Section~\ref{grade183} separately before
taking their common limit.

For signed \(x_i,y_i\) on the respective blocks put
\[
 X_i(u)=F_0(x_i^{[u,I]}),\qquad
 Y_i(v)=F_0(y_i^{[v,I']}),\qquad
 B(u,v)=B((X_i(u)\boxplus Y_i(v))_i),
\]
where \(B\) now includes the fixed shifts of the
test. Use sufficiently large \(u,v\) that all
translated parameters are ordinary. At equal parameters
\(B(u,u)\to L=J(M,(x_i+y_i)_i,\beta)\), by
the ordinary independent sum and the definition
of translation on a union. Increasing \(u\) by
\(\tau\ge0\) adds \(\tau Z\) to each first flag,
hence to the combined flag by \eqref{assoc182}.

By \eqref{dec175} this decreases the integral
weakly. The second variable works in the same
way. In particular \(B(u,v)\ge L\).

Fix \(u=v=n\) a sufficiently large integer and
\(\eta=(n+1)^{-1}\). Apply Section \ref{grade183}
to \(Z\) for this \(n,\eta\), with grading \(G\)
and correction \(l\). In the resulting system
apply it to \(GZ'\) with grading \(G'\) and
correction \(l'\). This flag retains its original
law. By Section \ref{layers182} the two families
remain independent at both steps, interchanging
their roles at the second step. Put
\[
 A(X)=G'(G_l X),\qquad A'(Y)=G'_{l'}(GY).
\]
The corrected first family can use separate shifts
on the first layers. It belongs to the unrestricted
first family there, hence to the synchronized family
after the second grading. The second family belongs
to the unrestricted family after the second grading.
We have
\[
 \|A(nZ)\|\le\eta,\qquad \|A'(nZ')\|\le\eta .
\]
The combined flags after both corrections are
\(A(X_i(n))\boxplus A'(Y_i(n))\) by \eqref{mix182},
since a layer shift on one summand shifts the sum
on that layer.

Denote the resulting integral by \(B_n^*\). Then
\begin{equation}\label{double184}
 L-2r\eta\le B_n^*\le B(n,n)+2r\eta .
\end{equation}
The upper bound applies \eqref{sand183} and
\eqref{center183} twice. For the lower bound first
fix \(\sigma\ge0\) and apply the first grading to
\(X_i(n)\boxplus Y_i(n+\sigma)\). Adding
\(\tau Z\) gives the integral \(B(n+\tau,n+\sigma)\ge L\),
so the corrected first integral is at least \(L-r\eta\).
By \eqref{mix182} it uses the flags
\[
 G_l X_i(n)\boxplus GY_i(n+\sigma)
 =\sigma GZ'\boxplus(G_l X_i(n)\boxplus GY_i(n)).
\]
Here \(G\) preserves sums within the second family
because on that family it preserves the subspace
operations, and the last regrouping is \eqref{assoc182}.
Use the lower bound for all \(\sigma\) in the
second application of \eqref{sand183} to obtain
\eqref{double184}.

\paragraph*{\normalfont\itshape Tests with parameters on either block.}
We place the varying parameter on each of the independent blocks of
Section~\ref{layers182} in turn.

For a parameter supported on \(I\) use the approximating
flag \(A(X(n))\), and for one on \(I'\) use
\(A'(Y(n))\). Use the exact zero flag for the
trivial parameter. These prescriptions agree on the
overlap since the only parameter supported on both
disjoint blocks is trivial.

Indeed at positive
levels its classes are determined by either of
two independent variables, hence constant. At
nonpositive levels the relation forces equality
off each block, hence everywhere. Fill in the
missing summand by the trivial partition parameter
on the other block.

Its translated ordinary flag
is \(nZ\) or \(nZ'\). Dropping the corresponding
corrected summand contributes at most \(\eta\) in
quadratic distance, and dropping both at a trivial
parameter contributes at most \(2\eta\). Thus the test integral
changes by at most \(2\eta\) times the number of
columns.

By \eqref{double184} it converges to the
signed integral for each fixed test. The choices
of gradings depend only on the blocks and \(n\).
For early \(n\) an undefined translated parameter can
be assigned the zero flag.

A signed parameter with zero weight function norm is trivial.
Indeed the weight function vanishes almost everywhere
only if every positive step has entropy zero
and every negative step has maximal entropy,
by monotonicity and left continuity. Maximal
entropy of a partition of a uniform finite set
requires singleton classes.

Left continuity gives
the discrete step at zero. Thus Section \ref{detect181}
applies, with the only atom handled by the exact
zero flag. Apply \eqref{ind166eq} to the two
families after grading, then pass to the limit
in both factors and the expression defining
\(\boxtimes\).

This proves independence for the
signed generated families, first for finite expressions
and then by closure. Empty blocks can be enlarged
by distinct unused coordinates.

\paragraph*{\normalfont\itshape Addition in the signed realization.}
We pass the addition identity to the signed realization of
Section~\ref{rat180}.

By \eqref{joint182} in the ordinary system and
\eqref{limit181} of Lemma~\ref{res:limit181} on the union,
\[
 D(F(x+y),F(x'+y'))^2
 =D(F(x),F(x'))^2+D(F(y),F(y'))^2
\]
for \(x,x'\) on \(I\), \(y,y'\) on \(I'\).
Take \((x',y')=(2x,0),(0,2y)\) and also compare
\((x,0),(0,y)\). Thus \(F(x+y)\) has distance
\(D(F(x),F(y))\) to both \(2F(x)\) and \(2F(y)\).
By \eqref{convexflag11} at the midpoint its
distance to \(F(x)\boxplus F(y)\) is zero.
This proves the signed addition law.

\section{Weighted copies and the two-column identity}\label{topic51}
We use independent copies from Section~\ref{signedprod184} to obtain the
joint Gaussian law. A local inequality on a cube gives equality for the two
columns needed in Section~\ref{local75}.

\subsection{Weighted copies and the power identity}\label{copies185}
We compare a weighted sum of copies with the power of the corresponding
element in Section~\ref{signedprod184}.

Use the signed
model just constructed. For a finite system of
positive numbers \(w_c\) with \(\sum_c w_c^2=1\)
put
\[
 W x=\sum_c w_c x^{(c)}
\]
where the sum of parameters means the independent
partition sum, and each copy uses the same relocation
of coordinates for every parameter. Use disjoint injections
on the second indices of the coordinates preserving
their sizes. On any finite support each such relocation
is realized by a finite permutation.

More generally
a bijection of two blocks with equal alphabet sizes
extends to a permutation of a common larger block:
choose a bijection of the complementary alphabets,
whose sizes also agree, and take the product.
This realizes any prescribed simultaneous family of
disjoint block identifications.

Throughout, a block
identification transports the entire alphabet, so
a permutation of configurations need not act
coordinate by coordinate.

\paragraph*{\normalfont\itshape Limits of the tests.}
Write \(f\) for \(J\) or any \(\Delta_l\). For
a fixed test use the values \(f(M,(Wx_i)_i,\beta)\).
The estimate \eqref{lip174} holds for signed flags
as well by its proof, now using Section \ref{rat180}.

For \(J\) it follows directly by integrating. By
\eqref{joint182} and signed addition, \(F(Wx)\)
has the law of a sum of independent copies of the
weight of \(F(x)\) with coefficients \(w_c\). In
particular it has mean zero and norm \(\|x^*\|_2\).
Hence the difference from the test with all parameters
trivial is bounded by \(\sum_i\|x_i^*\|_2\).

Along any sequence of such systems we may thus take
one free ultralimit for the rational and all local
values. Denote them temporarily by \(J',\Delta'_l\).
Indeed the comparison for \(\Delta_l\) uses the same rational
distance in \eqref{lip174}. For fixed \(M,\beta,l\) the value
on trivial parameters is independent of the copies. Each
coordinate is therefore bounded on the entire sequence,
although the bounds may depend on the test and on \(l\).

The comparisons pass as in Section \ref{finite174}.
In detail, a common permutation of configurations
acts by its copies on the disjoint blocks, independent
sums remain independent sums, and the zero parameter and
equality of parameters are preserved. Matrix operations
and shifts commute with replacement of the parameters.

Thus all direct sum, triangular, diagonal, monotonicity,
scalar, context and shift rules persist. Rational
homogeneity follows from \(W(\xi x)=\xi Wx\) and
convexity passes pointwise. Use compactness of the
simplices of probability vectors, one for each first index, in \eqref{sg74} and \eqref{star74}
on each finite prime set.

The comparable two-column
formula for the limit will follow from the joint
law below.

\paragraph*{\normalfont\itshape Choice of the weights.}
We normalize the multiplicities of the independent copies of
Section~\ref{signedprod184}.

For \(n\ge2\) take
\[
 D_n=\{d:d\mid(n!)^n,\ d>0\},\qquad
 C_n=\{(d,a):d\in D_n,\ 0\le a<d,\ a\in\mathbb Z\},
 \qquad w_{d,a}=(|D_n|d)^{-1/2}.
\]
Each divisor accounts for \(1/|D_n|\) of the squared
mass. Thus the total is one and the largest weight
tends to zero, since \(1,2,\ldots,2^n\) restricted
to powers of two already give \(n+1\) divisors.
For \(q\ge1\) fixed, retain the parameters with
\(qd\in D_n\). For each retained parameter and
\(0\le k<q\) use the injection
\[
 (k,d,a)\longmapsto(qd,qa+k).
\]
Its target weight is \(w_{d,a}/\sqrt q\), and
Euclidean division recovers all three indices.
If \(q=\prod_p p^{e_p}\), the discarded squared
mass is at most
\[
 \sum_{p\mid q}\frac{e_p}{1+n\,v_p(n!)}
 \ \longrightarrow\ 0.
\]
Indeed for a uniform divisor the exponent at \(p\)
is uniform from zero to \(n v_p(n!)\), and failure
requires one of the last \(e_p\) exponents for
some \(p\mid q\). For \(q=1\) there is no loss.

\paragraph*{\normalfont\itshape Different powers on different blocks.}
We apply the construction of Section~\ref{signedprod184} separately to
blocks with different exponents.

Let \(I_j\) be pairwise disjoint, \(q_j\ge1\) integers,
and \(x_{ij}\) supported on \(I_j\) for each column
\(i\). Form
\[
 a_i=\sum_j x_{ij},\qquad
 b_i=\sum_j\sum_{k=0}^{q_j-1}q_j^{-1/2}x_{ij}^{(j,k)}
\]
with all indicated blocks in the second sum disjoint,
identified with the original blocks in the same way
for all \(i\).

\begin{lemma}[Invariance under normalized replication]\label{res:power185}
For \(f^\prime=J^\prime\) or \(\Delta_l^\prime\),
\begin{equation}\label{power185}
 f'(M,b,\beta)=f'(M,a,\beta).
\end{equation}
\end{lemma}
\begin{proof}
Match the copies in \(W_n b_i\) to those
in \(W_n a_i\) by the displayed injection for each
\(j\). The retained systems have identical values
by simultaneous renaming. If the maximal lost
squared mass over \(j\) is \(\delta_n^2\), the
unmatched terms on each side have squared norm
at most \(\delta_n^2\sum_j\|x_{ij}^*\|_2^2\) for
column \(i\), since total squared weights agree
and all copies are independent and centered.

The
distance to the retained sum equals the norm of
the omitted sum by \eqref{joint182} with the
second omitted flag zero. By \eqref{lip174} the
difference in values is bounded by
\[
 2\delta_n\sum_i\left(\sum_j\|x_{ij}^*\|_2^2\right)^{1/2}.
\]
This tends to zero, proving \eqref{power185}
simultaneously for the same choice of weights.
\end{proof}

\subsection{The Gaussian law for all pairs}\label{all186}
We extend the Gaussian identity of Section~\ref{gauss164} to arbitrary
pairs by the power calculation of Section~\ref{copies185}.

We finish the passage.
Write \(F\) for the signed realization before
Section \ref{copies185}. Fix two arbitrary signed
parameters \(x,y\), and let \(V=(U,U')\) have the joint
law of \(F(x),F(y)\). It is centered with finite
covariance matrix \(\Sigma\). By \eqref{joint182}
the joint law for \(F(W_nx),F(W_ny)\) is that of
\[
 S_n=\sum_{c\in C_n} w_c V_c ,
\]
where the \(V_c\) are independent with this same
law. This uses the same relocation in both arguments
of each pair. Each \(S_n\) has covariance \(\Sigma\).

\paragraph*{\normalfont\itshape The small-weight limit.}
We let the largest individual weight in Section~\ref{copies185} tend to
zero.

For fixed \(z\in\mathbb R^2\) put \(H=z\cdot V\).
Then
\[
 \mathbb E e^{itH}=1-\tfrac12 t^2 z^\top\Sigma z+o(t^2).
\]
Indeed subtract \(1+itH\), divide by \(t^2\) and
use the dominating function \(H^2/2\), obtained
by integrating the second derivative. The sum
of the remainders at \(t=w_c\) is \(o(1)\)
since \(\max w_c\to0\) and \(\sum w_c^2=1\).
Taking logarithms near one in the product of the
characteristic functions contributes an additional
\(O_z(\sum w_c^4)=o(1)\).

Thus \(S_n\) converges
in law to a centered normal vector with covariance
\(\Sigma\), by L\'evy's continuity theorem for random
vectors~\cite[Theorem~3.5.9]{Dembo}. This includes
singular matrices. Explicitly it has the law
\((pZ,qZ+rZ')\) for independent standard normals,
where
\[
 p=\sqrt{\Sigma_{11}},\qquad
 q=\begin{cases}\Sigma_{12}/p&p>0,\\0&p=0,\end{cases}
 \qquad r=\sqrt{\Sigma_{22}-q^2}.
\]
Positive semidefiniteness gives the asserted formula
also for \(p=0\). Expectations of continuous functions
of at most linear growth converge, by truncation and
\(\mathbb E(\|S_n\|{\bf1}_{\|S_n\|>R})
\le\operatorname{tr}(\Sigma)/R\).

\paragraph*{\normalfont\itshape Identification in the new system.}
We identify the limiting law from Section~\ref{copies185} by testing its
integrals on each pair.

Testing with \((u-v-b)_+\) gives
\[
 J'((1,1),(x,y),(0,b))
       =b+G_{D(F(x),F(y))}(b)
\]
in the notation of Section \ref{local75}, since
\(\operatorname{Var}(U-U')=D(F(x),F(y))^2\).
For comparable parameters this is precisely the formula
of Section \ref{signed175}. Hence all the hypotheses
of Sections \ref{int176}--\ref{rat180} hold for
\(J',\Delta'_l\). Denote the resulting generated
rational realization by \(F'\). By \eqref{dist181} of Lemma~\ref{res:dist181}
we have
\[
 D(F'(x),F'(y))=D(F(x),F(y)).
\]
To identify the entire joint law, apply Section
\ref{detect181} along the same ultrafilter to the
columns of ones with the two prescribed thresholds.
Their sum and the two individual dimensions give
the intersection dimension. Thus at continuity
thresholds the joint upper tail in the new system
is that of the limiting normal vector.

This extends
to all thresholds by left continuity. The use of
Section \ref{detect181} at a trivial parameter is
legitimate since \(W_n0=0\) for all \(n\).

Likewise the two families on disjoint supports remain independent.
For finite expressions \(S,T\) first use thresholds at continuity
points of the limiting marginal laws. Every dimension in
\eqref{ind166eq}, including that of the intersection defining
\(S\boxtimes T\), is then a limit by Section~\ref{detect181}.
Indeed the two difference quotients there use only fixed
shifts for each \(u>0\). Take the ultralimit before \(u\downarrow0\).
The copied supports are disjoint at every stage, so the product
identity passes to these expressions.

Approach any remaining thresholds from below through continuity
points in the limiting system. Left continuity and contraction
give the same identity at the desired steps. Finally, for arities
\(m,n\), the intersection description gives
\[
 \Delta(S\boxtimes T,S'\boxtimes T')
 \le n\Delta(S,S')+m\Delta(T,T'),
\]
since each column condition is repeated \(n\) times and each
covector condition \(m\) times. This proves the assertion on the
closures. Translation is isometric on a common block by the
distance equality.

Any identity
\(F(z)=F(x)\boxplus F(y)\) transfers, since the
two distances to \(2F(x),2F(y)\) equal
\(D(F(x),F(y))\), and \(F'\) respects dilation.
Apply \eqref{convexflag11} to the midpoint in
the new system. This transfers both independent
addition and \eqref{translate175}. Finally
\eqref{power185} of Lemma~\ref{res:power185} applies to the new tests by
construction. We henceforth use \(J,\Delta_l,F\)
for these final functions and rational flags.

\subsection{A cube inequality for local lengths}\label{cube187}
We bound the variation of local lengths on a cube to compare the two
columns of Section~\ref{pair188}.

The metric input can be obtained here by averaging
over a finite interval of translates. We give that
argument so only the filtration inequality
\eqref{convexflag11} is needed.

\paragraph*{\normalfont\itshape Finite intervals.}
In a finite interval of the subgroup lattice, measure dimensions from its
lower end by length. For two bounded filtrations \(X,Y\) in the interval the
joint law of weights \((U,V)\) now has total mass equal to the length of the
interval. All quadratic formulas use this unnormalized measure. Indeed the
proofs by modularity and supermodularity through \eqref{convexflag11}
(Section~\ref{sub22part1}) use only finite length, or one can normalize the
measure and multiply back.

For
a zero-length interval all assertions are immediate.
In particular for four bounded filtrations
\(A,B,C,D\) we have
\begin{equation}\label{quad187}
 D_2(A,C)^2+D_2(B,D)^2
 \le D_2(A,B)^2+D_2(B,C)^2+D_2(C,D)^2+D_2(D,A)^2 .
\end{equation}
Here \(D_2\) denotes quadratic distance. Use the
midpoint of \(A,C\) in \eqref{convexflag11} with
test points \(B,D\), and bound \(D_2(B,D)^2\)
by twice the sum of their squared distances to
the midpoint. Also
\begin{equation}\label{area187}
 \tfrac12 D_2(X,Y)^2=\int_0^\infty\!\int_{\mathbb R}
 \big(\lambda(X(s+t),Y(s))+
       \lambda(Y(s+t),X(s))\big)\,ds\,dt .
\end{equation}
The first integrand is the mass of
\(U\ge s+t,V<s\), which integrates in \(s\)
to the integral of \((U-V-t)_+\).
Both orders together give \eqref{area187} by
Tonelli's theorem~\cite[Theorem~2.37]{Folland}. The step and joint-law formulas for bounded
filtrations follow from finite rounding, or from
the rectangle increments of the intersection
dimensions and continuity from the left.

\paragraph*{\normalfont\itshape An expanding interval.}
We compare the local lengths on increasing intervals in preparation for
Section~\ref{pair188}.

For lattices \(A,B\) of the same arity \(r\) put
\[
 d_{\rm loc}(A,B)^2=2\int_0^\infty
   (\lambda(A,T_{-t}B)+\lambda(B,T_{-t}A))\,dt .
\]
Use pairs for which the integral is finite. For
\(H>0\) take the interval \([O_r(-2H),O_r(2H)]\)
and apply the same clipping map
\[
 C_H(S)=(S\cap O_r(2H))+O_r(-2H)
\]
to all lattices. For \(-H<s\le H\) put
\(X_A(s)=C_H(T_s A)\), taking the upper endpoint
for \(s\le-H\) and the lower for \(s>H\).
These are decreasing left-continuous filtrations
by the translation distance formula of Section
\ref{terms177}. We claim
\begin{equation}\label{window187}
 \lim_{H\to\infty}\frac{D_2(X_A,X_B)^2}{2H}
                          =d_{\rm loc}(A,B)^2 .
\end{equation}
For \(t>0\) the first integrand in \eqref{area187}
vanishes unless both \(s,s+t\) are in the central
interval. There it is at most
\(\lambda(T_{s+t}A,T_s B)=\lambda(A,T_{-t}B)\)
by contraction. Moreover for \(|v|\le H\),
\begin{align*}
 d_*(C_H(T_v A),T_v A)
 &\le\lambda(T_v A,O_r(2H))+\lambda(O_r(-2H),T_v A)\\
 &\le\lambda(A,O_r(H))+\lambda(O_r(-H),A)\to0 .
\end{align*}
In the first inequality use modularity and
\(O_r(-2H)\subset O_r(2H)\) for the second
increment. Thus on the central overlap the integrand
differs from the uncut length by a quantity tending
uniformly to zero, by the triangle inequality for
directed lengths. The overlap has length
\((2H-t)_+\).

Divide the inner integral by \(2H\)
and apply dominated convergence~\cite[Theorem~2.24]{Folland}
in \(t\), also for
the reversed pair. This proves \eqref{window187}.
In particular \eqref{quad187} holds for the local
distances by taking limits.

\paragraph*{\normalfont\itshape From a square to a cube.}
We apply the two-variable bound to opposite faces before summing the
differences in Section~\ref{pair188}.

\begin{lemma}[Diagonal and edge distances on a cube]\label{res:cube187eq}
For any family \(A_s\) indexed by
\(s\in\{0,1\}^q\) with finite mutual distances,
write \(\bar s\) for the complement and \(s^i\)
for the flip at \(i\). Then
\begin{equation}\label{cube187eq}
 \sum_s d_{\rm loc}(A_s,A_{\bar s})^2
 \le\sum_s\sum_{i=1}^q d_{\rm loc}(A_s,A_{s^i})^2 .
\end{equation}
\end{lemma}
\begin{proof}
For \(q=0\) both sides vanish, and for \(q=1\) they agree termwise. Split off the last
binary digit and for each shorter word \(w\) use the square
\((w,0),(\bar w,0),(\bar w,1),(w,1)\).
Its diagonals are the two full complementary pairs.
Summing over \(w\) counts every full ordered
complementary distance once in the sum of the two
diagonal terms, by symmetry. The vertical terms
give the last-digit sum and the horizontal terms
are the complementary sums on the two faces.
Induction proves \eqref{cube187eq}.
\end{proof}

\subsection{Exact equality for two local columns}\label{pair188}
By applying Section~\ref{cube187} to successive subdivisions, we obtain
equality in the comparison of two columns.

We prove the two-column assertion for every prime \(l\). Work in the separated
system for \(f=\Delta_l\). Write \(L(x)=U_{(x,0)}\).
For \(f=J,\Delta_l\) put
\[
 b_f(x,y,t)=f((1,1),(x,y),(0,t))-t,\qquad
 h_f(x,y,t)=b_f(x,y,t)+b_f(y,x,t).
\]
By the volume formula for the column sum and
\(v(T_{-t}L(y))=t\),
\[
 b_{\Delta_l}(x,y,t)=\lambda(L(x),T_{-t}L(y)).
\]
Both summands are nonnegative, decreasing in \(t\)
and continuous, with change at most the change of
\(t\) by the translation distance. Section
\ref{all186} gives \(b_J(x,y,t)=G_d(t)\) for
\(d=D(F(x),F(y))\).

\begin{lemma}[Two-column error at one prime]\label{res:gap188}
For a single prime \(l\), \eqref{star74} implies
\begin{equation}\label{gap188}
 0\le b_J-b_{\Delta_l}\le\frac{\log 2}{\log l}\le1 .
\end{equation}
\end{lemma}
\begin{proof}
The comparison \(\Delta_l\le J\) of Section~\ref{add76}
persists under the common translations and limits of
Section~\ref{signed175}. Subtraction of \(t\) gives the lower bound.
For \(E=\{l\}\) the two entries of the matrix are both \(1\).
Thus for every \(\epsilon>0\), \eqref{star74} gives some
\(0\le u\le1\) with
\[
 (\log l)(b_J-b_{\Delta_l})
 \le -u\log u-(1-u)\log(1-u)+\epsilon
 \le\log2+\epsilon .
\]
Let \(\epsilon\downarrow0\) and use \(l\ge2\).
\end{proof}

Consequently the local distances for these parameters are finite
and at most the corresponding rational distances by \eqref{dist181}.

\paragraph*{\normalfont\itshape Amplifying a pair.}

\begin{inputclaim}[The two-column identity at every real shift]\label{res:allpair188}
For each prime \(l\) take \(L(x)=U_{(x,0)}\) in the separated
system for \(\Delta_l\). For every pair \(x,y\) in this system,
\begin{equation}\label{allpair188}
 \lambda(L(x),T_{-t}L(y))=G_{D(F(x),F(y))}(t)
       \qquad(t\in\mathbb R).
\end{equation}
\end{inputclaim}
\begin{proof}
For an integer \(k\ge1\) put \(q=k^2\). Place
\(q\) disjoint copies of a common block for \(x,y\),
and for each binary word \(s\) of length \(q\)
let \(z_s\) be the independent sum choosing \(x\)
at a zero and \(y\) at a one. There is no normalization
in this sum. The rational distance for \(z_s,z_{\bar s}\)
is \(kd\) by the centered product identity of
Section \ref{layers182}.

For an edge all but one
of the blocks form a common independent context,
so
\[
 h_{\Delta_l}(z_s,z_{s^i},t)=h_{\Delta_l}(x,y,t)
\]
by the context and renaming laws. On a diagonal
use \(G_{kd}(t)=kG_d(t/k)\) and \eqref{gap188} of Lemma~\ref{res:gap188}.
For any \(\xi>0\) this gives
\begin{align*}
 d_{\rm loc}(L(z_s),L(z_{\bar s}))^2
 &\ge 2\int_0^{k\xi}\big(k h_J(x,y,t/k)-2\big)\,dt\\
 &=2k^2\int_0^\xi h_J(x,y,t)\,dt-4k\xi .
\end{align*}
Apply \eqref{cube187eq} of Lemma~\ref{res:cube187eq} to these lattices and
divide by \(2^q k^2\). We obtain
\[
 2\int_0^\xi h_J(x,y,t)\,dt-\frac{4\xi}{k}
 \le 2\int_0^\infty h_{\Delta_l}(x,y,t)\,dt .
\]
First let \(k\to\infty\), then \(\xi\to\infty\).
The reverse inequality follows from \eqref{gap188}.
Thus the two nonnegative continuous deficits have
sum of integral zero and both vanish on \([0,\infty)\).
For negative \(t\) interchange the columns and
use \(b_f(x,y,t)=b_f(y,x,-t)-t\) by the common
shift law. This proves \eqref{allpair188}.
\end{proof}

In particular \eqref{ray75} holds since
\(F(sx)=sF(x)\) for \(s\ge0\). Sections
\ref{local75}, \ref{sep178} and \ref{pure179}
now give pure local steps \(P_x(a)\) of the
correct individual ranks and \eqref{recover75}.
The remaining issue is the rank of a sum of their
integral images, where saturation matters.

\section{Integral realization and the local metric}\label{topic52}
We lift the rational system of Section~\ref{rat180} to integral generators
with prescribed local ranks. Reduction and extension of scalars give the
simultaneous arithmetic model of Lemma~\ref{family194}.

\subsection{The dimension of a saturated local image}\label{sat189}
We compute the relative dimension of a saturated image for the local
comparison in Section~\ref{pair188}.

We give the length arguments. Work at a fixed prime \(l\) and write
\(O_r=O_r(0)\), \(E_h=T_h O_r\). For any integral
subgroup \(S\le O_r\) put
\[
 S_u=O_r\cap T_{-u}S,\qquad
 \widehat S=\bigvee_{u\ge0}S_u,\qquad
 \rho(S)=\lim_{n\to\infty}\frac{g_S(n)}n .
\]
We justify the limit and its interpretation. By
Section \ref{pure179},
\[
 g_S(u+h)-g_S(u)=g_{S_u}(h).
\]
The groups \(S_u\) increase, so the unit increments
increase to \(g_{\widehat S}(1)\) by convergence
on each cutoff. Their averages give the displayed
limit, which is also the limit through real arguments
by monotonicity and \(g_S(h)\le rh\). For each real \(h>0\),
\[
 \rho(S)=\lim_{n\to\infty}\frac{g_S(nh)}{nh}
 =\lim_{n\to\infty}\frac1{nh}\sum_{j=0}^{n-1}g_{S_{jh}}(h)
 =\frac{g_{\widehat S}(h)}h .
\]

Thus \(\widehat S\) is pure by \eqref{purity179}.
Any pure group containing \(S\) contains each
\(S_u\) by translating its purity identity back.
This proves minimality, and
\(\rho(\widehat S)=\rho(S)\). For nested pure
groups equality of ranks implies equality by
comparison at every cutoff.

\paragraph*{\normalfont\itshape Equations in pure groups.}
We separate the saturation condition in Section~\ref{pair188} from the
linear equations defining the image.

For pure \(A\le O_m\) and integral \(D\) with
\(r\) output covectors put \(K=A\cap\ker D\).
It is pure by commutation of translation with
constrained inverse images. More generally
\(A\cap D^{-1}B\) is pure for pure \(B\le O_r\):
on intersecting with \(E_h^m\) the image is
already in \(E_h^r\), so the constraint can be
imposed with \(B\cap E_h^r=T_hB\).

\begin{lemma}[Rank and kernel on a pure subgroup]\label{res:null189}
For pure \(A\le O_m\), integral \(D\) and \(K=A\cap\ker D\),
\begin{equation}\label{null189}
 \rho(A)=\rho(K)+\rho(DA).
\end{equation}
\end{lemma}
\begin{proof}
Let \(K_n=A\cap D^{-1}E_n^r\).
By \eqref{map178},
\(g_A(n)=g_{DA}(n)+g_{K_n}(n)\), since
\(A\cap E_n^m\subset K_n\). For \(0\le i<n\)
we have \(K_n\cap E_i^m=T_i K_{n-i}\) by purity
of \(A\). Consequently
\[
 g_{K_n}(n)=\sum_{i=0}^{n-1}g_{K_{n-i}}(1).
\]
By separation \(K_j\downarrow K\). Convergence at the first
cutoff in Section~\ref{sep178} gives \(g_{K_j}(1)\to g_K(1)\).
Since \(K\) is pure, averaging gives
\[
 \frac{g_A(n)-g_{DA}(n)}{n}
 =\frac1n\sum_{j=1}^n g_{K_j}(1)
 \longrightarrow g_K(1)=\rho(K).
\]
The left side tends to \(\rho(A)-\rho(DA)\), proving \eqref{null189}.
\end{proof}

We retain the finite identities as well. Put \(S=DA\) and write
\(S_j=O_r\cap T_{-j}S\). Since \(A\) is pure, subtraction at
\(n=j+1\) and \(n=j\) gives
\[
 \rho(A)=g_{S_j}(1)+g_{K_{j+1}}(1).
\]
The equality for \(n=0\) used here is \(0=0\).
It follows that for \(j\ge0\)
\[
 \delta_j:=\rho(S)-g_{S_j}(1)
          =g_{K_{j+1}}(1)-\rho(K)\ \downarrow\ 0.
\]
These are nonnegative because \(K\le K_{j+1}\) and \(K\) is pure.

\begin{lemma}[Finite length of the saturation quotient at a cutoff]\label{res:cutdefect189}
At every integer cutoff \(n\ge1\) we obtain
\begin{equation}\label{cutdefect189}
 [\widehat S+E_n^r:S+E_n^r]_l
 =n\rho(S)-g_S(n)=\sum_{j=0}^{n-1}\delta_j
 \le n\delta_0 .
\end{equation}
\end{lemma}
\begin{proof}
The left side is the difference of the two lengths above
\(E_n^r\), and the second equality telescopes the increments of
\(g_S\). In particular \(g_S(1)=\rho(S)\) is already sufficient
for \(S=\widehat S\), by \eqref{same178}. More generally the total
index is the sum of the \(\delta_j\), possibly infinite.
Convergence of the increments to zero alone gives no summability.
\end{proof}

Use ordinary intersections and saturated sums
as meet and join of pure groups. Rank adds on
products by the cutoff formula. Applying
\eqref{null189} of Lemma~\ref{res:null189} to the addition map gives
\[
 \rho(A)+\rho(B)=\rho(A\cap B)+\rho(\widehat{A+B}).
\]
Here the kernel \((v,-v)\) for \(v\in A\cap B\)
has the same rank as \(A\cap B\), by projection
and its integral inverse. The lattice is modular:
for \(A\le C\) the usual modular inclusion becomes
an equality by this rank identity on its two sides
and strictness.

Increasing bounded sequences of
pure groups have pure joins even in the subgroup
system, since the cutoff lengths converge and
retain linearity. Decreasing sequences have pure
meets by the same argument. In either case ranks
converge. This gives completeness for the dimension
distance.

Indeed from a Cauchy sequence choose a
subsequence with consecutive errors at most \(2^{-i}\).
The join of its tail from \(i\) exceeds the first
term of that tail by rank at most
\(\sum_{j\ge i}2^{-j}\), by successive modularity.
The decreasing limit of these joins is therefore
the metric limit by continuity of rank. The
Cauchy property gives convergence of the original
sequence.

\paragraph*{\normalfont\itshape The induced rational operations.}
Use \(A\mapsto\widehat{DA}\) for an image. This is
unchanged if \(A\) is saturated first, since
\(O_m\cap T_{-u}A\) maps into \(O_r\cap T_{-u}DA\)
and images preserve increasing joins for this
inclusion by the fixed-cutoff formula of Section
\ref{sep178}.

In detail, for an increasing sequence
the images after adjoining \(E_k\) converge by
contraction applied to the \(k\)-th truncations.
Multiplication by any nonzero integer is invisible
after saturation by Section \ref{pure179}, since
the prime part acts by translation and the remaining
part preserves the group.

For a pure target \(B\),
\(dv\in B\) with \(v\in O_r\), \(0\ne d\in\mathbb Z\),
implies \(v\in B\) by purity and injectivity of
multiplication. Thus clearing denominators defines
the same operations for rational matrices.
The image and constrained inverse image are adjoint
in the sense that \(\widehat{DA}\le B\) exactly
when \(A\le O_m\cap D^{-1}B\). Rank-nullity also
gives the directed distance formula
\[
 \rho(\widehat{DA+B})-\rho(B)
       =\rho(A)-\rho(A\cap D^{-1}B)
\]
by applying \eqref{null189} to \(Da-b\) on
\(A\times B\). The kernel projects isomorphically
onto the indicated constrained group by integral
matrices. These formulas give the image and
intersection contractions for the rank distance.

\subsection{Simultaneous ranks of the integral generators}\label{images190}
We realize the ranks of Section~\ref{sat189} simultaneously for a finite
list of integral generators.

We prove the comparison.
Fix a valid test \(s=(M,x,\beta)\) of \(r\) covectors.
At a fixed prime write
\[
 S(b)=\sum_i M_iP_{x_i}(b-\beta_i),\qquad
 R(b)=\rho(S(b)),\qquad
 I=\int_{\mathbb R}(R(b)-r{\bf1}_{b<0})\,db .
\]
This sum is taken before saturation. The upper tail
is bounded by the sum of the shifted marginal tails,
by \eqref{null189}. For the deficiency on the negative
side select the coordinate columns. Thus the integral
is absolutely convergent and \(R\) decreases.

\paragraph*{\normalfont\itshape Dilation of a fixed matrix.}
We fix the integral matrix of Section~\ref{sat189} and dilate its
filtration levels.

For \(\xi>0\) put
\(W_\xi=\sum_i M_iT_{-\xi\beta_i}L(\xi x_i)\).
It is a lattice of volume \(\Delta_l(\xi s)\),
where \(\xi s\) scales the parameters and shifts only.

\begin{lemma}[Uniform comparison of volumes under dilation]\label{res:squeeze190}
For some constant \(C_M\) independent of \(\xi\),
\begin{equation}\label{squeeze190}
 \xi J(s)-C_M/\log l\le v(W_\xi)\le\xi J(s).
\end{equation}
\end{lemma}
\begin{proof}
Use \eqref{star74} for the singleton prime
set and bound \({\cal H}_M\) by its maximum on
the fixed compact set of families of probability vectors indexed by the first coordinate supported
on the nonzero entries. Then let the error decrease
to zero and use homogeneity of \(J\).
\end{proof}

By \eqref{recover75} and \(P_{\xi x}(\xi a)=P_x(a)\),
\[
 W_\xi=\bigvee_b T_{-\xi b}S(b)
   \le\bigvee_b T_{-\xi b}\widehat{S(b)} .
\]
The first equality follows by testing upper bounds
column by column as in \eqref{join180}. The final
join has volume \(\xi I\) by \eqref{vol75} and
change of variable. Thus \(J(s)\le I\) by
\eqref{squeeze190} of Lemma~\ref{res:squeeze190} as \(\xi\to\infty\).

\paragraph*{\normalfont\itshape Recovering the opposite inequality.}
To obtain the reverse bound in the comparison of Section~\ref{sat189}, we
use a partition of the levels.

Take \(c<0<d\) and a fixed partition
\(c=b_0<\cdots<b_m=d\). Start with \(O_r(\xi c)\)
and successively adjoin \(T_{-\xi b_j}S(b_j)\).
Before step \(j\) the group is contained in
\(O_r(\xi b_{j-1})\). The increment is therefore at
least \(g_{S(b_j)}(\xi(b_j-b_{j-1}))\) by translation.
The final group is contained in \(W_\xi+O_r(\xi c)\).
Consequently
\[
 r\xi c+\sum_{j=1}^m g_{S(b_j)}(\xi(b_j-b_{j-1}))
 \le v(W_\xi)+\lambda(O_r(\xi c),W_\xi).
\]
For the last term use the coordinate columns \(i(k)\)
and \eqref{allpair188} with one trivial parameter:
\[
 \lambda(O_r(\xi c),W_\xi)
 \le \xi\sum_{k=1}^r G_{\|x_{i(k)}^*\|_2}(\beta_{i(k)}-c).
\]
Divide by \(\xi\) and let \(\xi\to\infty\) at
fixed partition. By Section \ref{sat189} and
\eqref{squeeze190} this gives
\[
 rc+\sum_j(b_j-b_{j-1})R(b_j)
 \le J(s)+\sum_k G_{\|x_{i(k)}^*\|_2}(\beta_{i(k)}-c).
\]
Refine the partition, using monotonicity of \(R\),
then let \(d\to\infty\) and \(c\to-\infty\).
The Gaussian tail errors vanish. Hence \(I=J(s)\).

\paragraph*{\normalfont\itshape Arbitrary thresholds.}
We approximate the thresholds in Section~\ref{sat189} from both sides with
the same family of generators.

Given an arbitrary integer matrix \(P\), parameters
\(x_i\) and thresholds \(a_i\), append the coordinate
columns with trivial parameters at a common shift \(h\)
and give the first columns shifts \(-a_i\).
The preceding integral is then
\[
 rh+\int_h^\infty \rho\left(\sum_i M'_i(t)\right)\,dt,
 \qquad M'_i(t)=P_iP_{x_i}(t+a_i),
\]
since the appended steps are full up to and including
\(h\) and zero thereafter. The rational integral
is the analogous expression on \(F(x_i)\) by
Section \ref{rat180}. Both integrands are left
continuous. Indeed the change between \(t-\epsilon\)
and \(t\) is at most the sum of the individual
step drops, by the rank-distance contraction in
Section \ref{sat189} and its rational analogue.

These drops vanish as \(\epsilon\downarrow0\),
including at the atom of the trivial flag.
Subtract the equalities at \(h=-\epsilon,0\)
and divide by \(\epsilon\). Taking the limit gives
\begin{equation}\label{rank190}
 \rho\left(\sum_i P_iP_{x_i}(a_i)\right)
     =d\left(\sum_i P_iF(x_i)(a_i)\right).
\end{equation}
No coordinate columns are required in this last
identity. All primes use the same right hand side.

\subsection{The integral realization of the rational system}\label{bridge191}
We pass from the rational spaces of Section~\ref{rat180} to an integral
realization with the ranks of Section~\ref{images190}.

We prove the transfer.
First we record the effect of equations before
saturation.

\paragraph*{\normalfont\itshape Rank-nullity without purity.}
By passing to the saturation, we remove the purity hypothesis in the
dimension formula of Section~\ref{sat189}.

\begin{lemma}[Length of an integral translate]\label{res:shift191}
For any integral subgroup \(S\) and integer \(h\ge0\),
\begin{equation}\label{shift191}
 [S:T_h S]=\lim_{k\to\infty}
    \big(g_S(k)-g_S(k-h)\big)=h\rho(S)\qquad(h\ge0).
\end{equation}
\end{lemma}
\begin{proof}
By separation, \([S:T_hS]\) is the limit of the cutoff differences.
For \(k\ge h\), Section~\ref{sat189} gives
\[
 g_S(k)-g_{T_h S}(k)=g_S(k)-g_S(k-h)
 =\sum_{j=1}^{h}g_{S_{k-j}}(1)\longrightarrow h\rho(S),
\]
since \(g_{S_u}(1)\uparrow\rho(S)\). For \(h=0\) the sum is empty.
\end{proof}
\begin{lemma}[Rank and kernel without purity]\label{res:null191}
For an integral subgroup \(S\) and an integral map \(D\), put \(K=S\cap\ker D\).
Then \(\rho(S)=\rho(DS)+\rho(K)\).
\end{lemma}
\begin{proof}
Since \(D\) commutes with translation,
\[
 S\cap D^{-1}(T_1 DS)=K+T_1 S,\qquad
 K\cap T_1 S=T_1 K .
\]
For the first identity lift an image in \(T_1 DS\)
to \(T_1 S\) and subtract. For the second, \(T_1 K\subseteq K\cap T_1 S\).
Conversely, for \(x\in S\),
\[
 T_1 x\in K\quad\Longrightarrow\quad T_1 Dx=D T_1 x=0
 \quad\Longrightarrow\quad Dx=0
\]
by injectivity of translation. Thus \(T_1 x\in T_1 K\).
By \eqref{shift191} of Lemma~\ref{res:shift191}, \eqref{map178} and modularity,
\begin{align*}
 \rho(S)&=[S:K+T_1 S]+[K+T_1 S:T_1 S]\\
 &=[DS:T_1 DS]+[K:T_1 K]=\rho(DS)+\rho(K).
\end{align*}
\end{proof}

Applying Lemma~\ref{res:null191} to addition on \(S\oplus B\) gives
\[
 \rho(S+B)+\rho(S\cap B)=\rho(S)+\rho(B),
\]
since the kernel is \(\{(x,-x):x\in S\cap B\}\).
It follows that
\[
 \widehat{S\cap B}=\widehat S\cap\widehat B .
\]
Indeed the left side is contained in the right
and the ranks agree by modularity and
\(\widehat{S+B}=\widehat{\widehat S+\widehat B}\).
Likewise saturating after a kernel equation on
\(S\) gives the same answer as imposing it on
\(\widehat S\), by rank-nullity and the image
identity of Section \ref{sat189}.

Apply this
on a product to \(Dx-y=0\) and project to \(x\)
to handle constrained inverse images. Products
commute with saturation by the defining increasing
joins. These identities allow all saturations
in a finite expression to be deferred to the end.

\paragraph*{\normalfont\itshape Defining the map.}
For each prime \(l\) send the rational step \(F(x)(a)\)
to the pure group \(P_x(a)\) of the local system,
and a full coordinate to \(O\). On expressions
use the pure operations of Section \ref{sat189}.

For a presentation \(\{Xv:v_i\in S_i,Pv=0\}\)
as in Section \ref{detect181}, clear denominators
in the equations and output. More precisely, retain a
variable for each intermediate output of an expression
and impose its defining equations, using full coordinates
as additional inputs. Multiply each equation by a
common denominator for its covector. A constraint
\(d y=Dv\) with \(d\ne0\) and \(D\) integral then has
the following interpretation on a pure input \(A\)
and a pure target \(B\):
\[
 \widehat{\{v\in A:\exists y\in B,\ Dv=dy\}}
 =\widehat{A\cap D^{-1}(dB)}
 =A\cap D^{-1}B .
\]
Indeed \(\widehat{dB}=B\), and the preceding kernel
and projection identities apply. With unrestricted
integral output \(y\) the saturation of its image is
\(\widehat{DA}\), since multiplication by \(d\) takes
that image onto \(DA\cap dO\) in the output arity,
and \(\widehat{dO}=O\). Thus rational maps and inverse
images in a presentation give precisely the prescribed
pure operations.

Equations with zero output are unchanged
by multiplication by a nonzero integer by injectivity.
One may use a coordinate projection for \(X\) by retaining
the output variables, or clear a single denominator
on the entire output. On the local side the result is
the saturation of the same integral presentation on
the assigned subgroups.

Its rank is the difference
of the ranks of the two column images with matrices
\(\binom P X\) and \(P\), since the kernel of
projection of the first image to the second is
the constrained output. By \eqref{rank190} this is
the dimension of the original rational expression.

In particular the distance of two such expressions
is preserved by applying this computation to each
and to their intersection. Strictness proves
independence of the presentation.

Consequently the assignment extends uniquely to
the generated closures by completeness. Denote it
by \(S\mapsto S_l\). Products, intersections,
saturated integral images and constrained inverse
images commute with it by continuity. In particular
for an integral matrix \(D\),
\begin{align}
 \rho(S_l)&=dS,\qquad
 (S\cap D^{-1}B)_l=S_l\cap D^{-1}B_l,\notag\\
 DS_l&\le (DS)_l=\widehat{DS_l}.
 \label{bridge191eq}
\end{align}
The same approximation proves order preservation.
Simultaneous renamings preserve all rational
expression dimensions by Section \ref{detect181}.
Locally they act by the isometries of Section
\ref{terms177}, extended at each cutoff. They
commute with translation and decreasing meets,
hence with the formation of \(P_x(a)\). They
also commute with saturation by its least-upper-bound
description. Equivariance follows on finite
expressions and then by density.

\paragraph*{\normalfont\itshape The column estimate.}
We can now discharge the realization assumptions
in Section \ref{local75}.

Use \eqref{allpair188} of Proposition~\ref{res:allpair188}
on each ray, \eqref{bridge191eq} on the steps of
the sums, and Section \ref{int176} to identify
the volume of the local column sum with \(\Delta_l\).
The hypotheses \eqref{sg74} and \eqref{star74}
survive both changes of model by Sections
\ref{signed175} and \ref{copies185}. Thus the
proofs of \eqref{bd74} and \eqref{clip74} apply
to the same rational flags and all these local
systems.

To see exactly which lengths occur, use the notation
\(P_i=(S_i)_l,\ V_i=v_iO\) of Section \ref{shift74}.
Apply \eqref{bridge191eq} to addition on the product
of \(S_{i-1}\) and the full one-coordinate object,
with matrix \([I_r\ v_i]\). It gives
\[
 P_i=\widehat{P_{i-1}+V_i},\qquad
 \rho(P_i)=\rho(P_{i-1}+V_i)=dS_i .
\]
There can still be a loss at finite cutoff. Indeed
\eqref{same178} gives the exact expression
\[
 [P_i:P_{i-1}+V_i]_l
 =\lim_{k\to\infty}
 \big(k\,dS_i-g_{P_{i-1}+V_i}(k)\big)
\]
because \(P_i\) is pure. More explicitly, for the pure domain
\(A=P_{i-1}\times O\) and \(D=[I_r\ v_i]\) put
\(K=A\cap\ker D\), \(K_j=A\cap D^{-1}E_j^r\). Then
\eqref{cutdefect189} of Lemma~\ref{res:cutdefect189} identifies the same index with
\[
 [P_i:P_{i-1}+V_i]_l
 =\sum_{j\ge1}\big(g_{K_j}(1)-\rho(K)\big).
\]
Thus a congruence kernel at each depth contributes its excess
modulo the first cutoff over the exact kernel. This is an
increasing limit of lengths, with no division by \(k\). Section
\ref{shift74} bounds their weighted sum, first on
each finite prime set with a common truncation, then
in the limit. This gives \eqref{coldeg11} for the
generating steps in this realization.

\subsection{Reduction and sums of two steps}\label{red192}
We compare sums of two filtration steps in Section~\ref{bridge191} before
and after reduction.

Fix a
prime \(l\). In arity \(r\) use the interval
\([T_1O_r,O_r]\), read modulo \(T_1O_r=lO_r\).
It is a system of subspaces over \(\mathbb F_l\)
with dimension given by length above the lower
endpoint. Indeed sums and intersections of
intermediate groups induce the quotient operations.

For a matrix over \(\mathbb F_l\) lift to an integral
matrix, take the image and add the bottom group,
or take the inverse image inside the upper group.
Changing the lift changes the output on \(O_r\)
by a vector in the bottom group.

Formula
\eqref{map178} gives rank-nullity in the interval.
It is complete by Section \ref{sep178}. Define
\[
 \overline S=(S_l+T_1O_r)/T_1O_r .
\]
This map preserves inclusions, dimensions, products
and renamings by purity and Section \ref{bridge191}.
In particular it contracts the dimension distance
by inclusion of the reduced intersection in the
intersection of the reductions. For any integral
matrix \(M\) with \(s\) output covectors,
\begin{align}
 \bar M\overline S&\le\overline{MS},\notag\\
 d(\overline{MS})-d(\bar M\overline S)
 &=\lambda((MS)_l,MS_l+T_1O_s)
 \le\lambda((MS)_l,MS_l).\label{cost192}
\end{align}
These are the reduction and error assertions.

\paragraph*{\normalfont\itshape Clipping a lifted filtration.}
We truncate the lift in Section~\ref{bridge191} before comparing its
reduction with the given step.

For an integrable decreasing rational filtration
\(X\) in arity \(r\) write
\[
 C(X)=\bigvee_a T_{-a}(X(a))_l .
\]
Here integrability means finite absolute first
moment. Formula \eqref{vol75} identifies its
volume with the integral of the dimension relative
to the weight-zero step. Use \(\wedge,\vee\) for
stepwise intersection and sum of filtrations.
For two such flags these operations give filtrations
by the step-distance contractions, with integrable
tails by comparison with the two marginal tails.
Write \(0\) for the weight-zero flag. We have
\[
 C(X)\vee O_r=C(X\vee0),\qquad
 C(X)\cap O_r=C(X\wedge0).
\]
For the first equality the terms with \(a\le0\)
on the right are \(T_{-a}O_r\) and generate \(O_r\),
while the positive terms are unchanged. For the
second, inclusion of the right side is immediate.
The volumes agree by modularity of volume on the
left and modularity of step dimensions under the
integral on the right. Thus equality holds by
strictness.

More generally \(C(X)+C(Y)\le C(X\vee Y)\) and
\(C(X\wedge Y)\le C(X)\cap C(Y)\). If the first
inclusion is equality, the second is equality by
the same volume subtraction.

\begin{lemma}[Intersection with the standard lattice]\label{res:clip192}
If \(C(X)+C(Y)=C(X\vee Y)\), then
\begin{equation}\label{clip192}
 (C(X)\cap O_r)+(C(Y)\cap O_r)
            =C(X\vee Y)\cap O_r .
\end{equation}
\end{lemma}
\begin{proof}
The intersection of the two summands is
\(C((X\wedge Y)\wedge0)\). Hence their sum has
volume equal to the integral for
\((X\vee Y)\wedge0\), by stepwise modularity below
zero and vanishing of all clipped steps above zero.
This proves equality in the evident inclusion.
\end{proof}

\paragraph*{\normalfont\itshape The unsaturated sum.}
For arbitrary \(x,y,a,b\) and \(s>0\) use \(X(t)=F(x)(a+t/s)\),
\(Y(t)=F(y)(b+t/s)\). Their lifted lattices are \(T_{sa}L(sx)\) and
\(T_{sb}L(sy)\) by \eqref{recover75} (Section~\ref{sub75part2}).

The volume
of their sum equals the volume of \(C(X\vee Y)\)
by \eqref{allpair188} and the common shift rule,
since these are the local and rational values
of the same two-column test. Thus \eqref{clip192} of Lemma~\ref{res:clip192}
gives
\[
 (F(x)(a)+F(y)(b))_l\le D_s^x(a)+D_s^y(b)
\]
with \(D_s\) as in Section \ref{local75}, using
the term at zero in \(C(X\vee Y)\). At every
fixed cutoff the two terms on the right converge
in length to the corresponding truncated pure
steps by \eqref{trunc75}. Addition contracts in
each variable, so separation gives
\begin{equation}\label{sum192}
 (F(x)(a)+F(y)(b))_l=P_x(a)+P_y(b).
\end{equation}
The reverse inclusion here is by monotonicity.
In particular this sum is already pure. Passing
to the quotient preserves its dimension. Modularity
then preserves the intersection dimension of the
two reduced steps.

Define \(F_l(x)(a)=\overline{F(x)(a)}\).
These are left-continuous flags by contraction
and have the original marginal and joint laws
by \eqref{sum192}. Consequently all their pairwise
quadratic distances agree with the rational ones.
Dilation and renaming commute with reduction
stepwise. The midpoint argument of Section
\ref{all186} transfers independent addition and
the lift formula, and the common translation
isometry follows from the distance equality.

\subsection{Powers in the residue system and extension of scalars}\label{field193}
We verify compatibility of the residue operations of Section~\ref{red192}
with powers and scalar extension.

We finish the comparison. Let \(a_i,b_i\) denote the two families
of parameters of Section \ref{copies185}. In the rational
system, \eqref{power185} and the left derivative
in Section \ref{detect181} imply equality of the
dimensions of all matrix images of their steps
at corresponding thresholds.

To use the derivative
append the coordinate parameters on both sides as
trivial parameters on every block. The local counterpart
requires lengths at cutoff one before saturation.

\paragraph*{\normalfont\itshape The local comparison.}
For positive \(s_i\) we may replace each \(x_{ij}\)
in Section \ref{copies185} by \(s_i x_{ij}\).

Thus \eqref{power185} for \(\Delta_l\) identifies
all tests on the parameters \(s_i a_i\) with those on
\(s_i b_i\), including repetitions, the trivial
parameter and arbitrary shifts. By \eqref{rk176} it
identifies all ranks with arbitrary covector cutoffs.
By \eqref{distance177} it therefore identifies the
directed lengths of the corresponding finite lattice
expressions. For a matrix \(P\) of integers and
thresholds \(t_i\) this applies in particular to
\[
 \left(\sum_i P_i\big(O\cap T_{s t_i}L(sa_i)\big)\right)
       +T_1O_r
\]
against \(T_1O_r\), and the version with \(b_i\).
Indeed addition of the output cutoff is allowed
and the individual translated lattices are limits
of the expressions obtained by adjoining \(E_n\).
Equivalently retain each input only modulo \(T_1O\),
which suffices by integrality. Let \(s\to\infty\).
By \eqref{trunc75} the input truncations converge
to those of \(P_{a_i}(t_i)\) and \(P_{b_i}(t_i)\).
The output lengths therefore agree for these steps.
Lifting any matrix over \(\mathbb F_l\) to integers
proves
\begin{equation}\label{respower193}
 d\left(\sum_i P_iF_l(a_i)(t_i)\right)
   =d\left(\sum_i P_iF_l(b_i)(t_i)\right)
\end{equation}
over the prime field. Repetition of columns and
the presentation argument of Section \ref{detect181}
give the comparison for all finite expressions.

\paragraph*{\normalfont\itshape The algebraic closure.}
We extend the residue system of Section~\ref{red192} along the finite
subextensions of the algebraic closure.

Take \(K=\overline{\mathbb F}_l\). For a finite
subextension \(E\) of degree \(d_E\), choose a basis
over \(\mathbb F_l\). In arity \(m\) take the
subspaces in arity \(md_E\) over the prime field
stable under the multiplication matrices of \(E\)
on each vector of \(m\) entries, with the same
scalar on all entries.

Divide dimensions by \(d_E\).
For an \(E\)-matrix replace each coefficient by its
multiplication matrix. This respects composition,
kernels, products and images, since it is the
coordinate description of the \(E\)-action. The
stability condition is closed under sums, intersections
and metric limits, the last by continuity of matrix
images.

Changing basis is simultaneous conjugation
by an invertible matrix and therefore preserves all
dimensions.

For \(E\subset E'\) take \([E':E]\) copies in an
\(E\)-basis of \(E'\). The resulting object is stable
under \(E'\), since multiplication is an array of
\(E\)-linear combinations of the copies. Intersections,
sums and operations over \(E\) are carried out on
each copy. Dimensions after normalization are
unchanged.

These embeddings compose because products
of bases are bases and changes of the relative basis
preserve the product of identical \(E\)-spaces.
Equivalently all are the scalar extensions inside
the tensor product of the original ambient vector
space with \(K\). Take the union over the finite
fields and its metric completion.

Every finite list of coefficients lies in a common finite field.
Write \(d\) for normalized dimension and
\(\Delta(A,B)=d(A+B)-d(A\cap B)\). In a common finite extension
the estimates of Section~\ref{strict159} give
\begin{align*}
 |d(A)-d(B)|&\le\Delta(A,B),\\
 \max\{\Delta(TA,TB),\Delta(S^{-1}A,S^{-1}B)\}
 &\le\Delta(A,B)
\end{align*}
for matrices \(T,S\) of the appropriate sizes. Sums,
intersections and direct products are contractions in each argument.
Consequently all finite expressions extend uniquely to the completion.
In particular, if \(A_n\to A\), then
\[
 d(TA)+d(A\cap\ker T)
 =\lim_n\bigl(d(TA_n)+d(A_n\cap\ker T)\bigr)=d(A).
\]
The projection identities also pass to limits, so the formal vector
construction of that section applies over \(K\).

Renamings act
on the prime-field coordinates, commuting with all
multiplication matrices, so extend isometrically as
well.

The extended prime-field flags have unchanged step
dimensions and intersection dimensions. The two
sides of \eqref{respower193} for an \(E\)-matrix
become prime-field tests repeating every column
parameter \(d_E\) times and using the corresponding
blocks of multiplication matrices. Divide their
equal dimensions by \(d_E\).

This proves the power
identity over \(K\). Inclusion and the length bound
\eqref{cost192} persist since scalar extension
preserves the indicated sums, images and dimensions.
We henceforth use this infinite residue field for
each prime.

\subsection{Completion of the local metric construction}\label{complete194}
We assemble the local metric and the arithmetic data required in
Section~\ref{status73}.

We verify the metric realization. In arity one take the lattices
\(A\in\mathcal L_1\) at finite \(d_{\rm loc}\)-distance
from \(O\) as in Section \ref{cube187}. The triangle
proof of \eqref{localmetric11} works with nonnegative
improper integrals and gives finiteness between
any two such points. The functions under the integral
are \(1\)-Lipschitz, by the translation length formula.
Integrating the positive part of their tangent
lower bound \((\lambda(A,B)-t)_+\) gives
\[
 \lambda(A,B)^2+\lambda(B,A)^2
                \le d_{\rm loc}(A,B)^2.
\]
Thus the distance separates points. A Cauchy
sequence converges in \(d_*\) to a lattice \(A\)
by Section \ref{terms177}. Against any fixed member
the directed integrands converge pointwise. Fatou's
lemma~\cite[Lemma~2.18]{Folland} gives \(d_{\rm loc}(A_j,A)\le
\liminf_k d_{\rm loc}(A_j,A_k)\), proving both
membership and convergence. Bounded points are
dense.

For the clips \(C_H\) of Section \ref{cube187}
the two directed integrands between \(A,C_H(A)\)
are bounded respectively by
\(\lambda(A,T_{-t}O)\) and \(\lambda(O,T_{-t}A)\).
For the first use \(C_H(A)\supset A\cap O(2H)\)
and \(A\le T_{-t}A\). For the second use
\(C_H(A)\le A+O(-2H)\). The integrands tend
to zero by the lattice tails. Apply dominated
convergence.

\paragraph*{\normalfont\itshape Midpoints.}
We identify the midpoint by the distance formula of
Section~\ref{detect181}.

For \(O(-L)\le A,B\le O(L)\), \(L>0\), put
\[
 M=\bigvee_{u\in\mathbb R}(T_u A\cap T_{-u}B).
\]
The term at zero contains \(O(-L)\) and terms
with \(|u|\ge2L\) lie below it. The join exists
in the interval up to \(O(L)\).

\begin{inputclaim}[Midpoint inequality for local distance]\label{res:mid194}
For the midpoint candidate \(M\) above and any \(Z\) at finite distance,
\begin{equation}\label{mid194}
 d_{\rm loc}(Z,M)^2\le
 \tfrac12 d_{\rm loc}(Z,A)^2+\tfrac12 d_{\rm loc}(Z,B)^2
 -\tfrac14 d_{\rm loc}(A,B)^2 .
\end{equation}
\end{inputclaim}
\begin{proof}
First take bounded \(Z\) and enlarge \(L\) for it.
Use the clipped flags of Section \ref{metric11}
on \([O(-H),O(H)]\), \(H>6L\), writing
\[
 f_A(t)=(T_t A\cap O(H))+O(-H)
\]
and similarly for the other points. These flags
are full for \(t\le-H-L\), zero in the interval
for \(t>H+L\), and have the quadratic distance
limit of Section \ref{metric11} after division
of squared distances by \(2H\).

The midpoint flag \(Y=\frac12 f_A\boxplus\frac12 f_B\)
agrees with \(f_M(t)\) for \(|t|<H-3L\).
Indeed for \(|u|\le2L\) the two steps at \(t+u,t-u\)
are uncut and their intersections generate \(T_t M\).
For \(|u|>2L\) the later step is contained in
\(O(-t-L)\), already in the term at zero.

Left regularization does not change the result
in the open interval since \(T_t M\) is continuous
in length. To justify the step description for
continuous flags one may round their weights on a
mesh of size \(\delta\). The rounded sums lie
between the sums of intersections at levels shifted
by \(\pm2\delta\), by monotonicity, and converge
in quadratic distance. The same bounds on the
central interval identify the limiting steps.

Both \(Y\) and \(f_M\) lie between \(f_O-L\) and
\(f_O+L\) by order and idempotence of the midpoint.
Their joint weights therefore differ by at most
\(2L\) almost surely: each filtration is bounded
above by the other shifted by \(2L\), which excludes
a larger gap by testing rational thresholds.

At every level the two bounding flags differ by
dimension at most \(2L\). The integrated step
distance between \(Y,f_M\) is consequently at most
\(8L\cdot 2L\), since the two end intervals have
combined width \(8L\). Their squared distance is
at most \(32L^3\). Thus after dividing distances
by \(\sqrt{2H}\) we may replace \(Y\) by \(f_M\).

Apply \eqref{convexflag11} and let \(H\to\infty\)
to prove \eqref{mid194}. Approximation gives it
for every \(Z\).
\end{proof}

Taking \(Z=A,B\) proves the midpoint distances.
For general endpoints approximate them by bounded
ones. Their midpoints are Cauchy: test \eqref{mid194} of Proposition~\ref{res:mid194}
for one approximating pair against the midpoint
of another. The two positive distances on the right
tend to half the limiting endpoint distance by the
triangle inequality, so the right side tends to zero.

Completeness supplies a midpoint satisfying the
same inequality, unique by testing against another
midpoint. Repeated bisection gives the segment,
since successive dyadic distances sum to the
endpoint distance, and completeness extends it
to real parameters. Iterating \eqref{mid194}
gives \eqref{convexflag11} for these segments
by dyadic interpolation of the squared distance
minus its quadratic term.

\paragraph*{\normalfont\itshape The continuous lift.}
For a square-integrable rational filtration \(X\)
use \(C(X)\) of Section \ref{red192}. For another
such \(Y\), \(C(X)+C(Y+t)\le C(X\vee(Y+t))\).
By volumes and \eqref{vol75} this gives
\[
 \lambda(C(X),T_{-t}C(Y))
 \le\int_{\mathbb R}\partial(X(a),Y(a-t))\,da .
\]
Taking \(Y=0\) and also the reversed comparison
gives membership in the local metric space by
\eqref{flagintegral11}. Integrating both orders
for general \(X,Y\) gives
\(d_{\rm loc}(C(X),C(Y))\le D(X,Y)\).
Thus the finite lift of Section \ref{metric11}
extends continuously with precisely the stated join
formula. Renamings preserve the metric by the
directed integral, fix \(O\), and intertwine the
lift by Section \ref{bridge191}. Together with
Sections \ref{red192}--\ref{field193} this supplies
the local spaces and reduction maps.

\paragraph*{\normalfont\itshape The common model.}
We realize the rational and residue systems of Section~\ref{field193} at
the same time.

We record the simultaneous conclusion in the form needed
for the degree and the residue construction.
\begin{lemma}\label{family194}
There exists a rational dimension system of mass one generated
by the flags \(F(x)\) for finite signed partition parameters \(x\).
On this fixed system, for each prime \(l\) there are maps
\[
 S\longmapsto S_l,\qquad S\longmapsto\overline S
\]
satisfying \eqref{bridge191eq}, \eqref{cost192} and \eqref{coldeg11}.
In each arity \(S\mapsto S_l\) preserves inclusion, meets,
direct sums and kernels of integral equations. It commutes with
integral unimodular changes of coordinates. For \(A\le B\le C\)
the nonnegative local lengths satisfy
\[
 [C:A]_l=[C:B]_l+[B:A]_l,\qquad
 [A\vee D:A]_l=[D:A\wedge D]_l .
\]
Simultaneous shifts preserve length. With \(B_a=T_a\mathcal O_l\)
and \(a\ge0\),
\[
 S_l\wedge B_a=T_aS_l,\qquad [S_l:T_aS_l]_l=a\,d(S).
\]
Here \(d(1)=1\) on one coordinate. On finite admissible
expressions there is a single invariant, nonpositive degree
additive on direct sums, satisfying \eqref{deginj11} and
\eqref{degcut11}, with \(\deg0=\deg1=0\). For integral \(g\),
\[
 D(g,S)=\sum_l(\log l)[(gS)_l:gS_l]_l<\infty .
\]

The residue flags over
\(\overline{\mathbb F}_l\) have the rational two-flag
laws, the addition and translation identities and
the power identity \eqref{respower193}. All maps commute with simultaneous reindexing.
\end{lemma}
\begin{proof}
Use the rational and local functions after Section
\ref{all186}. The word limits of Section \ref{finish172},
the alphabet and translation limits of Sections
\ref{finite174}--\ref{signed175}, and the weighted copies
of Section \ref{copies185} are taken before choosing
a test or a prime for the realization.

In particular
the rational function in \eqref{sg74} is the same for
every finite set of primes. Apply Section \ref{rat180}
once to this function. The finite expressions of Section
\ref{degcons11} are dense by construction. Indeed the
full coordinate is \(F(0)(0)\), products can be written
as intersections of coordinate inverse images, and
conversely the operations in that section give all
images and inverse images. Independence for disjoint
supports follows from Sections \ref{signedprod184}
and \ref{all186}.

At a prime \(l\) apply Section \ref{bridge191} to this
rational system. The local comparison of two presentations
uses the entire rational rank function \eqref{rank190}.
Thus even presentations chosen independently of \(l\)
give the same pure group whenever they define the same
rational subspace.

By Section~\ref{pure179},
\[
 d\in\mathbb Z\setminus\{0\},\quad d=l^au,\quad l\nmid u
 \quad\Longrightarrow\quad dA=T_aA .
\]
Thus the residue interval has unit length at every prime.
Reduction
and scalar extension in Sections \ref{red192} and
\ref{field193} give the assertions on flags and matrices.

For the column estimate the weights are chosen as in
Section \ref{shift74} on the fixed matrix support.
The same weights bound every finite partial sum, hence
the prime sum by nonnegativity. Equivariance holds first
on parameters and finite expressions and then on the closures
by the isometries constructed above.

For \(A\le B\le C\) take the nested canonical representatives
of Section~\ref{sep178}. At each cutoff the dimension differences
add. Their increasing limits therefore add even for infinite length.
For exchange, use \eqref{same178} and then \eqref{map178}
for the identity map, obtaining
\[
 [A\vee D:A]_l=\lambda(A+D,A)=\lambda(D,A)
 =\lambda(D,A\cap D)=[D:A\wedge D]_l .
\]
This computes the intersection before taking its length and requires
no commutation of intersection with reduction.
A simultaneous shift translates the cutoff by the same amount.
Purity in Section~\ref{pure179}
gives \(S_l\wedge B_a=T_aS_l\), and \eqref{shift191} gives its
length since the rational rank of \(S_l\) is \(d(S)\).
Apply \eqref{bridge191eq} to the equations for the kernel and
to both \(g\) and \(g^{-1}\) in the unimodular case.

Now apply Section~\ref{degcons11} to \eqref{coldeg11}.
Its construction uses only the generating steps and the integral
identities just obtained. The bounds at the endpoints follow
from \(H(0)=H(1)=0\). For finite admissible \(S\) and integral \(g\),
the graph \(W=\{(gx,x):x\in S\}\) is admissible by the kernel construction.
For the first projection \(P\) the integral kernel identity gives
\[
 W_l=\{(gx,x):x\in S_l\},\qquad
 PW_l=gS_l,\qquad (PW)_l=(gS)_l .
\]
Thus \(D(P,W)=D(g,S)\). Here \(K(W)=S\cap\ker g\), so
\(\deg K(W)\le0\). Applying \eqref{degcut11} gives
\[
 D(P,W)\le\deg(gS)+\deg K(W)-\deg W+r_W\log2 .
\]
Consequently
\[
 0\le D(g,S)\le\deg(gS)-\deg W+r_W\log2<\infty .
\]
In particular \(g=(1\ \ 1)\) on \(X\oplus Y\) gives precisely
the summability in Section~\ref{locallength}.
\end{proof}

The residue space in this lemma is the full scalar
extension. In particular \(\overline S\) is defined for
every rational \(S\), even if its membership in the
smaller system generated by residue steps is unknown.
In the next construction we use that smaller system for
the auxiliary flags and view them in the full one for
comparisons with reductions.

\part{Residue flags and projective geometry}\label{partflags}

\section{Independent digits and projective flags}\label{topic53}
In the residue system of Section~\ref{complete194} we first separate
disjoint supports. Invariant flags and their opposites then associate
projective flags to independent digits.

\subsection{Disjoint supports in the generated residue system}\label{off195}
In this subsection we establish the disjoint support identities in the residue
system constructed in Section~\ref{complete194}.

We address the independence hypotheses of Sections
\ref{forget11} and \ref{stein11}. In each arity of Section
\ref{field193} take the closure of the finite expressions
generated over \(K\) by all steps of the residue
flags. The operations preserve this closure by
contraction and the group acts on it, since it
permutes the generating steps.

This gives a complete
dimension system of mass one. All dimensions and
identities of the generators are unchanged, and
\(K\) has a scalar other than zero and one. We
work inside this generated system for the residue
construction. Its inclusion into the full system
preserves dimensions, matrix operations, metric
limits and filtration sums.

Indeed it preserves
finite expressions and then their limits, including
arbitrary joins by finite approximation in bounded
dimension. No density assertion for the full
reduction space is required.

Use \(C_I,C_A\) as in Section \ref{forget11}, and
write \(C_*\) for the flags fixed by all finite
permutations of configurations. Put
\[
 \mathcal N=\{x:\langle x,p\rangle\le0
                     \text{ for every }p\in C_*\}.
\]
Equivalently \(P_*x=0\) by \eqref{coneineq11}
and expansion of the squared distance. Such flags
are centered by testing both constant weights
\(1,-1\). This condition is closed and invariant
under the group and nonnegative scaling. We do
not assume closure under arbitrary sums.

\paragraph*{\normalfont\itshape A one-sided bound.}
We begin by estimating the pairing of two generators in the residue model
of Section~\ref{complete194}.

Call an expression supported off \(I\) if its atoms
are steps of partition flags on finite blocks disjoint
from \(I\), or full or zero spaces. It is fixed by
permutations off the finite union of its supports.
For \(x\in\mathcal N\cap C_I\) and \(S\) such an
expression in arity \(r\) put
\[
 B_x(S)=\int_{\mathbb R}
 \left(d(S\cap x(t)^r)-dS\,{\bf1}_{t<0}\right)\,dt .
\]
Then \(B_x(S)\le0\). Indeed this is the pairing
of the indicator filtration of \(S\) with the
coordinate product filtration, so
\(|B_x(S)|\le\sqrt{r\,dS}\|x\|\), and it is
superadditive in \(x\) by \eqref{superflag11}
since products respect addition. Take \(N\) disjoint
copies \(x_i\) of \(x\) by swaps of \(I\) with
fresh blocks missing the support of \(S\).

Let \(v_i\) be the iterated sum of the first \(i\) copies, with
\(v_0=0\). The preceding blocks support \(v_{i-1}\). For their
union \(J\), \eqref{forgetcoords11} gives
\[
 P_Jx_i=P_*x_i=0\quad\Longrightarrow\quad
 \langle x_i,v_{i-1}\rangle\le0.
\]
Thus \(\|v_i\|^2\le\|v_{i-1}\|^2+\|x\|^2\le i\|x\|^2\). By invariance
under the swaps and superadditivity,
\[
 N B_x(S)=\sum_{i=1}^N B_{x_i}(S)
 \le B_{v_N}(S)\le\sqrt{r\,dS}\|v_N\|
 \le\sqrt{Nr\,dS}\|x\|.
\]
Divide by \(N\) and let \(N\to\infty\).

If \(B_x(U)=0\) for every individual generating
step off \(I\), then
\begin{equation}\label{zero195}
 B_x(S)=0
\end{equation}
for every such expression and its metric limits.
For a product the values add, and the full and zero
values vanish by centering. For a matrix \(D\)
one has
\[
 B_x(S)\le B_x(S\cap\ker D)+B_x(DS).
\]
At each threshold project \(S\cap x(t)^r\) by \(D\)
and use inclusion of the image in \(DS\cap x(t)^s\).
The constant terms agree by rank-nullity. Thus
vanishing propagates to both terms by the one-sided
bound. Products, kernels and images give all finite
expressions as in Section \ref{detect181}.

For limits, on a bounded interval use contraction
of intersections. On the tails the absolute integrand
is bounded by \(r d(x(t))\) for positive \(t\),
and \(r(1-d(x(t)))\) for negative \(t\). This proves
continuity. If all steps of \(y\) are in this closure,
then \(\langle x,y\rangle=0\): for a finite flag
expand by weight gaps as in Section \ref{metric11}
and use \eqref{zero195}, then truncate and round.

\paragraph*{\normalfont\itshape Generating flags and their indicators.}
Let \(X=F_l(z)\) with \(z\) supported on \(I\).
We have \(X\in\mathcal N\cap C_I\). The support
claim is equivariance. For \(p\in C_*\) take
\(N\) disjoint copies of \(z\). The sum of the
corresponding flags is the flag of the independent
sum and has norm \(\sqrt N\|X\|\) by Sections
\ref{all186} and \ref{red192}.

Superadditivity
gives \(N\langle X,p\rangle\le\sqrt N\|X\|\|p\|\).
This proves the claim. Two generating flags on
disjoint blocks have product joint law by
\eqref{joint182} in the rational system and
\eqref{sum192} after reduction. Therefore
\(B_X(U)=0\) on off-block generating steps, and
\(\langle X,y\rangle=0\) for every \(y\) generated
off \(I\) in the sense of the preceding paragraph.

For a step \(U=X(a)\) let \(e_U={\bf1}_U-dU\)
be its centered indicator filtration. We show
\(e_U\in\mathcal N\). For flags \(y,z'\) generated
off \(I\), their sum is generated there as well.
Thus
\[
 \langle X,y\boxplus z'\rangle
       -\langle X,y\rangle-\langle X,z'\rangle=0 .
\]
Replacing \(X\) in this difference by \({\bf1}_{X(t)}\)
gives a nonnegative function of \(t\) by
\eqref{superflag11}. Its integral from \(-R\) to
\(R\) is the difference for \(X\) clipped to that
interval: the constant term cancels by mean
additivity and the assertion follows by integrating
the threshold indicators in each joint law.

The integrals tend to zero by quadratic convergence.
The function is left continuous by the step distance
and Cauchy--Schwarz, hence vanishes everywhere.
Centering the indicator does not change the difference.
Consequently pairing with \(e_U\) is additive on
these off-block sums.

Take disjoint copies of \(e_U\). Their pairwise
pairings are zero by the product joint law for the
original generating steps. The additivity just
proved makes the pairing of each new copy with
the preceding iterated sum zero. Thus the sum has
norm \(\sqrt N\|e_U\|\) and the invariant test
argument for \(X\) proves \(e_U\in\mathcal N\).
For a generating step \(V\) off \(I\),
\(B_{e_U}(V)=d(U\cap V)-dU\,dV=0\).
Applying \eqref{zero195} gives
\begin{equation}\label{product195}
 d(S\cap U^r)=dS\,dU
\end{equation}
for every \(S\) in the closure of expressions
off \(I\).

\subsection{Independent variables and invariant flags}\label{vars196}
We identify the invariant flags associated to independent variables in
Section~\ref{off195}.

We continue the proof.
All supports in this subsection are in the generated
residue system of Section \ref{off195}.

\paragraph*{\normalfont\itshape Moving an approximant.}
We vary the approximating flag by automorphisms preserving the support in
Section~\ref{off195}.

If \(y\in C_J\) and \(I\cap J=\varnothing\),
every step of \(y\) is in the closure of the
expressions off \(I\). Indeed approximate the step
by a finite expression supported on \(K\). Swap
the coordinates of \(K\cap I\) with fresh ones
of the same respective sizes off \(I,J,K\).

The swap fixes \(y\), preserves the error and moves
the expression off \(I\). This works also for
any invariant subspace of higher arity. In particular
\eqref{product195} holds for these subspaces against
a generating step on \(I\).

\begin{lemma}[Orthogonality on disjoint coordinates]\label{res:off196}
Let \(x\in\mathcal N\cap C_I\) and \(y\in C_J\) with \(I\cap J=\varnothing\). Then
\begin{equation}\label{off196}
 \langle x,y\rangle=0 .
\end{equation}
\end{lemma}
\begin{proof}
For an individual generating step \(U\)
on a block disjoint from \(I\), apply the preceding
argument with the roles reversed to the steps
of \(x\). We get \(d(U\cap x(t))=dU\,d(x(t))\).
Thus
\[
 B_x(U)=dU\int_{\mathbb R}
 (d(x(t))-\mathbf1_{t\le0})\,dt=dU\,\operatorname{av}(x)=0.
\]
Every step of \(y\) is a limit of expressions off \(I\), so
\eqref{zero195} gives \(B_x(y(a))=0\) for all \(a\).
Integrate first over bounded intervals and pass to the limit
in second moment to obtain \eqref{off196}.
\end{proof}

In particular for every finitely supported
\(x\in\mathcal N\) the pairing with every global
invariant vanishes, by taking \(J=\varnothing\).

\paragraph*{\normalfont\itshape Realizing a product of laws.}
We realize independent variables in the residue model of
Section~\ref{complete194} with their prescribed joint law.

Suppose \(A,B\) are independent local variables.
On their common finite support the probabilities
of each have finite denominators. Choose two fresh
coordinates of sizes multiples of the respective
denominators. Realize \(A',B'\) separately on these
coordinates by allocating the corresponding counts
to each value. On the enlarged finite block,
\[
 \#\{A=a,B=b\}=\#\{A'=a,B'=b\}
\]
for all \(a,b\), since the joint laws are products.
A bijection on each fiber gives a single permutation
carrying the first pair to the second. A flag fixed
by the stabilizer of \(A\) moves into the cone
of the first coordinate and similarly for \(B\).

The condition \(\mathcal N\) is unchanged. Thus
\eqref{off196} proves \eqref{orthcore11} for
\(x\in C_A\cap\mathcal N,\ y\in C_B\).
For a uniform digit \(e\) independent of \(A\),
its entropy flag \(T(e)=F_l([\ker e])\) moves
to a generating flag on the corresponding fresh
coordinate. Apply \eqref{product195} to each step
of \(y\in C_A\) on the other coordinate and undo
the permutation.

This proves \eqref{prodstep11}.
The same construction works for finitely many
jointly independent variables by a product of
fresh alphabets and simultaneous matching.

In particular \(T(A)\) depends only on the partition
of \(A\), and for an independent tuple its entropy
flag is the sum of the single entropy flags, by
applying independent addition after this matching.
Its squared norm is \(H(A)\) by \eqref{gram156}.
If \(B\) is determined by \(A\), their entropy
partitions are comparable and
\[
 \langle T(A),T(B)\rangle=H(B),\qquad
 D(T(A),T(B))^2=H(A)-H(B).
\]
In general the joint variable gives the intermediate
point with the two conditional entropy bounds as
in Section \ref{pull173}. We shall use the same
orthogonality argument for the digit weight functions after
proving their membership in \(\mathcal N\).

\subsection{Entropy opposites on invariant cones}\label{opp197}
We construct opposites on the invariant cones of Section~\ref{vars196} and
compute their pairings.

We verify the entropy assertions of Section \ref{cof11}. Continue to work in the
generated residue system. For a coordinate block
\(I\) let \(T_I\) be its entropy flag and \(T_I^-\)
the flag for the signed index on \(I\) whose partition
is discrete up to and including \(-1\) and trivial
thereafter.

On the ambient product this retains
the complementary coordinates for \(-1<t\le0\).
Its weight function is \(-1\) on the entropy interval
of \(I\). Translating by one gives the trivial
index, so
\[
 T_I\boxplus T_I^-=0
\]
by the lift law. Both belong to \(C_I\cap\mathcal N\).
For disjoint \(I,J\) their positive flags add to
\(T_{I\cup J}\) and their negative flags to
\(T_{I\cup J}^-\) by independent addition.
Write \(\mathcal S_I\) for the cone split by
this opposite pair, meaning that every step
is preserved by all its cut projections.

\paragraph*{\normalfont\itshape Subspaces and projections.}
In the dimension system a map is represented by
its graph, with first projection full and vertical
kernel zero. These conditions are closed by the
dimension contractions. For maps \(A,B\) on the
same full domain, the intersection of graphs
projects bijectively onto \(\ker(A-B)\). Hence
the graph distance is twice the rank of \(A-B\).
This proves rank completeness for the maps used
in Section \ref{gausssplit11}.

Graph composition
and addition use products, intersections with
matrix equations and projection, so remain in the
system. In particular a decomposition into two
complementary subspaces gives a projection via
the graph of \((s+t)\mapsto s\). A subspace is
stable under that projection exactly when it is
the sum of its intersections with the two parts.

This criterion is closed in dimension distance,
and is preserved by sums and intersections.
Coordinatewise copies of the projection commute
with scalar matrices, so preservation persists
under matrix images and inverse images as well.
This also shows that the split flags form a closed
cone, using the step formulas for addition and
closure under limits.

For the latter, quadratic
convergence gives step convergence along a
subsequence almost everywhere by the integrated
step bound, then take left limits.

For \(x\) supported on \(I\) the entropy weight functions
of the two opposite indices are \(1,-1\), and both
are comparable with \(x\). Their pairings with
\(F_l(x)\) sum to zero by \eqref{gram156} and
Section \ref{red192}. For \(x\) supported off
\(I\) each pairing vanishes.

In both cases
\eqref{opp11} proves splitting. Thus all steps
generated on \(I\), and separately all those
generated off \(I\), split by the preceding
closure argument. In particular \(C_J\subset
\mathcal S_I\) for disjoint \(J\) by Section
\ref{vars196}. The two pairs for \(I,J\) commute:
each cut of one preserves both complementary
parts of every cut of the other.

The strictly
open complementary step is obtained as a limit
of ordinary steps. Their sums are split at both
pairs.

\paragraph*{\normalfont\itshape Removing the auxiliary support.}
We project away the extra coordinates used to realize independence in
Section~\ref{vars196}.

Let \(y\in C_I\). For every \(\epsilon>0\) we can
find a flag \(z\) generated on \(I\cup D\), with
\(D\) finite disjoint from \(I\), and
\(D_2(y,z)<\epsilon\). Indeed first clip and round
\(y\) to finitely many levels. Approximate the
finitely many nontrivial steps by expressions
and restore nesting by taking for each level the
sum of the approximants at that and higher levels.

Each error is bounded by the sum of the individual
errors since the original steps are nested. The
integrated step bound for bounded weights then
gives arbitrarily small quadratic error. Take the
union of the supports and adjoin \(I\).

Write \(P_J\) here for metric projection onto
\(\mathcal S_J\), which exists by Section \ref{forget11}.

\begin{lemma}[Projection with a redundant splitting condition]\label{res:remove197}
For the disjoint blocks \(I,D\) above,
\begin{equation}\label{remove197}
 P_I y=P_{I\cup D} y\quad\text{whenever }y\in\mathcal S_D.
\end{equation}
\end{lemma}
\begin{proof}
First \(v=P_{I\cup D} y\) is still split at \(D\). For any cut projection \(P\)
of the pair on \(D\), choose \(\alpha\in K\setminus
\{0,1\}\). The automorphism
\(1+(\alpha-1)P\) has inverse
\(1+(\alpha^{-1}-1)P\). It acts isometrically on
subspaces and flags by rank-nullity. It fixes \(y\)
and preserves \(\mathcal S_{I\cup D}\) since the two
flags for \(I\cup D\) are split at \(D\).

Uniqueness
of projection makes it fix \(v\). Subtracting the
identity and dividing by \(\alpha-1\) shows that
each step of \(v\) is stable under \(P\). This holds
for every cut. Replacing \(I\cup D\) by \(I\) shows
that \(P_I y\) is also split at \(D\).

Finally the two commuting pairs for \(I\cup D,D\)
give
\[
 T_I=T_{I\cup D}\boxplus T_D^-,
 \qquad T_I^-=T_{I\cup D}^-\boxplus T_D .
\]
Indeed on joint bands addition of an opposite
subtracts the corresponding weight, as in
\eqref{shiftopp11}. For finite band approximations
the identities are ordinary addition and cancellation
on each component. The approximations converge
in quadratic distance by truncation and rounding.
For any flag \(u\) put
\[
 \sigma_J(u)=-\langle u,T_J\rangle-\langle u,T_J^-\rangle .
\]
This is nonnegative by \eqref{superflag11} and opposition.
It vanishes exactly on \(\mathcal S_J\) by the integral
of splitting deficits in \eqref{opp11}. Superadditivity
applied to the original sums and to the two cancellations
just proved gives
\[
 \sigma_{I\cup D}(u)\le\sigma_I(u)+\sigma_D(u),\qquad
 \sigma_I(u)\le\sigma_{I\cup D}(u)+\sigma_D(u).
\]
In particular on \(\mathcal S_D\) the two deficits agree,
and
\[
 \mathcal S_I\cap\mathcal S_D
 =\mathcal S_{I\cup D}\cap\mathcal S_D .
\]
Both nearest points belong to this intersection and each
minimizes the distance there. Uniqueness proves \eqref{remove197}.
\end{proof}
For the original \(y\in C_I\) we have
\(y\in\mathcal S_D\) by disjointness and
\(z\in\mathcal S_{I\cup D}\) by generation. Lemma~\ref{res:remove197} gives
\[
 D_2(y,P_Iy)=D_2(y,P_{I\cup D}y)\le D_2(y,z)<\epsilon .
\]
Letting \(\epsilon\downarrow0\) proves \(C_I\subset\mathcal S_I\).
This argument does not identify \(C_I\) with the
smaller stabilizer cone \(C_{\Omega_I}\).

\subsection{From independent digits to projective flags}\label{lines198}
By applying the residue construction of Section~\ref{opp197} to independent
digits, we obtain projective flags.

Fix an injection of \(\mathbb N\) into the digit coordinates
of the residue model at \(p\), and denote the selected
independent uniform letters by \(X_i\in\F_p\). Put
\[
 V=\bigoplus_{i\ge0}\F_p e_i,\quad
 V^\circ=\bigoplus_{i\ge0}\F_p e_i^*,\quad
 X(d)=\sum_i d_i X_i,\qquad G=\bigcup_n{\rm GL}_n(\F_p).
\]
We use the upper left inclusions with identity on the
remaining coordinates. A linear automorphism fixing all
but finitely many \(e_i\) belongs to this union, by
enlarging the exceptional set to contain the supports
of its images. Substitution on the letters acts on
functions by \(X(d)\mapsto X(gd)\).

Indeed on samples
the change giving this pullback is \(X\mapsto g^{\rm t}X\)
on the finite block. It is a bijection preserving uniform
measure. Composition of the pullbacks gives a left action.
Use the induced isometries on the dimension system.

For \(W\subset V\) finite dimensional write \(T(W)\)
for the entropy flag of the tuple of forms belonging to
a basis of \(W\). Its partition is independent of the
choice of basis. A basis of \(W\) extends to one of
a finite coordinate space containing it, and hence
its entries give independent uniform letters. In
particular
\[
 T(W\oplus W')=T(W)\boxplus T(W'),\qquad
 \|T(W)\|^2=(\dim W)\log p .
\]
The first formula follows by change of coordinates from
the disjoint block identity. For \(0\ne d\in V\),
\(0\ne\phi\in V^\circ\), define
\begin{equation}\label{hyp198}
 F(d)=T(\F_p d),\qquad
 H(\phi)=T(V_I\cap\ker\phi)\boxplus T_I^- ,
 \qquad V_I=\bigoplus_{i\in I}\F_p e_i ,
\end{equation}
where \(I\) contains the support of \(\phi\), and \(T_I^-\)
uses the selected letters in \(I\). This is the
construction. On adjoining a disjoint \(J\)
the first term acquires \(T_J\) and the second \(T_J^-\).
Both old terms split at this pair by Section \ref{opp197}.

On each joint band the added weights cancel. Comparing
two choices with their union proves independence of \(I\).
Also \(T_I^-\) is unchanged by any linear substitution
within \(I\), since the only intermediate partition
remembers exactly the complementary letters. Taking
\(I\) large enough to contain the block of \(g\) gives
\[
 gF(d)=F(gd),\qquad gH(\phi)=H(\phi g^{-1}).
\]
Both assignments are invariant under nonzero scalar
multiplication of the argument.

\paragraph*{\normalfont\itshape The axioms used below.}
Write \(f_i=F(e_i)\), \(h_i=H(e_i^*)\). By the singleton case of
\eqref{hyp198} (Section~\ref{lines198}), \(f_i=T_{\{i\}}\),
\(h_i=T_{\{i\}}^-\).

They are centered opposites and every pairing between
different indices vanishes by independence. Moreover
\begin{align}
 F(e_0+e_1)\boxplus f_1&=f_0\boxplus f_1,\nonumber\\
 H(e_0^*+e_1^*)\boxplus h_1&=h_0\boxplus h_1 .
 \label{shear198}
\end{align}
Indeed the right sides are \(T_{\{0,1\}}\) and
\(T_{\{0,1\}}^-\), respectively. The first is invariant
under every basis change of the plane, the second under
every dual basis change. Apply the respective shear
fixing the second member of each basis.

In what follows a line system means any equivariant
projectively invariant pair \(F,H\) with \(f_0\)
centered, \(f_0,h_0\) opposite, zero cross pairings at
distinct indices and \eqref{shear198}.
We allow zero norm. For \(\phi d\ne0\) one can normalize
\(\phi d=1\), then complete \(d\) by a basis of
\(\ker\phi\) in a common finite block.

Thus \(F(d),H(\phi)\)
are opposite. For \(\phi d=0\) put \(d\) second in such
a basis with first vector mapping to one. This gives
zero pairing. Similarly any two independent lines or
two independent dual lines have zero pairing. In
particular all the coordinate pairs commute by
\eqref{opp11}. These consequences use only the axioms.

\section{The centered plane and extremal increments}\label{topic54}
The projective flags of Section~\ref{lines198} must be compatible with
subtraction. We test three directions in a plane and recover the constant
weight from orthogonal increments.

\subsection{Compatible systems and the centered plane}\label{plane199}
We put the compatible flags of Section~\ref{lines198} in a common centered
plane.

We give the operations and the
positivity argument. Use letters \(A,B,D\)
for systems on the same dimension space with the same
\(G\)-action. Call \(A,B\) compatible if the four flags
\(f_0^A,h_0^A,f_1^A,h_1^A\) split at the pair
\(f_0^B,h_0^B\). Equivalently in any finite coordinate
basis, completed by the unchanged tail, all cut projections
of the coordinate pairs of \(A\) commute with those of
\(B\).

Indeed a projection preserving both summands of a
decomposition commutes with its projection. Apply this
to the upper steps and the limits giving complementary
lower steps, then transport by permutations and changes
of basis. This proves symmetry, and Section \ref{lines198}
gives self-compatibility.

We use the same convention for
a family, requiring compatibility of every two members.

\subsubsection{Mixed pairings}\label{sub199part1}
We compute the cross terms between the flags of Section~\ref{lines198}
before centering.

Put \([A,B]=\langle f_0^A,f_0^B\rangle\).
For \(x=f,h\), choose \(y=f_0^B\) or \(h_0^B\).
Permutations fixing zero and superadditivity give
\[
 n\langle x_1^A,y\rangle
 \le\left\langle\mathop{\boxplus}_{i=1}^n x_i^A,y\right\rangle
 \le \sqrt n\,\|f_0^A\|\|y\| .
\]
The last bound follows by summing squares on the joint
bands, since the \(n\) cross-index families are orthogonal.
Thus each mixed pairing at distinct indices is nonpositive,
even before assuming compatibility. With compatibility,
the two choices of \(y\) give opposite numbers, hence
both vanish. At equal indices changing either \(f\) to
\(h\) reverses the sign. Consequently, writing
\(\epsilon_f=1,\epsilon_h=-1\),
\begin{equation}\label{gram199}
 \langle x_i^A,y_j^B\rangle
 =\mathbf1_{i=j}\epsilon_x\epsilon_y[A,B],
 \qquad x,y\in\{f,h\}.
\end{equation}
All linear calculations here with commuting pairs can be
made first with finitely many cuts of each pair, on the
images of products of the commuting band projections.
Approximating the weights by clipped meshes gives the
formulas for the flags themselves by quadratic convergence.
In particular the square of a linear combination of the
coordinate weights is nonnegative after integration,
so the bracket on any compatible family is a Gram matrix.

\subsubsection{Removing the plane average}\label{sub199part2}
We subtract the invariant part of the plane of Section~\ref{lines198} from
each of the flags.

For \(s\in\mathbb P^1(\F_p)\) take
\[
 (d_s,\phi_s)=(e_0+s e_1,s e_0^*-e_1^*)\quad(s\ne\infty),
 \qquad (d_\infty,\phi_\infty)=(e_1,e_0^*).
\]
Write
\[
 V_A=f_0^A\boxplus f_1^A,\quad
 V_A^-=h_0^A\boxplus h_1^A,\quad
 z_A(s)=\tfrac12\big(F_A(d_s)\boxplus H_A(\phi_s)\big).
\]
Both plane sums are basis independent within the plane.
In fact swapping and rescaling generators and adding a
multiple of one to the other suffice by elimination.
The last operation follows by rescaling \eqref{shear198}.
The same argument works in the dual basis.

For distinct
\(s,t\) the dual basis to \(d_s,d_t\) is proportional
entrywise to \(\phi_t,\phi_s\). On this decomposition
\(V_A,V_A^-\) have weights \(a_s+a_t,-a_s-a_t\),
where \(a_s,a_t\) are the two line weights. The weights
of \(z_A(s),z_A(t)\) are
\((a_s-a_t)/2,(a_t-a_s)/2\). In particular these last
flags are opposite, and
\begin{align}
 F_A(d_s)&=z_A(s)\boxplus\tfrac12 V_A,\qquad
 H_A(\phi_s)=z_A(s)\boxplus\tfrac12 V_A^-,\nonumber\\
 \langle z_A(s),z_B(t)\rangle
 &=\tfrac12(2\mathbf1_{s=t}-1)[A,B],
 \qquad \langle z_A(s),V_B^{\pm}\rangle=0 .
 \label{center199}
\end{align}
Here \(V_B^+=V_B\), and for equal indices in the
pairing choose any other direction as second basis
member. These formulas follow by expanding
\eqref{gram199}. The centered flag at \(s\) splits at
the plane pair of \(B\) and at \(z_B(s),z_B(t)\) for
every \(t\ne s\). To see that \([A,B]\ge0\), choose
three different directions \(s,t,u\), possible also
at \(p=2\). Then
\[
 -[A,B]=\langle z_A(s),z_B(t)\rangle+
 \langle z_A(s),z_B(u)\rangle\le0
\]
by superadditivity and opposition.

\paragraph*{\normalfont\itshape Sums and differences.}
For compatible \(A,D\), adding their flags pointwise gives a system
\(B=A+D\). Indeed the coordinate sums are centered opposite pairs,
\eqref{gram199} (Section~\ref{sub199part1}) gives the required zeros and the
sum on any plane basis is \(V_A\boxplus V_D\), with the analogous dual
formula.

This proves the two shear relations. Equivariance follows
by transporting steps. Scaling both assignments by the
same nonnegative real also gives a system. These operations
preserve compatibility with a third common compatible
system, by joint bands. We identify systems agreeing on
\(f_0,h_0\), since those entries determine all flags by
transport. Write \(A\preceq B\) if \(B=A+D\) in this
sense. Then
\[
 f_i^D=f_i^B\boxplus h_i^A,\quad
 h_i^D=h_i^B\boxplus f_i^A,\qquad
 z_B(s)=z_A(s)\boxplus z_D(s).
\]
Thus the difference is unique and compatible with any
system compatible with both endpoints. For pairwise
compatible \(A,B,C\) with \(A\preceq B\preceq C\)
the two successive differences are compatible by these
same formulas, so their sum establishes \(A\preceq C\).
Also \([A,C]\le[B,C]\) if \(A\preceq B\) and \(C\)
is compatible with both, by positivity for \(D,C\).

\paragraph{Limits of compatible systems.}
For a pairwise compatible sequence \(A_n\), \eqref{gram199}
gives
\[
 \operatorname{dist}(h_0^{A_n},h_0^{A_m})^2
 = [A_n,A_n]+[A_m,A_m]-2[A_n,A_m]
 =\operatorname{dist}(f_0^{A_n},f_0^{A_m})^2.
\]
Thus the Cauchy condition on the \(f_0\)'s suffices.
By Section \ref{metric11} both entries converge. For every
nonzero \(v\) and every nonzero finitely supported covector
\(\phi\), transport the respective limits by fixed changes
of basis carrying \(e_0\) to \(v\) and \(e_0^*\) to \(\phi\)
in the two actions.

These choices are independent of \(n\).
Two choices give the same flag since they agree at each
\(n\) and the actions are isometries. Equivariance and
invariance under nonzero scalars follow by passage to the
limit. Means, opposition, the zero pairings and both shear
identities pass to the limit by continuity of pairing and
addition. This gives a system \(A\).

To check compatibility with any fixed common compatible \(W\),
pass to the limit in
\[
 \langle x_i^{A_n},f_0^W\rangle+
 \langle x_i^{A_n},h_0^W\rangle=0
 \qquad(x=f,h,\ i=0,1).
\]
Equation \eqref{opp11} gives each required splitting. Applying
this first with one index fixed and then to its limit preserves
compatibility between two limiting families whenever every
cross pair is compatible.

In particular, suppose \(A_n\preceq B_n\), with all terms
in one compatible family and limits \(A,B\) as above.
The differences \(D_n=B_n-A_n\) are pairwise compatible
by the difference formulas, applied first against each
endpoint and then against each difference. Moreover
\[
 \operatorname{dist}(f_0^{D_n},f_0^{D_m})
 \le \operatorname{dist}(f_0^{B_n},f_0^{B_m})
 +\operatorname{dist}(h_0^{A_n},h_0^{A_m})
\]
by contraction in each variable. Thus \(D_n\) has a limit
\(D\) compatible with \(A\), and passage to the limit at
both entries gives \(B=A+D\). This is the closure used
in Section \ref{inc201}.

Finally for independent \(u,v\) and \(A\preceq B\),
\begin{equation}\label{mix199}
 F_A(u+v)\boxplus F_B(v)=F_A(u)\boxplus F_B(v).
\end{equation}
In the basis starting with \(u+v,v\) the left side
is the sum of the plane flag of \(A\) and \(F_D(v)\).
Change to \(u,v\) and recombine. This proves the
unequal-weight shear in \eqref{line68} whenever the
weight functions admit compatible addition.

\subsection{A three-direction test for subtraction}\label{order200}
We give a three-direction criterion for the subtraction in
Section~\ref{theta58}, using the plane of Section~\ref{plane199}.

For three distinct directions \(s,t,u\) set
\[
 L(A,B;Y)=-\langle z_Y(u),z_A(s)\boxplus z_B(t)\rangle .
\]
This does not depend on the ordered triple. Indeed any
two of the directions give a basis, and rescaling those
vectors makes the third their sum. Apply equivariance,
using that the corresponding dual lines are the
annihilators in the plane. In particular \(L\) is
symmetric in \(A,B\).

\begin{lemma}\label{sub200}
For compatible \(A,B\),
\[
 B\preceq A\quad\Longleftrightarrow\quad
 L(A,B;B)\le ([A,B]-[B,B])/2 .
\]
\end{lemma}
\begin{proof}
If \(A=B+D\), use the basis \(s,t\). Cancellation
of the opposite \(B\)-weights gives
\(z_A(s)\boxplus z_B(t)=z_D(s)\), proving equality
by \eqref{center199}. Conversely put
\(w_t=z_A(s)\boxplus z_B(t)\). In the same basis
\[
 w_t\boxplus z_B(s)=z_A(s),\qquad
 \langle w_t,z_B(s)\rangle=([A,B]-[B,B])/2.
\]
The assumed inequality and opposition give, respectively,
\[
 0\le\langle w_t,z_B(s)\rangle+\langle w_t,z_B(u)\rangle\le0 .
\]
Thus \(w_t\) splits at the opposite pair \(z_B(s),z_B(u)\).
On their common grading the two opposite weights cancel, giving
\[
 w_u=z_A(s)\boxplus z_B(u)
 =(w_t\boxplus z_B(s))\boxplus z_B(u)=w_t .
\]

Add the common plane weights \(V_A/2,V_B^-/2\) to this
identity. Each side may be evaluated in its own basis
\(s,t\) or \(s,u\) by \eqref{center199}. We obtain
\[
 F_A(d_s)\boxplus H_B(\phi_t)
 =F_A(d_s)\boxplus H_B(\phi_u).
\]
Adding instead \(V_A^-/2,V_B/2\) gives the same equality
with \(F_A(d_s),H_B(\phi_t),H_B(\phi_u)\) replaced
by \(H_A(\phi_s),F_B(d_t),F_B(d_u)\), respectively.

For any fixed \(d\ne0\) and \(\phi d=1\) set
\(F_D(d)=F_A(d)\boxplus H_B(\phi)\). For another
choice \(\psi d=1\) different from \(\phi\), the two
functionals are independent. In a common finite block
choose \(v\) with \((\phi v,\psi v)=(0,1)\). The
plane \(d,v\) is complementary to their common kernel,
and both forms annihilate the remaining basis vectors.

The preceding equality on this plane proves independence
of the choice. Dually put
\(H_D(\phi)=H_A(\phi)\boxplus F_B(d)\) for \(\phi d=1\).
For distinct choices \(d,d'\) their plane meets
\(\ker\phi\) in the line spanned by \(d-d'\). Complete
this line to a basis of the kernel and use the second
equality with this line as \(s\).

This proves independence
also on the dual side. The normalizations show projective
invariance, and transporting a normalized pair gives
equivariance.

In every coordinate basis the resulting pairs have
weights \(a_i-b_i,b_i-a_i\) on the joint bands.
They are centered opposites, compatible with \(B\),
and satisfy the zero pairings by \eqref{gram199}.
Their plane sums are \(V_A\boxplus V_B^-\) and
\(V_A^-\boxplus V_B\), hence invariant under the
two shears. Thus \(D\) is a system and \(B+D=A\).
\end{proof}

For later use, superadditivity of flag pairing gives
\begin{align*}
 L(A,B;Y_1+Y_2)&\le L(A,B;Y_1)+L(A,B;Y_2),\\
 L(A_1+A_2,B_1+B_2;Y)&\le
 L(A_1,B_1;Y)+L(A_2,B_2;Y).
\end{align*}
In the second line require the four summands mutually
compatible, so that regrouping on \(s,t\) is legitimate.
Adding a common compatible summand to \(A,B\) leaves
\(L\) unchanged by cancellation.

\begin{lemma}[Cancellation of a common summand]\label{res:err200}
For \(C\preceq A,B\) in a compatible family also containing
\(Y\),
\begin{equation}\label{err200}
 L(A,B;Y)-\tfrac12([A,Y]-[B,Y])\le [B-C,Y].
\end{equation}
\end{lemma}
\begin{proof}
Put \(U=A-C\), \(V=B-C\). By cancellation, subadditivity and \eqref{center199},
\begin{align*}
 L(A,B;Y)&=L(U,V;Y)\le L(U,0;Y)+L(0,V;Y)\\
 &=\tfrac12([U,Y]+[V,Y])\\
 &=\tfrac12([A,Y]-[B,Y])+[B-C,Y].
\end{align*}
\end{proof}

\subsection{Orthogonal increments of extremal systems}\label{inc201}
We identify orthogonal increments in the extremal systems of
Section~\ref{plane199}.

Use the interpolation of Section \ref{jets11} and the
subsequent projective construction, with nodes
\(N=\mathbb P^1(\F_p)\subset\mathbb P^1(K)\). Put
\[
 |A|=[A,A]^{1/2},\qquad
 S(A)=\|\mathcal I_\infty((z_A(v))_{v\in N})\|.
\]
Call \(A\) extremal if \(S(A)=(p-1)|A|/\sqrt2\).
To separate the measure argument from the interpolation
argument, we specify exactly which properties of
extremality are used here.
\begin{enumerate}
\item Extremality is preserved by multiplying or dividing
by \(p\), by sums of orthogonal compatible extremal
systems and by taking either summand of an orthogonal
compatible sum which is extremal.
\item For compatible extremal \(P,R\),
\begin{equation}\label{ext201}
 (p+1)[P,R]\le p[P,P]+[R,R].
\end{equation}
\end{enumerate}
The second inequality
follows already from
\[
 S(P)\le D_2((p+1)z_P(\infty),2z_R(\infty)).
\]
Indeed square this bound, use \eqref{center199} and
subtract \((p-1)^2[P,P]/2\). The distance bound in
turn follows from contraction in each node and
\(S(2R/(p+1))=0\), since the distances between the
corresponding inputs at all \(p+1\) nodes are equal
by equivariance. The vanishing and the extremality
properties are separate interpolation obligations.

Suppose that a system \(X\) has a dense set
\(\Lambda\subset(0,\infty)\) of parameters with
extremal systems \(P_t\), all compatible together
with \(X\), satisfying
\begin{align}
 tX&\preceq P_t\preceq ptX,\nonumber\\
 P_s&\preceq P_t\preceq pP_s
 \qquad(s,t\in\Lambda,\ s<t<ps).
 \label{sand201}
\end{align}
We derive the weight function model from these
hypotheses.

Choose \(a\in\Lambda\cap(1,p)\), put \(b=pa\),
\(P=P_a\), and take on a dense set of real parameters
\[
 Q_t=\begin{cases}
 P&t\le a,\\
 P_t&a<t<b,\ t\in\Lambda,\\
 pP&t\ge b .
 \end{cases}
\]
Then \(P\preceq Q_s\preceq Q_t\preceq pP\) for
\(s\le t\) there. For two interior parameters use
\(t<b<ps\). The comparisons with the endpoints
follow by taking \(s=a\) in \eqref{sand201}.
Set \(E_t=(Q_t-P)/(p-1)\). By Section \ref{plane199}
these are compatible increasing systems from zero
to \(P\). For \(R=Q_s\), put \(D=R-P\). Expanding
\eqref{ext201} yields
\[
 0\le [D,pP-R]=(p-1)[D,P]-[D,D]\le0.
\]
Thus \(0\le[D,Q_t-R]\le[D,pP-R]=0\), which gives
\begin{equation}\label{incgram201}
 [E_s,E_t]=[E_s,E_s]\quad(s\le t),\qquad
 |E_t-E_s|^2=|E_t|^2-|E_s|^2.
\end{equation}

\paragraph*{\normalfont\itshape Right limits and integration.}
For any real \(s\) approach from above within the dense set. The scalar
function \(|E_t|^2\) is increasing and bounded. By \eqref{incgram201}
(Section~\ref{inc201}) the coordinate flags at zero, both positive and
opposite, are Cauchy since their squared distances equal the scalar
increments.

Their limits are independent of the
sequence by interlacing. Replace \(E_s\) everywhere
by this right limit and \(Q_s\) by \(P+(p-1)E_s\).
All order and compatibility relations for increasing
parameters persist, as does \eqref{incgram201}.

\begin{lemma}[Order bounds for the increasing family]\label{res:range201}
The family \(Q_t\) satisfies
\begin{equation}\label{range201}
 tX\preceq Q_t\quad(0\le t\le b),\qquad
 Q_t\preceq ptX\quad(a\le t\le b).
\end{equation}
\end{lemma}
\begin{proof}
For \(0\le t<a\), \(tX\preceq aX\preceq P=Q_t\).
For \(a\le t<b\) choose \(s_j\in\Lambda\cap(a,b)\) decreasing to \(t\).
By \eqref{sand201} and closedness of the order,
\[
 s_jX\preceq P_{s_j}\preceq ps_jX
 \quad\Longrightarrow\quad tX\preceq Q_t\preceq ptX .
\]
This uses the right limit at \(a\), which may differ from \(P\).
At \(b=pa\) we have \(bX\preceq pP=Q_b\preceq pbX\).
\end{proof}

The increasing right-continuous function \(t\mapsto |E_t|^2\)
defines a Lebesgue--Stieltjes measure~\cite[Theorem~1.16]{Folland}
by \(\nu((s,t])=|E_t|^2-|E_s|^2\). It is supported on
\([a,b]\), has mass \(|P|^2\), and includes any jumps
at the endpoints. Assign \(\mathbf1_{(s,t]}\) the
system \(E_t-E_s\), with \(E_{-\infty}=0\),
\(E_{\infty}=P\). For nonnegative interval step
functions define \(J\) by summing these assignments
with the indicated coefficients. Refining an interval
telescopes by cancellation, so common refinement and
\eqref{incgram201} give
\[
 [J(f),J(g)]=\int fg\,d\nu,\qquad
 J(f+g)=J(f)+J(g),\qquad J(cf)=cJ(f)\quad(c\ge0).
\]
The systems are mutually compatible and compatible
with \(X\). The coordinate distances for \(f,g\)
are exactly \(\|f-g\|_{L^2(\nu)}\). Nonnegative interval
step functions are dense in the nonnegative cone of
this space. Indeed the sets approximable in measure
by finite unions of these intervals are closed under
complements and finite unions and, by truncating an
increasing union using finiteness, under countable
unions.

They contain the Borel sets. Approximate
nonnegative simple functions and then use clipping
and rounding. Completeness and the closed relations
in Section \ref{plane199} extend all formulas to
this cone, identifying functions equal almost
everywhere. In particular
\[
 J(1)=P,\qquad Q_t=J(q_t),\qquad
 q_t(x)=1+(p-1)\mathbf1_{x\le t}.
\]
For any Borel set \(U\), \(J(\mathbf1_U)\) is
extremal since it and its complementary piece are
orthogonal summands of \(P\).

\subsection{Recovering the unit weight function}\label{unit202}
We recover the constant weight function from the increments of
Section~\ref{inc201}.

We prove \(X=J(x\mapsto1/x)\) under the hypotheses
of Section \ref{inc201}. This identification needs an order argument since the Gram
formula for \(J\) alone does not show that \(X\)
lies in its image. Write \(r(x)=1/x\) on \([a,b]\)
and \(B=J(r)\).

For \(a\le t\le b\), let \(C_t=Q_t/(pt)\).
By \eqref{range201} of Lemma~\ref{res:range201}, \(C_t\preceq X\), and
\(C_t\preceq B\) because
\[
 \frac{q_t(x)}{pt}
 =\begin{cases}1/t&x\le t,\\1/(pt)&x>t\end{cases}
 \le 1/x\qquad(a\le x\le b=pa).
\]
For a nonnegative bounded \(\psi\) supported on
\((t-\delta,t]\cap[a,b]\), apply \eqref{err200} of Lemma~\ref{res:err200}
to \(Y=J(\psi)\) to obtain
\begin{align*}
 L(X,B;Y)-\tfrac12([X,Y]-[B,Y])
 &\le [B-C_t,Y]\\
 &=\int(1/x-1/t)\psi(x)\,d\nu(x)
 \le \frac{\delta}{a^2}\int\psi\,d\nu .
\end{align*}
Partition \([a,b]\) into intervals of this form
of lengths at most \(\delta\), taking the first
left endpoint strictly below \(a\) and the last
right endpoint equal to \(b\). For instance divide
backwards from \(b\) in steps of \(\delta\), including
a final interval ending at \(a\) if the division hits
\(a\).

Use the restrictions of \(r\) as \(\psi\).
The left side is subadditive in \(Y\), so summing
bounds it for \(Y=B\) by
\(\delta a^{-2}\int r\,d\nu\). Letting \(\delta\)
tend to zero proves \(B\preceq X\) by
Lemma \ref{sub200}.

To exclude a remainder write \(X=B+D\).
On each of the same intervals take
\(0<\delta<a/2\). Using \((t-\delta)X\preceq
Q_{t-\delta}\) and \(q_{t-\delta}=1\) on the interval
gives
\[
 [D,J(\psi)]\le
 \int\left(\frac1{t-\delta}-\frac1x\right)\psi(x)\,d\nu(x)
 \le\frac{2\delta}{a^2}\int\psi\,d\nu .
\]
Take interval indicators and sum. This yields
\([D,P]=0\) in the limit by positivity. Since
\(aX\preceq P\), and \(D\) is compatible with \(P\)
by subtraction,
\[
 0\le a[D,D]\le a[D,X]\le[D,P]=0.
\]
Thus the two coordinate flags of \(D\) have zero
norm, as required.

\paragraph*{\normalfont\itshape The interval of weight functions.}
We determine the full interval of functions obtained from the orthogonal
increments of Section~\ref{inc201}.

Put
\[
 \rho(x)=
 \begin{cases}x&x<p,\\x/p&x\ge p,\end{cases}
 \qquad m=\rho_*(x^{-2}\nu),\qquad
 X_\gamma=J\big(x\mapsto\gamma(\rho(x))/x\big).
\]
Here \(1<a<p\) ensures \(\rho([a,b])\subset[1,p)\).
The two endpoints may have the same image, and the
pushforward adds their masses. For nonnegative bounded
Borel weight functions on \([1,p)\) we have
\begin{align}
 X_1&=X,\qquad X_0=0,\qquad
 X_{\gamma+\psi}=X_\gamma+X_\psi,\qquad
 X_{c\gamma}=cX_\gamma\quad(c\ge0),\nonumber\\
 [X_\gamma,X_\psi]&=\int\gamma\psi\,dm,\qquad
 m([1,p))=|X|^2 .
 \label{model202}
\end{align}
All these systems are compatible. In particular
\(\gamma\le\psi\ \Longrightarrow\ X_\gamma\preceq X_\psi\)
by taking the weight function difference, giving \eqref{mix199}.
For a Borel set \(U\) and \(\gamma(u)=u\mathbf1_U(u)\)
the argument of \(J\) is
\[
 \mathbf1_{\rho^{-1}U\cap[a,p)}
 +p^{-1}\mathbf1_{\rho^{-1}U\cap[p,b]} .
\]
The two indicator systems are extremal by Section
\ref{inc201}, and orthogonal. Division of the second
by \(p\) and addition therefore give extremality of
\(X_\gamma\). This proves the condition on elementary weight functions including atoms at \(p\) before the change
of variable. For the digit system of Section
\ref{lines198} the mass in \eqref{model202} is
\(\log p\). Section~\ref{chain210} supplies \eqref{sand201}
and the extremality hypotheses of Section \ref{inc201} after
a weak map. Section~\ref{descend233} proves the assertion
in the original system.

\section{Pairings and equality under contraction}\label{topic55}
We compare the pairings used in Section~\ref{generic11} before evaluation.
Equality for lists of opposite flags yields orthogonal decompositions and
order inequalities for polynomial tests.

\subsection{Pairings before evaluation}\label{generic203}
In this subsection we compute the pairing before evaluation and identify the
equality needed in Section~\ref{jets11}.

We return to Section \ref{jets11} to obtain the part needed for extremality. We
give the argument with long jets. This permits using
only saturated families associated to actual input
lists and their scalar multiples.

\paragraph*{\normalfont\itshape Relative intersections.}
We compute the relative dimensions of intersections entering the jet
pairing of Section~\ref{jets11}.

Work first with integral data. For steps \(B(e),C(e)\)
of two saturated families, possibly at different levels
and from different lists, put
\[
 d(B,C)=\lim_{e\to\infty}e^{-1}\dim(B(e)\cap C(e)).
\]
Indeed the increments of the numerator are the dimensions
of the evaluation images at a fixed finite point, by
simultaneous division. These images increase by padding.
The limit of the increments equals their Ces\`aro limit.
The same holds with one family full. Work in one affine
chart with all prescribed points finite. Changing the
chart in degree \(e-1\) acts by one invertible scalar
matrix on both spaces, so the intersection dimensions
are intrinsic.

Write \(\xi,\eta\) for the two filtrations of saturated
families. Denote by \((\xi,\eta)_g\) the weight pairing
using these relative intersections. Concretely take
the pairing of the two flags in \(e\) coefficients,
divide by \(e\), and pass to the limit. All terms
converge since there are finitely many levels.

Write
\(\|\xi\|_g^2=(\xi,\xi)_g\), and use the corresponding
distance \(d_g\). These quantities satisfy the metric
inequalities by passage to the limit, with zero distance
identified. Each evaluation preserves the norm and can
only increase the pairing since its intersection contains
the simultaneous image. In particular the norm is the
ordinary output norm.

At every \(v\), if \(B_v[l],C_v[l]\) denote the jet
spaces of the steps, then
\begin{equation}\label{long203}
 l^{-1}\dim(B_v[l]\cap C_v[l])\longrightarrow d(B,C).
\end{equation}
In fact the map from polynomials of degree less than
\(l\) to these \(l\) coefficients is invertible.
It sends \(B(l)\) inside \(B_v[l]\) with codimension
\(H_B\) for large \(l\), by the dimension formulas
of Section \ref{jets11}, and likewise for \(C\).
Thus the difference between the intersection dimensions
before and after enlarging to the two full jet spaces
lies between zero and \(H_B+H_C\).

This proves
\eqref{long203} and the convergence of jet flag
pairings divided by \(l\) to the generic pairing.

\subsubsection{The supporting inequality}\label{sub203part2}
We compare the sum of the local jet pairings of Section~\ref{sub28part3}
with the generic pairing against the saturated filtration.

\begin{inputclaim}[Supporting inequality for the saturated filtration]\label{res:support203}
Write \(J_v(z;\xi)\) and \(H(\xi)\) for the quantities of \eqref{Jenergy11}
(Section~\ref{sub28part3}) formed from the steps of \(\xi\). For \(\eta\)
the saturated filtration of a list \(z=(z_v)_{v\in M}\) we have
\begin{equation}\label{support203}
 \sum_{v\in M}J_v(z_v;\xi)-H(\xi)
 \le(\xi,\eta)_g ,
 \qquad\text{with equality for }\xi=\eta .
\end{equation}
\end{inputclaim}
\begin{proof}
For an integral translation \(c\),
\[
 D_l(z_v+c)=D_l(z_v)+c,\qquad
 F_l(z_v+c)-F_l(z_v)=cld_B,\qquad
 J_v(B,z_v+c)=J_v(B,z_v)+cd_B .
\]
Indeed translation adds the constant \(c\) to each weight
paired with the indicator of the jet space of dimension
\(ld_B\). The zero test is unchanged. Divide by \(l\)
and pass to the limit. Summing over the test levels with
the full steps subtracted gives the change
\(c\operatorname{av}(\xi)\) for \(J_v(z_v;\xi)\).

In the proof of \eqref{jettest11} fix a step \(B\)
of \(\xi\) and let \(C\) be the saturated step of
\(\eta\) at \(R'-i+1\). The increment of
\(\dim(B(i)\cap W'_i)\) at \(i\) equals its evaluation
image dimension at a point off both lists. Since
\(W'_i\subset C(i)\), this dimension is bounded by
the limiting simultaneous image dimension \(d(B,C)\).

Write \(C_t=\eta(t)\). For \(e\ge m+2R'\) the bound sums to
\[
 \sum_{i=1}^e d(B,C_{R'-i+1})
 =(e-R')d_B+\sum_{t=1-R'}^{R'}
 \big(d(B,C_t)-\mathbf1_{t\le0}d_B\big),
\]
since \(C_t\) is full for \(t\le-R'\).
By \eqref{jetrank11} of Lemma~\ref{res:jetrank11} the last sum bounds
\(\sum_{v\in M}J_v(B,z_v)-H_B\) from above, where \(H_B\)
is the constant term in \(ed_B-\dim B(e)\).
Sum over the steps of \(\xi\), subtracting the full step at
each nonpositive threshold. The means cancel by \eqref{mean11},
giving \eqref{support203}. For the identical list,
\eqref{Jenergy11} gives the squared evaluation norm on the
left, equal to the generic self-pairing on the right.
\end{proof}

We also
allow a nonnegative scalar factor on the test \(\xi\),
multiplying both \(J\) and \(H\) by that factor.
This convention follows from integration in the
threshold of the test, so is independent of a
subdivision of its levels.

\paragraph*{\normalfont\itshape Differences of local tests.}
We compare the two local contributions to the evaluation formula of
Section~\ref{jets11}.

\begin{lemma}[Lipschitz estimate for a difference of jet pairings]\label{res:diff203}
For two integral node flags \(z,z'\), let
\(D(\xi)=J_v(z';\xi)-J_v(z;\xi)\). Then
\begin{equation}\label{diff203}
 |D(\xi)-D(\eta)|\le D_2(z',z)d_g(\xi,\eta).
\end{equation}
\end{lemma}
\begin{proof}
Use \eqref{averagejet11} twice. The difference
of differences is the four-point bracket of Section
\ref{supportproof11} divided by \(l\), for the pair
\(D_l(z),D_l(z')\) and the two flags of jets.
Its absolute value is bounded by the product of
their distances divided by \(l\). The first distance
is \(\sqrt l\,D_2(z,z')\) and the second divided by
\(\sqrt l\) tends to \(d_g(\xi,\eta)\) by
\eqref{long203}. This proof includes rescaled tests
since \eqref{averagejet11} scales in the jet flag.
\end{proof}

\begin{lemma}[Quantitative equality estimate]\label{res:deficit203}
With \(D\) as above, put \(d=D_2(z^\prime,z)\) and
\(\delta=d^2+\|\xi\|_g^2-2D(\xi)\).
Then
\begin{equation}\label{deficit203}
 \delta\ge0,\qquad
 D(\eta)\ge(\xi,\eta)_g-\sqrt\delta\,\|\eta\|_g .
\end{equation}
\end{lemma}
\begin{proof}
Indeed, for \(t\ge0\) apply \eqref{diff203} of Lemma~\ref{res:diff203} to \(\xi,t\eta\):
\begin{align*}
 2D(\xi)-2tD(\eta)&\le2d\,d_g(\xi,t\eta)\\
 &\le d^2+\|\xi\|_g^2-2t(\xi,\eta)_g+t^2\|\eta\|_g^2 .
\end{align*}
Taking \(t=0\) gives \(\delta\ge0\). \(g=(\xi,\eta)_g-D(\eta)>0\ \Longrightarrow\ 2tg\le\delta+t^2\|\eta\|_g^2\) for every \(t\ge0\).
This excludes \(\|\eta\|_g=0\), and substituting
\(t=g/\|\eta\|_g^2\) yields \(g^2\le\delta\|\eta\|_g^2\).
The bound passes to any common limit of the displayed scalar
quantities, since it holds before passage to that limit.
\end{proof}

One also has, for integral \(z,y\),
\begin{equation}\label{plus203}
 J_v(z\boxplus y;\xi)\ge J_v(z;\xi)+(\underline y,\xi)_g,
\end{equation}
where \(\underline y\) has constant coefficient
spaces \(y(t)^{\oplus e}\) at level \(t\). Indeed
use \(D_l(z\boxplus y)=D_l(z)\boxplus y^{\oplus l}\)
and superadditivity in \eqref{averagejet11}, then
\eqref{long203}. This argument works at a node as
well. For constant tests \(H(\underline y)=0\)
and \(J_v(z;\underline y)=\langle z,y\rangle\)
by the direct sum formula for jets. In particular
\[
 (\underline y,\eta)_g\ge
 \sum_{v\in M}\langle z_v,y\rangle .
\]

\subsection{Equality for lists of opposite flags}\label{ext204}
We characterize equality in the comparison of Section~\ref{generic203} for
a finite list of opposite flags.

We apply the preceding tests to \(k\ge3\) nodes. Let
\(z_v\) be pairwise opposite flags of common norm \(n\).
Denote the output norm by \(S(z)\), independent of the
evaluation point. We prove
\begin{align}
 S(z)&\le(k-2)n,\nonumber\\
 S(z)=(k-2)n&\quad\Longrightarrow\quad
 S\big((2z_v/k)_v\big)=0 .
 \label{zero204}
\end{align}
The first inequality also follows by keeping two inputs,
whose sum is zero by Section \ref{line53}, and inserting
the others by contraction. We need the equality conditions
in the following proof.

\paragraph*{\normalfont\itshape Common approximations.}
We approximate the flags in Section~\ref{generic203} on a single system of
levels.

Use \(q=p^j\), root all nodes at this scale, and round
clipped inputs to integral weights after multiplication
by \(q\), with normalized errors tending to zero. Use
a common chart for the finitely many original nodes
and the corresponding rooted charts. For each list
take the saturated filtration with weights divided by
\(q\). At this scale write
\[
 J_v(u;\xi)=q^{-1}J^{\rm int}_{v^{1/q}}(qu;\xi),\qquad
 H(\xi)=q^{-1}H^{\rm int}(\xi),
\]
where the test \(\xi\) on the right already has divided
weights, and \(qu\) is integral. Thus when the test
also comes from integral weights the two factors
together are \(q^{-2}\). Equations \eqref{support203},
\eqref{diff203}, \eqref{plus203} are unchanged in this
notation. Suppress the rounding index.

Norms of
saturated outputs converge by the definition of real
interpolation. For a finite collection of lists pass
to a common subsequence for the scalar pairings,
local tests and defects. They are bounded by
Cauchy--Schwarz, \eqref{jetlip11} and
\eqref{jetheight11}, respectively. Any fixed rescaling
of the test passes by homogeneity.

We use the same
letters for limiting quantities. All arguments below
are valid for every such subsequence.

Let \(\xi\) be the normalized saturated output of \(z\).
Using just two nodes \(a,b\) in \eqref{support203}
gives, for any of our tests \(\eta\),
\[
 J_a(z_a;\eta)+J_b(z_b;\eta)-H(\eta)\le0,
\]
since the norm of the two-node output tends to zero.
The other \(k-2\) terms are bounded by \(n\|\eta\|_g\)
each. With \(\eta=\xi\), the full left side after
restoring these terms is \(S(z)^2\). This proves
the bound. If equality holds, every term outside
the chosen pair attains its bound. Each node can
be omitted from some pair. Consequently for
\(w=\xi/(k-2)\) we have
\begin{equation}\label{w204}
 \|w\|_g=n,\qquad J_v(z_v;w)=n^2,\qquad H(w)=2n^2.
\end{equation}
Indeed homogeneity of the test and equality in \eqref{support203}
give
\[
 H(w)=\sum_vJ_v(z_v;w)-\|\xi\|_g^2/(k-2)
     =kn^2-(k-2)n^2.
\]
Write \(w^{(q)},z_v^{(q)}\) for the normalized approximations.
By \eqref{Jup11} and preservation of the evaluation norm,
\[
 \limsup_q D_2\big(\operatorname{ev}_{v^{1/q}}w^{(q)},z_v^{(q)}\big)^2
 \le n^2+n^2-2J_v(z_v;w)=0 .
\]
This holds along each common subsequence above, including when \(n=0\).

\paragraph*{\normalfont\itshape Equality with different factors at the nodes.}
We allow a separate multiplicity at each evaluation point of
Section~\ref{generic203}.

\begin{inputclaim}[Interpolation at equality with unequal weights]\label{res:weights204}
Assuming \(S(z)=(k-2)n\), let \(0\le c_v\le1\)
and \(C=\sum_v c_v\ge2\). Then at every point \(s\)
\begin{equation}\label{weights204}
 \mathcal I_s((c_vz_v)_v)
 =\frac{C-2}{k-2}\mathcal I_s((z_v)_v),\qquad
 S((c_vz_v)_v)=(C-2)n .
\end{equation}
\end{inputclaim}
\begin{proof}
To prove it take simultaneous approximations for the
original and scaled lists, and denote the normalized
saturated output of the latter by \(\eta\). Apply \eqref{diff203} with the second test zero and use
\eqref{w204}. Since the distances from \(c_vz_v\) to \(0,z_v\)
are \(c_vn,(1-c_v)n\), respectively,
\[
 J_v(c_vz_v;w)\le c_vn^2,\qquad
 n^2-J_v(c_vz_v;w)\le(1-c_v)n^2 .
\]
Hence both are equalities. Write
\(D_v=J_v(z_v;\cdot)-J_v(c_vz_v;\cdot)\).
For the test \((1-c_v)w\) in \eqref{deficit203} of Lemma~\ref{res:deficit203} the
deficit is
\[
 2(1-c_v)^2n^2-2(1-c_v)D_v(w)=0 .
\]
Therefore \(D_v(\eta)\ge(1-c_v)(w,\eta)_g\).
With \(W=(w,\eta)_g\) we get from \eqref{support203} of Proposition~\ref{res:support203}
\begin{align*}
 (C-2)n^2&=\sum_vJ_v(c_vz_v;w)-H(w)\le W,\\
 \|\eta\|_g^2&=\sum_vJ_v(z_v;\eta)-H(\eta)-\sum_vD_v(\eta)\\
 &\le (k-2)W-(k-C)W=(C-2)W .
\end{align*}
It follows directly that
\[
 d_g(\eta,(C-2)w)^2
 \le (C-2)\big((C-2)n^2-W\big)\le0 .
\]
Evaluation contracts distance at each common scale.
Taking limits yields \eqref{weights204}, also if \(C=2\)
or \(n=0\). Taking \(c_v=2/k\) gives the vanishing in \eqref{zero204}.
\end{proof}

\begin{lemma}[Sublists of an extremal family]\label{res:sublist204}
Under the hypotheses of Proposition~\ref{res:weights204},
let \(T\) be a subset of the nodes of cardinality \(h\ge2\), and let \(\eta_T\)
be the saturated output for this sublist on common approximations.
Then in the limit
\[
 S((z_v)_{v\in T})=(h-2)n,\qquad d_g(\eta_T,(h-2)w)=0 .
\]
\end{lemma}
\begin{proof}
Set \(c_v=\mathbf1_{v\in T}\), so \(C=h\).
A zero input imposes no jet conditions with range zero.
Thus \eqref{weights204} gives the norm, and the preceding
squared distance estimate gives the second assertion, including \(h=2\).
\end{proof}

\paragraph*{\normalfont\itshape The smaller scale.}
We repeat the equality comparison of Section~\ref{generic203} after a
decrease of scale.

We derive a quantitative form, allowing \(S=S(z)\le(k-2)n\)
without assuming equality. Keep the common approximations of \(z\)
and of \(\theta z\), where \(\theta=2/k\), and let \(\xi,\eta\)
be their respective normalized outputs. Write \(S'=\|\eta\|_g\)
and \(J_v=J_v(z_v;\xi)\). Summing the two-node bounds over all
unordered pairs yields
\[
 (k-1)\sum_v J_v\le\frac{k(k-1)}2 H(\xi),\qquad
 \sum_v J_v=S^2+H(\xi).
\]
Hence \(H(\xi)\ge 2S^2/(k-2)\) and
\(\sum_v J_v\ge kS^2/(k-2)\). Put
\[
 D_v(\zeta)=J_v(z_v;\zeta)-J_v(\theta z_v;\zeta),\qquad
 \delta_v=(1-\theta)^2n^2+S^2/k^2-2D_v(\xi)/k .
\]
Apply \eqref{deficit203} with test \(\xi/k\), using
\(D_2(z_v,\theta z_v)=(1-\theta)n\). Then
\(\delta_v\ge0\) and
\(D_v(\eta)\ge(\xi,\eta)_g/k-\sqrt{\delta_v}\,S'\).
By \eqref{support203} for the two lists,
\[
 (S')^2
 =\sum_v J_v(z_v;\eta)-H(\eta)-\sum_v D_v(\eta)
 \le S'\sum_v\sqrt{\delta_v}.
\]
Thus \((S')^2\le k\sum_v\delta_v\) by Cauchy--Schwarz,
also when \(S'=0\). Since \(J_v(\theta z_v;\xi)\le\theta n S\),
we obtain
\begin{align}
 S(\theta z)^2
 &\le (k-2)^2n^2+S^2-2kS^2/(k-2)+4nS\notag\\
 &=\big((k-2)n-S\big)\big((k-2)n+S+4S/(k-2)\big).
 \label{smallscale204}
\end{align}
At equality in the original bound the first factor is zero.
This proves \eqref{zero204}. For \(k=p+1\) this
establishes \eqref{ext201} by the distance argument
of Section \ref{inc201}. Also multiplication by
\(p\) preserves extremality in both directions by
\eqref{frobnode11} and the shift of the approximation
index, since Frobenius fixes the nodes in \(\mathbb P^1(\F_p)\).

\subsection{Orthogonal sums in the extremal case}\label{orth205}
We show that orthogonal sums preserve the equality case of
Section~\ref{ext204}.

Take two lists \(z_v,y_v\) as in Section \ref{ext204}
of norms \(n,m\), with
\(\langle z_v,y_u\rangle=0\) for every \(v,u\).
We prove the estimate
\begin{equation}\label{orthineq205}
 S((z_v\boxplus y_v)_v)^2\le S(z)^2+(k-2)^2m^2 .
\end{equation}

\paragraph*{\normalfont\itshape A finite grading bound.}
We compute the orthogonal sum of Section~\ref{ext204} on a finite grading
before taking limits.

Take any finite chain in the coefficient object,
and write \(R_c\) for passage to the direct sum
of its successive quotients. For any list \(x\),
\[
 S(x)^2\le S((R_c x_v)_v)^2 .
\]
In fact, for integral data grade the polynomial
solution object \(W_e\) by this chain in every
coefficient. A polynomial with all coefficients
in a chain member has Taylor coefficients there
too. Modulo the preceding member it satisfies
the jet constraints of the graded inputs.

The
kernel is precisely the preceding polynomial
intersection. Adding the quotient dimensions
therefore bounds \(\dim W_e\) by the graded
solution dimension. With \(L\) the sum of the
input ranges, \eqref{sequence11} gives
\[
 \dim W_e=\int (\lambda-L+e)_+\,d\mu_{\rm out}(\lambda)
 \qquad(e\ge0),
\]
by summing the increments at thresholds
\(L,L-1,\ldots,L-e+1\). The output means agree by
\eqref{mean11} and preservation of input weight
laws. Write \(W_e^c\) for the solution object of
the graded list. The exact difference is
\begin{equation}\label{gradegap205}
 S((R_c x_v)_v)^2-S(x)^2
 =2\sum_{e=1}^{2L}\big(\dim W_e^c-\dim W_e\big).
\end{equation}
Indeed for integral \(-L\le\lambda\le L\) we have
\[
 2\sum_{e=1}^{2L}(\lambda-L+e)_+
 =2\sum_{j=1}^{\lambda+L}j
 =\lambda^2+(2L+1)\lambda+L(L+1).
\]
Integrate for each output and subtract, using equality
of mass and mean. In particular equality in the grading
bound for integral inputs forces equality in every
quotient inclusion above for \(1\le e\le 2L\) in the
dimension space. For \(e>2L\) the dimension differences
already vanish by the support bound.

For real weights let \(\mu,\mu_c\) be the output laws,
of common mass \(M\). Put
\[
 A(t)=\int(\lambda-t)_+\,d\mu_c-
      \int(\lambda-t)_+\,d\mu .
\]
For integral inputs \(A(L-e)\ge0\) for every \(e\ge0\),
so \(A\ge0\) everywhere by linear interpolation and
the support bound. This persists on dividing weights
by a common Frobenius scale \(q\), with \(A(t)\)
replaced by \(q^{-1}A(qt)\). Grading preserves the
individual input laws and commutes with clipping and
rounding.

Thus common approximations give \(A\ge0\)
for the limiting outputs, since the integral of a
\(1\)-Lipschitz function changes by at most \(\sqrt M\)
times the quadratic distance, by the joint law.
The means still agree. For \(t<0\), replacing
\((\lambda-t)_+\) by \((t-\lambda)_+\) leaves the
difference unchanged. Integrating separately on both
half-lines and applying Tonelli's theorem~\cite[Theorem~2.37]{Folland}
to each nonnegative term
gives
\[
 2\int_{\mathbb R} A(t)\,dt=S((R_c x_v)_v)^2-S(x)^2 .
\]
For \(h>0\) each integral decreases by an amount in \([0,Mh]\).
Thus \(|A(s)-A(t)|\le M|s-t|\). For \(M>0\),
\[
 \int_{\mathbb R} A(s)\,ds
 \ge\int_{\mathbb R}(A(t)-M|s-t|)_+\,ds
 =2\int_0^{A(t)/M}(A(t)-Mu)\,du=\frac{A(t)^2}{M}.
\]
For \(M=0\) both measures vanish. In either case
\[
 2 A(t)^2\le M\big(S((R_c x_v)_v)^2-S(x)^2\big).
\]
In particular equality of norms forces equality of the
two laws, by the right derivatives of the positive-part
integrals, which are minus the masses of \((t,\infty)\)
by dominated convergence.

\paragraph*{\normalfont\itshape Grading at one direction.}
Fix \(a\) among the nodes. Use finite chains of cuts of \(y_a\) and band
weights \(b\) tending to \(y_a\) in second moment by clipping and rounding.
In the graded space let \(B\) have the constant weight of \(b\) on each
band. Every \(z_v\) splits at \(y_a,y_u\) for \(u\ne a\), by \eqref{opp11}
(Section~\ref{sub31part1}).

Thus the grading preserves the entire interpolation
of \(z\), by the direct sum calculation of
\eqref{shiftI11}. Moreover
\[
 R_c(z_v\boxplus y_v)=R_c z_v\boxplus R_c y_v .
\]
Indeed the pairing of \(y_a\) with this sum is
the sum of the pairings by splitting at \(y_a,y_v\)
when \(v\ne a\), and at \(y_a,y_u\) with any
\(u\ne a\) when \(v=a\). Apply \eqref{comm66}.
On each band the graded \(y_a\) differs from
\(B\) by the original rounding error in that band.

For \(v\ne a\) the graded \(y_v\) differs from
\(-B\) by the same error, because its weights on
the joint bands are the negatives of those of
\(y_a\). Here \(-B\) denotes negation of the
specified scalar band weights. Hence replacing
these flags by \(B,-B,\ldots,-B\) changes the
output distance by at most \(kD_2(b,y_a)\).

The resulting output is the graded interpolation
of \(z\) shifted on each band by \(-(k-2)B\).
Its squared norm is
\[
 S(z)^2+(k-2)^2\|b\|^2
 -2(k-2)\sum_v\langle b,z_v\rangle ,
\]
by the mean identity on each band. Taking the
limit and using the finite grading bound proves
\eqref{orthineq205}.

\paragraph*{\normalfont\itshape The reverse bound at equality.}
Suppose both lists attain the bound of \eqref{zero204}
(Section~\ref{ext204}).

Use their respective representatives
\(w,w'\) from \eqref{w204}, and let \(\eta\)
be the saturated output of their pointwise sum.
Take all approximations at a common scale, forming
the integral sum from the two rounded lists.
This converges to the desired input by contraction
of addition in each variable. By \eqref{plus203},
\[
 J_v(z_v\boxplus y_v;w)\ge
 J_v(z_v;w)+(\underline{y_v},w)_g
 \ge J_v(z_v;w),
\]
since the constant test gives
\((k-2)(\underline{y_v},w)_g\ge
\sum_u\langle y_v,z_u\rangle=0\).
Consequently \eqref{support203} gives
\[
 (w,\eta)_g\ge(k-2)n^2,\qquad
 (w',\eta)_g\ge(k-2)m^2.
\]
At any node the two representative evaluations are \(z_v,y_v\),
so \((w,w')_g\le0\). At each finite approximation
superadditivity and Cauchy--Schwarz in the flags of
\(e\) coefficients give
\[
 (w,\eta)_g+(w',\eta)_g
 \le\big(\|w\|_g^2+\|w'\|_g^2+2(w,w')_g\big)^{1/2}
 \|\eta\|_g .
\]
Indeed take the sum of the two test flags there
before dividing the pairing by \(e\) and passing
to the limit. Thus
\((k-2)(n^2+m^2)\le\sqrt{n^2+m^2}\,\|\eta\|_g\),
which proves the reverse bound, including the trivial
case \(n=m=0\).

For compatible orthogonal systems the centered lists
satisfy the cross hypotheses by \eqref{center199},
and their pointwise sum is the centered list of the
sum. Thus two extremal summands give an extremal sum.
Conversely if the sum is extremal, \eqref{orthineq205}
forces equality for the first list, and interchanging
the lists gives equality for the second. This completes
both extremality assertions of Section \ref{inc201}.

\subsection{Sums of polynomial tests}\label{sum206}
We extend the criterion of Section~\ref{orth205} to sums of polynomial
tests.

For the equality case of the order comparison we need
one additional operation on the tests of Section
\ref{generic203}. We prove it directly at each common
finite scale. Work over the algebraically closed field
\(K\) in homogeneous coordinates. A saturated family
\(B\) consists of coefficient subobjects \(B(e)\) in
degree \(e-1\), stable under multiplication by linear
forms, such that the inverse image of \(B(e+1)\)
under multiplication by any nonzero linear form
equals \(B(e)\).

The families in Section \ref{jets11}
have this property by \eqref{cancel11} in a chart
making the root and all nodes finite. Factorization
gives the inverse image property for arbitrary nonzero
homogeneous multipliers.

Set
\[
 d_B=\lim_e e^{-1}\dim B(e),\qquad
 H_B=\lim_e(e d_B-\dim B(e)).
\]
The evaluation increments increase to \(d_B\) by
division, as in Section \ref{generic203}, so the
second limit increases and may initially be infinite.
We use families with \(H_B<\infty\).

\paragraph*{\normalfont\itshape Meet and join.}
We bound the intersection and sum of the polynomial subspaces used in
Section~\ref{orth205}.

The intersection \(I=B\cap C\) is saturated. Put
\(U(e)=B(e)+C(e)\) and let
\[
 D(e)=\bigvee_{h\ne0}\{P:hP\in U(e+\deg h)\},
\]
where \(h\) ranges over homogeneous multipliers.
This is a directed join since products give common
multiples. It is the least saturated family containing
\(U\). Indeed multiplication preserves membership,
and inverse image under a linear factor replaces
\(h\) by its product with that factor.

Inverse image
here commutes with the directed limit by continuity
in dimension. Such a limit exists by taking a sequence
of common upper bounds approaching the supremum of
the dimensions. The nested sequence is Cauchy and
its limit contains every member by the dimension
formula for joins.

Write \(d_U=d_B+d_C-d_I=\lim_e\dim U(e)/e\).
For fixed \(h\) and any \(e\) let \(A\) be its
inverse image in the displayed formula. If the
evaluation of \(A\) at a point has dimension \(r\),
the span of its products by all forms of degree
\(j\) has dimension at least \((j+1)r\).

Indeed
use the \(j+1\) monomials in a vanishing and a
nonvanishing linear form, ordered by vanishing
order. The images of the corresponding leading
coefficients each have dimension \(r\). After
multiplication by \(h\) this span lies in
\(U(e+j+\deg h)\). Let \(j\) tend to infinity,
obtaining \(r\le d_U\).

Pass to the directed join
and then let \(e\) increase. We get \(d_D\le d_U\),
hence equality by inclusion. Thus
\[
 d_I+d_D=d_B+d_C,\qquad
 H_I+H_D\le H_B+H_C ,
\]
the latter by subtracting the dimension inequality
at each \(e\) and taking limits. Both new defects
are finite. We keep the actual
families in the degree calculation. Equal relative
dimensions in a nested pair need not by themselves
justify discarding a bounded defect.

\paragraph*{\normalfont\itshape Jets and degree.}
For a fixed length \(l\), the increasing jet images
of \(B(e)\) have limiting dimension \(ld_B\), since
their kernels have dimension \(\dim B(e-l)\).
Use these closed limiting images as \(B_v[l]\).
The simultaneous version has dimension
\(\sum_v l_v d_B\) by division by the product of
the vanishing factors. The truncation and shift
rules of Section \ref{jets11} follow by inclusion
and these dimension identities.

Thus
\eqref{jetupper11} and \eqref{averagejet11} continue
to hold. We give the error in the extension of
\eqref{jetrank11}. Set \(L=2R'\), \(H_e(B)=ed_B-\dim B(e)\)
and take \(e>L\). Let \(A_e\) be the simultaneous image,
\(A_\infty\) its closed increasing limit and \(T\) the
subobject of jets satisfying the prescribed conditions.
Then
\begin{align*}
 \dim A_\infty-\dim A_e
 &=Ld_B-\dim B(e)+\dim B(e-L)=H_e(B)-H_{e-L}(B),\\
 \dim(A_\infty\wedge T)&=R'd_B+\sum_v J_v(B,z_v),\\
 \dim(B(e)\cap W'_e)&=\dim B(e-L)+\dim(A_e\wedge T).
\end{align*}
In the middle equality the limiting joint image is the full
direct sum of the individual limiting images, by inclusion
and equality of dimension. Intersecting with \(T\) can only
decrease the dimension difference in the first line. Therefore
\[
 H_B-H_e(B)\le
 \dim(B(e)\cap W'_e)-\left((e-R')d_B-H_B+\sum_v J_v(B,z_v)\right)
 \le H_B-H_{e-L}(B).
\]
Both bounds tend to zero at fixed \(L\). In \eqref{long203}
the comparison error is at most
\(H_l(B)+H_l(C)\le H_B+H_C\). Therefore \eqref{support203} and
\eqref{diff203} still hold with finite chains of
such tests. For the supporting inequality the
output on the right is still the saturated
interpolation of the prescribed list.

\paragraph{Simultaneous losses under evaluation.}
We give the argument for arbitrary jet lengths.
For a finite set \(T\) of distinct points let \(l_v\ge1\)
be integers, \(L=\sum_{v\in T}l_v\) and
\(q=\prod_{v\in T}\lambda_v^{l_v}\), where \(\lambda_v\)
is a linear form vanishing at \(v\). Set
\[
 \delta_v(l)=\dim(B_v[l]\cap C_v[l])-l d_I\ge0 .
\]
Indeed \(I_v[l]\) lies in the intersection. For \(n=e+L\)
the kernel of simultaneous evaluation on \(U(n)\) lies
in \(qD(e)\), by the definition of saturation. The image
lies in \(\bigoplus_{v\in T}(B_v[l_v]+C_v[l_v])\).
Consequently
\begin{align*}
 \dim B(n)+\dim C(n)-\dim I(n)
 &=\dim U(n)\\
 &\le\dim D(e)+L d_D-\sum_{v\in T}\delta_v(l_v).
\end{align*}
Using \(d_B+d_C=d_I+d_D\) and then taking \(e\to\infty\)
at fixed \(T,(l_v)\) gives
\begin{align}
 H_e(D)+H_n(I)+\sum_{v\in T}\delta_v(l_v)
 &\le H_n(B)+H_n(C),\nonumber\\
 \sum_{v\in T}\delta_v(l_v)&\le H_B+H_C-H_I-H_D .
 \label{drops206}
\end{align}
At a single point this sharpens \eqref{long203}. For any
\(\tau>0\) the number of points admitting even one \(l\)
with \(\delta_v(l)\ge\tau\) is at most
\((H_B+H_C-H_I-H_D)/\tau\), by choosing one such length
at each point of any finite subset.

In particular let \(B_i,C_j\) be the proper upper steps of
two fixed finite test flags \(\xi,\eta\), with successive
positive weight gaps \(a_i,b_j\). Their lowest weights
multiply full steps, for which evaluation preserves all
dimensions. Expansion in indicators gives
\[
 0\le\sum_{v\in T}
 \big(\langle\xi_v,\eta_v\rangle-(\xi,\eta)_g\big)
 \le \sum_{i,j}a_i b_j
 \big(H_{B_i}+H_{C_j}-H_{B_i\cap C_j}-H_{B_i\vee C_j}\big)
\]
by \eqref{drops206} with lengths one and the saturated join.
Thus the pairings tend to the generic pairing off finite
exceptional sets at each fixed scale. This argument gives
no uniform choice of exceptional set as the flags vary.

For fixed integral inputs \(z\), set
\(b_z(B)=\sum_v J_v(B,z_v)-H_B\). Then
\[
 b_z(I)+b_z(D)\ge b_z(B)+b_z(C).
\]
Indeed intersect \(B(e),C(e)\) with the same
polynomial equations \(W'_e\). The intersection
of the results is \(I(e)\cap W'_e\), their sum
lies in \(D(e)\cap W'_e\), and the linear terms
in the preceding asymptotic formula cancel.
For nested \(B\le C\) of equal relative dimension
the same formula gives \(b_z(B)\le b_z(C)\).

\paragraph*{\normalfont\itshape Addition.}
We verify compatibility of the polynomial test of Section~\ref{orth205}
with addition.

For a finite flag \(\xi\) of these families let
\(\mathcal B_z(\xi)=\sum_v J_v(z_v;\xi)-H(\xi)\).
It is the integral of \(b_z\) on its steps with
the nonpositive full terms subtracted.

\begin{lemma}[Superadditivity for saturated tests]\label{res:super206}
For the sum \(\xi\boxplus\eta\) formed with the meet and saturated join above,
\begin{equation}\label{super206}
 \mathcal B_z(\xi\boxplus\eta)\ge
 \mathcal B_z(\xi)+\mathcal B_z(\eta).
\end{equation}
\end{lemma}
\begin{proof}
For integral test weights apply the summation in
Section \ref{sum11} to \(b_z\) with zero error.
The intersection in that summation is an actual
equality by the two inclusions there. Subtract
the full baseline terms as in Section \ref{metric11}.
Scale for rational weights and pass to real weights
by rounding.

In detail all joins here are taken
from a fixed finite list of intersections. At every
threshold except the finitely many sums of weights
the rounded step eventually agrees with the original
step, and its \(b_z\) is bounded on that finite list
of possible joins. This justifies integration.
\end{proof}

The dimension calculation with \(d_B\) in place
of \(b_z\) is exact. In particular the increment
on adjoining \(X_i\cap Y_{t-i}\) in Section
\ref{sum11} is
\(d_{X_i\cap Y_{t-i}}-d_{X_i\cap Y_{t-i+1}}\).
Taking the difference at consecutive \(t\)'s and
summing over \(i\) gives the usual joint weight
masses at weight sums. Hence
\[
 \|\xi\boxplus\eta\|_g^2=
 \|\xi\|_g^2+2(\xi,\eta)_g+\|\eta\|_g^2 .
\]
The generic pairing with a third flag is
superadditive by the same summation applied to
\(B\mapsto d_{B\cap C}\) for its steps \(C\).
The latter function is supermodular by inclusion
of the join of the intersections and the dimension
identity. Every evaluation of a test uses the
closed limiting one-jet images. It preserves the
norm and increases pairings by simultaneous
inclusion, as in Section \ref{generic203}.

Finally these sums may be taken at each common
scale of Section \ref{ext204} before passing to
limits. The defect of a sum is at most the sum
of the defects by \eqref{super206} of Lemma~\ref{res:super206} with no nodes.
Thus the same boundedness and subsequence argument
applies. No identification of evaluation of an
arbitrary sum with the sum of the two evaluations
is required.

\subsection{Order bounds from equality in contraction}\label{adj207}
We derive order inequalities from equality in the contraction of
Section~\ref{generic203}.

Call \(P\) an extremal approximant to \(X\) if the
two systems are compatible, \(P\) is extremal, and
\begin{equation}\label{contact207}
 S(X)=D_2(k z_X(s),2z_P(s)),\qquad k=p+1 .
\end{equation}
The right side is independent of \(s\). We prove
the assertion
\begin{equation}\label{order207}
 X\preceq P\preceq pX .
\end{equation}

\subsubsection{Equality along a segment}\label{sub207part1}
We propagate equality between the endpoints of the contraction in
Section~\ref{generic203} to intermediate parameters.

Write \(x_v=z_X(v)\), \(y_v=z_Y(v)\). Use successively
\[
 (Y,\beta)=(P,2/k),\qquad
 (Y,\beta)=(P/p,2p/k).
\]
In each case \(Y\) is extremal. Put
\[
 m=\|y_v\|,\quad f=\|x_v\|^2,\quad
 t=\langle x_v,y_v\rangle,\quad
 \alpha=1-2/k=|1-\beta|,\quad
 d^2=f+\beta^2m^2-2\beta t .
\]
In both cases \(\beta y_v=(2/k)z_P(v)\), so
\(S(\beta y)=0\) by \eqref{weights204} of Proposition~\ref{res:weights204} for \(P\).
Also \(S(x)=kd\) by the approximant identity. Use the limiting tests of
Sections \ref{ext204} and \ref{sum206}. Denote by
\(\phi\) the saturated output for \(x\) divided by
\(k\), and by \(w\) the representative \eqref{w204} for \(y\).
Then \(\|\phi\|_g=d\),
\(\mathcal B_x(\phi)=kd^2\) and
\(\mathcal B_{\beta y}(\phi)\le0\).
Every local difference in this subtraction is at
most \(d^2\) by \eqref{diff203}. Thus
\begin{align}
 \mathcal B_{\beta y}(\phi)&=0,\qquad
 J_v(x_v;\phi)-J_v(\beta y_v;\phi)=d^2,\nonumber\\
 J_v(x_v;\eta)-J_v(\beta y_v;\eta)&\ge(\phi,\eta)_g .
 \label{contactlocal207}
\end{align}
For the last line take \(\xi=\phi\) in \eqref{deficit203}.
The deficit is \(d^2+d^2-2d^2=0\), including at \(d=0\). Likewise the two local bounds in the proof of
\eqref{weights204} give \(J_v(cy_v;w)=cm^2\)
for \(0\le c\le1\). Taking \(\xi=cw\) for the difference
from zero to \(cy_v\) gives deficit \(2c^2m^2-2c^2m^2=0\).
Hence
\begin{equation}\label{small207}
 J_v(cy_v;\eta)\ge c(w,\eta)_g\qquad(0\le c\le1).
\end{equation}

For \(0\le h\le1\) let \(u_v(h)\) be the point at
fraction \(h\) from \(\beta y_v\) to \(x_v\). The distances
to the endpoints are \(hd,(1-h)d\). The two Lipschitz
bounds against \(\phi\) sum to \(d^2\), so both are
equalities by \eqref{contactlocal207}. In particular
\[
 J_v(u_v(h);\phi)-J_v(\beta y_v;\phi)=hd^2 .
\]
We may choose \(h_v\) independently at each node. Put
\(A=\sum_v h_v\), \(u=(u_v(h_v))_v\) and write
\(\eta\) for the saturated output. By contraction from
the zero output at \(\beta y\) and by \eqref{support203},
\[
 \|\eta\|_g\le Ad,\qquad
 (\phi,\eta)_g\ge\mathcal B_u(\phi)=Ad^2,\qquad
 d_g(\eta,A\phi)^2\le A^2d^2+A^2d^2-2A^2d^2=0.
\]
This gives the segment identity when all \(h_v\)
are equal.

It suffices to move one node \(v\). Indeed
\(J_b(\beta y_b;w)\ge(1-\alpha)m^2\) for every \(b\)
by the Lipschitz bound from \(y_b\). These are all
equalities since \(k(1-\alpha)=2\), \(H(w)=2m^2\)
and the output at \(\beta y\) is zero. Set \(h_v=h>0\)
and \(h_b=0\) otherwise. Testing this list against \(w\)
gives, with \(D=D_2(y_v,u_v(h))\),
\[
 \alpha m^2-mD\le J_v(u_v(h);w)-J_v(\beta y_v;w)
 =\mathcal B_u(w)\le h(w,\phi)_g .
\]
Set \(r=m^2+f-2t\). The convexity inequality gives
\[
 D_2(y_v,u_v(h))^2\le
 (1-h)\alpha^2m^2+hr-h(1-h)d^2 .
\]
Combine
\(2\alpha^2m^2-2\alpha h(w,\phi)_g\le
2\alpha mD\le\alpha^2m^2+D^2\)
with this upper bound and divide by \(h\) to obtain
\[
 \alpha^2m^2+d^2-r-hd^2\le2\alpha(w,\phi)_g .
\]
Here one may fix any \(h\) and extract a further
subsequence for its tests, retaining the previously
fixed limiting pairings. Let \(h\downarrow0\)
and substitute \(d^2,r\). We conclude that
\begin{equation}\label{dir207}
 (1-\beta)(t-\beta m^2)\le\alpha(w,\phi)_g .
\end{equation}

\paragraph*{\normalfont\itshape The upper comparison.}
Take \(\beta=2p/k>1\). Then \((w,\phi)_g\ge\beta m^2-t\), and \(J_a(\beta
y_a;w)\ge(2-\beta)m^2\) by the local Lipschitz bound from \(y_a\). By
\eqref{contactlocal207} (Section~\ref{sub207part1}),
\(J_a(x_a;w)\ge2m^2-t\).

For three distinct nodes
\(a,b,c\), the two-node test and evaluation at \(c\)
now give
\[
 m^2-t\le J_a(x_a;w)+J_b(y_b;w)-H(w)
 \le\langle y_c,x_a\boxplus y_b\rangle .
\]
Here the two-node evaluation is the sum since
\(c\) is outside the two nodes. Thus
\(L(X,Y;Y)\le t-m^2=([X,Y]-[Y,Y])/2\).
Lemma \ref{sub200} gives \(P/p=Y\preceq X\).

\paragraph*{\normalfont\itshape The lower comparison.}
Take \(\beta=2/k<1\). Now \((w,\phi)_g\ge t-\beta m^2\). Conversely
\eqref{contactlocal207} (Section~\ref{sub207part1}) with test \(w\) gives
\[
 (\phi,w)_g\le J_v(x_v;w)-\beta m^2
 \le\langle x_v,y_v\rangle-\beta m^2 .
\]
Therefore equality holds. Form
\(\Phi=\phi\boxplus\beta w\) as in Section
\ref{sum206}. The norm and superadditivity formulas
give
\begin{align*}
 \|\Phi\|_g^2&=d^2+2\beta(t-\beta m^2)+\beta^2m^2=f,\\
 (w,\Phi)_g&\ge t,\qquad
 (\phi,\Phi)_g\ge d^2+\beta(t-\beta m^2)=f-\beta t .
\end{align*}
By \eqref{small207} and \eqref{contactlocal207},
\[
 f\le(\phi,\Phi)_g+\beta(w,\Phi)_g
 \le J_v(x_v;\Phi)\le\langle x_v,\Phi_v\rangle\le f ,
\]
where \(\Phi_v\) denotes evaluation. This means
that its distance from \(x_v\) tends to zero at the
common scales. Furthermore \(J_v(\beta y_v;\Phi)
\le f-(f-\beta t)=\beta t\). By \eqref{super206},
\[
 \mathcal B_{\beta y}(\Phi)\ge
 \mathcal B_{\beta y}(\phi)+\beta\mathcal B_{\beta y}(w)
 =0+\beta(k\beta-2)m^2=0 .
\]
Hence \(H(\Phi)\le k\beta t=2t\). Finally
\(J_a(y_a;\Phi)\ge t\) by \eqref{small207}.
Use the two-node test once more to obtain
\[
 f-t\le J_a(y_a;\Phi)+J_b(x_b;\Phi)-H(\Phi)
 \le\langle x_c,y_a\boxplus x_b\rangle .
\]
This is the criterion of Lemma \ref{sub200} for
\(X\preceq Y=P\), completing \eqref{order207}.

\section{Order comparisons and compatible families}\label{topic56}
The order estimates of Section~\ref{adj207} first apply to three directions
at a time. We pass to a countable family and complete its lines by adjoining
hyperplanes in the dual space.

\subsection{Local tests in three directions}\label{frame208}
We specialize the order comparison of Section~\ref{adj207} to three
directions in a plane.

We prove the test formula.
Keep the common finite scales of Section \ref{ext204}.
For any finite number of additional tests use further
subsequences as necessary. Evaluations specified by a
flag in a limiting identity below mean convergence in
quadratic distance to that flag.

Take three different nodes \(a,b,c\), opposite flags
\(n,n'\) and a test \(\eta\) satisfying
\begin{equation}\label{frameeq208}
 J_a(n;\eta)+J_b(n';\eta)=H(\eta),\qquad
 J_c(y;\eta)=\|y\|^2=\|\eta\|_g^2 .
\end{equation}
For any flag \(z\) split at \(n,n'\) we claim
\begin{align}
 (\eta,\underline z)_g&=\langle y,z\rangle,\nonumber\\
 J_a(z;\eta)&=J_a(n;\eta)+\langle y,z\boxplus n'\rangle .
 \label{eval208}
\end{align}
Here is a quantitative proof. Relax the two equalities
in \eqref{frameeq208} and put
\[
 A=H(\eta)-J_a(n;\eta)-J_b(n';\eta),\qquad
 B=\|y\|^2+\|\eta\|_g^2-2J_c(y;\eta).
\]
Then \(A\ge0\) by the two-node bound and
\(B\ge D_2(y,\eta_c)^2\) by \eqref{Jup11}.
For every split \(z\) we have
\begin{equation}\label{frameerror208}
 -\sqrt{B+2A}\,\|z\|
 \le(\eta,\underline z)_g-\langle y,z\rangle
 \le\sqrt B\,\|z\| .
\end{equation}
The upper bound follows by evaluation at \(c\) and
the Lipschitz bound on pairing. For the lower bound,
the three inputs \(n,n',z\) have output \(z\) off
the nodes, by splitting and cancellation on the bands.
Their generic output agrees with \(\underline z\)
at distance zero, since the constant test gives
pairing at least \(\|z\|^2\) and both norms equal
\(\|z\|\).

By \eqref{support203},
\(J_c(z;\eta)\le(\eta,\underline z)_g+A\).
Apply this to \(\epsilon z\) for \(\epsilon>0\).
Writing \(D=D_2(y,\epsilon z)\) and using \eqref{diff203},
\begin{align*}
 2\epsilon(\eta,\underline z)_g+2A
 &\ge2J_c(y;\eta)-2\|\eta\|_gD\\
 &\ge\|y\|^2-B-D^2
 =2\epsilon\langle y,z\rangle-B-\epsilon^2\|z\|^2 .
\end{align*}
\(g=\langle y,z\rangle-(\eta,\underline z)_g>0\ \Longrightarrow\ \|z\|>0\). Take \(\epsilon=g/\|z\|^2\)
to get \(g^2\le(B+2A)\|z\|^2\), as claimed.
Here any fixed new input can be introduced by further
extraction without changing the target pairings.
Under \eqref{frameeq208} both errors are zero and
\(\eta_c=y\), proving the first line of \eqref{eval208}.

For the second line put \(u=z\boxplus n'\).
Since \(z\) splits at \(n,n'\), so does \(u\), and
\(n\boxplus u=z\) by cancellation on the bands.
The first line applied to \(u\) and \eqref{plus203} give
\[
 J_a(z;\eta)-J_a(n;\eta)\ge
 (\eta,\underline u)_g=\langle y,u\rangle .
\]
Conversely let \(\rho\) be the saturated output
for \(z,n'\) at \(a,b\). The two-node formula gives
\(\rho_c=u\) since \(c\notin\{a,b\}\). Hence
\begin{align*}
 J_a(z;\eta)-J_a(n;\eta)
 &=J_a(z;\eta)+J_b(n';\eta)-H(\eta)\\
 &\le(\eta,\rho)_g\le\langle y,u\rangle
\end{align*}
by \eqref{frameeq208}, \eqref{support203} and evaluation.

\paragraph*{\normalfont\itshape The test for a summand.}
We restrict the order comparison of Section~\ref{adj207} to a direct
summand.

Let \(R\) be extremal, \(R=G+B\) compatibly.
Write \(r_s=z_R(s),g_s=z_G(s),b_s=z_B(s)\) and
\(q(A,D)=[A,D]/2\). We construct a test \(\eta\)
with
\begin{align}
 \|\eta\|_g^2&=q(G,G),\quad \eta_s=g_s,\quad
 H(\eta)=2q(R,G),\nonumber\\
 J_s(g_s;\eta)&=q(G,G),\qquad J_s(r_s;\eta)=q(R,G)
 \qquad(s\in N).
 \label{summand208}
\end{align}
For \(G=R\) take the representative \(w\) of \eqref{w204}.
For a general summand and \(e\in N\) form
\(\eta_e^* = w\boxplus\underline{b_e}\), where the
index denotes a choice of test. For distinct \(s,e,c\)
apply \eqref{eval208} to \(w\) with first two nodes
\(e,s\), third node \(c\), and \(z=b_e\), split by
\eqref{center199}. It gives
\[
 (w,\underline{b_e})_g=-q(R,B),\quad
 \|\eta_e^*\|_g^2=q(R,R)-2q(R,B)+q(B,B)=q(G,G),
 \quad(w,\eta_e^*)_g\ge q(R,G).
\]
The three inputs \(r_s,r_e,g_c\) have test value
on \(w\) equal to \(J_c(g_c;w)\). Since
\(g_c=r_c\boxplus b_e\) by cancellation for \(e\ne c\),
this is at least \(q(R,R)-q(R,B)=q(R,G)\)
by \eqref{plus203}. On \(\underline{b_e}\) their
value is \(-q(R,B)+q(R,B)-q(G,B)=-q(G,B)\).
Thus \eqref{super206} bounds the value on \(\eta_e^*\)
below by \(q(G,G)\).

The opposite two-node bound makes
its first two terms minus the defect nonpositive,
and the final term is at most \(q(G,G)\) by
Cauchy--Schwarz. Both bounds are equalities. This
proves \eqref{frameeq208} for \(\eta_e^*\) with
\(n=r_s,n'=r_e,y=g_c\).

Now \eqref{eval208} for \(z=b_s\) gives
\((\eta_e^*,\underline{b_s})_g=-q(G,B)\), so
\[
 (\eta_e^*,\eta_s^*)_g\ge q(R,G)-q(G,B)=q(G,G).
\]
Both squared norms equal \(q(G,G)\), so
\(d_g(\eta_e^*,\eta_s^*)=0\). Fix \(e\) and put
\(\eta=\eta_e^*\). For each node \(c\), choose distinct
\(i,j\) outside \(\{c\}\), possible even for \(p=2\).
The preceding three-node calculation with \(e,s\)
replaced by \(i,j\) gives \(J_c(g_c;\eta_i^*)=q(G,G)\).
As \(J_c(0;\xi)=0\), \eqref{diff203} gives
\[
 |J_c(g_c;\eta)-J_c(g_c;\eta_i^*)|
 \le\|g_c\|d_g(\eta,\eta_i^*)=0 .
\]
Thus \(J_c(g_c;\eta)=q(G,G)\), and
\(D_2(\eta_c,g_c)^2\le 2q(G,G)-2J_c(g_c;\eta)=0\)
by \eqref{Jup11}.

Apply \eqref{deficit203} with inputs \(r_s,0\) in the order
\(z'=r_s,\ z=0\) and test \(\xi=w\). The deficit vanishes since
\(\|r_s\|^2=\|w\|_g^2=J_s(r_s;w)=q(R,R)\). Hence
\[
 q(R,G)\le(w,\eta)_g\le J_s(r_s;\eta)
 \le\langle r_s,g_s\rangle=q(R,G).
\]
Finally choose \(s,c\) distinct from one another and
from the fixed \(e\). The first equality in
\eqref{frameeq208} for this very test gives
\[
 H(\eta)=J_s(r_s;\eta)+J_e(r_e;\eta)=2q(R,G).
\]
This proves \eqref{summand208} without passing the
defect through a limit in generic distance.

\paragraph*{\normalfont\itshape Testing a different input.}
For \(Z\) compatible with \(R\), apply \eqref{eval208}
(Section~\ref{frame208}) on any three distinct nodes with
\(n=r_s,n'=r_t,y=g_u,z=z_Z(s)\).

The splitting follows from \eqref{center199}.
Thus for the list of \(Z\) we have
\begin{align}
 J_s(z_Z(s);\eta)&=q(R,G)-L(Z,R;G),\nonumber\\
 \mathcal B_{z_Z}(\eta)&=(k-2)q(R,G)-kL(Z,R;G).
 \label{test208}
\end{align}
The second formula and the evaluation and norm
assertions extend to \(G\preceq cR\) for any
\(c>0\) by constructing the test for \(G/c\)
and multiplying it by \(c\). In particular, for
extremal \(P\) compatible with \(R\), use
\(Z=2P/k\), whose output vanishes, to get
\begin{equation}\label{bound208}
 (k-2)q(R,G)\le L(2P,kR;G).
\end{equation}
Here homogeneity in the first two arguments
simultaneously follows by scaling their two flags.

\subsection{Improving an order comparison}\label{improve209}
By varying one of the directions, we refine the comparison of
Section~\ref{frame208}.

We prove the monotonicity step. Suppose \(\mathcal D\) is a compatible
family containing \(X\), closed under nonnegative
rational linear combinations, and containing an
extremal approximant in the sense of \eqref{contact207}
for each of its members. We show that \eqref{sand201}
holds on the positive rationals.

All differences in
bracket calculations below are taken in the Gram
space, with squared norm \(q(U,U)=[U,U]/2\).
An order difference requires a system as in
Section \ref{plane199}.

\paragraph*{\normalfont\itshape First variation.}
Write \(h_A\) for the saturated output of \(z_A\), and \(B_A\) for
\(\mathcal B_{z_A}\). For any two systems \(A,R\) set \(D=\sum_v
D_2(z_A(v),z_R(v))\) and \(\delta=d_g(h_A,h_R)\) along a common subsequence.
By \eqref{support203} (Section~\ref{sub203part2}) and \eqref{diff203},
\begin{align*}
 S(A)^2&=B_A(h_A)\le(h_A,h_R)_g+
 B_A(h_R)-B_R(h_R)+D\delta,\\
 S(A)^2&\le S(R)^2+2(B_A(h_R)-B_R(h_R))+D^2 .
\end{align*}
For the second line expand \(2(h_A,h_R)_g\)
and use \(2D\delta-\delta^2\le D^2\).
If \(R\) is extremal and compatible with \(A\),
use \eqref{test208} for \(G=R\), with
\(h_R=(k-2)w\). Since \(L(R,R;R)=0\),
\begin{equation}\label{first209}
 S(A)^2\le S(R)^2-2k(k-2)L(A,R;R)
                 +k^2q(A-R,A-R).
\end{equation}

\paragraph*{\normalfont\itshape From scalar tests to order.}
By testing the scalar pairings, we recover the order relation of
Section~\ref{frame208}.

Let \(P,R\in\mathcal D\) be extremal and suppose
\(\theta P\preceq R\). For \(G\preceq cR\),
\(c>0\), compatible with \(P,R\), we first show
\begin{equation}\label{test209}
 \theta q(P,G)\le\sigma q(R,G)
 \qquad\big(\sigma\ge\max(\theta,2-p\theta)\big).
\end{equation}
The function \(L\) satisfies a triangle inequality
in its first two entries for a compatible triple.
Indeed add the middle system to both endpoints,
then use subadditivity from Section \ref{order200}
after regrouping. When \(B\preceq A\) and \(G\)
is compatible with both, cancellation gives
\(L(A,B;G)=q(A-B,G)\). Hence \eqref{bound208}
gives
\begin{align*}
 \theta(k-2)q(R,G)&\le L(2\theta P,k\theta R;G)\\
 &\le 2q(R-\theta P,G)+|2-k\theta|q(R,G).
\end{align*}
Rearrange and use
\((2+|2-k\theta|-(k-2)\theta)/2
=\max(\theta,2-p\theta)\).

Suppose now that \(\theta,\sigma\) are nonnegative
rational numbers for which \(\theta P\preceq R\)
and the inequality in \eqref{test209} holds for
all the indicated \(G\). We claim
\(\theta P\preceq\sigma R\). Take small positive
rational \(\epsilon\) with \(\epsilon\sigma<1\)
and set
\[
 U=\theta P-\sigma R,\qquad
 A=\epsilon\theta P+(1-\epsilon\sigma)R .
\]
Choose an extremal approximant \(Q\in\mathcal D\)
to \(A\). By \eqref{order207},
\(G=Q-A\) is a system, compatible with \(P,R\),
and
\[
 G\preceq Q\preceq pA
 \preceq p(\epsilon+1-\epsilon\sigma)R .
\]
Thus \(q(U,Q-A)\le0\). Applying the distance bound
to \(R,Q\) and using equality for \(A,Q\), we have
\begin{align*}
 S(A)^2-S(R)^2
 &\ge 2k\epsilon q(kR-2Q,U)+k^2\epsilon^2q(U,U)\\
 &\ge 2k\epsilon(k-2)q(R,U)
      +(k^2-4k)\epsilon^2q(U,U).
\end{align*}
Here \(q(Q,U)\le q(A,U)=q(R,U)+\epsilon q(U,U)\).
On the other hand cancellation of the common
\((1-\epsilon\sigma)R\) gives
\(L(A,R;R)=\epsilon L(\theta P,\sigma R;R)\).
Combine with \eqref{first209}, divide by
\(2k(k-2)\epsilon\) and let \(\epsilon\downarrow0\).
Then
\[
 L(\sigma R,\theta P;R)\le q(\sigma R-\theta P,R).
\]
Write \(D_0=R-\theta P\) as a system. Add \(D_0\)
to both entries of \(L\). The resulting inequality
is precisely Lemma \ref{sub200} for
\(R\preceq\sigma R+D_0\). Cancel \(D_0\) on
both sides to get the claim. Explicitly, if
\(R+E=\sigma R+D_0\), then \(E\) is compatible
with \(D_0,\theta P\) by the difference formulas,
and subtracting the common coordinate weights
gives \(\theta P+E=\sigma R\).

\paragraph*{\normalfont\itshape Crossing the interval.}
We iterate the improvement of Section~\ref{frame208} across the prescribed
interval.

If \(\theta P\preceq R\) for some \(\theta>1/p\),
then \(P\preceq R\). We give a finite iteration of
the comparison. For \(\theta\ge1\) this is
immediate. Otherwise choose a rational \(x_0\) with
\(\theta^{-1}<x_0<p\). Thus \(x_0>1\) and
\(x_0^{-1}P\preceq R\). Put
\[
 x_{i+1}=\max(1,2x_i-p).
\]
All \(x_i\) are rational and \(1\le x_i<p\).
If \(x_i^{-1}P\preceq R\), take the parameters of
\eqref{test209} to be
\[
 \theta_i=1/x_i,\qquad
 \sigma_i=x_{i+1}/x_i=\max(\theta_i,2-p\theta_i).
\]
The preceding claim gives
\(\theta_iP\preceq\sigma_i R\), hence
\(x_{i+1}^{-1}P\preceq R\) by positive scaling.
Finally
\[
 p-x_{i+1}=\min(p-1,2(p-x_i)),\qquad
 p-x_i=\min(p-1,2^i(p-x_0)).
\]
Thus \(x_i=1\) as soon as \(2^i(p-x_0)\ge p-1\).
The strict initial inequality is used precisely to
make \(p-x_0>0\).

Choose \(P_t\) an extremal approximant to \(tX\)
in \(\mathcal D\) for each positive rational \(t\).
The first assertion of \eqref{sand201} is
\eqref{order207}. For \(s<t<ps\),
\[
 \frac{t}{ps}P_s\preceq tX\preceq P_t,\qquad
 \frac{s}{t}P_t\preceq psX\preceq pP_s .
\]
Both factors exceed \(1/p\) and \(pP_s\) is
extremal. Improving both comparisons proves
\eqref{sand201}. Thus Sections \ref{inc201} and
\ref{unit202} give the weight function construction in
any model with this compatible family.

\subsection{Passing to a countable compatible family}\label{chain210}
We pass from finite lists in Section~\ref{improve209} to a countable
compatible family.

We give the reduction.
Here the distinction between two kinds of maps matters.
An embedding preserves the dimensions and all the
subobject operations, including the actions of scalar
matrices. A weak map \(d\)
preserves order, dimensions, full objects and external
direct sums and satisfies for scalar matrices \(T\)
\[
 T(dA)\le d(TA),\qquad d(T^{-1}B)\le T^{-1}(dB).
\]
Require equivariance when group actions are present.
Use normalized spaces of mass one over the same \(K\).
A weak map takes a flag to the flag of images of its
steps. It preserves individual weight laws, commutes
with rounding and is nonexpanding, since intersections
can only increase in dimension. Pairings can therefore only
increase.

\paragraph*{\normalfont\itshape What survives a weak map.}
If an opposite pair remains opposite, then both pairings with every flag
split at that pair are preserved. Indeed both increase weakly and their sum
is bounded above by zero. The new flag is split by \eqref{opp11}
(Section~\ref{sub31part1}).

\begin{lemma}[Addition under a weak map]\label{res:weak210}
If the weak map \(d\) preserves the pairing of \(x,y\), then
\begin{equation}\label{weak210}
 d(x\boxplus y)=dx\boxplus dy .
\end{equation}
\end{lemma}
\begin{proof}
Set
\[
 g(s,t)=\dim(dx(s)\cap dy(t))-\dim(x(s)\cap y(t))\ge0 .
\]
In this formula \(dx(s)\) denotes the image of the step.
Integrating over \([-R,R]^2\) gives the pairing increment
for weights clipped to \([-R,R]\), since the integral of
the upper indicators is the clipped weight plus \(R\)
and the marginal terms cancel. As \(R\to\infty\)
the increment tends to zero by quadratic convergence. More
precisely, let \(\Delta=\langle dx,dy\rangle-\langle x,y\rangle\)
and let \(\mu_x,\mu_y\) be the two marginal laws.
For \(a,b>0\) and \(s-a<u\le s,\ t-b<v\le t\),
\[
 g(u,v)\ge g(s,t)-\mu_x([s-a,s))-\mu_y([t-b,t)).
\]
Indeed the image intersection increases and the original
intersection increases by at most the sum of the two dimension
increments. Integrating on this rectangle and using
\(g\ge0\) on the rest of the square gives, as \(R\to\infty\),
\[
 0\le g(s,t)\le \frac{\Delta}{ab}
       +\mu_x([s-a,s))+\mu_y([t-b,t)).
\]
For \(\Delta=0\) let \(a,b\downarrow0\). The half-open
intervals exclude even an atom at the cut. By order
and strictness this gives
\[
 d(x(s)\cap y(t))=dx(s)\cap dy(t).
\]
For finite flags take the join over \(s+t\ge a\).
Every term on the right lies in \(d((x\boxplus y)(a))\)
by monotonicity. Hence \(dx\boxplus dy\) lies stepwise
below \(d(x\boxplus y)\). The means agree by additivity
and preservation of the marginal laws. Left continuity
and strictness give equality at every threshold.

Clipping and rounding merely select original steps or
the full and zero objects, so the intersection identity
still applies to the rounded flags. Passing to the limit
by contraction gives \eqref{weak210} in general.
\end{proof}

For interpolation one always has
\begin{equation}\label{gain210}
 S((x_v)_v)\le S((dx_v)_v).
\end{equation}
In fact \(d(W_e)\) satisfies the transformed equations,
by the matrix inequalities and preservation of the
external sums of the allowed coefficient spaces.
More explicitly, take integral inputs of ranges \(r_v\),
put \(R=\sum_v r_v\), and let \(\mu,\mu'\) be the output laws
before and after applying \(d\) to the inputs. For each integer
\(-R\le a\le R\), the dimension formula of Section~\ref{orth205}
gives
\[
 \int (x-a)_+\,d\mu(x)=\dim W_{R-a}
 \le \dim W'_{R-a}=\int (x-a)_+\,d\mu'(x).
\]
Here \(W_0=0\). Both laws have the same mass and the same mean
by \eqref{mean11}. On their integral support
\[
 (x+R)^2=(x+R)+2\sum_{a=-R+1}^{R-1}(x-a)_+ .
\]
Integration proves the squared norm comparison, including
\(R=0\). Apply it to the same clipped mesh on both sides,
using the same Frobenius roots, and pass to the limit by
contraction. This argument compares norms without identifying
the two output flags.
An embedding gives equality and commutes with the
interpolation itself by the finite formulas.

Thus if \(df_0,dh_0\) remain opposite for a line
system, its images give a line system. Equivariance
supplies the other pairs, and the splitting observation
and \eqref{weak210} give the zero pairings and shear
relations, including the sheared basis by transport.
For a compatible family with this property the images
remain compatible with unchanged brackets, and
compatible linear combinations commute with the map.

By \eqref{gain210} the image of an extremal system
is extremal, since the upper bound is unchanged.
Likewise \eqref{contact207} persists: its left side
can only increase while the upper bound on the right
is unchanged by \eqref{center199}. In these assertions
\(d z_X(s)=z_{dX}(s)\) follows by using a basis
starting with \(d_s\) and a second direction.

\paragraph*{\normalfont\itshape The finite extension needed.}
We begin by extending a finite part of the compatible family of
Section~\ref{improve209}.

The following is the remaining finite assertion. Given finitely many mutually compatible systems
with a distinguished member \(A\), one seeks an
equivariant weak map to a further model such that
all their coordinate opposites remain opposite and
there is an extremal approximant to the image of
\(A\) compatible with every image. Assuming this
assertion, start with the single system \(X\).
Enumerate the requests
\[
 (i,j,s,t)\quad(i,j\ge0,\ s,t\in\mathbb Q_{\ge0}),
 \qquad (i)\quad(i\ge0),
\]
repeating every request arbitrarily late, for example
by concatenating the first \(n\) requests for
\(n=1,2,\ldots\). At stage \(n\) the systems have
indices \(0,\ldots,n\). If an index is missing
repeat the zeroth system. For a request of the first
kind adjoin \(sA_i+tA_j\). For one of the second
kind apply the finite assertion, transport the entire
list and append the new approximant. The previous
relations persist by the first subsection.

Use a free ultrafilter on the stages and the coefficient
spaces of Section \ref{equal66}. For fixed stage \(i\)
the composite maps to stages \(n\ge i\) induce a weak
map into the limit. All required inclusions are preserved
because their dimension deficits are zero on this tail.

Each fixed flag has the same law at all later stages,
so clipping and rounding make its image well defined
and show that the maps compose consistently. Every
indexed system has its coordinate opposites preserved
in the limit, since their pairings at every later
stage are the negatives of their fixed squared norms.

For clarity, write \(d_{mn}\) for the composite
from stage \(m\) to \(n\ge m\), with \(d_{mm}=1\),
and \(l_m\) for the map from stage \(m\) to the limit.
For a subobject \(B\) at stage \(m\) and \(h\ge m\),
\[
 l_h(d_{mh}B)=[(d_{hn}d_{mh}B)_{n\ge h}]
             =[(d_{mn}B)_{n\ge m}]=l_mB .
\]
For a fixed flag \(x\) at stage \(m\), put
\(x_n=d_{mn}x\). Its common law \(\mu_x\) gives
\[
 \dim[x_n(b)]-\dim[x_n(a)]=\mu_x([b,a))\longrightarrow0
 \qquad(b\uparrow a).
\]
Hence \eqref{ultracut66} of Lemma~\ref{res:ultracut66} gives \((l_m x)(a)=[x_n(a)]\),
including at atoms, and the composition identity holds
for flags. For a second fixed flag \(y\), put \(y_n=d_{mn}y\).
The squared clipping errors are exactly
\(\int (|t|-R)_+^2\,d\mu_x(t)\) and
\(\int (|t|-R)_+^2\,d\mu_y(t)\), uniformly in \(n\ge m\).
Thus the distance formula of Section \ref{equal66}
and polarization give
\[
 2\langle l_m x,l_m y\rangle
 =\|x\|^2+\|y\|^2-\lim_{\mathcal U,n}d(x_n,y_n)^2
 =2\lim_{\mathcal U,n}\langle x_n,y_n\rangle .
\]
For a coordinate opposite pair each term of the last
limit is \(-\|x\|^2\), which proves the asserted opposition.
In particular \(Y_i=l_m A_i^{(m)}\) is independent
of \(m\ge i\), where \(A_i^{(m)}\) denotes the system
at stage \(m\). For \(i,j\) take \(m\ge\max(i,j)\).
The first subsection applied to the single map \(l_m\)
gives compatibility of \(Y_i,Y_j\).

For a combination
requested at stage \(n\ge\max(i,j)\), \eqref{weak210}
for \(l_{n+1}\) gives \(Y_{n+1}=sY_i+tY_j\).
For an approximant requested at \(n\ge i\), put
\(A=A_i^{(n+1)}\), \(P=A_{n+1}^{(n+1)}\). The image
\(Y_{n+1}\) is extremal and at any fixed node \(v\)
\[
 S(A)\le S(Y_i)
 \le D_2(kz_{Y_i}(v),2z_{Y_{n+1}}(v))
 =D_2(kz_A(v),2z_P(v))=S(A).
\]
Here the upper bound uses \eqref{zero204}, and the
distance equality uses preservation of the brackets.
Thus contact follows without exchanging interpolation
with a limit of varying inputs. The limit list
\(\mathcal D=\{Y_i:i\ge0\}\) contains the image of
\(X\) and satisfies all requests of Section \ref{improve209}.
Sections \ref{improve209}, \ref{inc201} and
\ref{unit202} now give \eqref{model202} for that image.

The finite assertion is proved in Section \ref{match224}.
A weak map need not identify its source with
a submodel closed under all target operations. To
obtain weight functions in the original model one needs
the descent of Sections~\ref{test225}--\ref{descend233}.

\subsection{Symmetric sequences and grading at their center}\label{center211}
We grade a symmetric family of Section~\ref{chain210} at its center and
compare the two halves.

Let \(x_i\), \(i\ge0\), be flags such that each
finite permutation of the indices is realized by
an isometry preserving the origin. We give the
center calculation.

\paragraph*{\normalfont\itshape The center.}
We identify the invariant point of the symmetry group acting on the family
of Section~\ref{chain210}.

For an infinite subsequence define
\[
 F(y)=\limsup_i D_2(x_i,y)^2 .
\]
The norms of the \(x_i\) have common value \(r_0\).
The function is continuous on bounded sets by the
difference of squares, coercive, and satisfies the
strong convexity inequality \eqref{convexflag11}.
Midpoints of a minimizing sequence show that it is
Cauchy. Its limit \(b\) is the unique minimizer, and
applying convexity a fraction \(t\) from \(b\)
toward \(y\), then letting \(t\downarrow0\), gives
\[
 F(y)\ge F(b)+D_2(b,y)^2 .
\]
All finite permutations fix \(b\), since they do
not affect the limsup. Thus \(D_2(x_i,b)\) is
constant on the entire original sequence. Applying
this observation also to the minimizer for the
full sequence shows that the two minima are equal
and their minimizers coincide.

In particular this
center belongs to the closed convex hull of every
tail, since projection to that hull cannot increase
any tail distance. It is fixed by every isometry
fixing the sequence eventually.

Minimizing along the ray \(tb\) at \(t=1\) gives
\(\langle x_i,b\rangle=\|b\|^2\) by expanding the
square, also true for \(b=0\). Hence
\[
 F(b)=r_0^2-\|b\|^2=:r^2 .
\]
If \(\langle x_i,y\rangle\) is constant eventually,
the variance inequality gives
\(\langle x_i,y\rangle\le\langle b,y\rangle\)
there. More generally the limsup of the pairings
has this upper bound by taking a subsequence
attaining it. If all sufficiently late \(x_i\)
split at a fixed opposite pair, so does \(b\)
by closed convexity.

Under this splitting hypothesis,
if each of the two pairings is eventually constant,
it is preserved at the center. Indeed the bound on
the limsup applies to both pairings, and both sums
are zero by splitting.

The center of \(x_i(r')=r'b\boxplus x_i\),
\(r'\ge0\), is \((1+r')b\). To see this divide
by \(1+r'\). The resulting points are at fraction
\(\lambda=1/(1+r')\) along the segments from
\(b\) to \(x_i\). A center of radius less than
\(\lambda r\) in the limsup would give a center
for the original sequence of radius less than
\(r\) by the triangle inequality. The point \(b\)
attains \(\lambda r\), giving the assertion.

\paragraph*{\normalfont\itshape Centered flags on the grading.}
Let \(c\) be the limiting grading at \(b\) of \eqref{gradedlim11}
(Section~\ref{sub45part1}), \(b^+=cb\), and \(b^-\) the opposite given by
the negatives of the band weights.

Write \(c y\) for the image of \(y\).
Every image is split at \(b^+,b^-\), and
\[
 \langle cy,b^+\rangle=\langle y,b\rangle,\qquad
 D_2(cx,cy)=\lim_{t\to\infty}D_2(tb\boxplus x,tb\boxplus y).
\]
These follow from the component dimensions and
\eqref{gradedlim11}. In particular \(c\) commutes
with adding \(tb\) by \eqref{weak210} of Lemma~\ref{res:weak210}. Put
\(q_i=c x_i\boxplus b^-\). Then
\(\langle q_i,b^+\rangle=0,\ \|q_i\|^2=r^2\).

We claim, for every ordered list of distinct indices,
\begin{equation}\label{ave211}
 \|(\cdots((q_{i_1}\boxplus q_{i_2})\boxplus
 q_{i_3})\cdots)\boxplus q_{i_n}\|^2\le nr^2 .
\end{equation}
Fix a finite set \(I\) of earlier indices and
\(j\notin I\). Let \(C\) be the cone of flags
fixed by all origin-preserving isometries fixing
\(b\) and the \(x_i\) for \(i\in I\). It contains
these flags and is closed under nonnegative dilation
and sums.

Indeed an origin-preserving isometry
\(f\) satisfies \(f(\lambda x)=\lambda f(x)\)
for \(0\le\lambda\le1\) by uniqueness of segments,
then for \(\lambda>1\) by applying this to \(\lambda x\)
at \(1/\lambda\). It preserves midpoints, hence sums. For \(y\in C\), transpositions outside
\(I\) give constant pairings of \(tb\boxplus y\)
with \(tb\boxplus x_j\) as \(j\) varies outside
\(I\). The preceding center bound gives
\[
 \langle tb\boxplus y,tb\boxplus x_j\rangle
 \le(1+t)\langle tb\boxplus y,b\rangle
 =(1+t)(t\|b\|^2+\langle y,b\rangle).
\]
For the last equality use the joint weights of
\(y,b\). Expanding squared distances and letting
\(t\to\infty\) gives
\[
 D_2(cy,cx_j)^2\ge\|y\|^2+r_0^2-2\langle y,b\rangle .
\]
Therefore \(\langle cy\boxplus u b^-,q_j\rangle
\le0\) for every \(u\ge0\) by translation on the
bands.

The closure of the set of these \(cy\boxplus u b^-\)
is closed under addition. Indeed for \(y,z\in C\)
write \(Y=tb\boxplus y,\ Z=tb\boxplus z\).
By midpoint convexity and contraction,
\[
 D_2(c(Y\boxplus Z),cY\boxplus cZ)^2
 \le D_2(Y,Z)^2-D_2(cY,cZ)^2\longrightarrow0 .
\]
The second distance on the right is \(D_2(cy,cz)\).
Translate the two flags on the left by
\((2t+u+v)b^-\). The first belongs to the indicated
set and the second equals
\((cy\boxplus u b^-)\boxplus(cz\boxplus v b^-)\),
by scalar band translation. This proves the claim
by continuity. Since the set contains all \(q_i\)
for \(i\in I\), their successive sum has nonpositive
pairing with \(q_j\). Induction using the norm
identity proves \eqref{ave211}.

In fact the same closure contains every \(a_i q_i\)
for \(i\in I\), \(a_i\ge0\), by taking \(y=a_i x_i\),
\(u=a_i\). The nonpositive pairing with \(q_j\)
remains nonpositive with \(a_jq_j\). Thus for any
ordered finite set \(J\), writing \(Q\) for the
successive sum of the \(a_iq_i\), we obtain
\[
 \|Q\|^2\le r^2\sum_{i\in J}a_i^2,\qquad
 \sum_{i\in J}a_i\langle q_i,\xi\rangle
 \le\langle Q,\xi\rangle\le\|Q\|\|\xi\|.
\]
Choose \(a_i=\langle q_i,\xi\rangle_+\). The left
side of the second inequality is \(\sum a_i^2\),
so cancellation when this is positive gives
\[
 \sum_{i\in J}\langle q_i,\xi\rangle_+^2
 \le r^2\|\xi\|^2 .
\]
Suppose the swaps act on the grading by isometries
\(g_i\) preserving the origin with \(g_i q_0=q_i\).
If \(D_2(g_i\xi,\xi)\le\delta\) on \(J\), then
\[
 \langle q_i,\xi\rangle\ge
 \langle q_i,g_i\xi\rangle-r\delta
 =\langle q_0,\xi\rangle-r\delta,\qquad
 |J|\,(\langle q_0,\xi\rangle-r\delta)_+^2
 \le r^2\|\xi\|^2 .
\]
The first inequality follows by expanding squared
distances to \(tq_i\), using the triangle inequality
and dividing by \(2t\) as \(t\to\infty\).
For swaps fixing \(\xi\) at all sufficiently late
indices take \(\delta=0\) and \(|J|\to\infty\).
Consequently \(\langle q_0,\xi\rangle\le0\).

\subsection{Completing a family of lines by hyperplanes}\label{dual212}
By adjoining hyperplanes in the dual space, we complete the family of lines
in Section~\ref{center211}.

Consider an equivariant projectively invariant assignment
\(Q(d)\) on the nonzero vectors of \(V\) with centered
values, orthogonality on independent vectors and the
first shear relation of \eqref{shear198}. Suppose
\begin{equation}\label{tail212}
 \langle Q(e_0),\xi\rangle\le0
 \quad\text{if the swaps of zero with all sufficiently
 large indices fix }\xi .
\end{equation}
We give the construction. After an equivariant weak map, these
lines extend to a system. Moreover any old system
\(A\) whose coordinate pair at zero splits \(Q(e_0)\)
and \(Q(e_1)\) survives and is compatible with the
extension.

\paragraph*{\normalfont\itshape Summing on a subspace.}
For a basis of a finite subspace \(U\), start at zero and add its line flags
successively. Let the result be \(T(U)\) for the moment with this basis and
order understood. Put \(m=\|Q(e_0)\|^2\). If \(d\notin U\), the pairing with
\(Q(d)\) is nonnegative by superadditivity and is at most zero by
\eqref{tail212} (Section~\ref{dual212}): move \(d\) to \(e_0\) and the basis
of \(U\) to subsequent coordinates.

Thus the squared norm of the successive sum is
\(m\dim U\) by induction. Two orders of the same
basis give sums pairing to at least \(m\dim U\),
by expanding both sides by superadditivity and
keeping the matching terms. They therefore agree.
To perform an elementary shear first place the
affected pair first in the order and use
\eqref{shear198} transported to that pair.
Together with rescaling and permuting this proves
basis independence and equivariance.

For \(C\subset U\), start the basis with one
of \(C\). Pairing the resulting sum with \(T(C)\)
gives at least \(m\dim C\). For the reverse bound
pair the same sum with \(T(U)\). Each additional
basis vector pairs with \(T(U)\) to at least \(m\)
by superadditivity. Hence
\[
 \langle T(U),T(C)\rangle=m\dim C,\qquad
 \langle T(U),T(W)\rangle\ge m\dim(U\cap W).
\]
For the latter start both bases with the same
basis of the intersection and expand the pairings.

\paragraph*{\normalfont\itshape The grading at the total flag.}
We grade by the sum of the flags in Section~\ref{center211} before
adjoining the dual family.

For \(E=\langle e_0,\ldots,e_{n-1}\rangle\)
use the limiting grading \(c_n\) at \(T(E)\).
Write \(Z=c_nT(E)\), \(Z^-\) its band opposite,
and for \(U\subset E\) put
\[
 D(U)=c_nT(U)\boxplus Z^-,\qquad
 L(d)=c_nQ(d)\quad(0\ne d\in E).
\]
For \(U\) a hyperplane in \(E\), \(d\in E\setminus U\),
one has \(T(U)\boxplus Q(d)=T(E)\).
The pairings with \(T(E)\) add to its squared
norm, so \eqref{comm66} gives
\(c_nT(U)\boxplus L(d)=Z\). All images split at
\(Z,Z^-\). Translation on bands gives
\(D(U)\boxplus L(d)=0\). In addition,
\begin{align*}
 \|D(U)\|^2&=m(n-\dim U),\\
 \langle D(U),D(W)\rangle&\ge
 m\big(n-\dim U-\dim W+\dim(U\cap W)\big),\\
 \langle L(d),D(U)\rangle&\ge0\qquad(0\ne d\in U).
\end{align*}
These follow by expanding the translations, using
preservation of the pairing with the grading flag
and increase of the other pairings.

For independent \(u,v\in E\) take a hyperplane
\(U\) containing \(u\) and missing \(v\). Both
pairings of \(L(u)\) with \(L(v),D(U)\) are
nonnegative and their sum is nonpositive by
opposition. Hence both vanish. In particular
\eqref{weak210} preserves the shear on lines.
For distinct hyperplanes \(U,W\) take \(u\in
W\setminus U\). Since \(L(u),D(U)\) are opposite
and \(\langle L(u),D(W)\rangle=0\), the pairing
of the two translated hyperplane flags is zero.
Furthermore
\[
 D(U)\boxplus D(W)=D(U\cap W).
\]
Indeed both sides have squared norm \(2m\) and
their pairing is at least \(2m\) by the preceding
bounds. This proves the dual shear, because the
intersection depends only on the span of the
two defining forms.

\paragraph*{\normalfont\itshape Removing the finite block.}
Take the coefficient ultralimit in \(n\) as in
Section \ref{chain210}, with the maps \(c_n\).

The stabilizer of \(E\) preserves \(T(E)\) and
acts on each grading. Every fixed \(g\in G\) is
in this stabilizer eventually. Thus we get the
equivariant weak map and may use
\[
 F(d)=\lim_{\mathcal U}c_n Q(d),\qquad
 H(\phi)=\lim_{\mathcal U}D(E\cap\ker\phi).
\]
For the latter choose a fixed \(d\) with
\(\phi d\ne0\). The translated flag is eventually
opposite to \(c_n Q(d)\), so its weight law is
the reflected law of \(Q(d)\). Write \(\mu\) for this reflected
law. Clipping to \([-A,A]\) and rounding with mesh \(\eta\)
changes any such flag by distance at most
\[
 \left(\int_{|t|>A}t^2\,d\mu(t)\right)^{1/2}+\eta .
\]
This bound is independent of \(n\) on the tail, even if the norms
of the total flags are unbounded. For finitely many fixed inputs
take the intersection of their tails. The identities for their
bounded step approximations pass through the coefficient
ultralimit, and the metric errors vanish as \(A\to\infty\)
and \(\eta\downarrow0\).
The preceding identities give all axioms.

For an old pair \(f_0^A,h_0^A\) as in the assertion,
all \(Q(e_i)\) split there by permutations fixing
zero. Hence so does \(T(E)\). In detail, let \(P\)
be a cut projection of the old pair with image
\(A\) and kernel \(B\). It preserves each step of
\(T(E)\).

On any band \(U/V\) of a finite grading
by those steps it induces a projection with image
\(((U\cap A)+V)/V\) and kernel \(((U\cap B)+V)/V\).
Indeed decompose \(U\) and \(V\) separately using
\(P,1-P\), then take the quotient. The two indicated
subspaces are exactly the grades of the upper step
and its complementary open step, using dimension
continuity for the open step.

Thus all complementary
cuts stay complementary, first on each finite grading
and then in the limit. Equivalently the two joint
weights sum to zero almost surely, since the cuts
at rational thresholds already determine this event.
This proves that the old pair remains opposite.

Thus the split flags
\(Q(e_i)\) retain splitting by Section \ref{chain210}.
The opposite of the grading weight also splits
at the image pair, by the band decomposition.
For \(i=0,1\) the kernels of the coordinate forms
have coordinate bases, so \(D(E\cap\ker e_i^*)\)
splits there as well. Taking the limit proves
the asserted compatibility.

\section{Shears and extremal approximation}\label{topic57}
A norm identity forces the shear required in Section~\ref{inc201}. We obtain
the identity by minimizing ranks and combining two families of planes.

\subsection{The norm test forcing a shear}\label{shear213}
We show that equality in the norm comparison of Section~\ref{dual212}
determines a shear.

\begin{inputclaim}[Interpolation of flags with equal pairings]\label{res:eqang213}
For \(k=p+1\) inputs \(u_s\) of common squared norm
\(m\), suppose that every distinct pair has pairing
\(t\). Then
\begin{align}
 S(u)^2&\le(p^2+1)m+2pt,\label{eqang213}\\
 S(u)^2=(p^2+1)m+2pt&\quad\Longrightarrow\quad
 u_a\boxplus u_b=u_a\boxplus u_s
 \qquad(a,b,s\text{ distinct}).\nonumber
\end{align}
\end{inputclaim}
\begin{proof}
Fix \(a\ne b\) and write \(U=u_a\boxplus u_b\).
For \(s\notin\{a,b\}\) one has
\[
 \langle U,u_a\rangle=m+t,\qquad
 \langle U,u_s\rangle\le
 \langle U,u_a\boxplus u_s\rangle-(m+t)\le m+t .
\]
The first equality follows from the joint weights
of two flags and the last inequality from the
common squared norm \(2m+2t\) of the two sums.
Equality throughout forces the sums to agree.

We use the averaging inequality, with \(l=k-2=p-1\). First take a common
scale \(q=p^j\) as in Section \ref{ext204}. Write
\(v_i=q^{-1}v_i^{\rm int}\) for the rounded inputs,
\(h\) for their normalized saturated output and
\(h_s\) for its one-jet flag at the rooted point
of \(s\).

Put \(U_j=v_a\boxplus v_b\) and
\(S_j=\|h\|_g=\|h_s\|\). The rounding need not
preserve equal norms or pairings. For \(s\ne a,b\),
the two-node output evaluated at \(s\) is \(U_j\).
Apply \eqref{support203} to this pair, increase the
generic pairing by evaluation, and use \eqref{Jup11}
at \(s\). In the normalization of Section \ref{ext204},
\begin{align*}
 J_a(v_a;h)+J_b(v_b;h)-H(h)+lJ_s(v_s;h)
 &\le \langle h_s,U_j\rangle+l\langle h_s,v_s\rangle\\
 &\le S_j\|U_j\boxplus l v_s\| .
\end{align*}
In the average over \(s\ne a,b\) each of the other
local terms occurs once with coefficient \(l/l=1\).
Thus \eqref{Jenergy11} gives
\[
 S_j^2\le \frac{S_j}{l}\sum_{s\ne a,b}\|U_j\boxplus l v_s\|.
\]
Now \(S_j\to S(u)\) and \(v_i\to u_i\) in quadratic
distance. By contraction in each summand,
\[
 S(u)^2\le\frac{S(u)}l\sum_{s\ne a,b}\|U\boxplus l u_s\|.
\]
This requires no limiting choice of the flags \(h_s\).
In fact the gap in \eqref{eqang213} controls all the
shear errors for the fixed pair \(a,b\). Put
\(N_s=\|U\boxplus l u_s\|,\ V_s=u_a\boxplus u_s\)
and \(B=(p^2+1)m+2pt\). For each \(s\ne a,b\),
\begin{align*}
 D_2(U,V_s)^2
 &=4(m+t)-2\langle U,V_s\rangle
 \le 2(m+t-\langle U,u_s\rangle),\\
 B-N_s^2
 &=B-2(m+t)-l^2m-2l\langle U,u_s\rangle
 =2l(m+t-\langle U,u_s\rangle).
\end{align*}
The first inequality uses \eqref{superflag11} and the last
identity uses \(l=p-1\). Thus \(N_s^2+lD_2(U,V_s)^2\le B\).
The averaging inequality says
\(\sum_{s\ne a,b}(S(u)^2-S(u)N_s)\le0\). Doubling and using
\(2(S^2-SN)=S^2-N^2+(N-S)^2\) gives
\begin{equation}\label{shearbound213}
 \sum_{s\ne a,b}D_2(U,V_s)^2+
 \frac1l\sum_{s\ne a,b}(N_s-S(u))^2\le B-S(u)^2 .
\end{equation}
This proves both assertions of \eqref{eqang213}, including
the case \(S(u)=0\), since \(l>0\).
\end{proof}

\begin{lemma}[Energy of a full line system]\label{res:full213}
For a full line system \(A\) write
\(M(A)=S((F_A(d_s))_s)^2\). By \eqref{center199},
\begin{equation}\label{full213}
 M(A)=\frac{k^2}{2}|A|^2+S(A)^2 .
\end{equation}
\end{lemma}
\begin{proof}
The common translation \(V_A/2\) at each
node translates the output by \(kV_A/2\).
Its pairing with the centered output is zero,
since on each scalar band the output mean is the
sum of the input means, and \eqref{center199}
gives the sum of pairings zero. Approximate the
plane weights on finitely many common bands as
in \eqref{shiftI11}. Since \(\|V_A\|^2=2|A|^2\),
this proves the formula. In particular extremality
is equivalent to \(M(A)=(p^2+1)|A|^2\).
\end{proof}

Suppose an equivariant family \(Q\) as in Section
\ref{dual212} has reached this latter bound on the
plane, and is compatible there with the coordinate
pairs of an old system \(A\) in the sense required
in that section. Its completion \(P\) remains
extremal by \eqref{gain210} and \eqref{eqang213}.
If before completion
\[
 2D_2(Q(e_0),k f_0^A/2)^2\le S(A)^2,
\]
then after completion \(P\) is an extremal
approximant to the image \(A'\). Indeed the left
side can only decrease and the right can only
increase. By \eqref{center199} the new left side is
\(D_2(2z_P(s),kz_{A'}(s))^2\), an upper bound
for \(S(A')^2\) by \eqref{zero204}. Thus equality
is forced.

\subsection{Extracting an extremal approximant from a plane family}\label{extract214}
We use the shear criterion of Section~\ref{shear213} to obtain an extremal
approximation from a family of planes.

We isolate the numerical input. Work with the coordinate zero singled
out. The tail action of \(G\) on coordinates
\(1,2,\ldots\) sends \(e_{i+1}\) as prescribed by
the action on \(e_i\) after shifting. Fix a compatible
finite family of systems with distinguished member
\(X\), and use \(f_i,h_i\) for its coordinates.
Put
\[
 m=|X|^2,\quad k=p+1,\quad \lambda=k/2,\quad
 t=p/k,\qquad M=M(X)=k^2m/2+S(X)^2 .
\]
Suppose that \(U(d)\), \(d\ne0\), is projectively
invariant and equivariant for the tail action on
the target. Write \(U_i=U(e_i)\). The required
conditions are
\begin{align}
 \operatorname{av}(U_0)&=0,\qquad \|U_0\|^2=M,\qquad
 \langle U_0,f_0\rangle+\langle U_0,f_1\rangle=km,
 \label{cond214}\\
 S((U(d_s)\boxplus t h_0)_s)^2
 &\ge(p^2+p+1)(M-pm).\label{large214}
\end{align}
Also require \(U_0\) to split at the coordinate
pairs of each system at indices \(0,1,2\).
For \(b\) the center of \((U_i)\) define
\[
 u=b\boxplus\lambda h_0,\qquad
 \sigma=U_0\boxplus\lambda V_X^-,\qquad
 g=\langle U_0,f_0\rangle-\lambda m .
\]
We first prove \(\|u\|^2\ge S(X)^2/2\), then show
that equality suffices to construct the desired
approximant for the shifted systems.

\paragraph*{\normalfont\itshape Center identities.}
We compute the pairings of the center against the directions of
Section~\ref{shear213}.

The center is fixed by the whole tail group, since
every element fixes the sequence eventually.
For any old system \(A\) the flags \(U_i\) split
at the zeroth pair and at each positive coordinate
pair, by permuting the tail. So does \(b\).

For a positive coordinate \(j\) the two pairings
of \(b\) with \(f_j^A,h_j^A\) vanish. Indeed each
is independent of \(j\) and is nonpositive by the
averaging proof of \eqref{gram199}. At zero both
pairings agree with those of \(U_0\) by the center
identity of Section \ref{center211}. Thus
\begin{align}
 \|b\|^2&=\lambda^2m+kg+\|u\|^2,\qquad
 \|\sigma\|^2=S(X)^2,\qquad
 \langle\sigma,u\rangle=\|u\|^2 .
 \label{cent214}
\end{align}
Indeed \(\langle U_0,b\rangle=\|b\|^2\).
Translating both entries on the commuting bands
at zero and one gives for the last pairing
\(\|b\|^2-2\lambda(\lambda m+g)+\lambda^2m\).
For the norm of \(\sigma\) use
\(M-2\lambda km+2\lambda^2m\).

Grade at \(b\) by the map \(c\) of Section
\ref{center211}. The grading is equivariant for
the tail group. Put
\[
 Q(d)=cU(d)\boxplus b^-,\qquad
 N_0=M-\|b\|^2 .
\]
All \(Q(d)\) are centered, since the zero mean
flags form a closed convex set. Transitivity
and the center identity give
\(\|Q(d)\|^2=N_0,\ \langle Q(d),cb\rangle=0\).
Moreover \eqref{tail212} holds by \eqref{ave211},
so the common cross pairing \(r\) on distinct lines
is nonpositive. At every old coordinate pair the
grading preserves opposition since \(b\) splits
there.

The old cut projections act on each grading
band and commute with \(b^+,b^-\) there. Thus
\(Q(e_i)\) splits at all such image pairs with
pairing equal to the old pairing of \(U_i\) minus
that of \(b\). The same assertion at coordinate
zero holds for all \(Q(d)\) by the tail action.

\paragraph*{\normalfont\itshape The two norm comparisons.}
All \(Q(d_s)\) split at the opposite pair with positive entry \(Z=cb\boxplus
t\,ch_0\), and pair to zero with \(Z\) by the preceding subtraction. Here
\(ch_0\) means the image of \(h_0\). The images of the inputs in
\eqref{large214} (Section~\ref{extract214}) are \(Q(d_s)\boxplus Z\) by
\eqref{weak210} and band translation. Hence by \eqref{gain210} and the
calculation of \eqref{full213} of Lemma~\ref{res:full213},
\[
 (p^2+p+1)(M-pm)\le
 S((Q(d_s))_s)^2+k^2(\|b\|^2+t^2m-2t(\lambda m+g)).
\]
Subtract the last term. Substituting
\(kt=p,\ k=2\lambda,\ kg=\|b\|^2-\lambda^2m-\|u\|^2\)
gives
\begin{align*}
 (p^2+1)N_0+p(S(X)^2-2\|u\|^2)
 &\le S((Q(d_s))_s)^2\\
 &\le(p^2+1)N_0+2pr
\end{align*}
by \eqref{eqang213} of Proposition~\ref{res:eqang213}. In detail, writing \(B=\|b\|^2\)
and \(E=S(X)^2\), the subtracted quantity is
\(k^2 B+p^2m-2pk(\lambda m+g)\). Hence the lower endpoint is
\begin{align*}
 &(p^2+p+1)(M-pm)-k^2B-p^2m+2pk(\lambda m+g)\\
 &\qquad=(p^2+1)(M-B)+p(M-2B+2kg)\\
 &\qquad=(p^2+1)N_0+p(E-2\|u\|^2).
\end{align*}
If \(L_1,L_2\) are the nonnegative differences in these two
inequalities (middle minus lower, upper minus middle), then
\[
 2p(\|u\|^2-E/2)=L_1+L_2-2pr\ge0 .
\]
If \(\|u\|^2\le E/2\), then \(r=0\) and both differences vanish. Section
\ref{shear213} supplies the shear. Furthermore
\[
 D_2(Q(e_0),\lambda\,cf_1)^2
 =N_0+\lambda^2m-2\lambda(\lambda m-g)
 =S(X)^2-\|u\|^2=S(X)^2/2 .
\]
Here \(\langle Q(e_0),cf_1\rangle=\langle U_0,f_1\rangle\)
by the zero pairing of \(b\) at one.
Restrict each old system to the tail, using forms
extended by zero on the missing coordinate.
Its original plane norm is unchanged by a
permutation. After grading its plane norm can
only increase. Apply Sections \ref{dual212}
and \ref{shear213} to get a compatible extremal
approximant for the shifted distinguished system
after the two weak maps.

\subsection{Invariant flags after minimizing ranks}\label{minimal215}
We minimize the ranks in Section~\ref{extract214} and identify the flags
fixed by the stabilizer.

We prove the preparation for a finite compatible family. In this subsection all weak maps preserve the opposite pairs
at zero of that family, hence their translates.
We seek a generated model with the following
property. For any \(G\)-invariant flag \(v\)
there is an embedding of its coefficient system
into a further one in which \(v\) has an opposite
\(v'\) such that every embedded flag splits at
\(v,v'\). The embedding for this assertion need
not respect the group.

\paragraph*{\normalfont\itshape Minimization.}
We minimize the ranks subject to the equality conditions of
Section~\ref{extract214}.

Fix an infinite cardinal \(\kappa\) at least the cardinality
of the union of the source sorts, the scalar field, the acting
group and the signature. Restrict each target to the closed
system generated by the image. Starting with the image, adjoin
all finite operations, translates and limits of convergent
sequences. Iterating through the countable ordinals suffices,
since a countable family of stages has countable supremum.
Each stage and their union have size at most \(\kappa^{\aleph_0}\),
as \((\kappa^{\aleph_0})^{\aleph_0}=\kappa^{\aleph_0}\).
If a defining axiom requires an auxiliary element, include one
choice for each tuple at each stage. Restriction preserves the
ranks and distances of the image. Relabeling each sort inside
a fixed set of this size leaves a set of maps. We make the same
restriction after taking an ultralimit.

Alternatively the rank vectors themselves lie in a fixed
product of intervals, one interval \([0,m]\) for each test
with \(m\) output coordinates. The size bound above allows
a simultaneous choice of realizing maps for a chain of
these vectors. The pointwise order is imposed on the vectors.

For every equivariant weak map \(d\) satisfying
the requirement, record the ranks
\[
 r_d(T;A_1,\ldots,A_l)
 =\dim T\Big(\bigoplus_{i=1}^l dA_i\Big)
\]
for all finite scalar matrices and arbitrary
one-coordinate subobjects in the source.
Composition with another allowed map can only
decrease each rank by the image inequality.
There is a pointwise minimal vector of ranks.
Indeed the identity gives a nonempty set.
For any nonempty descending chain take a realizing
map for each vector and an ultrafilter containing all the lower
tails. Such an ultrafilter exists by the finite intersection
property~\cite[p.~2]{Kruckman}.

Let \(D\) be the chain, with chosen maps \(d_\alpha\).
For each arity set \(d_*A=[d_\alpha A]\) in the coefficient
limit of Section~\ref{equal66}. Dimensions are constant.
Products, the full object and equivariance pass componentwise.
For example the two directed distances
\[
 \partial(Td_\alpha A,d_\alpha(TA)),\qquad
 \partial(d_\alpha(T^{-1}B),T^{-1}d_\alpha B)
\]
vanish for each \(\alpha\), hence also in the quotient.
The same argument gives order preservation. Thus \(d_*\)
is a weak map. For a fixed source flag \(x\) its law is
unchanged, so \eqref{ultracut66} gives
\((d_*x)(t)=[(d_\alpha x)(t)]\) at every threshold.
Polarization of the distance formula in Section~\ref{equal66}
therefore gives
\[
 \langle d_*x,d_*y\rangle
 =\lim_{\mathcal U,\alpha}\langle d_\alpha x,d_\alpha y\rangle .
\]

The required pairs therefore remain
opposite. The rank of each test is the ultralimit
of the ranks, hence their infimum. Indeed, for each test \(T\)
write \(a_T=\inf_d r_d(T)\) along the chain, suppressing the
subobjects. For any \(\epsilon>0\), choose \(d_T\) with
\(r_{d_T}(T)<a_T+\epsilon\). The entire lower tail then satisfies
\(a_T\le r_d(T)<a_T+\epsilon\). A finite set of tests shares
such a tail by total ordering, so the same ultrafilter gives
all coordinates of the lower bound. The empty chain
has the identity as a bound. The minimal-element
form of Zorn's lemma~\cite[0.2]{Folland} gives the assertion. Fix
such a map \(d\) with target \(M_1\).

Within \(M_1\) take the closed coefficient system
\(M_0\) generated by all line and hyperplane
steps of the image family, using only nonzero
vectors and nonzero finitely supported forms,
and the full object. This system is invariant
by equivariance. The generated closure is taken
in every finite power, as in Section \ref{off195}.

We check the restriction of the family itself. Write \(\iota:M_0\to M_1\)
for the inclusion. For a line or hyperplane flag \(x\) in the
image family take the unique preimages of every step,
\(\iota x_0(t)=x(t)\). They are nested, since \(\iota\)
preserves meets and is injective.

The step metric is unchanged,
so left continuity and the two endpoint limits hold in \(M_0\).
The laws agree and hence the second moment is finite. For any
two such flags,
\[
 d_{M_0}(x_0(s)\wedge y_0(t))=d_{M_1}(x(s)\wedge y(t)).
\]
This gives equality of joint laws and of pairings. Finite flag
sums commute with \(\iota\) by the join formula, and arbitrary
sums of two flags do so by clipping, rounding and continuity.
All the equivariance and addition identities therefore pull
back by injectivity. Oppositeness and the orthogonality
relations pull back by the pairing and norm formulas.
This gives the compatible family in \(M_0\) on all the
nonzero arguments in its definition.

\begin{junction}[Rigidity at minimal rank]\label{junction:rigid}
For the minimizing map \(d\) above, every equivariant weak map
\(c\) from \(M_1\) preserving the prescribed opposite pairs of
the image family restricts to an embedding of \(M_0\).
\end{junction}
\begin{proof}
For every test with inputs \(A_i\) one has
\[
 T\bigl(\bigoplus_i cdA_i\bigr)\le
 c\Bigl(T\bigl(\bigoplus_i dA_i\bigr)\Bigr),
 \qquad r_{cd}(T;A_i)\le r_d(T;A_i).
\]
The composite is allowed since \(c\) preserves the prescribed
image pairs. Since \(r_{cd}\le r_d\) pointwise, minimality gives
equality for every test. Each generator is \(B_i=dA_i\) in arity
one, since the image flag is defined stepwise. This includes
the full object. Repeated occurrences may use distinct copies
of the same \(A_i\). A finite expression on these generators has a presentation
\[
 \{Tz:z\in\bigoplus_i B_i,\ Az=0\}.
\]
Here the \(B_i\) are generators or full. Indeed
a sum uses independent variables and adds the
outputs, an intersection imposes equality of the
two outputs, an image composes the output, and an
inverse image introduces free variables with their
specified image equal to the old output. External
sums concatenate the variables. The dimension of
this expression is
\[
 \operatorname{rank}\binom A T\Big|_{\oplus B_i}
 -\operatorname{rank}A\Big|_{\oplus B_i}
\]
since projection onto the first component maps the image of
\(\binom A T\) onto the image of \(A\) with kernel
\(0\oplus T(\ker A\cap\bigoplus_i B_i)\).
Both ranks are among the tests, so the dimension is unchanged
on replacing every \(B_i\) by \(cB_i\).
To compare objects, induct on the expression.
For a sum or an image the new expression lies
in the image under \(c\) of the old one. For an
intersection or inverse image the inclusion is
reversed.

For instance, writing \(E,F\) for two previously constructed
objects, the induction hypothesis identifies the new operands
with \(cE,cF\). Thus
\[
 cE+cF\le c(E+F),\qquad c(E\cap F)\le cE\cap cF .
\]
The same two inclusion directions hold for images and inverse
images by the weak map axioms. Direct sums are preserved.
In either direction the rank calculation gives the dimension
of the new expression, and dimension preservation gives that
of the image of the old expression. Strictness makes the
inclusion an equality. Finally,
\(c(A\cap B)\le cA\cap cB\ \Longrightarrow\ \Delta(cA,cB)\le\Delta(A,B)\). On finite expressions this
is equality by the intersection calculation, so \(c\) is
isometric on the closure.

The scalar matrix operations there
commute with \(c\) by contraction of images and inverse images.
\end{proof}

\paragraph*{\normalfont\itshape An invariant grading.}
We grade by a flag invariant under the stabilizer from
Section~\ref{minimal215}.

Let \(v\in M_0\) be invariant. Each step splits
at each old pair at coordinate zero. Indeed
approximate the step by a finite expression in
the generators. Choose \(j\) outside the supports
of all its vectors and forms. Every generating
step in the expression splits at each old pair
at \(j\), by compatibility in a coordinate basis
adapted to that vector or form and leaving the
\(j\)-th axis and complementary hyperplane fixed.

Splitting passes through the expression by the
projection argument of Section \ref{opp197}.
Swap \(j\) with zero. The distance to the step
of \(v\) is unchanged, and closedness gives the
assertion.

Grade the whole of \(M_1\) at \(v\). This gives
an equivariant weak map \(c\), since the cuts of
\(v\) are fixed. Each old opposite pair remains
opposite. Indeed its cut projections preserve
all the steps of \(v\), so on each successive
quotient they still give complementary projections
with the images of the old upper and lower steps
as their summands.

Thus the two graded flags have complementary upper and
opposite open cuts at every level. Their joint weights are
opposite, so their pairing equals the negative squared norm
at every finite grading. It has the same value in the limit
by the fixed-law distance formula of Section~\ref{equal66}.
Hence \(c\) is allowed and embeds \(M_0\) by
Lemma~\ref{junction:rigid}.

For the grading itself, let \(Z_m\) be the staircase approaching
\(v\), and \(R_m\) the finite grading. The flags \(R_m Z_m\)
and its bandwise negative \(Z_m^-\) are opposite. Moreover
\(d(R_m Z_m,R_m v)\le d(Z_m,v)\to0\), so the positive limit
is \(cv\). Reflection preserves the squared clipping errors,
hence the negatives also define a limit. For every fixed \(x\)
the two pairings of \(R_m x\) with these band flags sum to
zero, by decomposition over the bands. Passing to the limit
and using \eqref{opp11} gives splitting of every embedded flag.

\begin{lemma}[Linearity on the embedded subspace]\label{res:lin215}
For \(x,y\in M_0\) and the invariant flag \(v\) above,
\begin{equation}\label{lin215}
 \langle x\boxplus y,v\rangle
 =\langle x,v\rangle+\langle y,v\rangle .
\end{equation}
\end{lemma}
\begin{proof}
Compute in the embedding on the joint
bands of this one pair, using additivity of
the mean on each band. No simultaneous splitting
of \(x,y\) with each other is needed.
\end{proof}

\paragraph*{\normalfont\itshape Inserting the distinguished coordinate.}
The shift in Section \ref{extract214} can be arranged
without dropping any original line.

Before minimizing,
pass to a coefficient ultrapower with the diagonal
\(G\)-action. Alongside the constant embedding \(i\)
use the embedding \(j\) given in component \(n\)
by the cycle \(0\mapsto1\mapsto\cdots\mapsto n
\mapsto0\). For fixed \(g\), conjugating by these
cycles eventually gives its tail action.

For every
fixed vector and finitely supported dual form the
cycles eventually shift its entries by one. Hence
\(j\) is equivariant into the tail action, and
\(j\) of the original family equals the restriction
of \(i\) of that family to the tail.

Apply the
minimization above to the constant family in
the ultrapower. The composite from \(j\) through
the resulting weak map carries the original
systems to the shifted ones. In particular any
subsequent construction for the tail action
can be composed with this map.

The plane families
may be constructed inside \(M_0\) and then included
into \(M_1\), preserving their interpolation
identities and pairings.

\subsection{Combining two plane families}\label{combine216}
We combine two families of planes with the invariance properties of
Section~\ref{minimal215}.

We give the remaining reduction. For the dual system \(X^\vee\) use the
action precomposed with \(g\mapsto(g^{-1})^{\rm t}\),
interchanging vectors and restricted forms by their
coordinate lists, and interchange \(F,H\).
This is a system by the two shear relations.

Its centered plane flags are the old ones with
the directions permuted by the projectivity
\((x,y)\mapsto(-y,x)\). Indeed the annihilator
of the line \((x,y)\) has coefficients proportional
to \((-y,x)\), and rotating again returns the
original line. Consequently \(S(X^\vee)=S(X)\)
by projective covariance and independence of the
output norm from the point of evaluation.

\paragraph*{\normalfont\itshape Approximate data sufficient for extension.}
Use the generated model \(M_0\) of Section
\ref{minimal215}.

For a sequence of errors tending
to zero, suppose we have plane families \(U,W\)
for \(X,X^\vee\), respectively, as follows.
\begin{enumerate}
\item They have exact projective invariance and
tail equivariance and uniformly integrable squared
weights at \(e_0\). In \eqref{cond214} the errors
are \(o(1)\), and \eqref{large214} holds up to
\(o(1)\). The splitting deficits
\(-\langle U_0,f_i\rangle-\langle U_0,h_i\rangle\)
are \(o(1)\) for \(0\le i\le2\), and likewise for
the dual data. For \(U_0\) require this also for
all systems of the given finite family.
\item With \(u,\sigma\) as in Section \ref{extract214}
and \(w,\tau\) the analogous quantities for \(W\),
write \(\pi\) for the swap of zero and one. Require
\begin{equation}\label{cut216}
 \langle \tau,w\rangle\le\langle\sigma,\pi w\rangle+o(1).
\end{equation}
\item For every embedding \(j\) of the coefficient
system and any opposite pair \(n,n'\) splitting
all embedded flags require
\begin{equation}\label{pos216}
 \sum_s\langle j F_X(d_s),n\rangle
 \le\langle jU_0,n\rangle+\epsilon\|n\| ,
\end{equation}
where \(\epsilon\to0\) is independent of the test.
\end{enumerate}
In particular it suffices in the first condition
that each law be that of the corresponding full
plane interpolation, or that the distance to
clipping at \(A\) be bounded by the analogous
distance for that interpolation plus an error
tending to zero uniformly in \(A\).

\paragraph*{\normalfont\itshape An invariant test.}
For \(v\) fixed by \(G\), each pairing of \(v\)
with \(F_X(d)\) or \(H_X(\phi)\) is nonpositive
by the averaging estimate of Section \ref{plane199}
and transitivity.

Apply Section \ref{minimal215}
to obtain \(j\) and an opposite \(n\) to \(jv\)
splitting every embedded flag. Then \eqref{pos216}
gives
\[
 \langle U_0,v\rangle\le
 \sum_s\langle F_X(d_s),v\rangle+\epsilon\|v\|
 \le\epsilon\|v\|.
\]
The same holds for each \(U_i\) by invariance.
By \eqref{lin215} of Lemma~\ref{res:lin215} the inequality passes to the
closed convex hull and hence to the center.
Adding \(\lambda h_0\) preserves the bound by
\eqref{lin215} and the sign above. Thus
\(\langle u,v\rangle\le\epsilon\|v\|\).

Both \(u,w\) are tail invariant. For \(w\) this
uses the fact that inverse transpose preserves
the tail group. Put \(w_i=(0\,i)w\), with \(w_0=w\).
Every element fixing both \(e_0,e_0^*\) belongs
to the tail group, so any element sending
\(e_i,e_i^*\) to \(e_j,e_j^*\) sends \(w_i\)
to \(w_j\), by conjugating with the two swaps.

The sequence is symmetric and every element
of \(G\) fixes it eventually. Its center \(v\)
is therefore \(G\)-invariant. Since the pairings
with \(u\) are constant for \(i\ge1\), Section
\ref{center211} gives
\begin{equation}\label{cross216}
 \langle u,\pi w\rangle\le\langle u,v\rangle
 \le\epsilon\|v\|\le\epsilon\|w\|.
\end{equation}

\paragraph*{\normalfont\itshape Limits of centers.}
We pass the identities of Section~\ref{extract214} to limits of the two
centers.

For a symmetric sequence \(x_i\) with center \(b\)
write \(A_1=x_0\), and form \(A_{j+1}\) at fraction
\(1/(j+1)\) from \(A_j\) to \(x_j\).
The distances from \(A_j\) to all \(x_i\) for
\(i\ge j\) coincide by permutation symmetry.
The variance bound gives
\(D_2(A_j,x_j)^2\ge D_2(A_j,b)^2+r^2\),
where \(r=D_2(x_0,b)\). Thus
\[
 (j+1)^2D_2(A_{j+1},b)^2
 \le j^2D_2(A_j,b)^2+r^2,\qquad
 D_2(A_j,b)^2\le r^2/j .
\]
This rate is uniform for bounded input norms.
Pass from \(M_0\) to \(M_1\) by inclusion and
take a coefficient ultrapower along the errors.
Index the families by \(n\), their centers by \(b_n\) and
their finite means by \(A_{j,n}\). Let \(R\) bound the input
norms, hence also the radii. For fixed \(j\) the means pass
to the limit by Section~\ref{equal66}, since they use finitely
many additions and positive scalings. In particular they admit
uniform bounded approximations. Given \(\eta>0\), first choose
\(j\) with \(R/\sqrt j<\eta\), then approximate \(A_{j,n}\)
within \(\eta\) on a member of the ultrafilter by flags in a
common bounded range. These flags approximate \(b_n\) within
\(2\eta\), so the centers satisfy the clipping hypothesis too.

Write \(b_*\) for their limit and \(b\) for the center of the
limiting symmetric sequence. Applying the same finite-mean
estimate there gives
\[
 D_2(b_*,b)\le
 \lim_{\mathcal U,n}D_2(b_n,A_{j,n})+D_2(A_j,b)
 \le 2R/\sqrt j .
\]
Thus \(b_*=b\). The interpolation norms pass by contraction
at bounded meshes as in Section \ref{equal66}.

Thus the first condition gives the exact assumptions
of Section \ref{extract214} for both families, by
\eqref{opp11}, and \eqref{cut216}, \eqref{cross216}
hold without errors.

Use \eqref{cent214} for both families. Put
\(A=\|u\|^2,\ B=\|w\|^2,\ E=S(X)^2,\ y=u\boxplus\pi w\).
Thus \(\|\sigma\|^2=E,\ \langle\sigma,u\rangle=A\)
and \(\langle\tau,w\rangle=B\). Define the three differences
\[
 h=-\langle u,\pi w\rangle,\qquad
 c=\langle\sigma,\pi w\rangle-B,\qquad
 f=\langle\sigma,y\rangle-A-\langle\sigma,\pi w\rangle .
\]
They are nonnegative by \eqref{cross216}, \eqref{cut216}
and \eqref{superflag11}, respectively. Since
\(\|y\|^2=A+B-2h\) and \(\langle\sigma,y\rangle=A+B+c+f\),
\[
 D_2(\sigma,y)^2+(A-E/2)+(B-E/2)+2(h+c+f)=0 .
\]
The two parenthesized norm differences are nonnegative by
Section \ref{extract214} and \(S(X^\vee)=S(X)\). Thus
\(A=B=E/2,\ \sigma=y\) and \(h=c=f=0\), also for \(E=0\).
We detail how the new system and the old ones enter a single
model. Denote by \(j\) the cycle embedding of Section~\ref{minimal215},
by \(d\) the minimizing map, and by \(i\) the constant embedding
of its target into the ultrapower just used. Use the tail action
on that ultrapower. The old family there is the image under \(i\circ d\circ j\) of the source
family, since the cycles shift each fixed vector and restricted
form on a tail. In particular its first coordinate is the old
coordinate of index one. No inverse of the inclusion of \(M_0\)
into \(M_1\) is required.

Grade at the center of the primal family by \(c\) as in
Section~\ref{extract214}. The equality \(A=E/2\) gives a
line family \(Q\) with the shear relation and \eqref{tail212}.
For each old system the shifted zeroth pair remains opposite
and splits \(Q(e_0),Q(e_1)\), by the splittings at indices one
and two before shifting. Apply Section~\ref{dual212} once to
\(Q\), writing \(h\) for its weak map and \(P\) for its completion.
The same \(h\) preserves every one of these old pairs. Thus
\(D=h\circ c\circ i\circ d\circ j\) preserves the old opposite pairs and \(P\) is compatible
with every member of its image.

For the distinguished system, \eqref{eqang213} and \eqref{gain210}
preserve equality in the plane bound for \(Q\), so \(P\) is
extremal by \eqref{full213}. The distance calculation in
Section~\ref{extract214} and the contraction of \(h\) give
\[
 \begin{aligned}
 E=S((i\circ d\circ j)X)^2&\le S(DX)^2
 \le D_2(kz_{DX}(0),2z_P(0))^2
 \\
 &=2D_2(\lambda f_0^{DX},f_0^P)^2
 \le 2D_2(\lambda\,cf_1,Q(e_0))^2=E .
 \end{aligned}
\]
Here \(X\) denotes the original system. The first equality
uses the preservation of interpolation by the constant embedding
and the fact that a finite permutation identifies the shifted
pencil with the minimizing pencil. The first inequality uses
only the weak maps \(c,h\). There is no need to assume that
minimization preserves the interpolation norm. This gives
\eqref{contact207} for \(DX,P\), completing the finite assertion
of Section~\ref{chain210}.

Sections~\ref{build220}, \ref{other221} and~\ref{match224}
supply the three hypotheses used here. In particular the
distance estimate \eqref{avg224} followed by \eqref{claim223}
gives \eqref{cut216}. The pairing estimate \eqref{pair224}
will be used separately in Section~\ref{test225}.

\section{Incidence estimates and weighted evaluation}\label{topic58}
To construct the plane families of Section~\ref{combine216}, we count
conditions at intersection points and along a fixed line. We then compare
the two orders of grading and match the resulting evaluations.

\subsection{Weighted evaluation of a polynomial family}\label{weighted217}
We compute weighted evaluation on the polynomial families used in
Section~\ref{combine216}.

We describe the operation on the saturated families of Section
\ref{generic203}. Let \(Z,Z^-\) be integral opposite
flags of range \(R\). Identify their bands \(E_m\)
with \(Z(m)/Z(m+1)\) by the given splitting, and
write \(P_m\) for the corresponding projections.
For a subobject \(A\), let \(R_Z A\) be its
associated graded, placed in these bands. Fix a
point \(v\) and use a local parameter \(T\) there.

\paragraph*{\normalfont\itshape The maps on steps.}
We determine how evaluation acts on the individual filtration steps of
Section~\ref{combine216}.

Take the jet space \(B_v[2R+1]\) of a saturated
step \(B\). For \(0\le j\le2R\) form the image in
\(E_{R-j}\) of the coefficient of \(T^j\) by
\(P_{R-j}\), imposing on the jet the conditions
\[
 P(T)=\sum_i a_iT^i,\qquad
 a_i\in Z(R-i+\mathbf1_{i<j})\quad(0\le i\le2R).
\]
Write \(E_{v,Z}B\) for the direct sum of these
images. We also denote the stepwise operation on
flags by \(E_{v,Z}\), with the opposite understood.
Increasing \(R\) by one merely inserts a zero
initial coefficient, shifts by division and
discards an unused final coefficient, by the jet
rules.

The construction is unchanged by a triangular
change of Taylor coefficients with invertible
diagonal. Indeed at \(j\) all contributions from
earlier indices project to zero, and the imposed
thresholds decrease weakly. This proves coordinate
independence, including changes of local trivialization.
For a constant family the answer is \(R_Z A\).
For \(Z=0\) it is ordinary saturated evaluation.

Here is a dimension proof which also gives the
local pairing inequality. On the \(l\)-jet space
use the grading with weights \(i+m\) on coefficient
\(i\), band \(E_m\), breaking ties by increasing
\(i\) as the higher weight. Thus at a fixed total
weight \(h\) the earlier indices must have strictly
greater total weight to contribute to the graded
piece at \(j\).

At every
\(R\le h\le l-1-R\), the first \(h-R\) coefficients
must vanish, the next \(2R+1\) give precisely the
construction above after division, and the remaining
coefficients are unrestricted. Consequently the
graded pieces at total \(h\), collected in the
\(E_m\)'s, are \(E_{v,Z}B\). For a finite proof of the dimension
identity, take \(l=2R+1,\ h=R\). Put
\[
 U_l(a)=B_v[l]\cap D_l(Z)(a),\qquad U_0(a)=0 .
\]
The sum of the dimensions of the graded pieces at
\(R\) telescopes to \(\dim U_l(R)-\dim U_l(R+1)\).
Truncating the last coefficient maps \(U_l(R)\)
onto \(U_{l-1}(R)\) with kernel of dimension \(d_B\),
since that coefficient is required only to belong
to \(Z(-R)\), the full object. In \(U_l(R+1)\) the
first coefficient vanishes, and division by \(T\)
identifies this space with \(U_{l-1}(R)\). Hence
\[
 \dim E_{v,Z}B=(\dim U_{l-1}(R)+d_B)-\dim U_{l-1}(R)=d_B,
\]
also when \(R=0\).
The operation is monotone, so by simultaneous
inclusion it increases generic pairings and
contracts distance. Its outputs split at \(Z,Z^-\).

\paragraph*{\normalfont\itshape Comparison with the local term.}
We compare the degree of the evaluation space with the local pairing of
Section~\ref{generic203}.

\begin{lemma}[Variation of one jet condition]\label{res:diff217}
For the integral flag \(Z\) and its opposite \(Z^-\) above, an integral input \(Y\) and a finite test
\(\xi\) one has
\begin{equation}\label{diff217}
 J_v(Y;\xi)-J_v(Z;\xi)
 \le\langle E_{v,Z}\xi,R_ZY\boxplus Z^-\rangle .
\end{equation}
\end{lemma}
\begin{proof}
On a single finite jet space, enlarge
\(R\) to bound both \(Y\) and \(Z\) in absolute value,
and set \(l=6R+1,\ a=3R\). First test the indicator of
a saturated step \(B\). The central threshold calculation
in the proof of \eqref{averagejet11} gives
\[
 J_v(Y;\mathbf1_B)-J_v(Z;\mathbf1_B)
 =\dim(B_v[l]\cap D_l(Y)(a))-\dim U_l(a).
\]
Indeed each intersection dimension contains the same
additional term \((l-a)d_B\). Grade all objects in
the order above. Grading takes an intersection into
the intersection of the grades, and preserves dimension.
For \(D_l(Z)(a)\) this inclusion is equality since
it is an entire terminal segment of the ordered bands.

In coefficient \(i\), band \(m\), the grade of
\(D_l(Y)(a)\) is \((R_ZY)(a-i)\cap E_m\), by the
direct sum over coefficients. Put
\[
 h=i+m,\qquad q=a-h,\qquad W=R_ZY\boxplus Z^-.
\]
 The indicated
grade is \(W(q)\cap E_m\), since \(a-i=m+q\).
The grade of \(D_l(Z)(a)\) is full there for \(q\le0\)
and zero otherwise. Thus outside \(-2R\le q\le2R\)
the two graded tests agree, since the weights of \(W\)
lie in this interval. For every remaining \(q\),
\[
 R\le h=3R-q\le5R=l-1-R .
\]
The graded pieces of \(B_v[l]\) at this \(h\) therefore
give exactly \(E_{v,Z}B\). Summing the differences bounds
the left side above by
\[
 \sum_{q=-2R}^{2R}
 \big(\dim(E_{v,Z}B\cap W(q))-\mathbf1_{q\le0}d_B\big)
 =\langle\mathbf1_{E_{v,Z}B},W\rangle .
\]
The equality counts each integral weight \(w\) by
\(\sum_q(\mathbf1_{q\le w}-\mathbf1_{q\le0})=w\).
For the full step every intersection comparison is
equality. A finite flag is its least weight times the
full step plus its successive positive weight differences
times the corresponding nested indicators. Both pairings
and the local tests expand with these coefficients, so
the possibly negative least weight causes no reversal.

This proves \eqref{diff217}, also after rescaling.
\end{proof}

If the original jet data and \(Z,Z^-\)
respect a common direct decomposition, the entire
construction acts separately on the summands.

\paragraph*{\normalfont\itshape Changing Frobenius scale.}
We express both sides of the comparison in Section~\ref{weighted217} at a
common Frobenius scale.

At scale \(q=p^j\) write the normalized grading
as \(Z/q\). On passing to \(Dq\) for a power \(D\)
of \(p\), replace the saturated data by their pullback
under \(T\mapsto T^D\) in rooted coordinates and use
\(DZ,DZ^-\). In jets the pullback is the sum of the
residue classes
\[
 \sum_{r=0}^{D-1}T^r B_v(T^D),
\]
truncated at the desired length. For the interpolation
steps this description follows directly: substitution
of the old generators and multiplication by the
residue monomials give inclusion by the saturation
argument of \eqref{frobnode11}. In length \(Dl\)
their images have total dimension \(Dld_B\) by
disjoint coefficient classes.

The new jet space has
that same dimension by the output dimension identity
there. Shorter lengths follow by projection.
Only \(j'=Dj_0\) can contribute a nonzero band in
the defining formula at the new range \(DR\).
Its coefficient lies in residue class zero.

On that
class the conditions at \(Di\) become exactly the
old conditions at \(i\), since rounding
\((D(R-i)+1)/D\) up gives \(R-i+1\). The other
classes can be set to zero. This proves consistency.

For real interpolation inputs, use successively
finer common scales divisible by \(q\) and the
prescribed scaled grading. The resulting evaluated
flags converge. Indeed the generic distance of
two saturated interpolation flags is at most the
sum of the distances of their inputs.

To verify
this at a common scale, use \eqref{support203}
with each output tested on the other list and
subtract from both self equalities. The defects
cancel. By \eqref{diff203} the resulting squared
distance is bounded by itself to the first power
times the sum of input distances.

Divide when
nonzero. Together with consistency and the
contraction of \(E_{v,Z}\) this gives the Cauchy
criterion and independence of rounding. We denote
the resulting operation by \(E_{v,Z/q}\).
It has the weight law of the ordinary output
and commutes with scalar changes of coordinates
and with embeddings carrying the specified band
splitting.

We verify convergence also on the left of \eqref{diff217} of Lemma~\ref{res:diff217}
for these interpolation tests. Use integral weights before
normalization and let \(\xi^{(D)}\) be the pulled back
interpolation flag with weights multiplied by \(D\).
In length \(Dl\), on the coefficient class \(Di+r\)
with \(0\le r<D\), the three jet flags for the test
and the two inputs have the respective forms
\[
 D\xi_v[l],\qquad D\,D_l(Y)+r,\qquad D\,D_l(Z)+r .
\]
Here \(+r\) is a scalar translation, and \(v\) on the
old side corresponds to \(v^{1/D}\) on the new side.
The translation contributes the same multiple of the
test mean to both pairings. Hence their difference on
each class is \(D^2\) times the old difference. Summing
over the \(D\) classes and dividing by \(Dl\) in
\eqref{averagejet11} gives
\begin{align*}
 &J_{v^{1/D}}(DY;\xi^{(D)})-J_{v^{1/D}}(DZ;\xi^{(D)})\\
 &\hspace{18mm}=D^2\big(J_v(Y;\xi)-J_v(Z;\xi)\big).
\end{align*}
Thus division by \((Dq)^2\) gives exactly the old
normalized difference at scale \(q\).

Now write \(\Delta(Y;\xi)=J_v(Y;\xi)-J_v(Z;\xi)\)
in normalized units at a common refinement with fixed
normalized grading. Equations \eqref{jetlip11} and
\eqref{diff203} give
\[
 |\Delta(Y;\xi)-\Delta(Y';\xi')|
 \le\|\xi\|_g D_2(Y,Y')+D_2(Y',Z)d_g(\xi,\xi').
\]
The generic distance estimate above makes this a Cauchy
bound for independent choices of approximations. On the
right of \eqref{diff217} the graded input converges by
contraction, since multiplying the grading weights by
\(D\) leaves the band decomposition unchanged. This
proves \eqref{diff217} in the limit as well.

\subsection{The projective plane count at intersection points}\label{plane218}
We count independent conditions at the intersection points of the planes in
Section~\ref{weighted217}.

We prove the lower count.
Take the \(N=p^2+p+1\) rational lines of the
projective plane over \(\F_p\) and the same number
of rational points. Put \(k=p+1\). For each line
\(\ell\) use its defining form, also denoted
\(\ell\), and an integral coefficient flag \(z_\ell\)
of range \(R\). For forms of degree \(n\) in three
variables over \(K\), impose the condition
\[
 \text{each coefficient at exponent }i
 \text{ of }\ell\text{ belongs to }z_\ell(R-i).
\]
Use any two further linear forms completing a
coordinate system. Changing them preserves the
condition by triangularity in the exponent of
\(\ell\). Denote the simultaneous solution object
by \(E(n)\). Write
\[
 A(x,c)=c-\operatorname{av}(x),\qquad
 B(x,c)=\tfrac12\big(\|x\|^2-(2c-1)\operatorname{av}(x)
                       +c(c-1)\big).
\]
These are the averages of \(h=c-\lambda\) and
\(\binom h2=h(h-1)/2\) over the weights \(\lambda\).
At a rational point \(P\) denote the interpolation
of the \(k\) flags on lines through \(P\) by \(Y_P\),
using the directions of the defining forms in the
pencil. Only its weight law enters the lower count.
Any rational projective coordinate on the pencil
gives the same law.

\begin{inputclaim}[Dimension estimate from simultaneous jets]\label{res:lower218}
Put \(q=2kR\). For every integer \(n\ge\max(0,Nq-1)\),
\begin{equation}\label{lower218}
 \dim E(n)\ge\binom{n+2}2-(n+1)\sum_\ell A(z_\ell,R)
 -p\sum_\ell B(z_\ell,R)+\sum_P B(Y_P,kR).
\end{equation}
\end{inputclaim}
\begin{proof}
The separate codimension at \(\ell\) is
the average of \(\sum_{i=0}^{h-1}(n-i+1)\)
for \(h=R-\lambda\), namely
\((n+1)A(z_\ell,R)-B(z_\ell,R)\).
To compute redundancies set \(q=2kR\), omitting
the trivial case \(R=0\). Retain the terms of
total order less than \(q\) at each rational point.
The simultaneous jet map is surjective once
\(n\ge(N-1)q+q-1\).

In fact at a given point
multiply by the product of \(q\)-th powers of
forms vanishing at each other point but nonzero
there at the given point. This product has an
invertible truncated Taylor expansion at the
given point. Multiply the requested jet by its
truncated inverse, then homogenize to the remaining
degree using a form nonzero at the point.

Adding
the resulting polynomials realizes all jets.
All these scalar right inverses act on coefficient
objects.

At \(P\), use two coordinates vanishing there,
and one nonvanishing coordinate. Each incident
line condition induces the same exponent
constraint on the binary forms of degrees
\(0,\ldots,q-1\) in the two vanishing variables.
For one such line its codimension on the jet is
\[
 \int\sum_{i=0}^{h-1}(q-i)\,d\mu_{z_\ell}(\lambda)
 =qA(z_\ell,R)-B(z_\ell,R).
\]
For all incident lines together the space in
degree \(d\) is the binary interpolation space
\(W_{d+1}\) of that pencil. Its dimension is the
average of \((d+1-h)_+\) for \(h=kR-\lambda\)
with \(\lambda\) distributed as \(Y_P\), by
\eqref{sequence11}. Indeed in a projective chart over \(K\)
with a point of evaluation outside the pencil nodes, the successive
increments for \(e=0,\ldots,d\) sum to
\[
 \sum_{e=0}^d\Pr(\lambda\ge kR-e)
 =\int(d+1-h)_+\,d\mu_{Y_P}(\lambda).
\]
Since \(0\le h\le q\), the
joint codimension is
\[
 \int\sum_{d=0}^{q-1}\min(d+1,h)\,d\mu_{Y_P}(\lambda)
 = qA(Y_P,kR)-B(Y_P,kR).
\]
By \eqref{mean11} the \(qA\) terms cancel upon
subtracting this joint codimension from the sum
of the separate ones.

To justify subtracting all these redundancies
at once, let \(L_\ell\) be the individual global
allowed space and \(C_\ell\supset L_\ell\) the
space imposing only its local jet conditions at
incident points. The map from the intersection
of the \(C_\ell\)'s to the external sum of
\(C_\ell/L_\ell\) has kernel \(E(n)\). Thus
\[
 \operatorname{codim} E(n)\le
 \operatorname{codim}\bigcap_\ell C_\ell+
 \sum_\ell(\operatorname{codim}L_\ell-
                    \operatorname{codim}C_\ell).
\]
The simultaneous jet surjection computes both
terms involving \(C_\ell\) by summing over points.
The correction to add back to the separate
dimension bound is therefore
\(\sum_P(B(Y_P,kR)-\sum_{\ell\ni P} B(z_\ell,R))\).
Each line occurs \(k\) times, giving \eqref{lower218}.
\end{proof}

\paragraph*{\normalfont\itshape Exactness in large degree.}
\begin{inputclaim}[Exact dimension from simultaneous jets]\label{res:exact218}
For \(n\ge\max(0,Nq-1)\), equality holds in
\eqref{lower218} of Proposition~\ref{res:lower218} in Section~\ref{plane218}.
\end{inputclaim}
\begin{proof}
For \(R=0\) every line condition is vacuous. For \(R>0\) it suffices to show that
\[
 \bigcap_\ell C_\ell\longrightarrow
 \bigoplus_\ell C_\ell/L_\ell
\]
is onto. Work one summand at a time, writing \(X=\ell\)
and \(b=2R\), so \(q=(p+1)b\).
First subtract from a representative in \(C_\ell\)
a member of \(L_\ell\) with the same jets of order
less than \(q\) at all points on \(\ell\). Indeed the
jet construction above preserves this one line condition.

At each such point use \(X\) and a second vanishing
coordinate, divided by a common nonvanishing coordinate.
Multiplication by the truncated inverse cannot decrease
the exponent of \(X\), so a coefficient in \(z_\ell(R-i)\)
at exponent \(i\) may contribute only at exponents
\(i'\ge i\), where the allowed object contains it.

The same holds for homogenization and multiplication
by the separating product, in these coordinates. Thus
the resulting global form belongs to \(L_\ell\).

Use the remaining coordinates \(Y,Z\) and let \(L_j(Y,Z)\)
run through the \(k\) rational directions. Up to scalar
the other lines are \(L_j+aX\), \(a\in\F_p\). Write
\[
 F=\sum_i X^i F_i,\qquad
 G=\prod_{j,a}(L_j+aX)^b=\sum_i X^iG_i,\qquad
 G_0=\prod_j L_j^{pb},
\]
where \(F\) is the adjusted representative. For \(0\le i<b\)
and every \(j\),
\[
 L_j^{q-i}\mid F_i,\qquad L_j^{pb-i}\mid G_i .
\]
The first divisibility is the vanishing of the jet at
\(X=L_j=0\), and the second follows by expanding the
\(p\) factors with this \(j\). Recursively put
\[
 H_i=\frac{F_i-\sum_{a=1}^i G_aH_{i-a}}{G_0}
 \qquad(0\le i<b).
\]
These are polynomials divisible by every \(L_j^{b-i}\).
Indeed by induction each product in the numerator has
order at least \((pb-a)+(b-i+a)=q-i\) at \(L_j\).
The distinct linear forms are relatively prime in pairs,
which proves the assertion after division. Each \(H_i\) has degree \(n-\deg G-i\) when nonzero.
Indeed \(\deg G=(N-1)b\), and
\(n-(N-1)b-i\ge N(q-b)\ge0\) for \(i<b\). All divisions
here are scalar linear maps on spaces of divisible forms,
so the construction applies to coefficient objects.

Now
\[
 G\sum_{i<b}X^i H_i\equiv F\pmod{X^b},\qquad
 G\sum_{i<b}X^i H_i\in\bigcap_{\ell'\ne\ell}L_{\ell'}.
\]
Hence \(F-G\sum_{i<b}X^i H_i\in L_\ell\), so
\(G\sum_{i<b}X^i H_i\) represents the required summand and lies
in every \(C_{\ell'}\). This proves surjectivity and
the claimed equality.
\end{proof}

\subsection{The upper count along a distinguished line}\label{slice219}
We complement Section~\ref{plane218} by an upper bound along one
distinguished line.

We give the other count. In variables \(X,Y,Z\) distinguish the
line \(X=0\), with flag \(z_0\) and a specified
opposite \(z_0^-\). Write
\[
 L_j=Y+jZ\quad(j\in\F_p),\qquad L_\infty=Z .
\]
The remaining lines are \(L_j+aX=0\), with flags
\(z_{j,a}\). At the intersection of \(X=0\) and
\(L_j=0\) the pencil has indices \(z_{j,a}\) at
\(a\in\F_p\) and \(z_0\) at infinity. Write \(H_j\)
for the weighted evaluation of this interpolation
at infinity, using \(z_0,z_0^-\) as in Section
\ref{weighted217}. Indeed in coordinates
\((-L_j,X)\) the vanishing forms at parameter
\(a\) are proportional to \(L_j+aX\). Use the
same convention \((-Y,Z)\) for the outer pencil
with vanishing forms \(L_j\).

Let \(D\) be the ordinary interpolation output
of \((H_j)_j\) evaluated off its nodes and set
\[
 T=D\boxplus p z_0^- .
\]
The \(H_j\) all split at \(z_0,z_0^-\) and so does
\(D\). Its law on each band is independent of
the evaluation point by the dimension formula
on that band. We will show
\begin{equation}\label{upper219}
 \dim E(n)\le\binom{n+2}2-(n+1)A(T,NR)+B(T,NR)
\end{equation}
for all large \(n\), where \(N=k^2-p\).

\subsubsection{Successive coefficients in the distinguished variable}\label{sub219part1}
We count the conditions in Section~\ref{plane218} by expanding in the
variable transverse to the distinguished line.

Within \(E(n)\) let \(E_i(n)\) require the stronger
condition that the coefficient of \(X^h\), for
each \(h<i\), have its binary coefficients in
\(z_0(R-h+1)\). Thus \(E_0(n)=E(n)\). The kernel
of projection of the \(X^i\) coefficient to band
\(R-i\) is \(E_{i+1}(n)\). The last space
\(E_{n+1}(n)\) is divisible by \(X\), and division
maps it into \(E(n-1)\).

For \(X\) this follows
from strengthening, and at each remaining line
one may use \(X\) as the second coordinate,
so division does not change the exponent of
the defining form. Take \(E(-1)=0\).

Let \(P_i\) be the projected coefficient, a
binary form of degree \(n-i\). We claim that
its coefficient of \(L_j^r\) in coordinates
\(L_j,L'_j\), with any complementary \(L'_j\)
in \(Y,Z\), lies in
\begin{equation}\label{slicecond219}
 H_j(kR-i-r)\cap E^{(0)}_{R-i},
\end{equation}
where \(E^{(0)}_m\) denotes band \(m\) of the
distinguished pair. To see this, take the
coefficient of \((L'_j)^{n-i-r}\) in the full
ternary form. It is a binary form of degree
\(i+r\) in \(X,L_j\), satisfying every pencil
condition, since every line of this pencil can
use \(L'_j\) unchanged as third coordinate.

Thus it belongs to \(W_{i+r+1}\) and hence
to the saturated step at \(kR-i-r\). At infinity
the local parameter is proportional to \(X/L_j\).
The earlier \(X\)-coefficients have precisely
the stronger thresholds of the weighted evaluation
at index \(i\). If this index is outside
\([0,2R]\) the projection vanishes.

Otherwise
the jet of the binary form, padded in an affine
chart at infinity, is among the allowed jets
of that step. Its projected coefficient at \(i\)
gives \eqref{slicecond219}. This also covers a
threshold below the interpolation range, where
the saturated step is full.

\paragraph*{\normalfont\itshape Counting the projected images.}
On the fixed band the outer interpolation has input range \(kR\) at each of
the \(k\) points. The conditions \eqref{slicecond219}
(Section~\ref{sub219part1}) allow an additional \(i\) orders at each.

Filter the space
of allowed \(P_i\)'s by successive vanishing at
a fixed ordinary point. The quotient at order
\(r\), \(0\le r\le n-i\), has dimension at most
\[
 \dim\big(E^{(0)}_{R-i}\cap D(k^2R-ki-(n-i-r))\big).
\]
Indeed divide by the vanishing form to order
\(r\), a unit at every node, then multiply by
\(\prod_j L_j^i\). This gives the unrelaxed
conditions in degree \(n-i-r+ki\), and evaluation
changes only by a nonzero scalar. Equivalently
the bound summed over these orders is
\[
 \sum_{s=0}^{n-i}
 \dim\big(E^{(0)}_{R-i}\cap D(k^2R-ki-s)\big).
\]
On this band the translation from \(D\) to \(T\)
is \(-p(R-i)\), so the threshold becomes
\(NR-i-s\). Group by \(d=i+s\). The bands for
different \(i\) are disjoint summands, whence
\[
 \dim E(n)-\dim E(n-1)
 \le\sum_{d=0}^n\dim T(NR-d).
\]
Sum from degree zero through \(n\). For a weight
\(\lambda\) of \(T\) write \(h=NR-\lambda\).
Its contribution is at most
\(\sum_{j=0}^n(j+1-h)_+\), since if \(h<0\)
there are only \(j+1\) available terms. For
\(n\) larger than the bounded range of \(|h|\)
this sum is at most
\(\binom{n+2}2-(n+1)h+\binom h2\), with equality
for \(h\ge0\). Integration proves \eqref{upper219}.

\paragraph*{\normalfont\itshape The incidence inequality.}
The mean of \(T\) is \(\sum_\ell\operatorname{av}(z_\ell)\) since \(z_0\)
occurs \(k\) times before subtracting \(p z_0\) in the band weights. Also
\(\sum_P\operatorname{av}(Y_P)=k\operatorname{av}(T)\). Subtract
\eqref{lower218} (Section~\ref{plane218}) from \eqref{upper219}. Proposition~\ref{res:exact218}
gives equality in the lower estimate, though the inequality suffices.

The linear terms in \(n+1\) cancel. In the remaining
terms use \(N=k^2-p,\ k-p=1\) to obtain
\begin{equation}\label{inc219}
 \sum_P\|Y_P\|^2-p\sum_\ell\|z_\ell\|^2
 \le\|T\|^2 .
\end{equation}
Explicitly the constant identity is
\(N(kR)(kR-1)-pNR(R-1)=NR(NR-1)\);
the mean coefficient identity is
\(k(2kR-1)-p(2R-1)=2NR-1\).
For a fixed distinguished pair on a mesh \(p^{-j}\)
and arbitrary real flags of finite second moment
at the remaining lines, use common finer Frobenius
scales, enlarge the common range, divide by the
square of the scale and pass to the limit by
Section \ref{weighted217}.

All pencil parameters
are rational over \(\F_p\) and fixed by Frobenius.
This proves the version needed below.

\paragraph*{\normalfont\itshape Where the inequality loses dimension.}
We isolate the dimension deficit in the upper bound complementary to
Section~\ref{plane218}.

For integral data retain the band index in the preceding
count. Write \(\nu_i\) for the weight law of \(T\) on
\(E^{(0)}_{R-i}\), using its original mass, \(0\le i\le2R\).
For \(h=NR-\lambda\) put \(h_i=\max(i,h)\). Define
\[
 e_n=\sum_{i=0}^{2R}\int(n+1-h_i)_+\,d\nu_i(\lambda)
     -\big(\dim E(n)-\dim E(n-1)\big).
\]
Then \(e_n\ge0\), since in band \(i\) the permitted
indices \(d=i+s\) satisfy \(i\le d\le n,\ d\ge h\).
For all sufficiently large \(n\), summing the defining
identity and using exactness in Section \ref{plane218}
gives
\begin{align*}
 \sum_{j=0}^n e_j
 & =-(n+1)\sum_i\int(h_i-h)\,d\nu_i
 +\sum_i\int\binom{h_i}{2}\,d\nu_i\\
 &\qquad +p\sum_\ell B(z_\ell,R)-\sum_P B(Y_P,kR).
\end{align*}
Here \(\sum_i\int h\,d\nu_i=A(T,NR)\).
Since the left side is nonnegative for arbitrarily large
\(n\), the integral of the nonnegative difference \(h_i-h\)
vanishes in each band. Hence \(h\ge i\) almost surely
there. The right side is now constant, with its integral
term equal to \(B(T,NR)\). Using the two cancellations
above gives the finite sum identity
\[
 \|T\|^2+p\sum_\ell\|z_\ell\|^2-\sum_P\|Y_P\|^2
 =2\sum_{n\ge0}e_n,\qquad e_n=0\ \text{for all sufficiently large }n .
\]
Thus equality in \eqref{inc219} for integral data is
equivalent to equality of the band count with the
dimension increment in every degree.

\subsection{Plane families from the incidence inequality}\label{build220}
We combine the two counts of Sections~\ref{plane218} and~\ref{slice219} to
construct the required families of planes.

Keep the
notation of Section \ref{extract214} and write
\(\iota e_i=e_{i+1}\). For \(q=p^j,\ \rho\in\mathbb N\)
and \(0\le\theta<1\), give the joint bands of
\(f_0,h_0\) the integral weights
\[
 Z(a)=\max(-q\rho,\min(q\rho,\lfloor qa+\theta\rfloor)),
 \qquad Z^-(a)=-Z(a),
\]
where \(a\) is the weight of \(f_0\). Put \(c=Z/q\),
\(c^-=Z^-/q\). For \(C_\rho\) clipping at \(\pm\rho\),
\[
 D_2(c,f_0)=D_2(c^-,h_0)
 \le\eta:=D_2(C_\rho f_0,f_0)+q^{-1}.
\]
For \(d\ne0\) let \(U(d)\) be the evaluation
\(E_{0,c}\) of the interpolation with inputs
\[
 F_X(e_0+s\iota d)\quad(s\in\F_p),\qquad
 F_X(\iota d)\quad(s=\infty).
\]
Rescaling \(d\) rescales the parameter fixing zero.
The tail action fixes the grading and acts on the
directions by \(\iota\). Thus the family has the
two equivariances in Section \ref{combine216}.
By Section \ref{weighted217} its law is the full
plane output law, since \(e_0,\iota d\) extend
to a basis by a finite change of coordinates.
In particular its mean is zero and its squared
norm is \(M\) by \eqref{full213}.

\paragraph*{\normalfont\itshape Pairings on common summands.}
We compare the two counts of Sections~\ref{plane218} and~\ref{slice219} on
each common summand.

\begin{lemma}[Pairing with a common splitting flag]\label{res:test220}
If an opposite pair \(n,n'\) splits every input
\(x_s\) and both grading flags, the evaluated
output \(y\) splits there and
\begin{equation}\label{test220}
 \langle y,n\rangle=\sum_s\langle x_s,n\rangle .
\end{equation}
\end{lemma}
\begin{proof}
On every finite cut decomposition of the
pair, each grading projection preserves the
summands, as it is formed from intersections
of steps of the grading flags and their complements
in the grading decomposition. The polynomial
conditions, saturation and jet images separate on
the summands.

On each the output mean is the sum
of input means, with the same dimension normalization.
Multiply by the cut weights and sum. Refinement
and clipping give the assertion by Cauchy--Schwarz.
The same argument works after embedding, proving
\eqref{pos216} with zero error.
\end{proof}

In particular \(U_0\) splits at \(V_A,V_A^-\)
for each compatible \(A\). Indeed for each line
choose it as the first vector of a plane basis
and use Section \ref{plane199}. The same argument
gives splitting at every coordinate pair of \(A\)
of index at least two. By \eqref{gram199} and
\eqref{test220} of Lemma~\ref{res:test220},
\[
 \langle U_0,V_A\rangle=k[X,A],\qquad
 \langle U_0,V_A^-\rangle=-k[X,A].
\]
For \(A=X\) the output splits also at \(c,c^-\)
by construction. Hence
\[
 0\le-\langle U_0,f_0\rangle-\langle U_0,h_0\rangle
 \le 2\sqrt M\,\eta .
\]
On the common plane bands \(f_1=V_X\boxplus h_0\)
and \(h_1=V_X^-\boxplus f_0\). Pairing these
identities with \(U_0\) distributes over the sums,
since the plane weights are scalar on each band
(use finite approximations to the plane weights).
Thus the deficit at one equals that at zero, and
the last equality of \eqref{cond214} has error
at most \(2\sqrt M\,\eta\).

\paragraph*{\normalfont\itshape Counting the transverse pencils.}
We apply the incidence bound of Section~\ref{slice219} to the pencils
transverse to the distinguished line.

In Section \ref{slice219} set
\[
 z_0=c,\qquad z_{j,a}=F_X(\iota d_j+a e_0).
\]
Off the distinguished line a point has coordinates
\([1:-r:-r']\). The incident lines have
\(a=r+jr'\) for finite \(j\) and \(a=r'\)
at infinity. Their flags therefore form the
full pencil on \(e_1+r e_0,e_2+r'e_0\), with
the indicated projective parameter. Each of
these \(p^2\) outputs has squared norm \(M\).

On the distinguished line inversion \(s=1/a\)
identifies the interpolation evaluated at infinity
with the one defining \(U(d_j)\), except that
\(f_0\) has been replaced by \(c\) at zero.
Consequently \(D_2(H_j,U(d_j))\le\eta\), and
the ordinary outputs there have the laws of \(H_j\).
With \(N=p^2+p+1\), \eqref{inc219} gives
\[
 \|T\|^2\ge p^2 M+k(\sqrt M-\eta)_+^2
       -p\big((N-1)m+(\sqrt m+\eta)^2\big).
\]
Each \(H_j\) splits at \(c,c^-\). Translation
on each band by \(t c^-\) adds \(kt c^-=p c^-\)
to the outer output by \eqref{shiftI11}.
Thus \(\|T\|=S((H_j\boxplus t c^-)_j)\).
By contraction of interpolation and the convex
metric inequality for midpoints,
\[
 \left|\|T\|-S((U(d_j)\boxplus t h_0)_j)\right|
 \le k(1+t)\eta .
\]
This proves \eqref{large214} up to an error tending
to zero. The construction applies verbatim to the
dual system, with independent choices of the mesh
and offset.

\subsection{Imposing the other coordinate splittings}\label{other221}
We impose the remaining coordinate splittings on the families of
Section~\ref{build220}.

Suppose first that \eqref{cut216} holds for the
two raw families of Section \ref{build220} with
errors tending to zero. We show that this suffices.

For each old system \(A\), round its zeroth pair
on a finite mesh, placing opposite weights on
the same bands, with both errors at most
\(\delta\to0\). Use the corresponding ordinary
associated gradings successively, placed back into
the given summands. Write \(d\) for the composition.

Each grading is a weak map on all finite powers,
using the same bands in each coordinate. Indeed
a scalar matrix preserves the bands and sends
the projection of a filtered piece into the
projection of its image at that level. This gives
the image inequality and applying it to a preimage
gives the preimage inequality.

Dimensions telescope,
order is preserved, and projection and intersection
with the filtration separate on external sums.
The maps commute with the tail action.

All old coordinate flags are fixed by every grading
by compatibility. Each output splits at the pair
just used and subsequent maps preserve this by
Section \ref{chain210}, since they fix these rounded
pairs too. Replace \(U(d_*)\) by \(dU(d_*)\)
for every direction \(d_*\), leaving \(W\) unchanged.

All laws are unchanged. Plane and index two
splittings persist. Every zeroth deficit is now
at most \(2\sqrt M\,\delta\), hence so is every
first deficit by the plane calculation. Both
pairings with \(f_0,h_0\) can only increase, and
their total increase is at most \(2\sqrt M\,\eta\)
by Section \ref{build220}.

The plane pairing is
unchanged, giving \eqref{cond214} with vanishing
error for the new family.

For \(y=U(d_s)\) the old zeroth deficit is the
same by tail equivariance. Apply the midpoint
inequality with \(d((y\boxplus t h_0)/2)\) as
test point and use contraction to get
\begin{align*}
 D_2(d(y\boxplus t h_0),dy\boxplus t h_0)^2
 &\le D_2(y,t h_0)^2-D_2(dy,t h_0)^2\\
 &=2t(\langle dy,h_0\rangle-\langle y,h_0\rangle)
 \le4t\sqrt M\,\eta .
\end{align*}
By \eqref{gain210} and interpolation contraction
the loss in the left norm of \eqref{large214}
before squaring is at most \(k(4t\sqrt M\,\eta)^{1/2}\).
For \eqref{pos216}, in the extension every grading
is still the ordinary grading at the embedded pair.
The test \(n\) splits at that pair, since its cut
projections commute with the embedded ones. Thus
it is fixed and its pairing can only increase.

Finally \(w=b_W\boxplus\lambda f_0\) splits at
every old first pair. Indeed \(W_i\) for \(i\ge1\)
splits there by transporting the unused-coordinate
splitting of Section \ref{build220}. The fixed
sets of the ordinary finite cut gradings are
closed and convex by contraction and uniqueness
of midpoints. They contain the center by Section
\ref{center211}, and also \(f_0\). Thus \(\pi w\)
splits at every old zeroth pair. Since \(d\)
fixes \(\pi w\) and preserves the plane splitting,
\[
 dU_0\boxplus\lambda V_X^-=d\sigma,\qquad
 \langle d\sigma,\pi w\rangle\ge\langle\sigma,\pi w\rangle .
\]
This proves the required persistence of \eqref{cut216}.
In particular the assertion about \(\pi w\) holds
already for the raw families.

\subsection{Comparing two orders of grading}\label{order222}
We bound the change under interchange of the two gradings used in
Section~\ref{other221}.

We prove the estimates.
Work on a common finite direct decomposition and
write \(R_f\) for associated grading with integer
weights \(f\) on its cells. Write \(L_n=\{f\ge n\}\)
for the sum of the indicated cells, and use
\[
 \Delta(A,B)=\dim A+\dim B-2\dim(A\cap B),\qquad
 P(Y)=\sum_{n\in I}\dim(Y\cap L_n)
\]
where \(I\) contains the finite range of \(f\).
By monotonicity and dimension preservation \(R_g\)
contracts \(\Delta\), and \(P\) is \(|I|\)-Lipschitz.
As \(R_g L_n=L_n\), one has
\(P(R_gY)\ge P(Y)\), with equality for \(g=f\)
by telescoping.

\subsubsection{The error of interchanging two orders}\label{sub222part1}
We estimate the change in dimension for the two orders of the splittings in
Section~\ref{other221}.

We claim
\begin{equation}\label{comm222}
 \Delta(R_fR_gY,R_gR_fY)\le2(P(R_gY)-P(Y)).
\end{equation}
In the cell \(f=n\) take the projection of
\(R_g(Y\cap L_n)\) along \(L_{n+1}\).
This lies in the corresponding piece of \(R_fR_gY\)
because \(R_g(Y\cap L_n)\le R_gY\cap L_n\).
It also lies in \(R_gR_fY\). Here is a dimension proof of
the inclusion. Let \(P_0=L_{n+1}\)
and \(Q_0=\{f\le n\}\) denote the two complementary sums of
cells, and put \(\pi A=(A\vee P_0)\wedge Q_0\).
If \(F\) preserves dimension and order, \(P_0\le FP_0\)
and \(FQ_0=Q_0\), then
\[
 \pi(FA)\le F(\pi A).
\]
Indeed \(X=A\vee P_0\) and \(FX\) both contain \(P_0\).
Thus \(X\vee Q_0=FX\vee Q_0=1\). Modularity gives
\[
 d(F(X\wedge Q_0))=d(X)+d(Q_0)-d(1)=d(FX\wedge Q_0).
\]
The first object is contained in the last by monotonicity,
so they agree. Now \(FA\vee P_0\le FX\), proving the claim.
Apply it with \(F=R_g,\ A=Y\cap L_n\). Since \(\pi A\)
is the \(n\)-th piece of \(R_fY\), this proves the inclusion.

For \(A\le A'\) one has
\(d(\pi A')-d(\pi A)\le d(A')-d(A)\), by subtracting
the dimensions of the kernels \(A'\cap P_0,A\cap P_0\).
Hence the codimension of the common piece in the first
output at \(n\) is at most
\[
 \dim(R_gY\cap L_n)-\dim R_g(Y\cap L_n)
 =\dim(R_gY\cap L_n)-\dim(Y\cap L_n).
\]
Sum and use equality of the output dimensions.

Suppose \(Y\) splits over a finite partition \(e\)
of the cells into groups. If \(g'\) refines \(g\)
in order inside each group, so that
\(g'>g'_{\rm other}\) is forced whenever
\(g>g_{\rm other}\), then \(R_{g'}R_gY=R_{g'}Y\).
Indeed in a given coarse band the projection of
the coarse filtered piece satisfies a finer lower
bound precisely when its representative has no
components in the lower part of that band.

This
is the fine filtration condition, since all higher
coarse bands are allowed. Apply \eqref{comm222}
to \(R_gY\) and \(g'\). With \(B(g)=R_fR_gY\),
\begin{equation}\label{ref222}
 \Delta(B(g'),R_{g'}B(g))
 \le2\big(P(B(g'))-P(B(g))\big).
\end{equation}
Here and below the order on different groups
is immaterial.

\paragraph*{\normalfont\itshape Discarding a small set of cells.}
We bound the contribution of the exceptional cells of
Section~\ref{other221} before refining the partition.

Suppose two weight assignments agree outside
cells of total dimension \(\delta\). Intersect
\(Y\) with the sum of the other cells. This loses
at most \(\delta\) in dimension and its two gradings
are identical. Thus the outputs differ by at most
\(2\delta\) in \(\Delta\).

The same estimate holds
for the two weighted evaluations of a saturated
step, with no splitting hypothesis on the step.
Use a common range \(R\), and on jets of length
\(l=2R+1\) let \(\pi\) project coefficientwise onto
the discarded summands. For \(a=R,R+1\) put
\[
 U_a=B_v[l]\cap D_l(Z)(a),\qquad
 K_a=U_a\cap\ker\pi,\qquad I_a=\pi U_a .
\]
The two orders give the same \(K_a\), since their
restrictions to the retained cells agree.
Multiplication by \(T\) modulo \(T^l\) preserves
\(B_v[l]\), raises the total weight by one on
surviving coefficients and commutes with \(\pi\).
Hence
\[
 T I_R\subseteq I_{R+1}\subseteq I_R,\qquad
 \dim I_R-\dim I_{R+1}\le\dim\ker(T|_{I_R})\le\delta .
\]
Indeed the kernel is supported on the last coefficient
of the discarded summands. By Section \ref{weighted217},
\[
 \dim K_R-\dim K_{R+1}
 =d_B-(\dim I_R-\dim I_{R+1})\ge d_B-\delta.
\]
Refine the quotient \(K_R/K_{R+1}\) by coefficient
index in the tie order of Section \ref{weighted217}.
Each piece projects into the same retained band for
both evaluations and lies in both images, since its
representatives satisfy both sets of jet conditions.
The pieces use distinct bands \(R-i\), so their dimensions
add. Thus
\[
 \dim(E_{v,Z}B\cap E_{v,Z'}B)\ge d_B-\delta,\qquad
 \Delta(E_{v,Z}B,E_{v,Z'}B)\le2\delta .
\]
This strengthens the bound \(4\delta\).

For flags with the same law and step distances
at most \(\xi\), clipping to \([-A,A]\) gives
squared distance at most \(4A^2\xi\). Indeed the
integral of the step distances is the first absolute
moment of the weight difference in the joint law,
by integration of indicators. Multiply by \(2A\)
to bound the second moment. Thus for common law
\(\mu\) the original distance is at most
\begin{equation}\label{tail222}
 2\left(\int (|x|-A)_+^2\,d\mu(x)\right)^{1/2}
       +2A\sqrt{\xi}.
\end{equation}
In applying this to weighted evaluation one first
works on a common Frobenius scale. The bad dimension
does not change on multiplying both weights by the
same power of \(p\). For real inputs pass to the
limit by Section \ref{weighted217} and continuity
of the clipping error.

\subsection{Refining weighted evaluation}\label{refine223}
We apply the comparison of Section~\ref{order222} to refine the evaluation
of Section~\ref{weighted217}.

Fix real interpolation data \(x\), a pair
\(\alpha,\alpha^-\) and a positive integer \(\rho\).
Write \(Z_j\) for the integral rounding of Section
\ref{build220} at \(p^j\) with zero offset, applied
to \(\alpha\).

Allow another rounding \(C_j\) at
the same scale with offset \(\tau_m\in[0,1)\)
on each summand \(m\) of a finite decomposition
\(e\) splitting both the pair and all inputs.
Opposites always use the negatives on the same
bands. Denote by \(E(C_j)\) weighted evaluation at
zero with grading \(C_j/p^j\) and these inputs.
For every \(\epsilon>0\) we claim
\begin{equation}\label{claim223}
 \exists j_0\ \forall j\ge j_0\ \forall e,\tau\
 \exists j_1\ \forall j'\ge j_1,\qquad
 D_2(E(Z_{j'}),R_{Z_{j'}}E(C_j))<\epsilon .
\end{equation}

\paragraph*{\normalfont\itshape A fixed jet image.}
Round the interpolation inputs on a fixed bounded
scale \(p^l\), with total error less than
\(\epsilon/4\). This works for every choice of
the grading by Section \ref{weighted217}.

The
rounded data still split over every admissible
\(e\). There are only finitely many output steps
at this scale. Fix one such saturated step \(B\)
in integral units. Put
\[
 R=\rho p^l,\quad p^l C_\rho(\alpha)=a+c,\qquad
 a=\lfloor p^l C_\rho(\alpha)\rfloor,\quad 0\le c<1
\]
in band coordinates, and denote projection to
\(a=h\) by \(P_h\). Take the simultaneous image
\[
 Y=\left\{\sum_{i=0}^{2R}P_{R-i}u_i:
   (u_i)\in B_0[2R+1],\quad u_i\in\{a\ge R-i\}\right\}.
\]
This is independent of \(e,j,\tau\) and splits
over \(e\) by the summand calculation.

\begin{inputclaim}[Successive grading of a pulled-back jet]\label{res:jets223}
Let \(D=p^{j-l}\), \(j\ge l\). For any integral
band function \(0\le b<D\) commuting with these
bands, with \(b=0\) on \(a=R\), the evaluation
of the pullback step with weights \(Da+b\) is
\begin{equation}\label{jets223}
 R_{-a}R_bY .
\end{equation}
\end{inputclaim}
\begin{proof}
Fix the output cell \(a=h,b=r\). In Section
\ref{weighted217} use index \(D(R-h)-r\) and
keep only the residue class \(-r\bmod D\), since
all other classes can be zero. At index
\(Di-r\) the required weight is at least
\[
 D(R-i)+r+\mathbf1_{i<R-h}.
\]
Thus the coarse coefficient must lie in
\(a\ge R-i\), and its component at equality must
have \(b\ge r\), strictly if \(R-i>h\).
For \(r=0\) these are exactly the conditions on
the original jet. For \(r>0\) the missing \(i=0\)
coefficient is forced to be zero by \(b=0\)
at \(a=R\).

The remaining \(i=1,\ldots,2R\)
are the coefficients of an arbitrary shorter
jet, by division by the local parameter and the
residue description of Section \ref{weighted217}.
In fact \(Di-r=D(i-1)+(D-r)\) for \(r>0\). Thus the retained
indices start at \(D-r\) and end at \(2RD-r\), giving \(2R\)
terms. Conversely multiplication by the local parameter inserts
the required initial zero into the coarse jet.
Thus the projected images are exactly those
obtained by requiring first \(b\ge r\) on \(Y\),
then \(a\le h\) on the projected \(b=r\) piece,
and projecting to \(a=h\). This proves \eqref{jets223},
including the sign of the second grading.
\end{proof}

\paragraph*{\normalfont\itshape Choosing a coarse comparison.}
We choose a finite partition on which the comparison of
Section~\ref{order222} is uniform.

For the actual offset put
\[
 b=\min(D-1,\lfloor Dc+\tau_m\rfloor),\quad
 b_D=\lfloor Dc\rfloor,\qquad B(g)=R_{-a}R_gY .
\]
The true \(C_j\) differs from \(Da+b\) only
where \(1-D^{-1}\le c<1\). That dimension tends
to zero uniformly in the offsets by continuity
from above. Clipping before rounding gives exactly
the clipped integer rule, since both endpoints
are integral at the given scale. Section
\ref{order222} and Proposition~\ref{res:jets223} therefore allow us to work with
\(B(b)\) up to vanishing step error.

Use \(f=-a,\ I=[-R,R]\cap\mathbb Z\) in \(P\).
For \(\gamma>0\) choose a power \(D_0\) of \(p\)
such that
\[
 P(B(b_{D_0}))>\sup_{L\in p^{\mathbb N}}
                   P(B(b_L))-\gamma .
\]
The supremum is finite since \(P\le 2R+1\).
For \(D\ge D_0\), delete from consideration
the cells with \(c\) in
\[
 \bigcup_{i=1}^{D_0-1}
 [i/D_0-1/D,i/D_0).
\]
Their dimension \(\delta_0\) tends to zero.
On the remaining cells \(b\) refines \(b_{D_0}\)
inside every group \(m\), because \(D/D_0\)
is integral. In particular
\[
 \Delta(R_bR_{b_{D_0}}Y,R_bY)\le2\delta_0 .
\]
Indeed restrict \(Y\) to the remaining cells,
where refinement gives equality, and use
monotonicity for the two compositions. As \(P\)
can only increase under grading, this gives
\[
 P(B(b))\ge P(B(b_{D_0}))-2|I|\delta_0 .
\]

\paragraph*{\normalfont\itshape Choosing the final scale.}
Now fix \(D,e,\tau\). For \(D'=p^{j'-l}\) let \(g=b_{D'}\). In each group
remove the intervals \([r-1/D',r)\) immediately below each interior jump
\(r\) of \(b\) as a function of \(c\). Their total dimension \(\delta_1\)
tends to zero for this fixed finite list. Atoms at a jump are retained on
its upper side. On the remainder \(g\) refines \(b\), hence
\(\Delta(R_gR_bY,R_gY)\le2\delta_1\). Apply \eqref{comm222}
(Section~\ref{sub222part1}) to \(R_bY\), then use contraction and the
Lipschitz bound for \(P\) to get
\begin{align*}
 \Delta(B(g),R_g B(b))
 &\le 2\delta_1+2(P(R_gR_bY)-P(R_bY))\\
 &\le 2\delta_1+2\gamma+4|I|(\delta_0+\delta_1).
\end{align*}
On \(B(b)\), already split at \(a\), grading by
\(Z_{j'}=D'a+g\) gives exactly \(R_g B(b)\).
Let \(\delta_c\) be the dimension of \(\{1-1/D\le c<1\}\).
Restoring the carry in \(C_j\) contributes at most \(2\delta_c\)
by Section \ref{order222} and contraction of \(R_{Z_{j'}}\).
Thus for the rounded inputs the discrepancy of the two steps
in \eqref{claim223} is bounded by
\[
 2\delta_c+2\gamma+4|I|\delta_0+(2+4|I|)\delta_1 .
\]
Let \(A\ge1\) bound the absolute output weights for the rounded
inputs, independently of the grading by preservation of law.
Put \(\xi=(\epsilon/(4A))^2\). Choose \(2\gamma<\xi/4\), then
\(D_0\) for each of the finitely many steps. Take \(j_0\)
so large that \(D\) dominates all these powers and
\(2\delta_c+4|I|\delta_0<\xi/2\) for each step and every
\(j\ge j_0\).

This choice precedes \(e,\tau\), since the
exceptional intervals so far involve only \(D,D_0\).
After fixing \(j,e,\tau\), take \(j_1\) so large that
\((2+4|I|)\delta_1<\xi/4\) at all steps for every \(j'\ge j_1\).
The last list of jumps can depend on the offsets. For example,
if \(D=2\) and \(c=1/4\) has positive mass, the jump
\((1-\tau_m)/2\) can be placed arbitrarily close above this
atom, although any fixed jump eventually discards none of
the atom.

Now \eqref{tail222} gives distance less than
\(2A\sqrt{\xi}=\epsilon/2\). Restoring the original inputs
on both sides contributes less than \(\epsilon/2\) by the two
contractions, proving \eqref{claim223}.

\subsection{Matching the two plane evaluations}\label{match224}
We identify the terms in the two evaluations of Section~\ref{refine223}.

Let \(\alpha,\beta\) be the positive sides of
two commuting opposite pairs. Write \(a,b\)
for their weights and \(v=\alpha\boxplus\beta\),
\(v^-=\alpha^-\boxplus\beta^-\). Suppose the
interpolation inputs split at \(v,v^-\). Use
\(E_\alpha(\theta)\) and \(E_{\beta^-}(\theta)\)
for the evaluations at zero at scale \(q=p^j\)
and clip \(\rho\) with indicated offsets. We give
the comparison.

\paragraph*{\normalfont\itshape Changing offsets on total-weight bands.}
We compare the two evaluations of Section~\ref{refine223} on intervals of
fixed total weight.

Take \(J\ge1\) and partition by
\(m=\lfloor Jq(a+b)\rfloor\), merging the two
unbounded tails separately outside a finite range.
Denote this decomposition by \(e\). On ordinary
bands write \(Jq(a+b)=m+r,\ 0\le r<1\).
For \(0\le i<J\) put
\[
 i-m=Jt_{im}+s_{im},\quad 0\le s_{im}<J,
 \qquad \tau_{im}=s_{im}/J .
\]
On the two tail bands set \(t_{im}=0,\ s_{im}=i\).
Let \(C_i\) round \(\alpha\) with these band offsets.
Adding \(t_{im}\) to the integral grading on a
whole summand leaves evaluation unchanged. Indeed
all jets split by \(e\), and on each summand
translation merely changes the reference level
of the total weights in the interior jet calculation
of Section \ref{weighted217}.

Equivalently with
range increased sufficiently, the first allowed
index changes by a constant, compensated by
multiplication or division by the local parameter.

On \(|a|,|b|<\rho\) outside the tails the comparison
of the translated weight with that for \(\beta^-\)
is therefore between
\[
 t_{im}+\lfloor qa+s_{im}/J\rfloor,\qquad
 t_{im}+\lfloor qa+s_{im}/J-r/J\rfloor .
\]
They differ only if the fractional part in the
first floor is less than \(1/J\). For each joint
weight this occurs for at most one \(i\). These
dimension counts use the common distribution of
the commuting cuts, equivalently the dimensions
of rectangles and monotone limits. Choose the
range of \(m\) to contain \(|a+b|\le2\rho\).
The mean bad dimension is then at most
\[
 \delta=\Pr(|a|\ge\rho)+\Pr(|b|\ge\rho)+J^{-1}.
\]
By Section \ref{order222} and Cauchy--Schwarz,
for the common output law \(\mu\),
\begin{equation}\label{avg224}
 \frac1J\sum_i D_2(E(C_i),E_{\beta^-}(i/J))
 \le 2\|(|x|-A)_+\|_{L^2(\mu)}+2A\sqrt{2\delta}.
\end{equation}
Given a tolerance choose \(A\) first, then
\(\rho,J\) large. The estimate is uniform in \(j\).

Here is also the averaged pairing consequence. Let \(d\) be a weak map preserving
the total opposite pair and let \(z\) split at
its image. Then
\[
 \sum_i\langle dE(C_i),z\rangle
   =\sum_i\langle dE_\alpha(i/J),z\rangle .
\]
Indeed every evaluated flag here splits at \(e\).
The map preserves the bands and restrictions
in the following sense. The two total flags keep
their joint distribution since their images are
opposite. Intersections of their steps are thus
preserved by the argument of Section \ref{chain210},
also for open endpoints by monotone limits.

The band images form a direct decomposition.
For a split step its intersections with the bands
have images contained in the corresponding
intersections after mapping. Their dimensions
already sum to the full step dimension, giving
equality. Thus on each image summand the terms
are merely permuted by \(i\mapsto s_{im}\).

Sum the band pairings. By contraction and
\eqref{avg224}, for sufficiently large \(\rho\)
and every \(j\) some common \(\theta=i/J\) satisfies
\begin{equation}\label{pair224}
 \langle dE_{\beta^-}(\theta),z\rangle
 \le\langle dE_\alpha(\theta),z\rangle+\epsilon\|z\| .
\end{equation}

\paragraph*{\normalfont\itshape Application to the raw families.}
Take \(\alpha=f_0,\ \beta=f_1\) and inputs \(z_X(s)\)
of Section \ref{plane199}.

They split at the total
pair. The centered evaluations are precisely
\(\sigma\) for the primal grading and \(\pi\tau\)
for the dual grading. Indeed on each plane band
centering subtracts half the plane weight from
each input, hence \(k/2\) times that weight from
the output by \eqref{shiftI11}.

Weighted evaluation
commutes with this translation since it acts
stepwise on each band. For general plane weights
first approximate by finite cut weights, commuting
with the grading, then use contraction. On the
dual side the swap sends the input line to the
form \(e_1^*+s e_0^*\), proportional to
\(\phi_{-s}\), and its annihilator to the line
\(d_{-s}\), also at infinity.

The reparametrization
\(s\mapsto-s\) fixes zero, and the dual zeroth
grading becomes the grading at \(h_1=\beta^-\).

Make the right side of \eqref{avg224} less than
\(\epsilon\), fixing \(\rho,J\). Choose \(j\ge j_0\) from
\eqref{claim223} at this clip before forming the decomposition
\(e\) with \(q=p^j\). The average gives an \(i\) with
\(D_2(E(C_i),\pi\tau)<\epsilon\) for the dual choice
\(j,i/J\). Only now choose \(j'\ge j_1(j,e,(\tau_{im})_m)\)
for the primal choice \(j',0\). In particular the comparison
does not require uniformity of \(j_1\) in the offsets.
Writing \(R=R_{Z_{j'}}\), we have
\[
 D_2(\sigma,R\pi\tau)
 \le D_2(E(Z_{j'}),R E(C_i))+D_2(E(C_i),\pi\tau).
\]
Both scales and the clip can be required to exceed
any prescribed lower bounds. Contraction gives
\[
 D_2(\sigma,R_{Z_{j'}}\pi\tau)<2\epsilon .
\]
By Section \ref{other221} the grading fixes \(\pi w\).
Consequently
\[
 \langle\tau,w\rangle
 \le\langle R_{Z_{j'}}\pi\tau,\pi w\rangle
 \le\langle\sigma,\pi w\rangle+2\epsilon\|w\|.
\]
Here \(\|w\|\le\sqrt M+\lambda\sqrt m\) by the
center bound. This proves \eqref{cut216}. Applying
Sections \ref{other221} and \ref{combine216}
proves the finite assertion of Section \ref{chain210}
and hence its countable construction.

\subsection{Plane tests relative to a weak map}\label{test225}
We extend the plane tests of Section~\ref{match224} to a weak map between
the two systems.

We start the descent.
Suppose \(d\) is an equivariant weak map carrying
a system \(Y\) to \(Y'\), including its opposite
pairs. An extension here means embeddings of both
models into new ones with an equivariant weak map
between the new models making the square commute.
Identify the old objects with their embedded images.
Fix a target flag \(z\) split at \(V_{Y'},V_{Y'}^-\).
Use \(f_i,h_i\) for \(Y\).

In an extension there are exact plane families
\(U,W\) satisfying the first condition of Section
\ref{combine216} for \(Y,Y^\vee\) alone, with
\begin{equation}\label{weakcut225}
 \langle d(\pi\tau),z\rangle\le\langle d\sigma,z\rangle .
\end{equation}
For any old source flag \(L\) split at \(f_0,h_0\)
and any old source system \(A\) with \(f^A_0\)
split there, we can require
\begin{align}
 \sum_s\langle F_Y(d_s),L\rangle
 &\le\langle U_0,L\rangle,\label{positive225}\\
 M(A)&\le M(Y)+2k\langle U_0,D\rangle+
                         k^2\|D\|^2,\qquad
 D=f^A_0\boxplus h_0 .\label{vary225}
\end{align}
These tests concern the source before extension.

\paragraph*{\normalfont\itshape Proof of the tests.}
Use the raw construction of Section \ref{build220}.

For \eqref{positive225} use the constant test at
\(L\) in \eqref{support203}. Its weighted evaluation
is \(R_Z L=L\), and evaluation can only increase
the generic pairing. This proves the inequality
at each mesh, passing from bounded rational meshes
to real inputs by contraction.

For the second inequality let \(\xi,\zeta\) denote
the saturated interpolations of the full pencils
of \(Y,A\), respectively. At a fixed common scale, all inputs
in the next calculation denote their normalized rounded flags.
In particular \(M(Y)=\|\xi\|_g^2\), \(M(A)=\|\zeta\|_g^2\)
and \(d_0\) refer to that scale. These three quantities converge
to their unrounded values by contraction. Put
\[
 L_s(\omega)=J_s(F_A(d_s);\omega)-J_s(F_Y(d_s);\omega).
\]
By \eqref{support203} and \eqref{diff203},
writing \(r=d_g(\zeta,\xi)\) and \(d_0=D_2(f_0^A,f_0)\),
\begin{align*}
 M(A)-M(Y)
 &\le(\zeta,\xi)_g-M(Y)+\sum_s L_s(\zeta)\\
 &\le\tfrac12(M(A)-M(Y)-r^2)+\sum_s L_s(\xi)+kd_0r .
\end{align*}
Here the first line uses equality for the list of \(A\)
tested on its own output, then the upper bound for the
list of \(Y\) tested on that same output. In the second
line each node distance equals \(d_0\) by equivariance.
Keeping the square from polarization gives the upper
bound below. For the lower bound, test the list of \(A\)
on \(\xi\). Then \(M(Y)+\sum_s L_s(\xi)\le(\xi,\zeta)_g\).
Together these yield
\[
 r^2\le M(A)-M(Y)-2\sum_s L_s(\xi)
 \le k^2d_0^2-(r-kd_0)^2 .
\]
More generally, for arbitrary lists replace \(kd_0\)
on the right by the sum of the individual node distances.
For the two pencils put \(D_*=kd_0\). Then
\[
 2(r-D_*/2)^2
 \le D_*^2/2,\qquad
 M(A)-M(Y)\le 2\sum_s L_s(\xi)+D_*^2 .
\]
The first inequality follows from \(r^2+(r-D_*)^2\le D_*^2\).
We use the second inequality below.
The local differences on \(\xi\) agree at all
nodes by simultaneous changes of plane basis and
projective parameter.

Indeed choose a matrix over \(\F_p\) taking the zeroth line
to the line at \(s\), and use its projective transformation on
the parameter. This permutes the entire pencil. Both lists
are rounded by direction-independent rules, so the two lists
transform equivariantly at each scale. The rooted marked points
are unchanged by Frobenius, and \(\xi\) transforms with the
pencil of \(Y\). Thus \(\sum_s L_s(\xi)=kL_0(\xi)\) before
taking the limit. At zero
insert the rounded grading \(c\) of Section
\ref{build220}. By \eqref{diff203} with the zero
test, then \eqref{diff217},
\[
 L_0(\xi)\le D_2(c,f_0)\sqrt{M(Y)}
             +\langle U_0,R_Z f_0^A\boxplus c^-\rangle .
\]
Here the displayed bound is written after taking
the input approximation limit for fixed grading.
Indeed the finite right sides converge by contraction
and continuity of the norms, so one may equivalently
apply the bound before passing to the limit in the
preceding inequality. Since \(R_Z f_0^A=f_0^A\)
and \(D_2(f_0^A,f_0)=\|D\|\), replacing \(c^-\)
by \(h_0\) contributes at most \(\eta\sqrt{M(Y)}\).
Multiplying by two gives \eqref{vary225} up to
\(4k\eta\sqrt{M(Y)}\).

Finally \eqref{pair224} for the centered inputs
of \(Y\) gives \eqref{weakcut225} up to
\(\epsilon\|z\|\) with both scales and the clip
arbitrarily large. The total pair is preserved
by \eqref{weak210}. Take simultaneous ultrapowers
of the two models as the errors decrease to zero.
Their constant embeddings and the coordinatewise
weak map give the required commuting square.

On flags this follows by uniform clipping and
rounding, since the weak map preserves each law.
More explicitly, the assignment
\([A_n]\mapsto[dA_n]\) is well defined by contraction and
preserves the weak map inequalities by passage to classes.
For varying flags obeying the clipping hypothesis, \(d\)
commutes with every clipped rounding, and the approximation
error is unchanged since it depends only on the marginal law.
Thus the flag of the induced map is the limit of the image
flags, even at atoms where taking the class of an unrounded
step need not give the limiting step.
Use Section \ref{combine216} for the centers.
The inequalities hold in the limit for every
fixed old test, since the choices of meshes were
independent of those tests. This proves all three
assertions.

\part{Weight functions, grading and interpolation}\label{partweights}

\section{Interpolation of weights and equality of energies}\label{topic59}
The plane tests in Section~\ref{test225} give an interpolation formula for
weights. Applying it on an interval of functions identifies the image of the
center by equality of energies.

\subsection{The interpolation formula for a weight function}\label{profile226}
In this subsection we derive the interpolation formula for the weight
functions of Section~\ref{profcont11} by first centering them.

Suppose \(X\) has a model \eqref{model202}, including
extremality of the systems for \(u\mathbf1_U(u)\).
Write \(\nu\) for its measure and put
\(k=p+1,\ \lambda=k/2\). For a bounded nonnegative
Borel weight function \(\gamma\) on \([1,p)\) let
\[
 r_\gamma(u)=
 \begin{cases}
 u p^{\lceil\log_p(\gamma(u)/u)\rceil},&\gamma(u)>0,\\
 0,&\gamma(u)=0 .
 \end{cases}
\]
Thus \(\gamma\le r_\gamma\le p\gamma\), with
strict second inequality wherever \(\gamma>0\).
Write \(z_\gamma=z_{X_\gamma}\). We prove the following identities at every rational node \(s\):
\begin{align}
 \mathcal I_s((z_\gamma(v))_v)
 &=z_{2|\lambda\gamma-r_\gamma|}(s),\label{node226}\\
 S(X_\gamma)^2&=2\int(\lambda\gamma-r_\gamma)^2\,d\nu .
 \label{energy226}
\end{align}

\paragraph*{\normalfont\itshape The two tests.}
Every weight function taking values in
\(\{0\}\cup u p^{\mathbb Z}\) at \(u\) gives an
extremal system. Indeed restrict first to finitely
many exponents. The systems on disjoint exponent
sets are orthogonal, and Section \ref{orth205}
and stability under powers of \(p\) apply.

Exhaust the exponents and use dominated convergence,
\eqref{model202} and interpolation contraction.
In particular \(R=X_{r_\gamma}\) and \(R/p\)
are extremal. Write
\[
 G=X_\gamma,\quad
 T=X_{(k\gamma-2r_\gamma)_+},\quad
 T'=X_{(2r_\gamma-k\gamma)_+}.
\]
Then \(R/p\preceq G\preceq R\), both \(T,T'\)
are bounded in order by constant multiples of
\(R/p\), and
\[
 kG+T'=2R+T,\qquad q(T,T')=0,
 \qquad q(A,B)=[A,B]/2 .
\]
Take the test of \eqref{test208} for \(R,T\)
and the one for \(R/p,T'\), denoting them by
\(\xi,\xi'\). Because the endpoints are ordered,
\(L(G,R;T)=q(R-G,T)\) and
\(L(G,R/p;T')=q(G-R/p,T')\). Thus
\begin{align*}
 \mathcal B_{z_G}(\xi)
 &=kq(G,T)-2q(R,T)=q(T,T),\\
 \mathcal B_{z_G}(\xi')
 &=(2k-2)q(R/p,T')-kq(G,T')=q(T',T').
\end{align*}
These equalities follow by pairing the displayed
sum identity with \(T,T'\). The evaluations at
\(s\) are \(z_T(s),z_{T'}(s)\), so
\((\xi,\xi')_g\le q(T,T')=0\).

Set \(D=q(T,T)+q(T',T')\) and let \(h\) be the
saturated output of \(z_G\). From \eqref{zero204}
and contraction,
\[
 \|h\|_g^2\le D_2(kz_G(s),2z_R(s))^2=D .
\]
On the other hand each of \((h,\xi)_g,(h,\xi')_g\)
dominates the corresponding test value. Hence
\[
 D\le \langle h_s,z_T(s)\rangle+
          \langle h_s,z_{T'}(s)\rangle
 \le\langle h_s,z_{T+T'}(s)\rangle
 \le\|h\|_g\sqrt D\le D .
\]
This uses simultaneous evaluations on common
approximations as in Section \ref{frame208}.
The squared distance between \(h_s\) and
\(z_{T+T'}(s)\) is zero, also when \(D=0\).
This proves both formulas. In particular \(R\)
is an extremal approximant to \(G\).

\paragraph*{\normalfont\itshape Generation of the centered weight functions.}
We generate the centered functions of Section~\ref{profcont11} by linear
combinations of interval functions.

We use the following lattice argument.
Let a closed set of flags contain all \(z_X(s)\)
and all evaluations of \((l z_X(v))_v\) at the
nodes for \(l>0\). Suppose it is closed under
nonnegative scaling and \(\boxplus\). It contains
all \(z_\gamma(s)\).

Indeed call a weight function available
if all its centered directions belong to the set.
Available weight functions are closed under addition,
nonnegative scaling and \(L^2(\nu)\) limits with
bounded nonnegative limit, by \eqref{model202}.
They are also closed under positive differences.
For distinct \(s,t\) use the basis \(d_s,d_t\)
to obtain
\[
 z_\gamma(s)\boxplus z_\psi(t)
 =z_{(\gamma-\psi)_+}(s)\boxplus z_{(\psi-\gamma)_+}(t).
\]
This follows by removing the common minimum
on the simultaneous bands. Add the corresponding
identity with \(t\) replaced by a third direction
\(v\). To justify cancellation across the two bases,
put \(A=(\gamma-\psi)_+\), \(B=(\psi-\gamma)_+\).
The two left members after cancellation are
\(z_{A}(s)\boxplus z_B(t)\) and
\(z_A(s)\boxplus z_B(v)\).

Their sum need not
be regrouped formally. The following argument
justifies the regrouping using the order relations.
Indeed \(z_B(t),z_B(v)\) are opposite and
\(z_A(s)\) pairs to zero with each by disjoint
support and \eqref{center199}. Thus \(z_A(s)\)
splits at this pair by \eqref{opp11}. On its
bands the two translations cancel, giving exactly
\(2z_A(s)\). This proves availability of \(A\).

By \eqref{node226} the continuous functions
\(u\mapsto|\lambda l-r_l(u)|\) are available
for every constant \(l>0\). Regard \([1,p)\)
as a circle by identifying \(1,p\) in the closed
interval. At a jump of \(r_l\) its two limiting
values are \(l,pl\), equidistant from \(\lambda l\).
The endpoint identification follows from invariance
under \(u\mapsto pu\).

These functions separate
points, since \(l=u/\lambda\) gives a zero precisely
at the class of \(u\). The real differences of
available continuous functions form a vector
lattice containing constants, by positive differences.
The lattice form of the Stone--Weierstrass
theorem~\cite{Stone} gives uniform density on the circle.
Indeed, the uniform closure is again a lattice, so
\cite[Lemma~4.49]{Folland} applies. To approximate
a continuous function, interpolate its values at
any two points by an affine function of a separating
member.

For one fixed point take a finite maximum
using the open cover where these functions exceed
the target minus the tolerance. This maximum
agrees at the fixed point. Take a finite minimum
of such maxima using the neighborhoods where each
is below the target plus the tolerance.

Taking
positive parts gives available approximations for
nonnegative targets. On the compact metric circle every
open set is a countable union of compact sets. Thus the
finite Borel measure \(\nu\) is regular and continuous functions
are dense in \(L^2(\nu)\)~\cite[Theorems~2.18 and~3.14]{Rudin}.
For \(f\ge0\) we have \(\|g_+-f\|_2\le\|g-f\|_2\), so the
same approximation works in the nonnegative cone, including
for measures with atoms. The same proof
works for paired flags of two models, using the sum
of their measures and componentwise operations.

\subsection{Recovering line flags and their splittings}\label{recover227}
We recover the line flags and their splittings from the interpolants of
Section~\ref{profile226}.

Here are two consequences of Section \ref{profile226}.

\paragraph*{\normalfont\itshape Descent through an embedding.}
We descend the flags of Section~\ref{profile226} along the map of
coefficient spaces.

For \(i>0\) let \(\pi_i\) interchange indices
\(1,i\). On any finite set of coordinate bands
the two expressions
\[
 2\pi_i z_\gamma(0)=f_0^{X_\gamma}\boxplus h_i^{X_\gamma},
 \qquad
 2\pi_i z_\gamma(\infty)=h_0^{X_\gamma}\boxplus f_i^{X_\gamma}
\]
are ordinary sums of weights. Average either
over any \(n\) distinct positive indices by
successive sums and division by \(n\). By
\eqref{gram199} the distances to \(f_0^{X_\gamma}\)
and \(h_0^{X_\gamma}\), respectively, are both
\(|X_\gamma|/\sqrt n\). Finite cut approximation
justifies the sums for arbitrary weights.

Suppose now an equivariant embedding carries \(X\)
to a system admitting \eqref{model202}. Its image
on flags is closed by completeness and isometry.
It contains all the centered flags of the embedded
system and their scaled pencil evaluations by
Section \ref{chain210}. It is closed under sums
and nonnegative scaling.

By Section \ref{profile226}
it contains all centered weight functions, hence by the
averages both coordinate flags at zero for every
weight function. Equivariance gives all line and form
entries. Their preimages satisfy the same system
axioms, since equality, opposition and splitting
are reflected by the isometry and \eqref{opp11}.

Interpolation norms are preserved in both directions
on this image. This proves \eqref{model202} and
elementary extremality in the source with the
unchanged measure. The same argument on the closed
diagonal of two copies proves uniqueness of the
flags defined by weight functions for fixed \(X\), by the paired version
of Section \ref{profile226}. The measures then
agree by testing indicators in \eqref{model202}.

\paragraph*{\normalfont\itshape Splitting with some forms excluded.}
We isolate the summands of Section~\ref{profile226} that remain after a
finite set of forms is excluded.

Fix \(n\ge0\). Suppose a subobject \(A\) splits
at all pairs
\[
 F_X(d),H_X(\phi),\qquad
 \phi(d)\ne0,\quad \phi(e_i)=0\quad(0\le i<n).
\]
For the indicator flag \(a=\mathbf1_A\) we claim
\begin{equation}\label{tail227}
 \langle a,F_{X_\gamma}(d)\rangle
 =\langle a,H_{X_\gamma}(\phi)\rangle=0
\end{equation}
for every such pair. Normalize \(\phi(d)=1\).
Choose a finite basis change \(g\) carrying
\(e_0,e_0^*\) to \(d,\phi\), by completing \(d\)
with a basis of the kernel in sufficiently many
coordinates. For all sufficiently large \(i\)
the two forms of the plane \(g\pi_i\) are
\(\phi,e_i^*\), so every plane form annihilates
the excluded coordinates.

For distinct \(s,t\)
the two crossed vector and form pairs have
nonzero evaluation. Their two pairing sums with
\(a\) are zero by splitting. Adding and using
superadditivity shows
\[
 \langle a,g\pi_i z_X(s)\rangle+
 \langle a,g\pi_i z_X(t)\rangle\ge0 .
\]
Opposition gives the reverse. Three distinct
directions now give zero for each individual
pairing.

The set \(\{y:\langle a,y\rangle\ge0\}\) is
closed under limits, nonnegative multiples and
sums. It contains the scaled pencil evaluations
in this plane since a constant test gives a lower
bound by the sum of the input pairings, by Section
\ref{generic203}. Hence it contains all
\(g\pi_i z_\gamma(s)\) by Section \ref{profile226}.

Use the preceding averages over sufficiently late
indices, followed by \(g\), to get nonnegative
pairings with both members of \eqref{tail227}.
Their sum is nonpositive, proving the claim.
In particular \(A\) splits at every corresponding
weight function pair. For a flag all of whose steps meet
the hypothesis, the same zero pairings follow by
integrating the step pairings, since line and form
flags have mean zero.

\subsection{A bound on a whole interval of weight functions}\label{cap228}
We bound the interpolants of Section~\ref{recover227} uniformly on a whole
interval.

We give a finite grading version. In a weight function model write
\(V_\psi=V_{X_\psi}\), and abbreviate the integral
pairing of weight functions to \((\psi,c)\). Let \(y_s\)
be flags indexed by the rational directions.
For each \(s\) choose a complementary vector
\(d'_s\) in the plane. Assume for every weight function
\(\psi\)
\[
 \langle y_s,F_{X_\psi}(d'_s)\rangle
 =\langle y_s,H_{X_\psi}(\phi_s)\rangle=0 .
\]
These are opposite flags. Thus \(y_s\) splits
at the pair. Since \(F_{X_\psi}(d_s)\) also
splits there, translation on its bands gives
\begin{equation}\label{pair228}
 \langle y_s,V_\psi\rangle
 =\langle y_s,F_{X_\psi}(d_s)\rangle
 =2\langle y_s,z_\psi(s)\rangle .
\end{equation}
Let \(c\) take values in \(\{0\}\cup u p^{\mathbb Z}\)
at \(u\). Define
\[
 B=\frac{k\sum_s\|y_s\|^2-S((y_s)_s)^2}{2}-p(c,c),
 \qquad
 L_y(\psi)=\sum_s\langle y_s,V_\psi\rangle-k(\psi,c).
\]
We claim
\begin{equation}\label{cap228eq}
 c\le\psi\le pc\quad\Longrightarrow\quad L_y(\psi)\le B .
\end{equation}

\paragraph*{\normalfont\itshape Endpoint choices.}
If \(\psi\) takes only the two endpoint values
pointwise, \(X_\psi\) is extremal by Section
\ref{profile226}.

By \eqref{zero204} the list
\((2z_\psi(s)/k)_s\) has zero output norm.
Contraction followed by Cauchy--Schwarz gives
\begin{align*}
 S((y_s)_s)^2
 &\le k\sum_s D_2(y_s,2z_\psi(s)/k)^2\\
 &= k\sum_s\|y_s\|^2-2\sum_s\langle y_s,V_\psi\rangle
                                      +2(\psi,\psi).
\end{align*}
Since \(\psi^2+pc^2=k\psi c\) this proves the
claim at the endpoints.

\paragraph*{\normalfont\itshape Subtraction of a weight function.}
Allow the list to be transformed by any finite
sequence of ordinary gradings on finite cuts of
plane pairs \(V_\delta,V_\delta^-\), applied
simultaneously to all entries. Every flag defined by a weight function
in the plane is fixed, including the complementary
pairs, by Section \ref{plane199}.

Thus the zero
pairings persist by Section \ref{chain210}.
The output norm can only increase by \eqref{gain210};
the individual norms are unchanged. Hence the
same endpoint bounds with the original \(B\)
hold for every transformed list \(w\).

\begin{lemma}[Subadditivity under repeated grading]\label{res:sub228}
Let \(\psi,\delta\) be bounded nonnegative weight functions. If
\(L_w(\psi)\le C\) for every list \(w\) obtained by the finite gradings
above, then for every such \(w\),
\begin{equation}\label{sub228}
 L_w(\psi+\delta)\le C+L_w(\delta).
\end{equation}
\end{lemma}
\begin{proof}
Grade once more at a finite rounding \(v\)
of \(V_\delta\) with the given splitting, producing
\(w'\). Pairing with \(V_{\psi+\delta}\) can only
increase, and pairing with \(v\) is unchanged
by telescoping the filtered dimensions. Since
\(w'_s,V_\psi\) split at the rounding, we have
\[
 \langle w'_s,V_\psi\boxplus v\rangle
 =\langle w'_s,V_\psi\rangle+\langle w_s,v\rangle .
\]
By midpoint contraction,
\(D_2(V_{\psi+\delta},V_\psi\boxplus v)\le D_2(V_\delta,v)\).
Since \(\|w_s\|=\|w'_s\|=\|y_s\|\), the two replacements give
\[
 \langle w_s,V_{\psi+\delta}\rangle
 \le\langle w'_s,V_\psi\rangle+\langle w_s,V_\delta\rangle
       +2\|y_s\|D_2(v,V_\delta).
\]
Sum and subtract \(k(\psi+\delta,c)=k(\psi,c)+k(\delta,c)\) to get
\[
 L_w(\psi+\delta)\le L_{w'}(\psi)+L_w(\delta)
 +2D_2(v,V_\delta)\sum_s\|y_s\|.
\]
Use \(L_{w'}(\psi)\le C\) and let \(D_2(v,V_\delta)\to0\)
to obtain \eqref{sub228}.
\end{proof}

For \(c\le\psi\le pc\) put
\(a=(\psi-c)/((p-1)c)\) on \(c>0\), zero elsewhere.
Take the average of \(n\) endpoint choices which
equal \(pc\) on \(a\ge i/n\) and \(c\) elsewhere,
\(1\le i\le n\). By \eqref{sub228} of Lemma~\ref{res:sub228} and homogeneity
its value under every \(L_w\) is at most \(B\).
It differs from \(\psi\) by at most \((p-1)c/n\).
By \eqref{model202},
\[
 |L_w(\psi)-L_w(\delta)|
 \le\Big(\sqrt2\sum_s\|y_s\|+k\|c\|_{L^2(\nu)}\Big)
                \|\psi-\delta\|_{L^2(\nu)} .
\]
This proves \eqref{cap228eq} uniformly, so that
\eqref{sub228} applies with \(C=B\) throughout
the interval.

\paragraph*{\normalfont\itshape Equality at a regular constant.}
We apply the comparison of Section~\ref{recover227} at a continuity point
of the family.

\begin{inputclaim}[Equality at an interior weight]\label{res:edge228}
Suppose \(c=r_l\) for a constant \(l>0\) such
that \(\nu\{u:r_l(u)=l\}=0\). Then
\(c<pl<pc\) almost everywhere. If
\(L_y(pl)=B\), then
\begin{equation}\label{edge228}
 B=0,\qquad L_w(b)=0
 \quad\text{for every transformed list and bounded nonnegative weight function }b .
\end{equation}
\end{inputclaim}
\begin{proof}
Indeed \(L_y(pl)\le L_w(pl)\le B\) because the
gradings fix \(V_{pl}\) and can only increase its
pairings. Thus \(L_w(pl)=B\) for all \(w\).
For \(t>0\) small enough that \(t\|b\|_\infty<pl\),
clipping \(pl\pm tb\) into \([c,pc]\) changes it by
\(o(t)\) in \(L^2\). The quotient of the change by
\(t\) is bounded in absolute value by \(b\) and tends
to zero almost everywhere by strict interiority.

Hence
\(L_w(pl\pm tb)\le B+o(t)\) uniformly over all \(w\).
Superadditivity on the plus side and \eqref{sub228}
on the minus side now give
\[
 B+tL_w(b)\le L_w(pl+tb)\le B+o(t),\qquad
 B=L_w(pl)\le B+o(t)+tL_w(b).
\]
For the second inequality the same uniform upper bound
holds after any further grading, as required in
\eqref{sub228}. Division by \(t\) gives \(L_w(b)=0\).
Taking \(b=pl\) gives \(B=0\).
\end{proof}

\subsection{Equality of energies across a weak map}\label{energy229}
We compare the energies on the two sides of the weak map in
Section~\ref{test225}.

Let \(d\) carry \(X\) to \(X'\), and fix a model
\eqref{model202} for \(X'\). Call \(Y\) a lift of
\(\gamma\) if it is compatible with \(X\) and
\(dY=X'_\gamma\), on both sides of every coordinate
pair. Write \(f_i(\gamma),h_i(\gamma)\) for target
weight function coordinates. We claim
\begin{equation}\label{lift229}
 S(Y)^2=2\int(\lambda\gamma-r_\gamma)^2\,d\nu .
\end{equation}
Only the upper bound follows immediately from
\eqref{gain210} and \eqref{energy226}.

\paragraph*{\normalfont\itshape The tail pencil.}
Take a family \(U\) for \(Y\) as in Section
\ref{test225}, initially using \(z=0\).

Embeddings preserve the quantities being compared.
In fact for the following calculation the exact
conditions of Section \ref{extract214} for \(Y\)
alone suffice if \(U_0\) also splits at the
second positive coordinate pair of \(X\), of
index two. This extra splitting follows by
\eqref{positive225} for \(L=f_2^X,h_2^X\):
the two sums vanish by \eqref{gram199}, and the
pairings on the right sum to at most zero.

Write \(m=|Y|^2,\ M=M(Y),\ g=\langle U_0,f_0^Y\rangle
-\lambda m\), \(t=p/k\). Put
\[
 y_s=d(U(d_s)\boxplus t h_0^Y),\quad
 y=y_0,\qquad c=r_\gamma .
\]
Use Section \ref{cap228} on the target tail,
with coordinates \(1,2,\ldots\) and forms extended
by zero. The restricted weight function systems have
the same model since all finite planes are related
by permutations. To check the hypothesis, first
consider \(dU_0\). It splits at every pair of
the restricted \(X'\) whose form vanishes on
\(e_1\).

Indeed normalize the value on the given
vector to one and extend \(e_1\) to a basis of
the kernel, adjoining that vector as the second
basis vector. This is a tail change fixing \(e_1\),
so it fixes \(U_0\) and transports the index two
splitting, preserved by \(d\).

Apply \eqref{tail227}
on the tail with one excluded coordinate to
each step of \(dU_0\). Its pairings with
\(f_2(\delta),h_2(\delta)\) vanish for every
weight function \(\delta\).

Now \(y=dU_0\boxplus t h_0(\gamma)\) by
\eqref{weak210}. The translation does not change
pairings with either weight function coordinate at any
positive index, by splitting at the zeroth pair
of \(X'_\gamma\) and \eqref{gram199}. Transport
by a tail change taking \(e_1\) to \(\iota d_s\)
and \(e_2\) to a complementary vector to verify
the two hypotheses of Section \ref{cap228}
at \(s\). In particular
\[
 L_y(\psi)=k\big(\langle dU_0,f_1(\psi)\rangle-(\psi,c)\big),
 \quad \langle dU_0,f_1(\gamma)\rangle
 =\lambda m-g .
\]
The last pairing is preserved by splitting at
the index one pair of \(Y\).

\paragraph*{\normalfont\itshape Comparing the bounds.}
We combine the upper and lower bounds for the weak map of
Section~\ref{test225}.

We have
\begin{align*}
 k^2\|y\|^2&=k^2 M+p^2m-2pk(\lambda m+g),\\
 S((y_s)_s)^2&\ge(k^2-p)(M-pm)
\end{align*}
by \eqref{large214} and \eqref{gain210}. Subtract,
divide by two and use \(M=2\lambda^2m+S(Y)^2\).
Since \(c\le p\gamma\le pc\), \eqref{cap228eq}
now gives
\[
 pk\big(\lambda m-g-(\gamma,c)\big)
 \le B\le p\big(\lambda^2m+S(Y)^2/2-kg-(c,c)\big).
\]
Cancel \(p\) and \(kg\). Since \((\gamma,\gamma)=m\),
the resulting lower bound is exactly the reverse
inequality of \eqref{lift229}. Thus both inequalities
are equalities.

If \(\gamma=l>0\) is regular in the sense of
Section \ref{cap228}, put \(P=f_1(c)\).
Equation \eqref{edge228} of Proposition~\ref{res:edge228} gives
\(\langle dU_0,f_1(\psi)\rangle=(\psi,c)\)
for every bounded nonnegative weight function \(\psi\).
In particular
\begin{equation}\label{norm229}
 \langle dU_0,P\rangle=\|P\|^2,\qquad
 \|P\|^2=\lambda^2m+S(Y)^2/2-kg .
\end{equation}
In particular these hold for any exact plane
family for \(Y=lX\), since the index two
splitting then follows by rescaling.

\subsection{Identifying the image of the center}\label{image230}
We identify the image of the center by equality in the energy comparison of
Section~\ref{energy229}.

For a regular constant \(l>0\) take \(Y=lX\)
and \(c=r_l\). For a signed weight function \(a\) use
\[
 D_i(a)=f_i(a_+)\boxplus h_i(a_-),\qquad
 a=\lambda l-c\ \text{ in the application}.
\]
The flags \(D_i(a),D_i(-a)\) are opposite.
Signed weights at one index add in the common
bands of all weight functions concerned, and pair by
integration of their product. At distinct indices
the pairings vanish. These facts follow by
\eqref{gram199} and \eqref{model202}.

\paragraph*{\normalfont\itshape Equality for each family.}
We prove the center identities. Write
\(b,u,\sigma\) as in Section \ref{extract214}
for any exact family for \(Y\).

The center \(b\)
splits at all tail pairs of \(X\) by the coordinate
splittings and tail invariance. Apply Section
\ref{recover227} with no excluded coordinate on
the tail to the steps of \(db\). It follows that
\(db\) splits at every positive-index weight function pair
and pairs to zero with its two entries. The same
is true of \(du=db\boxplus\lambda h_0(l)\) by
the common zeroth splitting and \eqref{gram199}.

For \(P=f_1(c)\), put \(T=db\boxplus P\).
By \eqref{cent214} and \eqref{norm229},
\begin{align*}
 \|T\|^2&=\|b\|^2+\|P\|^2
 =2\lambda^2m+\|u\|^2+S(Y)^2/2\ge M,\\
 \langle dU_0,T\rangle
 &\ge\langle U_0,b\rangle+\|P\|^2=\|T\|^2 .
\end{align*}
Since \(\|dU_0\|^2=M\), equality holds throughout
and \(dU_0=T\). In particular
\begin{align}
 \|u\|^2&=S(Y)^2/2,\qquad
 \langle dU_0,db\rangle=\langle U_0,b\rangle,\nonumber\\
 d\sigma&=du\boxplus D_1(-a).\label{sig230}
\end{align}
For the last formula subtract \(\lambda\) times
the two coordinate weights of \(Y\) from \(dU_0\).
This is legitimate on the common finite cuts of
the zeroth pair of \(Y'\) and the index one
weight function pairs, then by approximation.

\paragraph*{\normalfont\itshape Choosing the target test.}
Now use Section \ref{test225} with \(z=D_0(a)\),
which splits at the plane pair of \(Y'\).

For the resulting dual family the signed weight function
coordinates are \(D_i(-a)\) in the original
notation, since taking the dual interchanges
\(f,h\). Thus \(d\tau=dw\boxplus D_1(a)\)
and \(dw\) pairs to zero with both signed entries
at index one. Since the swap acts identically
in the two actions, \eqref{weakcut225} implies
\[
 \|D_0(a)\|^2
 \le\langle d(\pi\tau),D_0(a)\rangle
 \le\langle d\sigma,D_0(a)\rangle
 =\langle du,D_0(a)\rangle .
\]
The first bound is superadditivity. For the last
equality both \(du,D_0(a)\) split at the signed
index one pair, and the two indices are orthogonal.
By \eqref{lift229} and \eqref{sig230},
\(\|D_0(a)\|^2=\|du\|^2\), giving
\begin{equation}\label{center230}
 du=D_0(a),\qquad db=D_0(a+\lambda l).
\end{equation}
The second identity translates back at the zeroth
pair. The signed-coordinate identity there uses
the explicit first equality, so no splitting of
an unknown center at all zeroth weight functions was
presupposed.

\paragraph*{\normalfont\itshape Compatibility with bounded lifts.}
We use the energy identity of Section~\ref{energy229} to prove splitting
for lifts dominated by a multiple of \(X\).

Let \(G\) be any old lift of \(\gamma\) with
\(G\preceq C X\) for a finite \(C\). We claim
the selected \(U_0\) splits at the pairs of \(G\)
of indices zero through two. For small \(t>0\)
the two systems \(Y_\pm=lX\pm tG\) exist by
the order assumption, using the compatible
difference for the minus sign.

They lift
\(l\pm t\gamma\): choose \(t\) also so
\(t\|\gamma\|_\infty\le l\), and apply
\eqref{weak210} to their coordinate sums and
differences. Their compatibility with \(X\)
follows on common bands.

In fact the two pairings can be computed separately.
By \eqref{lift229}, \eqref{full213} and preservation
of the norm of a lift, the integrand for \(M(Y_\pm)\) is
\[
 m_u(x)=\tfrac12 k^2 x^2+2(\lambda x-r_x(u))^2,
 \qquad x=l\pm t\gamma(u).
\]
For fixed \(u\) outside the null exceptional set
\(r_x(u)\) is constant near \(l\). Thus
\(m_u'(l)=k^2l+4\lambda(\lambda l-r_l(u))
=2k(kl-r_l(u))\).
The squared term is continuous at the rounding jumps.
On \([l/2,2l]\) there are only finitely many such jumps
for each \(u\), and \(r_x\le px\) bounds the absolute
piecewise derivatives by a constant depending only on
\(p,l\). The difference quotients are therefore dominated
by a constant times \(\gamma(u)\), integrable for the
finite measure \(\nu\). Dominated convergence gives
\[
 \lim_{t\downarrow0}\frac{M(Y_\pm)-M(Y)}{2kt}
 =\pm I,\qquad I=\int(kl-r_l(u))\gamma(u)\,d\nu(u).
\]
In \eqref{vary225} the increments are \(t f_0^G,t h_0^G\).
Dividing by \(2kt\) leaves a quadratic error
\(kt|G|^2/2\to0\). Hence
\[
 I\le\langle U_0,f_0^G\rangle,\qquad
 -I\le\langle U_0,h_0^G\rangle .
\]
The two right sides have nonpositive sum by opposition.
Both inequalities are equalities and \eqref{opp11}
gives the zeroth splitting. For the plane pair and index
two pair of \(G\), both members split at the
zeroth pair of \(Y\), and each pair splits all
full plane inputs of \(Y\).

Apply \eqref{positive225}
to both members and sum, obtaining the other
two splittings. The plane and zeroth splittings
imply the first by the plane translation formula
of Section \ref{build220}. This proves the
simultaneous assertion for every old
bounded lift.

\section{Opposites and descent of weight functions}\label{topic60}
We choose an opposite in the grading of Section~\ref{image230} and realize a
line and its dual in a common extension. Descent then gives weights on one
digit and their copies on disjoint sequences.

\subsection{Grading with a prescribed opposite}\label{grade231}
We choose a grading with a specified opposite for the center in
Section~\ref{image230}.

We give the relative grading argument. Suppose \(b,b'\) are invariant for
the group under consideration and \(db,db'\)
are opposite. Then \(b,b'\) are opposite already,
since \(d\) increases pairings and preserves norms.
Take finite clipped mesh gradings of \(b\) placed
in the bands given by \(b'\), with mesh tending
to zero and range tending to infinity.

In the
simultaneous ultrapower of Section \ref{test225}
write \(C\) for their limiting weak map and
continue to use \(d\) for the extended map.

\begin{lemma}[Grading relative to an opposite pair]\label{res:map231}
Identify each flag \(x\) with its constant image in the ultrapower. Then
\begin{align}
 &Cx\text{ splits at }b,b',\qquad
 \langle Cx,b\rangle=\langle x,b\rangle,\nonumber\\
 &Cx=x\quad\text{if }x\text{ splits at }b,b',\nonumber\\
 &dCx=dx\quad\text{if }\langle dx,db\rangle=\langle x,b\rangle
   \text{ and }dx\text{ splits at }db,db'.\label{map231}
\end{align}
\end{lemma}
\begin{proof}
The first line follows by exact splitting and
pairing with the rounded weights and passage to
the limit. The second holds before passage to
the limit. This is the grading of Section
\ref{center211}, with the band quotients identified
by the prescribed opposite. In particular distances
there are unchanged by this choice of representatives.

For the third assertion take a step \(A\) of \(x\)
and two successive upper cuts \(L\supset H\)
of a rounded \(b\), with band \(E\) complementary
to \(H\) in \(L\). The pairing equality implies
\(d(A\cap L)=dA\cap dL\) and likewise for \(H\)
by Section \ref{chain210}. The cuts and bands
map to the corresponding cuts and bands by
opposition. Put \(J=(A\cap L)+H\). We have
\[
 dJ=(dA\cap dL)+dH ,
\]
since the inclusion from right to left has equal
dimensions by the two intersection identities.
Now \(d(J\cap E)\le dJ\cap dE\), again with
equal dimensions since \(H\le J\le L\).
Thus the graded pieces map to the graded pieces
of \(dA\). Their images add directly and exhaust
the image of the graded step by dimensions.
The latter is \(dA\) by the assumed splitting.
This proves \eqref{map231}.
\end{proof}

\paragraph*{\normalfont\itshape Obtaining the opposite by duality.}
In the setting of Section \ref{image230}, perform
the construction there first for \(X^\vee\),
return to the original action, then perform it
for \(X\) in the resulting extension.

The target
model is transported by embedding at every stage.
Let \(v\) denote the first centered flag (the
dual analogue of \(u\)). Both \(v,u\) are invariant
under the tail group, and
\[
 dv=D_0(-a),\qquad du=D_0(a).
\]
Put \(b'=v\boxplus\lambda h_0^Y\). The dual
construction splits \(v\) at the original zeroth
pair by the center calculation. Thus
\(db'=D_0(-a-\lambda l)\), opposite to \(db\)
by \eqref{center230}. Use \(C\) above with
the tail action and set
\[
 Q(d_*)=CU(d_*)\boxplus b'\qquad(d_*\ne0).
\]
Since \(dU_0=db\boxplus P\) splits at the image
pair, \eqref{sig230} and its pairing equality
give \(dCU_0=dU_0\) by \eqref{map231} of Lemma~\ref{res:map231}. Moreover
\[
 \langle dCU_0,db'\rangle
 =-\langle dU_0,db\rangle
 =-\langle U_0,b\rangle=\langle CU_0,b'\rangle .
\]
Apply \eqref{weak210} and cancel on the image
bands. Equivariance yields
\begin{equation}\label{Q231}
 dQ(e_0)=P,\qquad dQ(d_*)=F_{X'_c}(\iota d_*).
\end{equation}
By Section \ref{extract214} and \eqref{sig230}
this family is centered, orthogonal on independent
vectors and satisfies the shear relation and
\eqref{tail212}. It attains equality in
\eqref{eqang213} with cross pairing zero.

If \(G\) is any bounded lift present before
both constructions, then \(G^\vee\) is also a
bounded lift in the dual problem. By Section
\ref{image230} both \(b,b'\) split at every
positive coordinate pair of \(G\), using tail
invariance for \(v\) and compatibility for \(h_0^Y\).

Consequently the two entries of each such pair
split at \(b,b'\), so \(C\) fixes them. The
splittings of \(U_0\) at indices one and two
and at the tail translates fixing \(e_1\) persist.
In particular \(Q(e_0),Q(e_1)\) split at the
original index one pair of \(G\).

\subsection{The line and the dual line in one extension}\label{join232}
We realize a line and its dual simultaneously in the extension of
Section~\ref{grade231}.

We prove the positivity and matching assertions. In the source let
\(\mathcal A_j\) consist of subobjects splitting
at all \(F_X(d),H_X(\phi)\) with \(d_j=0\)
and \(\phi(d)\ne0\). Here \(d_j\) denotes the
\(j\)-th coefficient of the vector.

\paragraph*{\normalfont\itshape A test before inserting the spare coordinate.}
We evaluate the test of Section~\ref{grade231} on the original coordinates
first.

For \(A\in\mathcal A_j\), the indicator \(L=\mathbf1_A\)
pairs to zero with every \(F_X(d)\) for \(d_j=0\)
and every \(H_X(\phi)\) with nonzero restriction
to this hyperplane. Indeed all the first pairings
have the same value \(r\). Given two such vectors,
choose a form nonzero on both, prescribing value
one on independent vectors or just on the first
for proportional vectors.

Splitting identifies
both pairings with the negative form pairing.
The second pairings are therefore \(-r\). Summing
over \(n\) coordinate vectors outside \(j\) gives
\(nr\le\|L\|\sqrt n\,|X|\) by superadditivity,
and the dual sum gives the same bound for
\(-nr\). Let \(n\to\infty\).

Insert the spare coordinate as in Section
\ref{minimal215}, using the same cycles on both
models and the coordinatewise weak map. The
constant embeddings give a full action and the
cycle embeddings identify the old system and
all old lifts with the tail restrictions.

Under
the cycle embedding every old \(A\in\mathcal A_1\)
belongs to \(\mathcal A_2\) for the constant
system. Indeed the inverse cycle takes each fixed
vector with coefficient two zero to one with
coefficient one zero for all sufficiently large
cycle lengths, and the inverse transport of a
form preserves its evaluation on the vector.

Splitting passes to the limit through the zero
deficit test. This argument uses the hypothesis
for all forms, including those varying with the
cycle length.

\paragraph*{\normalfont\itshape Positivity in the shifted construction.}
Perform Section \ref{grade231} on the constant
system. For \(L\) the shifted indicator just
described, \eqref{positive225} gives
\[
 \langle L,U_i\rangle\ge0\quad(i\ne1).
\]
Indeed transport the test by the inverse tail
permutation taking \(e_1\) to \(e_{i+1}\).
The pencil on \(e_0,e_{i+1}\) uses only vectors
with second-index coefficient zero, and the test
splits at the zeroth pair. In the dual construction
the same bound holds for its family, since
each nonzero form supported on \(0,i+1\)
restricts nontrivially to that hyperplane.

Both applications concern old tests at the
respective stages. By closed convexity of the
nonnegative pairing set and the center property,
both centers pair nonnegatively with \(L\).
Translation by either zeroth entry preserves
nonnegativity since both zeroth pairings vanish.
Thus
\[
 \langle L,b\rangle,\ \langle L,b'\rangle\ge0 .
\]
Opposition forces both to vanish, so \(CL=L\).
By contraction and superadditivity,
\[
 \langle L,Q(e_0)\rangle\ge
 \langle CL,CU_0\rangle+\langle L,b'\rangle\ge0 .
\]
Use the cycle embeddings as the original embeddings
and the tail group as the new action. We have
therefore obtained an extension of the original
square with \(dQ(d_*)=F_{X'_c}(d_*)\) in the
unshifted notation, with the compatibility in
Section \ref{grade231} at index zero and with
\begin{equation}\label{pos232}
 \langle\mathbf1_A,Q(e_0)\rangle\ge0
 \quad(A\in\mathcal A_1\text{ in the original source}).
\end{equation}

\paragraph*{\normalfont\itshape Matching the two constructions.}
We compare the line and its dual in the same extension of
Section~\ref{grade231}.

First apply this entire line construction to
the dual problem. Denote the resulting family
on forms by \(H\), returning to the original
action. Then apply the line construction to the
enlarged original problem and write \(F=Q\).
The flags \(F(e_0),H(e_0^*)\) are opposite
because their images are opposite. For
\(F(e_0),H(e_1^*)\) the image pairing is zero,
so their source pairing is at most zero.

For the reverse inequality every step of \(H(e_1^*)\)
belongs to \(\mathcal A_1\) before the second
construction. Indeed \(H(e_1^*)\) splits at the
zeroth pair of \(X\) by compatibility of the
dual line construction with the bounded lift
\(X^\vee\). It is fixed by every basis change
preserving \(e_1^*\).

Such changes transport
the zeroth pair to all pairs in the definition
of \(\mathcal A_1\). To see this normalize
\(\phi(d)=1\), take \(d\) as the first basis
vector, choose the next vector in \(\ker\phi\)
with coefficient one at index one by subtracting
a multiple of \(d\) from \(e_1\), and complete
in \(\ker\phi\cap\ker e_1^*\).

Apply \eqref{pos232}
and integrate the step pairings. The constant
term from lower clipping vanishes because \(F(e_0)\)
is centered. Thus the mixed pairing is zero.

The two shear identities hold by Section
\ref{grade231} in the respective actions. Hence
\(F,H\) form a system \(P_l\). Both entries at
indices zero and one split at the zeroth pair
of each previously bounded lift, by applying
the compatibility assertion twice. Thus \(P_l\)
is a lift of \(c=r_l\) compatible with every
such lift.

\subsection{Weight functions in the original coefficient model}\label{descend233}
We transport the weight functions of Section~\ref{profile226} back to the
original coefficient space.

We finish the descent. In the setting of Section \ref{energy229}
suppose \(Y,P\) are compatible lifts of
\(\gamma,\delta\). Their bracket is the target
bracket, since their zeroth pairs remain opposite
and their coordinate flags split at one another's
pairs. Their individual interpolation norms agree
with the target norms by \eqref{lift229}. Consequently
\[
 D_2(kz_Y(s),2z_P(s))^2
 =\tfrac12\int(k\gamma-2\delta)^2\,d\nu .
\]
Thus extremality and the approximant identity
\eqref{contact207} for these two systems can be
checked in the target.

For \(l\) regular apply Section \ref{join232}.
The lift \(P_l\) of \(r_l\) is extremal and is
an extremal approximant to \(lX\) by Section
\ref{profile226}. In particular
\(lX\preceq P_l\preceq plX\) by \eqref{order207},
so this lift is bounded in the sense of Section
\ref{image230}. For \(0<s<t<ps\) one has
\(r_t(u)\in\{r_s(u),p r_s(u)\}\), since the
next power above \(r_s(u)\) is at least \(ps\).
Hence
\[
 (kr_s-2r_t)^2=(p-1)^2 r_s^2 .
\]
If the two lifts are compatible, \(P_t\) is
therefore an extremal approximant to \(P_s\),
giving the second line of \eqref{sand201}.

Choose a countable dense set of regular constants.
Indeed the excluded positive constants are contained
in the union over all integers \(j\) of \(p^j\)
times the atoms of \(\nu\), a countable set.
Choose one allowed point in each positive open
interval with rational endpoints.

Apply Section
\ref{join232} successively along an enumeration,
transporting all earlier lifts and the whole target
weight function model by the two embeddings at each step.
Write \(i,j\) for the source and target embeddings in a
single extension and \(d,d'\) for the two weak maps. For an
earlier lift \(P_s\) the commuting square gives
\[
 d'iP_s=jdP_s=jX'_{r_s},\qquad
 s\,iX\preceq iP_s\preceq ps\,iX .
\]
Indeed an embedding preserves the sums exhibiting both order
differences. It preserves the old splittings as well. The next
application of \eqref{pos232} and the dual construction of
Section~\ref{join232} therefore give a new lift compatible
with every earlier one. For each pair apply \eqref{lift229}
at this same stage, before taking a limit. In particular for
\(0<s<t<ps\),
\[
 S(P_s)^2=\tfrac12(p-1)^2\int r_s^2\,d\nu
 =\tfrac12\int(kr_s-2r_t)^2\,d\nu
 =D_2(kz_{P_s}(0),2z_{P_t}(0))^2 .
\]
Use \eqref{order207} with \(P_s,P_t\). The order of insertion
of the two parameters plays no role.

Take simultaneous
ultraproducts along the stages, mapping a fixed
stage by the successive embeddings on its tail.
Here the transition maps on each side are embeddings.
Indeed for any finite subobject expression \(T\) and
tuple \(B\) at stage \(m\), their composites \(i_{mn}\)
satisfy
\[
 T(i_{mn}B)=i_{mn}T(B),\qquad
 \dim T(i_{mn}B)=\dim T(B)\qquad(n\ge m).
\]
Taking classes gives both identities for the map
\(i_m\) into the ultraproduct. Thus \(i_m\) is an
embedding, and \(i_h i_{mh}=i_m\) for \(h\ge m\)
by equality on the tail. In particular the two
diagonal maps preserve interpolation by the finite
formulas and common rounding.

Apply this separately to source and target, with the same
ultrafilter. If \(d_n\) are the weak maps and \(i_{mn},j_{mn}\)
the two sequences of embeddings, the relation
\(d_n i_{mn}=j_{mn}d_m\) holds for \(n\ge m\).
Thus \([A_n]\mapsto[d_n A_n]\) commutes with both embeddings
from stage \(m\). In particular every fixed finite list of
lifts can be compared at one stage containing the list, and
its source identities persist on the entire tail. This gives
\eqref{sand201} for the embedded source system.

Sections \ref{inc201} and \ref{unit202} give its
weight function model. Section \ref{recover227} now
descends that model through the source embedding.

Finally, for any initial system \(X\) of Section
\ref{lines198}, the required first weak map and
target model were constructed in Sections
\ref{chain210}--\ref{match224}. Applying the
preceding argument gives \eqref{model202} with
elementary extremality in the original system.
In particular for independent uniform digits the
measure has mass \(\log p\). Identifying its law
and realizing a weight function on a single digit require
the additional functorial properties considered
below.

\subsection{A weight function on a single uniform digit}\label{single234}
We construct a flag of prescribed weight on a single uniform digit in
Section~\ref{descend233}.

We return to the generated residue system of
Section \ref{off195}. Fix a sequence of distinct
\(p\)-letter coordinates and the associated \(X\)
of Section \ref{lines198}. Write \(F_\gamma,H_\gamma\)
for its weight functions. We prove the assertions needed for the digit
construction.

\paragraph*{\normalfont\itshape Restriction and a stabilizer.}
We identify the subgroup preserving the restriction of the flag in
Section~\ref{descend233}.

Restrict the line system to any infinite coordinate
subsequence, extending the dual forms by zero.
All weight function identities restrict as well, including
elementary extremality, since a change of finite
basis transports the new standard plane to the
old one. The same is true after a fixed finite
change of basis before restriction, using the
transformed dual basis.

In either case all the
restricted weight function entries are generated from
the restricted unweighted line and form flags
by interpolation, sums, nonnegative multiples
and limits. Indeed generate the centered plane
entries by Section \ref{profile226} on each
coordinate plane in the new basis, then use
the two averages of Section \ref{recover227}.

For other vectors and forms change basis within
the restricted system. Consequently any isometry
induced by a coefficient automorphism fixing the
restricted unweighted entries fixes the weight function
entries too. No commutation with the whole group
action is required for this conclusion.

Let \(e=X(d)\) with \(d\ne0\), and let a finite
configuration permutation \(g\) fix \(e\).
Choose a fresh infinite tail disjoint from its
support and that of \(d\). Then \(g\) fixes
the unweighted line and form entries on that
tail by \eqref{hyp198}. Choose a tail coordinate
\(j\) and replace \(e_j\) by \(e_j+d\) in the
tail basis, leaving an initial block containing
\(d\) unchanged in the ambient basis.

The dual
forms for the new tail are still the old tail
forms, since they annihilate \(d\). Every line
of the new tail is a linear combination of old
tail letters and \(e\), hence fixed as a random
variable. Thus \(g\) fixes the unweighted entries
of this second restricted system too, and therefore
the corresponding weight functions. In particular it fixes
all three entries on the right of
\[
 F_\gamma(d)=
 \big(F_\gamma(e_j+d)\boxplus F_\gamma(e_j)\big)
             \boxplus H_\gamma(e_j^*) .
\]
This identity is the shear followed by cancellation
on the coordinate pair at \(j\), which splits
\(F_\gamma(d)\). We conclude \(F_\gamma(d)\in C_e\).

\paragraph*{\normalfont\itshape Transport between alphabets.}
For any two sequences of \(p\)-letter coordinates choose finite coordinate
permutations \(g_n\) matching their first \(n\) entries in order. Every
fixed unweighted line and form entry is carried to the corresponding entry
eventually, including the negative entropy in \eqref{hyp198}
(Section~\ref{lines198}) by its finite block formula.

The relation
\(D_2(g_n x,x')\to0\) on pairs is closed by the
triangle inequality and is stable under sums,
scaling and simultaneous interpolation by contraction.
Apply the paired generation argument of Sections
\ref{profile226} and \ref{recover227}. It follows
that the same convergence holds for all weight function
entries. The two measures agree by pairing an
indicator weight function with the constant one.

Every uniform \(p\)-letter variable \(e\) on
a finite support is a configuration permutation
of a coordinate by the matching argument of
Section \ref{vars196}. Define \(D_\gamma(e)\)
by transporting the weight function of that coordinate.
The stabilizer assertion makes the transport
independent of the chosen permutation.

In the
preceding convergence, the transported first
digit is the same for every \(n\ge1\); thus the
transported weight function is constant in \(n\) and
equals the indicated limit. This proves independence
of the sequence. By a finite linear change of
basis, \(D_\gamma(X(d))=F_\gamma(d)\) whenever
\(d\ne0\).

Simultaneous matching of a uniform
tuple gives all the commuting coordinate pairs,
the Gram identities and the unequal shear
\eqref{mix199} in that tuple.

\paragraph*{\normalfont\itshape Invariant tests.}
If \(y\in C_*\), then \(\langle y,F_\gamma(e_i)\rangle\) is independent of
\(i\). Its \(n\)-fold multiple is at most \(\|y\|\sqrt n\,|X_\gamma|\) by
superadditivity and \eqref{gram199} (Section~\ref{sub199part1}).

The same holds for the
dual flags. Hence both pairings are nonpositive.
In particular
\[
 D_\gamma(e)\in C_e\cap\mathcal N .
\]
This proves the required applicability of
\eqref{orthcore11}. For a flag on a disjoint
finite block, both unweighted entries of every
pair on the chosen sequence pair to zero with it
by \eqref{off196} of Lemma~\ref{res:off196}, provided the sequence avoids
the block. Indeed the positive and negative
entropy entries on a finite coordinate block
belong to \(\mathcal N\); for the hyperplane
formula one can also use a linear change within
the block carrying the form to a coordinate.

Thus the flag splits at these pairs, and
Section \ref{recover227} applied to its steps
gives splitting and zero pairings for the weight functions.

\subsection{Replication on disjoint digit sequences}\label{rep235}
We replicate the one-digit calculation of Section~\ref{single234} on
pairwise disjoint sequences of coordinates.

We prove \eqref{repdigit11}. To distinguish the rotation in
Section \ref{stein11} from the ceiling in Section
\ref{profile226} write
\[
 R_b(u)=bu\,p^{-\lfloor\log_p(bu)\rfloor}
 \qquad(b>0).
\]
For each of finitely many indices \(i\) choose
a separate infinite sequence of coordinates, and
on the comparison side \(q_i\) such sequences,
disjoint over all \(i,h\). Use the same indexing
within each sequence. Denote the unweighted
systems by \(X^i,X^{ih}\). For a fixed \(i\)
use the diagonal action on the \(q_i\) sequences.

Each individual weight function system there is equivariant
for this action. Indeed the unweighted entries
are fixed by the actions on the other blocks,
so generation gives the same for all weight functions.

\paragraph*{\normalfont\itshape The model on the comparison side.}
We construct the second realization of the digit flags of
Section~\ref{single234}.

Fix \(i\), abbreviate \(b=\sqrt{q_i}\), and form
\[
 Y^i=b^{-1}\sum_h X^{ih},\qquad
 Y^i_\gamma=b^{-1}\sum_h X^{ih}_{\gamma\circ R_b}.
\]
Here sums mean compatible sums of systems. All
individual systems are restrictions of a single
weight function model on the interleaved sequence by
Section \ref{recover227} and uniqueness. Their
coordinate pairs commute across distinct blocks,
and the brackets between blocks vanish. Indeed
use the disjoint coordinate indices of the
interleaved model, extending any finite basis
changes independently on the blocks. Thus
\[
 [Y^i_\gamma,Y^i_\psi]
 =b^{-2}q_i\int(\gamma\circ R_b)(\psi\circ R_b)\,d\nu
 =\int\gamma\psi\,d((R_b)_*\nu).
\]
The addition, scaling and constant weight function identities
hold by compatible sums. For \(\gamma(u)=u\mathbf1_U(u)\)
the individual weight function after the factor \(b^{-1}\)
takes at \(u\) either zero or the value
\(u p^{-\lfloor\log_p(bu)\rfloor}\). Hence every
summand is extremal by Section \ref{profile226}.
Their orthogonal sum is extremal by Section
\ref{orth205}. This proves that the displayed
family is a weight function model for \(Y^i\), without
assuming invariance of \(\nu\) under the rotation.

\paragraph*{\normalfont\itshape One comparison for all indices.}
We choose one comparison map for the entire family of copies from
Section~\ref{single234}.

In the first residue system take the closed
dimension subsystem generated by the steps of
the signed indices on individual sequence blocks,
each index using only finitely many positions.
Send a generator on block \(i\) to the corresponding
step of its normalized independent sum on the
\(q_i\) copies.

The positions and their identifications
are fixed once for all indices. For any finite
test take on each block the union of all supports
used there, and use trivial indices on unused
blocks of a column. Equation \eqref{respower193}
and its finite-expression consequence apply to
this whole test.

Thus corresponding expressions
have the same dimensions, including the intersections
of any two in the same arity. In particular the
prescription is well defined because zero distance
is preserved. It extends by isometry to the
closure and commutes with all the finite operations.
This gives the common model with two embeddings,
the first being inclusion.

On each sequence the first line flags are sent
to those of \(Y^i\) by the independent sum law.
The same holds for the negative entropy of a
finite coordinate block by signed addition,
and for the entropy of the kernel in \eqref{hyp198}.

The two terms can be combined copy by copy:
within each copy both split at the total block
pair by Section \ref{opp197}, and all other
copies split there too. Translate on the joint
bands of these total pairs, then pass to the
limit. Hence the form flags correspond as well.

The relation of belonging to the two images of
a common flag is closed by isometry and completeness,
and preserved by interpolation, scaling and sums.
Apply the paired generation argument of Sections
\ref{profile226} and \ref{recover227} to \(X^i,Y^i\)
for each \(i\). We obtain correspondence of all
weight function entries through the same two embeddings.
At the first coordinate of each sequence this is
precisely
\[
 D_\gamma(e_i)\quad\longleftrightarrow\quad
 q_i^{-1/2}\mathop{\boxplus}_{h=1}^{q_i}
                   D_{\gamma\circ R_{\sqrt{q_i}}}(e_{ih}).
\]
Simultaneous matching on each side gives the
assertion for arbitrary jointly uniform tuples.
To spell out the simultaneous quantifiers,
write \(\phi,\psi\) for the two embeddings after
these permutations. For every \(i,\gamma\) let
\(x_{i,\gamma},x'_{i,\gamma}\) be the preimages
under \(\phi\) of the first line and its dual form.

Both exist by paired generation applied to the two
averages of Section \ref{recover227}. They are unique
by isometry. Opposition and commutation of their cuts
are reflected by \(\phi\): complementarity is tested
by the meet and join, and splitting of a step \(A\)
at complementary cuts \(B,C\) is the equality
\(A=(A\wedge B)\vee(A\wedge C)\).

Thus these are
commuting pairs in the common model, even when several
weight functions are taken on one digit. Neither embedding
depends on which weight functions are subsequently tested.

For a finite list \(k\mapsto(i_k,\gamma_k,t_k)\)
put \(A=\bigwedge_k x_{i_k,\gamma_k}(t_k)\).
With \(U_k,V_k\) the weights of the original and
replaced lists, respectively, we have
\[
 \mathbb P(\forall k,\ U_k\ge t_k)
 =d_0(\phi A)=d_0(A)=d_0(\psi A)
 =\mathbb P(\forall k,\ V_k\ge t_k).
\]
In particular one may keep an arbitrary finite list
on the other digits fixed by taking their multiplicities
equal to one. This establishes
\eqref{repdigit11} and supplies the replication
hypothesis of Section \ref{stein11}. In particular
its translation argument identifies \(d\nu=du/u\)
using the whole family of multiplicities.

\section{Complementary flags and the residue action}\label{topic61}
The copies in Section~\ref{rep235} admit complementary flags. We use the
residue-field action on hyperplanes to establish positivity and splitting at
the original coordinate pairs.

\subsection{The complementary flags in the auxiliary grading}\label{comp236}
We construct complementary flags on the initial block of coordinates in
Section~\ref{rep235}.

We resume Section \ref{sat67} with the induction
hypotheses of Section \ref{lift64}. In the interval
construction we retain \(p\ge7\), so in particular the
odd-prime identification of the digit measure applies.
We give the
opposite construction. For an initial block of \(n\) coordinates let
\(E_n=\langle e_i:i<n\rangle\) over \(\F_p\),
\(T_n,T_n^-\) its full entropy pair in the
residue model (each letter has size \(p^{j+1}\)).
Put \(W_n=Z_n(E_n)\), \(V_n=Z_n(0)\), and for
an \(R\)-basis \(A_i\) of the initial block put
\[
 H(A_i)=\mathop{\boxplus}_{a=1}^j
 D_{\mathbf1_{I^c}}(e_a(A_i)),\quad
 H_n^A=\mathop{\boxplus}_{i<n}H(A_i),\qquad
 B_n^A=H_n^A\boxplus T_n^- .
\]
Here \(e_a(L)\) is the \(a\)-th base \(p\) digit
of \(L\), starting with digit zero. For \(j=0\)
the empty sum is zero.

\paragraph*{\normalfont\itshape Opposition and simultaneous splitting.}
On the high digits the complementary sum and \(G\) have pairing at most zero
by \eqref{grampull11} (Section~\ref{sub45part1}) and disjoint weight
functions.

Their squared norms are
\(j(\log p-h_I)\) and \(jh_I\); their pairings
with the entropy of those digits are the same
two numbers by \eqref{oneint11} and the digit
Gram formula. Thus the sum has squared norm
at most \(j\log p\) and pairing with entropy at
least \(j\log p\), proving equality with entropy.
Adjoin the independent low digit and sum over
the independent positions. The independent addition
rule gives
\[
 W_n\boxplus H_n^A=T_n .
\]
Since both terms split at the entropy pair by
Section \ref{opp197}, translation on its bands
gives \(W_n\boxplus B_n^A=0\). This argument
allows different opposites as \(A\) varies.

For \(S\subset E_n\), \(d\ge n\), put
\(z=Z_d(S)\). We have
\[
 \langle z,W_n\rangle=nm_0+\dim(S)\log p
                      =\langle z,T_n\rangle .
\]
Indeed choose an adapted basis in the initial block.
Each \(W\)-position contributes \(m_0+\log p\)
to either pairing, each \(U\)-position contributes
\(m_0\) by Section \ref{sat67} and \eqref{oneint11},
and the remaining positions contribute zero.
The entropy pairing for \(W\) follows by adding
the low digit to the high entropy pairing for
\(G\). The same calculation holds for a fixed
initial block with \(S=0\), in particular for \(V_d\).

Both \(U,W\) are self-shearing and satisfy the
independence hypotheses of \eqref{indpair11}.
Hence \(z\) pairs nonnegatively with \(H_n^A\)
for every \(A\), by the fresh variable argument
there and superadditivity. It splits at the
initial block entropy pair by the initial block and remaining
coordinate decomposition. Therefore
\[
 0\ge\langle z,W_n\rangle+\langle z,B_n^A\rangle
 \ge\langle z,W_n\rangle-\langle z,T_n\rangle
                      +\langle z,H_n^A\rangle\ge0 .
\]
This proves the required splitting for every
opposite just constructed.

\paragraph*{\normalfont\itshape Passage through the grading.}
We show that the two complementary components of Section~\ref{rep235}
remain split after grading.

Because \(V_d\) splits at \(W_n,B_n^A\), each
cut projection of that pair acts on the grading
by \(V_d\). Indeed it preserves both the subobject
and the denominator of each successive quotient.
The two complementary projections there still
sum to the identity. Thus the graded pair is
opposite and the image of any split flag is
split there, with unchanged pairing with both
entries.

The staircase translations also split
there, since they are scalar on the quotients.
Passing to the limits gives the opposite pair
\[
 w_n=\mathcal R W_n,\qquad b_n^A=\mathcal R B_n^A
\]
splitting \(\mathcal R Z_n(S)\) and \(F(S)\)
for \(S\subset E_n\). For the latter assertion,
the splitting before translation is exact.
For fixed \(d\) translation preserves splitting
by the commuting cuts, so the zero deficit passes
to the outer limit on the translated flags.
The pairing of \(F(S)\) with \(w_n\) is
\((\dim S)\log p\), by subtracting the pairing
of \(V_d\) and using the staircase approximation.

\begin{lemma}[Grading after adjoining a common tail]\label{res:prefix236}
Write \(v_n=\mathcal R V_n\). Then
\begin{equation}\label{prefix236}
 \mathcal R Z_n(S)=F(S)\boxplus v_n .
\end{equation}
\end{lemma}
\begin{proof}
For \(d\ge n\),
\(Z_d(S)\boxplus V_n=V_d\boxplus Z_n(S)\)
by adjoining the same independent tail. All
terms meet the equality condition in the adapted
basis with weights one on the relevant initial block
and zero elsewhere. Apply \eqref{comm66} and
subtract one staircase weight on each side,
as in Section \ref{plane68}. This gives
\eqref{prefix236}. In particular
\(w_n=F(E_n)\boxplus v_n\).
\end{proof}

\subsection{Hyperplanes and the residue-field action}\label{action237}
We identify the action on the hyperplanes of Section~\ref{comp236} and
prove independence of the chosen block.

We prove the auxiliary system assertion. Take the standard
basis in \(b_n=b_n^A\), and abbreviate
\(Z'_n(S)=\mathcal R Z_n(S)\). For a nonzero
restricted form \(\phi\) choose an initial block containing
its support and put
\[
 K_n=E_n\cap\ker\phi,\qquad
 H'(\phi)=Z'_n(K_n)\boxplus b_n .
\]

\paragraph*{\normalfont\itshape Independence of the initial block.}
We compare consecutive choices of the finite set of coordinates in
Section~\ref{comp236}.

Before grading, enlarging the initial block by one adds
\(W(X_n)\) to \(Z_n(K_n)\). It adds the opposite
\(H(X_n)\boxplus T_{\{n\}}^-\) to \(B_n\), where
the singleton entropy now concerns the full
\(R\)-letter. The latter addition follows by
independence and translation on the two commuting
entropy pairs.

Both additions survive grading.
For the first use the equality condition, and for
the second use the splitting of \(V_d\) at the
initial block and singleton \(W\)-pairs. Indeed its
pairing with the negative entries is the negative
of its pairing with the positive ones.

The
corresponding identity for the enlarged initial block
therefore gives \eqref{equal66eq}. The old terms
split at the new singleton pair by independence
before grading and hence also afterwards. Indeed
write \(I=\{0,\ldots,n-1\}\), \(J=\{n\}\).
Both old terms belong to \(C_I\), including
the one involving \(T_I^-\). For either term \(y\),
\eqref{off196} gives
\[
 \langle y,W(X_n)\rangle
 =\langle y,H(X_n)\rangle
 =\langle y,T_J^-\rangle=0 .
\]
Here \(W,H\) belong to \(\mathcal N\) by their
independent addition rules tested at the trivial
variable, and \(T_J^-\) by Section \ref{opp197}.
Superadditivity gives
\(\langle y,H(X_n)\boxplus T_J^-\rangle\ge0\),
and opposition gives the reverse inequality.
This uses only block support of \(y\). The two added weights thus
cancel on the new bands. This proves the asserted
independence, and invariance under rescaling
\(\phi\) follows from its kernel.

\paragraph*{\normalfont\itshape The system identities.}
We verify the identities of Section~\ref{comp236} after a change of basis
in the residue space.

On the common \(w_n,b_n\) bands we may move
translations by \(b_n\) through sums. If a line
\(D\) complements \(K_n\), then
\[
 F(D)\boxplus Z'_n(K_n)=w_n .
\]
Indeed by \eqref{prefix236} of Lemma~\ref{res:prefix236} it suffices to
justify the regrouping with \(v_n\). Directly
for \(d\ge n\) in a common adapted basis,
\[
 Z_d(D)\boxplus Z_n(K_n)=V_d\boxplus W_n .
\]
Each initial block position contains one \(U\) and one
\(W\), and the tail contains only \(U\). Grade
in the equality cone and subtract the staircase
once. This proves opposition for \(\phi(D)\ne0\).
For any \(S\subset E_n\) we also have
\[
 \langle F(S),Z'_n(K_n)\rangle
                    =\dim(S\cap K_n)\log p .
\]
Indeed the pretranslation pairing is
\(nm_0+\dim(S\cap K_n)\log p\) by a common
adapted basis and is preserved by the equality
criterion. The staircase contributes \(nm_0\).
Subtracting the \(w_n\)-pairing from Section
\ref{comp236} gives zero for a line inside \(K_n\).

In dimension two, for distinct kernel lines
\(K,L\) one has \(Z'_2(K)\boxplus Z'_2(L)
=w_2\boxplus v_2\) by the same position identity.
Thus the sum of the corresponding form flags
is independent of the two distinct kernels,
giving the dual shear. Their pairing is zero:
the unshifted pairing is \(2m_0\), each pairing
with \(w_2\) is \(2m_0+\log p\), and
\(\|w_2\|^2=2m_0+2\log p\).

Translation on
the bands gives the difference
\(2m_0-2(2m_0+\log p)+2m_0+2\log p=0\).
The line shear and the line pairings are those
of Section \ref{sat67}. The line means vanish
by subtraction of the grading mean from the
means of the centered inputs.

\paragraph*{\normalfont\itshape Action on the generated expressions.}
We extend the group action from the generators of Section~\ref{comp236} to
their sums and intersections.

Take a finite list of lines and forms and a
finitary change of basis over \(\F_p\). Choose
\(n\) containing all supports and the change,
and lift its matrix to \(R\) with unit determinant
in the sense of invertibility. The resulting
automorphism of the graded model transports
\(F(S)\) and \(Z'_n(S)\) to the corresponding
flags for the transformed spaces and fixes
\(w_n\).

It can change \(b_n\) to another
opposite \(\tilde b_n\). The transformed positive
entries split at both pairs by Section
\ref{comp236}.

Here is why this change leaves all the required
dimensions unchanged. We give the matrix calculation. Round \(w_n\)
on finitely many cuts
\(1=L_0\supseteq L_1\supseteq\cdots\supseteq L_m=0\),
giving weight \(a_r\) to \(L_r/L_{r+1}\).
Use \(-a_r\) for either rounded opposite in its
respective splitting. For any positive entry \(x\)
split by both pairs, put
\[
 [x(t)]_r=\big((x(t)\cap L_r)+L_{r+1}\big)/L_{r+1}.
\]
This is its band step in either identification of
the band with \(L_r/L_{r+1}\). Indeed the projection
along \(L_{r+1}\) preserves \(x(t)\cap L_r\)
and has kernel \(x(t)\cap L_{r+1}\) there.
Thus for columns \(v_i,v'_j\) in a fixed scalar
coordinate space, unshifted entries \(x_i\) and
entries \(y_j\) translated by the rounded opposite
\(b\), the dimension in question is
\begin{align*}
 &\dim\left(\sum_i v_i x_i(t_i)+
              \sum_j v'_j (y_j\boxplus b)(s_j)\right)\\
 &\qquad=\sum_{r=0}^{m-1}\dim_{L_r/L_{r+1}}\left(
     \sum_i v_i [x_i(t_i)]_r+
     \sum_j v'_j [y_j(s_j+a_r)]_r\right).
\end{align*}
The quotient dimensions use their original masses.
The threshold is \(s_j+a_r\) because translation
subtracts \(a_r\). The right side is common to the two
splittings since scalar matrices act separately on
the summands. The two-rank presentation of Section
\ref{minimal215} now gives equality of dimensions
for every finite expression on the indicated steps.

Let the rounded weights converge. At continuity
thresholds of the translated flags their steps
converge in dimension by the joint distance
estimate; at a discontinuity approach from below
using common continuity thresholds and left
continuity. Finite operations are continuous
in dimension. This proves the equality also for
the original translations.

Consequently reindexing entries preserves dimensions
and distances of expressions in every arity. It
extends to an automorphism of their closed generated
system, with inverse given by inverse reindexing.
The group law holds on generators and hence on
the closure. Thus \(F(\F_p d),H'(\phi)\) satisfy
all axioms of Section \ref{lines198} there.

Section \ref{descend233} supplies weight functions in this
system, which we include into the graded model.
This gives the algebraic identities of
\eqref{line68} with a measure of mass \(\log p\).
The measure and equivariance in the full graded
model are addressed separately below.

\subsection{Old coordinates, equivariance and positivity}\label{old238}
We compare the action of Section~\ref{action237} with the action on the
original coordinates.

\begin{lemma}[The form in the original coordinates]\label{res:form238}
In the coordinates of Section~\ref{action237},
\begin{equation}\label{form238}
 H'(\phi)=\mathcal R\big(Z_n(K_n)\boxplus B_n\big).
\end{equation}
\end{lemma}
\begin{proof}
Indeed \(V_d,Z_n(K_n)\) both split at \(W_n,B_n\)
for \(d\ge n\), so translating by \(B_n\) gives
the additive pairing required in \eqref{equal66eq}.
Before grading the sum on the right can be taken
on the support of \(\phi\) alone. Permute the
coordinates to put that support first.

The
standard complement is unchanged by permutation
of its positions, and every unused position cancels by
the same opposite calculation as in Section
\ref{action237}. This argument concerns the
ungraded flags and hence needs no invariance
of the chosen opposite under general linear changes.
\end{proof}

In particular a finite \(R\)-basis change acts
on all sufficiently late unweighted form entries
as the identity, since the supports avoid its
block. It acts on every unweighted line by
its reduction. Compare this action on the
generated weight functions with the action of its
reduction constructed in Section \ref{action237}.

They agree on the line entries and on forms
supported after the block. For a fixed vector
choose a further tail avoiding the vector and
the block. The two restricted bases of Section
\ref{single234} use only these forms. The same
generation and shear calculation proves agreement
on every weight function line. This is the equivariance
required for \eqref{lift68}.

\paragraph*{\normalfont\itshape An inequality for translated representatives.}
Write \(\mathcal L(z_d)\) for the limit of the
graded \(z_d\) translated by the negative staircase
of \(V_d\), when defined as in Section \ref{equal66}.

\begin{lemma}[Pairing after staircase translation]\label{res:low238}
Assume the translated limit exists and \(D_2(z_d,V_d)\) stays bounded.
Then for each fixed \(x\),
\begin{equation}\label{low238}
 \langle\mathcal L(z_d),\mathcal R x\rangle
 \ge\lim_{\mathcal U,d}
       (\langle z_d,x\rangle-\langle V_d,x\rangle).
\end{equation}
\end{lemma}
\begin{proof}
Grading increases the first pairing and preserves the staircase
pairing by telescoping. For a grading \(R\) with staircase \(S\)
approximating \(V_d\), subtracting \(RS\) on its bands gives
\begin{align*}
 \langle Rz_d\boxplus(-RS),Rx\rangle
 &=\langle Rz_d,Rx\rangle-\langle S,x\rangle\\
 &\ge\langle z_d,x\rangle-\langle V_d,x\rangle
 -D_2(S,V_d)\|x\| .
\end{align*}
Here \(-RS\) means the negative scalar weight on each band.
First refine the staircase for fixed \(d\), then take the outer limit, using
\(\big|\langle z_d,x\rangle-\langle V_d,x\rangle\big|
\le D_2(z_d,V_d)\|x\|\).
For the applications below, write \(V_d^{(i)}\) for the sum
omitting position \(i\). In a basis adapted to a fixed \(S\),
independent addition and Section~\ref{sat67} give
\[
 D_2(V_d^{(i)},V_d)^2=m_0,\qquad
 D_2(Z_d(S),V_d)^2=(\dim S)D_2(W,U)^2=(\dim S)\log p
\]
for all sufficiently large \(d\). Indeed the squared differences
add over the independent coordinates, and
\(\|W\|^2=m_0+\log p,\ \|U\|^2=\langle U,W\rangle=m_0\).
\end{proof}

Fix a finite basis change with coordinates \(A_i\).
Put \(u_i=\mathcal R U(A_i)\) and
\[
 u_i^-=\mathcal L\left(
   \mathop{\boxplus}_{a<d,\ a\ne i}U(A_a)\right).
\]
The limit is defined by clipping just the removed
position as in Section \ref{sat67}. The omitted sum
and \(U(A_i)\) add to \(V_d\), with additive
pairing against \(V_d\). Thus \(u_i,u_i^-\) are
opposite. If \(x\) is supported on the other
coordinates and further independent letters, then
\[
 \langle U(A_i),x\rangle=0,\qquad
 \left\langle\mathop{\boxplus}_{a<d,\ a\ne i}U(A_a),x\right\rangle
 =\langle V_d,x\rangle
\]
for large \(d\), by \eqref{indpair11}. Consequently
both graded pairings are nonnegative by contraction
and \eqref{low238} of Lemma~\ref{res:low238}, hence zero. This proves
splitting. More precisely, in the coordinates of this
basis the calculation holds for every \(x\in C_J\)
with \(J\) finite and \(i\notin J\). Enlarge \(J\)
to contain the other positions of the omitted sum.

Then \(U(A_i)\) is orthogonal to all of \(C_J\)
by \eqref{off196}. The differentiation proof
of \eqref{indpair11} applies within this cone
and gives the second equality above. This also
covers limits of such flags by continuity. For distinct \(i,j\)
the two omitted sums and the single positions are
formed from the common list with independent
addition.

To see directly that \(u_j^-\) splits
at the \(i\)-pair, compare the two omitted sums
by contraction of the grading and translation:
their original squared distance is \(2m_0\),
so \(\langle u_i^-,u_j^-\rangle\ge0\). The
pairing with \(u_i\) is zero by the preceding
calculation with indices interchanged. Opposition
forces equality and splitting. Thus these pairs
commute.

\paragraph*{\normalfont\itshape A positive test on a finite initial block.}
We test positivity on finite tuples using the action of
Section~\ref{action237} on lines outside their span.

Let \(x\) be supported on an initial tuple of
the \(X\)-coordinates. For any line \(D\) having
a nonzero component beyond this initial block choose a
basis retaining the initial block and including a lift
of the line as one of the remaining coordinates.

This is possible by independence modulo \(p\).
Then \(Z_d(D)\) has \(U\) on the entire initial block
and \(W\) at the chosen later position. By
\eqref{indpair11} its pairing with \(x\) is that
of \(V_d\).

Hence \(\langle F(D),\mathcal R x\rangle
\ge0\) by \eqref{low238}. For \(\phi\) supported
beyond the initial block, \eqref{form238} of Lemma~\ref{res:form238} gives the
same nonnegativity for \(H'(\phi)\). In detail, let \(J\) be the support of \(\phi\).
By \eqref{form238} before grading the representative
is \(Z_J(K_J)\boxplus B_J\), with
\(K_J=E_J\cap\ker\phi\) and
\(B_J=H_J\boxplus T_J^-\) in the standard basis
on \(J\). The following argument works for any
\(x\in C_I\) with \(I\cap J=\varnothing\).
First
\[
 \langle x,Z_J(K_J)\rangle
 =\langle x,W_J\rangle=\langle x,H_J\rangle
 =\langle x,T_J^-\rangle=0 .
\]
For the last equality use Section \ref{opp197}
and \eqref{off196}. For each of the first three,
the summands are on independent positions in a basis
of the block. Each position flag pairs to zero with
the invariant cone \(C_*\) by independent addition
against the trivial variable.

Thus each belongs
to \(\mathcal N\). Repeated application of
\eqref{off196} and the addition rule after
\eqref{orthcore11} gives the asserted zero, taking
at each step the cone on the other positions together
with \(I\). A basis change within \(J\) fixes \(x\).
Superadditivity gives \(\langle x,B_J\rangle\ge0\),
and opposition to \(W_J\) gives the reverse bound.

Consequently \(x\) splits at \(W_J,B_J\).
So does \(Z_J(K_J)\) by Section \ref{comp236}.
Translation on these bands now gives
\[
 \langle x,Z_J(K_J)\boxplus B_J\rangle
 =\langle x,Z_J(K_J)\rangle-\langle x,W_J\rangle=0 .
\]
In particular this equality uses the splitting at
the extended flag \(W_J\). Applying the grading
can only increase the pairing.

The nonnegative pairing set is closed under
sums, nonnegative scaling, limits and evaluation
of interpolations by the constant test. For a
given direction take a fresh tail avoiding both
the initial block and the direction. In the two bases
of Section \ref{single234} every nonzero line
has nonzero tail part and every dual form lies
on that tail. Applying the generation argument
and the final shear identity there proves
\begin{equation}\label{positive238}
 \langle F_\gamma(d_*),\mathcal R x\rangle\ge0
 \qquad(d_*\ne0).
\end{equation}
This includes the complementary digit test of
Section \ref{lift64} and its use in the matching
lower bound.

\subsection{Splitting at the old coordinate pairs}\label{split239}
We recover the splitting at each original coordinate pair from the
positivity in Section~\ref{old238}.

Keep the notation of Section \ref{old238}. Write
\(V_d^{(i)}\) for the sum omitting \(A_i\).
For a line \(D\subset E_d\) and every \(a<d\),
\[
 \langle Z_d(D),U(A_a)\rangle=m_0 .
\]
Indeed start an adapted basis with \(A_a\) if
its reduction spans \(D\); otherwise take a lift
of \(D\) and \(A_a\) as the first two members.
The position paired with \(U(A_a)\) gives either
\(\langle W,U\rangle=m_0\) or \(\|U\|^2=m_0\).
Superadditivity therefore gives
\[
 D_2(Z_d(D),V_d^{(i)})^2
 \le dm_0+\log p+(d-1)m_0-2(d-1)m_0
 =\log p+m_0 .
\]
Grade and translate both entries by the same
staircase. Contraction and the two individual
norms give \(\langle F(D),u_i^-\rangle\ge0\).
The pairing with \(u_i\) is nonnegative by
\eqref{low238} and the same position calculation.
For every form supported beyond the basis
change and \(i\), \eqref{form238} and the
off-coordinate argument in Section \ref{old238}
give zero pairing with both \(u_i,u_i^-\).

Use the two restricted bases and the nonnegative
pairing set as in \eqref{positive238}, now with
test \(u_i^-\). Together with \eqref{positive238}
for \(U(A_i)\), this proves
\[
 \langle F_\gamma(d_*),u_i^-\rangle
 =\langle F_\gamma(d_*),u_i\rangle=0
\]
by opposition. Hence every weight function line splits
at every old pair in any fixed lifted basis.

\paragraph*{\normalfont\itshape Outside flags.}
If \(x\) is supported on further independent
coordinates, \(Z_d(S),V_d\) pair to zero with it
by independent addition. Thus \(\mathcal R x\)
pairs nonnegatively with every \(F(D)\).
Equation \eqref{form238} gives nonnegativity
for every \(H'(\phi)\), as in Section \ref{old238}.

Consequently both pairings vanish by opposition
whenever \(\phi(D)\ne0\), and \(\mathcal R x\)
splits at all these pairs. This assertion also
gives splitting at the weight function pairs, with zero
pairings, by \eqref{tail227} on its steps.
For clarity, the use of that argument here does
not require the test to belong to the generated
subsystem.

In each plane the two crossed pairs
give zero pairings in sum with the test, so the
three-direction argument gives zero on the
centered directions. All further operations in
the generation proof occur inside the subsystem,
and the nonnegative pairing test and constant
test are available in the ambient model.

In
particular any interpolation of outside flags
still splits at all unweighted pairs by separation
on their cut summands and has the same zero
weight function pairings. The old coordinate pairs split
the outside flags by Section \ref{old238}.

Finally splitting at a fixed pair is preserved
by interpolation, and pairing with either member
is the sum of the respective input pairings, by
the band mean proof of \eqref{test220} with
trivial grading. Thus interpolated line flags still
split at the old pairs and pair to zero with both
members. This proves the old-coordinate assertions
needed to take the common \(krP_0\) out of the
interpolation in \eqref{interp68}.

\section{Three flags and the special linear action}\label{topic62}
The splittings in Section~\ref{split239} reduce interpolation at three nodes
to two triangular actions. Their action on a finite quotient gives a
rational interpolation matrix.

\subsection{Three nodes and a sum of codimensions}\label{three240}
In this subsection we express the three-node comparison of
Section~\ref{order200} by a sum of codimensions.

\begin{inputclaim}[Interpolation from three points]\label{res:three240eq}
In a weight function model as in Section~\ref{profile226},
let \(I\subseteq[1,p)\) be Borel and put \(A=X_{u\mathbf1_I(u)}\),
\(L_s=z_A(s)\) for \(s\in\mathbb P^1(\F_p)\).
These flags are pairwise opposite and satisfy
\begin{equation}\label{three240eq}
 \mathcal I_s(L_0,L_1,L_\infty)=L_s
 \qquad(s\in\mathbb P^1(\F_p)),
\end{equation}
where the entries on the left are prescribed at
\(0,1,\infty\).
\end{inputclaim}
\begin{proof}
For \(s\ne t\), \eqref{center199} gives
\(\langle L_s,L_t\rangle=-[A,A]/2=-\|L_s\|^2\), proving opposition.
The full list is extremal by Section~\ref{profile226}.
Let \(w\) be its normalized representative in \eqref{w204},
\(\eta\) the saturated output for \(T=\{0,1,\infty\}\), and \(n=\|L_s\|\).
Lemma~\ref{res:sublist204} gives \(d_g(w,\eta)=0\) for \(h=3\).
Explicitly, \eqref{support203} and \eqref{zero204} give in the limit
\[
 n^2=3n^2-2n^2=\sum_{v\in T}J_v(L_v;w)-H(w)
 \le(w,\eta)_g\le n\|\eta\|_g\le n^2 .
\]
Thus \(d_g(w,\eta)^2\le 2n^2-2n^2=0\), also for \(n=0\).
Evaluation contracts distance, and \eqref{Jup11} gives
\[
 n^2=J_s(L_s;w)\le\langle L_s,w_s\rangle\le n^2 .
\]
Hence \(\eta_s=w_s=L_s\), proving \eqref{three240eq} at every \(s\).
This argument also proves \eqref{three240eq} at the prescribed nodes without division by \(n\).
\end{proof}

\paragraph*{\normalfont\itshape Integral data at the endpoints.}
We put the two endpoint flags of Section~\ref{split239} on a common integer
scale.

Let \(A,A^-,P\) be integral flags of range \(R\)
with the first two opposite. Prescribe \(A,A^-,P\)
at \(0,\infty,1\) and write \(Y\) for the
interpolation output at one. For \(d\ge0\)
and \(l\in\mathbb Z\), let \(Q(d,l)\) be the
space of polynomials \(f(T)=\sum_{i=0}^{2R+d} f_i T^i\)
with conditions
\begin{align*}
 f_i&\in A(R-i)\cap A^-(i-R-d),\\
 [x^a]f(1+x)&\in P(l-a)\quad(a\ge0).
\end{align*}
Write \(J(d,l)\) for the image under evaluation
at one, an ordinary image before saturation.
For \(f(1)=0\) and \(D=2R+d\) write
\(f=(T-1)g\). The two formulas for its quotient are
\[
 g_i=-\sum_{r=0}^i f_r=\sum_{r=i+1}^D f_r
 \qquad(0\le i<D).
\]
The first puts \(g_i\) in \(A(R-i)\), the second in
\(A^-(i+1-R-d)\). At one the Taylor coefficients
shift down by one, so \(g\in Q(d-1,l-1)\).
Conversely \(f_i=g_{i-1}-g_i\), with missing coefficients
zero, satisfies both endpoint conditions by nesting.
Multiplication by \(T-1\) restores the Taylor condition.
All these maps are scalar matrices on the coefficient
tuples. Thus we have an exact sequence
\[
 0\longrightarrow Q(d-1,l-1)
 \xrightarrow{\ \cdot(T-1)\ } Q(d,l)
 \xrightarrow{\ f\mapsto f(1)\ } J(d,l)\longrightarrow0 .
\]
For \(d=-1\) the coefficient conditions force zero,
since the allowed \(A\)-weights lie between \(R-i\)
and \(R+d-i\). A negative degree also means the zero
space. Iterating rank-nullity gives
\[
 \dim Q(d,R)=\sum_{a=0}^d\dim J(d-a,R-a).
\]
On replacing each \(J\) by its containing
\(P(R-a)\) the sum becomes
\(\int (d+1-R+x)_+\,d\mu_P(x)\), where
\(\mu_P\) is the weight law. For the original sum, \(Q(d,R)\) is exactly the space
of homogeneous solutions of degree \(D=2R+d\).
Indeed the coefficients at zero and infinity in degree
\(i,D-i\) are the same \(f_i\) and their required
thresholds are \(R-i,R-(D-i)\). At one the condition
is the Taylor condition above. Thus \eqref{sequence11}
and point independence of the output law give
\[
 \dim Q(d,R)=\int(D+1-3R+x)_+\,d\mu_Y(x)
            =\int(d+1-R+x)_+\,d\mu_Y(x).
\] Indeed
one may evaluate off the nodes for this dimension
calculation. The output has no weight above \(R\),
since degree \(2R-1\) already forces zero at the
endpoint conditions. It has no weight below
\(-3R\) by the range bound. Both laws have
the same mean by \eqref{mean11}.

In fact the lower endpoint of the range of \(Y\)
can be raised to \(-R\). For \(d\ge0,\ d+1\ge2R\)
write \(t=d+1-R\). Then
\[
 \int(t+x)_+\,d\mu_Y(x)
 \le\int(t+x)_+\,d\mu_P(x)
 =\int(t+x)\,d\mu_P(x)
 =\int(t+x)\,d\mu_Y(x).
\]
The first inequality is the inclusion of the evaluation
images above. As \((t+x)_+\ge t+x\), equality holds.
For \(R>0\) take \(d=2R-1\) to obtain the lower
endpoint, and for \(R=0\) the original range suffices.
Moreover all the nonnegative deficits in the sum for
this \(d\) vanish separately for every \(d+1\ge2R\).
Thus
\[
 J(b,R-a)=P(R-a)\qquad(a,b\ge0,\ a+b+1\ge2R)
\]
by strictness of dimension. Sum over \(0\le d\le4R\).
For either law the integrand sums to
\((3R+1+x)(3R+2+x)/2\) on the indicated support.
The constant and linear terms therefore cancel:
\begin{equation}\label{loss240}
 \sum_{\substack{a,b\ge0\\a+b\le4R}}
  \big(\dim P(R-a)-\dim J(b,R-a)\big)
 =\tfrac12(\|P\|^2-\|Y\|^2).
\end{equation}
The sum is unchanged if extended over the entire
nonnegative quadrant. For fixed \(l\), the images
\(J(b,l)\) increase with \(b\). Indeed append a zero
top coefficient. The threshold at infinity decreases
by one, while the other conditions are unchanged.
Thus for \(a_0\ge0,\ W\ge1\), summing first over
\(0\le b<W\) gives
\[
 W\sum_{a=a_0}^{a_0+W-1}
 \big(\dim P(R-a)-\dim J(W-1,R-a)\big)
 \le\tfrac12(\|P\|^2-\|Y\|^2).
\]
Some \(a\) therefore gives loss at most the right
side divided by \(W^2\), with \(b=W-1\) prescribed.
This suffices for the divided-power estimate.

\subsection{A binomial operator on the third flag}\label{bin241}
We compute the action of the binomial operator on the third flag of
Section~\ref{three240}.

We prove the estimate. We use the shifted radius of Section
\ref{binomial11} to allow atoms in \eqref{three240eq}.
Fix \(q=p^j\)
and decompose the opposite pair \(L_0,L_\infty\)
into the bands
\[
 E_i=\{i/q\le L_0<(i+1)/q\},\qquad i\in\mathbb Z .
\]
Inequalities on a flag here denote its band
weights. The projections are \(\pi_i\). Throughout the construction
we use only pairwise opposition and the identity
\eqref{three240eq} for the given triple. Proposition~\ref{res:three240eq}
supplies that identity in the weight function application.
All diagonal operators on these bands are
defined by finite truncation and rank completion,
since the tails have dimension tending to zero.
For \(n\ge0\) let \(D_n\) act on \(E_i\) by
\(\binom{-i-1}{n}\) reduced in \(K\); binomial
coefficients for integer upper argument are
coefficients of the formal series \((1+X)^{-i-1}\).
We claim
\begin{equation}\label{bin241eq}
 D_n L_1(\beta)\ \le\ L_1(\beta-n/q).
\end{equation}

\paragraph*{\normalfont\itshape Two scales.}
Take \(Q=p^b,\ \Lambda=qQ,\ W=p^{b-a}\)
with \(b\ge a\ge1\), and put
\(\theta=W/\Lambda=1/(qp^a)\). At the three
nodes of Section \ref{three240} use as \(A\)
the clipped floor of \(\Lambda L_0\) at \(\pm R\),
as \(A^-\) its exact opposite in the same bands,
and as \(P\) the clipped floor of \(\Lambda L_1\).

Choose \(R\) arbitrarily large with
\(Qp^J\mid R+W\), where \(p^J>n\). The three distances
to the corresponding scaled flags are at most
two for sufficiently large \(R\), by square
integrability. The opposite rounding uses the negative of
the rounded weight, which has the same error bound by reflection.
By Frobenius consistency at \(0,1,\infty\) and the assumed
\eqref{three240eq} the exact scaled triple has
output \(\Lambda L_1\) at one. Thus
\[
 D_2(Y,\Lambda L_1)\le6,\qquad
 0\le(\|P\|^2-\|Y\|^2)/2\le C\Lambda
\]
with \(C\) independent of \(R,a,b\), by the
difference of squares. In \eqref{loss240} take
\(a_0=R-\lfloor\Lambda\beta\rfloor\).
Enlarge \(R\) so that \(a_0\ge0\) and all levels
below are interior. Set \(d=W-1\). There exists
\(0\le h<W\) giving \(l=\lfloor\Lambda\beta\rfloor-h\)
such that
\[
 \dim P(l)-\dim J(d,l)\le C\Lambda/W^2,
 \qquad
 L_1(\beta)\le P(l),\quad
 P(l-Qn)\le L_1(\beta-n/q-\theta).
\]

\paragraph*{\normalfont\itshape Reading one Taylor coefficient.}
We identify the component of the third flag of Section~\ref{three240}
detected by a Taylor coefficient.

Fix \(N\) and enlarge \(R\) before choosing
the square so that \(R>Q(N+2)\). Discard the
bands \(|i|>N\) and, for \(|i|\le N\), the
strips
\[
 (i+1)/q-\theta<L_0<(i+1)/q .
\]
Denote their direct sum by \(B\), including the discarded
tails. On the remaining part of \(E_i\) the integral
weight \(m\) of \(A\) satisfies
\(Qi\le m\le Q(i+1)-W\).
A nonzero component of the coefficient \(f_r\)
in \(Q(d,l)\) there requires
\(R-r\le m\le R+d-r\), and hence
\[
 R+W-Q(i+1)\le r<R+W-Qi,\qquad
 \lfloor r/Q\rfloor=(R+W)/Q-i-1 .
\]
In characteristic \(p\),
\[
 (1+X)^r=(1+X^Q)^{\lfloor r/Q\rfloor}
              (1+X)^{r\bmod Q},\qquad
 \binom r{Qn}=\binom{(R+W)/Q-i-1}{n}=\binom{-i-1}{n}
 \quad\text{in }K.
\]
For the last equality put \(c=(R+W)/(Qp^J)\). In \(K[[X]]\),
\[
 (1+X)^{(R+W)/Q-i-1}
 =(1+X^{p^J})^c(1+X)^{-i-1}
 \equiv(1+X)^{-i-1}\pmod {X^{p^J}} .
\]
This applies also for negative upper indices, since \(1+X\)
is a unit. As \(n<p^J\), the projection off \(B\)
of \([x^{Qn}]f(1+x)\) equals that of
\(D_n f(1)\). The Taylor condition implies
\(D_n J(d,l)\le P(l-Qn)+B\).

The dimension of \(D_n L_1(\beta)\) modulo
\(L_1(\beta-n/q-\theta)\) is consequently at most
\[
 C\Lambda/W^2+\dim B.
\]
Indeed intersect \(L_1(\beta)\) with \(J(d,l)\)
at error at most the displayed codimension in
\(P(l)\), and apply the operator. First send
\(b\to\infty\) with \(a,N\) fixed; then
\(\Lambda/W^2=q p^{2a-b}\to0\). Next send
\(a\to\infty\). The finitely many open strips
decrease to the empty set, and the target steps
decrease to \(L_1(\beta-n/q)\) by left continuity.
Finally send \(N\to\infty\). This proves
\eqref{bin241eq}.

The same estimate holds with diagonal entries
\(\binom{-i}{n}\) and \(\binom{i+1}{n}\).
For the first multiply the generating series by
\(1+X\); for the second substitute
\(-X/(1+X)\). The new coefficient of order \(n\)
is a linear combination of the old ones of
orders at most \(n\), with coefficients independent
of \(i\).

\paragraph{Translated cuts.}
In fact the same loss \(n/q\) holds for
\(\binom{-\lfloor qL_0+\delta\rfloor-1}{n}\)
for every \(0\le\delta\le1\). To see this first take
\(\delta\in\mathbb Z[1/p]\), and \(b\) so large that
\(Q\delta\) is integral. Use
\(Qp^J\mid R+W+Q\delta\) and write
\(i=\lfloor qL_0+\delta\rfloor\). Excluding the tails
and the open strips where \(\{qL_0+\delta\}>1-W/Q\)
now gives
\[
 Qi\le m+Q\delta\le Q(i+1)-W .
\]
Thus the quotient of \(r\) by \(Q\) is
\((R+W+Q\delta)/Q-i-1\), and the dimension argument
is unchanged. For a general \(\delta\), approximate it from
above by \(p^{-j'}\lceil p^{j'}\delta\rceil\).
The floors eventually agree at each spectral value,
including each boundary point. The disagreement mass
therefore tends to zero, giving convergence in rank.
Taking \(n=1\) and subtracting the translated operator
from the untranslated one gives the projection
\[
 \mathbf1_{\{\{qL_0\}\ge 1-\delta\}} .
\]
It has loss at most \(1/q\), since sums take the maximum
of the losses. This gives a second proof of the periodic
estimate of Section \ref{binomial11} by differences of
interval indicators and approximation in measure.

\subsection{Two triangular actions}\label{tri242}
We relate the operator of Section~\ref{bin241} to two triangular actions.

We derive the construction and the
finite quotient argument. In Section
\ref{bin241} put
\[
 A_i=\bigoplus_{r\ge i}E_r,\quad
 B_i=\bigoplus_{r<i}E_r,\quad P_i=L_1(i/q).
\]
Infinite direct sums here mean closed joins.
For this subsection through Section \ref{matrix244} assume
the laws of the three flags are atomless. They have a common
symmetric law, since each is the reflection of either of the
other two by opposition. In particular, writing \(\mu\) for
this law,
\[
 \dim E_i=\mu([i/q,(i+1)/q))=\dim E_{-i-1}.
\]
By opposition
\(P_i\) is complementary to the strict lower part
\(L_\infty(>-i/q)\) of the reversed cut, which is \(B_i\),
and to \(L_0(>-i/q)\), which is \(A_{-i}\) by absence
of an atom at \(-i/q\).

In particular \(P_i\cap B_{i+1}\) projects
isomorphically onto \(E_i\) along \(B_i\). Indeed
\[
 B_{i+1}=(B_i+P_i)\cap B_{i+1}
 =B_i\oplus(P_i\cap B_{i+1})=B_i\oplus E_i .
\] Denote the inverse by \(J_i\).
All these maps are in the dimension system:
their graphs are intersections and projections
using the indicated decompositions.

\paragraph*{\normalfont\itshape The lowering maps.}
We compute the maps to lower graded pieces using the operator of
Section~\ref{bin241}.

Define \(U_n\) on \(E_i\) by \(\pi_{i-n}J_i\).
Thus \(U_0=1\) and define \(U(t)\) by its blocks
\(t^n U_n|E_i\) from \(E_i\) to \(E_{i-n}\),
zero in the other triangle. Let \(H_L=\sum_{|i|\le L}\pi_i\)
and let \(U^{(L)}(t)\) be this finite block matrix extended
by zero. For \(M\ge L\) the two matrices agree between the
retained bands. Thus, for their difference \(D\),
\[
 H_LDH_L=0,\qquad
 D=(1-H_L)D+H_LD(1-H_L),\qquad
 \operatorname{rank}D\le2\sum_{|i|>L}\dim E_i .
\]
This proves convergence in rank. It also proves uniqueness
from all blocks, by applying the bound to a map with all
blocks zero. Multiplication passes to the limit since
\(\operatorname{rank}(AB-A'B')\le
\operatorname{rank}(A-A')+\operatorname{rank}(B-B')\).

In particular \(U(1)A_i=P_i\):
the images of \(E_r\) for \(r\ge i\) lie in
\(P_i\), and for \(M\ge i\) the projection of their sum from \(i\)
through \(M\) onto \(\bigoplus_{r=i}^M E_r\) is triangular
with identity diagonal. Hence
\[
 \sum_{r=i}^M\dim E_r\le\dim U(1)A_i
 \le\dim P_i=\dim A_i .
\]
Let \(M\to\infty\) and use strictness.

For a fixed column \(i\) multiply \(J_i\) on
component \(r\) by \(\binom{i-r}{n}\). The resulting
map takes values in \(P_{i-n}\), since
\[
 (1+x)^{i-r}=(1+x)^i(1+x)^{-r}
\]
and Section \ref{bin241} bounds every coefficient
through order \(n\). Explicitly, let \(D'_a\) have entries
\(\binom{-r}{a}\). Then
\[
 C_{i,n}=\sum_{a=0}^n\binom{i}{n-a}D'_a J_i,
 \qquad
 C_{i,n}E_i\le\sum_{a=0}^n P_{i-a}=P_{i-n}.
\]
For \(r>i\) the block vanishes because \(J_iE_i\le B_{i+1}\).
For \(i-n<r\le i\) it vanishes since \(0\le i-r<n\).
Consequently \(C_{i,n}E_i\le P_{i-n}\cap B_{i-n+1}\), and
\(\pi_{i-n}C_{i,n}=U_n|E_i\). The inverse projection at
\(i-n\) gives \(C_{i,n}=J_{i-n}U_n|E_i\). Reading component
\(i-n-m\) gives
\[
 U_m U_n=\binom{m+n}{n}U_{m+n}.
\]
In particular, for \(k\le i\) the block on \(E_i\) with values in
\(E_k\) is
\[
 \pi_k U(t)U(s)|_{E_i}
 =\sum_{n=0}^{i-k} t^{i-k-n}s^n\binom{i-k}{n}U_{i-k}|_{E_i}
 =(t+s)^{i-k}U_{i-k}|_{E_i}.
\]
For \(k>i\) both blocks vanish. Equality of all blocks gives
equality in rank by the finite truncations above. Hence
\(U(t)U(s)=U(t+s)\) and \(U(t)^{-1}=U(-t)\).

Reverse the indices by \(r\mapsto-r-1\).
The upper and lower spaces in the new indexing
are \(B_{-i},A_{-i}\). The required binomial
operator now has entries \(\binom{r+1}{n}\),
already proved in Section \ref{bin241}. Indeed in the
new index \(r'=-r-1\) the argument uses
\(\binom{-r'}n=\binom{r+1}n\). It uses the same decreasing
family \(P_i\), now complementary to \(A_{-i}\).
Thus we obtain raising operators \(V_n:E_i\to E_{i+n}\)
and \(V(t)\) with the same addition laws and
\[
 U(1)A_i=P_i=V(1)B_{-i}.
\]
If a subobject splits at all three pairs among
\(L_0,L_1,L_\infty\), it is stable under the
\(\pi_i,U_n,V_n\). For example the projection
onto \(P_i\) along \(B_i\) restricted to \(E_i\)
is exactly \(J_i\), so the assertion follows
by composing cut projections. The reversed
argument covers \(V_n\).

\paragraph*{\normalfont\itshape Removing the tails.}
We pass to the quotient on which the two actions of Section~\ref{tri242}
are finite.

Put \(O_N=\sum_i\pi_i P_N\) for \(N>0\).
By the two formulas for \(P_N\) this is both
\[
 \sum_{i\ge N,\ n\ge0}U_n E_i
 \quad\text{and}\quad
 \sum_{i<-N,\ n\ge0}V_n E_i .
\]
Indeed projecting \(U(1)E_i\) onto any one
component selects the indicated block, and similarly
for \(V(1)\). The divided power identities give
stability under every \(U_m,V_m\); stability
under the band projections is immediate. It
contains \(A_N+B_{-N}\), and
\[
 \dim O_N\le (2N+2)\dim A_N\longrightarrow0 .
\]
In fact the two tails have dimension \(\dim A_N\)
each by the two isomorphisms with \(P_N\).
For \(-N\le i<N\), \(\dim\pi_i P_N\le\dim P_N\).
At fixed \(q\) the second moment gives the explicit bound
\[
 (2N+2)\dim A_N
 \le \frac{(2N+2)q^2}{N^2}\|L_0\|^2\longrightarrow0 .
\]
The quotient by \(O_N\) therefore has only
finitely many bands. For clarity, its grading still has the
required symmetry. Let \(\pi\) denote the quotient map.
Since \(O_N\) is stable under the band projections, the
images of the bands are independent. The induced triangular
automorphisms take \(\pi A_i\) and \(\pi B_{-i}\) onto
\(\pi P_i\). Consequently
\[
 \dim\pi E_i
 =\dim\pi P_i-\dim\pi P_{i+1}
 =\dim\pi E_{-i-1}.
\]
This uses dimensions of the images. The quotient map itself
need not preserve arbitrary intersections.

It retains the two triangular
actions and the equality of the two descriptions
of \(P_i\), since \(O_N\) is invariant under
both actions and their inverses.

\subsection{The special linear action on a finite quotient}\label{sl243}
We combine the two triangular actions of Section~\ref{tri242} on a finite
quotient and compute the transition on each graded piece.

Work modulo \(O_N\) in
Section \ref{tri242}, keeping the same notation
for images. Write \(\pi\) for this quotient. Only
\(-N\le i<N\) can contribute a nonzero band. For a subobject \(Y\)
stable under all the band projections, even if \(O_N\not\le Y\),
\[
 \pi(Y)\cap\pi(E_i)=\pi(Y\cap E_i),\qquad
 \pi(Y)=\bigoplus_{-N\le i<N}\pi(Y\cap E_i).
\]
Indeed the band projections descend since they preserve \(O_N\).
An element in the intersection has a lift in \(Y\), and applying
\(\pi_i\) to the lift preserves its class and puts it in \(Y\cap E_i\).
The sum of the remaining projections is the identity on the quotient
since the two tails are killed.

The same argument with the projections
onto \(A_i,B_i\) gives their images as the corresponding sums of
bands. For \(W=U_n,V_n\) preserving \(Y\) and \(O_N\) we have
\(\overline W\pi(Y)=\pi(WY)\le\pi(Y)\).
These statements supply the quotient stability. They apply separately to every step of a stable flag.

We use column coordinates \((1,x)\), so \(U(t)\)
will represent the lower elementary matrix with
entry \(t\), and \(V(t)\) the upper one.

\paragraph*{\normalfont\itshape Trivializations on the two charts.}
We identify the graded quotients of Section~\ref{tri242} on the two affine
charts of the projective line.

Write \(D(x)|E_i=x^{-i}\) for \(x\ne0\).
The block formulas imply
\[
 U(x)=D(x)U(1)D(x)^{-1},\qquad
 V(1/x)=D(x)V(1)D(x)^{-1}.
\]
Consequently \(A_i(x)=U(x)A_i=V(1/x)B_{-i}\)
on the overlap. Set \(A_i(0)=A_i\),
\(A_i(\infty)=B_{-i}\).

\begin{lemma}[Transition on successive quotients]\label{res:trans243}
The two trivializations on \(A_i(x)/A_{i+1}(x)\)
come from \(U(x)E_i\) and \(V(1/x)E_{-i-1}\).
Their transition from the first coordinates to
the second is
\begin{equation}\label{trans243}
 x^{2i+1}J_i^*,\qquad
 J_i^*=\pi_{-i-1}V(-1)U(1)|E_i .
\end{equation}
\end{lemma}
\begin{proof}
Indeed \(V(-1/x)U(x)\) maps \(A_i,A_{i+1}\)
onto \(B_{-i},B_{-i-1}\), giving an invertible
quotient map. On the overlap \(x\ne0\) it is
\begin{align*}
 \pi_{-i-1}V(-1/x)U(x)|E_i
 &=\pi_{-i-1}D(x)V(-1)U(1)D(x)^{-1}|E_i\\
 &=x^{i+1}J_i^*x^i .
\end{align*}
\end{proof}

By addition \(U(t)\) acts by \(x\mapsto x+t\)
and leaves infinity fixed; \(V(t)\) acts by
\(x\mapsto x/(1+tx)\) and fixes zero. These
statements concern all the flags \(A_i(x)\),
using triangularity at the fixed points. In the
finite trivializations the first action has multiplier
one. For the second, when the two arguments
are finite and nonzero, \eqref{trans243} of Lemma~\ref{res:trans243} gives
multiplier \((1+tx)^{2i+1}\). Thus for a word
with scalar matrix
\(g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\)
the multiplier at generic \(x\) is
\((a+bx)^{2i+1}\), since the first-coordinate
factors multiply under successive normalizations.
Indeed, putting \(x'=x/(1+tx)\), translation by \(V(t)\)
in the second chart sends \(1/x\) to \(1/x'\) with identity
multiplier there. In the first chart the multiplier is
\[
 ((x')^{2i+1}J_i^*)^{-1}x^{2i+1}J_i^*
 =(1+tx)^{2i+1}\operatorname{id}_{E_i}.
\]
Each partial word acts by a projectivity. The inverse images
of zero and infinity under finitely many partial words exclude
only finitely many points, even when \(2i+1<0\).

If the word has identity matrix, its operator
fixes the two endpoint flags and hence preserves
\(E_i=A_i(0)\cap A_{-i-1}(\infty)\).
In the finite trivialization at \(x\) its
diagonal block is obtained by conjugating the
operator by \(U(x)\) and taking the \(i,i\) block.
This is polynomial in \(x\), equal to the identity
on the preceding cofinite set.

Vandermonde inversion
over the infinite field gives equality at zero.
All blocks are therefore the identity on their
respective bands. In particular two words for the same
matrix act identically by applying this result to the first
word followed by the inverse of the second. Since elementary matrices generate
\(\mathrm{SL}_2(K)\) by elimination, we have an
action \(\rho\). The same argument at zero gives
\[
 \rho(\operatorname{diag}(t,t^{-1}))|E_i=t^{2i+1}.
\]
In particular the associated flag \(L^*_x\) with
upper spaces \(A_i(x)\) has weights \(i+1/2\).

\paragraph*{\normalfont\itshape Polynomial substitutions.}
We express the action of the unipotent subgroups in the coordinates of
Section~\ref{sl243}.

The entries of this action are regular functions
of the scalar matrix, with values in a finite
span of coefficient operators. Indeed on \(a\ne0\)
use
\[
 g=\begin{pmatrix}1&0\\c/a&1\end{pmatrix}
   \operatorname{diag}(a,a^{-1})
   \begin{pmatrix}1&b/a\\0&1\end{pmatrix}.
\]
On \(c\ne0\) apply the first formula to
\(wg\) with \(w=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\)
and multiply on the left by \(\rho(w)^{-1}\).
These formulas agree on the overlap by the word calculation.

We justify the change of scalars.
Let \(\mathcal E\) be the \(K\)-algebra of coefficient operators
generated by the band projections and divided powers, including
the identity. For a commutative \(K\)-algebra \(R\) interpret
each formula in \(R\otimes_K\mathcal E\) when its pivot is a unit.

Only finitely many divided powers are nonzero in this quotient.
In particular the formula on the first chart is a finite sum of
operators with coefficients in \(K[a,a^{-1},b,c]\), where
\(d=(1+bc)/a\). The second has coefficients in
\(K[c,c^{-1},a,d]\), where \(b=(ad-1)/c\).

Here is the polynomial identity argument in detail.
Suppose \(H\ne0\) is a polynomial in finitely many parameters
over \(K\), and an operator expression with coefficients in
\(K[\mathbf t,1/H]\) vanishes whenever the parameters are in
\(K\) and \(H\ne0\). Clear a common power of \(H\) and expand the
finitely many operators involved in a basis of their linear span.

Each resulting scalar coefficient \(P\) satisfies \(HP=0\) on
all tuples over \(K\), including the zeros of \(H\).
Induction on the number of variables by the univariate root bound
gives \(HP=0\) identically. Thus \(P=0\), and the expression
vanishes after any substitution making \(H\) a unit. No bound on
the dimension of \(\mathcal E\) is needed.

We give a polynomial expression valid without choosing a
unit pivot. Put \(m=2N-1\ge1\). Write \(\rho_a,\rho_c\)
for the formulas on the two charts. In the block from
\(E_j\) to \(E_k\), passing through the diagonal at \(E_i\),
the scalar coefficient in the first formula is
\[
 (c/a)^{i-k}a^{2i+1}(b/a)^{i-j}
 =c^{i-k}b^{i-j}a^{j+k+1},
 \qquad \max(j,k)\le i<N .
\]
Indeed the right factor raises by \(i-j\) and the left
one lowers by \(i-k\). Thus \(P_a=a^m\rho_a\) is polynomial
of degree at most \(2m\), since \(m+j+k+1\ge0\) and the
total degree is \(m+2i+1\le2m\). Likewise
\(P_c=c^m\rho_c\) is polynomial by applying the same
calculation to \(wg\).

Expand \(1=(ad-bc)^{2m-1}\). In terms with exponent
of \(ad\) at least \(m\) factor out \(a^m\), and in
the others factor out \(c^m\). This gives polynomials
\(A,C\) of degree at most \(3m-2\) such that
\[
 Aa^m+Cc^m=1,\qquad
 \rho_*(g)=A P_a+C P_c
\]
on the determinant-one locus. On \(ac\ne0\) over \(K\)
the expression \(\rho_*\) agrees with both chart formulas.
The polynomial identity argument with \(H=ac\), first in
the parameters \(a,b,c\) and then in \(c,a,d\), shows
that it agrees with each chart whenever that chart's
pivot is a unit. In particular it agrees with \(\rho\)
at every \(K\)-point.

For multiplication use the polynomial difference
\(\rho_*(g_1g_2)-\rho_*(g_1)\rho_*(g_2)\). Choose either
chart independently for each input. In the six parameters
the only denominators come from the two input pivots.
Their product is a nonzero polynomial and the difference
vanishes over \(K\) wherever they are nonzero.

Thus it
vanishes over every \(K\)-algebra with the two chosen
pivots invertible. This suffices over \(K(T)\) and the
local power series rings, since the entries of each
first column generate the unit ideal. In fact the identity
holds over any commutative \(K\)-algebra.

Localize at each
maximal ideal to apply the local case. A nonzero difference
would have a proper annihilator contained in a maximal
ideal~\cite[\S~7.4, Proposition~11]{DF}, so would remain
nonzero in that localization.
The inverse law follows by taking \(g_2=g_1^{-1}\). All operators so obtained preserve,
coefficient by coefficient, any subobject stable
under the band projections and the \(U_n,V_n\).

Indeed each formula is a finite sum of products
of these operators with scalar functions. This
also applies to the inverse matrix.

\subsection{A rational matrix for the interpolation problem}\label{matrix244}
For the interpolation problem of Section~\ref{sl243}, the column
calculation on the finite quotient gives
a rational matrix. We treat the equal-weight case.

Use the rational directions \(v\in N\), and let
\(y_v\) be bounded integral flags whose steps are
stable under the band projections and divided
powers of Section \ref{tri242}. For an even
integer \(a\ge0\), let \(f\) attain \(M(a)\)
in Section \ref{scalar69}, and put \(h=M(a)/2\).
We shall prove
\begin{equation}\label{finite244}
 \mathcal I_s((aL^*_v\boxplus y_v)_v)
 =2hL^*_{f(s)}\boxplus\mathcal I_s((y_v)_v).
\end{equation}
The same calculation with \(a=1\) is not needed;
the evenness ensures integral exponents for
\(\mathrm{SL}_2\).

\paragraph*{\normalfont\itshape The two columns.}
Choose an affine parameter \(T\) making all the input points and \(s\)
finite. Keep the target basis unchanged. The score used to define \(h\)
still gives the maximum over \(K\). Indeed in the original coordinates the
determinant bound \eqref{det69} (Section~\ref{sub69part1}) holds over \(K\).

If a map over \(K\)
has positive score, raising its coefficients to
their \(p\)-th powers preserves the score, since
the source and target directions are rational.
By uniqueness the two maps agree. Normalize a
nonzero coefficient of the primitive pair to one.

Two such normalized pairs representing the same
map coincide by coprimality, so every coefficient
is fixed by Frobenius and belongs to \(\F_p\).
If no score is positive, the maximum is zero by
Section \ref{scalar69}. Finally a change of source
chart preserves the degree and the local orders,
since it substitutes a uniformizer times a unit
and changes the trivialization by a unit. Thus
the transformed primitive pair is still maximizing,
with the target directions unchanged.

Denote the input parameters
by \(t_v\), put \(x_v=T-t_v\), and take constant
matrices \(g_v\in\mathrm{SL}_2(K)\) carrying the
first axis to direction \(v\). Put \(n=a/2\).
For a rational column impose at \(t_v\) the lattice
\[
 \mathcal D_v=g_v\operatorname{diag}(x_v^{-n},x_v^n)
                            K[[x_v]]^2
\]
and regularity elsewhere in the affine chart.
Write \(F=(P,Q)^{\rm t}\) for the primitive
column of \(f\) in this chart, of maximum degree
\(D\), with no common zero. Set
\[
 b_1=F\prod_{v\in N}x_v^{n-\min(a,m_v(f))}.
\]
Write \(g_v^{-1}F=(P_v,Q_v)^{\rm t}\), \(m=m_v(f)\) and
\(b=\min(a,m)\). Up to a common local unit the coordinates of
\(b_1\) in the displayed lattice basis are
\[
 (x_v^{a-b}P_v,\ x_v^{-b}Q_v)^{\rm t}.
\]
Both are integral. For \(m\le a\) the second is a unit since
\(\operatorname{ord}_v Q_v=m\). For \(m>a\), including \(m=\infty\),
the first is a unit by primitivity of \(F\).
Elsewhere \(b_1\) is primitive in the
ordinary lattice. Its degree at infinity (maximum
numerator degree minus denominator degree by
component) is \(D+kn-\sum_v\min(a,m_v(f))=-h\).

Complete \(b_1\) to a rational matrix \(B=(b_1,b_2)\)
of determinant one which is a basis of every
specified affine lattice. Indeed B\'ezout for
\(P,Q\) gives a second polynomial column with
determinant one against \(F\); divide it by the
scalar multiplying \(F\). At each node choose
a local second column of determinant one using
the unit component above.

Its difference from
the current column is a Laurent series multiple
of \(b_1\). Add to the current column the sum
of the principal parts of these multiples times
\(b_1\). At every node the residual difference
is integral in the local basis. This gives the
required simultaneous completion.

If the second column has degree \(d>h\), its
leading vector is proportional to that of \(b_1\)
since the determinant is constant. Subtract a
scalar multiple of \(T^{d+h}b_1\) to lower \(d\)
without changing the affine lattices. The determinant
prevents \(d<h\), so after finitely many steps
\(d=h\). At infinity \(B\operatorname{diag}(T^h,T^{-h})\)
is therefore regular with regular inverse.

\paragraph*{\normalfont\itshape Rational sections.}
At threshold \(l\) rewrite the polynomial problem
of Section \ref{fiber11} by dividing the polynomial
by \(\prod_v x_v^{r_v}\), where \(r_v\) are
sufficient integral ranges.

The resulting rational
sections have degree at infinity at most \(-l\),
are regular away from the nodes in the affine
chart, and at \(v\) their Laurent coefficient
of order \(j\) belongs to the input step at
\(-j\). The other factors are scalar units and
do not change the triangular conditions. Conversely
the local conditions bound the poles by \(r_v\);
clearing denominators recovers exactly the original
degree and coefficient conditions.

Substitute \(w=\rho(B)u\). At \(t_v\) write
\(B=g_v\operatorname{diag}(x_v^{-n},x_v^n)C_v\)
with \(C_v\) regular and invertible of determinant
one. The factor \(\rho(C_v)\) and its inverse
preserve the Laurent conditions for \(y_v\)
by Section \ref{sl243}: a coefficient of order
\(b\ge0\) sends \(y_v(-j+b)\) into \(y_v(-j)\).
The diagonal multiplies band \(i\) by
\(x_v^{-n(2i+1)}\), adding \(a(i+1/2)\) to
its allowed weight.

The constant factor moves
the first flag to direction \(v\) and preserves
\(y_v\). Thus the substituted problem has precisely
the local conditions for \(y_v\) on \(u\). At
infinity the regular factor just constructed
shows that component \(i\) of \(u\) may have
degree at most \(-l+h(2i+1)\).

In particular
the section spaces before multiplication by
\(\rho(B)\) are the direct sum of the \(y\)
problems on bands \(i\) at thresholds
\(l-h(2i+1)\). These statements use only finite
linear operations: pole and degree bounds give
finite coefficient lists, and rational identities
are read after multiplying by common denominators.

\paragraph*{\normalfont\itshape Saturation at a node.}
We saturate the local image before evaluating the rational matrix obtained
from Section~\ref{sl243}.

Let \(\mathcal Y_i\) be the saturated polynomial
step for \(y\) at \(l-h(2i+1)\), restricted to
\(E_i\). The saturation of the direct sum just
obtained is the direct sum of these steps.
Here is the justification for clearing denominators,
including denominators vanishing at \(s\).

Write
\(\operatorname{Sat}(U)\) for the least saturated
family containing a finite list of generating
subobjects, first clearing denominators and
homogenizing. In Section \ref{jets11} the family
\(B_l\) contains its generators \(W_{R-l+1}\),
and multiplication by \(P_N\) carries each of its
pieces into the polynomial span of the generators.

Thus it is exactly their saturation. Outside the
range the same assertion follows from the zero
and full steps, taking the solution space to be
zero at negative degree. By Section \ref{sum206},
for any nonzero homogeneous form \(d\),
\[
 \operatorname{Sat}(dU)=\operatorname{Sat}(U).
\]
The forward inclusion uses closure under multiplication,
the reverse uses division. Hence different choices of
denominators and degree padding give the same family,
by passing to common multiples.

For a rational matrix \(C\) of coefficient operators
denote by \(C_*U\) the saturation of its action on
the generators. Choose a polynomial representative
\(\widehat C\) by scalar clearing and homogenization.
If \(dP\) lies in the polynomial span of \(U\), then
\(d\widehat C P=\widehat C(dP)\) lies in the span of
\(\widehat C U\).

The same inclusion holds for the
directed join of the inverse images under all \(d\),
since the coefficient map in each fixed degree is
continuous on increasing subobjects in dimension.
Consequently
\[
 C_*\operatorname{Sat}(U)=C_*U,\qquad
 C_*(D_*U)=(CD)_*U .
\]
For the second identity the product of representatives
is a representative of the product up to scalar factors.
This also proves that an invertible rational matrix
acts invertibly on saturated families. No evaluation
of a matrix with a pole at \(s\) is involved.

Near \(s\) choose a regular determinant-one
matrix \(G\) with first column \(F\), possible
since some component is a unit. Then
\(B=GJ\) with \(J\) upper triangular over the
rational functions. The factor \(\rho(J)\)
preserves the direct sum of the saturated steps
in the preceding sense.

The diagonal only
multiplies by nonzero scalar functions on the
bands. The upper unipotent has terms \(V_b\)
times rational functions, taking band \(i\)
to \(i+b\). Each \(V_b\) preserves the \(y\)
conditions and their saturations, and the target
threshold is weakly smaller since \(h\ge0\).

The inverse has the same property. Thus only
\(\rho(G)\) remains. Clearing its denominators
by a polynomial nonvanishing at \(s\) gives
inclusion of the transformed evaluation in the
corresponding saturated evaluation; the inverse
gives equality. The evaluation is therefore
\[
 \rho(G(s))\left(\bigoplus_i
  E_i\cap\mathcal I_s(y)(l-h(2i+1))\right).
\]
The flag \(\mathcal I_s(y)\) is preserved by
the constant action, by functoriality of the
coefficient equations. Since \(G(s)\) sends
the first axis to \(f(s)\), this proves
\eqref{finite244}, also at the input nodes.

\subsection{From the finite action to arbitrary opposite triples}\label{limit245}
We extend the computation of Section~\ref{matrix244} from the finite action
to an arbitrary opposite triple.

We complete the passage. Suppose \(L_s\) are pairwise
opposite at the rational points and satisfy
\eqref{three240eq}. Suppose each \(y_v\) splits
at all three pairs among \(L_0,L_1,L_\infty\).
For \(N,\omega\) as in Section \ref{scalar69} we
claim
\begin{equation}\label{triple245}
 \mathcal I_s((\omega L_v\boxplus y_v)_{v\in N})
 =\delta_N(\omega)L_{\varphi_\omega(s)}
               \boxplus\mathcal I_s((y_v)_{v\in N})
 \quad(s\in\mathbb P^1(\F_p)).
\end{equation}

\paragraph*{\normalfont\itshape Real weights in the finite action.}
First use the finite action of Section \ref{sl243}
with flags \(L^*_v\) and any inputs \(y_v\)
stable stepwise under the band projections and
divided powers.

Put \(P=p^e\), \(a_e=2\lfloor P\omega/2\rfloor\).
Let \(\mu_v\) be the weight law of \(y_v\). Choose \(R_e\) so large that
\[
 P^2\sum_{v\in N}\int_{|t|>R_e}t^2\,d\mu_v(t)\le1 .
\]
This is possible by the finite second moments. Clip \(P y_v\)
at \(\pm P R_e\), then round down to integral weights, obtaining
\(Y_{v,e}\). Each new step is an old step, zero or the full space,
so stability is preserved. Clipping and rounding each contribute
at most one in distance in the original normalization. Hence
\[
 d(P y_v,Y_{v,e})\le2,\qquad
 d(P\omega L_v^*\boxplus P y_v,a_e L_v^*\boxplus Y_{v,e})
 \le 2\|L_v^*\|+2 .
\]
Apply \eqref{finite244} and divide by \(P\). Frobenius fixes
all the nodes and \(s\). By \eqref{frobnode11}, extended by
continuity as in Section~\ref{fiber11}, and \eqref{interplip11},
the distance error on the left is at most
\(P^{-1}\sum_v(2\|L^*_v\|+2)\).

The outside
output has error at most \(2|N|p^{-e}\).
By Section \ref{scalar69} the line coefficient
converges to \(\delta_N(\omega)\), and for a
positive limit the evaluation direction stabilizes.
At zero limit the finitely many line norms are
bounded. This proves \eqref{triple245} for the
finite action.

In particular \(L^*_v\) obey
\eqref{three240eq} by \eqref{id69} at \(\omega=1\).
For \(q=p^j\) the scaled flags \(L^*_v/q\)
also satisfy \eqref{triple245}. In fact
\[
 2\lfloor p^{e+j}(\omega/q)/2\rfloor
 =2\lfloor p^e\omega/2\rfloor,\qquad
 \delta_N(\omega/q)=q^{-1}\delta_N(\omega).
\]
If the latter is positive, the two sequences have the same
eventual maximizing directions at each rational point, by
uniqueness in \eqref{det69}. Otherwise both direction terms
vanish. Apply the unscaled formula at \(\omega/q\), leaving
the \(y_v\) unchanged.

\paragraph*{\normalfont\itshape The quotient limit.}
First assume no atoms and fix \(q\). Work on
the quotients by \(O_N\) of Section \ref{tri242},
using here a separate index tending to infinity
for the tail cutoff.

The images of \(y_v\)
satisfy the stability conditions there, since
each step is preserved by the operators and so
is the denominator. The following details explain
the passage through quotients. In arity \(r\)
the image of a subobject under the quotient
loses at most \(r\dim O_N\) in dimension.

The
quotient commutes with sums and scalar matrix
images. Here are explicit bounds for the two operations that may enlarge
the image. Denote the quotient by \(\pi\), put \(D_r=O_N^r\)
and write \(d\) for dimension with the original normalization.
For \(A,B\) in arity \(r\), modularity before and after quotienting
gives
\begin{align*}
 0&\le d(\pi A\cap\pi B)-d\pi(A\cap B)\\
 &=d((A+B)\cap D_r)-d((A\cap D_r)+(B\cap D_r))
 \le r\,dO_N .
\end{align*}
Indeed \(d\pi A=dA-d(A\cap D_r)\), and the correction common to
\(A\cap D_r\) and \(B\cap D_r\) is \(A\cap B\cap D_r\).
For a scalar matrix \(T\) from arity \(r\) to arity \(m\)
and \(B\) in arity \(m\), the preimage upstairs of
\(\bar T^{-1}\pi B\) is \(T^{-1}(B+D_m)\). The preimage of
\(\pi(T^{-1}B)\) is \(T^{-1}B+D_r\), contained in the former
since \(TD_r\le D_m\). Hence
\[
 0\le d(\bar T^{-1}\pi B)-d\pi(T^{-1}B)
 \le d(T^{-1}(B+D_m))-d(T^{-1}B)
 \le d(B+D_m)-dB\le m\,dO_N.
\]
The penultimate inequality is rank-nullity on the two preimages,
whose kernels coincide. By contraction in the dimension distance,
errors in the arguments add to these bounds. Thus for a fixed
finite expression its distance from the image of its original
value is at most \(dO_N\) times the sum of the indicated arities
over its intersection and inverse image occurrences.

Put \(\epsilon_N=dO_N\to0\). With the original dimension,
the quotient has mass \(1-\epsilon_N\). On the tail where
\(\epsilon_N<1/2\) normalize it to mass one. For any expression
\(E\) of output arity \(r\), let \(C_E\) be the sum of arities
just obtained. Then
\[
 \left|\frac{d(E(\pi A))}{1-\epsilon_N}-d(E(A))\right|
 \le \frac{(C_E+2r)\epsilon_N}{1-\epsilon_N}.
\]
Indeed the expression error is at most \(C_E\epsilon_N\),
the projection loses at most \(r\epsilon_N\), and
\(d(E(A))\le r\). Thus \(A\mapsto[\pi A]\) preserves every
finite operation and dimension in the ultraproduct.

For a flag with law \(\mu\), let \(\nu_N\) be the normalized
law of its stepwise quotient. Before normalization the quotient
of two nested steps is an image of the original subquotient.
Hence \((1-\epsilon_N)\nu_N\le\mu\) on half-open intervals,
and therefore on Borel sets. In particular
\[
 \int_{|t|>A}t^2\,d\nu_N(t)
 \le 2\int_{|t|>A}t^2\,d\mu(t).
\]
This justifies common clipping. For fixed rounded ranges the
steps commute with projection, so the limit is the embedded
original flag by Section~\ref{equal66}.

Put \(m_q(t)=(\lfloor qt\rfloor+1/2)/q\). For
\(v=0,1,\infty\), the step of \(L_v^*/q\) at
\((i+1/2)/q\) is respectively
\[
 \pi A_i,\qquad \pi U(1)A_i=\pi P_i,\qquad \pi B_{-i}.
\]
These are the images of the steps of \(L_v\) at \(i/q\).
For the last equality the cut of \(L_\infty\) corresponds to
the weights of \(L_0\) at most \(-i/q\), and the equality
level has zero mass. The listed cuts determine the entire
rounded flag. Hence \(L_v^*/q=\pi m_q(L_v)\), and
\[
 D_2(m_q(L_v),L_v)^2
 =\int |m_q(t)-t|^2\,d\mu_v(t)\le 1/(4q^2).
\]
Here \(\mu_v\) denotes the original law of \(L_v\).

At every other
rational \(s\), \eqref{three240eq} for the finite
action expresses the flag as an interpolation
of the three rounded inputs. Thus the flags
are represented in the limit. More precisely, if \(i_q\)
is the embedding just constructed and \(Z_s\) is the limit of
the flags \(L_s^*/q\), then Lemma~\ref{junction:limit} gives
\[
 Z_s=i_q I_s(m_q(L_0),m_q(L_1),m_q(L_\infty)),
 \qquad D_2(Z_s,i_q L_s)\le 3/(2q)
\]
by contraction and \eqref{three240eq} for \(L\).
The same inequality holds at the three original nodes by
the sharper midpoint estimate. The embedding may depend on
\(q\), but the distance between the embedded sides of
\eqref{triple245} is their original distance for each \(q\).

All operations with these flags pass through
the limit by bounded mesh approximation as in
Section \ref{equal66}. In particular for a fixed
mesh the interpolations of the bounded inputs
are bounded by the sum of the ranges, so they
give the required uniform approximations even
at the other rational points.

For fixed \(q\), first pass the finite identity to the quotient
limit. Then let \(q\to\infty\). Indeed, by contraction the changes
of the two sides of \eqref{triple245} due to replacing the rounded
\(L_v\)'s by the original flags are respectively at most
\[
 \frac{3|N|\,|\omega|}{2q},\qquad
 \frac{3|\delta_N(\omega)|}{2q}.
\]
Here \(N,\omega\) are fixed. The triangle inequality proves
\eqref{triple245} in the atomless case.

\paragraph*{\normalfont\itshape Removing atoms.}
We remove the atomic part of the measure in the passage from
Section~\ref{matrix244} to general weights.

Double the coefficient space with dimensions
divided by two, embedding old subobjects by
two identical copies. Use the ordinary action
of \(\mathrm{SL}_2(K)\) on the two copies. It
has bands \(i=0,-1\), with weights \(1/2,-1/2\);
its flags \(D_s\) give the higher weight to
the direction \((1,s)\), using the second axis
at infinity. The doubled old flags are stable
under all its operators. For \(i\ge1\) replace
each doubled \(L_s\) by
\[
 \widetilde L_s=L_s^{\oplus2}\boxplus p^{-i}D_s .
\]
Every two new flags are opposite by using the
corresponding two directions as a basis and
cancelling the opposite old weights in each
summand. Any old test split at the three pairs
retains this property after doubling, since
the new opposite weights on these summands
are scalar translates of the old ones.

By the
finite action formula just proved, applied to
the ordinary two-dimensional action with outside
entries \(L_v^{\oplus2}\), the new triple still
satisfies \eqref{three240eq}. Indeed the gap at
\(p^{-i}\) for three nodes is \(p^{-i}\) with
identity direction by the scale relation above.
The new marginal law is the old law convolved
with equal masses at \(\pm p^{-i}/2\), and the
distance to the doubled old flag is \(p^{-i}/2\).

Iterate for \(i=i_0,i_0+1,\ldots\). Embed the
successive stages into their ultraproduct by
the later doublings. Indeed \(A\mapsto A\oplus A\), with
the dimension divided by two, preserves dimensions and finite
operations because scalar matrices act on the two copies
separately. The tail argument of Section~\ref{descend233}
therefore applies. The images of the \(y_v\) agree at all stages.
The successive line flags are Cauchy with total displacement
at most \(\sum_{i\ge i_0}p^{-i}/2\).
Opposition passes by continuity of norms and pairings,
the triple identity by contraction, and splitting by the
vanishing sum of the two pairings in \eqref{opp11}.
The limiting marginal law is the old law
convolved with the law of the independent signed
series \(\sum_{i\ge i_0}\pm p^{-i}/2\), by convergence
of the finite convolutions and quadratic convergence.

For two sign sequences first differing at \(j\), the difference
at \(j\) has absolute value \(p^{-j}\) and the remaining difference
has absolute value at most
\[
 \sum_{i>j}p^{-i}=\frac{p^{-j}}{p-1}.
\]
Thus a point belongs to at most one interval determined by the
first \(n\) signs for \(p>2\). For \(p=2\) adjacent intervals
can share an endpoint, giving at most two choices. Each choice
has probability \(2^{-n}\), so every atom has mass at most
\(2^{1-n}\) for all \(n\). Convolution preserves the absence
of atoms by integration.

Apply the atomless case to the limit and the embedded \(y_v\).
By isometry and contraction, the distance between the two sides of
\eqref{triple245} in the original model is at most
\[
 \bigl(|N|\,|\omega|+|\delta_N(\omega)|\bigr)
 \sum_{i\ge i_0}p^{-i}/2
 =\bigl(|N|\,|\omega|+|\delta_N(\omega)|\bigr)
 \frac{p^{1-i_0}}{2(p-1)}\longrightarrow0 .
\]

\section{Graded interpolation and the measure on weights}\label{topic63}
We apply the interpolation of Section~\ref{limit245} on disjoint supports
and determine when grading preserves it. Changing the digit basis then
identifies the measure used in Section~\ref{stein11}.

\subsection{Interpolation with disjoint weight function supports}\label{pieces246}
We separate the contributions of functions with disjoint supports in the
interpolation of Section~\ref{limit245}.

Use the measure \(\nu\) of the
model, prior to identifying it in the auxiliary grading.
Write \(F_\alpha=F_{X_\alpha}\) and use the same
convention for \(H,V,z\). We may transport the two
axes to any ordered independent pair by equivariance.

\paragraph*{\normalfont\itshape Splitting across supports.}
We apply the interpolation formula of Section~\ref{limit245} to the
separate supports before adding the results.

Suppose \(\alpha\beta=0\) almost everywhere. Every
entry of a coordinate pair for \(\alpha\) pairs to
zero with every entry of a coordinate pair for
\(\beta\), even with different choices of basis.
Indeed, for a vector and a form use a basis containing
the vector with the form proportional to a dual basis
member.

If the vector is in the kernel, first complete
it to a basis there and then adjoin a vector of value
one. Otherwise adjoin a basis of the kernel to the
vector. For two vectors use a basis containing both
directions, and dually for two forms.

In each case
\eqref{gram199} gives the assertion since
\([X_\alpha,X_\beta]=\int\alpha\beta\,d\nu=0\).
Hence \eqref{opp11} applies in both orders. In
particular the two sets of band projections commute.
Indeed, if a projection preserves both members of
a complementary decomposition, it commutes with the
projection onto either member along the other.

\begin{junction}[Orthogonality under interpolation]\label{junction:bands}
Let \(\alpha\) be bounded, measurable and nonnegative in the
weight function model of Section~\ref{profile226}. For each
input \(y_v\) and each coordinate pair \(b,b^-\) for \(\alpha\)
in any basis suppose
\[
 \langle y_v,b\rangle=\langle y_v,b^-\rangle=0 .
\]
Then every \(y_v\) splits at every such pair.
These conditions persist under sums and interpolation, and
also hold with any plane pair or any opposite pair
\(z_\alpha(t),z_\alpha(t')\), \(t\ne t'\), in place of a
coordinate pair. One may add to each input a line flag on
a support disjoint from that of \(\alpha\).
\end{junction}
\begin{proof}
Fix a coordinate pair \(b,b^-\). By Lemma~\ref{res:opp11}
every input step splits at each cut. For finitely many nested
cuts, their projections \(P_i\) onto the increasing summands
satisfy \(P_iP_j=P_jP_i=P_{\min(i,j)}\), since the images
increase and the complementary kernels decrease. Include
\(P_0=0\) and \(P_l=1\). The images \(E_j\) of
\(P_j-P_{j-1}\) give a direct sum whose projections preserve
all input steps. Sums and intersections respect this decomposition,
as do the scalar equations for jets, multiplication by a fixed
form, inverse images and evaluation. Thus for either operation
\(P\), the output splits and
\[
 P((y_v)_v)|E_j=P((y_v|E_j)_v).
\]
This holds on integral meshes, including at the nodes since
the multiplier defining \(B_a(e)\) acts separately on each
summand. Clipping and rounding retain the splitting. Pass to
real flags by contraction on the whole space and separately
on each summand, using that squared distances add on direct
sums with the original masses. In coefficient limits use
Lemma~\ref{junction:limit}.
With the original dimension on each band, additivity of the
mean gives, for a staircase \(b_m\) with band weights \(a_j\),
\[
 \langle P((y_v)_v),b_m\rangle
 =\sum_j a_j\sum_v\deg_f(y_v|E_j)
 =\sum_v\langle y_v,b_m\rangle .
\]
Let \(b_m\to b\) in second moment and use the negative weights
for \(b^-\). The two right sides tend to zero by hypothesis.
Since any specified cut may be included in the subdivisions,
splitting holds at every cut.

In the basis \(d_t,d_{t'}\), the two coordinate decompositions
commute. The plane weights and the two centered weights are
\(\pm(a_t+a_{t'})\) and \(\pm(a_t-a_{t'})/2\), respectively,
by \eqref{center199} in Section~\ref{plane199}. The same calculation on their common
bands gives the asserted pairings by linearity in the two
staircase weights, then by continuity. Apply \eqref{opp11}
to the limiting pairs to recover splitting, including at atoms.
By \eqref{gram199} the additional disjointly supported line
flags have both pairings zero. Apply the sum assertion to
each enlarged input.

We record also the translation calculation on these bands.
Let \(w_v\) have scalar weight \(a_{vj}\) on \(E_j\), and
let \(w\) have weight \(\sum_v a_{vj}\) there. Writing
\(\tau_a\) for translation of weights by \(a\), we have
\[
 \begin{aligned}
 \mathcal I_s((w_v\boxplus y_v)_v)|E_j
 &=\mathcal I_s((\tau_{a_{vj}}(y_v|E_j))_v)\\
 &=\tau_{\sum_v a_{vj}}\mathcal I_s((y_v|E_j)_v)\\
 &=(w\boxplus\mathcal I_s((y_v)_v))|E_j .
 \end{aligned}
\]
The middle equality uses scalar translation at one input
at a time as in Section~\ref{fiber11}. It holds for any finite
number of nodes. The same proof works on joint bands of
commuting pairs. For staircase approximations the change
in the left side on the whole space is at most the sum of
the input errors, and the scalar sum on the right has the
same bound by the triangle inequality in \(L^2\).
\end{proof}

In particular this lemma applies to the outside flags of
Section~\ref{split239}.

\paragraph*{\normalfont\itshape A single weight function piece.}
Take \(N\subseteq\mathbb P^1(\F_p)\), \(k=|N|\ge3\),
and take \(y_v\) as in Lemma~\ref{junction:bands} for
\(\alpha(u)=u\mathbf1_E(u)\). Replace the measurable set
\(E\) by a Borel representative modulo null sets, which does
not change any flag by \eqref{model202} and \eqref{gram199}.
For \(\gamma=\omega\alpha\), \(\omega\ge0\), put
\[
 \delta=\delta_N(\omega),\qquad t=\varphi_\omega(s),\qquad Y=\mathcal I_s((y_v)_v).
\]
By Lemma~\ref{junction:bands} the inputs \(y_v\) split at the
three pairs for the centered triple. Proposition~\ref{res:three240eq}
gives its interpolation identity. Thus \eqref{center199}
(Section~\ref{sub199part2}), translation and \eqref{triple245} give
\begin{align}
 \mathcal I_s((F_\gamma(d_v)\boxplus y_v)_v)
 &=\tfrac{k\omega}2 V_\alpha\boxplus
    \mathcal I_s((\omega z_\alpha(v)\boxplus y_v)_v)
 \nonumber\\
 &=\tfrac{k\omega}2 V_\alpha\boxplus
       (\delta z_\alpha(t)\boxplus Y)\nonumber\\
 &=\left(\tfrac{k\omega-\delta}2 V_\alpha
        \boxplus\delta F_\alpha(d_t)\right)\boxplus Y .
 \label{one246}
\end{align}
In the first equality, on a band of plane weight \(b\)
each input is translated by \(\omega b/2\), so the
output is translated by \(k\omega b/2\), as in
\eqref{shiftI11}. In the last equality use
\(\delta\le k\omega\) and move the translation
\(\delta b/2\) inside the parentheses.

These changes
of parentheses are valid on every finite subdivision
by the splitting pairs and pass by contraction.
The cases \(k=1,2\) in the next lemma do not use
\(\delta_N\) or \(\varphi_\omega\).

\paragraph*{\normalfont\itshape Assembly and the norm.}

\begin{junction}[Separation of independent flags]\label{junction:separate}
Let \(\varnothing\ne N\subseteq\mathbb P^1(\F_p)\),
\(s\in\mathbb P^1(\F_p)\), and let
\(\gamma\) be bounded, measurable and nonnegative. Suppose
the \(y_v\) satisfy Lemma~\ref{junction:bands} for
\(\alpha=u\mathbf1_E\) on every measurable set \(E\).
With \(Y=\mathcal I_s((y_v)_v)\) and
\(J_\gamma=\mathcal I_s((F_\gamma(d_v))_v)\), one has
\[
 \mathcal I_s((F_\gamma(d_v)\boxplus y_v)_v)
       =J_\gamma\boxplus Y,\qquad
 \langle J_\gamma,Y\rangle=0 .
\]
\end{junction}
\begin{proof}
First suppose \(\gamma/u\) is simple. Write
\(\gamma=\sum_{j=1}^m\omega_j\alpha_j\), with
\(\alpha_j=u\mathbf1_{E_j}\) and the \(E_j\) disjoint.
Use disjoint Borel representatives modulo \(\nu\)-null sets.
If \(k=|N|\le2\), complete the input directions to a basis
of the plane. On the joint bands of the two coordinate
pairs for each \(\alpha_j\), all input line weights are
scalar after staircase approximation. Lemma~\ref{junction:bands}
translates \(Y\) by their sum. Setting all \(y_v=0\) identifies
this sum with \(J_\gamma\). Its pairing with \(Y\) is zero
by linearity on the bands and passage to the limit.

Now suppose \(k\ge3\). Put \(\delta_j=\delta_N(\omega_j)\), \(t_j=\varphi_{\omega_j}(s)\)
and
\[
 Z_j=\tfrac12(k\omega_j-\delta_j)V_{\alpha_j}
       \boxplus\delta_j F_{\alpha_j}(d_{t_j}).
\]
If \(\delta_j=0\), the direction may be chosen arbitrarily.
For \(1\le j\le m+1\) define
\[
 \gamma_j=\sum_{h=j}^m\omega_h\alpha_h,\qquad
 Y_j=\mathcal I_s((F_{\gamma_j}(d_v)\boxplus y_v)_v).
\]
Then \(Y_{m+1}=Y\). For \(j\le m\), each
\(F_{\gamma_{j+1}}(d_v)\boxplus y_v\) satisfies
Lemma~\ref{junction:bands} for \(\alpha_j\). Put
\(A=\omega_j F_{\alpha_j}(d_v)\) and
\(B=F_{\gamma_{j+1}}(d_v)\). By \eqref{model202},
\(F_{\gamma_j}(d_v)=A\boxplus B\). Both \(B\) and
\(y_v\) split at the coordinate pair defining \(A\).
On a finite subdivision replace \(A\) by a staircase \(A'\).
If its weight on a band \(E\) is \(a\), then
\[
 ((A'\boxplus B)\boxplus y_v)|E
 =\tau_a((B|E)\boxplus(y_v|E))
 =(A'\boxplus(B\boxplus y_v))|E .
\]
Replacing \(A'\) by \(A\) changes each side on the full space
by at most \(d(A',A)\). Let this tend to zero and apply
\eqref{one246} to obtain
\[
 Y_j=Z_j\boxplus Y_{j+1}.
\]
For each \(j\) choose a basis through \(d_{t_j}\). The two
coordinate pairs on its support commute with both pairs on
every other support. On their common finite bands all \(Z_j\)
are represented by scalar translations and \(Y\) splits.
Consequently, after approximation in second moment,
\[
 Y_1=\Big(\mathop{\boxplus}_{j=1}^m Z_j\Big)\boxplus Y,
 \qquad
 \Big\langle\mathop{\boxplus}_{j=1}^m Z_j,Y\Big\rangle
 =\sum_j\langle Z_j,Y\rangle=0 .
\]
The last equality follows from Lemma~\ref{junction:bands} and
the two coordinate weights of \(Z_j\). Taking all \(y_v=0\)
identifies the sum with \(J_\gamma\).

Finally put \(\gamma^{(n)}=(u/n)\lfloor n\gamma/u\rfloor\).
The Gram identity and contraction bound the change of either
interpolant by
\[
 k\|\gamma^{(n)}-\gamma\|_{L^2(\nu)}
 \le kp\sqrt{\nu([1,p))}/n .
\]
Continuity of addition and pairing proves the assertion,
including \eqref{outside68} by Section~\ref{split239}.
\end{proof}

\begin{inputclaim}[Decomposition and energy of the interpolant]\label{res:energy246}
Let \(N\) be the node set, \(k=|N|\ge3\). For a bounded nonnegative
weight function \(\gamma\), put \(J_\gamma=\mathcal I_s((F_\gamma(d_v))_{v\in N})\).
With \(B,C_t\) as in Section~\ref{output70},
\begin{align}
 J_\gamma&=V_B\boxplus
   \mathop{\boxplus}_{t\in\mathbb P^1(\F_p)}F_{C_t}(d_t),
 \label{many246}\\
 \|J_\gamma\|^2&=\tfrac12\int
 \left(k^2\gamma(u)^2+u^2\delta_N(\gamma(u)/u)^2\right)d\nu(u).
 \label{energy246}
\end{align}
\end{inputclaim}
\begin{proof}
For \(\gamma/u\) simple, use the decomposition
\(J_\gamma=\boxplus_j Z_j\) proved in Lemma~\ref{junction:separate}.
In its notation the common and directional coefficients are
\[
 B=\sum_j\tfrac12(k\omega_j-\delta_j)\alpha_j,\qquad
 C_t=\sum_{j:t_j=t}\delta_j\alpha_j .
\]
The plane sum is basis independent. On the joint bands in that
proof, first sum its common coefficients, then group the excess
coefficients by direction. This gives \eqref{many246}, and the
lemma gives \eqref{outside68} with \(\langle J_\gamma,Y\rangle=0\).
On \(E\) the coefficients of \(\alpha\) in a basis through \(t\) satisfy
\[
 \left(\frac{k\omega+\delta}{2}\right)^2+
 \left(\frac{k\omega-\delta}{2}\right)^2
 =\frac{k^2\omega^2+\delta^2}{2}.
\]
Multiply by \(u^2\) and integrate over the levels to obtain \eqref{energy246}.

For general bounded \(\gamma\ge0\), round \(\gamma/u\)
down to multiples of \(1/m\). Each common weight function
changes by at most \(pk/m\). The same bound holds
separately for every excess weight function by the estimate
for changes of direction in Section \ref{scalar69}.
In particular these weight functions are measurable as limits
of simple multiples of \(u\). Each error has \(L^2(\nu)\)-norm
at most \(pk\sqrt{\nu(\mathbb R)}/m\), extending \(\nu\) by zero
outside its interval. Moreover \(0\le\delta_N(\omega)\le k\omega\),
so the energy integrand including the factor \(1/2\) is bounded
by \(k^2\gamma^2\) also for the rounded functions.

The Gram formula and
finiteness of \(\nu\) give convergence of every flag
on the right, and contraction gives convergence on the
left and for the outside tests. This proves all three
identities and the vanishing pairing. Rounding separately
on two disjoint supports gives in addition
\[
 J_{\gamma+\psi}=J_\gamma\boxplus J_\psi,\qquad
 \langle J_\gamma,J_\psi\rangle=0\qquad(\gamma\psi=0).
\]
\end{proof}

If only \(t,t'\) occur, expand \(V_B\) in that basis,
giving \eqref{rule70}. In particular when
\(2u\le k\gamma(u)\) and \(\gamma(u)\le u\)
on the nonzero set, \eqref{id69} gives the two
weight functions \((k\gamma-u)_+\) at \(s\) and
\(u\mathbf1_{\gamma>0}\) at any other direction.

\subsection{When grading preserves the interpolant}\label{norm247}
We bound the displacement of the interpolant of Section~\ref{pieces246}
under grading and identify when it vanishes.

We supply the equality argument,
using finite jets. Let \(R_c\) be a finite grading as
in Section \ref{orth205}, \(X=\mathcal I_s((x_v)_v)\)
and \(Y=\mathcal I_s((R_c x_v)_v)\).
The norm inequality \(\|X\|\le\|Y\|\) there holds
at every point by invariance of the output weight law.
We need the following stability assertion for \(s\notin N\).
Write \(D\) for the total dimension, \(k=|N|\ge3\).
For bounded integral inputs and each integer \(h\ge1\),
\begin{equation}\label{jet247}
 \int_{\mathbb R}\!\big[\dim\big((R_c X)(t)\big)
 -\dim\big((R_c X)(t)\cap Y(t)\big)\big]\,dt
 \ \le\ \frac{k(h-1)D}{2}+\frac{\|Y\|^2-\|X\|^2}{2h}.
\end{equation}

\paragraph*{\normalfont\itshape A bound using several Taylor coefficients.}
Take a chart with \(s\) and the nodes finite. Denote
the solution spaces before and after grading by
\(W_e,W'_e\), putting both zero for \(e\le0\).
For \(L\) the sum of the ranges and \(a=L-e+1\)
put \(\Delta_e=\dim W'_e-\dim W_e\).
By the proof in Section \ref{orth205},
\[
 R_c W_e\subset W'_e,\qquad
 \Delta_e\ge0,\qquad
 \sum_{e\in\mathbb Z}\Delta_e
 =\tfrac12(\|Y\|^2-\|X\|^2).
\]
Indeed the positive-part differences vanish outside
the range, and the integral of the linear interpolation
on the integer grid equals the sum. Here the chain
on coefficient tuples uses the same cut in every position.

For \(0\le i<h\), the \(i\)-th Taylor coefficient
at \(s\) of \(W_e\) belongs to \(X(a-(k-1)i)\).
In fact the polynomial
\[
 \prod_{v\in N}(T-v)^i\ [U^i]P(T+U)
\]
has degree less than \(e+(k-1)i\). At \(v\) its
Taylor terms use the original coefficients of
indices at most the new index, since the loss of
\(i\) is restored by \((T-v)^i\). Thus it is a
solution, and at \(s\) the multiplier is nonzero.

The coefficient map is a scalar matrix, hence
on \(R_c W_e\) the same inclusion holds with
\(R_c X\). More explicitly, coefficients in each
chain member map into the intersection with that
member, then pass to its successive quotient.
Membership in \(W'_e\) gives the corresponding
assertion for \(Y\).

Put \(H(t)=\dim((R_c X)(t)\cap Y(t))\).
The first \(h\) coefficients on \(R_c W_e\)
have joint image dimension at most the sum of their
individual bounds. On \(W'_e\) their kernel is
\((T-s)^hW'_{e-h}\) by \eqref{sequence11}.
Shrinking the domain loses at most \(\Delta_e\).
Consequently
\[
 \sum_{i=0}^{h-1} H(a-(k-1)i)
 \ge\sum_{i=0}^{h-1}\dim Y(a+i)-\Delta_e .
\]
Subtract from the sum of \(\dim(R_c X)(a-(k-1)i)\)
and sum over all integral \(a\). For each \(i\) the
resulting left side is the integral in \eqref{jet247},
since the weights are integral. On the right,
\[
 \sum_a\big(\dim(R_c X)(a-(k-1)i)-\dim Y(a+i)\big)
 =kiD .
\]
Indeed equal means cancel the sum at equal thresholds
and the relative shift is \(ki\). All the differences
have finite support. Divide by \(h\) and use
\(\sum_{i<h}i=h(h-1)/2\).
This proves \eqref{jet247}.

\paragraph*{\normalfont\itshape The real limit and a split representative.}
The left side of \eqref{jet247} (Section~\ref{norm247}) is the integral of
\((x-y)_+\) in the joint law of \(R_c X,Y\).

It equals half the first absolute moment of the
difference by equality of the means. Write \(C_M\)
for clipping at \(\pm M\). Then
\[
 D_2(C_M R_c X,C_M Y)^2
 \le 4M\left(\frac{k(h-1)D}{2}+\frac{\|Y\|^2-\|X\|^2}{2h}\right)
\]
since the clipped difference is bounded by \(2M\)
and by the original absolute difference. Apply
this proof at scale \(q=p^f\), dividing weights
by \(q\) and taking \(h=\lceil q\epsilon\rceil\)
for fixed \(\epsilon>0\). In the rescaled estimate
\(h-1\) becomes \((h-1)/q\) and the denominator
\(2h\) becomes \(2h/q\).

Both \((h-1)/q\) and
\(h/q\) tend to \(\epsilon\). Clipping contracts
distance by the joint law, grading commutes with
rounding, and the output flags converge in second
moment by the definition of real interpolation.
Thus the same estimate holds for arbitrary inputs
with \(h-1\) and \(h\) replaced by \(\epsilon\).

Now let \(\Xi,\Xi^-\) be opposite and
\(x_v\sim_\Xi y_v\), where all \(y_v\) split at
this pair. Take chains of cuts approximating \(\Xi\)
as in \eqref{gradedlim11}. On these chains
\(D_2(R_c x_v,R_c y_v)\to0\).
With \(Z=\mathcal I_s((y_v)_v)\), the direct
sum calculation gives
\(R_c Z=\mathcal I_s((R_c y_v)_v)\).

Hence \(D_2(Y,R_c Z)\to0\) by contraction,
and \(\|X\|\le\|Z\|\) at every \(s\).
If the norms agree and \(s\notin N\), take
the upper limit for the chains in the clipped
estimate, then let \(\epsilon\downarrow0\).
This gives zero limiting distance between
\(C_M R_c X\) and \(C_M R_c Z\) for every \(M\).

The two clipping errors are independent of the
chain by preservation of weight laws, and tend to
zero as \(M\to\infty\). We have proved
\begin{equation}\label{equal247}
 \|X\|=\|Z\|,\quad s\notin N
 \quad\Longrightarrow\quad X\sim_\Xi Z .
\end{equation}

\paragraph*{\normalfont\itshape A squared distance bound for weak maps.}
We give a second proof using the additional node. For any weak map \(d\) of Section
\ref{chain210} put \(Y_d=\mathcal I_s((dx_v)_v)\).
For \(s\notin N\) and \(k\ge3\) we have
\begin{equation}\label{distance247}
 D_2(dX,Y_d)^2\le(k-1)(\|Y_d\|^2-\|X\|^2).
\end{equation}
In particular equality of norms gives commutation at \(s\).

Put \(\kappa=k-2\). First work with integral data and
let \(B\) be the saturated output family. Put one node
at infinity and \(s\) at a finite ordinary point.
The \(i\)-th Taylor coefficient at \(s\) of a solution
at threshold \(a\) belongs to \(X(a-\kappa i)\).

Indeed repeat the derivative argument above with the
product over the \(k-1\) finite nodes only. A monomial
of degree \(r\) in degree bound \(D_0\) gives terms
of degree at most \(r-i+(k-1)i=r+\kappa i\).
In degree bound \(D_0+\kappa i\) their orders at
infinity are at least \(D_0-r\), as required.

The same coefficient inclusion holds on \(B_{a,s}[l]\)
for \(i<l\). Its constant coefficient lies in \(X(a)\),
so by \eqref{sequence11} subtract the jet of an actual
solution at threshold \(a\) with this constant coefficient.
The remainder divided by \(T-s\) is a shorter jet of
the same saturated step.

Induct on \(l\), using
\(X(a-\kappa(i-1))\subseteq X(a-\kappa i)\).
This reasoning with representatives is equivalently
the sum of the solution jets and the kernel of the
constant coefficient map. Below the range the inclusion
is automatic and above it the step is zero.

Round weights down to integers and put
\(Z=\lfloor X/\kappa\rfloor,\ C=\lfloor B_s[l]/\kappa\rfloor\).
Then
\[
 D_l(0)\boxplus C=D_l(Z).
\]
Indeed in the intersection at levels \(b,c\) on the left,
the first \(b\) coefficients vanish when \(b>0\).
After division by \((T-s)^{\max(b,0)}\) the remaining
jet belongs to the step at \(\kappa c\). At coefficient
\(i\ge\max(b,0)\) this gives membership in
\(X(\kappa(c+b-i))=Z(c+b-i)\) or a smaller step.

This proves inclusion by the join formula. The two
means agree since the law of \(B_s[l]\) is \(l\) times
the law of \(X\), proving equality. Pair with \(B_s[l]\)
and use superadditivity. The difference between the
pairings with \(D_l(Z)\) and \(D_l(0)\) is at least
\(l\langle X,Z\rangle\), by the same law and the
nested cuts of \(C\). By \eqref{averagejet11} and
\eqref{Jup11} this proves
\(J_s(Z;B)=\langle X,Z\rangle\).

Adjoin \(Z\) at \(s\) and denote the new output norm
by \(S_+\). Test this list on \(B\) in \eqref{support203}.
Its value is \(\|X\|^2+\langle X,Z\rangle\), so
\(S_+\|X\|\ge\|X\|^2+\langle X,Z\rangle\).
At scales \(q=p^f\) use integral approximations and
divide all weights by \(q\). The added flag differs
from the rescaled output divided by \(\kappa\) by at
most \(\sqrt D/q\). Passing by contraction to real
inputs gives
\[
 S((x_v)_{v\in N},X/\kappa)\ge(1+1/\kappa)\|X\|,
\]
also for \(X=0\).

Apply \eqref{gain210} to this enlarged list. In the
target compare the two lists with added entry zero
and \(dX/\kappa\), respectively. A zero entry gives
the original solution conditions, hence output \(Y_d\)
at \(s\). The upper variation bound of Section
\ref{test225} and \eqref{Jup11} now give
\[
 (1+1/\kappa)^2\|X\|^2
 \le S((dx_v)_{v\in N},dX/\kappa)^2
 \le\|Y_d\|^2+2\langle Y_d,dX\rangle/\kappa
                       +\|X\|^2/\kappa^2 .
\]
For real inputs apply the upper bound first to scaled
integral approximations, using an exactly zero entry
in the first list, then pass by contraction. Multiplying
by \(\kappa\) and using \(\|dX\|=\|X\|\) gives
\begin{align*}
 2\langle Y_d,dX\rangle&\ge(\kappa+2)\|X\|^2-\kappa\|Y_d\|^2,\\
 D_2(dX,Y_d)^2&\le(\kappa+1)(\|Y_d\|^2-\|X\|^2),
\end{align*}
as asserted in \eqref{distance247}.

\begin{lemma}[Graded distance from the split representative]\label{res:gradedbound247}
For the split representatives above,
\begin{equation}\label{gradedbound247}
 d_\Xi(X,Z)^2\le(k-1)(\|Z\|^2-\|X\|^2)
 \qquad(s\notin N).
\end{equation}
\end{lemma}
\begin{proof}
Apply \eqref{distance247} to \(d=R_c\). The
triangle inequality gives
\[
 D_2(R_c X,R_c Z)
 \le\sqrt{(k-1)(\|Y\|^2-\|X\|^2)}+D_2(Y,R_c Z).
\]
The last term tends to zero and \(\|Y\|\to\|Z\|\).
Apply \eqref{gradedlim11} to the left side.
\end{proof}

\subsection{Changing the digit basis under grading}\label{carry248}
We change the basis of the digit space after the grading of
Section~\ref{norm247}.

We give the details. As in the application
we take \(p\ge3\). Let \(E=(E_a)_{a=1}^m\)
be uniform over \((\mathbb Z/p^n)^m\), \(n\ge1\),
and put \(E[i]=(e_i(E_a))_a\),
\(E[{<}i]=(E[0],\ldots,E[i-1])\). Write
\[
 \Xi=\mathop{\boxplus}_a\Xi_n(E_a)
 =\mathop{\boxplus}_{i<n}T(E[{<}i])
 =\mathop{\boxplus}_{i<n}(n-1-i)T(E[i]).
\]
The equalities follow by \eqref{digitweight11}.
The middle expression shows invariance under any
change preserving the partition of every initial block.

\subsubsection{Opposition and the nonpositive pairing condition}\label{sub248part1}
Realize the independent digit blocks by disjoint blocks
of coordinates by fiber matching. Use the opposites
of Section \ref{opp197} for their total entropies.

The same weighted sum of the opposites gives
\(\Xi^-\). All flags supported on any one digit block
split at \(\Xi,\Xi^-\), by the entropy splitting
on that block and orthogonality to the pairs on the
others. This includes flags on arbitrary linear
forms within the block.

Each \(p_*\in C_*\) splits
there too, with zero pairings. Indeed both entries
of each entropy pair belong to \(\mathcal N\)
and have finite block support. Apply \eqref{off196}
with the empty block for \(p_*\) to get zero
for each pairing separately. Opposition now gives
splitting, and all the block pairs commute by the
same calculation on disjoint blocks. Consequently
\(\Xi,\Xi^-\in\mathcal N\) by addition of weights
on joint bands.

\begin{lemma}[Translation along the grading flag]\label{res:forward248}
Suppose \(z\sim_\Xi z_0\), where
\(z_0\in\mathcal N\) splits at the pair. Then
\begin{equation}\label{forward248}
 z\boxplus t\Xi\in\mathcal N\quad(t\ge0).
\end{equation}
\end{lemma}
\begin{proof}
The pairing of \(\Xi\) with \(z\boxplus t\Xi\)
is \(\langle\Xi,z\rangle+t\|\Xi\|^2\) by the joint
law of two flags. Thus \eqref{comm66} gives
\(R_c(z\boxplus t\Xi)=R_c z\boxplus tR_c\Xi\)
on every finite chain of its cuts. The same holds
for \(z_0\), so the translated flags still have
graded distance zero. Indeed along the refining chains
the distance between their gradings is bounded by
\(d(R_c z,R_c z_0)\to0\) by \eqref{gradedlim11}.
For \(p_*\in C_*\) the corresponding difference of pairings
is bounded by \(\|p_*\|d(R_c z,R_c z_0)\).
Grading increases the pairing
with \(p_*\), and on \(z_0\boxplus t\Xi,p_*\)
it preserves the pairing by splitting. Hence
\[
 \langle z\boxplus t\Xi,p_*\rangle
 \le\langle z_0\boxplus t\Xi,p_*\rangle
 =\langle z_0,p_*\rangle\le0 .
\]
\end{proof}

\paragraph*{\normalfont\itshape Regrouping with one translated sum.}
We collect the translated summands in a form to which the equality
criterion of Section~\ref{norm247} applies.

We record precisely how much closure is needed here.

\begin{lemma}[Regrouping on independent blocks]\label{res:regroup248}
Let \(A,B\) be independent,
\(x,x'\in C_A\cap\mathcal N\) and
\(y,y'\in C_B\cap\mathcal N\). Put
\(X=x\boxplus x'\), \(Y=y\boxplus y'\).
Suppose only that \(Y\in\mathcal N\). Then
\begin{equation}\label{regroup248}
 (x\boxplus y)\boxplus(x'\boxplus y')=X\boxplus Y .
\end{equation}
\end{lemma}
\begin{proof}
Write \(P=x\boxplus y,\ Q=x'\boxplus y'\)
and \(H=\|X\|^2+\|Y\|^2\).
Since \(X\in C_A\), \eqref{off196} and independence
give \(\|X\boxplus Y\|^2=H\).
By \eqref{indpair11} in both orders,
\(\langle P,X\rangle=\langle x,X\rangle\)
and \(\langle P,Y\rangle=\langle y,Y\rangle\),
and similarly for \(Q\). Hence
\[
 \langle P\boxplus Q,X\boxplus Y\rangle
 \ge \langle x,X\rangle+\langle x',X\rangle
     +\langle y,Y\rangle+\langle y',Y\rangle=H .
\]
The last equality uses the joint law in each pair.
On the other hand superadditivity gives
\(d(P,Q)^2\le d(x,x')^2+d(y,y')^2\).
To see equality, the two midpoints
\(x\boxplus(Y/2),x'\boxplus(Y/2)\) of the sides
varying in \(B\) have distance \(d(x,x')\)
by the separate isometries of Section \ref{forget11},
using \(Y/2\in\mathcal N\). Put \(a=d(x,x')\), \(b=d(y,y')\),
\(D_1=d(P,Q)^2\), \(D_2'=d(x\boxplus y',x'\boxplus y)^2\).
Both diagonal squares are at most \(a^2+b^2\).
Applying \eqref{convexflag11} twice as in Section \ref{cof11} gives
\[
 a^2\le\tfrac14(D_1+D_2'+2a^2)-\tfrac12 b^2
 \le a^2 .
\]
Hence \(D_1=D_2'=a^2+b^2\).
Thus \(\|P\boxplus Q\|^2=2\|P\|^2+2\|Q\|^2-d(P,Q)^2=H\),
proving \eqref{regroup248}. No condition on \(X\)
beyond \(X\in C_A\) was used.
\end{proof}

In particular two flags related in this way on
one coordinate may be used in independent sums
after any positive translation. Explicitly, for
independent \(L_a\), let \(x_a\) be supported on
\(L_a\) and \(x_a\sim_{\Xi_n(L_a)} b_a\) with
\(b_a=\boxplus_i D_{\beta_{ai}}(e_i(L_a))\).
Here the weight functions are bounded and nonnegative.
The \(b_a\) split and belong to \(\mathcal N\)
by independent addition. For
\(\Xi_L=\boxplus_a\Xi_n(L_a)\), the square of
the distance between \(\boxplus_a x_a,\boxplus_a b_a\)
after adding \(t\Xi_L\) is
\[
 \sum_a d(x_a\boxplus t\Xi_n(L_a),
             b_a\boxplus t\Xi_n(L_a))^2.
\]
Indeed \eqref{forward248} of Lemma~\ref{res:forward248} on individual coordinates
permits regrouping by \eqref{regroup248} of Lemma~\ref{res:regroup248} and gives
the diagonal distance identity just proved. For more
than two coordinates, every partial sum on distinct
coordinates belongs to \(\mathcal N\) by
\eqref{indpair11} with an invariant test on the
empty tuple, so induction applies. The terms tend
to zero. In particular let \(x,b\in C_A\) and
\(\Xi=\Xi_A\boxplus\Xi_B\) for independent \(A,B\).
If \(x,b,x\boxplus t\Xi_A,b\boxplus t\Xi_A\)
belong to \(\mathcal N\) for all \(t\ge0\), then
\[
 d(x\boxplus t\Xi,b\boxplus t\Xi)
 =d(x\boxplus t\Xi_A,b\boxplus t\Xi_A).
\]
Indeed take \(y=0,\ y'=t\Xi_B\) in \eqref{regroup248}
and use the isometry of addition of \(t\Xi_B\) on
\(C_A\). Taking limits removes the unused coordinates
from the grading.

\paragraph*{\normalfont\itshape Erasing carries.}
We bound the change caused by carries before applying the comparison of
Section~\ref{norm247}.

For \(g\in\mathrm{GL}_m(\mathbb Z/p^n)\) let
\(L=gE\), and define \(L^0\) by
\(L^0[i]=\bar g E[i]\) over \(\F_p\).
Both are uniform and preserve the initial block partitions.
Digit expansion gives
\[
 e_i(L_a)=e_i(L_a^0)+\kappa_{ai}(E[{<}i])
 \quad\text{in }\F_p .
\]
Indeed reduce modulo \(p^{i+1}\), writing each
entry as its representative below \(p^i\) plus
\(p^i\) times its digit. After division by \(p^i\)
and taking the floor, the lower terms give precisely
the indicated function. Let \(t\) bound all weight functions.
Since \(D_{\beta_{ai}}\preceq tT\) by the weight function
shear and the digit of \(L^0_a\) is independent
of the initial block, \eqref{arbshear56} gives
\[
 D_{\beta_{ai}}(e_i(L_a))\boxplus tT(E[{<}i])
 =D_{\beta_{ai}}(e_i(L_a^0))\boxplus tT(E[{<}i]).
\]
Sum over \(a,i\). On the left all terms are in
the additive cone of the independent digits of
\(L\), since each initial block entropy is the sum of
the corresponding \(L\)-digit entropies. On the
right use the digits of \(L^0\). Thus the same
\(mt\Xi\) has been added to each total. Letting
\(t\) increase and using the preceding comparison
yields
\begin{equation}\label{carry248eq}
 \mathop{\boxplus}_a x_a\sim_\Xi
 \mathop{\boxplus}_{a,i}D_{\beta_{ai}}((\bar g E[i])_a).
\end{equation}
This proof uses separate additive cones on the
two sides. It requires no simultaneous splitting
of all carried digits with all uncarried digits.

\subsection{The digit bound for a pencil}\label{pencil249}
We apply the splitting of Section~\ref{carry248} to a pencil of linear
forms.

We work in the range
\(k\ge3\) used here. Take independent uniform
\(A,B\bmod p^{j+1}\). Write \(A_i=e_i(A)\),
\(B_i=e_i(B)\) in this subsection, and set
\[
 L_v=A+[v]B,\quad M_v=B,\quad
 l_{iv}=A_i+v B_i\quad(v\in\F_p),\qquad
 (L_\infty,M_\infty,l_{i\infty})=(B,A,B_i).
\]
Let \(q,y\) be equivariant assignments satisfying
\eqref{digit64} with parameters \((r,\gamma),(r,0)\)
respectively. They need not yet satisfy \eqref{lift68}.
Put \(Q_v=q(L_v)\boxplus y(M_v)\) and
\(X=\mathcal I_s((Q_v)_{v\in N})\).
The following weight functions separate the variable part
from the old one:
\[
 \alpha_i=\mathbf1_{i<j}\mathbf1_I,\qquad
 \rho_i=\mathbf1_{i=0}\gamma\mathbf1_{I^c}
             +\mathbf1_{i=j}\gamma\mathbf1_I .
\]
For \(j=0\) we have \(\rho_0=\gamma\).
Define
\[
 V=\mathop{\boxplus}_{i=0}^j
 (D_{\alpha_i}(A_i)\boxplus D_{\alpha_i}(B_i)),
 \quad H_v=\mathop{\boxplus}_{i=0}^j D_{\rho_i}(l_{iv}),
 \quad J_i=\mathcal I_s((D_{\rho_i}(l_{iv}))_{v\in N}).
\]
With \(\Xi=\Xi_{j+1}(A)\boxplus\Xi_{j+1}(B)\),
equation \eqref{carry248eq} yields
\[
 Q_v\sim_\Xi rV\boxplus H_v .
\]
Indeed the two covectors \(L_v,M_v\) form a basis and
at each digit the common weight function on its reduction
is unchanged by the basis change. The decomposition
of the first weight function as \(r\alpha_i+\rho_i\)
uses addition in that reduced basis. All these
representatives split at the same pair for \(\Xi\).

\paragraph*{\normalfont\itshape Computing the split output.}
We evaluate the pencil of Section~\ref{carry248} after splitting the
independent blocks.

For each digit block choose coordinates by matching
the entire digit tuple to independent letters.
Use the opposite to each old line flag given by
the corresponding form in this basis. The resulting
opposite \(V^-\) is the sum of the two old form
flags in each block over all blocks. Within a block
the plane pair is independent of the basis.
Thus \(H_v\) splits there. Moreover
\[
 \langle H_v,V\rangle=\sum_i\int\alpha_i\rho_i\,d\mu=0,
 \qquad \|V\|^2=2jh_I=2m_0 .
\]
Pairings between different blocks vanish by the
coordinate Gram rule. For a given block the other
blocks are outside tests as in Section \ref{single234}.
Apply \eqref{one246} and its bounded weight function limit
successively, taking the other blocks as the tests.
Translation on the \(V\)-bands gives
\begin{equation}\label{digitout249}
 Z=\mathcal I_s((rV\boxplus H_v)_v)
 =krV\boxplus\mathop{\boxplus}_{i=0}^j J_i .
\end{equation}
The \(J_i\) have pairwise zero pairings, and the
pairing of their sum with \(V\) vanishes by addition
of the means on its bands. Formula \eqref{energy246}
for the digit model uses \(d\mu=du/u\) by
Section \ref{rep235}. At every \(u\) only one
\(\rho_i\) can be nonzero and their sum is
\(\gamma\). Since \(\delta_N(0)=0\), pointwise
\[
 \sum_i\left(k^2\rho_i^2+u^2\delta_N(\rho_i/u)^2\right)
 = k^2\gamma^2+u^2\delta_N(\gamma/u)^2.
\]
Thus Section \ref{norm247} gives
\begin{equation}\label{bound249}
 \|X\|^2\le\|Z\|^2=2(kr)^2m_0+
 \tfrac12\int\big(k^2\gamma^2+
 u^2\delta_N(\gamma/u)^2\big)\,d\mu .
\end{equation}
The bound holds even at a node.

For \(s\notin N\), \eqref{gradedbound247} of Lemma~\ref{res:gradedbound247} bounds
\(d_\Xi(X,Z)^2\) by \(k-1\) times the difference
between the right and left sides of \eqref{bound249}.

\begin{inputclaim}[Equality in the digit estimate]\label{res:attain249}
If equality holds in \eqref{bound249} and \(s\notin N\), then
\begin{equation}\label{attain249}
 X\sim_\Xi Z,\qquad X\boxplus t\Xi\in\mathcal N
 \quad(t\ge0).
\end{equation}
\end{inputclaim}
\begin{proof}
Apply \eqref{equal247}. For the second
assertion use the last paragraph of Section
\ref{single234} with the empty block. Indeed
every invariant test is supported on that block.
It pairs to zero with both unweighted entries
by \eqref{off196} and the hyperplane formula.
Splitting and zero pairings for the weight function pairs
follow by Section \ref{recover227}.

This step
uses vanishing on the unweighted system, since
two nonpositive pairings alone would not imply
splitting. Formula
\eqref{many246} of Proposition~\ref{res:energy246} expresses each \(J_i\) using
commuting pairs, choosing different bases only
on disjoint weight functions for the excesses. The plane
terms split jointly with these pairs by basis
independence and compatibility.

All block pairs
commute across blocks by using the same digit
sequence and making changes within separate blocks.
Thus the pairing of the test with \(Z\) is zero.
Alternatively take simple weight functions first and pass
by contraction. This proves \(Z\in\mathcal N\);
it splits at the digit grading pair by interpolation.
Now apply \eqref{forward248}.
\end{proof}

\subsection{Identifying the auxiliary weight function measure}\label{measure250}
We identify the measure in the auxiliary model by the pencil estimate of
Section~\ref{pencil249}.

The comparison for the full pencil determines the
measure even if the auxiliary construction initially
allows atoms. We give the uniqueness step by Fourier
coefficients. Use \(N=\mathbb P^1(\F_p)\),
\(k=p+1,\ \lambda=k/2,\ L=\log p\). The measure
\(\nu\) of the auxiliary system has mass \(L\) by
\eqref{linegram67} applied to one line and
\(X_1\) of the weight function model. For \(c>0\) take
\[
 q=cW,\qquad y=cU,\qquad r=c,\qquad \gamma=c .
\]
Their digit conditions follow from Section
\ref{sat67}. The identity for the image of \(W\)
in Section \ref{plane68} uses only the unweighted
line, and \(F_c=cF_1\) holds for every weight function
measure. Thus \eqref{interp68} applies here before
any identification of measures. More explicitly,
at every finite slope the basis \(A+[v]B,B\)
gives the same old sum \(P_0\) by the shear of
\(U\), and at infinity the basis is reversed.

The paired shear with the fresh variables has
weight \(c\) in each position, since a simultaneous
change of the two bases preserves the total fresh
entropy. Hence all inputs have the common equality
condition. Its preservation under interpolation
also at the nodes follows from the saturation
argument at the end of Section \ref{plane68}.
By \eqref{R66} and Section \ref{split239},
\[
 \|X\|^2=2(kc)^2m_0+M(X_c)
\]
where the last term is in the auxiliary system.
On the right of \eqref{bound249} the integral is
the squared norm for the constant weight function \(c\)
in the single-digit system by \eqref{energy246}.
By \eqref{full213} and \eqref{energy226}, either
system with measure \(\sigma\) gives
\[
 M(X_c)=\tfrac12 k^2 c^2 L+
 2\int_{[1,p)}\left(\lambda c-
 u p^{\lceil\log_p(c/u)\rceil}\right)^2d\sigma(u).
\]
Consequently the integral for \(\nu\) is bounded
above by the integral for \(\mu\) for every \(c>0\).

Push \(\nu\) forward by \(x=\log u\) to a measure
\(\tau\) on \(\mathbb R/L\mathbb Z\), and write
\(a=\log c\). Division by \(c^2\) gives
\[
 \int f(x-a)\,d\tau(x)\le\int_0^L f(x)\,dx,\qquad
 f(t)=(\lambda-e^t)^2\quad(0\le t<L)
\]
with periodic extension. Here the reduction is
\[
 \log\frac{u p^{\lceil\log_p(c/u)\rceil}}{c}
 =x-a-L\left\lfloor\frac{x-a}{L}\right\rfloor\in[0,L).
\]
In particular the value is zero when \(x-a\in L\mathbb Z\).
The endpoints of \(f\) agree since
\(\lambda-1=p-\lambda\). Thus the difference is
continuous in \(a\), and its integral over a period
is zero by Fubini's theorem~\cite[Theorem~2.37]{Folland}
and \(\tau(1)=L\), where
\(\tau(1)\) denotes the integral of the constant
one. Equality follows at every \(a\). For
\(n\ne0,\ b=2\pi n/L\),
\[
 \int_0^L f(t)e^{-ibt}\,dt
 =\frac{p^2-1}{2-ib}-\frac{2\lambda(p-1)}{1-ib}
 =-\frac{p^2-1}{(2-ib)(1-ib)}\ne0 .
\]
Multiply the equality by \(e^{iba}\) and integrate
over a period. The substitution \(t=x-a\) shows
\(\int e^{ibx}\,d\tau(x)=0\). The constant
coefficient is \(L\), so integration against
\(\tau\) and against \(dx\) agrees on trigonometric
polynomials. Their uniform closure contains the constants,
separates points and is closed under conjugation. The complex
Stone--Weierstrass theorem~\cite[Theorem~4.51]{Folland}
therefore gives equality on continuous functions.
Approximating indicators of closed sets gives
\(\tau=dx\), hence \(\nu=\mu\).

This supplies the normalization in \eqref{line68}.
Together with Sections \ref{action237}--\ref{split239}
and \ref{pieces246} it justifies \eqref{pair64},
\eqref{outside68} and \eqref{rule70} for the
auxiliary model. In particular \eqref{interp68}
and \eqref{energy246} now give equality in
\eqref{bound249} for every lift with \(y=rU\).
At an off-node point we may therefore use
\eqref{attain249} of Proposition~\ref{res:attain249} for these lifts.

\section{Averages and subtraction on digit blocks}\label{topic64}
The equality case in Section~\ref{unit202} requires subtraction on a growing
family of blocks. We estimate the loss under grading by an average of
squared distances and pass to the limit.

\subsection{Entropy in the signed equality calculation}\label{signed251}
We isolate the entropy term in the signed equality for the model of
Section~\ref{measure250}.

We retain the notation of Section \ref{cut72}.
Use the actual coordinate blocks of the construction.
A change of basis on finitely many positions transports
their entropy pairs, including the choice of
complementary coordinates. It fixes the joint
negative entropy of the block, by the complementary
partition description in Section \ref{opp197}.

\paragraph*{\normalfont\itshape A negative coordinate.}
Work first
in the original coordinate system. For position \(a\)
abbreviate its two entropy flags by \(T,T^-\),
its old and extended flags by \(U,W\), and the
complementary flag of Section \ref{comp236} by \(H\).
Put \(B=H\boxplus T^-\), \(C=W\boxplus T^-\).
On the entropy bands \(W\boxplus H=T\), whence
\[
 B\boxplus C=T^-,\qquad W\boxplus B=0.
\]
The pairings with \(V_d\) for \(d>a\) are
\[
\begin{array}{c|rrrrrr}
 &T&T^-&W&H&B&C\\ \hline
 \langle V_d,\cdot\rangle&m_0&-m_0&m_0&0&-m_0&0 .
\end{array}
\]
Indeed \(U,H\) pair at most to zero by their
digit weight functions and \eqref{grampull11}; they
pair at least to zero by the fresh variable test
used in Section \ref{comp236}. For the other positions
use independence and for \(T^-\) use translation
on the entropy bands, which split \(V_d\).

Thus both decompositions of \(T,T^-\) are
preserved by \eqref{comm66}. Also \(\mathcal R T\)
and \(\mathcal R T^-\) remain opposite, since
the pairing condition holds for their zero sum.

Write \(f=F_1(\mathbf e_a)\),
\(h=H'(\mathbf e_a^*)\) and \(u_a,u_a^-\)
as in Section \ref{old238}. Formula \eqref{form238}
in one position reads \(h=u_a\boxplus\mathcal R B\).
The grading of \(U\boxplus B\) here follows from
Section \ref{comp236}: \(V_d,U\) split at \(W,B\),
so the pairing with \(U\boxplus B\) is additive
by translation there.

For \(U\) this splitting
also follows from \(\langle U,W\rangle=m_0\)
and \(\langle U,B\rangle=-m_0\).
Furthermore \(\mathcal R B\) splits at \(u_a,u_a^-\).
Its pairing with \(u_a\) is at least \(-m_0\)
by contraction, and that with \(u_a^-\) is at
least \(m_0\) by \eqref{low238}: the omitted
sum pairs to zero with \(B\) by independence
for \(H\) and translation by \(T^-\).
Opposition forces equality. Cancelling \(u_a\)
on these bands now gives
\[
 \mathcal R T=(u_a\boxplus f)\boxplus\mathcal R H,
 \qquad
 \mathcal R T^-=(h\boxplus u_a^-)\boxplus\mathcal R C .
\]
For \(x=F_\psi(\mathbf e_b)\) we need nonnegative
pairings with \(\mathcal R H,\mathcal R C\).
We verify the hypothesis for the line tests in
\eqref{positive238} directly. Let
\(z=Z_d(S)\) for any \(S\subseteq E_d\), \(d>a\).
A basis adapted to \(S\) may mix position \(a\) with
the other positions. Use the entropy pair of the entire
block of \(d\) positions.

\begin{lemma}[Recovery by the full entropy pair]\label{res:whole251}
Write \(J=\{0,\ldots,d-1\}
\setminus\{a\}\) and take \(H_J\) in the original
coordinates. Then
\begin{equation}\label{whole251}
 C=(W_d\boxplus H_J)\boxplus T_d^- .
\end{equation}
\end{lemma}
\begin{proof}
Independent addition gives
\[
 W_d\boxplus H_J
 =W\boxplus(W_J\boxplus H_J)=W\boxplus T_J .
\]
The disjoint entropy pairs commute, \(W\) splits
at both, and \(T_d^-=T^-\boxplus T_J^-\).
Translation on the common bands cancels \(T_J\)
and \(T_J^-\), giving \eqref{whole251}.
\end{proof}

By Section \ref{comp236} with \(n=d\), \(z\) splits
at \(T_d,T_d^-\) and
\[
 \langle z,W_d\rangle=\langle z,T_d\rangle
 =dm_0+\dim(S)\log p .
\]
The fresh variable test there applies to \(H\) and
\(H_J\) separately. Since \(W_d\boxplus H_J\)
also splits at the full entropy pair, Lemma~\ref{res:whole251} gives
\[
 \langle z,C\rangle
 =\langle z,W_d\boxplus H_J\rangle-\langle z,T_d\rangle
 \ge\langle z,H_J\rangle\ge0 .
\]
But \(H\boxplus C=0\) by translating \(H\boxplus W=T\)
on the position entropy bands. Hence
\[
 0\ge\langle z,H\rangle+\langle z,C\rangle\ge0 .
\]
Both pairings vanish, including for \(S=0\), which
gives \(z=V_d\). This proves the required equality
for the line tests without a splitting assumption
on \(z\) at the individual position.

For the form tests the position flag \(C\) belongs to \(C_{\{a\}}\),
since both its terms are fixed by permutations
on disjoint coordinate sets. The disjoint-block
calculation in Section \ref{old238} with
\(I=\{a\}\) therefore gives zero pairing with
the ungraded representative of any tail form.
The same holds for \(H\). Thus the two tail systems
used in \eqref{positive238} give
\(\langle x,\mathcal R C\rangle,\langle x,\mathcal R H\rangle
\ge0\).

The old terms pair to zero by Section \ref{split239}.
The line and form terms give opposite numbers by
\eqref{gram199}. Superadditivity gives lower bounds
for the two entropy pairings which sum to zero, so
opposition makes both exact:
\begin{equation}\label{ent251}
 \langle\mathcal R T,x\rangle
 =-\langle\mathcal R T^-,x\rangle
 =\mathbf1_{a=b}\int\psi\,d\mu .
\end{equation}
Transport the whole identity by a finite change
of basis. It preserves \(V_d\) eventually, acts on
the graded lines by reduction by Section \ref{old238},
and carries \(T^-\) to the chosen opposite in
that basis. In the basis \(A_*,A_*+B_i\) the two
negative entropies on the first positions add to \(n_i\).
This sum grades additively by the table, since
\(V_d\) decomposes in that basis. Summing
\eqref{ent251} proves \eqref{neg72}, with equality.

\paragraph*{\normalfont\itshape The signed shear.}
Extend \(B_\beta(Y)\) of Section \ref{sat67}
to real \(\beta\) by using \(|\beta_a|T^-_a(Y)\)
when \(\beta_a<0\), with the same basis on
the fresh and original blocks.

All fresh pairs
commute and split the original flags. Thus
addition of these translations adds their signed
coefficients, including at a sign change.
The proof of \eqref{bound67} still applies:
\(V_d(Y)\) splits at the fresh pairs and its
pairing with the translation equals
\(m_0\sum_a\beta_a\) by the table. All original
flags used here split at the joint entropy pair
of the full block by Section \ref{opp197}.

In the transported basis add the fresh negatives
on the first two positions to \(n_i\). The result
is the joint negative entropy of those positions
and their fresh copies, with every other position
complementary. The simultaneous shear fixes this
flag, as it acts separately on the indicated
block and on its complement.

The table gives
equality in \eqref{bound67}. The shear condition
of \(u\) uses only the first two fresh positive
entropies, unchanged by replacing the remaining
coordinates by the chosen complements. The old
sum \(V_d\) is basis independent. Hence the two
conditions combine for \(z_i\) with coefficient
\(3l_1-\theta_1=b_1\) on both first positions and
zero elsewhere.

In detail, add the two shear
identities after scaling the second input \(n_i\)
by \(\theta_1\), and regroup on the fresh bands.
Superadditivity gives the lower bound \(2b_1m_0\),
and \eqref{bound67} gives the reverse. This proves
additive grading of \(z_i\). The remaining positive
translation is independent of \(i\), so all these
flags belong to the same equality cone, including
their barycenters by Section \ref{mean252}.

\subsection{Averages and grading loss}\label{mean252}
We estimate the decrease under grading in Section~\ref{rows253} by the mean
squared distance to a barycenter.

For flags \(a_i\),
\(1\le i\le N\), let \(\bar a\) minimize
\(F(x)=N^{-1}\sum_i d(x,a_i)^2\).

By the midpoint inequality two points within
\(\epsilon\) of the infimum in function value
have squared distance at most \(4\epsilon\).
Completeness gives existence and uniqueness.
On the segment from \(\bar a\) to \(x\), at
fraction \(t>0\), minimality and squared distance
convexity give
\[
 F(\bar a)\le(1-t)F(\bar a)+tF(x)
            -t(1-t)d(x,\bar a)^2 .
\]
Divide the rearranged inequality by \(t\) and let
\(t\downarrow0\). Also \(F(r\bar a)\) is a quadratic
minimized at \(r=1\) for \(r\ge0\). Thus
\begin{align}
 d(x,\bar a)^2+F(\bar a)&\le F(x),\nonumber\\
 N^{-1}\sum_i\langle\bar a,a_i\rangle&=\|\bar a\|^2,
 & F(\bar a)&=N^{-1}\sum_i\|a_i\|^2-\|\bar a\|^2,
 \label{var252}\\
 \langle x,\bar a\rangle&\ge N^{-1}\sum_i\langle x,a_i\rangle .
 \nonumber
\end{align}
The last line follows by expansion. Projection onto
a closed convex set containing the data decreases
all distances, so the minimizer belongs to that
set. Any isometry of such a set onto a closed
convex set therefore preserves barycenters. This
applies to grading on a common splitting cone,
or on the closed equality cone of a fixed basis
in Section \ref{sat67}.

In the latter case take
the closure over the allowed weights: their sum
and nonnegative scalar multiples are allowed, and
the segment formula gives convexity. The image
is convex by uniqueness of segments and closed by
completeness.

Suppose \(a_i\sim_\Xi b_i\), where the \(b_i\)
split at one pair for \(\Xi\). Use the limiting
grading \(R\) of \eqref{gradedlim11}. Then
\(Ra_i=Rb_i\) and \(R\bar b\) is the barycenter
of this common list. Apply \eqref{var252} there:
\begin{align*}
 d_\Xi(\bar a,\bar b)^2+
 N^{-1}\sum_i\|b_i\|^2-\|\bar b\|^2
 &\le N^{-1}\sum_i d(R\bar a,Ra_i)^2\\
 &\le N^{-1}\sum_i\|a_i\|^2-\|\bar a\|^2.
\end{align*}
To retain the loss in the second inequality put
\[
 \Delta_i=d(\bar a,a_i)^2-d_\Xi(\bar a,a_i)^2\ge0 .
\]
Since \(d(R\bar a,Ra_i)=d_\Xi(\bar a,a_i)\), the
middle term equals \(F(\bar a)-N^{-1}\sum_i\Delta_i\).
Norm preservation gives \(\|a_i\|=\|b_i\|\).
Cancelling the two sums of norms yields
\begin{equation}\label{loss252}
 \|\bar a\|^2+d_\Xi(\bar a,\bar b)^2+
 \frac1N\sum_i\Delta_i\le\|\bar b\|^2 .
\end{equation}
We use this inequality without assuming that grading
preserves the barycenter on the original list.

\paragraph*{\normalfont\itshape An orthogonal perturbation.}
We perturb the barycenter in a direction orthogonal to the fixed summand of
Section~\ref{signed251}.

Suppose \(b_i=\xi\boxplus N_i\), with commuting
pairs \(N_i,P_i\) of opposites, \(\xi\) split at
all of them, \(\langle \xi,N_i\rangle=0\),
\(\langle N_i,N_j\rangle=0\) for \(i\ne j\),
and \(\|N_i\|^2=C\). Then
\[
 \bar b=\xi\boxplus\mathop{\boxplus}_i N_i/N,\qquad
 \|\bar b\|^2=\|\xi\|^2+C/N,\qquad
 d(\bar b,\xi)^2=C/N .
\]
Indeed the real translations of \(\xi\) by these
pairs have squared distance \(C\sum_i(t_i-t'_i)^2\)
between parameters \(t,t'\), by joint bands and
the Gram rule. The image is a closed convex Euclidean
space when \(C>0\), and a point when \(C=0\).
The arithmetic mean there gives the formulas.

\subsection{Subtracting on the digit blocks}\label{rows253}
We perform the subtraction in Section~\ref{cut72} on disjoint digit blocks
and apply the estimate of Section~\ref{mean252}.

We prove the estimate for the split list. In this subsection use the
finite additive group \(\Gamma\) of all the digits
in the first two positions with componentwise addition.
Let \(e\) be this digit vector and \(w_i\) the vector
on fresh pair \(B_i\). For a vector of weight functions
\(\beta\), write \(D_\beta\) as in Section \ref{cap71}.
Put \(\theta=\theta_1\) and
\[
 \xi=D_{(\beta-\theta)_+}(e),\qquad
 M=D_{\min(\beta,\theta)},\qquad
 P_*=D_{(\theta-\beta)_+}.
\]
Here the operations on weight functions are componentwise.
Thus \(D_\beta(e)=\xi\boxplus M(e)\) and
\(P_*(w)\boxplus M(w)=\theta T(w)\). At each digit,
sign invariance and the shear with the constant
weight function \(\theta\) hold for \(M\) by \eqref{mix199}.
Independent addition gives the simultaneous shear
on \(\Gamma\). Also
\begin{equation}\label{cut253}
 \langle\xi,M(e)\rangle=\theta\langle\xi,T(e)\rangle
\end{equation}
since \((t-\theta)_+\min(t,\theta)=\theta(t-\theta)_+\).

Let \(T_{*,i}^-\) denote the negative entropy on
the union of the two pairs as in Section \ref{cut72}.
Define
\[
 n_i^0=T(e+w_i)\boxplus T_{*,i}^-,\qquad
 N_i=M(e)\boxplus\theta n_i^0,\qquad
 b_i=D_\beta(e)\boxplus\theta n_i^0 .
\]
The superscript indicates addition without carries.
The two coordinate systems \((e,e+w_i)\) and
\((w_i,e+w_i)\) are uniform with the same joint
partition. Thus \(n_i^0\) is an opposite of
both \(T(e)\) and \(T(w_i)\), using the indicated
complement. The flags \(\xi,M(e)\) split at the
first pair. Hence \(b_i=\xi\boxplus N_i\).
Moreover
\[
 M(e)\boxplus\theta T(e+w_i)
 =M(-w_i)\boxplus\theta T(e+w_i)
 =M(w_i)\boxplus\theta T(e+w_i)
\]
by shearing the independent pair \((-w_i,e+w_i)\).
Translate by \(\theta T_{*,i}^-\) on the whole
entropy bands. We obtain
\[
 N_i=M(w_i)\boxplus\theta n_i^0,\qquad
 N_i\boxplus P_*(w_i)=0,
\]
the second equality by translation on the
\(w_i\) entropy pair. Furthermore \(\xi\) pairs
to zero with \(P_*(w_i)\) by independence and with
\(N_i\) by \eqref{cut253} and translation on
the \(e\) entropy pair. Thus \(\xi\) splits at
\(N_i,P_*(w_i)\).

\paragraph*{\normalfont\itshape One basis for the whole finite list.}
We choose the basis before applying the estimate of Section~\ref{mean252}
to any member of the list.

For a finite index set \(J\) replace \(e\) by
\(x=e+\sum_{i\in J}w_i\), retaining all \(w_i\).
These are independent uniform coordinates, since
the inverse subtracts the sum. In this basis
\(n_i^0\) is exactly the negative entropy for
position \(w_i\). Indeed adjoining the other fresh
pairs to the original block gives
\[
 n_i^0=T\big(e+w_i,(w_j)_{j\in J\setminus\{i\}}\big)
             \boxplus T_{\rm all}^-
       =T\big(x,(w_j)_{j\in J\setminus\{i\}}\big)
             \boxplus T_{\rm all}^- .
\]
The first equality cancels their positive and
negative entropies, and the second follows from
equivalence of the two complementary tuples.
Hence \(N_i,P_*(w_i)\) are supported on the
\(i\)-th block in the coordinate sense in this
single basis. Both belong to \(\mathcal N\):
for \(N_i\) translate \(M(w_i)\) on its entropy
bands, where every invariant test splits and
pairs to zero with the translation.

Therefore
\eqref{off196} makes every cross pairing zero,
and \eqref{opp11} makes the pairs commute.
With
\[
 C_1=\|P_*(e)\|^2=\sum_h\int(\theta-\beta_h)_+^2\,d\mu
\]
we have \(\|N_i\|^2=C_1\) by opposition.
Section \ref{mean252} proves for any \(N\) consecutive
terms, independently of the starting index,
\begin{equation}\label{row253}
 \|\bar b\|^2=\|\xi\|^2+C_1/N,\qquad
 d(\bar b,\xi)^2=C_1/N .
\end{equation}

\subsection{The two estimates for the subtraction limit}\label{average254}
We compare the two limiting expressions obtained from
Section~\ref{rows253}.

\begin{inputclaim}[Grading of the two digit lists]\label{res:six254}
In \eqref{dig72} take \(n=j+1\) and
the coordinates of Section \ref{cut72}. Let
\(\beta\) concatenate the two lists of weight functions
in \(D(3l_1,P;A_0),D(3l_1,Q;A_1)\). In the
notation of Section \ref{rows253} put
\(b=D_\beta(e)\). Then
\begin{equation}\label{six254}
 u\sim_{\Xi} b,\qquad
 u\boxplus t\Xi\in\mathcal N\quad(t\ge0),
 \qquad \xi=\zeta .
\end{equation}
\end{inputclaim}
\begin{proof}
Apply \eqref{attain249} to the lift in \eqref{triangle64} with
\(y=l_1 U\). Indeed \(6\notin\{0,2,3\}\) for \(p\ge7\), and
Section~\ref{measure250} gives equality in \eqref{bound249}. Hence
\[
 u\sim_\Xi Z,\qquad u\boxplus t\Xi\in\mathcal N\quad(t\ge0).
\]
In digit block \(i\)
the weight function \(\rho_i\) is \(l_1\) on the part of
\(S\) assigned to that block by \eqref{digit64}
and zero elsewhere.

Thus \eqref{rule70} and
\eqref{six69} give the two weight functions \(P,Q\)
restricted to the same part, on the two digit
forms of slopes \(6,2\). The common old plane
weight \(3l_1\alpha_i\) can be written in this
basis as well. These are exactly the entries
of \(b\) with the digits of \(A_0,A_1\) taken
without carries.

Apply \eqref{carry248eq} to
the matrix with covectors \((1,6),(1,2)\) and the
actual digit flags of \(b\). The grading flag
is unchanged and transitivity gives the first
assertion. For the last assertion take positive
parts after subtracting \(\theta_1\). On old
entries this yields \(b_1\), on the new entries
it gives \(\psi,0\) by \eqref{six69}, and all
unused entries remain zero. Old and new entries
are disjoint at each digit.
\end{proof}

\paragraph*{\normalfont\itshape One finite block of translated flags.}
We evaluate the finite sum from Section~\ref{rows253} before increasing the
number of translates.

Fix \(J=\{m,\ldots,m+N-1\}\), \(N\ge1\), and
let \(\widehat\Xi\) be the sum of the grading
flags for the original pair and all fresh pairs
in \(J\).

\begin{lemma}[Omission of fresh grading blocks]\label{res:omit254}
For \(v,v'\) weakly supported on the original pair,
\begin{equation}\label{omit254}
 d_{\widehat\Xi}(v,v')=d_\Xi(v,v').
\end{equation}
\end{lemma}
\begin{proof}
The fresh part has an opposite on the
fresh blocks from Section \ref{carry248}, both
members in \(\mathcal N\). They pair to zero with
\(v,v',\Xi\) by \eqref{off196}. Hence all three
split at this pair. After translation by \(t\Xi\),
translation by the common fresh part scaled by
\(t\) is isometric on these bands. Take the limit
in \(t\). This argument requires no sign condition
on the two tests.
\end{proof}

Use the splitting of \(\widehat\Xi\) by independent
digit blocks, choosing the entropy opposites by
individual digits before grouping into blocks.
Then \(b,T(e+w_i),T_{*,i}^-\) split there:
the second is a sum of block entropies of linear
images, and the third is the sum of the indicated
individual digit negatives. By \eqref{omit254} of Lemma~\ref{res:omit254}
and \eqref{six254}, \(u\sim_{\widehat\Xi}b\).
Also
\[
 T(A_*+B_i)\sim_{\widehat\Xi} T(e+w_i).
\]
For this apply \eqref{carry248eq} to the shear
of the first pair by \(B_i\), giving the two
changed positions constant weight function one at every
digit and the other positions zero. On either side
the respective entropy pairs to zero with
\(u\) or \(b\) by independence from the first
tuple. Thus \eqref{grampull11} gives
\[
 u\boxplus\theta T(A_*+B_i)
 \sim_{\widehat\Xi} b\boxplus\theta T(e+w_i).
\]
Both flags split at the joint entropy pair on
these four positions. Their pairings with \(T_{*,i}^-\)
agree: for the positives use additivity on
the entropy bands and independent decomposition
of the tuple into the original pair and the sum.
The contributions of \(u,b\) agree since the
original pair entropy splits at the digit pair,
and \eqref{six254} identifies the graded flags.

The contributions of the sum entropies agree
since their alphabets have the same size.
Negate these pairings. A second application of
\eqref{grampull11}, adjoining \(\theta T_{*,i}^-\),
now gives
\[
 z_i\sim_{\widehat\Xi} b_i .
\]
Regrouping here is translation on the joint
entropy bands. Every \(b_i\) splits at the fixed
pair of \(\widehat\Xi\).

\paragraph*{\normalfont\itshape The common error term.}
Let \(\bar b\) be the barycenter on \(J\) and put
\(r_{m,N}=d_{\widehat\Xi}(Z_{m,N},\bar b)\). A permutation of the fresh
pairs in \(J\) fixes \(\widehat\Xi\), permutes the \(z_i\) and fixes
\(Z_{m,N}\) by uniqueness. It preserves the graded distance by its
definition using translations. Consequently the terms \(\Delta_i\) of
\eqref{loss252} (Section~\ref{mean252}) all have the same value
\[
 \Delta_{m,N}=d(Z_{m,N},z_i)^2-
 d_{\widehat\Xi}(Z_{m,N},z_i)^2\qquad (i\in J).
\]
Equations \eqref{loss252} and \eqref{row253} give
\[
 \|Z_{m,N}\|^2+r_{m,N}^2+\Delta_{m,N}
 \le\|\bar b\|^2=\|\zeta\|^2+C_1/N .
\]
For every weakly supported \(v\) on the first
pair, \eqref{omit254} and contraction give
\[
 d_\Xi(v,\zeta)
 \le d(v,Z_{m,N})+r_{m,N}+d(\bar b,\zeta)
 =d(v,Z_{m,N})+r_{m,N}+\sqrt{C_1/N}.
\]
This proves \eqref{dig72} with the same error
in both inequalities. Retaining the nonnegative
term in the proof of \eqref{conv72} gives
\[
 d(\mathcal R Z_{m,N},Z)^2+r_{m,N}^2+\Delta_{m,N}
 \le C_1/N .
\]
In particular the limit
in Section \ref{cut72} satisfies
\(\Phi\sim_\Xi\zeta\), and \eqref{forward248}
gives \(\Phi\boxplus t\Xi\in\mathcal N\)
for every \(t\ge0\), since \(\zeta\) is a sum
on independent digits.

\subsection{Support and extraction after subtraction}\label{support255}
We extract a single supported coordinate from the limit in
Section~\ref{average254}.

We finish the verification for Section \ref{cut72}
by spelling out the support and cancellation arguments. All changes on finitely many
\(R\)-coordinates are applied first to the finite
barycenters. This avoids assuming that a weakly
supported limit depends only on the values of the
supporting tuple.

\paragraph*{\normalfont\itshape Moving the equality condition.}
We transport the equality obtained in Section~\ref{average254} to the
coordinates supporting the extracted flag.

For a finite list of positions \(D\) with equal positive
weight \(b_1\), the fresh translation in the
equality condition is \(b_1 T(Y_D)\). Thus the
condition depends only on the span over \(R\)
of the blocks indexed by \(D\). Indeed two systems
of generators of the same span determine each
other's tuples, so give the same entropy partition.

The upper bound uses the rank, which here equals
the number of blocks of either basis. A change
of basis carries an equality condition to that
for the moved blocks by making the same change on
the fresh variables. This conjugates the simultaneous
shear to itself and fixes \(V_d\) as soon as \(d\)
contains the change.

Two conditions in the same
basis add on the fresh bands. The resulting
preservation of sums and distances passes to
limits by contraction, since each comparison of
finitely many approximants can be made for all
sufficiently large \(d\).

Let the fresh pair be \(B_i=(B_{i0},B_{i1})\).
The two lists \((A_*+B_i,B_i)\) and \((A_*,B_i)\)
span the same four positions. The moved copy
\(\widetilde\Phi_i\) of Section \ref{cut72} uses
\(A_*\) as complement, but its positive weight
condition uses only the blocks \(A_*+B_i\). Thus
its condition can be added to that of \(\Phi_i\)
in the first list. In the second list use
\(\Phi,\Phi_i\). In either grading the old part is
\[
 b_1\mathop{\boxplus}_{L\in\{A_0,A_1,B_{i0},B_{i1}\}}
         U'_L
\]
by the self-shear and preservation of sums.
Writing \(d,d'\) for the reductions of the blocks
\(A_0,B_{i0}\), the other parts are equal since
\[
 F_\psi(d+d')\boxplus F_\psi(d')
 =F_\psi(d)\boxplus F_\psi(d').
\]
Regroup in each basis on the old opposite pairs
of Section \ref{split239}. Isometry on the common
four-position condition proves the identity of the two
sums in Section \ref{cut72}.

\paragraph*{\normalfont\itshape Cancellation with weak support.}
Equation \eqref{forward248} applied in Section
\ref{average254} gives \(\Phi\in\mathcal N\).

Write \(I_0,I_i\) for the original and fresh
coordinate blocks. The limit lies in \(C_{I_0}\)
since any permutation supported off \(I_0\)
fixes every term sufficiently far along the sequence,
and the shifted averages have the same limit.
Thus \(\Phi_i\in C_{I_i}\cap\mathcal N\).
For a local permutation \(\tau\) fixing \(A_*\),
choose \(I_i\) disjoint from its support \(K\).

In the variables \((S,D,R)=(A_*+B_i,A_*,R)\)
with \(R\) all remaining coordinates, the action
is \((S,D,R)\mapsto(S,D,\tau_D(R))\).
It is independent of \(S\) since the original
action does not involve \(B_i\). Hence it fixes
\(\widetilde\Phi_i\), and also \(\Phi_i\)
in the original basis. Applying it to the sum
identity gives
\[
 (\tau\Phi)\boxplus\Phi_i=\Phi\boxplus\Phi_i .
\]
Both first terms belong to \(C_{I_0\cup K}\).
By \eqref{off196}, \(\Phi_i\) is orthogonal
to this entire cone, so translation by \(\Phi_i\)
on it is isometric by Section \ref{forget11}.
This proves \(\tau\Phi=\Phi\). We have obtained
\(\Phi\in C_{A_*}\cap\mathcal N\), and hence
\eqref{orthcore11} by matching independent tuples.

\paragraph*{\normalfont\itshape Orthogonality in the final projection.}
The opposite used in \(L_{\theta_1}u\) can be taken on the original block
before a change of complementary variable. The flag \(u\) is in \(\mathcal
N\) by \eqref{six254} (Section~\ref{average254}) and splits at the block
entropy pair by tuple support.

Adding \(\theta_1 T_{I_0}^-\) preserves membership
in \(\mathcal N\), since invariant tests split
there and the translation pairs to zero.
Together with \(\Phi=L_{\theta_1}u\) proved by
the projection comparison of Section \ref{cut72},
this verifies both orthogonality requirements
in \eqref{split58}. In particular with a fresh
position \(A_2\) we have
\[
 L_{\theta_1}(u\boxplus3l_1T(A_2))
 =\Phi\boxplus b_1T(A_2)
\]
since \(P_*(b_1T(A_2))=0\) and the entropy
subtraction on this position is translation by
\(-\theta_1\) times its entropy weight. This
justifies applying the projection to the shear.

In \eqref{extract72} take a test \(p_*\in C_*\).
It pairs to zero with \(b_1 U(A_1)\), and
superadditivity gives
\[
 \langle q(A_0),p_*\rangle\le
 \langle\Phi,p_*\rangle\le0.
\]
Thus \(q(A_0)\in\mathcal N\) before using its
digit assertion. For the latter, \(b_1U(A_1)\)
and its split digit representative both remain
in \(\mathcal N\) after addition of
\(t\Xi_n(A_1)\), by \eqref{forward248} with
\(n=j+1\). Apply \eqref{regroup248} to \eqref{extract72}
with \(x=q(A_0),\ x'=t\Xi_n(A_0)\),
\(y=b_1U(A_1),\ y'=t\Xi_n(A_1)\).
This uses \(y\boxplus y'\in\mathcal N\) and leaves
the digit assertion for \(x\) to be proved. The digit counterpart has the
same regrouping by independent digits.
Projection onto \(A_0\) therefore gives
\[
 d(q(A_0)\boxplus t\Xi_n(A_0),
 D(b_1,\psi;A_0)\boxplus t\Xi_n(A_0))
 \le d(\Phi\boxplus t\Xi,\zeta\boxplus t\Xi).
\]
Letting \(t\to\infty\) proves the required digit
condition. All other cancellations in
\eqref{swap72}--\eqref{extract72} use the old
independent summand, which belongs to \(\mathcal N\)
by the same argument. This completes the support
and digit steps in the proof of \eqref{triangle64}.

\part{Completion of the proof}\label{partconclusion}

\section{Interval estimates and simultaneous choice of primes}\label{topic65}
We combine the arithmetic model of Section~\ref{complete194} with the
residue identities of Section~\ref{support255}. The interval estimates give
representatives for which both prime choices have the required uniformity.

\subsection{Order of the interval construction}\label{assemble256}
In this subsection we put the interval constructions of Sections~\ref{rec50}
and~\ref{cut72} in the order required by Section~\ref{liftsec11}.

Throughout the induction assume \(p\ge7\) as in
Section~\ref{comp236}. This implies \(p\ge3\) whenever we
apply Section~\ref{carry248}. There are two
uses of the weight function construction. In the first use
the system consists of single-letter entropies and
their hyperplanes. The proof through Section
\ref{rep235} uses independent powers of the
residue system to determine the measure.

In the
second use the lines are increments from \(U\)
to \(W\) in an auxiliary grading. Here the
measure follows from the first one by Section
\ref{measure250}. In particular no replication of
the auxiliary grading is assumed.

\paragraph*{\normalfont\itshape Induction at a fixed interval.}
At length zero use the zero assignment on the trivial group. Its digit sum
and entropy vanish. The shear of the zero assignment by any other assignment
is automatic. Now assume at length \(j\) equivariance, membership in
\(\mathcal N\), unit invariance, self-shear, \eqref{oneint11}
(Section~\ref{sub46part1}), \(G\preceq T\) and \(G^\uparrow\preceq\mathcal E
G\).

Take \(U=G^\uparrow,W=\mathcal E G\). The norm,
pairing and complement calculations in Sections
\ref{sat67} and \ref{comp236} use only these
hypotheses. In particular the extension of the
digit comparison for \(G\) uses the lower \(j\)
digits for \(U\), and the upper \(j\) digits for
\(W\).

Write \(e_{<j}=(e_0,\ldots,e_{j-1})\) and
\(e_{>0}=(e_1,\ldots,e_j)\). By \eqref{digitweight11},
\begin{align*}
 \Xi_{j+1}&=\Xi_j(e_{<j})\boxplus T(e_{<j})\\
 &=jT(e_0)\boxplus\Xi_j(e_{>0}).
\end{align*}
For \(U\) use the total entropy on the lower tuple as in
Section~\ref{profcont11}. For \(W\) the additional grading
acts on the independent low digit. The respective digit weights are
\[
 \mathbf1_{\{i<j\}}\mathbf1_I,\qquad
 \mathbf1_{\{i=0\}}+\mathbf1_{\{1\le i\le j\}}\mathbf1_I .
\]
At \(j=0\) the empty tuple contributes zero. Neither comparison
uses the flag to be constructed at length \(j+1\).

Construct \(F(S)\) as in Section \ref{sat67}.
Sections \ref{comp236}--\ref{split239} give the
line system. Apply the general construction of
Sections \ref{plane199}--\ref{descend233} inside
the generated system with that action. Equations
\eqref{many246} and \eqref{energy246} hold there before the
measure is identified. For \eqref{outside68} work in the
ambient grading. Indeed the inclusion preserves the finite
coefficient operations of Section~\ref{fiber11}, hence also
interpolation by approximation on bounded meshes. The line
identities thus persist there, and Section~\ref{split239}
verifies the hypotheses of Lemma~\ref{junction:separate}
for the outside flags. These flags need not lie in the
generated system.

The two assignments
\(cW,cU\) have the requisite digit conditions for
\eqref{bound249} by the preceding paragraph.
They use only the constant weight function in the
auxiliary calculation, so Section \ref{measure250}
now gives the measure. This proves the hypotheses
for part 1 of Section \ref{lift64}. For any
subsequent lift, \eqref{forward248} at \(t=0\)
also gives membership in \(\mathcal N\).

For part 2, the digit replacement of Section
\ref{cap71} is \eqref{carry248eq} for the two
blocks \(A+B_i,B_i\) with weight functions \(c,\beta_h\)
at digit \(h\), the other blocks having zero
weight function. The distance reduction there is
\eqref{omit254}, valid also with one original position.

The positivity in its lower bound is
\eqref{positive238}. Here the recursive averages
of Section \ref{cap71} suffice, since the estimate
tests their pairings against one fixed flag.
For part 3 use \eqref{six254} of Proposition~\ref{res:six254},
Sections \ref{signed251}--\ref{support255} and
the projection argument in Section \ref{cut72}.
The input weight functions for this part need only be
\(l_1\mathbf1_S\); the bound by \(r\) and support
inside \(I\) for \eqref{cap64} are imposed when
the latter is used.

In particular choose \(x=lW,\ S=[1,p),\ J_1=I\). The triangular output is a lift at
\((b,f_I)\). Since \(0\le f_I\le b\) and
\(f_I=0\) off \(I\), its multiple by \(m\ge1\)
satisfies the hypotheses of part 2 with \(c=l\).
Equations \eqref{tail64} and \eqref{limit64}
give the next assignment \(G_1\).

Its lift
condition includes \(G_1\preceq T\), and the
digit entries are all \(\mathbf1_I\). The order
and \(p\)-shear in part 1 give \eqref{lenint11}
and \eqref{pint11}. Finally \(G_1\preceq W\)
by the parameter order. Reducing this comparison
from length \(j+2\) and using \eqref{carry63}
on \(U\preceq G_1\) gives
\[
 G_1^\uparrow\preceq W^\uparrow
 =\mathcal E U\preceq\mathcal E G_1 .
\]
This restores all hypotheses. The comparisons
between intervals in Section \ref{nested65}
can now be made after the separate inductions.
In particular the complement used in the step
was the explicit high-digit sum \(H\), so neither
\eqref{subint11} nor completion of interval sums
is required in the induction.

\subsubsection{The exact residue system}\label{sub256part2}
We fix the residue system of Section~\ref{complete194} before choosing the
intervals of Section~\ref{liftsec11}.

\begin{lemma}\label{exact256}
In the residue system of Lemma~\ref{family194}, let \(p\ge7\) be prime and
\[
 \varnothing\ne U=\bigsqcup_{\nu=1}^r(a_\nu,b_\nu)\subseteq(2,p/2),
 \qquad \gamma(u)=u\mathbf1_U(u).
\]
At every finite depth \(n\), the flags \(\mathcal G_p\) of
Section~\ref{array11} have the Gaussian laws and simultaneous blocks
of Section~\ref{gausssplit11} with
\[
 \sigma^2=\int_U u\,du=\tfrac12\sum_{\nu=1}^r(b_\nu^2-a_\nu^2).
\]
For every block the two identities \eqref{baseproj11}
and \eqref{fiberproj11} hold for every ordered pair of
distinct basis positions. The same assertions hold in
the system generated by the residue steps.
\end{lemma}
\begin{proof}
First use the system generated by the residue steps.
The one-digit entropy pairs and \eqref{prodstep11}
come from Sections \ref{off195}--\ref{opp197}.
Sections \ref{single234} and \ref{rep235} give the
weight functions and the identical joint laws in \eqref{repdigit11}.
Thus Section \ref{stein11} first identifies the measure
as \(du/u\), then gives the Gaussian law for positive
linear combinations on a finite tuple of independent digits.
This part uses only the original digit system.

The preceding interval induction gives \eqref{oneint11},
\eqref{lenint11}, \eqref{pint11} and \eqref{subint11}.
Apply Section \ref{profcont11} with this measure.
For \(a_{\alpha j}\ge0\) the weight on digit \(0\le i<n\) of coordinate
\(\alpha\) is
\[
 \sum_{j\ge i}a_{\alpha j}\gamma=b_{\alpha i}\gamma,
 \qquad b_{\alpha i}:=\sum_{j\ge i}a_{\alpha j}.
\]
Indeed \(i\) occurs precisely for \(j+1>i\). Within each coordinate,
\eqref{digitlift11} and equality in \eqref{grampull11} give the
comparison for the whole sum. At each addition superadditivity
gives the sum of the digit pairings as a lower bound and
\eqref{grampull11} gives the same upper bound.
For distinct coordinates the blocks are independent, so the
comparisons combine by \eqref{carry248eq} with the identity matrix.
By \eqref{gradedlim11} the sum has the law of its digit representative.
Since \(\sum_{i=0}^{n-1}\mathbf1_{\{i\le j\}}\mathbf1_{\{i\le k\}}
=1+\min(j,k)\), its variance is
\[
 \sigma^2\sum_{\alpha,i} b_{\alpha i}^2
 =\sigma^2\sum_{\alpha,j,k}
       (1+\min(j,k))a_{\alpha j}a_{\alpha k}.
\]
This includes the zero array. Polarization on a common
tuple gives the Gram rule. For the unit and \(p\)-shears
use \eqref{shearone11} before grouping the lengths.
Consequently Sections \ref{finmod11} and \ref{cof11}
give \eqref{modZ11}, including the opposites and the
Gaussian law for the diagonal modules containing a tail.

For a block of length \(m+1\), take its two coordinates
as \(E,F\) in Section \ref{generic11}. In each interval
of the subdivision there, the \(G_1\) of Section
\ref{output70} is the flag at length \(m+1\), and the
\(U\) of that calculation is the flag at length \(m\)
pulled back by reduction.

Thus the two triples there
are exactly \(q(\alpha),q'(\alpha)\) for the left endpoint
times the interval indicator. Section \ref{output70} gives
\eqref{tinyproj11} and \eqref{tinyerr11}. The latter
is at the node \(1\), while the former holds off all three
nodes. Section \ref{generic11} passes first to the generic
pairing, then to the node, giving the two asserted
identities.

For \(m=0\) the shorter flag is zero, as in
the start of the induction.

Finally use the disjoint coordinate lists and simultaneous
matching of Section \ref{equiv11}. For any prescribed
uniform tuple the one permutation there carries every
shorter line to its reduction, for every slope. Each
block action is on its own generated space. The inclusions
preserve dimensions, coefficient equations and their
limits, hence the two identities.

For different blocks,
both members of any coordinate opposite pair have zero
pairings with both members in the other block. By
\eqref{opp11} each cut projection preserves the two
complementary spaces of the other cut, so the projections
commute. These statements persist on composing the
inclusions with the inclusion into the full residue space.
\end{proof}

\paragraph*{\normalfont\itshape Common hypotheses for the two inductions on size.}
We identify the parameters held fixed during both inductions of
Section~\ref{rec50}.

\begin{lemma}\label{single256}
Take \(n=d\) and the parameters of Sections~\ref{liftsec11}
and~\ref{rec50}. For each \(z\in\mathcal S\), interval \(I_i\) and
\(0\le j<d\), there exist a finite centered admissible rational flag
\(Y_{zij}\) and an exceptional set \(\mathcal E_{zij}\subseteq\mathcal P_0\)
such that
\begin{align*}
 \operatorname{radius}(Y_{zij})&\le t+1,\qquad
 |\mathcal E_{zij}|\le t^{-5}|\mathcal P_0|,\\
 \mathcal D(Y_{zij})&\le(1+3/\sqrt t)(j+1)L_i h z+J .
\end{align*}
For every \(p\in\mathcal P_0\setminus\mathcal E_{zij}\) and every
\(E\) uniform modulo \(p^d\),
\[
 \Pr(E\ne F_z\bmod p^d)\le J^{-4}
 \quad\Longrightarrow\quad
 d(\overline{Y_{zij}}_p,G_{j+1}^{\mathbf1_{I_i}}(E))\le t^{-5}.
\]
The residue flag in this assertion belongs to the system
used for the exact arrays of Section \ref{array11}.
\end{lemma}
\begin{proof}
Use Lemma \ref{family194} and the degree of Section
\ref{degcons11}. The integral interpolation calculations
use only finite matrix equations on admissible steps.
For a reduction comparison, work in the full residue
space. The closed system generated by the residue flags
has the same operations there, since the equations use
scalar matrices, sums and intersections, followed by
limits in dimension or in flag distance.

Let \(P\) be projection onto the smaller system, \(Px=x\), and
let \(y\) be a nearest fixed point to \(x\). For every stabilizing
permutation \(g\),
\[
 gPy=Pgy=Py,\qquad d(x,Py)=d(Px,Py)\le d(x,y).
\]
Uniqueness gives \(Py=y\), as required in Section~\ref{avg52}.

Fix a prime for the moment. Construct the intervals of widths
\(\eta,\eta'\) separately from the same one-digit family.
For the narrower interval use \(G=G_j,\ x=\ell G_{j+1}\)
and subtract with the wider endpoints. The weight function inequality
\(C\mathbf1_I f_{I'}\ge\ell\mathbf1_I\) gives \eqref{minus59}.
For the wider interval take \(G=G'_k,\ x=\ell\mathcal E G'_k\).

By \eqref{cap64} the weight function after multiplication by \(C\)
and projection is \(\min(\ell,C f_{I'})\le\ell\mathbf1_{I'}\).
This gives \eqref{upperbase63}. Equations \eqref{J63}
and \eqref{K63} extend it to \eqref{plus59}. In both cases
\eqref{outside68} separates arbitrary independent inputs
before subtraction and Section \ref{support255} supplies
both orthogonality conditions for \eqref{split58}. Thus
\eqref{comparison58} applies even when the independent
assignments have a nonzero fixed part.

For the initial case, \eqref{two70} and the integral in
Section \ref{output70} give \eqref{elementarypair11} and
\eqref{outside68} gives \eqref{line61}. At each step of
the sampling argument the choice minimizing
the bound in \eqref{sample60eq} of Proposition~\ref{res:sample60eq} is made in the rational
space. For the accepted set of nodes the removal in
Section \ref{sample60} is uniform in the evaluation integer.

In particular one may choose the pair \(s,s+p\) separately
at every retained prime in \eqref{period60}. The decision
to replace the flag, namely \(\Psi_i>v_*^2\), is independent
of the prime. Hence \eqref{end61} and Section \ref{initial62}
supply \(\mathcal B_{0,j}\) with a common rational
representative for each requested variable.

Now use
Section \ref{triple59} successively in \(k\), and Section
\ref{sand55} on the diagonal. This yields \eqref{start50}.

For the other induction the same \eqref{elementarypair11}
is used at the ordinary point \(\bar Q\) in Section
\ref{line53}, after removing divisors of \(\prod_v(Q-v)\).
The height estimate needed for these nodes is
\eqref{height54eq}. Its proof assigns a prime dividing
several \(Q-v\) to just one maximizing node, so that
the index increment \eqref{gain54} is counted only once.

This and \eqref{node54} yield \eqref{line52}, hence
\eqref{step50}. The two size inductions in Lemma
\ref{sizeprop50} now give \eqref{budget50}. At length
\(j+1\) its error and height remainder are bounded by
\[
 (5B^{j+1}-4)t^{-5}/\sqrt t\le t^{-5},\qquad
 (2B^{j+1}-1)\ell^{256}\le J .
\]
The canonical \(F_z\) has discrepancy zero, so this proves
the assertion, with the universal quantifier on \(E\)
inside the good-prime condition.
\end{proof}

\subsection{The same two primes for all comparisons}\label{common257}
We make the two prime choices of Section~\ref{select11} for the common
family constructed in Section~\ref{assemble256}.

We check the order of choices.
This step matters even with the individual estimates
in hand. The point used for the local degree must
be chosen before the coefficients of the relations,
whereas the simultaneous dimension estimate is
needed only after those coefficients are specified.

\paragraph*{\normalfont\itshape Data independent of the centers.}
Fix the initial data of Proposition \ref{rat} (Section~\ref{prsec}).

Use one position
for every allowed relation, padding by zero if needed.
The retained positions, the two degrees, the vector
depths and their bounds are fixed at this stage.
The arrays needed for all expanded atoms are among
\[
 (\mathbf e_\beta,\mathbf e_\beta),\quad
 (0,\mathbf e_\beta),\quad(0,\mathbf1),\quad
 (\mathbf1_T,0),\quad (0,\widetilde\omega_i)
\]
with \(T=T_*,T_1,T_2,\{U_{if}\}\), expanded over
the levels. This finite list suffices for (R).
The arbitrary nonempty subsets \(T\subseteq T_i\) in (U) enter
only in the exact residue evaluation after \(p\) has been chosen.
In particular neither the grid values
nor the lifts of the active centers enter an array.
A center changes only the shear. The number of
possible thresholds does not enter the choice
of the representatives, since \eqref{level11}
uses the same \(x_a\) for every threshold of
array \(a\). The depth-one coordinates have only
level zero.

Use \(m=(P_*+1)\Delta^2,\ Q_0=100m^3\) and
\(t=J^{1/\lambda}\), with the threshold \(\Delta\)
of Section \ref{comparison}. The \(L,R_0,K,\kappa,
\kappa'\) of Section \ref{liftsec11} are determined
before either prime. In particular
\[
 m\le R_0/\sqrt3\le \sigma=\sqrt{\kappa'}
 \le R_0,\qquad N_0=\nu\sigma,\qquad N_*=(1-e)N_0 .
\]
For every prime \(p\) in \(\mathcal P_0\),
\(2<L/2<L\le R_0<p/2\). Thus the interval
induction of Section \ref{assemble256} and the
completion of Section \ref{profcont11} apply to
every \(I_i\) in Section \ref{liftsec11}.
The residue construction takes place inside
the generated subsystem of Section \ref{off195}.
For reduction estimates use its inclusion into
the full residue system of Section \ref{field193}.

In particular grading and the approximation
estimates compare elements of a common metric
space. For a finite group preserving this subsystem,
projection of one of its flags to the fixed set
is the same in both spaces. Indeed the projection
onto the subsystem commutes with the group, so
projects the ambient minimizer to another fixed
point no farther from the flag.

Uniqueness gives
the assertion. Exhaustion as in Section \ref{avg52}
applies to stabilizers as well.

In the rational system the equations
\eqref{bridge191eq} supply the saturated images,
kernels and products required in Section
\ref{degcons11}. For example, for an arbitrary
integer matrix \(g\) the graph on \(S\) is
admissible, with integral graph on \(S_l\)
by the kernel identity. Projection onto the
output has defect \(D(g,S)\).

Thus finiteness
for projections there gives finiteness for all
the matrix covectors used in the separation argument.
Use a single invariant degree on the resulting
admissible objects. At every prime the quotient
comparison in Section \ref{red192} gives
\eqref{redlaw11}, and scalar extension preserves
it by Section \ref{field193}.

Thus the rational
choices for different intervals and systems of vectors use
the same degree and the same reduction at each
prime.

For each size and each \(i,j\) take the representative
of Lemma \ref{single256} at length \(j+1\) for the
canonical interval variable. The proof uses
\eqref{start50} from the short interval comparison
and \eqref{step50} from the long interval comparison,
with the following identifications. In Section~\ref{plane68},
the outside separation \eqref{outside68} applied after
\eqref{interp68} gives \eqref{line61} by injectivity on the
common equality cone. The two endpoint differences in
Section~\ref{lift64} are at least \(\ell/C\), giving
\eqref{minus59}. For the upper comparison \eqref{limit64}
gives \eqref{upperbase63} at \(m=C\), and the removal of
digits in Section~\ref{digit63} gives \eqref{plus59}.
Section~\ref{assemble256} verifies the lift hypotheses before
passing from \(j\) to \(j+1\).

The exceptional
sets are removed for these canonical choices only.
Indeed if a finite permutation sends one variable
to another, applying its inverse to any proposed
uniform input preserves the disagreement probability.
Reduction and the target assignments intertwine
the permutation. Hence no additional union over
the transported inputs is needed. Since
\[
 |\mathcal S|Kd\,t^{-5}\le 2d|\mathcal S|t^{-3}
 \le 1/50,
\]
the remaining \(\mathcal P\) satisfies \eqref{supply11}.
The rounded sums giving \eqref{short11} may still
have individual exceptions in \(\mathcal P\).
These are included in the estimates for the system of vectors.

Choose \(q\) by Section \ref{frames11}, using the
adjacent translations of \(w_+\), the two degree
comparisons and exclusion of divisors of \(M'\).
The excluded number is at most
\((Q_0^{15}+2)J^6+2Q_0J<Q_0^{60}J^6\).
This fixes \(k_l,\Lambda,\xi_{\omega_i}\) of that
section, with \(q\nmid M'\) and \(q\le2J^{10}\).
All the data used so far are independent of the
numerators and denominators chosen after \(q\).

\paragraph*{\normalfont\itshape Admissibility of the two rules.}
We check the two admissibility conditions of Section~\ref{select11} for the
same choice of primes.

We verify the simultaneous size and threshold conditions. Take the small points
to be the origin and both grids. Take the family order
threshold to be \(\theta\), the order at the active
target to be \(b_i\), and the list of triples in family
\(i\) to be \((U_{if},G_{if},L_i)\) for retained \(f\).

The small points are indices, so coincident values of
different indices cause no restriction. Write \(s_0\)
for the number of atoms before expansion. With
\(G=1+(B_0+1)^{D_0}\), Section \ref{select11} gives
\[
 s_0(K_1)+s_0(K_2)
 \le 2+u\big((u+2)(G+3)+1\big)
 \le 20u^{20dA+2}<P_* .
\]
This counts each occurrence of \(K_1\) inside \(K_2\).
There are at most \(7A\le P_*\) vectors, each of depth
in \([1,d]\), and the last vector gives a nonempty
index set. We have
\[
 2/P_*\le\tau^*_l\le1,\qquad
 0\le\omega_{il}\le1,\qquad \omega_{i,0_*}=1 .
\]
Indeed \(\widehat\tau_l\le
\max(2/P_*,1/4+\epsilon/u+1/P_*)\le1\).
Also \(0\le\Gamma_i\le a_i u^2/4\) by \eqref{margin},
and \(0\le G_{if}\le u a_i\) on depth-one positions.
Every order set is nonempty, since \(T_i,T_*\)
contain \(0_*\) and the other sets are singletons.
All order thresholds before transformation belong to
\([2e,P_*]\), by \(12e\le\theta\) and
\(5e\le b_i\le7e\).

In particular each target has
\(b_i\ge3e\) for the lower comparison. Only small
points occur in the order atoms of \(K_i\), as follows
recursively from the formula for \(L_i\). This verifies
the two rules together before changing thresholds.
After \(D_e\), the order at the origin on \(U_{if}\)
exceeds the order in \(D_{if}\) by \((1-e)G_{if}\).
The degree threshold becomes \((1-e)\Gamma_i+e\).
These give precisely the two coefficients in (R).

\paragraph*{\normalfont\itshape The arithmetic evaluations.}
Now take the rational data. For each named center
use \(Z_{vl}=Y_{vl}q^{k_l-D_{vl}}\) of Section
\ref{select11}.

For relation positions at the active
points take zero, since the relations vanish
over the rationals. For an inactive copy take
zero as well. Use the same selected level
\(l(a,\alpha)\) of \eqref{level11} whenever an
array and threshold are repeated. Evaluate each
expanded atom by \(g_{Z_v}x_a(l(a,\alpha))\).

In particular for the common bounding atoms use
the original system of vectors at zero. Evaluate all joins
and meets in the rational lattice, with the degree
and integral objects just fixed.

For clarity the two uses of an exceptional prime
estimate in this calculation are different.
The bounds \eqref{frameupper11}, \eqref{framelower11}
and \eqref{distcompare11} prove inequalities about
the rational objects or the point at \(q\).
Any auxiliary good prime in such a proof can
be discarded after the inequality is obtained.

For example, the comparison of the two moved
steps with the same shear in \eqref{smalldiff11}
is a rational dimension bound. The same applies
to the comparison with \(X_0,X_{-s}\) in Section
\ref{nodes11}. For that application
\(s=w_{if}q^{k_l-e_{l_{if}}}\) is positive,
\(s\le \exp(3J)\), and \(w_{if}\mid s\).

The interlacing estimate of Section \ref{pairinterval11}
gives \eqref{resp11} for the unit entry at level zero.
Thus Section \ref{interp11} supplies the representatives
for the divisibility estimate, giving
\(\lambda_f(Y_f,Y'_f)\le\delta\).
There is no need to use the eventual residue prime
for these intermediate representatives.

The marking in Section \ref{arithtransfer} is
consistent because \(K_i\) contains only degree
conditions and orders at the origin and the integer
grid, recursively including earlier such conditions.
It has no active order atom. Thus its marked lower
estimates use the small-center action of Section
\ref{frames11}.

For \(S_i,D_{if}\) use the matching
action, and for the common bounding atoms the
zero-center estimates for \(s\le t\) in Section
\ref{rep11}, where \(s,t\) denote arrays.
The choice of \(\xi_{\omega_i}\) is valid since
every position with different vector bound and degree
is zero at the active center.

Consequently
\eqref{psibounds}, \eqref{psijoin} and
\eqref{cost11} use the same arithmetic evaluation.
Equation \eqref{divsum11} then gives
\eqref{globalarith} for each family.

\paragraph*{\normalfont\itshape The simultaneous residue evaluation.}
In contrast, for \eqref{arithdim} take the union
over the full list in Section \ref{arithtransfer}.

By Section \ref{select11} its total expanded size
is at most \(w=35m^3\le Q_0\). With the atom
bound of Section \ref{rep11}, Lemma \ref{combine11}
therefore discards at most \(4Q_0J^6\) primes.
Also exclude \(q\) and the divisors of \(M'\).
The combined number is less than \(Q_0^{60}J^6\).

More precisely, let \(\mathcal L\) be the concatenation
of the two lists of Section \ref{arithtransfer}, and
\(\mathcal E_X\) the exceptional subset for \(X\in\mathcal L\).
By the induction in Section \ref{select11} the complement
from which we choose \(p\) has size at least
\[
 |\mathcal P|-\sum_{X\in\mathcal L}(4s(X)-1)J^6
              -1-\frac{h(M')}{\log 2}
 \ \ge\ |\mathcal P|-4wJ^6-1-2Q_0J>0 .
\]
Here each \(\mathcal E_X\) is fixed before the choice
of a coupling or a lift. Its bound holds simultaneously
for every admissible coupling. The earlier auxiliary
primes do not enter this subtraction. Choose a single
\(p\) in this complement. Then
\[
 p\nmid qM',\qquad
 7\le J^{10}\le p\le 2J^{10},\qquad
 p\ge R_0^3\ge\sigma^3,\qquad p>P_* .
\]
Choose one jointly uniform coupling \(E\) of
Section \ref{select11} and put
\(\widetilde E=A_0(E)\) as in \eqref{lift11}.
This choice is common to both families and all centers.
For any permitted lift of the rational tuple, the
grid, active and zero centers have representatives
\(z'_v\) satisfying
\[
 z'_{vl}q^{k_l}\equiv Z_{vl}\pmod{p^d},
 \qquad U_{z'_v}\widetilde E=A_{Z_v}(E).
\]
For the active relations the congruence follows
by evaluating after clearing the unit denominators.
Only the reduction to the indicated depth matters.
Indeed, for every \(v,l\), the conditions
\(D_{vl}\le k_l\) and \(p\nmid q\) give
\[
 q^{D_{vl}}z'_{vl}\equiv Y_{vl}\pmod {p^d}
 \ \Longleftrightarrow\
 q^{k_l}z'_{vl}\equiv Z_{vl}\pmod {p^d}.
\]
Consequently the first position of the transformed pair is
\(E_{\beta,0}+Z_{vl}E_{\beta,1}\) modulo \(p^d\)
and the second is \(q^{k_l}E_{\beta,1}\). Both are
independent of the representatives. Reducing this
identity to any shorter depth preserves it. This
explains why no union over integer lifts is necessary.

Evaluate the atoms by the exact flags
\(\mathcal G_p(U_{z'_v}\widetilde E,a)(\sigma\alpha)\)
of Section \ref{array11}. These are precisely the
atoms of Section \ref{grade11}. Every expression
of size \(s\) on the comparison list has dimension
error at most \(5sQ_0^{-4}+(s-1)Q_0^{-60}\le s\delta\).
Section \ref{arithtransfer} now yields (R) for the
relative dimension of this exact evaluation. Its
definition uses no mark. In particular the \(r\)
to be tested in (U) and (L) is fixed at this stage.

\section{Matching the graded comparison with the arithmetic one}\label{common258}
In this section we identify the graded and arithmetic comparisons of
Section~\ref{comparison} at the same scale and deduce Theorem~\ref{main}.

We use the system of vectors of
Section \ref{common257}. For \(\beta=(l,h_\beta)\)
let \(n_\beta=h_\beta+1\), and write
\(\gamma(u)=u\mathbf1_{\bigcup_i I_i}(u)\).
For integer \(v_l\), the two individual flags at
this index in the exact atom are
\[
 G_{n_\beta}^\gamma(\widetilde E_{\beta,0}
                   +v_l\widetilde E_{\beta,1}),\qquad
 G_{n_\beta}^\gamma(\widetilde E_{\beta,1}).
\]
Both arguments are read modulo \(p^{n_\beta}\).
In particular multiplication by \(q^{k_l}\)
in the second position of \(\widetilde E\) has already
been made. It must not be made again in the
coefficient action.

\subsection{The dimension function}\label{sub258part1}
Apply Lemma \ref{exact256} (Section~\ref{sub256part2}) with \(n=d\) and
\(U=\bigcup_i I_i\).

Take the block of Section
\ref{equiv11} at each length \(n_\beta\) for this one weight function. Match the
joint first pairs to the reductions of \(\widetilde E\)
by one permutation. This is possible because the
joint reduction of the uniform tuple remains
uniform on the product of the shorter groups.

The matching works at all slopes: each linear
combination is a function of the two matched
coordinates. Thus the two flags above are
\(Z(R(e_0+v_l e_1))\) and \(Z(Re_1)\) in the
respective block, with \(R=\mathbb Z/p^{n_\beta}\).
Their scale is fixed by
\[
 \|\gamma\|_\mu^2=\sum_i\int_{L_i}^{U_i}u\,du
 =\kappa'=\sigma^2 .
\]
It is this scale that enters \eqref{modZ11}.
The step approximation in Section \ref{select11}
has already accounted for the difference between
\(\gamma\) and \(\sum_i L_i\mathbf1_{I_i}\).

The identification of the marginal laws comes
from Sections \ref{profcont11} and \ref{stein11},
using the common weight function on all occupied positions.
The coordinate opposites of Section \ref{cof11}
give the commuting projections of Section
\ref{gausssplit11}. Thus \eqref{cellid11} holds
on these same flags. In particular the threshold
of \(B_\beta(A_0+\epsilon_0\nu)\) is
\(A'+D\), and that of \([0,0,\mathbf1;\nu]\)
is \(N_0\).

The first evaluations of \(M,V\)
are therefore those in Section \ref{grade11}.
On any formal expression \(E\) denote this
evaluation by \(L(E)\), extending from the two
types of atoms by reversal of sum and intersection.
Put
\[
 r(E,E')=d_0(L(E))-d_0(L(E)\wedge L(E')).
\]
All these subobjects lie between \(V\) and \(M\).
The inclusion of the generated system preserves
every finite meet and join. Hence this is precisely
the function in (R), including on compound
expressions with repeated atoms.

\subsection{The action on this system of vectors}\label{sub258part2}
For each block, the interval triples used in
Section \ref{generic11} are available by
\eqref{tinyproj11} and \eqref{tinyerr11} of
Section \ref{output70}.

In that argument the
subdivision parameter tends to zero at fixed
\(p\) and fixed original intervals. The centers
of the subintervals lie between their endpoints
in \((2,p/2)\), and Sections \ref{nested65} and
\ref{assemble256} give the flags in the same
single-digit system. Thus the limiting weight function
there is exactly \(\gamma\). This supplies
\eqref{baseproj11} and \eqref{fiberproj11} on
each matched pair. They apply also to any two
coordinate indices of the corresponding infinite
block by permutation.

For clarity the order of the operator constructions
is as follows. Equation \eqref{projective11} gives
the symmetry and the value at the middle node.
Section \ref{binomial11} yields \eqref{perbase11}
and \eqref{baseS11}. The former gives
\eqref{lineper11} by the ideal \((p,X-1)\)
in Section \ref{transfer11}. The latter gives
\eqref{ranktwo11} there by transport.

The
permutation and shear relations of Section
\ref{words11}, including \eqref{shearword11},
are therefore available in Section \ref{ideal11}
to deduce \eqref{blockdef11}. The finitely many
blocks give \eqref{defectact11} and \eqref{rawpoint11}
by Section \ref{reflection11}. In particular their
common loss constant is fixed before the large
exponent \(f\) is chosen.

With this constant choose
\(s\) by \eqref{countpoly11} of Lemma~\ref{res:countpoly11}, then \(f\) in
Section \ref{linearize11}. Neither choice alters
\(p,\sigma,\widetilde E\) or the first evaluation.

On the resulting finite grading the block of
length \(j+1\) contributes to the operator for
\(Z_{lk}\) only for \(k\le j\). The output weight
in vector \(l\) is \(p^{-k}\), irrespective of
\(j\), by Section \ref{ah11}. At a center use
the integer \(v_l\) simultaneously in all blocks
of vector \(l\).

This is precisely the repeated
integer in \eqref{ez11}. Since
\(b(\sigma^2+D+2)<p\), terms of weight at least
\(p\) act by zero. Thus changing a representative
modulo \(p^{n_l}\) in that vector affects neither
the polynomial operator nor the first evaluation.
The same dual generators apply at the two
cutoffs \(N_*\) and \((1+e)N_0\).

\subsection{The two directions of comparison}\label{sub258part3}
We can now use \eqref{movegrade11} (Section~\ref{sub30part2}) to put the
image of the order pieces in the lifted atom.

The residual error of the lift is controlled by
\eqref{lifterror11}. For an expression with \(s\)
atoms the inclusion and loss of Section
\ref{grade11} give
\[
 \mathcal C(E)\le\Lambda L(E),\qquad
 r'(\Lambda L(E),\mathcal C(E))\le 5bs/\sigma .
\]
For (U) the loss occurs only on the single
target atom. Each comparison center contributes
by inclusion into the join, so the number of
centers does not multiply this loss. The
one-atom bound and the relative dimension error
sum to \((18b/5+1)/\sigma\le5b/\sigma\).
For (L) use \eqref{lastgrade11} and
\eqref{Xitail11} for the shift estimate, and
the coefficient maps of Section \ref{ressec}.

The inner box and the losses from the successive
shifts give \(\mathcal B-3b/(2\sigma)\). Here
the comparison with the lifted \(D_e K_i\)
does introduce a factor equal to the number of its atoms, bounded by
\(P_*\). Thus the resulting lower bound is at least
\[
 \mathcal B-\frac{3b}{2\sigma}
 -\frac{5bP_*}{\sigma}-\frac1{4\sigma}
 \ \ge\ \mathcal B-\frac{5b(P_*+1)}{\sigma}.
\]
These are (U) and (L) for the same \(r\).

\subsection{Returning to the length function}\label{sub258part4}
We verify all three parts of Proposition~\ref{length}
(Section~\ref{sub10part1}) for the same scale and the same prime.

\begin{theorem}\label{conclude258}
Proposition~\ref{length} holds with \(N_*\) fixed before the
rational data. For each choice of those data the same prime \(p\)
and uniform system \(\widetilde E\) work for \(i=1,2\) and every
admissible lift \(z\).
\end{theorem}
\begin{proof}
Fix the initial data of Proposition \ref{rat}, with empty
relation positions padded as in Section \ref{common257}.
In the notation of Sections \ref{comparison} and
\ref{liftsec11} take
\[
 \sigma=\left(\sum_{i<K}\frac{U_i^2-L_i^2}{2}\right)^{1/2},
 \qquad N_0=\frac{e\sigma}{2bda},\qquad N_*=(1-e)N_0.
\]
These quantities depend only on the initial data.
Lemmas~\ref{family194} and~\ref{single256} supply the arithmetic
system and representatives for the two choices of Section~\ref{common257}.
First fix \(q\nmid M'\), \(q\le2J^{10}\), independently of the
relation coefficients. Given the rational data, fix \(p,\widetilde E\).

The admissible lifts at the active centers all yield the
same slopes modulo the respective powers of \(p\).
In particular the lattice evaluation \(L\) constructed
above on the named tests is independent of the lift.
By Lemma \ref{exact256} its flag scale is the very same
\(\sigma\). For an arbitrary admissible lift \(z\) put
\[
 \ell_z(A,B)=\Delta
 \big[d_0(L(D_e A))-d_0(L(D_e A)\wedge L(D_e B))\big].
\]
In particular \(\ell_z\) is defined on the full set
of formal tests, even though the arithmetic comparison
used a finite list. Both \(D_e\) and \(L\) are defined
on atoms and commute with substitution of expressions,
with \(L\) interchanging the two lattice operations.
Consequently the modular inequalities in Section
\ref{dualsec} give
\[
 0\le\ell_z(A,B),\qquad
 \ell_z(A,C)\le\ell_z(A,B)+\ell_z(B,C),\qquad
 \ell_z(A,B+C)\le\ell_z(A,B)+\ell_z(A,C).
\]
No choice of a second module enters this definition.

For a nonempty list in part 1 the vanishing premise implies
\(c-b_i\ge2e\). Indeed if \(c-b_i<2e\), the polynomial \(Q=1\) satisfies
\[
 \deg_{\rm wt} Q=0<(1+3e)N_*,\qquad
 \min_{v\in\mathcal C}\nu_{T,v}(Q)=0>(c-b_i-2e)N_*,
 \qquad Q(v_i)=1 .
\]
Put
\(x=(1-e)(c-b_i)-e\) and \(x'=(1-e)b_i-e\).
In particular \(x\ge e(1-2e)>0\). Then
\[
 \begin{aligned}
 (1+3e)N_*-(1+e)N_0&=e(1-3e)N_0\ge0,\\
 xN_0-(c-b_i-2e)N_*&=e(1-2e)N_0\ge0,\\
 x+x'+e&=(1-e)c-e .
 \end{aligned}
\]
Thus the vanishing assumption gives precisely the
implication needed for Lemma \ref{pointid} at the smaller
weight cutoff and the larger order threshold. In (U) the
target parameter is \(x'\), and the join of the center
terms corresponds to the specified intersection. To see
the uniformity in the list and in \(c\), a piece of the
target shifted by a monomial of \(f_v\) has index \(t'\)
satisfying
\[
 w_T(t')-b_T(D-6)
 \le (x+x')N_0+(b-b_T)(D-6)
 \le (x+x'+e)N_0
\]
by \(2bD=eN_0\). Only the inclusion for this center is
used, with no loss charged to its atom. The same action
works for every threshold, and summing these inclusions
requires no further exceptional-prime estimate. Hence
\[
 \ell_z\left(S_i,\bigcap_v T(v,T,c)\right)
 \le 5b\Delta/\sigma\le1/P_* .
\]
For part 2 use the inverse modulo monomials of full weight
\(>2eN_0\) after translation to \(v_i\), as in Section
\ref{comparison}. The representative of the resulting
multiplier has weight at most \(2eN_0<3eN_*\), so the
hypothesis applies even with the strict cutoff. It follows
that \(K_i\) plus the full order space spans the entire
weight space of weight \(<N_*\). This makes the two
annihilators in Section \ref{dualsec} disjoint. Thus (L)
gives \(\ell_z(S_i,K_i)\) at least
\[
 \Delta\mathcal B-5b(P_*+1)\Delta/\sigma
 \ge 2-5b/\Delta\ge1 .
\]
In both applications the auxiliary coefficient maps
can be discarded after the dimension inequality has
been proved. In particular they need not preserve the
arithmetic functions of Section \ref{arithtransfer}.
For part 3 use (R) from Section \ref{common257} for
each \(i=1,2\), and multiply by \(\Delta/(1-e)\).
Writing \(\ell_i(B)=\ell_z(S_i,B)\), this gives
\[
 \left(W_i-\Gamma_i-\frac e{1-e}\right)\ell_i(K_i)
 \le \sum_f d_{if}G_{if}\big(\ell_i(L_i)+\ell_i(D_{if})\big)
       +\frac{1}{(1-e)(P_*+1)\Delta}.
\]
Use \(e/(1-e)\le2e\), \(\ell_i(K_i)\ge0\) and
\((1-e)\Delta\ge1\). Finally
\[
 P_*\le N_*=(1-e)\nu\sigma\le\sigma,\qquad
 N_*^3\le p,\qquad p\nmid qM' .
\]
Thus Lemma~\ref{local:comparison} gives all clauses of
Proposition \ref{length} with a common \(p,N_*\) for every
lift. This is the order of quantifiers.
\end{proof}

\begin{proof}[Conclusion of Theorem \ref{main}]
Apply Theorem~\ref{conclude258} to the data of Section~\ref{lengthsec}.
Fix an admissible lift \(z\). By Section~\ref{lengthsec},
\[
 \max_{i=1,2}\ell_z(S_i,K_i)<1 .
\]
For \(F\in\W'_2\), write \(F=G_1+G_2\) by \eqref{null} with the
primed data. If \(F(z)\ne0\), choose \(i\) with \(G_i(z)\ne0\).
Since \(G_i\) depends only on \(X\),
\[
 (G_i^{m_i})(v_i)=G_i(z)^{m_i}\ne0,\qquad
 \deg_{T_i}R\le\deg_{\rm wt}R<3eN_*
 \ \Longrightarrow\ G_i^{m_i}R\in K_i
\]
by Section~\ref{sub10part3} and \(3e\le\min(c_i,h_i)\).
Proposition~\ref{length}(2) and Section~\ref{sub10part2} now give
\(1\le\ell_z(S_i,K_i)<1\).
This proves Proposition~\ref{rat}, hence Proposition~\ref{prime}
by Section~\ref{prsec}. Sections~\ref{auxsection} and~\ref{elimsec}
give Proposition~\ref{form}. With \(M=bc\), Section~\ref{sec4}
now gives the implication in \eqref{goal}. The bound for \(B_j\)
in Section~\ref{sec5} and \(j=n+2\) yield Theorem~\ref{main}.
\end{proof}

\raggedright

\bigskip
\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA\\[3pt]
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}
\end{document}